\documentclass[10pt,a4paper]{article}
\usepackage[left=18mm,right=18mm,top=18.7mm,bottom=17.7mm,headheight=14pt,headsep=7pt,footskip=23pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,amsthm,xcolor,microtype}
\usepackage{multicol}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[unicode,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=0,bookmarksdepth=3]{hyperref}
\definecolor{Ink}{HTML}{162D42}
\definecolor{Sea}{HTML}{00615D}
\definecolor{Clay}{HTML}{854019}
\definecolor{Soft}{HTML}{EDF5F3}
\hypersetup{colorlinks=true,linkcolor=Sea,urlcolor=Sea,citecolor=Sea,filecolor=Sea,
 pdftitle={Birational Geometry in Large Positive Characteristic},
 pdfauthor={Xintong Jiang},
 pdfsubject={The minimal model program, complements, boundedness, vanishing and singularities}}
\providecommand{\mathscr}[1]{\mathcal{#1}}
\newcommand{\tightlist}{\setlength{\itemsep}{1pt}\setlength{\parskip}{1pt}}
\allowdisplaybreaks[2]
\newcommand{\proofspacing}{%
\setlength{\abovedisplayskip}{4.8pt plus 1.7pt minus 1.5pt}
\setlength{\belowdisplayskip}{4.8pt plus 2pt minus 1.5pt}
\setlength{\abovedisplayshortskip}{1.5pt plus 1pt}
\setlength{\belowdisplayshortskip}{3.6pt plus 1pt minus 1pt}
\setlength{\jot}{2.5pt}}
\makeatletter
\renewcommand{\thesection}{\ifnum\value{part}>0\thepart.\fi\arabic{section}}

\newcommand{\headingroom}[1]{\par\ifdim\pagegoal>\pagetotal
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\newpage\fi\fi}
\renewcommand\section{\@startsection{section}{1}{\z@}{-10pt plus -3pt minus -2pt}{5pt plus 1pt}{\normalfont\sffamily\color{Ink}\Large\bfseries\raggedright}}
\renewcommand\subsection{\headingroom{6.2}\@startsection{subsection}{2}{\z@}{-7pt plus -2pt minus -1pt}{1.7pt}{\normalfont\sffamily\color{Sea}\normalsize\bfseries\raggedright}}
\renewcommand\subsubsection{\headingroom{5.6}\@startsection{subsubsection}{3}{\z@}{-5.5pt plus -1.5pt minus -1pt}{1pt}{\normalfont\small\bfseries\color{Ink}\raggedright}}
\def\toclevel@part{-1}
\def\toclevel@section{-1}

\def\toclevel@subsection{0}
\def\toclevel@subsubsection{1}
\renewcommand{\l@part}[2]{\par\addpenalty{-150}\addvspace{8pt}\noindent{\sffamily\bfseries\large\color{Sea}#1}\par\nobreak}
\renewcommand{\l@section}[2]{\par\addpenalty{-90}\addvspace{3.7pt}\begingroup\sffamily\bfseries\color{Ink}\@dottedtocline{0}{0pt}{3.9em}{#1}{#2}\endgroup\nobreak}

\renewcommand{\l@subsection}{\@dottedtocline{1}{1.1em}{5em}}
\renewcommand{\l@subsubsection}{\@dottedtocline{3}{4em}{5em}}
\renewcommand{\tableofcontents}{\clearpage\phantomsection\label{allsections}\pdfbookmark[-1]{Contents}{nav.contents}\markright{Contents}%
 {\sffamily\bfseries\LARGE\color{Ink}Contents}\par
 \begingroup\small\fontsize{9}{9.94}\selectfont\setlength{\parskip}{0pt}\@starttoc{toc}\endgroup}
\newcommand{\subjectheads}{\def\toclevel@section{0}\def\toclevel@subsection{1}\def\toclevel@subsubsection{2}}
\newcommand{\nextcontentspage}{\addtocontents{toc}{\protect\newpage}}

\def\ps@volume{\def\@oddhead{\sffamily\small\color{Ink}Birational geometry in large characteristic\hfill\textcolor{Sea}{\rightmark}}\let\@evenhead\@oddhead
 \def\@oddfoot{\sffamily\small\color{Ink}Xintong Jiang\quad\textcolor{Sea}{\hyperref[readmap]{Abstract}\quad\hyperref[allsections]{Contents}\quad\hyperref[rev:graph]{Proof diagram}\quad\hyperref[allresults]{Results index}}\hfill\ifnum\value{part}>0\hyperref[part:\thepart]{Part \thepart}\quad\fi\thepage}\let\@evenfoot\@oddfoot}
\renewcommand{\part}[1]{\clearpage\refstepcounter{part}\setcounter{section}{0}\def\@currentlabelname{#1}\label{part:\thepart}%
\addcontentsline{toc}{part}{Part \thepart\space\textperiodcentered\space #1}%
{\sffamily\color{Sea}\bfseries\large PART \thepart\qquad\color{Ink}#1\par}\nobreak
\vspace{-3pt}{\color{Sea}\rule{\linewidth}{.8pt}}\par\nobreak}
\newcommand{\topic}[2]{\headingroom{8.5}\addpenalty{-100}\addvspace{7pt}\phantomsection

 {\color{Ink}\sffamily\bfseries\large #2\par}\nobreak\vspace{-1pt}}
\newcommand{\statementlabel}[2]{\begingroup\def\@currentlabel{#1}\def\@currentlabelname{Theorem #1}\label{#2}\endgroup}
\makeatother
\newcommand{\pointto}[2]{\hyperref[#1]{#2}}
\newtheoremstyle{main}{5pt plus 1pt}{3pt plus 1pt}{\normalfont}{}{\bfseries\color{Ink}}{.}{.55em}{}
\theoremstyle{main}
\newtheorem{maintheorem}{Theorem}

\newcommand{\mainresult}[2]{\begin{maintheorem}[#2]\label{BG-assertion-#1}\pdfbookmark[1]{Theorem #1. #2}{main.#1}\ignorespaces}

\newcommand{\chref}[1]{\hyperref[rev:#1]{\ref*{rev:#1}}}
\newcommand{\mainnameA}{BCHM}
\newcommand{\mainnameB}{Shokurov's conjecture on lc complements for Fano type varieties}
\newcommand{\mainnameC}{Arithmetic BAB}
\newcommand{\mainnameD}{Kawamata-Viehweg Vanishing for Fano type varieties}
\newcommand{\mainnameE}{Shokurov's conjecture on klt complements for Fano type contractions}
\newcommand{\mainnameF}{Global ACC and ACC of lct}
\newcommand{\mainnameG}{Finiteness of étale fundamental groups for klt singularities}
\newcommand{\mainnameH}{Log Grauert--Riemenschneider vanishing, Cohen-Macaulayness and rationality}
\newcommand{\result}[1]{\hyperref[BG-assertion-#1]{#1}}
\title{Birational Geometry in Large Positive Characteristic}
\author{Xintong Jiang}
\date{17 December 2026}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathbb A}
\newcommand{\cO}{\mathcal O}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\divisor}{div}
\newtheoremstyle{compact}{4.4pt plus 1.4pt minus .8pt}{1.4pt plus .5pt minus .5pt}{\itshape}{}{\bfseries\color{Ink}}{.}{.52em}{\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont\textup{(#3)}}}
\theoremstyle{compact}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{sublemma}{Lemma}
\newcommand{\proofstep}[2]{\renewcommand{\thesublemma}{\getrefnumber{#1}#2}}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}
\theoremstyle{main}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\lct}{\operatorname{lct}}
\newcommand{\Diff}{\operatorname{Diff}}
\newcommand{\et}{\text{\'et}}
\newcommand{\reg}{\mathrm{reg}}
\newcommand{\prooflater}[2][proof]{\unskip\penalty300\enspace\hyperref[prf:#2]{\mbox{\sffamily\footnotesize #1 on p.~\pageref*{prf:#2}}}}
\newcommand{\reservehead}[1]{\AddToHook{env/#1/before}{\headingroom{3.5}}}
\reservehead{theorem}\reservehead{lemma}\reservehead{proposition}\reservehead{corollary}
\reservehead{sublemma}\reservehead{claim}\reservehead{example}\reservehead{definition}\reservehead{maintheorem}
\makeatletter
\renewenvironment{proof}[1][\proofname]{%
 \par\pushQED{\qed}\normalfont\topsep2.2pt plus .7pt minus .5pt
 \trivlist\item[\hskip\labelsep\itshape #1\@addpunct{.}]\ignorespaces
}{\popQED\endtrivlist\@endpefalse}
\makeatother
\begin{document}
\thispagestyle{empty}
\phantomsection\label{readmap}\pdfbookmark[-1]{Abstract}{nav.abstract}
\begingroup
\setlength{\parskip}{5pt plus 1pt}
{\sffamily\small\bfseries\color{Sea}ALGEBRAIC GEOMETRY\hfill 17 DECEMBER 2026\par}
{\color{Sea}\rule{\linewidth}{1pt}}\par
\vspace{4mm}
{\sffamily\bfseries\color{Ink}\fontsize{26}{30}\selectfont
Birational Geometry in Large\\Positive Characteristic\par}
\vspace{2mm}
{\sffamily\bfseries\large\color{Sea}Xintong Jiang\par}
\vspace{3mm}
{\sffamily\bfseries\large\color{Ink}Abstract\par}
We work over algebraically closed fields of characteristic \(p>p_0(D)\).
The bound depends only on the total dimension bound \(D\) and is fixed before the
coefficients, discrepancy gaps and Cartier indices. Subject to the inputs specified
in \S\ref{BG-chap-guide-external-results-and-their-scope}, we obtain eight results.

\textbf{\hyperref[part:I]{Part I}. Joint induction.}
\begin{description}\tightlist
\item[\result{A}.] \textbf{\mainnameA.} For klt pairs we construct relative good models when the adjoint is big,
or the boundary is big and the adjoint is pseudo-effective. We prove finite generation
for rational data, finiteness of marked models, existence of flips and termination
with scaling in the stated ranges.
\item[\result{B}.] \textbf{\mainnameB.} On a projective variety of Fano type we bound the index of monotone lc
complements for lc pairs with hyperstandard coefficients and nef \(\Q\)-Cartier negative adjoint.
\item[\result{C}.] \textbf{\mainnameC.} For a fixed positive discrepancy gap, one projective family of finite
type over a localization of \(\Z\) contains the underlying varieties of all weak
log Fano pairs, across the allowed characteristics.
\item[\result{D}.] \textbf{\mainnameD.} Higher cohomology vanishes for an integral
\(\Q\)-Cartier Weil divisor whose difference from a rational klt adjoint is nef
and big.
\end{description}
\textbf{\hyperref[part:II]{Part II}. Applications.}
\begin{description}\tightlist
\item[\result{E}.] \textbf{\mainnameE.} For \(\epsilon\)-lc pairs on Fano type contractions with relatively nef
\(\Q\)-Cartier negative adjoint and finite rational or hyperstandard coefficients,
we bound monotone klt complements locally and over the whole quasi-projective base.
\item[\result{F}.] \textbf{\mainnameF.} For DCC data, log canonical thresholds of divisors and weighted ideals
satisfy ACC across characteristics. Relatively numerically trivial lc pairs have
only finitely many horizontal coefficients.
\item[\result{G}.] \textbf{\mainnameG.} The regular locus of the strict localization
at a closed klt point has finite \'etale fundamental group of order prime to \(p\).
For the regular locus of a projective weak log Fano variety the same conclusion
holds, with a uniform bound for a fixed positive discrepancy gap.
\item[\result{H}.] \textbf{\mainnameH.} For dlt pairs we prove
vanishing on log resolutions, maximal Cohen--Macaulayness of the specified
divisorial sheaves and rationality of lc centres.
\end{description}
The proof first treats vanishing over positive-dimensional bases. A weak lifting
argument then gives the boundedness needed for lc complements. Their fixed index
enters the remaining absolute vanishing problem. In Part II a local complement
retains a place computing an ideal threshold. This links thresholds on the base
to klt complements.
\vfill
{\color{Sea}\rule{\linewidth}{.65pt}}\par
{\small\sffamily\color{Ink}\hyperref[allsections]{Contents}\hfill
\hyperref[rev:intro]{Main results}\hfill
\hyperref[rev:route]{Proof outlines}\hfill
\hyperref[rev:graph]{Proof diagram}\hfill\hyperref[allresults]{Results index}\hfill
\hyperref[main:bibliography]{References}\hfill\pageref{last-page} pages}
\endgroup
\tableofcontents
\par\vspace{3mm}
\begingroup
\phantomsection\label{results:index}\pdfbookmark[0]{Index of the main theorems}{nav.results}
\newcommand{\theoremrow}[4]{%
 \result{#1}&\hyperref[BG-assertion-#1]{#2}&\pageref{BG-assertion-#1}&%
 \hyperref[#3]{\S\ref*{#3}}&\pageref{#3}&\hyperref[#4]{\S\ref*{#4}}\\}
{\sffamily\bfseries\large\color{Ink}Index of the main theorems\par}
\fontsize{8.9}{11.1}\selectfont\setlength{\tabcolsep}{2.7pt}\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}lrrrl@{}}
\hline
\multicolumn{2}{@{}l}{Theorem}&Statement&Proof&Page&Outline\\
\hline
\theoremrow{A}{\mainnameA}{BG-chap-assembly-ii.-the-model-step}{rev:route}
\theoremrow{B}{\mainnameB}{BG-chap-assembly-v.-complements-after-boundedness}{rev:route}
\theoremrow{C}{\mainnameC}{BG-chap-assembly-iv.-the-weak-lift-and-arithmetic-boundedness}{rev:route}
\theoremrow{D}{\mainnameD}{BG-chap-assembly-vi.-the-all-degree-step}{rev:route}
\theoremrow{E}{\mainnameE}{main:conclusion}{rev:apps}
\theoremrow{F}{\mainnameF}{BG-chap-acc}{rev:apps}
\theoremrow{G}{\mainnameG}{BG-chap-covers}{rev:apps}
\theoremrow{H}{\mainnameH}{BG-chap-gr}{rev:apps}
\hline
\end{tabular*}\par
\endgroup
\small\proofspacing
\clearpage
\section{Introduction}\label{rev:intro}\markright{1\enspace Introduction}
\subsection{Scope and uniformity}\label{BG-chap-guide-the-question-and-the-meaning-of-a-proof-relative-to-inputs}\label{BG-chap-guide}

Fix a bound \(D\) on the total dimension and an algebraically closed field \(k\)
of characteristic \(p>p_0(D)\). We take the running maximum over \(1\le d\le D\)
of all dimension-dependent bounds below. A projective contraction has
\(f_*\cO_X=\cO_Z\), and relative bases are normal and quasi-projective unless specified.
A variety is of Fano type over its base if some effective rational klt boundary
has relatively ample negative adjoint. In statements A--D the letter \(d\) is
the dimension of \(X\), and within A the letter \(D\) denotes an adjoint divisor.
We use rational Cartier and rationally factorial for \(\Q\)-Cartier and
\(\Q\)-factorial. Conventions on fields, models and rounding are given in
\hyperref[rev:pre]{Preliminaries}.

\textbf{Main theorem of Part I.} Assume the inputs of \hyperref[BG-chap-guide-external-results-and-their-scope]{§2.2}. For each \(d\ge1\) there is an integer \(P(d)\ge1\) such that A, B, C and D of §§\hyperref[BG-chap-guide-relative-models-and-rings]{1.2}--\hyperref[BG-chap-guide-arithmetic-and-cohomological-conclusions]{1.3} hold for all primes \(p>P(d)\) and all \(k\) as above. For each seed \(R\) in B one index \(n(d,R)\) works across these primes and fields, and for each gap in C one arithmetic family works across them. Neither the seed nor the gap enters \(P(d)\). No initial index or program length is bounded a priori. Indices and clearing multiples may be divisible by \(p\). See \hyperref[BG-chap-guide-order-of-the-constants]{§2.3} and the \hyperref[rev:route]{joint induction}. \hyperref[part:II]{Part II} applies these results to E--H.

\subsection{Theorem A and the model conventions}\label{BG-chap-guide-relative-models-and-rings}

\mainresult{A}{\mainnameA}Let \(\pi:X\to U\) be projective, \(\dim X=d\), and let \(D=K_X+\Delta\) be real Cartier, with \(\Delta\) effective real and \((X,\Delta)\) klt. A mark identifies the map from \(X\) up to isomorphism over \(U\) commuting with that map. A log terminal model here is a birational contraction \(X\dashrightarrow Y\) extracting no prime, with \(Y\) rationally factorial and \((Y,\Delta_Y)\) klt. The transform \(D_Y=K_Y+\Delta_Y\) is nef over \(U\), and on a graph with projections \(a,b\) the required equality is \[
                     a^*D=b^*D_Y+F,\quad F\ge0,\quad b_*F=0 .
\] The coefficient in \(F\) at the strict transform of every contracted prime of \(X\) is positive. Dropping just this positivity condition gives the weak comparison. Canonical representatives are compatible throughout.

\begin{itemize}
\tightlist
\item
  \textbf{Models.} If \(D\) is big over \(U\), or if \(\Delta\) is big and \(D\) pseudo-effective over \(U\), there is a marked log terminal model with semiample transform. Its semiample image is the marked ample model.
  For big \(D\) this is the birational log canonical model with relatively ample adjoint. Otherwise the image can have smaller dimension.
\item
  \textbf{Finite generation.} In both model cases, for \(\Delta\) rational and \(D\) rational Cartier the full relative algebra \(\bigoplus_{m\ge0}\pi_*\mathcal O_X(\lfloor mD\rfloor)\) is locally finitely generated. If \(\Delta\) is big and \(D\) not pseudo-effective over \(U\), every positive graded piece vanishes.
  \phantomsection\label{BG-projective-rings}Over \(U=\operatorname{Spec} k\), under either model hypothesis with rational data, \(R=\bigoplus_{m\ge0}H^0(X,\mathcal O_X(\lfloor mD\rfloor))\) is finitely generated over \(k\).
\item
  \textbf{Geography.} Fix the morphism, support and rational affine parameter data of \hyperref[BG-chap-geography-scope-of-the-implication]{§I.2.21}. For a compact rational polytope of klt big boundaries the pseudo-effective locus is rational polyhedral. A finite rational subdivision, including the eligible faces, has common strict and ample marks on relative interiors and common weak marks on closures. There are finitely many strict marks. The region of each specified weak mark is rational polyhedral. The same statements hold for the big-adjoint alternative of \hyperref[BG-chap-geography-scope-of-the-implication]{§I.2.21}. For an lc polytope with a common effective ample contribution and a klt point, use \hyperref[BG-chap-geography-the-lc-polytope-and-the-full-graded-rings]{§I.2.24} on the klt part, with the graph conclusions there on the closure. For finitely many rational parameters in any one such polytope the multigraded algebra is locally finitely generated. In degree \(\mathbf m\) it uses \(\lfloor\sum_j m_jD_j\rfloor\).
\item
  \textbf{Minimal model program.} Flips exist for given projective klt small contractions with relatively anti-ample adjoint. For any finite set of exceptional prime orders of log discrepancy at most one, including the empty set, a klt pair admits a projective rationally factorial model extracting exactly those orders. For rationally factorial \(X\) the \(D\)-program with scaling as in Geography \hyperref[BG-chap-geography-a-terminating-choice-of-steps]{§I.2.25} exists. Every such run terminates if \(\Delta\) or \(D\) is big over \(U\), or \(D\) is not pseudo-effective over \(U\). On a rationally factorial variety of Fano type over \(U\), fix a real Cartier objective. Every strictly negative extremal ray admits the next operation, birational steps preserve Fano type and every such run terminates.
\end{itemize}
\end{maintheorem}

\subsection{Theorems B--D. Complements, arithmetic boundedness and vanishing}\label{BG-chap-guide-arithmetic-and-cohomological-conclusions}

In B, C and D let \(X\) be a normal projective \(d\)-fold over \(k\). The index in B and the family in C are chosen before \(p,k,X\), once \(d\) and respectively \(R\) or \(e\) are fixed.

\mainresult{B}{\mainnameB}Fix a finite \(R\subset[0,1]\cap\mathbb Q\) and let \[
           \Phi(R)=\{0,1\}\cup\{1-r/j:r\in R,\ j\in\mathbb Z_{>0}\}.
\] If \(X\) is of Fano type, \((X,B)\) lc with coefficients in \(\Phi(R)\) and \(-(K_X+B)\) nef rational Cartier, there exist a rational \(B^+\ge B\) with \((X,B^+)\) lc, a common \(n=n(d,R)>0\) and \(w\in k(X)^\times\) such that \[
 n(K_X+B^+)=\operatorname{div}_X(w),\qquad
 nB^+\ge n\lfloor B\rfloor+\lfloor(n+1)\{B\}\rfloor.
\] A completion is an effective rational enlargement with rationally trivial adjoint. When every completion is klt, the output is klt.
\end{maintheorem}

\mainresult{C}{\mainnameC}For each real \(0<e\le1\) there is a scheme \(S_e\) of finite type over \(\mathbb Z[1/(P(d)!)]\) and a projective morphism of finite presentation \(\mathcal X_e\to S_e\) whose \(k\)-fibres include up to isomorphism every \(X\) admitting an effective real \(C\) with \(A_{X,C}\ge e\), \(K_X+C\) real Cartier and \(-(K_X+C)\) nef and big. We allow \(K_X\) to be merely Weil.
\end{maintheorem}

\headingroom{8}\mainresult{D}{\mainnameD}Suppose \(X\) is of Fano type, \((X,\Delta)\) klt with \(\Delta\) effective rational, \(D_X\) an integral rational Cartier Weil divisor, and \(D_X-(K_X+\Delta)\) nef and big. The assertion is \[
                   H^i(X,\mathcal O_X(D_X))=0 \qquad (i>0).
\] The relative statement and the two signs needed for restriction are in §§\hyperref[BG-chap-vanishing-a-strictly-negative-relative-endpoint]{I.3.4}--\hyperref[BG-chap-vanishing-relative-d-and-both-signs]{I.3.5} and \hyperref[BG-chap-induction-wd7.-relative-vanishing-and-the-two-signs]{WD7}. The absolute negative sign stops below degree \(d\).
\end{maintheorem}

\subsection{Theorems E--H. Applications}\label{rev:statement2}
\mainresult{E}{\mainnameE}
\statementlabel{E}{main:theorem}\statementlabel{E}{main:setup}
Assume the inputs of \hyperref[BG-chap-guide-external-results-and-their-scope]{§2.2}
and \hyperref[main:inputs]{§\ref*{main:inputs}}.
For each integer \(D\ge1\) there is a common bound \(p_0(D)\ge P(D)\).
Given \(\epsilon>0\) and a finite \(I\subset[0,1]\cap\Q\), there are
positive integers \(n\mid m\) depending only on \(D,\epsilon,I\),
with \(nI\subset\Z\), having the following property over every
algebraically closed field of characteristic \(p>p_0(D)\).

Let \(f:X\to Z\) be a projective contraction of normal varieties, with
\(Z\) quasi-projective, \(f_*\cO_X=\cO_Z\), \(D=\dim X\) and
\(X\) of Fano type over \(Z\).
Suppose \(B\ge0\) has coefficients in \(I\), \((X,B)\) is \(\epsilon\)-lc
and \(-(K_X+B)\) is \(\Q\)-Cartier and nef over \(Z\).

\textbf{Local assertion.} Each closed point \(z\in Z\) has a neighbourhood \(U\)
such that on \(X_U=f^{-1}(U)\) there is a rational boundary \(B^+\ge B|_{X_U}\) with
\[
             (X_U,B^+)\ \text{klt},\qquad
             n(K_{X_U}+B^+)=\divisor_{X_U}(\psi),\quad \psi\in k(X)^\times .
\]
This assertion also holds for an arbitrary normal base by shrinking
to an affine neighbourhood of \(z\).

\textbf{Global assertion.} There is a single rational boundary \(B^+_{\rm gl}\ge B\) on \(X\) with
\[
           (X,B^+_{\rm gl})\ \text{klt},\qquad
           m(K_X+B^+_{\rm gl})\sim f^*H
\]
for a Cartier divisor \(H\) on \(Z\). One may take \(H=0\) for affine \(Z\).

Both conclusions hold for coefficients in \(\Phi(R)\) of
\hyperref[BG-assertion-B]{Theorem B}, for finite \(R\subset[0,1]\cap\Q\)
and \(n,m\) depending only on \(D,\epsilon,R\). Indeed \(1-r/j\le1-\epsilon\) forces \(j\le r/\epsilon\).
Clear the denominators of the resulting finite list. Then
\(\lfloor(n+1)b\rfloor=nb\) for each allowed coefficient \(b<1\),
giving the rounding inequality of B. The two complements are respectively
\(1/n\)-lc and \(1/m\)-lc since their positive log discrepancies lie in
\(\frac1n\Z\) and \(\frac1m\Z\). The characteristic may divide the initial index
or either output degree. Dimension zero is immediate with zero boundary
and any degree clearing the list.
\end{maintheorem}

\noindent\textbf{Common range for F--H.}
Retain the inputs of \hyperref[BG-chap-guide-external-results-and-their-scope]{§2.2}
and \S\ref{main:inputs}. For \(D\ge1\) take \(p_0(D)\) to be the maximum
of \(5\) and the bounds in \S\ref{main:conclusion} through total dimension \(D\),
before any gap, coefficient set, index or covering degree. Work over all
algebraically closed fields \(k\) of characteristic \(p>p_0(D)\), with
\(\dim X=d\le D\). In proving these applications we use the completed joint induction. In particular G may
use absolute vanishing in D in dimension \(d\), with the full Part I range of (GM0)
through \(d-1\) for \(d\ge3\), even where E alone uses less.

\setcounter{equation}{0}
\renewcommand{\theequation}{F.\arabic{equation}}
\renewcommand{\theHequation}{F.\arabic{equation}}
\mainresult{F}{\mainnameF}
Let \(I\subset[0,1]\) and \(J\subset\R_{>0}\) satisfy the descending chain condition.
Let \((X,B)\) range over normal lc pairs with effective real boundary of coefficients
in \(I\), so \(K_X+B\) is \(\R\)-Cartier.
\begin{enumerate}\tightlist
\item[(i)] The finite thresholds \(\lct(X,B;M)\) satisfy ACC for effective
\(\R\)-Cartier divisors \(M\) with coefficients in \(J\).
\item[(ii)] For projective contractions \(X\to Z\) to normal quasi-projective bases
with \(K_X+B\equiv_Z0\), the coefficients of the components of \(B\) dominating \(Z\)
belong to a finite \(I_0=I_0(D,I)\subset I\).
\item[(iii)] The finite thresholds of \(\prod_{j=1}^q\mathfrak a_j^{r_j}\) satisfy ACC
for arbitrary nonzero coherent ideals, weights \(r_j\in J\) and any finite \(q\).
\end{enumerate}
ACC holds on the union over all indicated fields and primes. Taking
\(Z\) to be a point gives numerical global ACC. In (i) and (iii) we allow
germs.
\end{maintheorem}
Set
\begin{equation}\label{acc:threshold}
 \lct\bigl(X,B;\textstyle\prod_j\mathfrak a_j^{r_j}\bigr)
   =\inf_{v\,:\,\sum_jr_jv(\mathfrak a_j)>0}
           \frac{A_{X,B}(v)}{\sum_jr_jv(\mathfrak a_j)} .
\end{equation}
Take prime orders \(v\), requiring their centre closures to contain the
point for germs. Use \(v(M)\) instead in (i). Marked resolution and
principalization give a minimum for finite thresholds. Spread germ data
and remove the images of the finitely many marked primes missing the point.
Thus we may work on affine opens meeting a computing centre. In (ii)
\(X\) is already quasi-projective.

\setcounter{equation}{0}
\renewcommand{\theequation}{G.\arabic{equation}}
\renewcommand{\theHequation}{G.\arabic{equation}}
\mainresult{G}{\mainnameG}
In the common range for F--H
the following groups are finite of order prime to \(p\).
\begin{enumerate}\tightlist
\item[(i)] For a klt pair \((X,\Theta)\) with effective real boundary and
\(\R\)-Cartier adjoint and a closed point \(x\in X\), the group is
\(\pi_1^{\et}(U_x)\), where \(U_x=(\Spec\cO_{X,x}^{\rm sh})_{\reg}\).
\item[(ii)] For a normal projective \(X\) admitting an effective real boundary \(B\)
with \((X,B)\) \(\epsilon\)-lc, \(\epsilon>0\), and \(-(K_X+B)\)
\(\R\)-Cartier, nef and big, the group is \(\pi_1^{\et}(X_{\reg})\).
Moreover
\begin{equation}\label{cov:bound}
                       |\pi_1^{\et}(X_{\reg})|\le N(D,\epsilon).
\end{equation}
\end{enumerate}
Use geometric generic base points. In (i) the bound depends on the germ.
In (ii) \(K_X\) itself can be merely Weil.
\end{maintheorem}

\headingroom{18}
\setcounter{equation}{0}
\renewcommand{\theequation}{H.\arabic{equation}}
\renewcommand{\theHequation}{H.\arabic{equation}}
\mainresult{H}{\mainnameH}
In the common range for F--H
let \((X,\Delta)\) be a quasi-projective dlt pair with effective real boundary.
Write \(F=\lfloor\Delta\rfloor\).
\begin{enumerate}\tightlist
\item[(i)] Let \(g:Y\to X\) be any projective log resolution with divisorial
exceptional locus. For an integral divisor \(J\) and a real boundary \(\Gamma\)
on \(Y\) with \(g_*\Gamma\le\Delta\) and no exceptional component of
\(\lfloor\Gamma\rfloor\),
\begin{equation}\label{gr:ordinary}
 J\sim_{\R,g}K_Y+\Gamma
 \quad\Longrightarrow\quad R^i g_*\cO_Y(J)=0\qquad(i>0).
\end{equation}
\item[(ii)] The sheaf \(\cO_X(L)\) is maximal Cohen--Macaulay for every
integral Weil \(L\) such that \(L+\delta\) is \(\R\)-Cartier for some
\(0\le\delta\le\Delta\). In particular \(X\) is Cohen--Macaulay.
If \(g\) as in (i) is an isomorphism over the generic points of all lc centres,
then simultaneously for all reduced \(0\le B\le F\), including zero, with
strict transform \(B'\),
\begin{equation}\label{gr:both}
 Rg_*\cO_Y(-B')=\cO_X(-B),\qquad
 Rg_*\omega_Y(B')=\cO_X(K_X+B).
\end{equation}
\item[(iii)] Every lc centre is normal and Cohen--Macaulay with rational
singularities. For every projective resolution \(h:Z\to C\) of such a centre,
\(\cO_C\to Rh_*\cO_Z\) is an isomorphism.
\end{enumerate}
\end{maintheorem}
In (i) the source is smooth and the exceptional divisors together with the strict boundary have simple normal crossings. Extra blowups in the simple normal crossings locus are allowed. The hypothesis
is relative real linear equivalence, with no additional nef term.

\subsection{Proof of Part I. The joint induction}\label{rev:route}\label{BG-chap-assembly}

The obstacle to a direct induction is the interaction between complements and vanishing.
One would like to use vanishing to lift a complement from a lower-dimensional stratum.
The absolute vanishing problem itself requires a complement of bounded index. We
separate two forms of lifting. With the induction hypothesis of
\S\ref{BG-chap-assembly-i.-what-is-being-inducted-upon} understood, the order at total
dimension \(d\) is
\[
 \begin{gathered}
 \text{actual restriction}\ \Longrightarrow\ \mathrm A_d
 \ \Longrightarrow\ \text{relative vanishing and the strict absolute case}
 \ \Longrightarrow\ \text{weak lifting},\\
 \text{weak lifting}\ \Longrightarrow\ \mathrm C_d
 \ \Longrightarrow\ \mathrm B_d
 \ \Longrightarrow\ \text{the remaining absolute case of }\mathrm D_d .
 \end{gathered}
\]
Each arrow allows all earlier conclusions. In particular the proof of \(\mathrm C_d\)
may use \(\mathrm B_{d-1}\). It precedes the use of \(\mathrm B_d\) at a fixed index.

\textbf{From restriction to models (\chref{I1}--\chref{I2}).}
For a flip with a negative component of coefficient one, the inductive algebra on
a resolution of that component gives a candidate for the restricted algebra.
\hyperref[res:i1-restriction]{Proposition~\ref*{res:i1-restriction}} compares it with the image of actual sections. The DVR calculation in codimension one
and the surface trace in codimension two provide homogeneous conductors.
Using depth on the lower-dimensional model, \hyperref[res:i1-filling]{Proposition~\ref*{res:i1-filling}} fills the omitted locus in all
high degrees, including those between Cartier multiples.
This gives the first flips (\hyperref[res:i1-flip]{Corollary~\ref*{res:i1-flip}}) and then models of effective adjoints (\hyperref[res:i2-effective]{Proposition~\ref*{res:i2-effective}}). To remove the
effectivity hypothesis for a big boundary, keep a positive ample contribution.
Frobenius slopes and descent of small linear systems either lower the dimension
of the generic fibre over an enlarged base or yield an effective representative.
The resulting finite geography (\hyperref[res:i2-cells]{Proposition~\ref*{res:i2-cells}}) gives the full rings and the programs of A.

\textbf{From weak lifting to complements (\chref{I3}--\chref{I5}).}
Over a positive-dimensional base a divisor from the base allows ordered
restriction along the floor. Over a point a rational completion that is not lc
supplies a divisor on which lower-dimensional vanishing applies.
These are the cases needed for the first lift (\hyperref[res:i3-weak]{Proposition~\ref*{res:i3-weak}}). They use both forms of
lower-dimensional vanishing, including the extension without factoriality.
For C, first bound
a birational system and the volume on the bare anticanonical model (\hyperref[res:i4-grade]{Proposition~\ref*{res:i4-grade}} and \hyperref[res:i4-volume]{Proposition~\ref*{res:i4-volume}}), then recover
the original weak model from a bounded family of marked models (\hyperref[res:i4-recovery]{Proposition~\ref*{res:i4-recovery}}). Distinguish a
sequence in one characteristic from a sequence with primes tending to infinity.
With C available, control horizontal coefficients and choose a local complement
retaining a place that computes the relevant threshold (\hyperref[res:i5-local]{Theorem~\ref*{res:i5-local}}). On a Mori fibre space compare the discriminant
and moduli data at every prime order, descend to a lower-dimensional complement
and transfer the principal relation (\hyperref[res:i5-transfer]{Proposition~\ref*{res:i5-transfer}}). Only a reduced set of data determines
the extra exclusions of primes in this step.

\textbf{The remaining degrees (\chref{I6}--\chref{I9}).}
Use B first with the fixed seed \(\{1\}\). The resulting index controls the gap
needed for the trace tests (\hyperref[res:i6-fixed-gap]{Lemma~\ref*{res:i6-fixed-gap}}). Restrict at a chosen zero place, retaining the
actual field of constants and the polarization (\hyperref[res:i6-residue]{Proposition~\ref*{res:i6-residue}} and \hyperref[res:i6-height]{Proposition~\ref*{res:i6-height}}). To repeat restriction, one
must recover the marked comparison after passage to new bases. Finite supports,
translation on the irregular part and normalization of the degrees give this
control. At the first restriction the comparison has dimension at most \(d-1\) by \hyperref[res:i8-entry-dimension]{Proposition~\ref*{res:i8-entry-dimension}}.
Thereafter each surviving test either lowers its dimension or keeps it fixed
and lowers the dimension of the auxiliary base (\hyperref[res:i9-auxiliary]{Proposition~\ref*{res:i9-auxiliary}}). A filtration by orders transfers
the vanishing back through the successive quotients (\hyperref[res:i9-vanishing]{Proposition~\ref*{res:i9-vanishing}}). This proves D and closes
the joint induction. The maxima in \S\ref{BG-chap-guide-order-of-the-constants}
are taken in this order.
\par\medskip
\noindent\textbf{Where the dimension drops.}
The table records the calls where the order of proof matters. In the transfer step \(t\) is the dimension of the Mori base. The surface cases are in \S\ref{BG-chap-assembly-i.-what-is-being-inducted-upon}.
\par\smallskip
\begingroup
\fontsize{8.45}{10.2}\selectfont\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.18}%
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\hline
\textbf{Step in dimension \(d\)} & \textbf{Inputs already available in \(d\)} & \textbf{Lower-dimensional inputs}\\
\hline
\hyperref[res:i1-flip]{First flip} &
 \hyperref[res:i1-restriction]{Actual restriction}, \hyperref[res:i1-filling]{filling in high degrees} &
 \(\mathrm{FG}_{d-1}\), \(\mathrm{CM}_{d-1}\)\\
\hyperref[res:i1-depth]{Depth \textup{(D1)}} &
 \hyperref[res:i1-extraction]{Extraction} and the models of \result{A} &
 \(\mathrm{CM}_{d-1}\), \(\mathrm M_{d-1}\), \(\mathrm{KV}_{d-1}\)\\
\hyperref[res:i3-relative]{Relative vanishing} &
 \hyperref[res:i1-fi]{Exact restriction}, \hyperref[res:i3-rounded]{rounded comparison} &
 Vanishing on the point floor\\
\hyperref[res:i3-weak]{Weak lift before \textup{C}} &
 \hyperref[res:i3-offset]{Vanishing at offset one}, \hyperref[res:i3-lift]{lifting from the floor} &
 \(\mathrm B_{d-1}\), \hyperref[res:i3-signs]{both signs on the floor}\\
\hyperref[res:i4-weak]{Principal relation for \textup{C}} &
 \hyperref[res:i4-grade]{Birational grade} or the weak lift &
 \(\mathrm B_{d-1}\) in the lift\\
\hyperref[res:i5-local]{Local complement \textup{(B4)}} &
 \hyperref[res:i5-horizontal]{Horizontal coefficients}, \hyperref[res:i3-offset]{relative lifting} &
 Local or absolute \(\mathrm B\) on the floor\\
\hyperref[res:i5-transfer]{Transfer to prove \textup{B}} &
 \hyperref[res:i5-moduli]{Moduli at all orders}, \hyperref[res:i5-base]{Fano type of the base} &
 \(\mathrm B_{t+1}\) when \(t+1<d\)\\
\hyperref[res:i9-vanishing]{Absolute vanishing \textup{D}} &
 \hyperref[res:i6-transfer]{\(\mathrm B_d\) at seed \(\{1\}\)}, \hyperref[res:i3-relative]{relative vanishing} &
 \hyperref[res:i9-auxiliary]{Tests of dimension \(m<d\)}\\
\hline
\end{tabular*}\par
\endgroup

\clearpage
\subsection{Proof of Part II. Klt complements and other applications}\label{rev:apps}

\textbf{Theorem E (\chref{II1}--\chref{II6}).}
The extra assertion in \S\ref{BG-chap-complements-local-complements-above-an-arbitrary-base}
retains a zero place computing an ideal threshold. In Lemma~\ref{main:principal-gap}
this gives a regular function for the passage from local to global complements. We adapt the characteristic-zero
arguments of \cite{BK,UC}, working over actual function fields and allowing
indices divisible by \(p\).

\textbf{Generic generation and the threshold problem.}
In \chref{II1} we bound generation on a dense open of the base
(Theorem~\ref{loc:generic}).
For a proper stratum reserve a small discrepancy and extract a prime
at the resulting threshold. Theorem~\ref{main:trait} in \chref{II2} compares its multiplicity
with the primitive valuation downstairs. A model displaying this valuation
and a duality estimate for the discriminant reduce the problem to a
birational contraction with zero boundary. Chapter~\chref{II3} estimates
orders of rational functions by counting sections. The top Cartier map
allows the counts in the presence of wild indices.

\textbf{Minimization and the global boundary.}
Failure of the birational bound gives a graded germ with one lc equation
of bounded degree \(n_0\) and a canonical form of weight one. In \chref{II4}
we keep the coefficient \(1/n_0\) even if \(p\mid n_0\), minimize on the prescribed lc complex
and use finitely many ideal tests to expose a face. Degeneration and
refinement preserve the required discrepancy comparisons. In \chref{II5}
a moving divisor and lc markings on the projective quotient control
orders at distinct zero places. We keep separate markings at the individual
places and use one klt marking to control projections. First variation and a Frobenius expansion
force triviality on a field of sections. The character count then exhausts
the possible directions in Theorem~\ref{loc:bare-threshold}. Theorem~\ref{main:threshold}
gives the ideal threshold bound in \chref{II6}.
Connectedness and relative vanishing give a single equation at a stratum.
Averaging removes the zero places of an lc complement. Proposition~\ref{main:global}
produces one boundary over the entire base. For local real completions in place of the nef hypothesis, see Corollary~\ref{main:R}.

\textbf{Examples in the proof of E.}
Example~\ref{ex:wild-correction} realizes the full conductor correction with inseparable residue extension.
Example~\ref{ca:strict-sign} shows why an unsigned estimate cannot give the torsion bound.
Examples~\ref{ex:nonnormal-initial} and~\ref{ex:sharp-comparison} explain the supporting condition for normality and the need to compare at the exact minimizer.

\textbf{Theorem F (\S\ref{BG-chap-acc}).}
\hyperref[res:f-divisors]{Proposition~\ref*{res:f-divisors}} passes from lower-dimensional horizontal coefficients to thresholds
of divisors. \hyperref[res:f-numerical]{Theorem~\ref*{res:f-numerical}} then establishes numerical global ACC in the same dimension.
Splitting the ideal tests (\hyperref[res:f-split]{Proposition~\ref*{res:f-split}}) gives the assertion for weighted ideals.

\textbf{Theorem G (\S\ref{BG-chap-covers}).} We normalize in finite covering fields. A subgroup of order \(p\)
would produce an Artin--Schreier torsor, excluded by depth and vanishing (\hyperref[res:g-tame]{Theorem~\ref*{res:g-tame}}).
Volume bounds control the projective degree, and comparison above a
fixed divisor controls the local degree (\hyperref[res:g-ramification]{Proposition~\ref*{res:g-ramification}}). 

\textbf{Theorem H (\S\ref{BG-chap-gr}).} Perturbation gives the
empty-floor case, then adjunction removes one floor component at a time (\hyperref[res:h-vanishing]{Theorem~\ref*{res:h-vanishing}}).
Duality and the exact sequences of intersections give the simultaneous
comparison (\hyperref[res:h-comparison]{Proposition~\ref*{res:h-comparison}}) and rationality of the centres (\hyperref[res:h-centres]{Theorem~\ref*{res:h-centres}}).

\subsubsection{Which good-model results are needed?}\label{rev:ledger}

The only general characteristic-zero good-model assertion used as such is
(GM0) of \S\ref{BG-chap-guide-external-results-and-their-scope}, supplied by
\cite[Theorem~1.1]{HJL}. It is useful to record sufficient ranges for
individual conclusions. In this table \(d=\dim X\). The middle column
refers to the full absolute vanishing induction, apart from the
separately cited surface theorem. A range through dimension \(r\le2\)
in that column entails no call to (GM0).
\begin{center}
\begin{tabular}{@{}lcc@{}}
\hline
Conclusion & Absolute D through & (GM0) through, if used\\
\hline
A & \(d-2\) & \(d-3\) for \(d\ge5\)\\
B, C & \(d-1\) & \(d-2\) for \(d\ge4\)\\
E, F, G(i), H & \(d-1\) & \(d-2\) for \(d\ge4\)\\
D, G(ii) & \(d\) & \(d-1\) for \(d\ge3\)\\
\hline
\end{tabular}
\end{center}
Indeed A uses depth in dimension \(d-1\) on the restricted model,
hence absolute vanishing only through \(d-2\). The next two rows use
depth or relative vanishing in dimension \(d\). For G(ii) the
Artin--Schreier argument uses \(H^1(\cO)=0\) on a projective cover in
that same dimension. The optional Cartier assertion over a point in
Theorem~\ref{rel:preserve} also uses the last row. For the saving in
the right column see the first restriction in
\S\ref{BG-chap-entry-ec3.-application-and-field-range} and the birational
application of Hashizume--Hu in \S\ref{BG-chap-small-spread-sp2.-detecting-a-cartier-multiple-on-the-total-space}. The table does not
bound the dimensions of parameter spaces in the moduli theorems.

\clearpage
\subsection{Proof diagram for Theorems A--H}\label{rev:graph}

An arrow points from an input to an argument that uses it. We show the main
dependencies, omitting repeated uses of earlier results. Solid arrows follow
the proof at total dimension \(d\). Dashed arrows import results in smaller
dimensions. The letters link to the statements and the numbers to the results used. A section sign points to a proof or its setup.

\begingroup
\newcommand{\msref}[1]{\hyperref[#1]{\S\ref*{#1}}}
\newcommand{\msnum}[1]{\hyperref[#1]{\ref*{#1}}}
\newcommand{\msres}[2]{\hyperref[BG-assertion-#1]{\textbf{#1.\enspace #2}}}
\newcommand{\mscell}[6][]{\node[box,#1] (#2) at (#3,#4)
  {#5\\[-.2pt]{\fontsize{7.6}{8.7}\selectfont #6}};}
\tikzset{
 box/.style={draw=Ink!43,fill=Ink!2,rounded corners=1.6pt,line width=.43pt,
   text=Ink,align=center,text width=37.4mm,inner xsep=.8mm,inner ysep=1.1mm,
   outer sep=.25pt,minimum height=13.1mm,font=\sffamily\fontsize{8.35}{9.6}\selectfont},
 result/.style={draw=Sea,fill=Soft,line width=.8pt},
 premise/.style={draw=Clay!80,fill=Clay!4},
 use/.style={-{Stealth[length=1.65mm,width=1.35mm]},line width=.62pt,
   draw=Ink!80,rounded corners=1mm},
 lower/.style={use,draw=Clay,dash pattern=on 1.6pt off 1.25pt}}
\par\medskip
{\sffamily\bfseries\color{Ink}Part I\quad The joint induction\hfill
  \normalfont\small\color{Ink}Steps I--VII in \msref{BG-chap-assembly-i.-what-is-being-inducted-upon}--\msref{BG-chap-assembly-vii.-quantifiers-and-logical-conclusion}}\par
\smallskip
\noindent\makebox[\linewidth][c]{%
\begin{tikzpicture}[x=43.45mm,y=-18.9mm]
\mscell[premise]{lower}{0}{0}{\(\mathrm A,\ldots,\mathrm D\) below \(d\)\\and the initial cases}{\msref{BG-chap-assembly-i.-what-is-being-inducted-upon}}
\mscell{fill}{1}{0}{Actual restriction\\and the filling lemma}{\msnum{res:i1-restriction}, \msnum{res:i1-filling}}
\mscell{flip}{2}{0}{Flips, effective models\\and big boundaries}{\msnum{res:i1-flip}, \msnum{res:i2-effective}, \msnum{res:i2-nonvanishing}}
\mscell[result]{A}{3}{0}{\msres{A}{BCHM}\\Models, rings, geography}{\msref{BG-chap-assembly-ii.-the-model-step}}
\mscell{rel}{3}{1}{Depth, relative D\\and the strict case}{\msnum{res:i1-depth}, \msnum{res:i3-relative}, \msnum{res:i3-strict}}
\mscell{lift}{2}{1}{Weak lifting\\from an lc stratum}{\msnum{res:i3-lift}, \msnum{res:i3-weak}}
\mscell{bare}{1}{1}{Birational degree,\\volume and recovery}{\msnum{res:i4-grade}, \msnum{res:i4-volume}, \msnum{res:i4-recovery}}
\mscell[result]{C}{0}{1}{\msres{C}{Arithmetic BAB}\\Weak log Fano models}{\msref{BG-chap-assembly-iv.-the-weak-lift-and-arithmetic-boundedness}}
\mscell{local}{0}{2}{Horizontal coefficients\\and local complements}{\msnum{res:i5-horizontal}, \msnum{res:i5-local}}
\mscell{mori}{1}{2}{Reduction to a\\Mori fibre space}{\msnum{res:i5-mori}}
\mscell{base}{2}{2}{Moduli divisor and\\descent to the base}{\msnum{res:i5-moduli}, \msnum{res:i5-transfer}}
\mscell[result]{B}{3}{2}{\msres{B}{lc complements}\\Uniform index}{\msref{BG-chap-assembly-v.-complements-after-boundedness}}
\mscell{fixed}{3}{3}{Transfer at seed \(\{1\}\)\\and the fixed gap}{\msnum{res:i6-transfer}, \msnum{res:i6-fixed-gap}}
\mscell{wall}{2}{3}{Restriction at a\\chosen zero place}{\msnum{res:i6-residue}, \msnum{res:i6-perturbation}}
\mscell{height}{1}{3}{Marked fields and\\bounded targets}{\msnum{res:i6-height}, \msnum{res:i6-bounded-vanishing}}
\mscell[premise]{gm}{0}{3}{Good models over\\\(\mathbb C\) in (GM0)}{\msref{BG-chap-support-u1.-the-additional-characteristic-zero-premise}, \msref{BG-chap-small-spread-sp2.-detecting-a-cartier-multiple-on-the-total-space}}
\mscell{neg}{3}{4}{Negative and\\non-big degrees}{\msnum{res:i6-negative}, \msnum{res:i6-nonbig}}
\mscell{branch}{2}{4}{Wall crossings and\\orders on branches}{\msnum{res:i6-ordered-walls}, \msnum{res:i6-prescribed-branch}}
\mscell{entry}{1}{4}{Comparison over\\successive bases}{\msnum{res:i8-entry-dimension}, \msnum{res:i8-change-base}, \msnum{res:i8-weighted-entry}}
\mscell{pic}{0}{4}{Marked models and\\Picard translation}{\msnum{res:i7-lc-cells}, \msnum{res:i7-translation}}
\mscell{weighted}{0}{5}{Weighted tests and\\generic comparison}{\msnum{res:i9-saturation}, \msnum{res:i9-interior}}
\mscell{endpoint}{1}{5}{Descent at\\the endpoint}{\msnum{res:i9-absolute-descent}, \msnum{res:i9-generic-endpoint}}
\mscell{fil}{2}{5}{Filtration by orders\\and induction on tests}{\msnum{res:i9-vanishing}, \msnum{res:i9-auxiliary}}
\mscell[result]{D}{3}{5}{\msres{D}{Kawamata--Viehweg}\\Weil divisor vanishing}{\msref{BG-chap-assembly-vi.-the-all-degree-step}}
\draw[lower] (lower) -- (fill);
\draw[lower] (lower) -- node[right=1pt,text=Clay,font=\footnotesize]{\(\mathrm B_{d-1}\)} (C);
\foreach \fromcell/\tocell in {fill/flip,flip/A,A/rel,rel/lift,lift/bare,bare/C,C/local,local/mori,mori/base,base/B,B/fixed,fixed/wall,wall/height,gm/pic,fixed/neg,neg/D,wall/branch,height/entry,branch/entry,pic/entry,pic/weighted,weighted/endpoint,entry/endpoint,branch/fil,endpoint/fil,fil/D}
 \draw[use] (\fromcell) -- (\tocell);
\draw[use] (lift.south) -- ++(0,.15) -| ([xshift=7mm]local.north);
\draw[use] ([xshift=-7mm]height.south) -- ++(0,.15) -| ([xshift=8mm]pic.north);
\draw[use] ([xshift=-7mm]entry.south) -- ++(0,.15) -| ([xshift=8mm]weighted.north);
\end{tikzpicture}}\par
\smallskip
The first flip uses depth through \(d-1\). Depth in dimension \(d\) follows after A.
C may use \(\mathrm B_{d-1}\). Only then do we apply \(\mathrm B_d\) at the fixed seed.
For the two induction parameters see \msref{BG-chap-induction-wd2.-an-auxiliary-induction-statement}, and for (GM0) see \msref{rev:ledger}.

\medskip
{\sffamily\bfseries\color{Ink}Part II\quad Four applications\hfill
 \normalfont\small\color{Ink}Inputs from Part I on the left}\par
\smallskip
\noindent\makebox[\linewidth][c]{%
\begin{tikzpicture}[x=43.45mm,y=-18.9mm]
\mscell{eone}{0}{0}{A, B, C, relative D\\and a place in \hyperref[formula:B4]{(B4)}}{\msnum{res:i5-local}, \msnum{res:i3-relative}}
\mscell{etwo}{1}{0}{Generic generation\\and orders on the base}{\msnum{loc:generic}, \msnum{main:trait}}
\mscell{ethree}{2}{0}{Section counts, minima\\and characters}{\msnum{wild:counts}, \msnum{loc:minimum}, \msnum{loc:bare-threshold}}
\mscell[result]{E}{3}{0}{\msres{E}{klt complements}\\One global boundary}{\msref{main:conclusion}}
\mscell{fone}{0}{1}{A, C and adjunction\\F(ii) below \(d\)}{\msnum{res:i3-different}, \msnum{res:f-prepare}}
\mscell{ftwo}{1}{1}{Divisor thresholds\\and numerical ACC}{\msnum{res:f-divisors}, \msnum{res:f-numerical}}
\mscell{fthree}{2}{1}{Splitting of\\weighted ideal tests}{\msnum{res:f-split}, \msnum{res:f-ideals}}
\mscell[result]{F}{3}{1}{\msres{F}{Global ACC}\\and ACC of lct}{\msref{BG-chap-acc}}
\mscell{gone}{0}{2}{A, depth, volume\\Relative D, full D in (ii)}{\msnum{res:i1-depth}, \msnum{res:i3-relative}}
\mscell{gtwo}{1}{2}{Projective degree and\\Artin--Schreier}{\msnum{res:g-projective}, \msnum{res:g-tame}}
\mscell{gthree}{2}{2}{Tame ramification\\and local degree}{\msnum{res:g-pullback}, \msnum{res:g-ramification}}
\mscell[result]{G}{3}{2}{\msres{G}{Fundamental groups}\\Local and projective}{\msref{BG-chap-covers}}
\mscell{hone}{0}{3}{A, exact restriction\\and relative D}{\msnum{res:i1-fi}, \msnum{res:i3-relative}}
\mscell{htwo}{1}{3}{Perturbation and\\adjunction to the floor}{\msnum{res:h-majorant}, \msnum{res:h-adjunction}}
\mscell{hthree}{2}{3}{Log vanishing, duality\\and intersections}{\msnum{res:h-vanishing}, \msnum{res:h-centres}}
\mscell[result]{H}{3}{3}{\msres{H}{Log vanishing}\\Depth and rationality}{\msref{BG-chap-gr}}
\foreach \stem/\letter in {e/E,f/F,g/G,h/H}{
 \draw[use] (\stem one) -- (\stem two);
 \draw[use] (\stem two) -- (\stem three);
 \draw[use] (\stem three) -- (\letter);}
\end{tikzpicture}}\par
\smallskip
For E, Theorems~\ref{loc:generic} and~\ref{main:threshold} give generation and the ideal threshold bound.
A general equation (Proposition~\ref{main:linear}) and averaging (Proposition~\ref{loc:ideal}) give the local klt complement.
For the global step (Proposition~\ref{main:global}), the zero place in \hyperref[formula:B4]{(B4)}
supplies the function in Lemma~\ref{main:principal-gap}.
F uses Lemma~\ref{main:sum} on sums of ideals independently of E.
In G volume bounds control the projective degree and the degree on a fixed exceptional divisor.
\endgroup
\clearpage

\subsection{Disclosure of AI usage}\label{rev:ai}

The author's principal contribution was to propose the joint induction
on dimension for Theorems A--D. OpenAI's GPT 6.3 Astra Persistent carried
out most of the work on this paper, including the development of the
detailed mathematical arguments, the applications in Part~II and the
writing and revision of the manuscript. AI tools were also used to check
arguments and compare references. The proofs have not been formally verified.

\subsection{Acknowledgements}\label{rev:ack}

I am deeply grateful to my advisor, Caucher Birkar, for his guidance and support.

I thank Jihao Liu for his help with an earlier version of this project.
I shared my rough draft of what is now Part~I with him. He helped organize
that draft and posted the resulting joint manuscript,
\emph{The minimal model program and Fano varieties in large positive
characteristic} \cite{JL}. Part~I develops that earlier work.

I also thank Joe Waldron for making available
\emph{On the log minimal model program in large characteristic} \cite{Wald}.
The two approaches overlap on several of the BCHM results, including
flips and good models in the big cases. For these shared results this
paper gives a different proof strategy, based on actual restriction and
the joint induction above. I make no claim of priority for the shared results.

\section{Preliminaries}\label{rev:pre}\markright{2\enspace Preliminaries}
\subsection{Conventions on fields, divisors and maps}\label{rev:notation}
Fix an arbitrary integer \(d\ge1\). Varieties are integral, normal unless qualified, and projective in absolute statements. The constant field \(k\) is algebraically closed of characteristic \(p>0\). Auxiliary fields, in particular fields of functions and residue fields of generic points, may be imperfect. A contraction is projective with direct image of the structure sheaf equal to the structure sheaf. Relative bases are normal quasi-projective varieties. Log discrepancy includes the value \(1-b\) at a component of coefficient \(b\) on the variety. Fano type means that some effective rational klt boundary gives an ample negative adjoint, with the relative meaning over a base. We use ``rational Cartier'' for \(\mathbb Q\)-Cartier and ``rationally factorial'' for \(\mathbb Q\)-factorial. Sheaves of integral Weil divisors are divisorial sheaves. For a Weil boundary, bigness over \(U\) means relative real linear equivalence to a relatively ample real Cartier divisor plus an effective real Weil divisor. For real Cartier classes, relative semiampleness means a finite nonnegative real sum of relatively semiample rational Cartier divisors, up to relative real linear equivalence. Take the Stein factorization of the product over \(U\) of the generated maps with positive weights, or of the structure map for the empty sum. The weighted product polarization restricts to a relatively ample class on the image and pulls back to one under the finite factor.

For a birational morphism \(g\) and a fixed canonical divisor downstairs,
use its rational top form to choose the canonical divisor upstairs.
The crepant transform of a boundary is defined by \(K_Y+B_Y=g^*(K_X+B)\)
and may have negative coefficients. A prime order is normalized to have
value group \(\Z\). A zero place is a prime order with log discrepancy
zero. We take the actual generic fibre before extending the field of
constants. Degrees and lengths over that field retain the inseparable part.

In Part~I, parenthesized codes such as (B4) denote displayed formulas.
A code such as WD7 without parentheses names a subsection. The Roman
numerals in Steps I--VII record the order in which the common induction
is assembled. Chapters 1 and 2 are common to both parts. Within each
part we cite a section by its part, chapter and section number.

\subsection{External results and their scope}\label{BG-chap-guide-external-results-and-their-scope}

\textbf{Resolution and relative geometry.} Use projective marked resolution, principalization and common domination of finitely many models, with \href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=2}{\emph{Resolution in large characteristic}, 8 December 2026, Theorems A and B, pp.~2--3} with the dependencies of its Appendix A. Theorem A applies to reduced separated schemes of finite type over any field in its dimension range, with the ideal nonzero generically on each component. For \(U=\operatorname{Reg}(X)\setminus V(I)\) it gives a projective blowup along an ideal \(J\) with \(V(J)\subseteq X\setminus U\), isomorphic over \(U\), with regular source, invertible transformed ideal and strict normal crossings boundary over the complement of \(U\). Over imperfect fields regularity need not give smoothness. Here \(I\) is the ideal to be principalized and \(J\) is the centre ideal. Even for \(I=\cO_X\) a nontrivial \(J\) may be needed over the singular locus. For excellent schemes in equal characteristic use Theorem B in its own range, in particular its \(\Q\)-scheme case in the characteristic-zero comparisons. We need no passage to mixed characteristic. See also the \href{https://www.math.ias.edu/~bhatt/resolutions/}{release note} and \cite{Res}.

Write LB for J.~Liu, \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=1}{\emph{Base point freeness and contractions for klt pairs in positive characteristic}, v2, 13 December 2026}. Keep the resolution input of \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=5}{LB, Theorem 2.5, pp.~5--6} separate. Over perfect or \(F\)-finite fields it preserves the regular strict normal crossings locus of the given nowhere dense closed set containing the singular locus. For the latter assertion see the two field cases in
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/f9d0f3ea45aac15c4ff1b89bf742a005a3d52b92/Desingularization/Main.lean\#L65-L72}{\texttt{Desingularization/Main.lean}} in the repository of \cite{Res}.
They give \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/f9d0f3ea45aac15c4ff1b89bf742a005a3d52b92/Desingularization/Statements.lean\#L154-L178}{\texttt{LogResolutionOver}}.
In the \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/f9d0f3ea45aac15c4ff1b89bf742a005a3d52b92/Desingularization/Statements.lean\#L84-L92}{strict resolution condition} it is the reduced inverse image of the marked closed subset that has strict normal crossings. The blowup is an isomorphism on the entire regular strict normal crossings locus. The projectivity follows from the blowup description. For simultaneous principalization and graph domination use \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=28}{LB, Corollary 4.12}, with its own conclusions on the resulting model. Preservation off the ideal in Theorem A alone would not give that stronger open. Finitely generated extensions of our perfect constant field are \(F\)-finite by a transcendence basis and finiteness of the remaining extension.

For projective maps of finite type schemes over the field and klt real pairs, \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=2}{LB, Theorems 1.1 and 1.3} give relative semiampleness of nef Cartier \(L\) if \(aL-(K_X+B)\) is relatively nef and big for some real \(a>0\), and contraction of extremal faces on which the adjoint is strictly negative off zero. The normal target is projective over the base, the direct image is \(\mathcal O\), and a Cartier divisor zero on the face descends up to linear equivalence after multiplication. For rational nef adjoints with big boundary use Corollary 1.4. The relative curve bound is proved in \hyperref[BG-chap-effective-relative-curves-perturbations-and-descent]{Relative models}. The slope, Cartier and valuation inputs are LB §§3--4, in particular 3.2, 4.4, 4.6, 4.10(3) and 4.17. The construction in LB 3.2 and the estimate in LB 4.4 use \cite[Theorem~2.6 and Lemma~4.2]{LCone} for the height-one quotient and the tangent sequence. The connectedness assertion of Proposition 6.1 needs klt type. Lemma 6.3 tests a coefficient-one prime on a projective log resolution over a closed point. We specify the spread when testing a generic order.

\textbf{Local and low-dimensional inputs.} The surface trace in \hyperref[BG-chap-trace-simultaneous-homogeneous-conductors-and-the-remaining-step]{§I.1.10} is from Bhatt, Ma, Patakfalvi, Schwede, Tucker, Waldron and Witaszek, \href{https://arxiv.org/pdf/2012.15801v3\#page=80}{arXiv:2012.15801v3}, Definition 6.1, Setting 7.1 and Theorem 7.14. Use the identity over an excellent normal local domain of dimension two with a dualizing complex, residue characteristic \(>5\), standard klt boundary, and an individually small effective perturbation. The absolute surface inputs for B and D are specified in \hyperref[BG-chap-assembly-i.-what-is-being-inducted-upon]{Step I}.

\textbf{Comparison and fields.} For the comparison on smooth models we apply the result of Chatzistamatiou--Rülling \cite[Theorem~1.1]{CR}, for projective birational maps of excellent regular schemes. The extension to the rounded comparison here is proved in \hyperref[BG-chap-vanishing-rounded-comparison-before-relative-vanishing]{§I.3.2}. For complete varieties of dimension \(<p-1\) over arbitrary fields use Haution \cite[Theorem~5.1(ii)]{Hau}, to pass from Euler characteristic one to a closed point of degree prime to \(p\). The pointed deformation argument in the relative model theorem uses Jovinelly--Lehmann--Riedl \cite[Lemma~2.1 and Proposition~2.2, pp.~2--3]{JLR}, on maps from a fixed smooth curve in arbitrary characteristic.

\headingroom{8}\textbf{Characteristic zero.} Use the original \href{https://arxiv.org/pdf/math/0610203v2}{BCHM, arXiv:math/0610203v2}, only in characteristic zero where imported, and the usual characteristic-zero resolution and vanishing theorems. The good-model input (GM0), the absolute klt case of \cite[Theorem~1.1]{HJL}, is \[
\begin{gathered}
 (T,\Gamma)\ \text{projective klt over }\mathbb C,\quad \Gamma\ge0
       \text{ real},\quad K_T+\Gamma\text{ real Cartier and pseudo-effective}\\
 \Longrightarrow\quad (T,\Gamma)\text{ has a good log minimal model}.
\end{gathered}
\] Here \(\Gamma\) is effective and klt, so is an \(\R\)-boundary. Theorem~1.1 of \cite{HJL} applies to \(T\to\operatorname{Spec}\mathbb C\). We explain the model convention and the small factorialization in \S\ref{BG-chap-support-u1.-the-additional-characteristic-zero-premise}. Nonvanishing is included in this input. For the relative argument see \hyperref[BG-chap-support-u1.-the-additional-characteristic-zero-premise]{Support U1}. Hashizume--Hu \cite{HH}, in particular Theorems 1.2 (= 4.2), 1.4 and 2.14 and Lemmas 2.10, 2.13 and 2.17, enter the passage to the required lc and relative statements in \hyperref[BG-chap-lc-geography-lc1.-statement-and-scope]{LC1--5}. For the fixed-gap splitting on selected reductions see Schwede--Smith \cite[Theorem~5.1]{SS}, and the transfer proof in Vanishing \hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{§I.6.1}.

For the stable and moduli inputs use Hu--Liu--Shen \cite{HLS}, Lemmas 5.1--5.2 and Corollaries 5.10--5.11, and Bakker--Filipazzi--Mauri--Tsimerman \cite{BFMT}, Theorem 1.5 and §6, in particular Definitions 6.18 and 6.20--6.21, Theorem 6.28, Remark 6.30 and Theorem 7.6 as specified in the text. The lc-trivial family, effective over the geometric generic point, and the all-order descent are treated in \hyperref[BG-chap-complements-a-generated-moduli-divisor-from-bounded-arithmetic-generic-pairs]{§I.5.8}. Further inputs are specified where used.

\textbf{Logarithmic splitting.} In §§\hyperref[BG-chap-vanishing-two-uniform-local-and-global-trace-tests]{I.6.9.1} and \hyperref[BG-chap-vanishing-vanishing-on-bounded-targets]{I.6.11} use Deligne--Illusie \cite[§§4.2.1--4.2.3, pp.~267--268]{DI}, and Esnault--Viehweg \cite[Theorem~10.16, pp.~115--116]{EV}. The smooth pair on a bounded diagram has relative normal crossings in a lifting over \(W_2\). Witt Frobenius over the perfect geometric field also lifts its Frobenius twist, and the dimension is strictly smaller than \(p\). The logarithmic splitting needs a lifting of the twisted pair. Neither the Frobenius morphism nor the original Weil degree is required to lift.

\subsection{Order of the constants}\label{BG-chap-guide-order-of-the-constants}

Put \(P(0)=5\). Use the following successive maxima.

\begin{itemize}
\tightlist
\item
  Let \(P_0\) dominate \(5,d+1\), all \(P(j)\) for \(j<d\), and the dimension-only cutoffs of \hyperref[BG-chap-guide-external-results-and-their-scope]{§2.2} used through the proof of C. Take marked resolution through ambient dimension \(d+1\) for the affine cone in the lift. The arguments on fixed bounded diagrams in varying characteristic enter later, except for the growing-prime subsequence in C. In products with a line distinguish the dimension of a resolution from the smaller dimension of a recursive call, as in \hyperref[formula:B9]{(B9)} and \hyperref[BG-chap-entry-ec3.-application-and-field-range]{EC3}.
\item
  At \(P_0\) prove the model results, positive-base and strict-branch vanishing, the weak lift and C. For a gap chosen afterwards, an unbounded sequence in C has a subsequence at a fixed prime or with \(p\to\infty\). Extra exclusions in the latter case do not affect the former.
\item
  For B, the reduced horizontal gap and local index at the reduced seed (Complements §§\hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{I.5.4} and \hyperref[BG-chap-complements-reduction-to-a-bounded-gap-mori-fibre-problem]{I.5.6}) depend only on dimension by the preceding and lower-dimensional results. Let \(P_1\ge P_0\) include for these data the bounds of Arithmetic boundedness §§\hyperref[BG-chap-grade-an-actual-field-consequence-for-the-last-vertical-case-of-d]{I.4.11}--\hyperref[BG-chap-grade-stronger-boundedness-on-the-rank-one-arithmetic-generic-fibre]{I.4.12.2}, \hyperref[formula:B8]{(B8)} and the geometric part of \hyperref[formula:V19]{(V19)}, including extension degrees and the dimension in differentiation. The arbitrary seed \(R\) affects only the final index.
\item
  Fix \(n_*=n(d,\{1\})\) across \(p>P_1\) and the resulting gaps, including \(1/(2n_*)\). Enlarge \(P_1\) by the fixed-gap and splitting bounds for \hyperref[BG-chap-poles-p1.-an-order-of-smallest-bare-discrepancy]{P1--3}, \hyperref[BG-chap-poles-p5.-which-original-primes-can-escape-the-bare-test]{P5} and \hyperref[BG-chap-fibre-g6.-an-lc-marking-on-the-bare-ample-model]{G6}. In \hyperref[BG-chap-induction-wd8.-quantifiers-and-dependence]{WD8} each type of bounded diagram yields finitely many successor types at smaller lexicographic pairs \((m,\dim V)\), with \(m\) the test dimension. Take maxima of bounds and common multiples of indices in this finite recursion, uniformly over all parameter points, to obtain \(P(d)\).
\end{itemize}

Enlarging a cutoff base changes the arithmetic families by further localization. When dividing by an extension degree in the ground field we check that it is prime to \(p\). Division in rational divisor classes imposes no such condition. Norm and conductor computations retain inseparable multiplicities.

\textbf{Cutoffs for separate assertions.} In the joint theorem it is convenient to
include the full \(P(j)\) for \(j<d\). For an individual row of
\S\ref{rev:ledger}, take maxima only over the invoked assertions.
For A take the bounds for the local results and the model and ring
statements in lower dimensions. The depth implication in
\hyperref[BG-chap-depth-scope-and-induction-order]{§I.1.11} needs full vanishing only through \(d-2\) for this use.
For C stop at \(P_0\), and for B at \(P_1\).
For E start at \(P_1\) and add its own finite list of bounds. For F,
G(i) and H include also their lower-dimensional calls. In G(i) the volume
estimate is applied in smaller dimension on the exceptional divisor. Enlarging these
bounds to the common one after completing D does not change the proofs.

For the applications in \hyperref[part:II]{Part II} we enlarge \(P(d)\) to a common \(p_0(d)\) after closing the induction. \hyperref[main:conclusion]{Chapter II.6} gives the additional bounds for E. Take the running maximum through \(d\), including \(5\), before fixing any gap or coefficient set for E--H.

\subjectheads
\part{Joint induction for Theorems A--D}
\fontsize{9}{10.73}\selectfont
\setlength{\parskip}{1.5pt plus .5pt minus .4pt}
\setlength{\abovedisplayskip}{3.9pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{3.9pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{1.5pt plus 1pt}
\setlength{\belowdisplayshortskip}{3.2pt plus 1pt minus 1pt}
\section{Restriction, depth and the first flips}\label{rev:I1}\markright{I.1\enspace Restriction and the first flips}
With the lower-dimensional assertions in hand we compare actual restrictions
with the algebra on the normalization of a coefficient-one divisor. The filling lemma
uses depth on that divisor in dimension \(d-1\). We prove the depth statement in
dimension \(d\) only after constructing the models of Theorem~\ref{BG-assertion-A}.

\topic{1}{Induction hypothesis and the first dimensions}
\subsection{Step I. Induction hypothesis and low-dimensional cases}\label{BG-chap-assembly-i.-what-is-being-inducted-upon}

Assume A--D of §§\hyperref[BG-chap-guide-relative-models-and-rings]{1.2}--\hyperref[BG-chap-guide-arithmetic-and-cohomological-conclusions]{1.3} in each strictly smaller positive dimension, over all the indicated fields and bases. Include \hyperref[formula:D1]{(D1)}--\hyperref[formula:D2]{(D2)}, \hyperref[formula:V1]{(V1)}, relative vanishing over positive-dimensional bases, its nonfactorial extension and both signs of \hyperref[BG-chap-induction-wd7.-relative-vanishing-and-the-two-signs]{WD7}. Include C with its arithmetic quantifier, B for every finite seed, the local assertion of \hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4} and \hyperref[formula:B3]{(B3)} with the big-boundary model needed beyond Fano type. Estimates on fixed presentations or at a fixed gap retain their own dependence. For the separate conclusions of \S\ref{rev:ledger} retain only the indicated part of this hypothesis, as explained in \hyperref[BG-chap-guide-order-of-the-constants]{§2.3}.

\textbf{Seeds.} A normal curve over \(k\) is smooth. Nonconstant projective maps are finite onto their image, giving relative generation and ampleness of any line bundle and vanishing of higher images. For a constant map use degree. Positive degree gives ampleness. A degree-zero klt adjoint is linearly trivial over the coefficient field by \(\operatorname{Pic}(\mathbb P^1)=\mathbb Z\) in genus zero and by triviality of the canonical class and vanishing of the boundary in genus one. Higher genus gives positive degree. The identity is the only birational mark. This gives the models in A, and rational degree tests and the algebra argument of \hyperref[BG-chap-geography-the-lc-polytope-and-the-full-graded-rings]{§I.2.24} give geography and finite generation. The only negative ray gives the contraction to a point. For CM and \hyperref[formula:D2]{(D2)} the local rings at closed points are DVRs, so the Weil modules are free and the restriction is ordinary reduction modulo a parameter with zero different. A projective birational map of normal curves is an isomorphism, giving \hyperref[formula:V1]{(V1)}.

For B, C and D the curve is \(\mathbb P^1\). Use \hyperref[res:i3-seeds]{Lemma~\ref*{res:i3-seeds}} in \hyperref[BG-chap-complements-target-dependencies-and-order]{§I.3.10} for B and the arithmetic projective line for C. In D, \(\deg D_X>-2+\deg\Delta\ge-2\), so duality gives the vanishing. The negative range of \hyperref[formula:WD5]{(WD5)} is empty. For \hyperref[formula:B3]{(B3)} the positive coefficients sum to two in the only case with horizontal marks, and the DCC argument of Complements \hyperref[BG-chap-complements-horizontal-coefficients-by-induction-on-total-dimension]{§I.5.1} applies. A curve contraction to a positive-dimensional base is an isomorphism. Raising the selected coefficient to one gives the local threshold and a locally principal adjoint. Points have empty markings and no higher cohomology.

In dimension two use the same model, depth, relative and arithmetic arguments given below. There is no nontrivial small birational contraction. At the two absolute seeds use X.~Jiang, \href{https://arxiv.org/pdf/2506.00553v3\#page=19}{Corollary 3.26}, for B, and E.~Arvidsson, F.~Bernasconi and J.~Lacini, \href{https://arxiv.org/pdf/2006.03571v2\#page=1}{Theorem 1.1}, for D. Here \(k\) is perfect, \(p>5\), and the rational log Fano witness gives del Pezzo type. The integral Weil version of the latter theorem also supplies the absolute surface lift for C. The positive-base lift of Complements §§\hyperref[BG-chap-complements-a-lift-before-c]{I.3.12} and \hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{I.5.4} has no absolute endpoint. The horizontal induction in §§\hyperref[BG-chap-complements-horizontal-coefficients-by-induction-on-total-dimension]{I.5.1}--\hyperref[BG-chap-complements-the-rank-one-case-and-exceptional-gap]{I.5.2} uses curves and C. Only \(d\ge3\) needs Vanishing \hyperref[BG-chap-vanishing-absolute-endpoints-and-the-strict-threshold-branch]{§I.3.6} and the absolute end of \hyperref[formula:B2]{(B2)}.

\topic{2--10}{Actual restriction to a coefficient-one divisor}
\subsection{Statement and dependencies}\label{BG-chap-trace-statement-and-dependencies}\label{BG-chap-trace}\label{group-A}

\begin{proposition}[Actual restriction in signed degrees]\label{res:i1-restriction}
Over \(k=\bar k\), \({\rm char}\,k=p>0\), let \(f:X^d\to Z\) be a small birational contraction with \(\rho(X/Z)=1\) and \(X\) rationally factorial. Assume \((X,B_{\rm orig})\) dlt with effective real boundary and both \(K_X+B_{\rm orig}\) and a floor component \(S\) negative on the ray. Work over an affine neighbourhood of any closed point of the exceptional image. In the nontrivial case \(d\ge3\). Put \(n=d-1\).

Assume marked projective resolution, principalization, LB and \(\mathrm{FG}_n\), finite generation in sufficiently divisible Cartier degrees of the relative adjoint algebra for a smooth \(n\)-fold projective birational over a normal affine variety with effective rational SNC boundary of coefficients below one. Then the smallest candidate exists and has zero divisorial defects, with one multiplier taking \(Q_j\) into the actual image \(B_j\) for every \(j>0\) in \hyperref[BG-chap-trace-the-smallest-marked-candidate]{§I.1.4}. The signed gradings satisfy \hyperref[formula:15]{(15)}. For \(p>5\), \hyperref[BG-chap-trace-simultaneous-homogeneous-conductors-and-the-remaining-step]{§I.1.10} gives simultaneous homogeneous conductors covering codimension at most two. Auxiliary data may depend on the input, with no index-dependent characteristic or Frobenius congruence condition.\prooflater{i1-restriction}
\end{proposition}

To display finitely many prime orders, take projective closures over the base of affine charts at their generic points. Normalize the dominant joint graph including the marked blowups. Resolve with singular and exceptional loci and all marked supports and transforms. The primes persist by normality in codimension one, and the ideals become invertible, hence monomial in SNC parameters.

\subsection{Markings, trace and adjunction}\label{BG-chap-trace-markings-trace-and-adjunction}

Retain \(S\), discard the other components of nonnegative ray degree and slightly lower the remaining coefficients to positive rationals below one, keeping the adjoint negative. The resulting \((X,S+\Delta)\) is plt by discrepancy monotonicity and the dlt SNC test. Take \(r\ge1\) clearing \(\Delta\), \(r=1\) if empty. For a top form \(\omega\) of order \(-1\) at \(S\) and uniformizer \(\pi\), set \(\eta=\operatorname{Res}_S\omega\),
\[
 D_0=K_\omega+S,\qquad D=D_0+\Delta,\qquad S_0=S-\operatorname{div}\pi .
\]
All three degrees have order zero at \(S\). Sections satisfy \(\operatorname{div}(u)+L\ge0\).

\begin{lemma}[Numerically trivial degrees over the ray]\label{res:i1-descent}
A relatively numerically trivial Cartier \(M\) becomes locally principal over \(Z\) after multiplication.
\end{lemma}
\begin{proof}
Lower \(S\) slightly to obtain a klt pair with relatively anti-ample adjoint. By \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=2}{LB, Theorem 1.1} a generated multiple contracts every connected fibre, since any image curve lifts by a multisection. The reduced graph image is finite birational over normal \(Z\), hence the line descends. Shrink the affine base now to trivialize the two descents in \hyperref[BG-chap-trace-signed-mixed-grading-and-the-standard-boundary-on-the-candidate]{§I.1.9}, obtained by clearing the rational degree ratios of \(S_0,D_0\) to \(D\) on a contracted curve.
\end{proof}

Write \(Z=\operatorname{Spec}R\), \(P=I_{f(S)_{\rm red}}\), \(C=R/P\), \(F=\operatorname{Frac}C=k(S)\), \(T=\operatorname{Spec}\bar C\) its normalization, \(N=S^\nu\). Smallness identifies the generic floor DVRs, and \(N\to T\) is projective birational. For \(j\in\mathbb Z\) let \(U_j\subset F\) be the actual reductions of \(H^0(X,\lfloor jD\rfloor)\) at \(S\). They are finite \(C\)-modules, nonzero by localization at \(P\), with \(U_iU_j\subset U_{i+j}\). Powers clearing the Cartier grading give Cartier sections for either sign by \(\ell\lfloor jD\rfloor\le\ell jD\).

\begin{lemma}[Cartier on logarithmic forms and residues]\label{res:i1-cartier}
For \(q=p^e\) and a nonzero top form \(\xi\), put \(T_\xi(u)=\mathcal C^e(u\xi)/\xi\). In separating coordinates \(\mathcal C^e\) takes the \(q\)-th root of the coefficient of exponent \((q-1,\ldots,q-1)\) over \(q\)-th powers. In particular the operator is independent of the coordinates, is Frobenius-linear and commutes with residue along a smooth divisor for logarithmic top forms.
\end{lemma}
\begin{proof}
For \(q=p\) differentiating monomials shows every other monomial form is exact. The inverse Cartier rules \(u\mapsto u^p,\ du\mapsto[u^{p-1}du]\) extend multiplicatively in closed forms modulo exact forms by twisted Leibniz and additivity, the latter by differentiating \(((u+v)^p-u^p-v^p)/p\) before reduction. This gives coordinate independence. Iterate to obtain the formula and \(T_\xi(v^qu)=vT_\xi(u)\). Regular forms stay regular. In \(dt/t\) and lifted separating residue coordinates logarithmic forms stay logarithmic and Cartier commutes with residue.
\end{proof}

\begin{lemma}[Trace on the two actual gradings]\label{res:i1-trace}
For \(q=p^e\) the trace on \(F\) preserves actual reductions with the degree changes in \hyperref[formula:1]{(1)} for \(m\in\mathbb Z\) with \(r\mid m\), and in \hyperref[formula:2]{(2)} for arbitrary \(j,l\in\mathbb Z\).
\end{lemma}
\begin{proof}
By \hyperref[res:i1-cartier]{Lemma~\ref*{res:i1-cartier}} we have \[T_\eta(U_{q(m-1)+1})\subset U_m\qquad (m\in\mathbb Z,\ r\mid m).\tag{1}\label{formula:1}\] For an ambient representative the input form at any prime has order at least
\(q((1-m)(a+\epsilon)-mc)-\epsilon\), with \(a,\epsilon,c\) the coefficients of \(K_\omega,S,\Delta\), since \(\lfloor(q(m-1)+1)c\rfloor\le qmc\). Factor out this \(q\)-th power, apply regular or logarithmic Cartier and divide by \(\omega\). Normality and residue give \hyperref[formula:1]{(1)}. Likewise for actual reductions \(G_{j,l}\) of \(jS_0+lD_0\),
\[T_\eta(G_{qj,ql+1-q})\subset G_{j,l}\qquad (j,l\in\mathbb Z).\tag{2}\label{formula:2}\]
Here \(c=0\) and \(qjS_0\) pulls through at height one.
\end{proof}

\begin{lemma}[A rounding test over a DVR]\label{res:i1-dvr}
At a prime on a normal model of \(F\), write \(a,\psi,t\) for the coefficients of \(K_\eta,\Psi,L\) with \(\Psi,L\) signed rational, \(D'=K_\eta+\Psi\). Suppose
\(T_\eta(b\,\mathcal O(\lfloor qL+(1-q)D'\rfloor))\subset\mathcal O(\lfloor L\rfloor)\)
locally for \(q\gg0\), \(0\ne b\in F\) fixed. Then \(\{t\}\le\psi\).
\end{lemma}
\begin{proof}
Otherwise
\[
 v(b)+\lceil-qt+(q-1)(a+\psi)\rceil
       \le E=-q(\lfloor t\rfloor+1)+(q-1)(a+1)
\]
eventually. Write \(\eta=u z^a dz\wedge dy_2\wedge\cdots\wedge dy_n\) with \(z\) a uniformizer, \(u\) a unit and \(y_i\) lifted separating residue coordinates. Then the allowed input \(u^{-1}z^E\prod_{i=2}^n y_i^{q-1}\) gives order \(-\lfloor t\rfloor-1\).
\end{proof}

\begin{lemma}[Marked adjunction on the normalization]\label{res:i1-markings}
For a finite system of integral \(\mathbb Q\)-Cartier markings of order zero along \(S\), including \(D_0\), one nonzero local floor function \(b\) gives \(bM_E\subset I_E\subset M_E\) for all integral combinations \(E\), where \(I_E\) denotes actual reduction and \(M_E\) rounded restriction to the normalization. The bound \(\{E|_N\}\le\Theta_N^0\) holds without normality of \(S\) or the plt hypothesis. At a prime with pure coefficient below one, this coefficient is the largest marked fractional part. Under the plt hypotheses above, \(\Theta_N^0\) is standard, \((N,\Theta_N)\) is klt and \(-D_N\) is relatively ample.
\end{lemma}
\begin{proof}
Restrict Cartier multiples by generic reduction at \(S\), writing \(D_N^0=D_0|_N=K_\eta+\Theta_N^0,\ D_N=D|_N=K_\eta+\Theta_N\). In the plt case, on a marked resolution the crepant pullback \(K_\omega+S'+\Lambda\) of \(D\) restricts by smooth residue to \(K_\eta+\Lambda|_{S'}\), the pullback of \(D_N\) by local equations. The incident components cut distinct SNC components and \(\Lambda<1\), giving positive discrepancies. Likewise for \(D_N^0\).

Locally take all integral combinations \(E\) of \(D_0\) and finitely many integral rational Cartier degrees of order zero at \(S\). Work on an affine open of \(X\) trivializing their Cartier periods and restrict \(N\) accordingly. Let \(I_E\) be the actual reductions and \(M_E=H^0(N,\lfloor E|_N\rfloor)\). By powers \(I_E\subset M_E\). Both modules are finite of rank one over the floor ring by finite normalization and generic equality. They shift by identical principal factors, so one nonzero floor function \(b\) clears all residue classes. Passing \(qE\) through trace at each prime as in \hyperref[formula:2]{(2)} gives
\[
 bM_E\subset I_E,\qquad T_\eta(bM_{qE+(1-q)D_0})\subset I_E\subset M_E .
\]
The outer trace inclusion localizes on \(N\) by Frobenius-linearity. Thus \(\{E|_N\}\le\Theta_N^0\) by \hyperref[res:i1-dvr]{Lemma~\ref*{res:i1-dvr}}, including effectivity at \(E=0\), independently of plt or normality of \(S\). At a coefficient below one the marked fractional parts form a finite subgroup of \(\mathbb Q/\mathbb Z\) containing that coefficient modulo one. Hence the coefficient equals its maximum \(1-1/e'\), where \(e'\) is the group order, and every marked denominator divides \(e'\). Now \(\Delta|_N\ge0\) by a Cartier multiple, so \((N,\Theta_N)\) is klt and \(-D_N\) relatively ample by finite normalization.
\end{proof}

\subsection{The smallest marked candidate}\label{BG-chap-trace-the-smallest-marked-candidate}

For a primitive prime order \(v\) over \(T\) set \(a_v=A_{N,\Theta_N}(v)>0,\ k_v=\operatorname{ord}_v\eta\). Weight \(\lambda\) in degree \(m>0\) means \[v(u)+m(1+k_v)\ \ge\ m\lambda.\tag{3}\label{formula:3}\] Require \(\operatorname{div}_N u+mD_N\) to have effective pushforward to \(T\), as for actual sections in any positive Cartier grading. Being relatively anti-ample, it is effective. Indeed a sufficiently divisible negative multiple is generated by sections regular on \(T\) by normality and the pushforward test. Pullback gives \hyperref[formula:3]{(3)} with \(\lambda=a_v\) everywhere.

\begin{lemma}[Finiteness of the exceptional weight tests]\label{res:i1-selection}
Only finitely many exceptional orders over \(T\) admit a strict improvement of \(a_v\) of the form \hyperref[formula:4]{(4)} valid on the actual sections. The largest such weights are unchanged by further Veronese restriction.
\end{lemma}
\begin{proof}
For each order exceptional over \(T\) take the largest weight
\[\lambda=\frac{i}{r e'},\qquad 1\le i\le r,\quad e'\in\mathbb Z_{>0},\qquad a_v<\lambda\tag{4}\label{formula:4}\]
satisfied by all actual sections in positive Cartier degrees of the chosen grading, omitting the test if none works. There are finitely many choices since \(a_v>0\). Violations persist under powers, so further Veroneses preserve the selection.

Only finitely many orders can occur. Besides primes of \(N\) exceptional over \(T\), consider orders exceptional over \(N\). Resolve \((N,\Theta_N)\), marking all exceptional primes even at crepant coefficient zero. Give the marked components \(E_i\) weights \(a_i>0\) complementary to their crepant coefficients. At a centre of codimension \(c\ge2\) on precisely \(l\) components,
\(a_v\ge c-l+\sum_{i=1}^l a_i v(E_i)\)
by completing their equations to parameters and using the reduced SNC bound (a logarithmic volume form pulls back with at most a simple pole). Thus \(a_v\le1\) forces a stratum centre. Blowing it up adds a prime of weight the sum of incident weights and decreases the sum of incident orders by \((l-1)\min_i v(E_i)\) in the blowup chart. The initial sum is bounded by the reciprocal of the least weight, giving finite branching of bounded length.
\end{proof}

On a smooth projective birational \(W\to N\) displaying the selections of \hyperref[res:i1-selection]{Lemma~\ref*{res:i1-selection}} with SNC markings, change selected crepant coefficients to \(1-\lambda\) and negative ones to zero. The resulting \(\Gamma\) is SNC klt. In divisible degrees \(K_\eta+\Gamma\) imposes just the height-one and selected tests by the first paragraph. Thus, after passing to a common Veronese, these tests give the smallest algebra among those defined by the height-one conditions and admissible weights in \hyperref[formula:4]{(4)} valid for all actual sections.

\begin{proposition}[The smallest marked candidate]\label{res:i1-candidate}
Under \(\mathrm{FG}_n\), after passing to a sufficiently divisible grading the marked tests define a normal algebra \(Q\) containing the actual algebra \(B\). Its Proj \(V\) carries a klt pair \((V,\Theta)\) satisfying \hyperref[formula:5]{(5)}, with \(Q_j=H^0(V,jH)\) for \(H=h(K_\eta+\Theta)\). Outside the exceptional image, \(V=N\) and \(B_1\) generates \(H\).
\end{proposition}
\begin{proof}
Apply \(\mathrm{FG}_n\) to \(W/T\). Choose a sufficiently divisible \(h\) clearing \(r\), the Cartier grading on \(X\) and the grading on \(W\), with the latter Veronese generated in degree one. Put \[
 Q=\bigoplus_{j\ge0}H^0(W,jh(K_\eta+\Gamma))\,t^j,\qquad
 B_j=U_{hj}\subset Q_j,\qquad V=\operatorname{Proj}Q .
\] Here \(Q_0=\bar C,\ B_0=C\), and both fraction fields are \(F(t)\) by degree one. Intersect \(F[t]\) with the Gauss valuation rings of weights \(\operatorname{coeff}_E h(K_\eta+\Gamma)\) at the primes of \(W\) to recover \(Q\). Thus \(Q\) is normal and \(V\) normal projective birational over \(T\).

Including the DVRs of \(F[t]\), this family has finite character. The radical of a nonzero principal ideal is the intersection of the finitely many centres positive on its generator, since a common power clears their orders. Hence every height-one prime comes from a listed DVR. By Laurent localization at a degree-one generator nonvanishing at a prime of \(V\), its order comes from \(W\) since it is nontrivial on \(F\). The dominating DVR equals the normal height-one localization and the generator has Gauss value zero. Thus the tautological line is \(H=hD_V\) for the transform \(D_V=K_\eta+\Theta\) of \(K_\eta+\Gamma\), with \(\Theta\ge0\).

For a prime order \(v\) over \(V\) take \(\rho\in Q_1\) generating at its centre. Effectivity on \(W,N\) gives
\[
 A_{V,\Theta}(v)=1+k_v+v(\rho)/h\ \ge\ A_{W,\Gamma}(v)>0,\qquad
 A_{V,\Theta}(v)\ge a_v.\tag{5}\label{formula:5}
\]
Thus the candidate is klt. Testing at primes of \(W\) gives \(Q_j=H^0(V,jH)\) for every \(j\).

Make \(H\) very ample by increasing \(h\). Negativity puts every contracted curve in \(S\), hence every nontrivial fibre by connectedness. The exceptional image \(Z_0\subset\operatorname{Spec}C\) has dimension \(\le d-3=n-2\) by smallness. Elsewhere \(N=T\) locally and an ambient Cartier generator realizes \(a_v\) after clearing denominators away from the centre. No stronger test occurs there, so \(V=N\) and \(B_1\) generates \(H\) there.
\end{proof}

\subsection{Actual ideals and uniform coefficients}\label{BG-chap-trace-actual-ideals-and-uniform-coefficients}

Choose a rational section \(a_*\) of \(-hD\) of order zero at \(S\), possible after localization at \(P\) and clearing a denominator outside \(P\). Put \(\alpha=\bar a_*\), \(G_*=\operatorname{div}_Z a_*-f_*(hD)\ge0\) and \[
 J_j=H^0(Z,\mathcal O_Z(-jG_*)),\qquad
 K_j=(J_j+P)/P=\alpha^j B_j\subset C .
\] Smallness gives the equality by the prime tests. In this section \(K_j^{[q]}\) denotes the ideal generated by \(q\)-th powers. For a real valuation \(w\) of \(F\) nonnegative on \(C\), trivial on \(k^*\), let \(w(M)\) denote the minimum on a finite nonzero \(C\)-module in \(F\). Properness gives centres on \(V\) and \(N\), and generation gives \(w(Q_j)=j w(Q_1)\). Put \[
 b(w)=\inf_{j>0}w(B_j)/j,\qquad \delta(w)=b(w)-w(Q_1)\ge0 .
\] Subadditivity gives the same limit along all positive integers and hence along \(jq\) for fixed \(j\).

\begin{lemma}[A common denominator for Frobenius bases]\label{res:i1-basis}
For a finite type domain \(A\) over \(k\), choose étale coordinates \(x_i\in A\) near a fixed smooth prime. There is a nonzero \(d_A\in A\) outside this prime satisfying \[d_A A^{1/q}\ \subset\ \bigoplus_{0\le I_i<q} A x^{I/q}
 \quad\text{for every } q=p^e .\tag{6}\label{formula:6}\]
\end{lemma}
\begin{proof}
The monomials form a field basis and give a basis locally at the prime by étale coordinates and relative Frobenius, also checked on completed smooth closed-point local rings of the chart. Clear the degree-\(p\) denominators with \(s\) outside the prime, and take \(d_A=s^2\). Taking \(p\)-th roots of the inclusion for \(q\), multiplying by \(s^{1-2/p}\in A^{1/p}\), and using the first inclusion with another factor \(s\) proves induction. These assertions localize.
\end{proof}

\begin{corollary}[Uniform error in the orders of the actual ideals]\label{res:i1-bounds}
One \(0\ne d_*\in C\) gives both estimates in \hyperref[formula:7]{(7)} for every \(j>0\), every \(q=p^e\) and every \(w\) as above.
\end{corollary}
\begin{proof}
Apply \hyperref[res:i1-basis]{Lemma~\ref*{res:i1-basis}} to \(R\) at \(P\), smooth by normality and perfection of \(k\). Write \(d_*=\bar d_R\in C\setminus\{0\}\). For \(u\in J_{jq}\) all coefficients of \(d_R u^{1/q}\) are in \(J_j\) by dividing by a local frame of \(J_j\) at each height-one prime and intersecting. Taking powers and reducing gives \[d_*^q K_{jq}\subset K_j^{[q]}\subset K_{jq},\qquad
 0\le w(B_j)-j b(w)\le w(d_*).\tag{7}\label{formula:7}\] The second assertion follows by dividing the order comparison by \(q\) and taking the limit.
\end{proof}

\begin{lemma}[From normalized blowups to actual ideals]\label{res:i1-closure}
For the \(d_*\) of \hyperref[res:i1-bounds]{Corollary~\ref*{res:i1-bounds}} and the generic denominator \(d_C\) of \hyperref[res:i1-basis]{Lemma~\ref*{res:i1-basis}}, the prime tests of \(K_j\) on its normalized blowup imply \(d_*d_C^2 x\in K_j\) for the element \(x\in F\) tested. No normality of \(C\) is required.
\end{lemma}
\begin{proof}
If \(x\in F\) passes the prime tests of \(K_j\) on its normalized blowup, normality puts it in the extended invertible ideal. Its section algebra is finite over the Rees algebra by finite normalization and the projective section-module theorem. Hence \(x\) satisfies a monic equation of degree \(l\) with coefficients in \(K_j^i\) at \(x^{l-i}\), even for nonnormal \(C\).

Take \(d_C\) from \hyperref[formula:6]{(6)} at the generic point. Clearing denominators of \(1,\ldots,x^{l-1}\) and multiplying by a nonzero element of \(K_j^{l-1}\) gives \(0\ne c\in C\) with \(cx^m\in K_j^m\subset K_{jm}\) for all \(m\ge1\) by the equation. Thus \(c(d_*x)^{qq'}\in K_j^{[qq']}\) by \hyperref[formula:7]{(7)} for all \(p\)-powers \(q,q'\). Take \(q\)-th roots, multiply by \(d_C\) and compare \hyperref[formula:6]{(6)} coefficients. Each coefficient \(b_{q,i}\) of \(d_C c^{1/q}\) satisfies \(b_{q,i}(d_*x)^{q'}\in K_j^{[q']}\). Together these coefficients generate an ideal containing \(d_C^N\) for some \(N\). Otherwise at a common maximal ideal off \(d_C\), raising to \(q\) forces \(c\) into all powers of the localized maximal ideal, violating Krull intersection. For \(q'\ge N\) this gives \((d_C d_* x)^{q'}\in K_j^{[q']}\). Taking \(q'\)-th roots and applying \hyperref[formula:6]{(6)} at coefficient \(1\) yields \(d_*d_C^2 x\in K_j\).
\end{proof}

\begin{proposition}[A conductor criterion on the normalized blowups]\label{res:i1-test}
Use the primitive prime orders \(\mathcal E\) on all normalized blowups of \(K_j,\ j>0\), with centre in \(Z_0\). Then
\[y\in Q_j,\quad v(y)\ge j b(v)\quad(v\in\mathcal E)
 \quad\Longrightarrow\quad b_* y\in B_j,\qquad b_*=d_*^2d_C^2\ne0.\tag{8}\label{formula:8}\] If a positive defect occurs, there are \(x\in Q_1\) and \(v\in\mathcal E\) with \(b(v)>v(x)\).
\end{proposition}
\begin{proof}
Indeed \(d_*\alpha^j y\) passes the blowup tests by \hyperref[formula:7]{(7)} and generation by \(B_1\) off \(Z_0\). Apply \hyperref[res:i1-closure]{Lemma~\ref*{res:i1-closure}}. Thus zero divisorial defects give the conductor. Conversely, at any positive defect choose \(x\in Q_1\) generating there. Then \(b(v)>v(x)\) for some \(v\in\mathcal E\), since \(b_*x^j\in B_j\) for all \(j>0\) would contradict that defect by division by \(j\).
\end{proof}

\subsection{A simplex on a complete flag}\label{BG-chap-trace-a-simplex-on-a-complete-flag}

Fix a primitive prime order \(v\) over the affine floor base. Take a smooth model displaying it and a smooth flag beginning with its divisor \(E\), ending at a closed point, with local separating coordinates \(t_1,\ldots,t_n\). Write \(\nu\) for the associated lexicographic exponent valuation, \(v=\nu_1\), \(\theta=\bigwedge_i d\log t_i\), \(g=\eta/\theta\). Thus \(v(g)=1+k_v\). Put \[
 \Sigma=\{(m,\nu(ug^m)):m\in\mathbb Z,\ 0\ne u\in U_m\},
 \quad \mathcal D=\operatorname{cone}(\Sigma),\quad e_0=(1,0,\ldots,0).
\] This semigroup spans the full lattice as a group, since \(U_0=C\), the coordinates belong to \(F=\operatorname{Frac}C\), and degree one occurs. Its cone is full dimensional. The first order on degree \(m\) is at least \(m a_v\), by taking the \(h\)-th power and pulling the effective marked Cartier section on \(N\) to the order. This holds for both signs.

\begin{lemma}[Interior lattice points on a complete flag]\label{res:i1-interior}
For \((m-1,u')\in\operatorname{int}\mathcal D\cap\mathbb Z^{n+1}\) with \(r\mid m\),
\[(m,u')\in\Sigma.\tag{9}\label{formula:9}\]
\end{lemma}
\begin{proof}
Express vertices of a surrounding simplex by elements of \(\Sigma\) and adjoin lattice generators. The resulting finitely generated semigroup contains a translate of every lattice point of its cone by one fixed vector. Indeed subtract integer parts of generator coefficients and write the finitely many lattice remainders as differences of semigroup elements. Translate by the sum of subtrahends. Thus \(q(m-1,u')+e_0\) occurs for \(q\gg0\). In iterated Laurent series (\(t_1\) outermost), exponents in \([0,q-1]^n\) give a basis over \(q\)-th powers. Logarithmic Cartier keeps the terms of exponent divisible by \(q\), dividing exponents by \(q\) and taking coefficient roots. The leading \(qu'\) survives and \(g^{q(m-1)}\) pulls through, giving \hyperref[formula:9]{(9)} by \hyperref[formula:1]{(1)} of \hyperref[res:i1-trace]{Lemma~\ref*{res:i1-trace}}.
\end{proof}

\begin{lemma}[The simplex estimate for leading coefficients]\label{res:i1-simplex}
For \(m>0\) divisible by \(r\) set \(c_m=\min_{0\ne u\in U_m}v(ug^m)\). If the ratios of leading coefficients at this minimum have transcendence degree \(n-1\) over \(k\), then
\[
 d c_m-c_{dm}\ \ge\ \lceil c_m/m\rceil-1,\qquad d=n+1.\tag{10}\label{formula:10}
\]
\end{lemma}
\begin{proof}
Choose \(n-1\) independent ratios \(z_i\) with common denominator. On a smooth open of \(E\), after removing orders along \(E\), keep the denominator, volume frame and some element of \(C\) of positive order invertible. Such an element exists as \(F=\operatorname{Frac}C\).

At each successive general level \(z_i=\lambda_i\) take a reduced component dominating the remaining coordinates, possible since the preceding image contains a dense open. Shrink to smooth opens where its equation divides \(z_i-\lambda_i\) with full multiplicity \(a_i\ge1\) and unit residual factor. Lift these equations to parameters at a final closed point. Subtracting \(\lambda_i\) times the denominator from the numerator adds \(a_i e_i\) to the common transverse vector \((m,\ldots,m)\) from the logarithmic frame. Earlier orders vanish by dominance, later ones by the unit condition, including for inseparable levels.

Scale this simplex by \(d-1/m\) to degree \(dm-1\), first order \((d-1/m)c_m\). The transverse vector \((dm,\ldots,dm)\) is strictly interior since \(\sum_i1/a_i\le n-1<d-1/m\). Add a positive multiple of the chosen degree-zero vector, purely first-order, to reach \(\lfloor(d-1/m)c_m\rfloor+1\). Together with variation of degree this gives full interior, so \hyperref[res:i1-interior]{Lemma~\ref*{res:i1-interior}} at \(dm\) yields \hyperref[formula:10]{(10)}.
\end{proof}

\begin{corollary}[Discrepancies of the approximating orders]\label{res:i1-scaled}
For \(v\in\mathcal E\) and \(0\ne a\in C\) divisible by \(d_*\) and vanishing on \(Z_0\), the scaled order \(w=v/v(a)\) satisfies \(A_{N,\Theta_N}(w)\le d+1\).
\end{corollary}
\begin{proof}
For \(v\in\mathcal E\) from \(K_j\) take \(m=hj\). To apply \hyperref[res:i1-simplex]{Lemma~\ref*{res:i1-simplex}}, observe that its prime maps finitely onto an \((n-1)\)-dimensional locus in a least-order blowup chart. The leading ratios recover its nonzero generator ratios and affine coordinates from \(C\), using also products of the denominator with those coordinates. The factor \(\alpha^j\) cancels.

For the scaled orders \(w=v/v(a)\) from \(\mathcal E\), \hyperref[formula:7]{(7)} and \hyperref[formula:10]{(10)} give \[
 a_v-1\ \le\ \lceil c_{hj}/(hj)\rceil-1
 \ \le\ d c_{hj}-c_{dhj}
 \ \le\ d\,\big(v(B_j)-j b(v)\big)\ \le\ d v(d_*).
\] In particular \(A_{N,\Theta_N}(w)\le d+1\). Only this bound on the approximating prime orders is used.
\end{proof}

\subsection{Compactness and the local strict test}\label{BG-chap-trace-compactness-and-the-local-strict-test}

Fix once and for all a nonzero \(a\in C\) divisible by \(d_*\) and vanishing on \(Z_0\), as in \hyperref[res:i1-scaled]{Corollary~\ref*{res:i1-scaled}}. All scaled orders below use this same \(a\).
\begin{lemma}[Compactness and attainment of positive defect]\label{res:i1-compact}
Fix \(x\) witnessing positive defect as in \hyperref[BG-chap-trace-actual-ideals-and-uniform-coefficients]{§I.1.5}. The pointwise closure \(\mathcal W\) on \(F^*\) of the scaled primes of \hyperref[BG-chap-trace-a-simplex-on-a-complete-flag]{§I.1.6} is compact, \(b\) and \(\delta\) are continuous there, and \(M=\max_{\mathcal W}(b(w)-w(x))>0\).
\end{lemma}
\begin{proof}
By \hyperref[res:i1-scaled]{Corollary~\ref*{res:i1-scaled}} the discrepancy bound holds for the approximating orders. For \(0\ne u\in C\) resolve its divisor with the crepant pair on \(N\), with coefficients \(\le1-\gamma\), \(0<\gamma\le1\). The reduced SNC inequality gives \(A_{\rm smooth}(w)\le A_{N,\Theta_N}(w)/\gamma\) on these primes, bounding incident orders and hence \(w(u)\). Quotients give bounds on \(F^*\). In the product of the resulting compact intervals the valuation laws, nonnegativity on \(C\), triviality on \(k^*\) and \(w(a)=1\) are closed. Finite module orders are continuous minima, so \hyperref[formula:7]{(7)} gives uniform convergence \(0\le w(B_j)/j-b(w)\le1/j\) on \(\mathcal W\). This gives continuity, and \hyperref[res:i1-test]{Proposition~\ref*{res:i1-test}} supplies an order with positive difference.
\end{proof}

A frame \(\theta\) here is a logarithmic volume form of any separating transcendence basis. Set \[
 g=\eta/\theta,\quad U_j^\theta=g^j U_j,\qquad
 \alpha_\theta(w)=b(w)/h+w(g).
\] For \(0\ne u\in U_j^\theta,\ j>0\), taking \(h\)-th powers gives \(w(u)\ge j\alpha_\theta(w)\). Moreover \[F_0^q\in U_{qm+1}^\theta,\quad r\mid(m+1)\quad\Longrightarrow\quad
 F_0\in U_{m+1}^\theta\tag{11}\label{formula:11}\] by \hyperref[formula:1]{(1)} and \(T_\theta(1)=1\).

For finitely many frames enlarge any finite list of nonzero tests in \(C\) to \(f_1,\ldots,f_s\) including \(a\), numerators and denominators of \(x\) and each \(g\), and the following \(c_\theta\). Choose \(0\ne u_i\in U_i\) for \(0\le i<h\). Write \(H_\theta=H-h\operatorname{div}_V g\). Take \(0\ne c_\theta\in C\) vanishing along the supports of \(H_\theta,\operatorname{div}g,\operatorname{div} b_*,\operatorname{div}u_i\) for all \(i\), possible since each prime has proper closed image on the affine base.

For small positive \(\mathbf p=(p_i)\) let
\(t=\max_{\mathcal W}(b(w)-w(x)-\sum_i p_i w(f_i))>M/2\).
Use independent coordinates \(P=(P_x,P_a,P_1,\ldots,P_s)\) even for repeated functions. For \(P^0=(1,t,\mathbf p),\ x_\theta=xg^h\), put
\[
 R_w(P)=P_x w(x_\theta)+P_aw(a)+\sum_iP_iw(f_i).
\]
Then \(R_w(P^0)\ge h\alpha_\theta(w)\), with equality exactly at maximizers.

\begin{lemma}[The local strict test]\label{res:i1-strict}
In the positive dilations of a sufficiently small open neighbourhood of \((P^0,h)\), each integral \((P,m)\) with \(r\mid(m+1)\) and \[
 R_w(P)>m\alpha_\theta(w)\qquad(w\in\mathcal W)
\] satisfies \(F_0=x_\theta^{P_x}a^{P_a}\prod_i f_i^{P_i}\in U_{m+1}^\theta\).
\end{lemma}
\begin{proof}
Write \(qm+1=h l+i,\ 0\le i<h\) and consider \[
 y=F_0^q g^{-(qm+1)}/(b_*u_i).
\] For the fixed integral point and all sufficiently large \(q\), \(y\in Q_l\). In fact \[
 \operatorname{div} y+lH
 =q\big(\operatorname{div}F_0+(m/h)H_\theta\big)
  -\operatorname{div}(g b_*u_i)+((1-i)/h)H .
\] At \((P^0,h)\) the first parenthesis, interpreted linearly, is effective since the \(x_\theta,H_\theta\) contribution is \(\operatorname{div}x+H\). It is strictly positive on every fixed correction support and on \(\operatorname{Supp}H_\theta\) by the inclusion of \(c_\theta\). This persists nearby and under positive dilation. Outside these supports no factor has a pole, and all exponents remain positive. Also \[
 w(y)-l b(w)=q\big(R_w(P)-m\alpha_\theta(w)\big)
             -w(g b_*u_i)-((1-i)/h)b(w).
\] The first parenthesis has positive minimum by compactness and the corrections are uniformly bounded over \(\mathcal W\) and all remainders. By \hyperref[res:i1-test]{Proposition~\ref*{res:i1-test}}, \(b_*y\in B_l\), so multiplication by \(u_i\) gives precisely \(F_0^q\in U_{qm+1}^\theta\). Apply \hyperref[formula:11]{(11)}.
\end{proof}

\subsection{Arithmetic, divisoriality and zero defect}\label{BG-chap-trace-arithmetic-divisoriality-and-zero-defect}

\begin{lemma}[One valuation and the arithmetic of all frames]\label{res:i1-arithmetic}
Under the positive-defect hypothesis of \hyperref[res:i1-compact]{Lemma~\ref*{res:i1-compact}}, there exists \(w_*\in\mathcal W\) with \(b(w_*)-w_*(x)\ge M/2\) and for every frame \(\theta\)
\[\alpha_\theta(w_*)>0\quad\Longrightarrow\quad
 \exists\, i_\theta\in\{1,\ldots,r\}\quad\forall\,u\in C\setminus\{0\},\qquad
 \frac{w_*(u)}{\alpha_\theta(w_*)}\in (r/i_\theta)\mathbb Z.\tag{12}\label{formula:12}\]
\end{lemma}
\begin{proof}
For finite lists enlarged as in \hyperref[BG-chap-trace-compactness-and-the-local-strict-test]{§I.1.7} choose \(\mathbf p\) where the convex Lipschitz maximum \(t(\mathbf p)\) has all partial derivatives, by one-variable convexity and Fubini. All maximizers have the same slopes by one-sided comparison, hence agree on the list, \(a,x,g\) and \(b\). Fix one, \(w_0\).

For a listed frame with \(0<\epsilon<\alpha_\theta(w_0)\), put
\(L(P)=\min_{\mathcal W,\ \alpha_\theta(w)\ge\epsilon} R_w(P)/\alpha_\theta(w)\).
It is positively homogeneous Lipschitz with value \(h\) at \(P^0\), minimized there precisely by the maximizers. Compactness forces nearby minimizing slopes to tend to their common slope, giving differentiability there. On \(\alpha_\theta\le\epsilon\) the slack at \((P^0,h)\) is uniformly positive. Thus \hyperref[res:i1-strict]{Lemma~\ref*{res:i1-strict}} applies near this point for \(m<L(P)\), also after simultaneous positive dilation.

For fixed \(u'\in\mathbb Z^{s+2}\) put \(P_j=\lfloor jP^0\rfloor+u'\). For all large integers \(j\), \(L(P_j)\bmod r\) misses \((r-1,r)\). Otherwise \(m=\lfloor L(P_j)\rfloor\) has \(r\mid m+1,\ m/j\to h\). The test gives membership in \(U_{m+1}^\theta\), forcing \(L(P_j)\ge m+1\).

Pass to a limit \(\tau\) of \(L(\lfloor jP^0\rfloor)\bmod r\). Homogeneity and differentiability give
\(L(P_j)-L(\lfloor jP^0\rfloor)\to\nabla L(P^0)\cdot u'\)
by \(O(1/j)\) rescaled perturbations. Thus the coset \(\tau+\nabla L(P^0)\cdot\mathbb Z^{s+2}\) misses an open arc of length one modulo \(r\). Infinite subgroups are dense by small steps, so the order \(i_\theta\le r\) by spacing. In particular \(w_0(f_i)/\alpha_\theta(w_0)\in(r/i_\theta)\mathbb Z\). The integer \(j\) varied independently of Frobenius.

These finite implications are closed by continuity on \(\alpha_\theta>0\) and finiteness of the possible orders. Compactness gives \(w_*\) with the required defect and, by finite intersection among orders, one \(i_\theta\) per frame.
\end{proof}

\begin{lemma}[Divisoriality of the selected valuation]\label{res:i1-divisorial}
The valuation \(w_*\) of \hyperref[res:i1-arithmetic]{Lemma~\ref*{res:i1-arithmetic}} is \(\beta v\) for some \(\beta>0\) and primitive prime order \(v\) with centre over \(Z_0\).
\end{lemma}
\begin{proof}
Since \(x\in Q_1\), \(\delta(w_*)\ge M/2\), putting the centre over \(Z_0\) by generation elsewhere. On an SNC resolution of \((V,\Theta)\) choose coordinates adapted to the crepant boundary at a closed specialization of the centre where some \(\rho\in Q_1\) generates \(H\). In their logarithmic frame,
\[
 \rho g^h=\text{unit}\cdot\prod_{i=1}^n t_i^{h A_{V,\Theta}((t_i=0))}
\]
by pullback and the simple coordinate poles. Klt gives positive exponents, so \(\alpha_\theta(w_*)=(w_*(\rho g^h)+\delta(w_*))/h>0\). Taking quotients in \hyperref[formula:12]{(12)} gives \(w_*(F^*)=\beta\mathbb Z\) for some \(\beta>0\).

On a fixed smooth marked resolution \(Y_0\to N\), \hyperref[BG-chap-trace-compactness-and-the-local-strict-test]{§I.1.7} bounds \(A_{Y_0}\le B_0\) on the scaled primes. For every smooth projective birational \(Y'\to Y_0\), positivity of \(A_{Y'}\) gives \(w(K_{Y'/Y_0})\le B_0\) there and hence at \(w_*\). Indeed Cartier divisors are differences of generated ones by ample twisting over the affine base, with orders continuous by finite generation of the systems.

While the centre has codimension at least two, principalize its reduced closure on a smooth refinement. The new centre lies on an exceptional component where the effective relative canonical divisor is positive by the smooth parameter bound. This costs at least \(\beta\) each time. Additivity and \(B_0\) force codimension one, hence \(w_*=\beta v\) for the primitive order \(v\).
\end{proof}

\begin{proposition}[Vanishing of divisorial defects]\label{res:i1-nodefect}
For the candidate of \hyperref[res:i1-candidate]{Proposition~\ref*{res:i1-candidate}} all divisorial defects vanish. The same nonzero \(b_*\) of \hyperref[res:i1-test]{Proposition~\ref*{res:i1-test}} sends \(Q_j\) into \(B_j\) in every positive degree.
\end{proposition}
\begin{proof}
If a positive defect existed, take \(w_*=\beta v\) as in \hyperref[res:i1-divisorial]{Lemma~\ref*{res:i1-divisorial}}. Use a new logarithmic frame with a uniformizer for \(v\) and separating residue coordinates lifted to units. Then \[
 \alpha_\theta(w_*)=\beta\lambda_v,\qquad
 \lambda_v=b(v)/h+1+k_v=A_{V,\Theta}(v)+\delta(v)/h>a_v
\] by \hyperref[formula:5]{(5)}. By \hyperref[formula:12]{(12)} applied to quotients of elements of \(C\), including the uniformizer, \(1/\lambda_v\in(r/i_\theta)\mathbb Z\). Hence \(\lambda_v\) is of form \hyperref[formula:4]{(4)}. Its centre is exceptional over \(T\) since \(\dim Z_0\le n-2\) and the normalization is finite. Every element of \(B_j\) satisfies this very test by the infimum defining \(b(v)\). Powers show it held in the initial grading. The simultaneous selection in \hyperref[res:i1-selection]{Lemma~\ref*{res:i1-selection}} therefore forces it on \(Q\), contradicting \(v(Q_1)<b(v)\). By \hyperref[res:i1-test]{Proposition~\ref*{res:i1-test}} this proves \[\boxed{\ \delta(v)=0\ \text{for every divisorial }v,\qquad
          b_* Q_j\subset B_j\quad\text{for all }j>0.\ }\tag{13}\label{formula:13}\]
\end{proof}

\subsection{Signed mixed grading and the standard boundary on the candidate}\label{BG-chap-trace-signed-mixed-grading-and-the-standard-boundary-on-the-candidate}

By \hyperref[res:i1-descent]{Lemma~\ref*{res:i1-descent}} for the rational ray ratios take integers \(s,h,b>0\) and \(c\) with
\[
 sS_0=hD+\operatorname{div}a_1,\qquad bD_0=chD+\operatorname{div}a_0 .
\]
The functions have order zero at \(S\). Increase \(h\) by a multiple for the first equality before fixing the second. The tests and \hyperref[formula:13]{(13)} persist by powers. Define rational Cartier
\[
 P_0=(H+\operatorname{div}\bar a_1)/s,\qquad
 D_V^0=(cH+\operatorname{div}\bar a_0)/b=K_\eta+\Theta_0 .
\]
Then \(sP_0\sim H\) is Cartier. For \(\Delta=0\) use \(b=h,c=1,a_0=1\). Otherwise ray negativity of \(\Delta\) gives \(b-ch>0\). Since \(hb\Delta=(b-ch)hD-h\operatorname{div}a_0\), the section \(a_0^{-h}\) reduces into \(Q_{b-ch}\), giving \(hb(D_V-D_V^0)\ge0\).

\begin{lemma}[A uniform conductor in the mixed grading]\label{res:i1-mixed}
Use the \(G_{j,l}\) of \hyperref[formula:2]{(2)} and put \[
 Q_{j,l}=H^0(V,\lfloor jP_0+lD_V^0\rfloor),\qquad
 \chi(j,l)=j/s+cl/b.
\] For \(\chi\ge0\), \(G_{j,l}\subset Q_{j,l}\) by taking powers clearing \(s,b\), applying the principal shifts and dividing the prime inequalities. At zero use \(C\subset\bar C\). One \(0\ne b'\in C\) gives
\[b' Q_{j,l}\subset G_{j,l}\qquad(\chi(j,l)\ \text{sufficiently large}).\tag{14}\label{formula:14}\]
\end{lemma}
\begin{proof}
Indeed write \(j=s u+j_0,\ l=b v+l_0\) with Euclidean remainders. Multiplication by \(a_1^u a_0^v\) and its residue shifts both systems to the remainders plus degree \(u+cv\) of \(hD,H\), positive for large \(\chi\) even if \(c<0\). For each remainder choose \(0\ne w\in G_{j_0,l_0}\). Take \(0\ne d'\in C\) vanishing sufficiently along finitely many primes that \(\operatorname{div}_V(d'/w)\ge\lfloor j_0P_0+l_0D_V^0\rfloor\) for all choices. Multiplying shifted sections by \(d'/w\) puts them in \(Q_{u+cv}\). Apply \hyperref[res:i1-nodefect]{Proposition~\ref*{res:i1-nodefect}}, multiply by \(w\) and undo the shifts, giving \(b'=b_*d'\).
\end{proof}

\begin{proposition}[The standard boundary in all signed degrees]\label{res:i1-standard}
For all \(j,l\in\mathbb Z\) the fractional part of \(jP_0+lD_V^0\) is bounded by \(\Theta_0\). The boundary \(\Theta_0\le\Theta\) is standard and \((V,\Theta_0)\) is klt.
\end{proposition}
\begin{proof}
Apply \hyperref[res:i1-dvr]{Lemma~\ref*{res:i1-dvr}} to \(L=jP_0+lD_V^0,\ D'=D_V^0\) with multiplier \(b'\). For fixed \(q\), twist the coherent Frobenius pushforward by \(ksP_0\) for \(k\gg0\) to generate it over the affine base. By projection formula the global inputs \(b' Q_{q(j+ks),\,ql+1-q}\) are actual by \hyperref[res:i1-mixed]{Lemma~\ref*{res:i1-mixed}}, and \hyperref[formula:2]{(2)} puts their images in \(G_{j+ks,l}\subset Q_{j+ks,l}\), since both \(\chi\)-degrees grow with \(k\) regardless of \(c\). Dividing by a local Cartier frame gives the required trace inclusion. Thus
\[\boxed{\ \{jP_0+lD_V^0\}\le\Theta_0\quad(j,l\in\mathbb Z),\qquad
           0\le\Theta_0\le\Theta<1.\ }\tag{15}\label{formula:15}\]
Use \(j=l=0\) and \(D_V-D_V^0\ge0\) for the bounds. By the finite subgroup argument of \hyperref[res:i1-markings]{Lemma~\ref*{res:i1-markings}} the coefficients of \(\Theta_0\) are standard, \(1-1/e'\). The pair \((V,\Theta_0)\) is klt by removal of an effective rational Cartier difference. Thus
\(\mathcal L_j=\mathcal O_V(\lfloor jP_0\rfloor)\) are rank-one reflexive with \(\mathcal L_{j+s}=\mathcal L_j(sP_0)\) and \(\{jP_0\}\le\Theta_0\).
\end{proof}

\subsection{Simultaneous homogeneous conductors and the remaining step}\label{BG-chap-trace-simultaneous-homogeneous-conductors-and-the-remaining-step}

\begin{lemma}[Surjectivity of trace in codimension at most two]\label{res:i1-localtrace}
Assume \(p>5\). At each point of codimension at most two on \(V\),
\[T_\eta:F_*^e\big(b'\mathcal O_V(\lfloor(1-q)D_V^0\rfloor)\big)\longrightarrow\mathcal O_V\tag{16}\label{formula:16}\]
is onto for some \(q=p^e\).
\end{lemma}
\begin{proof}
Regularity follows from \(\Theta_0\ge0\) and the DVR rule, which gives a unit in codimension one for \(q\gg0\) since \(\Theta_0<1\). The generic case is immediate.

In codimension two apply Bhatt--Ma--Patakfalvi--Schwede--Tucker--Waldron--Witaszek, \href{https://arxiv.org/pdf/2012.15801v3}{\emph{Globally \(+\)-regular varieties and the minimal model program for threefolds in mixed characteristic}}, v3, 5 December 2022, Definition 6.1, Setting 7.1 and Theorem 7.14, pp.~62, 72, 80. The excellent normal local domain has dimension two, a dualizing complex and equal characteristic \(p>5\), with no residue perfection required. The identity is projective birational with relatively nef negative adjoint, and \hyperref[formula:15]{(15)} gives standard klt boundary. Thus global \(+\)-regularity holds after adding \(\epsilon\operatorname{div}b'\) for small rational \(\epsilon>0\). Apply it to finite absolute Frobenius. For large \(q\) the splitting restricts to the twist
\[
 E_q=\lceil(q-1)\Theta_0\rceil+\operatorname{div}b'
 \ \le\ \lfloor q(\Theta_0+\epsilon\operatorname{div}b')\rfloor ,
\]
since \(\lfloor q(1-1/e')\rfloor=\lceil(q-1)(1-1/e')\rceil\).

Every \(F\)-linear map \(F_*^e F\to F\) is uniquely \(T_\eta(c_0\,\cdot)\) by the monomial pairing. At each DVR regularity on \(F_*^e\mathcal O(E_q)\) means
\(\operatorname{ord}c_0+(1-q)\operatorname{ord}\eta\ge\operatorname{coeff}E_q\).
Indeed after factoring the canonical frame to power \(q\), regular forms suffice. If the bound fails the allowed forms include one of order \(-1\) with residue coefficient the product of separating coordinates to power \(q-1\), giving an output pole. Intersecting by normality gives exactly the source of \hyperref[formula:16]{(16)} for \(c_0\). The splitting has \(T_\eta(c_0)=1\).
\end{proof}

\begin{proposition}[Simultaneous homogeneous conductors]\label{res:i1-conductors}
If \(p>5\), there is a finite collection of \(0\ne u_i\in G_{k_i s,0}\), \(k_i>0\), such that \(u_iQ_{j,0}\subset G_{k_i s+j,0}\) for every \(i\) and \(j\ge0\), and the nonvanishing loci of the \(u_i\) cover all points of \(V\) of codimension at most two.
\end{proposition}
\begin{proof}
At a point of surjectivity in \hyperref[res:i1-localtrace]{Lemma~\ref*{res:i1-localtrace}}, twist by \(ksP_0\) for \(k\gg0\) to generate the source. Some global input \(\gamma\in b'Q_{qks,1-q}\) has trace \(u=T_\eta(\gamma)\) generating the twisted line there. For all \(j\ge0,\ w\in Q_{j,0}\) simultaneously,
\[w^q\gamma\in b'Q_{q(ks+j),1-q}\subset G_{q(ks+j),1-q},\qquad
   wu=T_\eta(w^q\gamma)\in G_{ks+j,0}.\tag{17}\label{formula:17}\]
Indeed round-down is superadditive and the degree \(qk+qj/s+c(1-q)/b\) in \hyperref[formula:14]{(14)} is smallest at \(j=0\). Thus \(u\in G_{ks,0}\) and finitely many \(D_+(u)\) cover their union by Noetherianity, missing only \(Y\) of codimension at least three.
\end{proof}
\begin{proof}[Proof of {\hyperref[res:i1-restriction]{Proposition~\ref*{res:i1-restriction}}}]\phantomsection\label{prf:i1-restriction}
The marked algebra is constructed in \hyperref[res:i1-candidate]{Proposition~\ref*{res:i1-candidate}}. The single multiplier follows from \hyperref[res:i1-nodefect]{Proposition~\ref*{res:i1-nodefect}}, the signed bounds from \hyperref[res:i1-standard]{Proposition~\ref*{res:i1-standard}} and, for \(p>5\), the last assertion from \hyperref[res:i1-conductors]{Proposition~\ref*{res:i1-conductors}}. We return to the flip at the end of \hyperref[BG-chap-depth-filling-a-high-codimension-locus-on-the-candidate]{§I.1.16}, after the depth and filling lemmas.
\end{proof}

\topic{11--16}{Depth and exact restriction}
\subsection{Scope and induction order}\label{BG-chap-depth-scope-and-induction-order}\label{BG-chap-depth}

Over \(k=\bar k\) of characteristic \(p>5\) assume marked projective resolution and principalization. Use quasi-projective varieties and rational divisors unless specified.

For klt \((V^m,\Theta)\), \({\rm CM}_m\) asserts maximal Cohen--Macaulayness of \(\mathcal O_V(L)\) for integral Weil \(L\) with \(L+\delta\) rational Cartier for some \(0\le\delta\le\Theta\). The individual \(L,\delta,K_V\) need no such property. Write \({\rm KV}_m\) for D on projective rationally factorial \(m\)-folds of Fano type with any rational klt test boundary. Let \({\rm M}_m\) supply projective rationally factorial small modifications of klt pairs, rationally factorial extraction of just one exceptional prime of log discrepancy in \((0,1)\) and a terminating klt program with nef endpoint for the big adjoint over a birational base in \hyperref[BG-chap-depth-a-single-plt-divisor-on-a-small-modification]{§I.1.14}.

\begin{proposition}[Depth by induction on the dimension]\label{res:i1-depth}
Under the standing resolution and characteristic hypotheses, for \(m\ge3\) we have
\[{\rm CM}_{m-1}+{\rm M}_{m-1}+{\rm M}_m+{\rm KV}_{m-1}
 \quad\Longrightarrow\quad {\rm CM}_m.\tag{D1}\label{formula:D1}\]\prooflater{i1-depth}
\end{proposition}
Use reflexivity and normality in dimensions at most two. The proof of \hyperref[res:i1-depth]{Proposition~\ref*{res:i1-depth}} concludes in \hyperref[BG-chap-depth-two-adjoint-comparisons-and-duality]{§I.1.15}. This precedes relative vanishing in dimension \(m\). For the negative-floor flip \hyperref[BG-chap-depth-filling-a-high-codimension-locus-on-the-candidate]{§I.1.16} needs depth three on the \((d-1)\)-dimensional candidate along the omission, hence only \({\rm M}_{\le d-1}\) and \({\rm KV}_{\le d-2}\) beyond the inputs of \hyperref[BG-chap-trace]{Actual restrictions}. The \hyperref[rev:route]{assembly} maximizes their characteristic bounds independently of coefficients, field and indices.

\subsection{Two local cohomology facts}\label{BG-chap-depth-two-local-cohomology-facts}

\begin{lemma}[Finite length on the punctured spectrum]\label{res:i1-puncture}
For \(R\) a normal local domain essentially of finite type over \(k\) of dimension \(c\ge3\) and \(M\) finite reflexive, \(H^1(\operatorname{Spec}R\setminus\{\mathfrak m\},\widetilde M)=H^2_{\mathfrak m}(M)\) has finite length.
\end{lemma}
\begin{proof}
At height \(e<c\) depth plus closure dimension is at least \(\min(2,e)+c-e>2\). Excellence gives universal catenarity and regular formal fibres, so \href{https://stacks.math.columbia.edu/tag/0BJX}{Stacks Project, Lemma 51.12.1} gives finiteness, with closed-point support, also after localization at nonclosed points.
\end{proof}

\begin{lemma}[Removal of a closed set in depth three]\label{res:i1-removal}
On Noetherian \(V\), depth at least three for coherent \(\mathcal L\) along closed \(Y\) gives unchanged \(H^0,H^1\) upon removing \(Y\).
\end{lemma}
\begin{proof}
Local cohomology sheaves vanish through degree two, hence so do the groups by the spectral sequence.
\end{proof}

\subsection{Exact plt restriction, including nonclosed centres}\label{BG-chap-depth-exact-plt-restriction-including-nonclosed-centres}

\begin{proposition}[Exact plt restriction and depth along the floor (FI)]\label{res:i1-fi}
Let \(U\) be \(\mathbb Q\)-factorial of dimension \(m\), \((U,S)\) plt with \(S\) prime, and \(T=S^\nu\). For a Weil degree \(J\) choose a rational frame of order zero at \(S\), and denote the marked rational restriction by \(P_J\) on \(T\). Use a top form \(\omega\) with order \(-1\) there, \(\eta=\operatorname{Res}_S\omega\), \(D_0=K_\omega+S\) and \(D_T=D_0|_T=K_\eta+\Delta_0\). A change of frame changes the restriction by the corresponding integral principal divisor.

Under \({\rm CM}_{m-1}\), \(S\) is normal and for every integral Weil degree \(J\) one has \[0\longrightarrow\mathcal O_U(J-S)\longrightarrow\mathcal O_U(J)
 \longrightarrow i_*\mathcal O_S(G_J)\longrightarrow0,\quad
 P_J=G_J+\epsilon_J,\qquad
 G_J=\lfloor P_J\rfloor,\quad 0\le\epsilon_J\le\Delta_0.\tag{D2}\label{formula:D2}\] Here \(i\) denotes the inclusion. All Weil sheaves on \(U\) are maximal Cohen--Macaulay along \(S\).
\end{proposition}
\begin{proof}

Apply \hyperref[res:i1-markings]{Lemma~\ref*{res:i1-markings}} in \hyperref[BG-chap-trace-markings-trace-and-adjunction]{§I.1.3} on affine charts trivializing Cartier periods for \(D_0,J,S-\operatorname{div}t\), with \(t\) a uniformizer at \(S\). For all integral combinations \(E\), write \(B_E\) for actual reductions and \(Q_E=H^0(T,\mathcal O_T(\lfloor P_E\rfloor))\). The kernel is \(\mathcal O_U(E-S)\) by prime tests. The calculation there gives \(\{P_E\}\le\Delta_0\) even without plt, and one nonzero floor function \(b\) with
\[
 bQ_E\subset B_E\subset Q_E,\qquad T_\eta(bQ_{qE+(1-q)D_0})\subset B_E
 \qquad(q=p^a).
\]
Under plt the different is standard klt. For \((U,S+C)\) plt, \(C\ge0\), likewise \(\Delta_0+C|_T\) is klt with \(C|_T\ge0\).

\textbf{The first open set.} On affine \(T\) the ideal \(I\) summing the traces of \(bQ_{(1-q)D_0}\) is unit in codimension at most two by the argument of \hyperref[res:i1-localtrace]{Lemma~\ref*{res:i1-localtrace}} for \hyperref[formula:16]{(16)} in \hyperref[BG-chap-trace-simultaneous-homogeneous-conductors-and-the-remaining-step]{§I.1.10}. Multiplication of inputs by \(w^q,\ w\in Q_E\), gives \(IQ_E\subset B_E\). Off the image of \(V(I)\) under the finite normalization, \(I\) becomes the unit ideal on the semilocal normalization. Localizing as modules on \(S\) gives \(B_E=Q_E\) there, including all points of ambient codimension \(\le3\).

\textbf{Remaining strata.} If \(\bigcup_E\operatorname{Supp}_S(Q_E/B_E)\) over the finitely many residue representatives is nonempty, localize at one of its generic points \(x\). Take each representative in turn as \(J\). On the puncture the consecutive quotients of \(M_j=\mathcal O_U(J+jS)_x\), \(j\in\mathbb Z\), are finite pushforwards of the rounded sheaves on \(T\) punctured over \(x\), by changing frames with \(t^j\). Above \(x\) the codimension on \(T\) is \(\operatorname{codim}_U x-1\ge3\). Rounding and \({\rm CM}_{m-1}\) give maximal Cohen--Macaulayness there. Thus \hyperref[res:i1-removal]{Lemma~\ref*{res:i1-removal}} and affineness before puncturing give full \(H^0\) and zero \(H^1\) for the quotients. The punctured \(H^1(M_j)\) form surjections of modules of finite length by \hyperref[res:i1-puncture]{Lemma~\ref*{res:i1-puncture}}, with periodic lengths by a principal multiple of \(S\), hence isomorphisms. Exactness and reflexivity give every restriction at \(x\), a contradiction. Degree zero gives normality, proving \hyperref[formula:D2]{(D2)}.

At \(y\in S\) of ambient codimension \(c\), the quotient has depth \(c-1\) by the same rounding. Thus the consecutive maps on localized \(H^i_y\) are injective for \(i<c\). A full period multiplies by its Cartier equation, locally nilpotent on maximal-ideal torsion. This proves (FI).
\end{proof}

\subsection{A single plt divisor on a small modification}\label{BG-chap-depth-a-single-plt-divisor-on-a-small-modification}

\begin{proposition}[A single plt divisor over a closed point]\label{res:i1-extraction}
Let \((V,\Theta)\) be klt of dimension \(m\ge3\) and \(x\) a closed point. Under \({\rm M}_m\) there exists a projective birational \(\pi:Y\to V\), locally over an affine neighbourhood of \(x\), satisfying \[\begin{gathered}
 Y\text{ is }\mathbb Q\text{-factorial},\qquad
 \operatorname{ExcDiv}(\pi)=\{S\},\qquad (\pi^{-1}x)_{\rm red}=S,\\
 (Y,S+\Theta_Y)\text{ is plt},\qquad -S\text{ is }\pi\text{-nef},
 \qquad -S|_S\text{ is big},\\
 K_Y+S+\Theta_Y=\pi^*(K_V+\Theta)+aS,\qquad
 a=A_{V,\Theta}(S)>0.
\end{gathered}\tag{D3}\label{formula:D3}\] Boundaries carry strict-transform subscripts. Small exceptional loci are allowed, so \(-S\) need not be \(\pi\)-ample.\prooflater{i1-extraction}
\end{proposition}

\begin{lemma}[Semiample addition preserving precisely the lc places]\label{res:i1-semiample}
Let \((U,\Gamma)\) be sub-lc with real coefficients over an affine base, and let \(A\) be relatively semiample and rational Cartier. There exists \(A^+\ge0\) with \(A^+\sim_{\mathbb Q} A\) such that \((U,\Gamma+A^+)\) is sub-lc with the same zero places. Over a quasi-projective base the equivalence is relative.
\end{lemma}
\begin{proof}
\phantomsection\label{BG-semiample-addition}This construction is independent of \({\rm M}_m\). For sub-lc \((U,\Gamma)\) with \(\Gamma\) real and relatively semiample rational Cartier \(A\), pull a finite generating system for \(rA\) to a smooth marked resolution \(M\) of dimension \(m>0\). Let \(R\) be the reduced crepant coefficient-one part. Test \(M\) and each irreducible closed stratum of \(R\). On each with nonconstant system, at every closed point some ratio in a nonvanishing frame minus its value has order in \([1,L]\) for uniform \(L\), by openness of jet rank at least two and quasi-compactness.

For \(l\ge m\) products of \(l\) sections span jets of rank \(\ge m+1\) in order \(J=mL\) by powers \(0,\ldots,m\) of that ratio. Vanishing imposes \(>m\) conditions over dimension \(\le m\). Thus a general member \(H\in|lrA|\) of this span on \(U\), pulled back to \(M\), has multiplicity \(\le J\) on each such stratum and misses constant strata. The zero-dimensional case needs only avoidance.

For every divisorial order \(v\) on or above \(M\),
\[  v(H)\le J\big(A_M(v)-v(R)\big).\tag{D4}\label{formula:D4} \]
At a closed point of its centre use parameters with \(R=(t_1\cdots t_a=0)\), \(\xi=(dt_1\wedge\cdots\wedge dt_m)/(t_1\cdots t_a)\) and an equation \(g\) of \(H\). For \(q=p^e,\ l_q=\lfloor(q-1)/J\rfloor\), \(g^{l_q}\) modulo \((t_1,\ldots,t_a)\) has order \(<q\). Pair a nonzero term of degree \(<q\) with its complementary monomial to exponents \(q-1\) in the remaining parameters. By \hyperref[res:i1-cartier]{Lemma~\ref*{res:i1-cartier}} this multiplier \(b\) gives \(\mathcal C^e(bg^{l_q}\xi)\) a unit times \(\xi\), since only exponents zero in the log coordinates and \(q-1\) elsewhere contribute to the constant term. The DVR rule and \(v(b)\ge0\) give \(l_q v(H)+u\le qu+q-1\) for \(u=A_M(v)-1-v(R)\), which yields \hyperref[formula:D4]{(D4)} as \(q\to\infty\).

For crepant coefficients off \(R\) bounded by \(1-\epsilon\), \(0<\epsilon\le1\), reduced SNC comparison gives \(A_{U,\Gamma}(v)\ge\epsilon(A_M(v)-v(R))\). Thus \(H/(lr)\sim_{\mathbb Q} A\) for \(lr>J/\epsilon\) preserves sub-lc and exactly its zero places, including the klt and single-floor plt cases. Over a quasi-projective base first twist \(rA\) from the base for generation, giving relative equivalence.
\end{proof}

\begin{proof}[Proof of {\hyperref[res:i1-extraction]{Proposition~\ref*{res:i1-extraction}}}]\phantomsection\label{prf:i1-extraction}
\textbf{A unique place over the fibre.} Over affine \(V\) take a small projective rational factorialization \(V_0\to V\), crepant for \((V,\Theta)\). For relatively ample Cartier \(A_0\) take \(H_0\in|-A_0|\) by nonzero generic direct image, both zero for the identity. For small rational \(\epsilon>0\), \(C=\Theta_{V_0}+\epsilon H_0\) is klt with \(V\)-ample negative adjoint.

On a marked resolution \(u:M\to V_0\) with \(\mathfrak m_x\mathcal O_M=\mathcal O_M(-F)\), \(F\) is exceptional by smallness. For a general relatively very ample member \(H\) avoiding exceptional primes generically, \(G=u^*u_*H-H\) is effective exceptional by rational factoriality. Its negative is \(u\)-ample, so every exceptional prime occurs by testing contracted curves through general points.

Add to the generated \(-F\) a small positive rational multiple of a \(V\)-ample \(u^*(aA_0)-G\). Perturb exceptional coefficients independently within ampleness, writing \(u^*A'-F'\) with \(A'\) small, \(F'>F\) on every exceptional prime. Arrange a unique minimizer \(S\) of
\(t=\min_{E\subset\operatorname{Supp}F'} A_{V_0,C}(E)/\operatorname{coeff}_E F'\).
As perturbations shrink, \(t\) stays bounded and ratios off \(F\) diverge, so \(S\) lies over \(x\). Take a diluted transverse very ample \(B\sim_{\mathbb Q}u^*A'-F'\), \(tB<1\), by smooth Bertini. Then \(P_0=u_*(F'+B)\) pulls back to \(F'+B\) by the same rational function. Thus \((V_0,C+tP_0)\) has unique lc place \(S\) by SNC, retaining \(V\)-ample negative adjoint by smallness of \(A'\).

\textbf{Extraction and preservation.} Lower \(t\) slightly for a klt pair with discrepancy of \(S\) in \((0,1)\). By \({\rm M}_m\) extract just \(S\) via \(h:Y_0\to V_0\). The preceding general-member argument gives \(-S\) \(h\)-ample. At threshold the crepant boundary \(\Lambda\ge S+\Theta_{Y_0}\) is plt and its negative adjoint pulls back a \(V\)-ample class. For the smaller boundary the negative adjoint is \(-aS\) modulo pullback from \(V\), \(a>0\) as in \hyperref[formula:D3]{(D3)}. Moving \(\Lambda\) slightly towards it gives plt \(\Gamma\ge S+\Theta_{Y_0}\) with \(V\)-ample negative adjoint.

Complete by \hyperref[res:i1-semiample]{Lemma~\ref*{res:i1-semiample}}, using \hyperref[formula:D4]{(D4)}, with \(P\sim_{\mathbb Q}-(K_{Y_0}+\Gamma)\). By \({\rm M}_m\) run the klt program for
\(K_{Y_0}+\Gamma+P-\lambda S\sim_{\mathbb Q}-\lambda S\), \(0<\lambda<1\) rational, big over the birational base, to nefness. Each step is \(S\)-positive. A divisorial step could contract only \(S\), making it relatively ample. Yet sections of any positive Cartier multiple would be regular functions downstairs by normality and hence vanish as sections along \(S\). Thus all steps are small. The completed adjoint stays rationally principal by the same function, hence crepant and plt. Decrease on the rationally factorial endpoint to \(S+\Theta_Y\). The sole exceptional prime gives \hyperref[formula:D3]{(D3)}'s equality.

\textbf{Final fibre.} By connectedness any extra component would give by projective cuts a curve meeting but not contained in \(S\), contradicting nefness of \(-S\). Modulo pullback,
\(-aS\sim_{\mathbb Q}(\Gamma+P)_Y-S-\Theta_Y\ge P_Y\)
with effective restrictions by rational factoriality. Sections of a multiple of \(P\) embedding the initial \(S\) over affine \(V\) still restrict generically after strict transform. Clear further Cartier periods by multiplying by a common product nonvanishing generically there. Their ratios still generate \(k(S)\), giving bigness of \(P_Y|_S\), hence of \(-S|_S\).
\end{proof}

\subsection{Two adjoint comparisons and duality}\label{BG-chap-depth-two-adjoint-comparisons-and-duality}

For the proof of \hyperref[res:i1-depth]{Proposition~\ref*{res:i1-depth}} fix \(L,\delta\) as in \({\rm CM}_m\) and \(x\) as in \hyperref[res:i1-extraction]{Proposition~\ref*{res:i1-extraction}}. By \hyperref[res:i1-fi]{Proposition~\ref*{res:i1-fi}}, \(S\) in \hyperref[formula:D3]{(D3)} is normal projective over the closed \(k\)-point, with klt different \(\Delta=\Delta_0+\Theta_Y|_S\) and \(-(K_S+\Delta)\sim_{\mathbb Q}-aS|_S\) nef and big.

\begin{lemma}[Vanishing on the exceptional divisor]\label{res:i1-floorvan}
Assume \({\rm M}_{m-1}\) and \({\rm KV}_{m-1}\). For integral Weil \(G\), \(0\le B\le\Delta\) and \(G-(K_S+B)\) rational Cartier nef and big, \(H^{>0}(S,\mathcal O_S(G))=0\).
\end{lemma}
\begin{proof}
On a projective small rational factorialization \(w:S_1\to S\), write the crepant negative adjoint as \(A+E\) up to rational linear equivalence, \(A\) ample, \(E\ge0\). Adding small \(\epsilon E\) gives a klt log Fano witness. The transform \(B_1\) is klt by decrease and the adjoint difference pulls back by smallness. Apply \({\rm KV}_{m-1}\) to \(G_1\) with all nonnegative twists by a pulled-back ample Cartier divisor. Serre vanishing and generation in Leray kill higher images by high twists. The ordinary image is \(\mathcal O_S(G)\) by smallness, giving the claim at twist zero.
\end{proof}

\begin{lemma}[Two adjoint comparisons and their direct images]\label{res:i1-dualimages}
Assume the antecedent of \hyperref[formula:D1]{(D1)} in \hyperref[res:i1-depth]{Proposition~\ref*{res:i1-depth}}. Put \(J=\lfloor\pi^*(L+\delta)\rfloor\). The direct images of \(\mathcal O_Y(J)\) and \(\mathcal O_Y(K_Y-J)\) are given by \hyperref[formula:D6]{(D6)}. Both sheaves have vanishing higher direct images at \(x\).
\end{lemma}
\begin{proof}
Write \[
 \pi^*(L+\delta)=J+\delta_Y+bS,\qquad 0\le b<1,
\] where \(J\) is integral, taking the floor of the exceptional coefficient. For \(j\ge0\) the two differences are \[\begin{aligned}
 (J-jS)-(K_Y+S+\Theta_Y-\delta_Y)
     &=\pi^*(L+\delta-K_V-\Theta)-(a+b+j)S,\\
 (K_Y-J-jS)-(K_Y+S+\delta_Y)
     &=-\pi^*(L+\delta)-(1-b+j)S .
\end{aligned}\tag{D5}\label{formula:D5}\] Both coefficients multiplying \(-S\) are strictly positive. In \hyperref[formula:D2]{(D2)} for a tested degree \(E\) on the left, subtract from \(G_E\) the adjoint on \(S\) with boundary \[
 B=\Delta_0+C|_S-\epsilon_E,\qquad
 C=\Theta_Y-\delta_Y\ \text{or}\ \delta_Y
\] respectively. This lies between zero and \(\Delta\), and the difference is rationally linearly equivalent to the restriction of \hyperref[formula:D5]{(D5)}, nef and big. \hyperref[res:i1-floorvan]{Lemma~\ref*{res:i1-floorvan}} gives vanishing in every positive degree for each quotient.

For \(P=J,K_Y-J\) filter \(\mathcal O_Y(P)/\mathcal O_Y(P-rS)\) by these quotients for \(0\le j<r\), giving zero positive cohomology. For Cartier \(rS\) this is restriction to that thickening. These thickenings are cofinal with the scheme-theoretic fibre thickenings by \hyperref[formula:D3]{(D3)} and Noetherianity. Thus \href{https://stacks.math.columbia.edu/tag/02O7}{Stacks Project, Theorem 30.20.5 and Lemma 30.20.7} and faithful completion give \((R^i\pi_*\mathcal O_Y(P))_x=0\) for \(i>0\). Also
\[\pi_*\mathcal O_Y(J)=\mathcal O_V(L),\qquad
 \pi_*\mathcal O_Y(K_Y-J)=\mathcal O_V(K_V-L).\tag{D6}\label{formula:D6}\]
Only lifting across \(S\) needs checking. For right-hand sections pull back respectively \(\operatorname{div}f+L+\delta\) and \(\operatorname{div}f+K_V-L+\Theta-\delta\), effective rational Cartier. At \(S\) the corrections to obtain the left-hand tests are \(-b\) and \(a-1+b\) by \hyperref[formula:D3]{(D3)}. Both exceed \(-1\) and the corrected coefficients are integral.
\end{proof}

\begin{proof}[Proof of {\hyperref[res:i1-depth]{Proposition~\ref*{res:i1-depth}}}]\phantomsection\label{prf:i1-depth}
Along the whole fibre the sheaves \(\mathcal O_Y(J)\) and \(\mathcal O_Y\) are maximal Cohen--Macaulay by \hyperref[res:i1-fi]{Proposition~\ref*{res:i1-fi}}. Use the dualizing complexes from the ground field. After shrinking about \(x\), openness of the Cohen--Macaulay locus and properness give \[
 R\mathcal Hom_Y(\mathcal O_Y(J),\omega_Y^\bullet)
                  =\mathcal O_Y(K_Y-J)[m].
\] Indeed local duality gives concentration, and the ordinary canonical Hom is computed at prime divisors by normality. By \hyperref[res:i1-dualimages]{Lemma~\ref*{res:i1-dualimages}} the positive direct images in \hyperref[formula:D6]{(D6)} vanish after the same type of shrinking. \href{https://stacks.math.columbia.edu/tag/0GEW}{Stacks Project, Example 48.3.9} and \href{https://stacks.math.columbia.edu/tag/0AUD}{Lemma 48.20.8} for proper \(\pi\) give \[
 R\mathcal Hom_V(\mathcal O_V(L),\omega_V^\bullet)
                  =\mathcal O_V(K_V-L)[m]
\] near \(x\). By \href{https://stacks.math.columbia.edu/tag/0A81}{local duality, Lemma 47.18.4} this proves maximal Cohen--Macaulayness at the arbitrary closed point. Localization gives \({\rm CM}_m\).
\end{proof}

\subsection{Filling a high-codimension locus on the candidate}\label{BG-chap-depth-filling-a-high-codimension-locus-on-the-candidate}

\begin{proposition}[Filling the omitted locus in codimension at least three]\label{res:i1-filling}
Independently of \hyperref[BG-chap-depth-a-single-plt-divisor-on-a-small-modification]{§I.1.14}, let \(Z=\operatorname{Spec}R\) be normal affine of dimension \(d\), \(S_Z\) a prime divisor. With canonical section \(\sigma\) of degree one put
\[
 A_j=H^0(Z,\mathcal O_Z(jS_Z))\,\sigma^j,\quad
 A=\bigoplus_{j\in\mathbb Z} A_j,\quad G=A/\sigma A .
\]
The quotient embeds by generic residue in \(k(S_Z)[t,t^{-1}]\) in one multiplicative frame. Any small negative model has these ambient modules by the prime test.

On a normal projective birational \(V\to S_Z\) let \(H=sP_0\) be relatively ample Cartier, \(s\in\mathbb Z_{>0}\). Write
\[
 \mathcal L_j=\mathcal O_V(\lfloor jP_0\rfloor),\quad
 Q'_j=H^0(V,\mathcal L_j),\qquad Q'=\bigoplus_{j\ge0} Q'_j.
\]
Assume \(G_{\ge0}\subset Q'\) and finitely many \(t_i\in A\) of positive degrees divisible by \(s\) have nonzero residues \(b_i\) with \(b_i Q'_j\subset G_{\deg b_i+j}\) for all \(j\ge0\). Suppose the complement \(Y\) of \(\bigcup D_+(b_i)\) on \(V\) has codimension at least three and every \(\mathcal L_j\) has depth at least three there. In §§\hyperref[BG-chap-trace-signed-mixed-grading-and-the-standard-boundary-on-the-candidate]{I.1.9}--\hyperref[BG-chap-trace-simultaneous-homogeneous-conductors-and-the-remaining-step]{I.1.10} these follow from \hyperref[formula:15]{(15)}, \hyperref[formula:17]{(17)} and \({\rm CM}_{d-1}\).

Then \(G_j=Q'_j\) for \(j\gg0\), \(A_{\ge0}\) is finitely generated over \(R\), and its Proj is a small positive model of \(S_Z\), with no further dimension bound on \(Y\) or its fibres.\prooflater{i1-filling}
\end{proposition}

\begin{lemma}[Spreading equality of the high degrees]\label{res:i1-spread}
Let \(U\) be the open where \(G_j=Q_j^\prime\) on a common neighbourhood for all \(j\gg0\). Then \(Z\setminus U\) has codimension at least four and \(A_{\ge0}\) is locally of finite type on \(U\). Equality in high degrees over \(R_z\) implies \(z\in U\).
\end{lemma}
\begin{proof}
The ample \(s\)-Veronese and finite section modules for \(\mathcal L_0,\ldots,\mathcal L_{s-1}\) give \(Q'\) finite type with Proj \(V\) and shifts \(\mathcal L_j\). On conductor charts \(G[b_i^{-1}]=Q'[b_i^{-1}]\) since powers of \(b_i\) shift negative degrees of \(G\) into \(Q'\), and one factor sends every piece of \(Q'\) into \(G\).

Off the image of \(Y\), the \(b_i\) have no common zero, so their ideal locally contains an irrelevant power, giving \(Q'_j=\sum_i b_iQ'_{j-\deg b_i}\subset G_j\) for \(j\gg0\). Thus \(\operatorname{codim}(Z\setminus U)\ge4\). On \(U\), grouping high monomials in \(Q'\) into bounded blocks and using module finiteness in low degrees gives \(G_{\ge0}\) locally finite type. Lift generators and adjoin \(\sigma\) to generate \(A_{\ge0}\) by degree induction.

High-degree equality over \(R_z\) implies \(z\in U\). Clear denominators away from \(z\) in a sufficiently divisible degree \(N\) to obtain \(w_l\in G_N\) generating \(NH/s\) on the fibre, hence nearby by properness. The same irrelevant-ideal argument makes \(Q'\) finite over \(R[w_l]\) there. The high tail of \(Q'/G_{\ge0}\) is finite over this Noetherian ring and vanishes over \(R_z\), hence nearby.
\end{proof}

If \(U\ne Z\), localize at a generic point \(z\) of a component of \(Z\setminus U\), writing \(Z\) for the local base and \(Z^\circ\subset U\) for its puncture. Put \(V^*=V\setminus(Y\cap V_z)\). Omitted points retain their local rings and codimension at least three.

\begin{lemma}[Exactness on the partial Proj]\label{res:i1-partial}
Let \(W\subset\operatorname{Proj} A_{\ge0}\) be the union of the preimage \(W^\circ\) of \(Z^\circ\) and the \(D_+(t_i)\). On positive charts \(D_+(t)\) define \(\mathcal A_j\) by \((A[t^{-1}])_j\). Full and truncated localizations agree by multiplying by powers of \(t\). Then \(V^*\) embeds as a closed subscheme by a morphism \(i\), and for every \(j\)
\[
 0\longrightarrow \mathcal A_{j-1}\xrightarrow{\sigma}\mathcal A_j
   \longrightarrow i_*(\mathcal L_j|_{V^*})\longrightarrow0 .\tag{D7}\label{formula:D7}
\]
\end{lemma}
\begin{proof}
Positive localization removes the degree-zero difference between \((\sigma)\subset A_{\ge0}\) and the kernel containing \(\sigma A_{-1}\). High-degree equality identifies the quotient Proj and shifts over the puncture with \(V|_{Z^\circ}\) and \(\mathcal L_j\). On conductor charts use the full graded equality. Rational markings glue the closed immersion \(i:V^*\hookrightarrow W\), and exactness follows by graded localization without Noetherianity.
\end{proof}

\begin{lemma}[Extension before finite generation]\label{res:i1-extension}
Let \(l:W^\circ\hookrightarrow W\). For all integers \(j\), \[\mathcal A_j=l_*(\mathcal A_j|_{W^\circ}),\qquad
 H^0(W,\mathcal A_j)=A_j,\qquad
 H^1(W,\mathcal A_j)\hookrightarrow H^1(W^\circ,\mathcal A_j).\tag{D8}\label{formula:D8}\]
\end{lemma}
\begin{proof}
For any chart as above and nonzero \(h\in(A[t^{-1}])_0\), inside \(K\sigma^j\), \(K=\operatorname{Frac}R\), one has \[(A[t^{-1},h^{-1}])_j
     =\bigcap_{\operatorname{ht}P=1} (A_P[t^{-1},h^{-1}])_j .\tag{D9}\label{formula:D9}\]
Here \(A_P=A\otimes_R R_P\). Replace \(h\) by \(h'=t^a h\in A\) for large \(a\). Both denominators have nonnegative order for \(v_P(f\sigma^j)=v_P(f)+j\operatorname{coeff}_P S_Z\). Membership on the right permits a negative order only where a denominator has positive order. A common power of \(th'\) clears the finitely many negative orders, proving \hyperref[formula:D9]{(D9)}.

On the punctured principal open any section is rational homogeneous by torsion-freeness and dominance. It passes \hyperref[formula:D9]{(D9)} since all height-one base points lie in the puncture, proving unique extension. Globally over each \(R_P\) the Proj is the base with degree module \((A_P)_j\) by Cartierness. Intersection gives \(H^0\), the reverse inclusion following from the graded construction. Leray for \(l\) gives the edge injection in \hyperref[formula:D8]{(D8)} without coherence.
\end{proof}

\begin{lemma}[Finite length on the partial Proj]\label{res:i1-length}
For \(j\gg0\) both \(H^1(W^\circ,\mathcal A_j)\) and \(H^1(W,\mathcal A_j)\) have finite length over the local base.
\end{lemma}
\begin{proof}
For \(g:W^\circ\to Z^\circ\), \(g_*\mathcal A_j=\widetilde A_j|_{Z^\circ}\) by the same prime argument on affine opens. By local finite generation and quasi-compactness \(g\) is projective, the shifts are coherent and periodic up to a common ample invertible twist. Thus for \(j\gg0\) relative Serre vanishing gives
\(H^1(W^\circ,\mathcal A_j)=H^1(Z^\circ,\widetilde A_j)\),
of finite length by \hyperref[res:i1-puncture]{Lemma~\ref*{res:i1-puncture}} since \(A_j\) is reflexive on the normal local base of dimension \(\ge4\). Use \hyperref[res:i1-extension]{Lemma~\ref*{res:i1-extension}} for finite length on \(W\).
\end{proof}

\begin{proof}[Proof of {\hyperref[res:i1-filling]{Proposition~\ref*{res:i1-filling}}}]\phantomsection\label{prf:i1-filling}
By \hyperref[res:i1-removal]{Lemma~\ref*{res:i1-removal}} and Serre vanishing, \(H^0(V^*,\mathcal L_j)=Q'_j,\ H^1(V^*,\mathcal L_j)=0\) for \(j\gg0\). Thus \hyperref[formula:D7]{(D7)} of \hyperref[res:i1-partial]{Lemma~\ref*{res:i1-partial}} gives surjections \(H^1(W,\mathcal A_{j-1})\twoheadrightarrow H^1(W,\mathcal A_j)\) which become isomorphisms by stabilization of lengths (\hyperref[res:i1-length]{Lemma~\ref*{res:i1-length}}). Exactness gives \(A_j\twoheadrightarrow Q'_j\), the original residue map at the generic floor. Hence \(G_j=Q'_j\) over \(R_z\) in high degrees, contradicting \(z\notin U\) by \hyperref[res:i1-spread]{Lemma~\ref*{res:i1-spread}}. Quasi-compactness gives global high-degree equality and finite generation.

\textbf{Smallness.} The signed algebra \(A\) is the intersection of \(K[\sigma,\sigma^{-1}]\) with the Gauss rings of the homogeneous orders in \hyperref[formula:D9]{(D9)}, by coefficientwise testing. Including the Laurent DVRs, the finite-character argument of \hyperref[BG-chap-trace-the-smallest-marked-candidate]{§I.1.4} gives normality and centres over codimension at most one of \(Z\) for every height-one prime. The same holds on \(T=A[t^{-1}]\). The chart ring \(T_0\) is normal and \(T\) integral over \(T_0[t,t^{-1}]\) by homogeneous powers. A height-one prime of \(T_0\) extends to one in this Laurent ring and lifts to height one by lying over and incomparability. Hence Proj is small, agreeing with the base on the Cartier locus. A divisible ample tautological degree is the indicated multiple of the strict transform of \(S_Z\) by the prime test.
\end{proof}

\begin{corollary}[The flip of a ray negative on a floor component]\label{res:i1-flip}
In \hyperref[res:i1-restriction]{Proposition~\ref*{res:i1-restriction}}, assume \(p>5\) and \({\rm CM}_{d-1}\). The flip exists for the original real dlt boundary. Its positive model is rationally factorial and satisfies the graph comparison.
\end{corollary}
\begin{proof}
Use \({\rm CM}_{d-1}\) from the lower induction. Apply \hyperref[res:i1-filling]{Proposition~\ref*{res:i1-filling}} with \(G=\bigoplus_{j\in\mathbb Z}G_{j,0}\), \(Q'_j=Q_{j,0}\) and Cartier degree \(sP_0=H+\operatorname{div}\bar a_1\). Multiplication by \(\bar a_1^l\) identifies \(G_{sl,0}\subset Q'_{sl}\) with \(B_l\subset Q_l\) for every \(l\ge0\). \hyperref[res:i1-conductors]{Proposition~\ref*{res:i1-conductors}} supplies conductors in all residues, and \hyperref[res:i1-standard]{Proposition~\ref*{res:i1-standard}} gives the CM test for every \(\mathcal L_j\) since \(jP_0\) is rational Cartier. In the frame \(A_j=H^0(X,jS_0)\), the kernel of reduction is \(\pi A_{j-1}\) since \(jS_0-S=(j-1)S_0-\operatorname{div}\pi\). By smallness \(a\mapsto(a/\pi^j)\sigma^j\) identifies the ambient signed algebras, sending \(\pi\) in degree one to \(\sigma\). Hence \(A_{\ge0}\) is finitely generated and its divisorial Proj glues to a small normal model with the transforms of \(S_0,D\) relatively ample.

For each prime there, subtract from its transform on \(X\) the rational multiple of \(D\) given by the ray degree ratio. The difference is locally rationally principal by \hyperref[res:i1-descent]{Lemma~\ref*{res:i1-descent}}. Smallness transfers the equality, proving rational factoriality. Termwise this expresses \(K_X+B_{\rm orig}\) as a positive real multiple of \(D\) plus locally real principal terms, restoring ampleness. On a graph the identical sections of a generated positive-side multiple have minimum effective order zero there and nonnegative on \(X\), strictly positive at orders centred in a nontrivial fibre since every section vanishes on every contracted curve. Principal terms cancel, giving the original real graph comparison.
\end{proof}

\clearpage
\section{From effective adjoints to Theorem A}\label{rev:I2}\markright{I.2\enspace Relative models and geography}
We first assume an effective representative for the adjoint and construct
the marked model. We then use this result over auxiliary bases to remove the
extra assumption, and finish by varying the boundary. The last step assembles
all assertions of Theorem~\ref{BG-assertion-A}.

\topic{1--4}{Models for effective adjoints}
\subsection{Statement and induction inputs}\label{BG-chap-effective-statement-and-induction-inputs}\label{BG-chap-effective}

Let \(X^d\) be normal projective over normal quasi-projective \(U\), \(k=\bar k,\ p>5\). Use \hyperref[BG-chap-guide-relative-models-and-rings]{§1.2} and write \(\sim_{\mathbb R,U}\) for equivalence modulo real combinations of principal divisors and Cartier pullbacks from \(U\), using frames regular and nonvanishing at the generic image. On a graph write
\[
 p_X^*D-p_Y^*D_Y=E\ge0,\qquad (p_Y)_*E=0.\tag{M1}\label{formula:M1}
\]
\begin{lemma}[Negativity and the contracted-prime test]\label{res:i2-negativity}
Under marked resolution in the blowup form of \hyperref[BG-chap-guide-external-results-and-their-scope]{§2.2}, a normal \(Y\) admits a regular model dominating the prescribed graphs and markings with an effective exceptional divisor \(F\) containing every exceptional prime and \(-F\) ample over \(Y\). On a projective birational model of \(Y\), any real Cartier divisor anti-nef over \(Y\) with effective pushforward is effective. For a birational contraction with nef transform it suffices to test \hyperref[formula:M1]{(M1)} at contracted source primes.
\end{lemma}
\begin{proof}
Over a normal \(Y\), first use \href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=2}{\emph{Resolution in large characteristic}, Theorem A} with unit ideal. The centre ideal is the unit ideal on the regular locus, so on the blowup \(Y_1\) it gives \(\mathcal O(-F_1)\) relatively ample with \(F_1\ge0\) exceptional, containing every exceptional prime. Dominate the prescribed graphs and markings by \(h:W\to Y_1\) with \(W\) regular. For a general relatively very ample member \(L\) missing the exceptional primes generically, \(G=h^*h_*L-L\) is effective exceptional since \(Y_1\) is regular. Its negative is \(h\)-ample, so each exceptional prime occurs, by testing a contracted curve through a general point of it. Thus \(F=G+a h^*F_1\) for large integral \(a\) contains every exceptional prime over \(Y\) and \(-F\) is ample over \(Y\).

For a projective birational map to \(Y\), let \(D\) be real Cartier, anti-nef over \(Y\) with effective pushforward. Pull back to such a \(W\) and take \(t\ge0\) least with \(D+tF\ge0\). If \(t>0\), some exceptional prime is missing from the support. A contracted curve through a general point of that prime would have negative intersection with this effective divisor, impossible. Push down to obtain \(D\ge0\).

For a birational contraction with nef transform, nonnegative gaps at contracted source primes suffice. Indeed the difference is exceptional over \(Y\) and anti-nef over \(X\) with effective pushforward, so apply negativity. Positive gaps give strictness. Birational ample targets may be nonfactorial.
\end{proof}

\begin{proposition}[Relative models in the effective case]\label{res:i2-effective}
Let \(X^d\) be normal and projective over a normal quasi-projective \(U\), over \(k=\bar k\) of characteristic \(p>5\). Assume marked resolution, the relative inputs below, the negative-floor flip in dimension \(d\) and plt adjunction on the normalized floor with effective klt different, standard pure coefficients and the fractional bound for marked integral restrictions. Require these and the next hypothesis also over every algebraically closed extension. On each fixed smooth \((d-1)\)-fold over any normal quasi-projective base assume finiteness of marked ample models on compact rational polytopes of klt big boundaries. It suffices to count birational ample outputs satisfying \hyperref[formula:M1]{(M1)}.

Then a klt pair \((X,\Delta)\) with real Cartier \(D=K_X+\Delta\) has a strict rationally factorial log terminal model with semiample adjoint and corresponding ample model over \(U\) if \(D\) is relatively big, or \(\Delta\) is relatively big and \(D\sim_{\mathbb R,U}M\ge0\).\prooflater{i2-effective}
\end{proposition}
The proof concludes in \hyperref[BG-chap-effective-the-stopping-rule-on-a-smooth-source]{§I.2.4}. We also obtain exact klt extraction in \hyperref[res:i2-extraction]{Proposition~\ref*{res:i2-extraction}} and the flip of a given klt small contraction in \hyperref[res:i2-flip]{Corollary~\ref*{res:i2-flip}}.
\par To check the counting hypothesis, compare a birational ample output satisfying \hyperref[formula:M1]{(M1)} with the lower-dimensional big-boundary model on a common graph. The nef pullbacks agree by negativity in both directions, each difference anti-nef over the first target with effective pushforward there. The ample maps contract the same curves, so the joint image is finite over each by lifting curves. Both projections are isomorphisms since the maps from the graph have direct image \(\mathcal O\). Lower-dimensional geography counts these marks.

\subsection{Relative curves, perturbations and descent}\label{BG-chap-effective-relative-curves-perturbations-and-descent}

\begin{lemma}[Relative length of a negative extremal ray]\label{res:i2-length}
Take relatively very ample Cartier \(P\), klt \(D'=K_X+B'\) and a \(D'\)-negative extremal ray \(R\). Then \(R\) is generated by a rational curve \(C\) with \(0<-D'\cdot C\le d+1\). For any relatively ample \(A\) only finitely many extremal rays are negative for \(D'+A\).
\end{lemma}
\begin{proof}
By \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=88}{LB, proof of Theorem 1.3, Step 1} a nef Cartier \(H\) exposes \(R\). For \(z\in R,\ P\cdot z=1,\ 0<\delta<-D'\cdot z\), \(aH-D'-\delta P\) is ample over \(U\) for \(a\gg0\) by compactness of the \(P\)-slice. On a closed fibre where \(H\) fails ampleness, existing by openness, \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=80}{LB, Lemma 10.2} gives a rational curve \(C\) with
\(H\cdot C=0,\ 0<P\cdot C\le(\dim X_u+1)/\delta\).
Compactness and integrality against a Cartier basis leave finitely many classes within each bound. Letting \(\delta\uparrow-D'\cdot z\) gives length \(\le d+1\). Hence only finitely many extremal rays are negative for \(D'+A\) for relatively ample \(A\).
\end{proof}

\begin{lemma}[Descent and discrepancy increase at an elementary step]\label{res:i2-ray}
For a klt negative ray, a real Cartier divisor of degree zero on the ray descends up to real linear equivalence. On a rationally factorial dlt source an elementary negative divisorial step or a given elementary flip preserves rational factoriality and dlt. Discrepancies strictly increase over the affected locus. The relative Picard number drops at a divisorial step and stays constant at a flip.
\end{lemma}
\begin{proof}
\href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=2}{LB, Theorem 1.3} gives contraction and numerical descent for klt negative faces. For one ray solve the degree-zero equation in a finite Cartier presentation and apply part (3) to a cleared rational basis for real linear descent. In the rationally factorial dlt case lower the floors slightly, retaining negativity. A negative prime \(S\) contains every contracted curve, excluding fibre type and leaving only \(S\) in a divisorial contraction. Every exceptional prime of an elementary divisorial contraction is negative by negativity and rank one. Correct strict transforms by rational multiples of \(S\) and descend for rational factoriality of the target. The adjoint difference is a positive multiple of \(S\).

For existence here we use only negative-floor flips. For any given elementary flip, write the real adjoint as a convex combination of rational Cartier degrees with the same strict signs on both sides, by simultaneous approximation in the rational linear equations identifying the two Cartier presentations at primes. Correct source primes by multiples of one such degree and descend as above. Smallness transfers these equalities, giving rational factoriality and rank one on the positive side. If the positive contraction were an isomorphism the original adjoint would pull back from the base, contrary to negativity. The section comparison at the end of \hyperref[BG-chap-depth-filling-a-high-codimension-locus-on-the-candidate]{§I.1.16} gives positive graph coefficients above the affected locus for each degree, hence strict discrepancy increase for the combination. Both sides have the same exceptional image by ample pushdown over rationally factorial opens. In divisorial steps connectedness puts the whole exceptional fibre in the negative prime. Thus the unscaled pair stays dlt with surviving lc centres generically SNC on the common open. Ray descent drops Picard number at divisorial steps and preserves it at flips.
\end{proof}

\begin{lemma}[Perturbing a dlt boundary with an ample contribution]\label{res:i2-reserve}
For a rationally factorial dlt boundary \(B\) use an effective rational summand \(G\le B\) sharing no floor component, with
\[G\sim_{\mathbb Q,U}H+J,\qquad H\text{ relatively ample},\quad
 J\ge0\text{ containing no lc centre}.\tag{M2}\label{formula:M2}\]
For \(B+tC,\ C\ge0,\ 0\le t\le1\), require \hyperref[formula:M2]{(M2)} at the upper dlt endpoint with \(G\le B\). Then \(K_X+B\) has only finitely many negative extremal rays. Any chosen component of \(\lfloor B\rfloor\) can be retained as the only floor in a plt perturbation with ample remainder. The condition \hyperref[formula:M2]{(M2)} persists under birational contractions between rationally factorial models when the target lc centres correspond generically to old ones on the common open.
\end{lemma}
\begin{proof}
Substituting \(\alpha J\) for small \(\alpha G\) preserves dlt at both ends by generic SNC avoidance and openness on a resolution. Lowering floors slightly gives klt \(B'\) with \(B-B'\) relatively ample by the \(\alpha H\) term. Hence \(K_X+B\) has finitely many negative extremal rays. Keeping one floor \(S\) gives plt with ample remainder. Realize ample classes by positive sums of rational classes and diluted additions after base twist by \hyperref[formula:D4]{(D4)}, preserving finitely many such tests. On smooth sources take transverse very ample members.

Under birational contractions between rationally factorial models, \hyperref[formula:M2]{(M2)} persists if target lc centres correspond generically to old ones on the common open. Choose general relatively very ample \(H_Y\) avoiding them generically. By ampleness represent \(H-\epsilon(H_Y)_X\) effectively with the same avoidance after base twist for small rational \(\epsilon>0\). Push the identity and \(J\) forward. For ample \(G\) only the specified new centres matter.
\end{proof}

\subsection{Counting restricted models in every dimension}\label{BG-chap-effective-counting-restricted-models-in-every-dimension}

\begin{proposition}[Special termination with an ample contribution]\label{res:i2-special}
Under the induction inputs of \hyperref[BG-chap-effective-statement-and-induction-inputs]{§I.2.1} let \(X\) be rationally factorial, \(B,C\ge0,\ B+C\) dlt with common summand \hyperref[formula:M2]{(M2)}, and \(D_t=K_X+B+tC\) with \(D_1\) nef over \(U\). Consider elementary \(D_0\)-negative flips and divisorial steps with nonincreasing \(0<\lambda_i\le1\), possibly repeated, such that \(D_{\lambda_i,i}\) just before step \(i\) on \(Y_i\) is nef and trivial on its ray. Each surviving component of \(\lfloor B\rfloor\) is negative at only finitely many steps. In particular the sequence terminates if at each step some component of the unscaled floor is negative.
\end{proposition}
\begin{proof}
Suppose a surviving component \(S\) of \(\lfloor B\rfloor\) is negative infinitely often. Retain these indices beyond all divisorial steps. The mark \(\phi_i:X\dashrightarrow Y_i\) is weak for \(D_{\lambda_i}\), each earlier step at \(u\ge\lambda_i\) contributing \(1-\lambda_i/u\) times its effective unscaled difference by wall descent.

\textbf{Making the target ample.} Take a numerical basis of effective relatively very ample Cartier \(H_l\) missing old strata generically. The transforms span on \(Y_i/U\). Indeed numerically trivial classes give exceptional, numerically trivial graph differences over \(Y_i\), hence zero by negativity in both signs. Lift curves to get numerical triviality downstairs. Conversely, for graph projections \(p,q\) to \(X,Y_i\) take a relatively ample Cartier divisor \(L\) on \(Y_i\) and put \(M=p_*q^*L\). This is rational Cartier on \(X\) and transforms to \(L\) since no prime is extracted. Now \(p^*M-q^*L\) is \(p\)-exceptional and anti-nef over \(X\), hence effective. Adding a small positive multiple makes the target ample and preserves \hyperref[formula:M1]{(M1)}, also for numerically equivalent perturbations. The gaps at source primes do not change. A zero gap at a \(p\)-exceptional prime may increase.

By \hyperref[res:i2-reserve]{Lemma~\ref*{res:i2-reserve}} applied to \hyperref[formula:M2]{(M2)} keep only the floor \(S\) with ample remainders at both ends. Move a common small \(\beta\sum H_l\), \(\beta>0\), into the plt boundaries and reserve common small rational relatively ample \(A\). Perturb the remaining ample classes by \(\sum z_l H_l\) in a closed rational box about zero. Choose effective plt additions at vertices and interpolate on simplices and between endpoints. This gives a compact plt family on fixed support before adding \(A\). Realize the required perturbations at \(\lambda_i\), obtaining \(S+B_i'\), and take a convergent subsequence.

On \(N=S^\nu\) the different \(\Theta_i'\) is the effective pure different plus the other marked restrictions. Raise the other ambient coefficients above the limit and tail to nearby rationals, keeping plt. The resulting rational klt different \(\Theta_*\) has \(A_{N,\Theta_*}\le A_{N,\Theta_i'}\) since the increment is effective real Cartier even on nonfactorial \(N\).

\textbf{Putting the restrictions on one source.} By \hyperref[BG-chap-trace-the-smallest-marked-candidate]{§I.1.4}, only finitely many exceptional orders have \(A_{N,\Theta_*}\le1\). Display them on a smooth projective birational resolution \(f:W\to N\) of the marking. Write \(K_W+\Lambda_*=f^*(K_N+\Theta_*)\), with positive boundary part \(\Lambda_*^+\).

Choose effective \(A_0\sim_{\mathbb Q,U} A\) preserving the ambient plt tests, with \(A_N=A_0|_N,\ A_W=f^*A_N\) and no \(f\)-exceptional components in \(A_W\). For \(m(K_N+\Theta_*)\) Cartier, apply \hyperref[formula:D4]{(D4)} on \(W\) to the pulled-back product system from \(X\) with empty designated floor. After dilution arrange
\[
 v(A_W)\le c A_{W,\Lambda_*^+}(v)\le c A_{N,\Theta_*}(v),\qquad 0<c<1/(m+1).
\]
Thus \(\Lambda_*^++A_W\) is klt, and discrepancies \(>1\) on \((N,\Theta_*)\), hence at least \(1+1/m\), stay \(>1\). Require each component of \(A_N\) generically in the isomorphism opens of every \(\phi_i\) on the floor. These impose countably many proper linear exclusions since the opens contain the generic point. If necessary extend to an uncountable algebraically closed field after fixing the sequence and perturbations, choosing parameters algebraically independent over a countable field of definition. Graph identities, effective differences, ampleness and the finite tree of SNC strata for discrepancies \(\le1\) persist, so a contradiction there suffices.

Let \(T_i\) normalize \(S_i\) on \(Y_i\). By \hyperref[formula:M1]{(M1)} the adjusted pair there is plt with sole floor \(S_i\). Its effective klt different \(\Psi_i\) has relatively ample adjoint by finite pullback. Compute pure differents and the integral \(H_l\) rounding bounds before extension. The new \(A_0\) still transforms to a rational Cartier divisor since it differs from an old member by a principal divisor and the mark extracts no prime. Thus rational factoriality after extension is unnecessary.

The strict floor on an ambient resolution dominates \(N,T_i\). With compatible residues, restricting the effective ambient difference (missing the strict floor generically) gives on a common resolution
\[f_i^*(K_N+\Theta_i'+A_N)-g_i^*(K_{T_i}+\Psi_i)\ge0 .\tag{M3}\label{formula:M3}\]
Indeed every effective real Cartier divisor is a positive sum of effective rational Cartier ones on the same support, by rational linear support and sign conditions in a finite Cartier presentation. Thus primes on \(T_i\) exceptional over \(N\) have log discrepancy \(\le1\) on \((N,\Theta_i'+A_N)\), hence occur on \(W\) by domination and the bound on \(A_W\). So \(W\dashrightarrow T_i\) is a birational contraction.

Take the positive crepant boundary part on \(W\) for \((N,\Theta_i'+A_N)\). Replace coefficients surviving on \(T_i\) by those of \(\Psi_i\), decreasing weakly by \hyperref[formula:M3]{(M3)}. The result satisfies
\(A_W\le\Xi_i\le\Lambda_*^++A_W\)
by equality on the chosen generic opens of \(A_N\). The graph difference pushes to zero on \(T_i\) and to an effective divisor on \(W\) by construction and \hyperref[formula:M3]{(M3)}. It is anti-nef over \(W\), hence effective. This proves \hyperref[formula:M1]{(M1)}. The rational coefficient box is klt and big since \(A_W\) pulls back the finite restriction of a relatively ample class. The lower hypothesis gives a subsequence with one marked ample target \(T\).

\textbf{Detection of a step.} The fixed upper boundary pushes to a finite bound below one for \(\Psi_i\) on \(T\), bounding standard denominators of the pure differents \(\Phi_i\le\Psi_i\). The restrictions \(G_{l,i}=H_{l,i}|_{T_i}\) of the integral transforms satisfy
\(0\le\beta G_{l,i}\le\Psi_i,\ \{jG_{l,i}\}\le\Phi_i\) for \(j\in\mathbb Z\).
By Actual restrictions \hyperref[BG-chap-trace-markings-trace-and-adjunction]{§I.1.3} their denominators are bounded. Pass to a subsequence making the marked effective divisors \(G_{l,i}\) constant.

Compare \(i<j\) there on a resolution of the intervening steps. The graph differences for \(H_{l,i}\) restrict to zero on the strict floor by equality on \(T\). So does that for \(D_{0,i}\) by numerical spanning. Yet it sums effective differences, the first strictly positive above the exceptional locus contained in \(S_i\). Indeed a closed point above that locus outside the support would by blowup give an order with zero increase. The support thus meets the strict floor by proper surjectivity onto \(S_i\) without containing it, giving a nonzero restriction, a contradiction.
\end{proof}

\textbf{Scaling.} By \hyperref[res:i2-special]{Proposition~\ref*{res:i2-special}}, sequences with a negative unscaled floor component at each step terminate, since floors and divisorial steps are finite. Given nef \(D_s,\ s>0\), and non-nef \(D_0\), \hyperref[formula:M2]{(M2)} gives finitely many \(D_0\)-negative extremal rays, all with \(C\cdot R>0\). Take the maximum of \(-D_0\cdot R/(C\cdot R)\) over them, possibly \(s\). Other rays stay nonnegative by interpolation and wall descent preserves nefness. A floor is negative whenever \(D_0\sim_{\mathbb R,U}M_{\rm fl}+aC\) with \(a\ge0\) and \(M_{\rm fl}\ge0\) supported on the unscaled floor, a relation preserved by pushforward. For \(a=0\) initiate on a smooth SNC source by diluting a sufficiently large transverse ample addition.

\begin{proposition}[Exact extraction for a klt pair]\label{res:i2-extraction}
Under the induction inputs of \hyperref[BG-chap-effective-statement-and-induction-inputs]{§I.2.1}, for a klt pair \((Y,B)\) on a normal quasi-projective \(d\)-fold prescribe finitely many exceptional orders \(\mathcal S\) with \(0<a_E=A_{Y,B}(E)\le1\), possibly none. There is a projective birational morphism \(Y'\to Y\) from a rationally factorial variety extracting exactly \(\mathcal S\), with effective klt crepant boundary.
\end{proposition}
\begin{proof}

Take the marked resolution \(f:W\to Y\) of \hyperref[res:i2-negativity]{Lemma~\ref*{res:i2-negativity}} displaying these orders with \(F=\sum f_EE\) positive on all exceptional primes and \(-F\) relatively ample. Use \(F=0\) for an identity.

Take small rational \(\delta>0\) with \(\delta f_E<a_E\) on every exceptional prime and a diluted transverse effective \(G\sim_{\mathbb Q,Y}-\delta F\) after base twist. With sums over exceptional primes set
\[
 \Lambda=B_W^{\rm str}+
 \sum_{E\in\mathcal S}(1-a_E+\delta f_E)E+
 \sum_{E\notin\mathcal S}E+G .
\]
This is SNC with \hyperref[formula:M2]{(M2)} supplied by \(G\), and
\[K_W+\Lambda\sim_{\mathbb R,Y}
 \sum_{E\notin\mathcal S}(a_E-\delta f_E)E.\tag{M4}\label{formula:M4}\]
Floor-supported scaling over \(Y\) contracts only unchosen primes. At nefness negativity kills the transform of \hyperref[formula:M4]{(M4)}'s right side. Thus \(Y'\to Y\) extracts exactly \(\mathcal S\), including the empty case giving a small rational factorialization. The actual crepant boundary \(B_{Y'}^{\rm str}+\sum_{\mathcal S}(1-a_E)E\) is effective klt. Only negative-floor flips entered.
\end{proof}

\subsection{The stopping rule on a smooth source}\label{BG-chap-effective-the-stopping-rule-on-a-smooth-source}

\begin{lemma}[A strict nef model from a smooth SNC source]\label{res:i2-stopping}
Let \(W/U\) be projective with \(W\) smooth over \(k\), boundary \(B\), \(K_W+B\sim_{\mathbb R,U}M\ge0\) and \(B+M\) of SNC support. Assume each prime of \(M\) off the floor occurs in \(B\), and some relatively ample rational \(G\le B\) shares no component with the floor or \(M\). Under the inputs of \hyperref[BG-chap-effective-statement-and-induction-inputs]{§I.2.1} there is a strict mark \(W\dashrightarrow Y\) with nef transform, rationally factorial dlt target and generic isomorphisms at all target lc centres matching old strata.
\end{lemma}
\begin{proof}
Induct on the number of primes of \(M\) off the floor. At zero use floor-supported scaling, each contracted prime gaining strictly in discrepancy at its own step.

Write \(M=M_{\rm fl}+M_{\rm out}\) and take the first \(\alpha>0\) for which \(B+C,\ C=\alpha M_{\rm out}\), gains a floor component. Induction on \(B+C,M+C\) starts the procedure at \(s=1\). Write \(D_t=K_W+B+tC\), with transform \(D_{Y,t}\). At each start or restart require the strict mark and lc-centre condition at its initial parameter. Each contracted source prime \(P\) has gap
\[
 g_P(t)= A_{Y,B_Y+tC_Y}(P)-(1-b_P-tc_P)
\]
of slope \(c_P-\operatorname{ord}_P C_Y\). Gaps with \(c_P=0\) cannot decrease as \(t\) decreases. At nef \(D_{Y,t}\) their nonnegativity for all contracted \(P\) gives \hyperref[formula:M1]{(M1)}. Descend to the larger of the nef threshold (zero if \(D_{Y,0}\) nef) and the first zero of a previously positive gap. In a tie stop at the gap before any step, even at zero. Ignore the zero of a newly contracted floor prime at its own wall since its gap is positive just below. Finish at zero if all gaps are positive.

At an ordinary positive threshold \(u\) take an unscaled negative step since
\(D_{Y,0}\sim_{\mathbb R,U}(M_{\rm fl})_Y+\alpha^{-1} C_Y\).
Generic lc isomorphisms and ample \(G\) give \hyperref[formula:M2]{(M2)} for the unscaled pair. The step adds \(1-t/u\) times its unscaled graph difference for \(0\le t\le u\), preserving gaps at \(u\) and weakly increasing them below. Any newly contracted prime is an unscaled floor with \(c_P=0\) and positive gap below \(u\). For every smaller parameter the step is negative, preserving dlt and generic lc isomorphisms. Lowering parameters can only remove lc centres by effectivity and rational factoriality. Repeated walls need no dlt assertion on the far side at the wall itself. Special termination by \hyperref[res:i2-special]{Proposition~\ref*{res:i2-special}} from each segment's initial upper endpoint, rescaled to one, gives finiteness.

At a gap stop \(t=v\), previously positive gaps persisted across each step, so \(v\) lies strictly below the initial endpoint and the last wall crossed. Thus the target is dlt. Every returning prime has \(c_P>0\) and
\[
 0<A_{Y,B_Y+vC_Y}(P)=1-b_P-vc_P<1.\tag{M5}\label{formula:M5}
\]
The bounds use \(v<1\), \(b_P+c_P\le1\) and \(b_P>0\). Lower the floor slightly to obtain klt retaining \hyperref[formula:M5]{(M5)}'s strict bounds. Extract exactly these primes by \hyperref[res:i2-extraction]{Proposition~\ref*{res:i2-extraction}}. Restoring the boundary with coefficients \(b_P+vc_P\) gives crepancy at \(v\).

Near any generic lc centre the old pair is smooth with reduced SNC boundary, so orders whose centres contain that point have integral discrepancies. This excludes the returning primes. Over this rationally factorial open the extraction is an isomorphism by ample pushdown. Crepancy and the unchanged generic SNC loci give dlt. The mark extracts no prime from \(W\), the remaining gaps are positive and the transform of \(G\) satisfies \hyperref[formula:M2]{(M2)}. Restart, or finish if \(v=0\). Each returned prime belongs to the finite support of \(C\) and can never again be lost, since divisorial steps contract only unscaled floors. This proves termination and strictness.
\end{proof}

\begin{proof}[Proof of {\hyperref[res:i2-effective]{Proposition~\ref*{res:i2-effective}}}]\phantomsection\label{prf:i2-effective}
Use \hyperref[res:i2-extraction]{Proposition~\ref*{res:i2-extraction}} with the empty list for a small crepant rational factorialization. Relative bigness means a relatively ample part plus effective Weil remainder up to relative real linear equivalence. It persists under birational contractions between rationally factorial models by subtracting a small multiple of the strict transform of an ample target member from that part. For a small modification of a nonfactorial source dominate the pushforward of such a member by a large very ample multiple after base twist, using ideal generation. Transform the effective difference, splitting real ample classes into positive rational-class sums. Base twists absorb vertical poles through images missing the generic image.

Write \(D\sim_{\mathbb R,U}M\ge0\), available by bigness in the first case. For small \(\epsilon>0\), \(\Delta+\epsilon M\) is klt and big in either case. Apply a Kodaira presentation to a small fraction, keeping the rest, and split off a smaller rational ample part to get \(\Delta+\epsilon M\sim_{\mathbb R,U}B+A\) with \(B\) klt containing every prime of \(M\), \(A\) rational relatively ample.

Take \(h:W\to X\) a marked resolution, with \(-F\) relatively ample over \(X\) as above. Take \(G\sim_{\mathbb Q,U}h^*A-\delta F\) relatively ample, effective and diluted transverse to all markings for sufficiently small rational \(\delta>0\). With \(G_X=h_*G\) one has \(h^*G_X=G+\delta F\), by pushing forward the equivalence and pulling back the same principal functions and base divisors. For \[
 B_W=B^{\rm str}_W+\sum_{\rm exc}E+G,\qquad
 L=K_X+B+G_X\sim_{\mathbb R,U}(1+\epsilon)D
\] one has the equality \[K_W+B_W=h^*L+J,\qquad
 J=\sum_{\rm exc}(A_{X,B}(E)-\delta f_E)E>0\tag{M6}\label{formula:M6}\] on all exceptional primes, with \(J=0\) if there are none. Thus \((X,B+G_X)\) is klt. The effective representative \((1+\epsilon)h^*M+J\) has exactly the required support properties. Apply \hyperref[res:i2-stopping]{Lemma~\ref*{res:i2-stopping}}.

On a common graph subtract the pullback of \(J\) from the effective difference for \(W\dashrightarrow Y\). The result is anti-nef over \(X\) with effective pushforward there, hence effective. No \(h\)-exceptional prime can survive on \(Y\) by \hyperref[formula:M6]{(M6)}. This compares \(L\) to its transform with error exceptional over \(Y\), positive on contracted \(X\)-primes. Rescale by \(1+\epsilon\), cancelling relative principal terms, for strict \hyperref[formula:M1]{(M1)} also before small modification. Discrepancy comparison gives klt.

\textbf{Real semiampleness.} Around the klt big boundary of the nef transform of \(L\), take a small rational polytope in that locus on fixed support. At rational points rationalize the Kodaira presentation in its finite linear equations, retaining effectivity and ampleness. Thus \hyperref[formula:M2]{(M2)} gives finitely many negative extremal rays at each vertex. Their union tests nefness throughout by rational inequalities. Thus combine rational nef adjoints, semiample by \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=3}{LB, Corollary 1.4}. The positive combination of polarizations on the Stein image of the product map is ample by restriction and finite pullback. Absorb principal and base terms for \(D_Y\). In the big case the image has full generic fibre dimension by the ample plus effective presentation, hence is birational by Stein, giving the log canonical model.
\end{proof}

\begin{corollary}[Flips of given klt small contractions]\label{res:i2-flip}
Under the induction inputs of \hyperref[BG-chap-effective-statement-and-induction-inputs]{§I.2.1}, let \((X,\Delta)\) be a klt pair of dimension \(d\) with effective real boundary and real Cartier \(D=K_X+\Delta\). Given a projective small contraction \(X\to Z\) with \(Z\) normal quasi-projective and \(-D\) relatively ample, a flip exists. For an elementary contraction from a rationally factorial source the positive side is rationally factorial of relative rank one.
\end{corollary}
\begin{proof}
Apply the big case of \hyperref[res:i2-effective]{Proposition~\ref*{res:i2-effective}} over \(Z\). All classes are big over a birational base by ample subtraction and generic sections for rational classes, then rational decomposition. Neither mark extracts or contracts a prime since every source prime maps to one on \(Z\). Thus \(X^+\to Z\) is small with ample actual transform \(K_{X^+}+\Delta^+\) by the prime test, klt by \hyperref[formula:M1]{(M1)}. For an elementary contraction from a rationally factorial source \hyperref[res:i2-ray]{Lemma~\ref*{res:i2-ray}} gives rational factoriality and rank one on the positive side.
\end{proof}

\topic{5--10}{Nonvanishing with an ample reserve}
\subsection{Precise reduction and scalar fields}\label{BG-chap-face-precise-reduction-and-scalar-fields}\label{BG-chap-face}

\begin{proposition}[Relative nonvanishing for big boundaries (N)]\label{res:i2-nonvanishing}
Assume \hyperref[res:i2-effective]{Proposition~\ref*{res:i2-effective}} including the big-adjoint case for small klt perturbations, small rational factorializations and marked resolution over every normal quasi-projective base and algebraically closed field of the chosen characteristic. Use LB §§3--4. At fixed total dimension \(d\) induct on generic fibre dimension \(n\). Use resolutions through \(d\), curves over algebraically closed fields and volumes on the arithmetic generic fibre. For a projective \(X^d\to U\) and a klt pair \((X,\Delta)\) with relatively big boundary and pseudo-effective real Cartier adjoint \(D=K_X+\Delta\) over \(U\), one has \(D\sim_{\mathbb R,U}M\ge0\). Hence \(D\) has the strict model and semiample transform of \hyperref[res:i2-effective]{Proposition~\ref*{res:i2-effective}}.\prooflater{i2-nonvanishing}
\end{proposition}
The proof concludes in \hyperref[BG-chap-projection-dependency-and-boundary-check]{§I.2.20}.

\begin{lemma}[Reduction to the arithmetic generic fibre]\label{res:i2-stein}
Let \(X\to U\) be projective between normal varieties with \(U\) quasi-projective, and let \(K\) be the field of the dominant Stein image. A real Cartier divisor \(D\) on \(X\) is pseudo-effective over \(U\) if and only if \(D_K\) is pseudo-effective. Real linear effectivity over \(K\) implies real linear effectivity over \(U\).
\end{lemma}
\begin{proof}
Real linear effectivity over \(K\) uses finitely many principal functions on the original variety. Clear negative vertical terms by ample base pullbacks through their images missing the generic image, using finiteness of the Stein image over its image. For a klt adjoint with relatively big boundary this last implication allows us to apply \hyperref[res:i2-effective]{Proposition~\ref*{res:i2-effective}} on the original base. Relative numerical triviality restricts by spreading test curves flatly over an open and specializing degrees to closed fibres. Hence pseudo-effectivity restricts by continuity. Conversely, given generic pseudo-effectivity, add any positive multiple of a relatively ample Cartier divisor. Reserve half and represent the rest effectively on the generic fibre by approximating in the effective cone with ample error, a positive sum of rational ample classes admitting effective representatives. Take closures and make the same vertical correction. For \(n=0\) the generic fibre is a point.
\end{proof}

On smooth projective \(X\) over \(k\) mapping to a projective compactification \(U\) of an open of the Stein image, seek numerical effectivity over \(K\) of
\[D=K_X+B+A, \qquad B\ge0\ \text{SNC},\quad
             \lfloor B\rfloor=0,\quad A|_{X_K}\ \text{ample}.\tag{N1}\label{formula:N1}\]
Here \(X_K=X\times_U\operatorname{Spec}K\). As in the proof of \hyperref[res:i2-effective]{Proposition~\ref*{res:i2-effective}} take a small rational factorialization and retain a relatively ample summand \(A_0\) with klt remainder \(B_0\). On a resolution \(p:X\to X_0\) take \(A=p^*A_0-\delta F\) for \(F\) effective exceptional with \(-F\) ample over \(X_0\). Small \(\delta>0\) and positive log discrepancies allow exceptional boundary coefficients just below one with
\[
 K_X+B+A=p^*(K_{X_0}+B_0+A_0)+E,\qquad E\ge0\ \text{exceptional}.
\]
Repeat after completion or resolving maps. SNC is needed only near \(X_K\), retaining all horizontal coefficients. Push linear effectivity back.

\begin{lemma}[From numerical to linear effectivity]\label{res:i2-linear}
Under the inputs of \hyperref[BG-chap-face-precise-reduction-and-scalar-fields]{§I.2.5}, if \(D\) in \hyperref[formula:N1]{(N1)} satisfies \(D_K\equiv M\ge0\), then \(D_K\) is real linearly equivalent to an effective divisor.
\end{lemma}
\begin{proof}
Extend \(M\) by closure. Over a dense open \(A+M-D\) is ample by generic restriction. Choose a diluted representative \(G\) preserving klt with \(B\) by rational ample decomposition. Trivialize base twists by shrinking and apply \hyperref[res:i2-effective]{Proposition~\ref*{res:i2-effective}} to \(K_X+B+G\sim_{\mathbb R}M\) there. On \(X_K\) this differs numerically by zero from the original adjoint with a klt representative of \(A\). Since the rationally factorial target extracts no prime, numerical pushforward in that proof gives identical graph differences and nef original transform generically.

To spread numerical triviality of real Cartier \(L\), the integral geometric generic reduction (\(K\) relatively algebraically closed in the common function field) descends over a finite extension. Spread with flat geometrically integral fibres surjecting onto the original fibres after extension and shrinking. For ample \(H\), \(H^{n-1}L=0\) and, if \(n\ge2\), \(H^{n-2}L^2=0\) persist by constancy of intersections.

These tests suffice on singular integral geometric reductions. Use degree for curves, and for surfaces the index theorem on a resolved normalization with pulled-back positive-square class. For \(n>2\) cut through any integral curve \(\Gamma\) by \(n-2\) general members of \(|\mathcal I_\Gamma(mH)|\), \(m\) sufficiently divisible. The moving system on the blowup is very ample, so Bertini gives one irreducible surface off \(\Gamma\). Its closure contains \(\Gamma\) since \(n-2\) equations cannot isolate its generic point in local dimension \(n-1\). The cycle is a positive multiple of this surface, so both tests vanish there. Apply the surface case. Degrees descend by lifting curves.

Discarding vertical support spreads the graph equality, giving nef klt transform with big boundary over a dense open. Apply real semiampleness in the proof of \hyperref[res:i2-effective]{Proposition~\ref*{res:i2-effective}} and pull back sections with effective graph error, giving real linear effectivity on \(X_K\), also for nearby perturbations retaining the ample reserve.
\end{proof}

We may enlarge \(k\) to uncountable transcendence degree before forming the numerical space. On the extended generic fibre effectivity in a fixed Cartier presentation plus a signed principal combination imposes finitely many rational linear inequalities with both sets of coefficients variable. In a large rational box combine rational solutions. For each, existence of a section after clearing descends by flat base change. Recombine over \(K\).

\subsection{Elementary volume comparisons}\label{BG-chap-face-elementary-volume-comparisons}

Throughout the argument with an ample reserve, intersection, numerical equivalence, and volume without further qualification are over \(K\). Set \[
             V=N^1(X_K)_{\mathbb R},\qquad C=\overline{\mathrm{Eff}}(X_K).
\] By regularity of \(X_K\), classes extend to \(X\) by closure. Fix very ample \(H\) on \(X\). Then \(H^{n-1}>0\) on \(C\setminus\{0\}\) with compact unit slice. Indeed if \(H^{n-1}M=0\) for \(M\in C\) and \(n\ge2\), perturb one ample factor in both directions to get \(H^{n-2}ML=0\) for every \(L\). Apply the preceding index test, or degree for curves. Numerical equivalence ascends and descends under field extension, and intersections on the geometric reduction carry the generic length by projection formula.

\begin{lemma}[Volume of a difference of nef classes]\label{res:i2-volume}
On \(X_K\) of dimension \(n>0\), for nef real \(P,Q\),
\[\operatorname{vol}(P-Q)\ \ge\ P^n-nP^{n-1}Q.\tag{N2}\label{formula:N2}\]
\end{lemma}
\begin{proof}
Use the limsup of section dimensions divided by \(m^n/n!\) for integral classes. For very ample integral classes subtract \(m\) copies of a member of \(Q\). A second member avoiding its associated points injects intermediate restrictions into that of \(mP\). Compare leading coefficients and use homogeneity and continuity. The same slicing gives local Lipschitz continuity on rational boxes. Use finitely many very ample directions. Dominate both signs of each generator by \(aH\) with very ample difference, so all intermediate restrictions inject into those of \(O(m)H\) by general members. Bounded shifts cost \(O(m^{n-1})\), so divisible degrees suffice.
\end{proof}

Volume increases weakly under effective addition, with equality for exceptional additions to birational pullbacks from normal targets by prime tests. Dominant generically finite projective pullback scales by full field degree. Bound the direct image of the structure sheaf on both sides by sums of fixed twists of generic rank using generically independent sections and the dual construction. Twists preserve leading terms. Extend by continuity. Numerical invariance follows by adding arbitrarily small ample errors to rational numerically trivial differences in both signs and rationality of the numerical kernel. Positive volume is equivalent to bigness. For a rational class of positive volume, the same slicing leaves a section after subtracting one very ample member in some divisible degree. For a real class approximate from below with small ample error. The converse follows by monotonicity.

\begin{lemma}[A supporting functional for the volume]\label{res:i2-functional}
For a nearby big class \(x\) in the setting of \hyperref[formula:N1]{(N1)}, \(n>0\), the semiample part of the big-adjoint model defines a linear functional \(\ell_x\) nonnegative on \(C\), with \(\ell_x(x)=1\). It gives the upper estimate \hyperref[formula:N3]{(N3)} for other such big classes and the lower estimate \hyperref[formula:N4]{(N4)} in each fixed direction.
\end{lemma}
\begin{proof}
The ample reserve realizes any nearby big \(x\in V\) as a klt adjoint over an open. By the big-adjoint case on a common model \(p:W\to X,\ q:W\to Y_x\) write
\[
                 p^*x=P_x+E_x,\qquad E_x\ge0,\qquad
                 P_x=q^*x_Y,\quad q_*E_x=0,
  \] where \(x_Y\) is big semiample, \(Y_x\) rationally factorial and the mark extracts no prime. We use representatives chosen in an affine family, absorbing principal functions into the nef part. In particular \(\operatorname{vol}(x)=P_x^n\). Define \[
              \ell_x(J)=\frac{P_x^{n-1}p^*J}{P_x^n}.
  \] It is nonnegative on \(C\), \(\ell_x(x)=1\), and for any other eligible big \(y\) \[\big(\operatorname{vol}(y)/\operatorname{vol}(x)\big)^{1/n}
             \le\ell_x(y).\tag{N3}\label{formula:N3}\] Indeed on a common model drop the nonnegative intersection with \(E_y\) and apply the mixed intersection inequality to the two nef parts. The latter follows by log concavity of mixed intersections from the surface index theorem, first cutting with sufficiently divisible ample factors and then taking limits. For \(n=1\) use degree. For any fixed \(J=J_1-J_2\) with \(J_i\) nef, \hyperref[formula:N2]{(N2)} of \hyperref[res:i2-volume]{Lemma~\ref*{res:i2-volume}} applied to \(P_x+u p^*J_1\) and \(u p^*J_2\) gives \[\operatorname{vol}(x+uJ)\ \ge\
        \operatorname{vol}(x)(1+nu\ell_x(J))+O_x(u^2)
                 \qquad (u\downarrow0).\tag{N4}\label{formula:N4}\]
On higher models \(\ell_x\) assigns zero to primes exceptional over \(X\), as the mixed intersection prescription does since they are exceptional over \(Y_x\). Vertical primes on the compactification also have degree zero.
\end{proof}

\subsection{A supporting functional that detects systems of height zero}\label{BG-chap-face-a-supporting-functional-that-detects-systems-of-height-zero}

For non-big \(D\in C\), \(ct^n\le v(t)=\operatorname{vol}(D+tH)\le Ct\) on \(0<t\le1\) by monotonicity and Lipschitz continuity. Constants may depend on the geometry. Put \(b=\sup\{a:v(t)=O(t^a)\}\in[1,n]\), \(a=b-1/2\). Since \(v(t)/t^a\to0\), minimizing on expanding compact intervals gives \(t_i\downarrow0\) with
\[v(k_0t_i)/v(t_i)\ge k_0^a\qquad(1\le k_0\le1/t_i).\tag{N5}\label{formula:N5}\]
For the functionals of \hyperref[res:i2-functional]{Lemma~\ref*{res:i2-functional}}, pass to a subsequential limit \(\alpha=\lim_i t_i\ell_{D+t_iH}\), nonnegative on \(C\), killing \(D\), with \(0<\alpha(H)\le1\). Normalization gives the upper bound and compactness by interiority of \(H\). Use \hyperref[formula:N3]{(N3)},\hyperref[formula:N5]{(N5)} at \(k_0=2\) for positivity. Keep degree zero on exceptional and vertical primes.

\begin{lemma}[A system of degree zero and effectivity (N.1)]\label{res:i2-zero-map}
In the induction of \hyperref[BG-chap-face-precise-reduction-and-scalar-fields]{§I.2.5} on generic fibre dimension, let \(D\) in \hyperref[formula:N1]{(N1)} be pseudo-effective and non-big over \(K\). Use the limit \(\alpha=\lim_i t_i\ell_{D+t_iH}\) selected by \hyperref[formula:N5]{(N5)}. If a dominant rational map \(f:X\dashrightarrow Z\) over \(U\) with \(\dim Z>\dim U\) has \(\alpha(J)=0\) for the movable trace \(J\) of a very ample system on a projective model of \(Z\), then \(D_K\) is real linearly equivalent to an effective divisor. The trace pushes the free pullback down from a resolved graph. Any free system giving a generically finite map suffices, since a multiple dominates a very ample divisor up to linear equivalence.
\end{lemma}
\begin{proof}

Resolve as \(p:W\to X,\ f_W:W\to Z\) over the open of \hyperref[formula:N1]{(N1)}, replacing \(Z\) by a smooth higher model if necessary by the same dominance argument. Denote its polarization by \(J_Z\). Take \(D_W=p^*D+E_W\) as in \hyperref[BG-chap-face-precise-reduction-and-scalar-fields]{§I.2.5} with ample reserve and effective exceptional error. Restrict the numerical limit of effective classes on \(W_K\) to the generic fibre over the Stein image of \(W\to Z\), spreading test curves over \(K\) as in \hyperref[BG-chap-face-precise-reduction-and-scalar-fields]{§I.2.5}. The converse of \hyperref[res:i2-stein]{Lemma~\ref*{res:i2-stein}} in \hyperref[BG-chap-face-precise-reduction-and-scalar-fields]{§I.2.5} gives pseudo-effectivity over \(Z\). By smaller generic fibre dimension take a good model \(Y\) extracting no prime, with semiample contraction \(g:Y\to T\), \(L\) ample over \(Z\), absorbing base terms. Work on the actual generic fibre over \(U\). On a common graph suppressing projections,
\[
 p^*D+E'\sim_{\mathbb R}g^*L+F',\quad E'\ge0\ \text{exceptional over }X,\quad F'\ge0\ \text{exceptional over }Y\text{ by \hyperref[formula:M1]{(M1)}}.\tag{N6}\label{formula:N6}
\]
Retain the principal terms in transferring systems. Numerical pushforward to rationally factorial \(Y\) preserves pseudo-effectivity, giving it for \(g^*L\). We give descent to \(T\) below.

By \hyperref[formula:N6]{(N6)}, \(\alpha(J)=0\) and semiampleness of \(g^*(L+cJ_Z)\) for \(c\gg0\), \(\alpha(g^*L)=0\). Hence every very ample \(G\) on \(T\) has degree-zero pullback. Write \(J_X\) for its trace and \(r=\dim Y-\dim T\). With fixed positive constants for all small \(s,t>0\),
\[\begin{aligned}
 v(t)&\le C_1 t^r\operatorname{vol}_T(L+C_2tG),\\
 \operatorname{vol}(D+tH+sJ_X)&\ge c_1t^r\operatorname{vol}_T(L+sG)
                                    \qquad (s,t>0).
\end{aligned}\tag{N7}\label{formula:N7}\]
Write \(q\) for the graph projection to \(Y\). For \(R=p^*(D+tH)+E'\),
\[
 v(t)=\operatorname{vol}(R)\le\operatorname{vol}_Y(q_*R)
 \le\operatorname{vol}_Y(g^*L+tA_Y)
\]
with \(A_Y\) very ample dominating \(q_*p^*H\) up to linear equivalence. The first inequality holds for rational Cartier combinations by pushing sections with the same functions in common divisible degrees. Approximate \(R\) itself in a finite Cartier presentation and use continuity on both models, since \(Y\) is rationally factorial.

Choose \(r+1\) members of \(|A_Y|\) projecting finitely on the generic \(g\)-fibre. On their graph the excess over the pullback of \(\mathcal O_{\mathbb P^r}(1)\) is effective vertical, bounded by a pullback of \(C_2G\) up to linear equivalence. For the lower bound project by \(r+1\) members of \(H\) generically finitely together with the map to \(T\). Indeed on a graph the generic fibre over \(T\) has image of dimension \(r\) under the system from \(X\), and the infinite field \(K\) suffices for both general projections. The pullback of \(J_X\) dominates the free pullback of \(G\). Add \(E'\) without changing volume and drop \(F'\). Both bounds follow by generically finite pullback from \(T\times\mathbb P^r\), with product volume the base volume times \(\binom nr t^r\) by the section formula, including \(r=0\). The upper projection works for any real Cartier \(L\). If \(g^*L\) is pseudo-effective then \(g^*L+tA_Y\) is big, hence so is \(L+C_2tG\) for all small \(t>0\). This gives descent even on singular \(T\).

If \(L\) were not big, \hyperref[formula:N7]{(N7)} and the Lipschitz estimate would give \(b\ge r+1\). Taking \(s=C_2k_0 t_i\) and comparing the two bounds at \(t_i\) and \(k_0t_i\) gives \[
 \frac{\operatorname{vol}(D+t_iH+C_2k_0t_iJ_X)}{v(t_i)}
             \ge (c_1/C_1)k_0^{\,b-1/2-r}.
\] For each fixed \(k_0\) the upper bound from \hyperref[formula:N3]{(N3)} tends to one, since \(\alpha(J_X)=0\). Taking \(k_0\) large contradicts this inequality. Thus \(L\) is big, and \hyperref[formula:N6]{(N6)} gives real linear effectivity by pushing down to \(X\).
\end{proof}

\subsection{Why it suffices to consider interiors of exposed faces}\label{BG-chap-face-why-it-suffices-to-consider-interiors-of-exposed-faces}

\begin{proposition}[Numerical effectivity inside an exposed face (N.2)]\label{res:i2-face}
Under the induction hypotheses of \hyperref[BG-chap-face-precise-reduction-and-scalar-fields]{§I.2.5}, suppose \(\alpha\ge0\) on \(C,\ \alpha(H)=1\) and \(D\) as in \hyperref[formula:N1]{(N1)} lies in the relative interior of \(F=C\cap\ker\alpha\). Then \(D_K\) is numerically equivalent to an effective real divisor.
\end{proposition}
\begin{proof}
For \(d=1\) use degree. If \hyperref[formula:N8]{(N8)} fails, take a trace \(J\) there with \(\alpha(J)=0\). Relative interior gives \(D-\epsilon J\in C\) for small \(\epsilon>0\). In \hyperref[BG-chap-face-optimizing-the-volume-on-a-transverse-slice]{§I.2.9}, induction on generic fibre dimension and \hyperref[formula:N6]{(N6)}--\hyperref[formula:N7]{(N7)} then give linear effectivity. In the remaining case, using only the hypotheses above and \hyperref[formula:N8]{(N8)}, \hyperref[res:i2-decomposition]{Proposition~\ref*{res:i2-decomposition}} and \hyperref[res:i2-projection]{Proposition~\ref*{res:i2-projection}} force the last field to be \(K\). Hence \(D_K\equiv N\ge0\) by \hyperref[formula:N11]{(N11)}.
\end{proof}

To deduce the general case from \hyperref[res:i2-face]{Proposition~\ref*{res:i2-face}}, normalize the functional of \hyperref[BG-chap-face-a-supporting-functional-that-detects-systems-of-height-zero]{§I.2.7} and perturb \(A\) for nearby \(D'\in\operatorname{ri} F\). By that proposition, \hyperref[res:i2-linear]{Lemma~\ref*{res:i2-linear}} in \hyperref[BG-chap-face-precise-reduction-and-scalar-fields]{§I.2.5} and \hyperref[res:i2-effective]{Proposition~\ref*{res:i2-effective}} take a good model over a dense open. If its semiample image has positive dimension over \(U\), the trace of a very ample system on a projective compactification over \(U\) has degree zero by domination by a multiple of the transformed adjoint on the generic fibre and effective graph difference. Apply \hyperref[res:i2-zero-map]{Lemma~\ref*{res:i2-zero-map}} to \(D\).

Otherwise \(D'\) transforms to numerical zero over \(K\), hence so does \(D\) by pointedness and \(D'-\epsilon D\in C\) for small \(\epsilon>0\). The graph difference for \(D\) is pseudo-effective exceptional over the rationally factorial target, hence effective. Indeed subtract from effective approximations the pullbacks of their pushforwards. These effective pullbacks tend numerically to zero, hence coefficientwise by ample degree. Remaining exceptional coefficients converge by numerical independence from negativity in both signs. Push to \(X\) for numerical effectivity.

\subsection{Optimizing the volume on a transverse slice}\label{BG-chap-face-optimizing-the-volume-on-a-transverse-slice}

To prove \hyperref[res:i2-face]{Proposition~\ref*{res:i2-face}}, take any such \(\alpha\). If \(\alpha(J)=0\) for a map as in \hyperref[res:i2-zero-map]{Lemma~\ref*{res:i2-zero-map}}, relative interior gives \(D-\epsilon J\in C\) for small \(\epsilon>0\). Repeat \hyperref[formula:N6]{(N6)}. Since \(p^*J\) dominates the free pullback of \(J_Z\), \(g^*(L-\epsilon J_Z)\) is pseudo-effective on \(Y_K\). Descend by the upper projection in \hyperref[formula:N7]{(N7)} and interpolate with \(L+cJ_Z\) ample, \(c\gg0\), to get bigness of \(L\). Thus \hyperref[formula:N6]{(N6)} suffices. Henceforth assume
\[\begin{gathered}
 \text{Every intermediate field of positive transcendence degree over }K\\
 \text{has strictly positive }\alpha\text{-degree on the trace of a very ample class.}
\end{gathered}\tag{N8}\label{formula:N8}\]
These subfields of \(k(X)\) are finitely generated by completing transcendence bases and using finiteness of the remaining algebraic degree.

\begin{lemma}[Maximizing volume on transverse slices]\label{res:i2-transverse}
For \(D\) in the relative interior of \(F=C\cap\ker\alpha\) as in \hyperref[res:i2-face]{Proposition~\ref*{res:i2-face}}, with \hyperref[formula:N8]{(N8)}, volume maximizers \(x_t\) on the slices defined below converge to \(D\). Along a dyadic sequence \(t\downarrow0\), the functionals \(\ell_t=\ell_{x_t}\) and the values \(h_t=\ell_t(H)\) satisfy \hyperref[formula:N9]{(N9)}.
\end{lemma}
\begin{proof}
Let \(L_0=\operatorname{span}_{\mathbb R} F\), choose a complement \(W_0\) of \(L_0\) in \(\ker\alpha\) and take \[
    V(t)=\max\{\operatorname{vol}(x):x\in C\cap(D+tH+W_0)\},
                \qquad x_t=D+tH+w_t
\] at a maximizer. The slices for \(0\le t\le1\) are bounded since rescaling an unbounded sequence would give a nonzero point of \(C\cap W_0\). At zero the only point is \(D\), so \(w_t\to0\). For \(t>0\) the competitor \(D+tH\) forces \(x_t\) big. Since \(x_t-tH\) is not big, uniform Lipschitz continuity gives \(V(t)=O(t)\). Hence \(V(2t)\ge\sqrt2 V(t)\) along some dyadic sequence tending to zero, else iteration violates the linear bound.

Along this sequence write \(\ell_t=\ell_{x_t},\ h_t=\ell_t(H)\). Applying \hyperref[formula:N4]{(N4)} in both directions gives \(\ell_t(W_0)=0\). By \hyperref[formula:N3]{(N3)} for \(x_t,x_{2t}\) and the identity \(1=\ell_t(D)+t h_t\), \[(2^{1/(2n)}-1)/t\ \le h_t\le 1/t,\qquad
       R_t:=\ell_t-h_t\alpha\ \text{is bounded in }V^\vee .\tag{N9}\label{formula:N9}\] For boundedness use \(R_t(H)=R_t(W_0)=0\), \(0\le\ell_t(D)\le1\), and \(D\pm\delta J\in F\) for each fixed \(J\in L_0\) and small \(\delta>0\).
\end{proof}

\begin{lemma}[Uniform comparison on the movable cone]\label{res:i2-movable}
Along the sequence of \hyperref[res:i2-transverse]{Lemma~\ref*{res:i2-transverse}}, let \(\mathcal M\) be the closed cone generated by Cartier systems without fixed primes on \(X_K\). For \(\alpha_t=\ell_t/h_t\),
\[\alpha_t\ \longrightarrow\ \alpha,\qquad
    \alpha_t(M)\ge(1-o(1))\alpha(M)\quad\text{uniformly for }M\in\mathcal M.\tag{N10}\label{formula:N10}\]
\end{lemma}
\begin{proof}
Normalize \(H^{n-1}M=1\). For a scaled moving system take its nef free part \(M^\circ\) on a common resolution. It pushes to \(M\) and \(P_{x_t}^{n-1}M^\circ\le P_{x_t}^n\ell_t(M)\). If \(ns\ell_t(M)<1\), \hyperref[formula:N2]{(N2)} makes \(P_{x_t}-sM^\circ\) big. Push down and add the fixed part for \(x_t-sM\in C\), so \(s\le H^{n-1}x_t\). Thus \(\ell_t\) has a uniform positive lower bound on this slice by linearity and closure. On the intersection with \(F\) so does \(R_t\). Compactness and \hyperref[formula:N9]{(N9)} give \(R_t\ge0\) on a common neighbourhood. Elsewhere \(\alpha\) is bounded away from zero, \(R_t\) bounded below. Divide by \(h_t\) for \hyperref[formula:N10]{(N10)}, even for varying determinants.
\end{proof}

\subsection{The systems to be descended}\label{BG-chap-face-the-systems-to-be-descended}

\begin{definition}[Trace and degree of a system of tuples]\label{res:i2-trace}
For a nonzero rational tuple \(\mathbf u=(u_0,\ldots,u_l)\) on a normal projective model set
\(\operatorname{tr}(\mathbf u)=-\sum_P\min_i\operatorname{ord}_P(u_i)P\).
There is no fixed prime and frame changes add principal divisors. On the normalized graph and each higher model, recomputing the trace from the tuple gives the free pullback of \(\mathcal O(1)\). On curves generically in the domain take the induced degree on the normalization. Allow finite positive real sums of tuples in the actual field.
\end{definition}

\begin{lemma}[Limits of the fixed and moving parts]\label{res:i2-limit}
For \(D\) and \(\alpha\) as in \hyperref[res:i2-face]{Proposition~\ref*{res:i2-face}}, take \(s_j\downarrow0\). The fixed parts \(N_j\) of the big-adjoint models for \(D+s_jH\) increase on a common finite support. They and the traces of the semiample systems in the sense of \hyperref[res:i2-trace]{Definition~\ref*{res:i2-trace}} satisfy \hyperref[formula:N11]{(N11)} over \(K\).
\end{lemma}
\begin{proof}
For \(s_j\downarrow0\) take the semiample systems \(Q_j\) of the big-adjoint models for \(D+s_jH\). Over \(K\),
\(\operatorname{tr}_X Q_j\sim_{\mathbb R}D+s_jH-N_j\)
with \(N_j\ge0\) the graph difference pushed to \(X_K\). Every effective representative of \(D+s_jH\) up to real linear equivalence dominates it by pushforward to the rationally factorial target and pullback with identical marking. For each prime on \(X_K\), choose semiample representatives avoiding the generic point of its centre on the target to attain the minimum. Adding a general multiple of \(H\) at smaller parameter shows \(N_j\) increases. Its nested supports have size \(\le\dim V\), since a numerically trivial combination of contracted primes pulls back to an exceptional divisor over the target, zero by negativity in both signs. Ample degree bounds coefficients. By nonnegativity on \(C\),
\[
 N_j\longrightarrow N\ge0,\qquad
 \operatorname{tr}_X Q_j\longrightarrow P=D-N\text{ numerically},\qquad
 \alpha(P)=\alpha(N)=0.\tag{N11}\label{formula:N11}
\]
Regard these tuples on the projective total space.
\end{proof}

\topic{11--13}{Frobenius slopes and spaces of maps}
\subsection{Asymptotic restriction at a fixed polarization}\label{BG-chap-slopes-asymptotic-restriction-at-a-fixed-polarization}\label{BG-chap-slopes}

Use \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=6}{LB, Set-up 3.1, Definition--Lemma 3.3 and Lemmas 3.5, 3.7--3.8}. On a normal projective variety over an algebraically closed field of positive characteristic fix an additive real Weil degree vanishing on principal divisors and nonnegative on effective ones. For torsion-free \(E\) of rank \(r\), \(q=p^e\), let \(P_q(E)\) be the Harder--Narasimhan polygon of \(F^{e*}E\) modulo torsion. Scaling ordinates by \(1/q\) gives limit \(P_\infty(E)\) with extreme slopes \(M(E),m(E)\), depending only on codimension one.

\begin{lemma}[Restriction of limiting slope polygons (N.3)]\label{res:i2-restriction}
Let \(W\) be smooth projective of dimension \(l\ge2\) over an algebraically closed field of positive characteristic. For a torsion-free sheaf \(E\) on \(W\) and a very ample \(J\), let \(S_h\in|hJ|\) be the geometric generic hypersurface. With \(J,J|_{S_h}\) as polarizations, along \(h=2^j\)
\[h^{-1}P_\infty(E|_{S_h})\ \longrightarrow\ P_\infty(E).\tag{N12}\label{formula:N12}\]
Successively choosing degrees gives arbitrary simultaneous accuracy on smooth complete intersection curves for finitely many sheaves.
\end{lemma}
\begin{proof}

Replace \(E\) by its reflexive hull. A generic cut avoids the associated points of the cokernel, so the restricted inclusion stays injective with cokernel in codimension at least two. The restricted hull is torsion-free by depth. Ordinary filtration terms at strict geometric vertices descend to the parameter field. For saturated term \(P\) with quotient \(Q\) the slope gap kills the Quot tangent \(\operatorname{Hom}(P,Q)\), giving finite separable residue extension, trivial by uniqueness. Algebraically closed extension preserves ordinary polygons since a violation specializes with rank and Hilbert polynomial after finite type descent. Apply this to each Frobenius pullback.

Write \(P_{h,q}=P_q(E|_{S_h})\). Then
\[P_{2h,q}\le 2P_{h,q}.\tag{N13}\label{formula:N13}\]
Specialize the generic member of \(|2hJ|\) along an independent general pencil direction to two transverse independent general members of \(|hJ|\). At a strict vertex of rank \(a\) intersect the generic saturated kernel with the ambient \(F^{e*}E\) on the family over the pencil DVR. The ambient sheaf is flat and locally free off codimension two on each branch. The quotient is parameter torsion-free, hence flat, so the special kernel injects. Rank \(a\) persists at each component generic point by freeness of the quotient over the total space DVR there.

Saturate on the branches to obtain \(P_1,P_2\) with fibres \(U_1,U_2\) at generic double points. Cut by \(l-2\) independent general members of \(|J|\) avoiding associated components of successive cokernels to preserve injections. These miss branch defects, giving \(h^2J^l\) distinct nodes. The two general equations form a regular sequence on the ambient sheaf along their intersection, giving the usual branch exact sequence. The special kernel injects into the sum of saturated restrictions with matching ambient values, losing at least \(\dim(U_1+U_2)\ge a+\mathbf1_{U_1\ne U_2}\) per node. Cancelling \(a\) against the correction to \(a\chi(\mathcal O)\), constancy of Hilbert polynomial gives
\[
 P_{2h,q}(a)\le\deg P_1+\deg P_2-\#\{\text{nodes with }U_1\ne U_2\}.\tag{N14}\label{formula:N14}
\]
Each degree is \(\le P_{h,q}(a)\). Equal endpoint totals after scaling and concavity give \hyperref[formula:N13]{(N13)}.

Thus \(h^{-1}P_{h,\infty}\) decreases dyadically to a polygon \(P\ge P_\infty(E)\), the lower bound by restricting fixed filtrations. At a strict vertex \(a\) of \(P\) of gap \(\delta>0\), \(P_{h,\infty}\) has gap \(\ge h\delta/2\) eventually.

On \(S_h\) there is an embedding of the cotangent bundle in copies of \(\mathcal O_{S_h}((h+c)J)\) for \(c\) independent of \(h\). Use \(\Omega_{S_h}^1=\bigwedge^{l-2}T_{S_h}\otimes\omega_{S_h}\), the inclusion of the tangent bundle into \(T_W|_{S_h}\), and adjunction. Put \(A_h=(h+c)hJ^l\). For every integer \(j\) between zero and \(r\) \[
       0\le qP_{h,\infty}(j)-P_{h,q}(j)\le j(r-1)A_h/(p-1).
\] For the upper bound apply LB, Lemma 3.7, to the ordinary semistable factors at \(q\). Intersecting a subsheaf of each further Frobenius pullback with the pulled back filtration bounds each rank contribution by its factor slope plus \((r-1)A_h/(p-1)\), after dividing by the additional Frobenius degree. Filling the ranks in decreasing order proves the assertion.

Fix \(L\gg0\) depending on the gap and fixed data, \(Lh\le q\le pLh\). For \(u=h,2h\) the ordinary gap at \(a\) for each \(p\)-power \(q'\ge q\) is at least \(\delta q'u/2-2a(r-1)A_u/(p-1)\ge\delta q'u/4>A_u\). Thus the rank \(a\) term descends from \(pq'\) to \(q'\). Indeed its second fundamental form for the canonical connection vanishes by the gap and cotangent embedding. The generic graph matrix therefore has \(p\)-th power entries by vanishing differentials. Saturate for descent in codimension one. Comparing with the pullback of the rank \(a\) term at \(q'\) proves equality of scaled ordinates, hence \(P_{u,q}(a)=qP_{u,\infty}(a)\).

The slack in \hyperref[formula:N13]{(N13)} at \(a\) is \(o(qh)=o(h^2)\). A different generic subspace would lose at least the ordinary gap by projection to the quotient by the filtration term. Thus both \(P_i\) in \hyperref[formula:N14]{(N14)} are the ordinary terms. Generic disagreement on the double incidence would lose all \(h^2J^l\) nodes. Indeed the incidence of two hypersurfaces through a point is a product of projective bundles over \(W\), hence integral. A proper closed complement misses the generic pair or has smaller-dimensional fibre, missed by the cuts, also for \(l=2\).

Therefore the Grassmannian point is equal on two independent tuples of hypersurface parameters over \(k(W)\), so descends to \(k(W)\). Saturate in \(F^{e*}E\) on \(W\). Degree scales by \(h\) on the generic hypersurface by subbundle inclusion off codimension two. Thus \(h^{-1}P_{h,\infty}(a)\le P_\infty(E)(a)\) for large dyadic \(h\). Equality of limits at strict vertices and endpoints gives \hyperref[formula:N12]{(N12)} by concavity. Iterate for curves.
\end{proof}

\subsection{Moving curves for a boundary degree}\label{BG-chap-slopes-moving-curves-for-a-boundary-degree}

\begin{proposition}[Moving curves approximating degrees and slopes]\label{res:i2-curves}
For \(d\ge2\) use \(\alpha\) from \hyperref[formula:N9]{(N9)}--\hyperref[formula:N10]{(N10)} by pushforward on each smooth projective birational \(W\to X\). There is a net of smooth projective curves \(C_i\) over algebraically closed extensions of \(k\), with \(c_i\to+\infty\), whose generic points map to that of \(X\) over \(k\). Every rational map from \(X\) to a projective target then induces a morphism from \(C_i\). For the lift \(u_i:C_i\to W\) one has \(\deg u_i^*J/c_i\to\alpha(J)\) for each fixed divisor \(J\) and
\[
 \limsup_i M(u_i^*E)/c_i\le M_\alpha(E)\tag{N15}\label{formula:N15}
\]
for each fixed bundle \(E\) on \(W\). If \(M_\alpha(E)<0\) this excludes nonzero sections on all Frobenius pullbacks for late \(i\).
\end{proposition}
\begin{proof}

Order finite test lists by enlargement, improving accuracy and raising lower bounds on \(c_i\). For late \(t\) in \hyperref[formula:N9]{(N9)} take a smooth projective model \(W_i\) mapping to \(U\), dominating the tests and resolving the systems of \(P_{x_t}\). Their free part extends to a positive real sum \(\widehat P_t\) of generated systems. To approximate \(\alpha_t\) on tests from above on all effective divisors, for \(b=\dim U\) and very ample \(H_U\) expand
\[
 \frac{(\widehat P_t+\lambda H_U+J')^{d-1}}
  {\binom{d-1}{b}\lambda^b (H_U^b)\, P_{x_t}^n h_t}.
\]
Take \(\lambda\) large, \(J'\) arbitrarily small ample making the sum rational ample. The term with \(b\) base factors and no \(J'\) gives \(\alpha_t\) by projection using the full generic fibre cycle. All other terms are nef products tending to zero. Replace the rational ample class by a very ample multiple adjusting the scalar, writing \(\gamma_i\) for this degree. For a point take \(H_U^0=1\).

For a test bundle \(E\) choose \(J\) making \(E^\vee(J)\) generated and include \(J\) among the tests. For a saturated rank \(a\) subsheaf \(S\) of the \(q\)-Frobenius pullback on \(W_i\), the class \[
                              qaJ-c_1(S)
\] is effective on \(W_i\) and its pushforward to \(X_K\) is movable. Indeed the minors of the inclusion into a sum of copies of \(\mathcal O(qJ)\) generate at every prime, since the embedding of the bundle is locally split and a saturated inclusion splits over a discrete valuation ring. Passing to the common codimension-one points of \(X\) retains this property. By domination, \hyperref[formula:N10]{(N10)} of \hyperref[res:i2-movable]{Lemma~\ref*{res:i2-movable}}, and the computation of \(\alpha\) on the saturation on \(W\) of the same generic subspace, \[\frac{\gamma_i(c_1(S))}{qa}
  \le (1-\epsilon_t)M_\alpha(E)
                  +\gamma_i(J)-(1-\epsilon_t)\alpha(J),\quad
                           \epsilon_t\longrightarrow0.\tag{N16}\label{formula:N16}\] This is uniform in \(q\). Apply \hyperref[res:i2-restriction]{Lemma~\ref*{res:i2-restriction}} to the test bundles and the fixed very ample polarization on \(W_i\). Divide curve degrees by the product of successive geometric generic cutting degrees and incorporate the scalar of \(\gamma_i\) in \(c_i\). Increase the last degree to meet the prescribed lower bound. Incidence dominance gives the generic point over \(k\), proving \hyperref[formula:N15]{(N15)}. For \(d=1\), \hyperref[res:i2-face]{Proposition~\ref*{res:i2-face}} follows directly by degree.
\end{proof}

\subsection{Intermediate fields with few deformations}\label{BG-chap-slopes-intermediate-fields-with-few-deformations}

\begin{lemma}[Intermediate fields with few deformations]\label{res:i2-few}
For the curves of \hyperref[res:i2-curves]{Proposition~\ref*{res:i2-curves}} and an intermediate field \(K\subseteq F\subseteq k(X)\) with projective \(k\)-model \(Z\), let \(v_i:C_i\to Z\) be the induced maps. Work over the algebraically closed constant field of \(C_i\), with relative \(q=p^e\) Frobenius \(F_i^e:C_i^{(-e)}\to C_i\) from the inverse twist. Put
\[b_{i,e}(Z)=\dim_{v_iF_i^e}\operatorname{Mor}(C_i^{(-e)},Z),\qquad
 b(Z)=\limsup_i\limsup_{e\to\infty}\frac{b_{i,e}(Z)}{p^e c_i}.\tag{N17}\label{formula:N17}\]
Say \(F\) has few deformations if \(b(Z)=0\) on some projective model. This property passes to higher models and finite extensions inside \(k(X)\), and holds for \(K\).
\end{lemma}
\begin{proof}
Local dimensions are bounded above by tangent dimensions and, for smooth targets, below by Euler characteristics. Composition with a generically finite morphism has zero-dimensional fibres here since a lift is determined by its generic value in a finite fibre, even after extension and reduction. Thus the property passes to higher models and finite field extensions by normalization. It holds for \(K\) since degree \(a\) maps in a projective embedding are determined by \(2a+1\) evaluations by coordinate minors and \(\deg v_i^*H_U=o(c_i)\).
\end{proof}

\begin{lemma}[Equidimensional graphs and deformation dimensions]\label{res:i2-equidimensional}
For any intermediate field \(K\subseteq F\subseteq k(X)\) in the setting of \hyperref[res:i2-few]{Lemma~\ref*{res:i2-few}}, there is a smooth projective model \(Z\) mapping to \(U\), dominating any prescribed model, with
\[\text{Each prime on }X\text{ horizontal over }Z\text{ or dominating a prime on }Z.\tag{N18}\label{formula:N18}\] Then \(b(Z')=b(Z)\) for each projective birational \(Z'\to Z\).
\end{lemma}
\begin{proof}
Over a dense open take the flat projective graph in the product with \(X\). Resolve the graph closure of the classifying map to the Hilbert scheme of \(X\), including the map to \(U\). The pulled-back universal family is integral by flatness and generic integrality, hence is the graph. Flatness bounds fibre dimensions above and cuts by parameters of the smooth base bound each component below. These bounds persist on the normalization \(V\) by finiteness and the same cuts. Equidimensionality and \(V\to X\) birational give \hyperref[formula:N18]{(N18)}.

Here \(b(Z)\) is unchanged under projective birational \(Z'\to Z\). Represent the inverse by a projective tuple without fixed prime. Its base divisor \(B_i\) on \(C_i\) has degree \(o(c_i)\), induced by an exceptional divisor on a fixed principalization over \(X\) by \hyperref[formula:N18]{(N18)}. On a maximal local component at \(v_iF_i^e\) fix the restriction to \(2qB_i^{(-e)}\), costing \(\le2q\dim Z\deg B_i\) dimensions by smoothness. On the reduced resulting family divide by \(qB_i^{(-e)}\). The divided tuple generates at the original map, hence nearby by properness. The curves still meet the isomorphism open, so reducedness gives a lift through the closed graph to \(Z'\). Dividing by \(qc_i\) gives equality, hence a common positive lower bound on resolutions of finite lists if \(F\) fails the property.
\end{proof}

Set \(\beta(J)=\alpha(f^*J)\) on a graph of \(f:X\dashrightarrow Z\). By \hyperref[formula:N18]{(N18)} this degree uses only horizontal or divisorial tests on \(X\), is nonnegative on effective and zero on principal divisors. Strict transforms retain their degrees and new exceptional primes have degree zero. Rational pullback of a torsion-free sheaf, extended reflexively from the big open of bundle pullback, preserves degree. Use \hyperref[BG-chap-slopes-moving-curves-for-a-boundary-degree]{§I.2.12} on a fixed resolved graph for curve approximations.

\begin{lemma}[Canonical degrees and slope pullback (N.4)]\label{res:i2-pullback}
With \(\beta(J)=\alpha(f^*J)\) for \(f:X\dashrightarrow Z\) as above, suppose \(F\) has few deformations, and take a smooth projective \(Z\) satisfying \hyperref[formula:N18]{(N18)} over a model witnessing this property. Then for every finite purely inseparable morphism \(\rho:Z\to Z'\) to a normal variety we have \[\beta(\rho^*K_{Z'})\ge0.\tag{N19}\label{formula:N19}\] Here pure inseparability refers to the function field extension. Use the Weil pullback in codimension one. If \(F\) is of maximal transcendence degree among fields with few deformations containing a prescribed such field, and is relatively algebraically closed in \(k(X)\), then \[P_{\infty,\alpha}(f^*E)=P_{\infty,\beta}(E)\tag{N20}\label{formula:N20}\] for all torsion-free sheaves on \(Z\).
\end{lemma}
\begin{proof}

Factor the \(p^a\)-Frobenius of \(Z\) through \(\rho\), with finite second map to \(Z^{(p^a)}\). Resolve \(Z'\) isomorphically over its smooth locus. Lifted maps have normalized canonical degree tending to \(\beta(\rho^*K_{Z'})\) since errors over codimension two are exceptional over \(X\) by \hyperref[formula:N18]{(N18)} and finiteness. If negative, smooth deformation theory and Riemann--Roch after precomposition by \(p^e\)-Frobenius give dimension \(\ge c p^e c_i+(\dim Z)(1-g(C_i))\) for fixed \(c>0\) and all late \(i\). Composition to \(Z^{(p^a)}\) preserves dimension and untwisting gives \hyperref[formula:N17]{(N17)} at \(e+a\). Taking the Frobenius limit first contradicts \(b(Z)=0\) by the lower bound \(c/p^a\).

For \hyperref[formula:N20]{(N20)}, the pullback polygon dominates by pulling back the generic filtrations and saturating. If there were strict excess, it would occur at some strict vertex of the upper limiting polygon since the endpoints agree. For some sufficiently large fixed \(q_0=p^{e_0}\) there is an ordinary saturated term \(S\) in the corresponding Frobenius pullback on \(X\), with torsion-free quotient \(Q\), satisfying \[
 m_\alpha(S)> M_\alpha(Q),\qquad
        \deg_\alpha S>q_0 P_{\infty,\beta}(E)(\operatorname{rank}S).
\] Indeed the ordinary gap grows linearly in \(q_0\) while LB, Lemma 3.7, on fixed \(X\) gives error independent of \(q_0\). Make \(F^{e_0*}E\) a bundle modulo torsion on a higher \(Z_1\) by closing the locally free quotient in a Grassmannian, unchanged at original height-one points. Close the rational subspace map from \(X\) in its relative Grassmannian to obtain \(Y\). On a fixed smooth model over \(X\) carrying the map, the Grassmannian tangent bundle over \(Z_1\) pulls back to \(\operatorname{Hom}(S,Q)\) at all original prime tests. LB, Lemmas 3.5 and 3.8, give negative maximal limiting slope. Saturations of the same generic subspace agree at these tests, and the extra primes have degree zero. By \hyperref[formula:N15]{(N15)} the relative tangent to maps over those to \(Z_1\) vanishes for every Frobenius test on all late curves. Maps to \(Y\) form a closed subspace, hence the fibres there are zero-dimensional. Thus \(b(Y)=0\), also after normalization.

By maximality and relative algebraic closedness \(k(Y)=F\). The subspace descends to the generic point of \(Z\). Its saturation pulls back with unchanged degree by the DVR comparison in \hyperref[formula:N18]{(N18)}, yet that degree is bounded by the ordinary ordinate on \(Z\), hence by \(q_0 P_{\infty,\beta}(E)(\operatorname{rank}S)\). This proves \hyperref[formula:N20]{(N20)}.
\end{proof}

\topic{14--18}{Descent of linear systems of small degree}
\subsection{One family of rational curves}\label{BG-chap-quotient-one-family-of-rational-curves}\label{BG-chap-quotient}

\begin{lemma}[Rational curves of vanishing limiting degree]\label{res:i2-family}
For \(K\subseteq F\subseteq k(X)\) with smooth \(Z\) as in \hyperref[formula:N18]{(N18)}, suppose there are systems \(Q_j\) in \(F\) with
\[[\operatorname{tr}_X Q_j]\to P\quad\text{over }K.\tag{N21}\label{formula:N21}\]
Here \(P\) is the limit in \hyperref[formula:N11]{(N11)}. Suppose \(b(Z)>0\) on every model of \(F\). After passing to a subsequence there is a dominant \(u:B\times\mathbb P^1\dashrightarrow Z\) with \(B\) integral of dimension \(\dim Z\). Its generic line is nonconstant in \(Z\), constant over \(U\) and has \(Q_j\)-degrees \(e_j\to0\).
\end{lemma}
\begin{proof}
Start at \(k(X)\) by \hyperref[formula:N11]{(N11)}. We use this family to descend to \(F_0\supseteq K\) of smaller transcendence degree.

By \hyperref[formula:N18]{(N18)},\hyperref[formula:N21]{(N21)},\hyperref[formula:N11]{(N11)}, \(\beta(\operatorname{tr}_Z Q_j)=\alpha(\operatorname{tr}_X Q_j)\to0\). Pass to a subsequence bounded by \(2^{-2j}\). Resolve the first \(m\) systems with generated parts \(Q_j^\circ\) and take
\(A_m=J_Z+mH_U+\sum_{j=1}^m2^jQ_j^\circ\)
for very ample \(J_Z\). This nef degree on lifted curves divided by \(c_i\) has limit bounded independently of \(m\), the base term contributing zero. By \hyperref[res:i2-equidimensional]{Lemma~\ref*{res:i2-equidimensional}} in \hyperref[BG-chap-slopes-intermediate-fields-with-few-deformations]{§I.2.13} for some late \(i\) and arbitrarily large \(q=p^e\) the map from \(C_i^{(-e)}\) has degree \(\le C q c_i\) in a family of dimension \(\ge\delta q c_i\), with \(C,\delta>0\) independent of \(m\).

Apply Jovinelly--Lehmann--Riedl \cite{JLR}, \href{https://arxiv.org/pdf/2509.08065v2\#page=2}{Lemma~2.1} and \href{https://arxiv.org/pdf/2509.08065v2\#page=3}{Proposition~2.2} to an irreducible locally closed family from this fixed smooth projective curve over an algebraically closed field, in arbitrary characteristic. Take \(a\) the floor of its dimension divided by \(1+\dim Z\), \(a\ge3\) for large \(q\), so \(2g-2+a>0\). After extension fix images of \(a\) independent generic marks, costing at most \(a\dim Z\) dimensions. In the evaluation argument of Lemma 2.1 we work on the fixed marked source. Any positive-dimensional reduced family of distinct maps has positive-dimensional evaluation image at a general additional point, since otherwise two general maps in one positive-dimensional irreducible component would agree at the generic point. The stable marked source has finite automorphism group. Lemma 2.1 on an \(a\)-dimensional piece gives \(a\) disjoint rational trees contracted under stabilization. Following each from its mark to the first nonconstant component gives a curve through the marked image. Nefness and total degree give one of \(A_m\)-degree \(\le Cqc_i/a\le C_0:=2C(1+\dim Z)/\delta\). Its mark projects to the generic point of \(Z\) over \(k\), so the projection stays nonconstant. Normalization of the image does not increase degrees.

For \(m>C_0\) this curve is constant over \(U\), of \(J_Z\)-degree \(\le C_0\) and \(Q_j\)-degrees \(\le C_0 2^{-j}\) for \(j\le m\). These tests are closed on the finite type space of maps from \(\mathbb P^1\) of positive bounded \(J_Z\)-degree sending zero to the generic point of \(Z\). Base degree is locally constant. The mark prevents identical vanishing of each tuple of forms. A lower bound on common factor degree is closed by projectivity of the factor space. Positive sums involve finitely many possible integral degrees. By Noetherianity all tests hold at one closed point over \(k(Z)\). Spread with its mark to get dominant \(u:B\times\mathbb P^1\dashrightarrow Z\) with \(B\) integral of dimension \(\dim Z\), generic line nonconstant, constant over \(U\), of \(Q_j\)-degrees \(e_j\to0\).
\end{proof}

\subsection{The field detected by generic paths}\label{BG-chap-quotient-the-field-detected-by-generic-paths}

\begin{lemma}[Generic endpoints of a path over the smaller field]\label{res:i2-paths}
For the family of \hyperref[res:i2-family]{Lemma~\ref*{res:i2-family}} identify \(F=k(Z)\subset M(t)\) by \(u\), \(M=k(B)\). Then \(F_0=F\cap M\) contains \(K\), is relatively algebraically closed in \(F\) since \(M\) is so in \(M(t)\), and has smaller transcendence degree by nonconstancy. Take a projective model \(Z_0\) over \(U\).

An edge joins \(u(t),u(t')\) for \(t,t'\) independent over \(M\). Paths concatenate finitely many edges in a common extension field, allowing different embeddings of \(M(t,t')\). All endpoints agree over \(F_0\). Some path has endpoints generic in the reduction of the dominant part of \(Z\times_{Z_0}Z\).
\end{lemma}
\begin{proof}

Maximize \(\operatorname{trdeg}(k(a,b)/k(a))\) over endpoint pairs and let \(R\) be the irreducible locus of such \((a,b)\) over \(k\) on affine charts. Base change the first coordinate by \(k(a)\hookrightarrow M(t)\). Each generic component lifts to the full path by faithful flatness of field extension. Adjoin an independent \(t'\). The locus of \((u(t'),b)\) contains \(R\) by specializing \(t'=t\), so equals \(R\) by maximality. Thus the generic point of each first pullback component, still generic after adjoining the independent \(t'\), lies in the second pullback. Interchanging \(t,t'\) identifies the two pullbacks of the generic first-coordinate fibre after geometric reduction over \(M(t,t')\).

For a fixed monomial order the reduced Gröbner basis of the ideal of that geometric fibre has coefficients in \(F^{\mathrm{perf}}\) by invariance under automorphisms over \(F\). Their images agree in \(M(t,t')^{\mathrm{perf}}\). Raising to a common \(p\)-power gives equality in independent variables, so the powered coefficients belong to \(F\cap M=F_0\). The powered equations hold at \(b\), generic over \(F_0\), hence on the generic \(Z_0\)-fibre. The reverse inclusion follows from agreement over \(F_0\). Relative algebraic closedness gives geometric irreducibility up to reduction, proving the claim without separability.
\end{proof}

\subsection{An estimate for the two ends of an edge}\label{BG-chap-quotient-an-estimate-for-the-two-ends-of-an-edge}

\begin{lemma}[A uniform bound for differences of endpoint traces]\label{res:i2-ends}
Fix a normal projective model of a finitely generated common field carrying a path as in \hyperref[res:i2-paths]{Lemma~\ref*{res:i2-paths}} and dominating all edge products \(\overline B\times\mathbb P^1\times\mathbb P^1\), with \(\overline B\) a normal projective model of \(M\). The endpoint traces of \(Q_j\) differ up to real linear equivalence by
\[\sum_{\lambda=1}^h a_{\lambda j}D_\lambda,\qquad |a_{\lambda j}|\le C e_j,\tag{N22}\label{formula:N22}\]
with fixed primes and constant.
\end{lemma}
\begin{proof}

Write each tuple on an edge as forms over \(M\) of degree \(m\) without common zero. At a prime order \(v\) subtract the minimum coefficient order. In affine coordinates both evaluations then have minimum order zero if the centre on the product is generic or a prime other than infinity. Over the generic point of \(\overline B\) use absence of common zeros, over its primes use independent residue coordinates. Only finitely many primes have centre of codimension at least two by flatness over a dense open. It remains to bound errors at fixed exceptional or infinity orders.

For \(g=\sum g_\ell T^\ell\in M[T]\) of degree at most \(m\) and \(z=t,t'\),
\[\left|v(g(z))-\min_\ell v(g_\ell)\right|\le C_v m\qquad(g\ne0).\tag{N23}\label{formula:N23}\]
Extend \(v\) over \(\overline M\). If trivial on \(M\), at most one \(c\in\overline M\) has \(v(z-c)>0\). Otherwise the residue field of \(M(z)\) has transcendence degree one over that of \(M\). Indeed any nontrivial restriction of a prime order to a finitely generated subfield is divisorial up to positive integral multiple. Residue transcendence degree drops by at most the extension transcendence degree by lifting independent residues, with reverse bound from adjoining an element of nonzero value. Choose \(A(z)/D(z)\) of value zero with transcendental residue, \(A,D\in M[T]\). For \(v(z-c)>v(z)\) we have \(v(c)=v(z)\) and
\[
 v(A(z)-A(c))\ge v(z-c)+\min_{j\ge1}\{v(A_j)+(j-1)v(z)\},
\]
trivially for constant \(A\), and similarly for \(D\). Arbitrarily large \(v(z-c)\) would give \(A(c)/D(c)\) the transcendental residue, impossible by algebraicity. Thus \(v(z-c)-\min(0,v(c))\) is uniformly bounded in both signs by this upper bound and the valuation law. Factor \(g\) and apply Gauss multiplicativity of the minimum coefficient valuation for \hyperref[formula:N23]{(N23)}. Minimize over tuple entries, the two frame changes contributing principal divisors, and sum with positive weights over the path for \hyperref[formula:N22]{(N22)}.
\end{proof}

\subsection{Passing to the smaller field}\label{BG-chap-quotient-passing-to-the-smaller-field}

\begin{proposition}[Descent of the limiting trace to a smaller field]\label{res:i2-descent}
Under the hypotheses of \hyperref[res:i2-family]{Lemma~\ref*{res:i2-family}}, take \(F_0=F\cap k(B)\) as in \hyperref[res:i2-paths]{Lemma~\ref*{res:i2-paths}}. There are systems in \(F_0\) whose traces on \(X\) have the same numerical limit \(P\) over \(K\) as in \hyperref[formula:N21]{(N21)}.
\end{proposition}
\begin{proof}
Write \(L=k(X)\), \(r=\operatorname{trdeg}_{F_0}F>0\). Cut a projective model of \(Z\to Z_0\) by \(r\) independent very ample hyperplanes with generic parameters \(A\) in the product \(\mathcal A\) of dual projective spaces. The incidence is a product of projective bundles over \(Z\), so its field \(E\) is purely transcendental over the cut-point copy of \(F\), finite of degree \(h>0\) over \(F_0(A)\) by generic fibre dimension and degree. The algebra \(E\otimes_{F_0(A)}L(A)\) is a nonzero localization of \(E\otimes_{F_0}L\), whose spectrum is irreducible by \hyperref[BG-chap-quotient-the-field-detected-by-generic-paths]{§I.2.15} and pure transcendence of \(E/F\). Thus it has a unique prime. With residue field \(L'\) and length \(\lambda\), \(h=\lambda[L':L(A)]\). The inclusion \(F\otimes_{F_0}F\hookrightarrow E\otimes_{F_0}L\) induces an injection of the reductions, since nilpotence is reflected by an injection. The reduced target is a domain and still embeds after this localization. Thus the two points give the generic pair of \hyperref[BG-chap-quotient-the-field-detected-by-generic-paths]{§I.2.15}. Realize a path over a finitely generated extension by tensoring over the pair's field and choosing a prime.

For each tuple \(\mathbf u=(u_l)\) in a system of \(F\) let \({\cal N}(\mathbf u)\) be the tuple of coefficients in the variables \(Y_l\) of \[
                   \operatorname{Norm}_{E/F_0(A)}
                              \left(\sum_l Y_l u_l\right).
\] Consider these rational functions on \(X_{k(A)}\) through the inclusion of \(F_0(A)\). Let \(X'\) be the normalization of \(X_{k(A)}\) in \(L'\), with finite map \(\nu\). At every prime the equality of Weil divisors is \[\operatorname{tr}_{X_{k(A)}}{\cal N}(\mathbf u)
                      =\lambda\,\nu_*\operatorname{tr}_{X'}(\mathbf u).\tag{N24}\label{formula:N24}\] The determinant norm commutes with base change to \(L(A)\) and becomes the \(\lambda\)-th power of the field norm by a composition series of the finite local algebra. Gauss valuations in the independent \(Y_l\) compute minimum coefficient orders at each DVR and all prolongations. Each prolongation is Gauss since the residues of the \(Y_l\) stay independent over the algebraic residue extension, whose degree is unchanged by adjoining them. The DVR length formula weights each order above by the full residue degree, giving \hyperref[formula:N24]{(N24)} without division in the field.

Fix a normal projective \(k\)-model of the common extension dominating all edge products and mapping to \(\mathcal A\) and \(X\). Its normal generic fibre over \(\mathcal A\) maps to \(X'\) by normality. Restrict \hyperref[formula:N22]{(N22)} of \hyperref[res:i2-ends]{Lemma~\ref*{res:i2-ends}} to that fibre, intersect with a fixed very ample class to the relative dimension over \(X'\), of generic degree \(b>0\), then push to \(X'\). For any tuple in \(L'\) this gives \(b\) times its trace class. Indeed above each prime the minimum-order definition gives the DVR pullback, components over higher codimension push to zero, and the projection formula applies to these Cartier intersections modulo rational equivalence. Pushing by \(\nu\) now gives \(b[L':L(A)]\) times the original trace for the first endpoint and \(b/\lambda\) times the norm trace for the second by \hyperref[formula:N24]{(N24)}. Hence
\[[\operatorname{tr}_{X_{k(A)}} Q_j]-
          h^{-1}[\operatorname{tr}_{X_{k(A)}}{\cal N}(Q_j)]
                      =\sum_\ell d_{\ell j}[E_\ell],
                     \qquad \max_\ell |d_{\ell j}|\to0,\tag{N25}\label{formula:N25}\] up to real linear equivalence for fixed finitely many divisors. Take norms termwise with the original weights.

Specialize separately for each \(j\). Spread the tuple, trace on smooth \(X_{k(A)}\), comparison divisors and principal functions over an open in \(\mathcal A\). After accounting for the trace the base locus retains codimension at least two after shrinking by properness and fibre dimension. Close the primes and discard vertical errors, so general specialization preserves actual traces and \hyperref[formula:N25]{(N25)}. The fixed comparison classes are numerically constant on a connected open by algebraic equivalence, also on \(X_K\). The norm coefficients now lie in \(F_0\). Dividing weights by \(h\) gives \hyperref[formula:N21]{(N21)} without a common open or resolution of parameter or path spaces.
\end{proof}

\subsection{The last field and a numerical decomposition}\label{BG-chap-quotient-the-last-field-and-a-numerical-decomposition}

\begin{proposition}[A numerical decomposition over the last field]\label{res:i2-decomposition}
Assume the hypotheses of \hyperref[res:i2-face]{Proposition~\ref*{res:i2-face}}, \(d\ge2\) and \hyperref[formula:N8]{(N8)}. A sequence of systems with trace limit \(P\) as in \hyperref[res:i2-limit]{Lemma~\ref*{res:i2-limit}} can be taken in a field \(F\) satisfying the maximality and relative algebraic closedness hypotheses of \hyperref[res:i2-pullback]{Lemma~\ref*{res:i2-pullback}}. For \(F=K\) one has \(D\equiv N\ge0\) over \(K\). Otherwise \(\beta\ne0\) and the numerical decomposition \hyperref[formula:N27]{(N27)} holds on the regular generic fibre \(W_K\) of a resolution \(W\to V\) of the normalized graph of \(X\dashrightarrow Z\) for a choice of \(Z\) as in \hyperref[formula:N18]{(N18)}, with \(W\) smooth over \(k\).
\end{proposition}
\begin{proof}
Iterate \hyperref[res:i2-descent]{Proposition~\ref*{res:i2-descent}} from §§\hyperref[BG-chap-quotient-one-family-of-rational-curves]{I.2.14}--\hyperref[BG-chap-quotient-passing-to-the-smaller-field]{I.2.17} until the field has few deformations, since transcendence degree drops and \(K\) has that property. Choose an overfield in \(k(X)\) of maximal transcendence degree with few deformations, enlarging by finite relative algebraic closure. Reading the last tuples in this \(F\) preserves their traces on \(X\). If \(F=K\), their traces vanish numerically on \(X_K\), so \(D\equiv N\) by \hyperref[formula:N11]{(N11)}, proving \hyperref[res:i2-face]{Proposition~\ref*{res:i2-face}}. Otherwise \(\beta\ne0\) by \hyperref[formula:N8]{(N8)}. Take \(Z\) as in \hyperref[formula:N18]{(N18)} dominating a witnessing model with normalized equidimensional graph \(X\xleftarrow{h} V\xrightarrow{g} Z\). For \(M_j=\operatorname{tr}_Z Q_j\), equidimensionality and smoothness of \(Z\) give trace \(g^*M_j\) on \(V\). Thus
\[h^*(\operatorname{tr}_X Q_j)-g^*M_j\ge0
                      \qquad\text{and is }h\text{-exceptional}.\tag{N26}\label{formula:N26}\]
Indeed the tuple consists of regular sections of its trace on \(X\), and on \(V\) one subtracts their common divisorial vanishing. Sum with positive weights.

Over \(K\), \hyperref[formula:N21]{(N21)} and effectivity of the class of \(g^*M_j\) bound the ample degree of \hyperref[formula:N26]{(N26)}, with fixed finite possible support. Thus \(g^*M_j\) is bounded numerically and so is \(M_j\) by lifting curves. Take a subsequential limit \(M\) on \(Z_K\) and coefficientwise limit of the exceptional errors. The latter is real Cartier by closedness of the Cartier subspace on fixed support. Its pullback remains effective by decomposing in the rational cone of effective Cartier combinations as in \hyperref[formula:M3]{(M3)}. On a smooth projective resolution \(W\to V\), with maps \(p:W\to X,\ f:W\to Z\), this gives
\[
 p^*D\equiv f^*M+N',\qquad N'\ge0,\quad
 \alpha(N')=\beta(M)=0\tag{N27}\label{formula:N27}
\]
on the actual generic fibre over \(U\). Here \(N'\) is the pulled-back limit error plus \(p^*N\), and the degrees follow from \hyperref[formula:N11]{(N11)}, \hyperref[formula:N18]{(N18)} and \hyperref[formula:N26]{(N26)}. In particular \(\beta\) factors through numerical classes on \(Z_K\) by pullback to \(W_K\) and numerical pushforward to regular \(X_K\) by negativity. Extend \(M\) by real Cartier representatives on \(Z\) and \(N'\) by closure, since vertical divisors have degree zero.
\end{proof}

\topic{19--20}{Adjoint projection}
\subsection{An inequality with poles}\label{BG-chap-projection-an-inequality-with-poles}\label{BG-chap-projection}

\begin{proposition}[Adjoint projection with poles]\label{res:i2-projection}
Under the hypotheses of \hyperref[res:i2-decomposition]{Proposition~\ref*{res:i2-decomposition}}, the case \(F\ne K\) is impossible, even with horizontal errors in \hyperref[formula:N27]{(N27)}.
\end{proposition}
\begin{proof}
In the case \(F\ne K\) of \hyperref[res:i2-decomposition]{Proposition~\ref*{res:i2-decomposition}} keep \(\alpha,\beta\ne0\) and \hyperref[formula:N18]{(N18)}--\hyperref[formula:N20]{(N20)}, allowing horizontal errors in \hyperref[formula:N27]{(N27)} and indeterminacy of \(X\dashrightarrow Z\). On a smooth marked model over \(W\) take a klt adjoint as in \hyperref[BG-chap-face-precise-reduction-and-scalar-fields]{§I.2.5} with unchanged \(M\),
\[K_W+B_W+A_W\equiv f^*M+N_W\quad\text{over }K,\qquad
 N_W\ge0,\qquad \alpha(N_W)=\beta(M)=0.\tag{N28}\label{formula:N28}\]
Include the exceptional correction in \(N_W\). Near the generic \(U\)-fibre \(B_W\ge0\) is SNC with coefficients below one and \(A_W\) ample there. Use horizontal closures. Subtract a small multiple of a very ample class on \(Z\) from \(M\), then approximate in fixed presentations by rational \(B',N',M'\) retaining supports and bounds for \(B_W,N_W\) with
\[\beta(M')<0,\qquad
 f^*M'-K_W-B'+N'\quad\text{ample over }K.\tag{N29}\label{formula:N29}\]
Extend generators of a sufficiently divisible multiple \(r\) of this ample class on the generic \(U\)-fibre by a common base twist absorbed into \(M'\). The twist has degree zero and gives generation along the generic \(Z\)-fibre, allowing \(p\mid r\).

Put \(T=(\operatorname{Supp}N')_{\rm red}\). Choose finitely many open charts on the smooth \(k\)-variety \(W\) covering its generic \(Z\)-fibre, with étale coordinates \(x_j\) over \(k\) including the local components of \(B'\). The absolute forms \(\lambda_\sigma=\bigwedge_{j=1}^d d\log x_j\) are fixed by Cartier. Choose \(J\ge0\) Cartier making them sections of \(\omega_W(J)\) on \(W\). For \(i,a\in\mathbb Z_{\ge0}\) put
\[
 V_{i,a}=f_*\mathcal O_W(iJ+aT),\qquad W_a=f_*\omega_W(J+aT).
\]
These are torsion-free. For nonzero coherent subsheaves \(P_0\) respectively,
\[m_\beta(P_0)\le i\alpha(J),\qquad m_\beta(P_0)\le\alpha(K_W+J).\tag{N30}\label{formula:N30}\]
Indeed evaluation is generically nonzero and regular at all prime tests from \(X\), giving a map on reflexive hulls there. By \hyperref[formula:N18]{(N18)}, \hyperref[formula:N20]{(N20)} pullback preserves the limiting minimum, and \(\alpha(T)=0\) gives the target degrees uniformly in \(a\).

Let \(\eta\) be the generic point of \(Z\) and \(z\) a formal grading variable. In the graded domain \[
                R=\bigoplus_{i\ge0}\bigcup_{a\ge0}(V_{i,a})_\eta\, z^i
                     \ \subseteq\ k(W)[z]
\] define \(\tau(xz^i)\) for \(x\ne0\) as the supremum of \(m_\beta(P_0)\) over coherent \(P_0\subset V_{i,a}\) for finite \(a\) with \(x\in(P_0)_\eta\). Define \(\tau'\) similarly on \(\bigcup_a(W_a)_\eta\). Both are finite off zero by \hyperref[formula:N30]{(N30)} and the ambient sheaf lower bound. Assign \(+\infty\) to zero and take minima over homogeneous components. On \(F^\times,\ F=k(Z)\), the value is zero by \(\mathcal O_Z\subset V_{0,0}\) and \hyperref[formula:N30]{(N30)}. We have
\[
 \tau(x+y)\ge\min\{\tau(x),\tau(y)\},\qquad
 \tau(xy)\ge\tau(x)+\tau(y)
\]
by taking images of direct sums and tensor products with increased pole allowance, using monotonicity for quotients and LB, Lemma 3.8. Thus \(\gamma=\lim_{i\to\infty}\tau(z^i)/i\) exists and is finite.

For \(q=p^e\), multiply by \(\lambda_\sigma\) and apply absolute Cartier trace. This gives a map \[
             F^e_* V_{q-1,a}\ \longrightarrow\ W_{\lceil a/q\rceil}
\] sending the generic element \(1\) to \(\lambda_\sigma\). Indeed before applying Cartier the total pole allowance is \(qJ+aT\). The stated map follows from the projection formula, \(aT\le q\lceil a/q\rceil T\), and preservation of regular top forms, \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=21}{LB, Definition--Lemma 4.6}. Frobenius on the source of \(f\) commutes with the direct image in this computation, and the forms retain all absolute differentials. By \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=7}{LB, Construction--Proposition 3.2(2)} and \hyperref[formula:N19]{(N19)}, the tower maps \(\alpha_e:Z\to Z_e\) give \(0\le R_e=\beta(K_Z)-\beta(\alpha_e^*K_{Z_e})+o(q)\le\beta(K_Z)+o(q)\), independently of the sheaf and of \(a\). Thus \(R_e/q\to0\) and \[
                    q m_\beta(F^e_*P_0)\ge m_\beta(P_0)-R_e.
\] Taking images of subsheaves as in the definition yields \[q\tau'(\lambda_\sigma)\ \ge\ \tau(z^{q-1})-R_e,\qquad
                          \tau'(\lambda_\sigma)\ge\gamma.\tag{N31}\label{formula:N31}\]

Choose a rational canonical frame \(\omega\) with divisor \(K_W\). For each nonzero generating section \(s\) of the multiple in \hyperref[formula:N29]{(N29)}, written as a rational function, multiplication gives \[
       W_a^{\otimes r}\otimes\mathcal O_Z(-rM')
                    \ \longrightarrow\ V_{r,ra+b},
                     \qquad bT\ge rN'.
\] Here we divide the product of forms by \(\omega^r\) and multiply by \(s\). Regularity is the divisor inequality from \hyperref[formula:N29]{(N29)} and \(B'\ge0\). Thus \hyperref[formula:N31]{(N31)}, the tensor product formula and the generic frame \(1\) of \(\mathcal O_Z(-rM')\) give \[P_{\sigma,s}= z^r(\lambda_\sigma/\omega)^r s,\qquad
         \tau(P_{\sigma,s})\ge r\gamma-r\beta(M').\tag{N32}\label{formula:N32}\]

Take \(\gamma'\in\mathbb Q\) with \(\gamma<\gamma'<\gamma-\beta(M')\). Apply \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=33}{LB, Lemma 4.17} to \(z\in R\), using \hyperref[formula:N30]{(N30)} for its linear bound. There is a Krull valuation \(v\), extended to a field containing \(k(W)(z)\), trivial on \(F\), and a positive value \(e_0\) such that \[
   v(z)\le\gamma'e_0,\qquad
          v(x)\ge l e_0\quad(x\in R\setminus\{0\},\ l\in\mathbb Q,\ l\le\tau(x)).
\] By properness the restriction to \(k(W)\) has a centre on the actual generic \(Z\)-fibre. Take a chart there and \(s\) generating at the centre. Restrict divisors of absolute forms by localization, keeping \(\omega_W|_{W_\eta}\). Locally
\[
          \operatorname{div}\big((\lambda_\sigma/\omega)^r s\big)
                      =r(\operatorname{div}\lambda_\sigma+B'-N')\le0
\]
on this fibre. Indeed the base degree disappears, \(s\) has no extra zero and logarithmic coordinates give a pole on each component of \(B'\) with no compensating zero. Thus the inverse is regular, giving \(v(P_{\sigma,s})\le r\gamma'e_0\), contrary to \hyperref[formula:N32]{(N32)} by a rational strictly between the bounds. This excludes \(F\ne K\) in \hyperref[BG-chap-quotient-the-last-field-and-a-numerical-decomposition]{§I.2.18}.
\end{proof}

\subsection{Dependency and boundary check}\label{BG-chap-projection-dependency-and-boundary-check}

\begin{proof}[Proof of {\hyperref[res:i2-nonvanishing]{Proposition~\ref*{res:i2-nonvanishing}}}]\phantomsection\label{prf:i2-nonvanishing}
For \(d\ge2\) under \hyperref[formula:N8]{(N8)}, \hyperref[res:i2-projection]{Proposition~\ref*{res:i2-projection}} gives \(F=K\) in \hyperref[BG-chap-quotient-the-last-field-and-a-numerical-decomposition]{§I.2.18}, proving \hyperref[res:i2-face]{Proposition~\ref*{res:i2-face}}. §§\hyperref[BG-chap-face-precise-reduction-and-scalar-fields]{I.2.5} and \hyperref[BG-chap-face-a-supporting-functional-that-detects-systems-of-height-zero]{I.2.7}--\hyperref[BG-chap-face-why-it-suffices-to-consider-interiors-of-exposed-faces]{I.2.8} give real linear effectivity. Clearing vertical poles from the Stein image and applying \hyperref[res:i2-effective]{Proposition~\ref*{res:i2-effective}} on the original base proves the big-boundary model assertion of A. Calls in §§\hyperref[BG-chap-face-a-supporting-functional-that-detects-systems-of-height-zero]{I.2.7} and \hyperref[BG-chap-face-optimizing-the-volume-on-a-transverse-slice]{I.2.9} strictly decrease generic fibre dimension at fixed \(d\). Only the input bounds and resolution through dimension \(d\) enter the characteristic cutoff, independently of Frobenius powers, cutting degrees, Cartier periods and models.
\end{proof}

\topic{21--26}{Geography, full rings and programs}
\subsection{Scope of the implication}\label{BG-chap-geography-scope-of-the-implication}\label{BG-chap-geography}

Assume both relative model assertions of A, given by \hyperref[res:i2-effective]{Proposition~\ref*{res:i2-effective}} and \hyperref[res:i2-nonvanishing]{Proposition~\ref*{res:i2-nonvanishing}}, in dimension \(d\) over all normal quasi-projective bases in the same characteristic, the preceding small modifications and flips, marked resolution and relative LB.

Fix \(X\to U\) and effective boundaries \(B(b)\) on finite support, rational affine in \(b\) on a compact rational polytope \(\mathcal P\), allowing a kernel. Require klt pairs, real Cartier \(D(b)=K_X+B(b)\), and either all boundaries or all adjoints big over \(U\). For lc see \hyperref[BG-chap-geography-the-lc-polytope-and-the-full-graded-rings]{§I.2.24}. Let \(\mathcal E\) be the relative pseudo-effective locus of \(D(b)\).

For big adjoints add \(\epsilon M_v\) to \(B(v)\) at vertices for effective big \(M_v\sim_{\mathbb Q,U}D(v)\), common small rational \(\epsilon>0\), preserving klt. Interpolate on rational simplices. This makes boundaries big, scaling adjoints up to relative linear equivalence and graph differences by \(1+\epsilon\), preserving marks. Use original adjoints for rings.

\begin{definition}[Weak mark for an adjoint]\label{res:i2-weak}
For \(b\in\mathcal P\), a weak mark is a birational contraction \(\phi:X\dashrightarrow Y\) over \(U\) with normal rationally factorial target projective over \(U\), nef transform and
\[
 p^*D(b)-q^*D_Y(b)=F_\phi(b)\ge0,\quad q_*F_\phi(b)=0.\tag{GA1}\label{formula:GA1}
\]
\end{definition}
Contracted-prime gaps suffice by \hyperref[formula:M1]{(M1)}, positive for strict marks. Comparison gives klt on \(Y\). Coefficients are rational affine by vertex pullback since rational Weil divisors that are real Cartier are rational Cartier by finite linear algebra.

\begin{lemma}[Nef pullbacks and uniqueness of the ample mark]\label{res:i2-unique}
For the adjoints of \hyperref[BG-chap-geography-scope-of-the-implication]{§I.2.21}, a weak mark in the sense of \hyperref[res:i2-weak]{Definition~\ref*{res:i2-weak}} implies eligibility. Two weak marks at the same parameter have identical nef pullbacks. Semiampleness transfers between them and their ample marks agree, including for non-big adjoints.
\end{lemma}
\begin{proof}
Every weak mark implies eligibility. For relatively ample \(A\) and \(\delta>0\), \(p^*(D+\delta A)\) is big by \hyperref[formula:GA1]{(GA1)}. Approximate \(D+\delta A\) by rational Cartier degrees with big pullback. Equality of divisible generic sections gives bigness downstairs. Pass to the limit, also on nonfactorial sources.

Two weak marks have equal nef pullbacks by negativity in both signs. Their difference is anti-nef over the first target with effective pushforward by \hyperref[formula:GA1]{(GA1)}. Thus semiampleness transfers. The Stein map on the graph contracts all curves over the other target, hence connected fibres by lifting image curves. The joint image is finite over that target and its direct image algebra lies between two copies of the structure sheaf by Stein, giving factorization. Applying this in both directions to two Stein maps proves uniqueness of the ample mark also for non-big adjoints. Principal and base terms descend, rational semiample adjoints in divisible multiples by projection formula. At rational parameters rationalize pullback presentations on fixed functions and Cartier divisors within the open ample locus.
\end{proof}

\subsection{Finite cover by parameter induction}\label{BG-chap-geography-finite-cover-by-parameter-induction}

\begin{proposition}[A finite cover of the pseudo-effective locus]\label{res:i2-cover}
Under the hypotheses of \hyperref[BG-chap-geography-scope-of-the-implication]{§I.2.21}, the eligible locus \(\mathcal E\) is a possibly empty rational polytope covered by finitely many closed rational polytopes with a semiample weak mark on each, some covering mark strict at each point.
\end{proposition}
\begin{proof}
Induct on \(\dim\mathcal P\) over all bases, starting with the two relative model assertions for \(\dim\mathcal P=0\). At \(b_0\in\mathcal E\) choose a strict mark \(X\dashrightarrow Y\) with semiample contraction \(r:Y\to Z\), \(Z\) normal projective over \(U\), hence quasi-projective. Intersect \(\mathcal P\) with a small rational box for a relative neighbourhood \(\mathcal P_1\) preserving positive contracted-prime gaps and klt transforms. Their boundaries remain big over \(Z\) by ample subtraction under birational pushforward since \(U\)-ample classes remain \(Z\)-ample.

Take a rational polytope \(\mathcal P_0\subseteq\mathcal P_1\) through \(b_0\) with the same strict mark and contraction and \(D_Y(c)\sim_{\mathbb Q,U}r^*H_c\) at vertices for relatively ample rational Cartier \(H_c\). Indeed fix the functions, base terms and Cartier divisors of the central presentation. Project their rational affine coefficient equations in small rational boxes preserving ampleness. For nondominant maps trivialize base lines consistently at the generic image. Apply the prime tests and \hyperref[formula:GA1]{(GA1)}.

On each facet of \(\mathcal P_1\) missing \(b_0\) apply induction on \(Y\) \textbf{over \(Z\)}, decreasing parameter dimension regardless of rank. Write \(C\) for a resulting closed polytope with weak mark \(Y\dashrightarrow V\) and \(r_V:V\to Z\). For parameters in \(\mathcal P_0\) this second graph difference is zero by pullback with identical principal markings. For common small rational \(0<\lambda<1\),
\[
 (1-\lambda)r_V^*H_c+\lambda D_V(v)
\]
is semiample over \(U\) for all finitely many vertex pairs \(c\in\mathcal P_0,v\in C\). Indeed \(D_V(v)\) pulls back an ample rational class on its semiample image over \(Z\) up to linear equivalence. Adding a large pullback of \(H_c\) there gives ampleness over \(U\).

Use \(\operatorname{conv}(\mathcal P_0\cup((1-\lambda)\mathcal P_0+\lambda C))\), the points \((1-t)c+tv\), \(c\in\mathcal P_0,\ v\in C,\ 0\le t\le\lambda\). The composite transform is semiample by convexity. At primes lost first the gap is strict plus a nonnegative second contribution. At primes lost second it is \(t\) times the gap at \(v\). This gives \hyperref[formula:GA1]{(GA1)}, strict for \(t>0\) and \(v\) strict, without intermediate nefness. Keep \(\mathcal P_0\) with its own mark.

Extend rays from \(b_0\) to facets missing it. Their positive distances ensure every nearby eligible \(b\ne b_0\) is \((1-t)b_0+tv\) with \(0<t\le\lambda\). Push an effective representative at \(b\) from the model theorem to \(Y\). Since \(D_Y(b_0)\) is trivial over \(Z\), \(D_Y(v)\) is pseudo-effective there. Induction gives a strict mark at \(v\), hence coverage even at boundary points. Compactness gives a finite cover and convexity a rational polytope, possibly empty.
\end{proof}

\subsection{Cell closures and the finite list of strict marks}\label{BG-chap-geography-cell-closures-and-the-finite-list-of-strict-marks}

\begin{proposition}[Common marks on cells and their closures]\label{res:i2-cells}
The cover in \hyperref[res:i2-cover]{Proposition~\ref*{res:i2-cover}} admits a rational subdivision with common strict and ample marks on relative interiors and common weak marks on closures. The region of a specified weak mark is rational polyhedral. Its strict region is obtained by excluding the zero-gap faces.
\end{proposition}
\begin{proof}
Cut by supporting hyperplanes and affine span equations of covering polytopes. A covering mark strict at one relative interior point of a cell stays strict on the relative interior and weak on the closure by affine nonnegative gaps. Positive combinations of all vertices give the same ample contraction, the Stein factor of the product of vertex contractions. Use face vertices on faces. \hyperref[res:i2-unique]{Lemma~\ref*{res:i2-unique}} identifies ample marks on overlaps.

A specified weak mark has closed convex region by \hyperref[formula:GA1]{(GA1)} and nefness. If it works at a relative interior point, compare the equal nef pullbacks. Each cell vertex pullback vanishes on curves over the specified target by nefness and positive weights. Each effective vertex difference is exceptional there since their positive combination is. Negativity in both signs identifies vertex pullbacks with pullbacks of their pushforwards there. Thus this mark works on the closed cell. Its region is rational polyhedral and strictness excludes zero-gap faces.
\end{proof}

\begin{proposition}[Finiteness of all strict marks]\label{res:i2-strict}
In the setting of \hyperref[res:i2-cover]{Proposition~\ref*{res:i2-cover}}, only finitely many strict marks occur.
\end{proposition}
\begin{proof}
Take a small rational factorialization \(X'\to X\) from any klt member. All pullbacks are crepant with big boundaries and unchanged contracted primes for strict marks. Equality here gives equality on \(X\). Triangulate. For relatively very ample \(H_0\) and common small rational \(\eta,\epsilon>0\), write \(B'_v\sim_{\mathbb Q,U}E_v+\eta H_0,\ E_v\ge0\) at vertices, keeping \(C_v=(1-\epsilon)B'_v+\epsilon E_v\) klt. Interpolate to \(C(b)\). For a numerical Cartier basis \(H_i\) take a small rational box about zero with \(\epsilon\eta H_0+\sum z_iH_i\) relatively ample. Triangulate and interpolate diluted effective rational vertex representatives preserving klt with every \(C_v\) to \(G(z)\). Apply the finiteness of ample marks from \hyperref[res:i2-cells]{Proposition~\ref*{res:i2-cells}} to \(C(b)+G(z)\) on products of simplices.

At \(z=0\) relative real linear equivalence to \(B'(b)\) preserves strict marks. For such a mark to \(Y\) let \(w\) represent the strict transform of a relatively ample Cartier divisor on \(Y\). At \(z=\delta w\) for small \(\delta>0\), numerical pushforward gives ample target transform and strict gaps persist. By \hyperref[formula:GA1]{(GA1)} this is the ample mark, also if \(\rho=0\).
\end{proof}

\subsection{The lc polytope and the full graded rings}\label{BG-chap-geography-the-lc-polytope-and-the-full-graded-rings}

\begin{corollary}[Geography with a common ample contribution]\label{res:i2-lc}
For an lc polytope in the parameter setting of \hyperref[BG-chap-geography-scope-of-the-implication]{§I.2.21}, assume \(B(b)\ge A\) with common effective relatively ample \(A\) and a klt point. Then the geography assertions of A hold on the klt part, with the graph comparisons on its closure. Over all lc parameters, the marks satisfying the geometric conditions of \hyperref[res:i2-weak]{Definition~\ref*{res:i2-weak}} with strictly positive graph difference at every contracted source prime also form a finite list. Here the transformed pair need only be lc.
\end{corollary}
\begin{proof}
The lc and klt tests are rational weak and strict inequalities on one resolution. Shrink \(A\) and rationalize on its support in a Cartier presentation. Choose a rational klt \(b_*\), possibly ineligible, and triangulate rationally. For common small rational \(\epsilon>0\), \(A/2+\epsilon(B(v)-B(b_*))\) is relatively ample rational Cartier at every vertex by subtraction of adjoints. Take diluted representatives \(G_v\) after base twist making
\((1-\epsilon)B(v)+\epsilon B(b_*)-A/2+G_v\)
klt by \hyperref[formula:D4]{(D4)} on the effective klt remainder, also on nonfactorial sources. Interpolate these big boundaries. Changes are principal and base terms, rational at rational parameters, preserving \hyperref[formula:GA1]{(GA1)}. Comparison preserves klt or lc for the originals. This includes all eligible klt faces and finiteness of the indicated marks at lc parameters. Refine by the original lc and klt hyperplanes.
\end{proof}

\begin{proposition}[Finite generation of the full rounded algebras]\label{res:i2-ring}
Over affine opens of \(U\) take the rational adjoints \(D_j\) for finitely many rational parameters in any one of the polytopes of \hyperref[BG-chap-geography-scope-of-the-implication]{§I.2.21} or \hyperref[res:i2-lc]{Corollary~\ref*{res:i2-lc}}, including a single big adjoint or pseudo-effective adjoint with big boundary. On the simplex of convex coefficients of the prescribed parameters, using rational preimages by affine linear algebra, pull back the closed subdivision and cone over eligible cells. The algebra
\[\bigoplus_{\mathbf m\in\mathbb N^s}
 H^0\!\left(X,\mathcal O_X\left(\left\lfloor\sum m_jD_j\right\rfloor\right)\right)
 \mathbf t^{\mathbf m}\tag{GA2}\label{formula:GA2}\]
is finitely generated over the affine base, and all nonzero multidegrees outside the eligible cones have zero section space.
\end{proposition}
\begin{proof}
The algebra embeds in \(k(X)[\mathbf t]\) on each nonempty inverse open by superadditivity of round-down. A section in nonzero multidegree gives an effective representative after restoring the fractional part. Restrict to the generic fibre of the dominant Stein image and clear vertical poles by base twists as in Nonvanishing \hyperref[BG-chap-face-precise-reduction-and-scalar-fields]{§I.2.5}. Hence pieces vanish outside eligible cones, including all pieces of positive degree in the non-pseudo-effective case of A. This gives no assertion on sections on individual special fibres.

On each closed cone take finite additive generators of the integral monoid by rational simplicial subdivision and bounded parallelepipeds. Clear denominators of generators, graph comparisons and semiample transforms with common \(h\), enlarged for generation on targets. In sums of scaled degrees the integral graph error \(E\) is effective exceptional, so \(q_*\mathcal O(E)=\mathcal O_Y\) by normality. Projection formula identifies sections and multiplication in the marked field.

The scaled algebra is a quotient of the multisection algebra of finitely many generated lines identifying equal multidegrees. Map to the product of projective spaces over the affine base, pushing forward the structure sheaf. For any coherent sheaf there, sections in nonnegative twists form a finite module over the multihomogeneous polynomial ring. Resolve by finite sums of negative diagonal twists by ample generation, stopping beyond the product-chart affine cover length. For these twists the split monomial Čech complexes give finite summed cohomology modules in each degree. On each factor \(H^0\) tails are truncated polynomial modules and positive top cohomology has bounded range. The last kernel contributes nothing above the cover length. Descend by exact sequences and Noetherianity.

Take \(h\) common to all cones. Degree zero is finite over the base by properness, covering also the empty eligible locus. Together these generators give the componentwise \(h\)-Veronese. In each other occurring residue choose a nonzero homogeneous \(s_0\). Multiplication by \(s_0^{h-1}\) embeds the residue module as an ideal in this Noetherian Veronese. Finitely many residues give both algebra assertions of A with full rounding \hyperref[formula:GA2]{(GA2)}, allowing \(p\mid h\).
\end{proof}

\begin{corollary}[Projective finite generation in the effective case]\label{res:i2-projective}
For a projective klt pair with rational data under either model hypothesis of \hyperref[BG-projective-rings]{Theorem~A}, the rounded ring \(R\) is finitely generated over \(k\). This follows already from \hyperref[res:i2-effective]{Proposition~\ref*{res:i2-effective}}.
\end{corollary}
\begin{proof}
If all positive pieces vanish, \(R=R_0=k\) by projectivity. Otherwise \(0\ne s\in R_m\), \(m>0\), gives \(M=(\operatorname{div}_X(s)+\lfloor mD\rfloor+\{mD\})/m\ge0\) with \(M\sim_{\mathbb Q}D\). Under either bigness hypothesis the \hyperref[BG-chap-effective]{effective theorem} now gives the displayed comparison on a normal graph \(W\). For curves use the degree argument in the base case. Choose \(h>0\) with \(hD,hD_Y\) Cartier, \(hF\) integral and \(hD_Y\) generated. Indeed, \(D_Y\) is rational Cartier. Omit zero weights in its semiample expression. The coefficient equations, including principal terms, are rational, so we can retain positive weights in a rational solution and clear denominators and generation periods. Testing at strict transforms of primes and using normality gives \(b_*\mathcal O_W(nhF)=\mathcal O_Y\) for \(n\ge0\). Projection along \(a,b\) identifies \(R_{nh}\) with \(H^0(Y,nhD_Y)\) in the common field, compatibly with products. \par Let \(g:Y\to\mathbb P^N\) be defined by \(hD_Y\). Then \(V=\bigoplus_{n\ge0}R_{nh}=\bigoplus_{n\ge0}H^0(\mathbb P^N,(g_*\mathcal O_Y)(n))\) is finite over the polynomial ring. Take a surjection from a finite sum of twists onto the coherent sheaf \(g_*\mathcal O_Y\). Serre vanishing for the kernel gives surjectivity on sections in high degrees. The remaining pieces are finite dimensional. Superadditivity of round-down embeds \(R\) in \(k(X)[t]\). In each nonzero residue module \(M_i=\bigoplus_{m\equiv i\bmod h}R_m\) choose a nonzero homogeneous \(s_i\). Multiplication by \(s_i^{h-1}\) embeds \(M_i\) as an ideal of \(V\), since \(i+(h-1)i\equiv0\bmod h\). Thus \(R\) is finite over the Noetherian ring \(V\) and finitely generated over \(k\), even if \(p\mid h\).
\end{proof}

\subsection{A terminating choice of steps}\label{BG-chap-geography-a-terminating-choice-of-steps}

\begin{proposition}[Existence and termination with scaling]\label{res:i2-scaling}
On a rationally factorial klt \(X/U\) set \(D=K_X+B\). Take any effective big \(H\) with \(B+H\) klt and \(D+H\) nef, available by diluting a large ample member. The \(D\)-program with scaling of \(H\) exists. Every such sequence terminates when \(B\) is big, \(D\) is big or \(D\) is not pseudo-effective over \(U\).
\end{proposition}
\begin{proof}
At each non-nef stage take the least \(0<\lambda\le\lambda_{\rm prev}\) with \(D_i+\lambda H_i\) nef, starting at \(\lambda_{\rm prev}=1\). Earlier steps were nonpositive on the surviving interval with equal pullbacks at their walls, so the pairs remain klt. Extremal rays negative just below \(\lambda\) are negative at \(\lambda/2\) by linearity, hence finite in number by applying \hyperref[res:i2-reserve]{Lemma~\ref*{res:i2-reserve}} with a rational big summand of that klt boundary and then \hyperref[res:i2-length]{Lemma~\ref*{res:i2-length}}. A recurring ray is \(D_i\)-negative and trivial at \(\lambda\). Contract it. Ray descent for divisorial steps and \hyperref[res:i2-flip]{Corollary~\ref*{res:i2-flip}} for flips preserve rational factoriality, wall descent preserving nefness.

For termination in either big case take the segment from zero to the upper wall after the last divisorial step in a putative infinite run. All pairs have klt big boundaries or big adjoints respectively by birational pushforward and effective addition. For a non-pseudo-effective adjoint instead truncate below at the positive pseudo-effective threshold on the initial source. All walls lie above or at it since graph comparison pulls pseudo-effectivity of nef transforms back, and all boundaries on this segment are big.

Cover the resulting compact segment by finitely many rational klt polytopes on fixed support in the same big locus, respecting the effective orthant. At each later wall preceding graph differences are unscaled differences times \(1-\lambda/\lambda_{\rm step}\ge0\). Each mark is weak there and strict by smallness. \hyperref[BG-chap-geography-cell-closures-and-the-finite-list-of-strict-marks]{§I.2.23}, specifically \hyperref[res:i2-strict]{Proposition~\ref*{res:i2-strict}}, gives finiteness and \hyperref[res:i2-norepeat]{Lemma~\ref*{res:i2-norepeat}} in \hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{§I.2.26} excludes repetition, proving termination also over birational bases.
\end{proof}

\subsection{Arbitrary strict programs on Fano type models}\label{BG-chap-geography-arbitrary-strict-programs-on-fano-type-models}

\begin{lemma}[Adjoint presentations and descent of Fano type]\label{res:i2-fano}
Let \(X\) be rationally factorial of Fano type over \(U\) with rational klt witness \(\Delta\), \(A=-(K_X+\Delta)\) relatively ample. For any rational Cartier \(M\), a small positive rational multiple is relatively rationally equivalent to a klt adjoint with big boundary. Fano type over \(U\) passes to any birational contraction to a normal target projective over \(U\).
\end{lemma}
\begin{proof}
A nef big witness becomes ample by adding a small fraction of the effective Kodaira part. Rationalize real witnesses in boundary and Cartier coefficients by openness, also for merely real Cartier adjoints. Small crepant rational factorialization preserves nef big witnesses.

For rational Cartier \(M\) and small rational \(t>0\) add a diluted representative of \(A+tM\) to \(\Delta\), keeping klt. This gives a big boundary with
\[K_X+B_M\sim_{\mathbb Q,U}tM.\tag{GA3}\label{formula:GA3}\]
At zero obtain big klt \(\Omega\) with relatively rationally trivial adjoint. It pushes crepantly through any birational contraction to normal \(Y\) projective over \(U\), since no prime is extracted and the same function and base term give rational Cartierness there. Subtract a small multiple of the strict transform of a relatively ample Cartier \(H_Y\) from \(\Omega\), represent effectively by bigness and push. Interpolating slightly from the pushed \(\Omega\) towards this representative gives a klt log Fano witness on \(Y\).
\end{proof}

\begin{proposition}[Relative cones and descent on Fano type models]\label{res:i2-cones}
For rationally factorial \(X\) of Fano type over \(U\), the pseudo-effective, nef and closed curve cones are rational polyhedral. Nef real Cartier divisors are relatively semiample. Each face of the curve cone admits a contraction, and a rational Cartier divisor zero on that face descends after multiplication. For the whole cone use the Stein image of \(X\to U\).
\end{proposition}
\begin{proof}
Use \hyperref[formula:GA3]{(GA3)} with common \(t\) for zero and both signs of a numerical Cartier basis. Their simplex has a rational affine image covering a neighbourhood of zero in class space. The images of the eligible locus and the weak region of the identity, rational polytopes by §§\hyperref[BG-chap-geography-finite-cover-by-parameter-induction]{I.2.22}--\hyperref[BG-chap-geography-cell-closures-and-the-finite-list-of-strict-marks]{I.2.23}, generate the pseudo-effective and nef cones. Duality gives a rational polyhedral closed curve cone. For rational nef \(M\), the identity is weak in \hyperref[formula:GA3]{(GA3)}. Its adjoint and the semiample transform for the big boundary have equal graph pullbacks, giving relative semiampleness by descent of generated multiples. For real nef divisors pull rational inequalities back to a finite Cartier presentation and combine rational solutions positively, including both signs of lineality. This proves semiampleness for actual divisors. Rational supports and Stein factorizations contract all faces. A rational Cartier divisor zero on the face descends after multiplication by semiampleness over the new base and the curve criterion for its Stein map. For the structural map use the Stein image \(U'\), finite over \(U\).
\end{proof}

\begin{corollary}[Finiteness of marked birational contractions]\label{res:i2-targets}
For \(X/U\) as in \hyperref[res:i2-cones]{Proposition~\ref*{res:i2-cones}}, every marked birational contraction to normal \(Y\) projective over \(U\) occurs as an ample mark in the preceding simplex. There are only finitely many such contractions.
\end{corollary}
\begin{proof}
For very ample effective Cartier \(H_Y\) put \(M=p_*q^*H_Y\) on a graph. Then \(p^*M-q^*H_Y\) is effective by negativity over \(X\) and exceptional over \(Y\) by absence of extraction. Scale \([M]\) by a small positive rational into the simplex image and take a rational preimage. The adjoint differs from scaled \(M\) by a numerically trivial class descending rationally to \(U'\), the common Stein image by the graph's structure sheaf. Thus its transform is rational Cartier ample over \(U\) with scaled graph difference. Its marked Proj recovers even nonfactorial \(Y\), proving finiteness.
\end{proof}

\begin{proposition}[Arbitrary negative programs on Fano type models]\label{res:i2-program}
For rationally factorial \(X\) of Fano type over \(U\) and a fixed real Cartier objective \(D_X\), any strictly negative extremal ray admits the next operation. Birational steps preserve Fano type and every such run terminates.
\end{proposition}
\begin{proof}
For real Cartier \(D_X\) choose any strictly negative extremal ray at each non-nef stage. It contracts with relatively ample negative objective. Fibre type ends the program. A contracted prime \(E\) in a divisorial step is negative on the ray by negativity, hence unique. Correct strict transforms by rational multiples of \(E\) and descend for rational factoriality. For a small step realize a negative rational multiple of a relatively ample Cartier class by \hyperref[formula:GA3]{(GA3)} over the step base and apply \hyperref[res:i2-flip]{Corollary~\ref*{res:i2-flip}}. Both sides are rationally factorial of relative rank one. Negativity in both signs identifies numerical spaces by strict transform, so the objective becomes ample. For any other flip approximate the objective in simultaneous Cartier presentations on the source and both outputs by a rational degree retaining the strict signs. Its divisible graded pieces agree over the wall by smallness, so relative Proj identifies the outputs. Both steps preserve Fano type by \hyperref[res:i2-fano]{Lemma~\ref*{res:i2-fano}}. Termination follows from \hyperref[res:i2-targets]{Corollary~\ref*{res:i2-targets}} and the nonrepetition argument of \hyperref[res:i2-norepeat]{Lemma~\ref*{res:i2-norepeat}}.
\end{proof}

\begin{lemma}[Nonrepetition in a strictly negative program]\label{res:i2-norepeat}
Consider a birational segment of elementary divisorial steps and flips for a fixed real Cartier objective, with real Cartier transforms \(D_i\). If each step is strictly negative for \(D_i\), no marked model repeats.
\end{lemma}
\begin{proof}
On a common graph with projections \(r_i\) for a finite birational segment,
\(G_i=r_i^*D_i-r_{i+1}^*D_{i+1}\)
is exceptional anti-nef over the next target, hence effective. On a lift of a contracted curve the old degree is negative, the next nonnegative by flip positivity or contraction to a point. Thus \(G_i\ne0\). Repetition would give zero sum. This proves nonrepetition in \hyperref[BG-chap-geography-a-terminating-choice-of-steps]{§I.2.25} and, in the Fano type case, bounds arbitrary birational runs strictly below the finite number of marked targets.
\end{proof}

\begin{corollary}[End models and rounded rings on Fano type varieties]\label{res:i2-fano-ring}
In \hyperref[res:i2-program]{Proposition~\ref*{res:i2-program}} the end is nef precisely for a pseudo-effective objective, and otherwise is of fibre type. For finitely many rational Weil degrees on this source the full rounded multigraded algebra is locally finitely generated over \(U\).
\end{corollary}
\begin{proof}
A pseudo-effective objective stays so by pushforward and restriction to the actual generic fibre, excluding anti-ampleness on a fibre type end by ample degree. Conversely a nef end gives a semiample transform and effective graph error, hence source pseudo-effectivity. A fibre type end has relatively ample negative objective and a log Fano witness. For finitely many rational Weil degrees on this rationally factorial source use \hyperref[formula:GA3]{(GA3)} with common \(t\), then \hyperref[res:i2-ring]{Proposition~\ref*{res:i2-ring}} for \hyperref[formula:GA2]{(GA2)}. For common divisible \(h\) clear periods and trivialize base terms locally. Products of the principal markings identify the componentwise \(h\)-Veronese of the adjoints with the \(ht\)-Veronese of the prescribed degrees. The former is finitely generated, as is any componentwise Veronese of a finitely generated graded algebra by the rational monoid argument on homogeneous generators. Apply the residue argument to recover the full rounded algebra.
\end{proof}

\topic{27}{Proof of Theorem A}
\subsection{Step II. Models, rings and the minimal model program}\label{BG-chap-assembly-ii.-the-model-step}

\begin{proof}[Proof of Theorem~\ref{BG-assertion-A}]
Work at \(P_0\) of Statements \hyperref[BG-chap-guide-order-of-the-constants]{§2.3}. For a fixed negative-floor contraction in dimension \(d\ge3\), lower-dimensional relative finite generation gives \(\mathrm{FG}_{d-1}\) of \hyperref[BG-chap-trace]{Actual restrictions}. The smooth SNC input has rational Cartier adjoint, big over the affine normalization of the floor image by generic dimension zero. The map factors through this normalization by normality, also on the opens used in descent.

§§\hyperref[BG-chap-trace-markings-trace-and-adjunction]{I.1.3}--\hyperref[BG-chap-trace-simultaneous-homogeneous-conductors-and-the-remaining-step]{I.1.10} establish \hyperref[res:i1-restriction]{Proposition~\ref*{res:i1-restriction}}, giving the candidate, signed rounding and simultaneous conductors for the actual image, using the surface trace only in local dimension two. Lower-dimensional CM, using \hyperref[formula:D1]{(D1)} from dimension three on, gives depth at least three along the omitted set, which is empty for \(d=3\). By \hyperref[res:i1-filling]{Proposition~\ref*{res:i1-filling}} in \hyperref[BG-chap-depth-filling-a-high-codimension-locus-on-the-candidate]{§I.1.16}, localization at a generic bad component, partial Proj and finite length of the punctured \(H^1\) give equality locally in every high degree, including between Cartier periods. The consecutive principal kernels recover the ambient algebra and its small Proj with the required sign and rational factoriality.

In \hyperref[BG-chap-effective]{Relative models}, lower-dimensional geography counts restricted models on the resolved floor over the given base. The local flips of \hyperref[res:i1-flip]{Corollary~\ref*{res:i1-flip}} and the stopping argument there give exact extraction, including the empty list, without general klt flips in dimension \(d\). \hyperref[res:i2-effective]{Proposition~\ref*{res:i2-effective}} gives models for big \(D\) and for big \(\Delta\) with \(D\sim_{\mathbb R,U}M\ge0\). This yields flips over given klt small contraction targets and, by the residue-module argument of \hyperref[res:i2-projective]{Corollary~\ref*{res:i2-projective}} in \hyperref[BG-chap-geography-the-lc-polytope-and-the-full-graded-rings]{§I.2.24}, \hyperref[BG-projective-rings]{projective finite generation}.

For the remaining big-boundary models use \hyperref[BG-chap-face]{Nonvanishing} (\hyperref[res:i2-nonvanishing]{Proposition~\ref*{res:i2-nonvanishing}}), \hyperref[BG-chap-slopes]{Slopes}, \hyperref[BG-chap-quotient]{Descent of systems} and \hyperref[BG-chap-projection]{Adjoint projection}. Induct from zero on generic fibre dimension over the dominant Stein image, keeping ambient dimension fixed. \hyperref[res:i2-effective]{Proposition~\ref*{res:i2-effective}} is available over every enlarged normal quasi-projective base. Either fibre dimension drops or numerical effectivity on the actual generic fibre gives real linear effectivity by \hyperref[res:i2-linear]{Lemma~\ref*{res:i2-linear}}, using the ample reserve and \hyperref[res:i2-effective]{Proposition~\ref*{res:i2-effective}}. Cover negative vertical terms by pullbacks from the original base and reapply that theorem there.

\hyperref[BG-chap-geography]{Geography} now inducts on parameter dimension over all bases. Rational affine inequalities on each mark, positive combinations on faces and the perturbation in \hyperref[BG-chap-geography-cell-closures-and-the-finite-list-of-strict-marks]{§I.2.23} give the subdivision and all strict marks. A generic section forces its degree into the eligible cones. On each, additive pullbacks with effective exceptional errors give a common Veronese, and multiplication into it in each residue gives the full algebras of A by \hyperref[res:i2-ring]{Proposition~\ref*{res:i2-ring}}. In the non-pseudo-effective case all positive graded pieces vanish.

Geography §§\hyperref[BG-chap-geography-a-terminating-choice-of-steps]{I.2.25}--\hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{I.2.26} complete A. By \hyperref[res:i2-scaling]{Proposition~\ref*{res:i2-scaling}} the scaling steps exist and every such run terminates in the stated ranges. On rationally factorial varieties of relative Fano type, for each fixed real Cartier objective, every strictly negative extremal ray can be chosen and every run terminates. As in \hyperref[res:i2-norepeat]{Lemma~\ref*{res:i2-norepeat}}, strict graph improvement prevents repetition among finitely many marks. Together with \hyperref[res:i2-fano-ring]{Corollary~\ref*{res:i2-fano-ring}} and the cone and descent results, this supplies \(\mathcal M_{\le d}\).
\end{proof}

\clearpage
\nextcontentspage
\section{Relative vanishing and weak lifting}\label{rev:I3}\markright{I.3\enspace Vanishing and weak lifting}
We prove only the parts of vanishing needed before arithmetic boundedness.
The starting data are Theorem~\ref{BG-assertion-A} in the present dimension,
lower-dimensional absolute and relative vanishing, including the extension
without factoriality, and the local results of \chref{I1}. The unrestricted
absolute case is deferred to \chref{I6}--\chref{I9}.

\topic{1--9}{Relative vanishing and the strict absolute case}
\subsection{Inputs and claims}\label{BG-chap-vanishing-inputs-and-claims}\label{BG-chap-vanishing}\label{group-D.1}

Use \hyperref[BG-chap-guide-the-question-and-the-meaning-of-a-proof-relative-to-inputs]{§1.1}, \(p>5\), rational boundaries and marked rational Cartier differences. Write \(H^i(X,L)\) for cohomology in integral Weil degree \(L\). Small models are projective birational morphisms extracting no prime.
 In relative vanishing, positive base dimension refers to the Stein image. The finite factor has exact faithful pushforward, so point images require the absolute case.

Assume marked resolution, principalization and \(\mathcal M_{\le d}\), the conclusions of A including §§\hyperref[BG-chap-geography-a-terminating-choice-of-steps]{I.2.25}--\hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{I.2.26} over all bases through dimension \(d\). These include terminating big klt adjoint programs with scaling and graph comparison, small rational factorialization and extraction of prescribed finite sets of exceptional orders with log discrepancies in \((0,1]\) over a klt pair. On rationally factorial models of relative Fano type we use finite chambers, rational polyhedrality, numerical descent and termination of every strictly negative program, preserving relative Fano type.

Assume absolute and relative D in smaller dimensions (trivial in dimension zero). Then §§\hyperref[BG-chap-depth-scope-and-induction-order]{I.1.11}--\hyperref[BG-chap-depth-two-adjoint-comparisons-and-duality]{I.1.15} give \({\rm CM}_{\le d}\), \hyperref[formula:D2]{(D2)} and \hyperref[formula:D4]{(D4)}. This suffices for \hyperref[formula:V1]{(V1)}, positive-base vanishing and the absolute reduction and non-lc branch of \hyperref[BG-chap-vanishing-absolute-endpoints-and-the-strict-threshold-branch]{§I.3.6} for \(d\ge3\). See \hyperref[BG-chap-assembly-i.-what-is-being-inducted-upon]{Step I} for the seeds. The absolute signs of \hyperref[BG-chap-vanishing-relative-d-and-both-signs]{§I.3.5} follow only after D in dimension \(d\). \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7} uses no such signs. The fixed index in §§\hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{I.6.1}--\hyperref[BG-chap-vanishing-a-natural-inclusion-through-the-negative-rank-one-program]{I.6.2} enters after B.

\subsection{Rounded comparison before relative vanishing}\label{BG-chap-vanishing-rounded-comparison-before-relative-vanishing}

\begin{proposition}[Rounded comparison on a marked resolution]\label{res:i3-rounded}
Under the inputs of \hyperref[BG-chap-vanishing-inputs-and-claims]{§I.3.1}, let \(X\) be quasi-projective \(\mathbb Q\)-factorial klt and \(A\) rational Cartier with \((X,C=\lceil A\rceil-A)\) klt. Put \(J=K_X+\lceil A\rceil\). If \(u:M\to X\) is a projective marked resolution with SNC total marking, then \[R u_* \mathcal O_M(K_M+\lceil u^*A\rceil)=\mathcal O_X(J),\qquad
 R u_*\mathcal O_M(\lfloor u^*P\rfloor)=\mathcal O_X(\lfloor P\rfloor),
 \qquad P=-A.\tag{V1}\label{formula:V1}\] Thus the second assertion takes \((X,\{P\})\) klt.\prooflater{i3-rounded}
\end{proposition}

\begin{lemma}[Rounded comparison under smooth refinement]\label{res:i3-refinement}
For a projective birational \(\pi:V\to U\) between smooth varieties and a rational divisor \(P\) on \(U\) with \(\{P\}\) and its total transform supported on SNC divisors, the floor and ceiling comparisons of \hyperref[formula:V1]{(V1)} hold for \(\pi\) and \(A=-P\).
\end{lemma}
\begin{proof}
Remove \(\lfloor P\rfloor\) by projection formula. Increase the positive fractions slightly to a common denominator \(m\) prime to \(p\). Both floors persist by finiteness of the supports and right continuity, including at integral pullback coefficients.

Étale locally take independent \(m\)-th roots of the coordinate divisors on \(U\), giving a tame Galois cover \(a:U'\to U\) with smooth source and Cartier \(a^*P\). Normalize \(V\) in the extension, obtaining \(b:V'\to V\) and \(g:V'\to U'\) projective birational, working componentwise with stabilizers if necessary. Étale locally \(V'\) has a smooth finite cover of degree prime to \(p\). Indeed after taking roots of units, the SNC monomials defining the cover have roots on the smooth cover obtained by rooting the coordinates on \(V\). This factors through normalization, with field degrees dividing powers of \(m\).

Resolve \(W\to V'\) projectively. For each local cover \(T\to V'\) resolve the main component of \(T\times_{V'}W\) by \(T_1\), localizing étale throughout. For \(q:T_1\to W\), the top differential followed by proper duality trace, tensored with \(\omega_W^{-1}\) and divided by the generic degree, splits \(\mathcal O_W\to Rq_*\mathcal O_{T_1}\) by finite étale trace generically. By \href{https://arxiv.org/pdf/1404.1827v2\#page=1}{Chatzistamatiou--Rülling, Theorem 1.1} for projective birational maps of excellent regular schemes, \(T_1\to T\) has no higher structure sheaf images. Finiteness and the splitting give the same for \(W\to V'\) by étale descent. Applying the theorem to \(W\to U'\) gives \(Rg_*\mathcal O_{V'}=\mathcal O_{U'}\).

Twist by \(a^*P\), push to \(U\) and take exact tame invariants. On \(V\) these are \(\mathcal O_V(\lfloor\pi^*P\rfloor)\), since invariant functions are downstairs functions and the prime test with ramification index \(e\) reads \(e(v(f)+\operatorname{coeff}_v\pi^*P)\ge0\). The same calculation on \(U\) proves the floor comparison. Duality gives the ceiling version.
\end{proof}

\begin{lemma}[Splitting off the ordinary direct images]\label{res:i3-dual-splitting}
For the data of \hyperref[res:i3-rounded]{Proposition~\ref*{res:i3-rounded}}, the ordinary images in \hyperref[formula:V1]{(V1)} are \(\mathcal O_X(J)\) and \(\mathcal O_X(\lfloor P\rfloor)\). Each is a direct summand of its derived image, with complementary cohomology given by the higher direct images.
\end{lemma}
\begin{proof}
The ordinary images in \hyperref[formula:V1]{(V1)} follow by strict transforms in one direction and pullback in the other. Indeed \(K_M+\lceil u^*A\rceil-u^*J\) is exceptional with coefficients \(>-1\), by klt and nonnegative rounding corrections. Pull back \({\rm div} f+J\ge0\) and use integrality. For the floor pull back \({\rm div} f+P\ge0\) and round down. Downstairs the two images are canonical duals without higher Ext by \({\rm CM}_d\). Proper duality applied to the canonical inclusion of the ceiling image therefore retracts the derived floor image onto its ordinary image, since the composite is the identity generically and the latter is torsion free. Biduality splits the ceiling image too, with complementary cohomology precisely its higher images.
\end{proof}

\begin{lemma}[Direct images on the contracting side of each step]\label{res:i3-exceptional}
For the data of \hyperref[res:i3-rounded]{Proposition~\ref*{res:i3-rounded}}, write \(u^*(K_X+C)=K_M+\Gamma\) and \(\Lambda=C^{\rm str}+\sum E\), with all exceptional primes reduced. There is a program from \(M\) to \(X\) such that, on every model \(X_i\) with pullback \(A_i\) of \(A\), the pair \((X_i,\lceil A_i\rceil-A_i)\) is klt. For \(J_i=K_i+\lceil A_i\rceil\) the contraction \(f_i\) at each step satisfies \(R^{>0}f_{i*}\mathcal O(J_i)=0\). At divisorial steps \(f_{i*}\mathcal O(J_i)=\mathcal O(J_{i+1})\).
\end{lemma}
\begin{proof}
Run a terminating big relative klt program for \((1-\eta)\Lambda+\eta\Gamma\), effective klt by SNC for small rational \(\eta>0\). Its adjoint stays positively proportional over \(X\) to \(K+\Lambda\) by crepancy of the other term. On a common resolution the old adjoint pullback minus the new one is effective by negativity. Its negative is nef over the wall and positive on a lift of a contracted curve in each affected fibre, by the two step signs. Thus the difference contains that whole connected fibre, since a curve meeting its support without lying in it would have positive degree against it. Hence every surviving zero place remains generically in the unchanged SNC open and the pair stays dlt. The excess over the crepant pullback is effective, positive on every remaining exceptional prime. Thus each step is negative on some such \(S\), and negativity kills the nef final excess. The final small morphism to rationally factorial \(X\) is an isomorphism by pullback of the pushdown of an ample divisor.

Write \(X_i\) for successive models and \(A_i\) for the pullback of \(A\). Put \(C_i=\lceil A_i\rceil-A_i\), \(J_i=K_i+\lceil A_i\rceil\). Then \(C_i\le\Lambda_i\), and \((X_i,C_i)\) is klt by lowering every floor coefficient of the dlt pair. At the contraction \(f_i:X_i\to T_i\), take a negative \(S\) as above, \(c=\operatorname{coeff}_S C_i\), \(\Lambda'=C_i+(1-c)S\). The pair with \(\Lambda'\) is plt. For each integer \(j\ge0\) \[
 J_i-jS-(K_i+\Lambda')\sim_{\mathbb Q,T_i}-(1-c+j)S
\] is relatively ample. Lower the other floors of \(\Lambda_i\) slightly, keeping coefficients at least those of \(C_i\). This gives a plt \(\Lambda''\ge\Lambda'\) with relatively ample negative adjoint by openness.

In \hyperref[formula:D2]{(D2)} the quotient degree minus the adjoint with boundary \({\rm Diff}_S(\Lambda'-S)-\delta_j\) is the restriction of the displayed ample difference up to principal adjustment. Since \(0\le\delta_j\le{\rm Diff}_S(0)\), this boundary lies between zero and the klt log Fano witness \({\rm Diff}_S(\Lambda''-S)\) over the Stein image. Apply lower relative D for positive-dimensional image and lower absolute D for a point, with the lower-dimensional extension of \hyperref[BG-chap-vanishing-relative-d-and-both-signs]{§I.3.5}. Thus the quotients have zero higher images. Descend from relative Serre vanishing for divisible multiples of \(-S\) to obtain \(R^{>0}f_{i*}\mathcal O(J_i)=0\). At a divisorial step the ordinary image is \(\mathcal O(J_{i+1})\) by the discrepancy test in \hyperref[res:i3-dual-splitting]{Lemma~\ref*{res:i3-dual-splitting}} with the target klt correction.
\end{proof}

\begin{proof}[Proof of {\hyperref[res:i3-rounded]{Proposition~\ref*{res:i3-rounded}}}]\phantomsection\label{prf:i3-rounded}
Prove the ceiling vanishing through codimension \(s\) simultaneously for all \(X,A,u\) in dimension \(d\), starting at the generic point. Resolve the program of \hyperref[res:i3-exceptional]{Lemma~\ref*{res:i3-exceptional}} by a common marked \(M'\), computing \(J_0\) on \(M\) by \hyperref[res:i3-refinement]{Lemma~\ref*{res:i3-refinement}}. At \(x\in X\) of codimension \(s\) localize by flat base change and propagate this computation. Divisorial steps were treated above. For a flip use \hyperref[res:i3-dual-splitting]{Lemma~\ref*{res:i3-dual-splitting}} on \(X_{i+1}\). By induction applied \emph{before} localization its complementary cohomology is supported in codimension at least \(s\). Any point \(y\) of that support surviving localization, with \(h:X_{i+1}\to X\), satisfies \[
 d-s\ge\dim\overline{\{y\}}\ge\dim\overline{\{h(y)\}}\ge d-s .
\]
Thus \(h(y)=x\) and \(y\) has finite residue degree over \(x\). The localized support is therefore finite, being closed in the special fibre with only closed points. On coherent sheaves with this finite support the push to the wall \(T_i\) is exact and faithful. The entire image is in degree zero by the negative side calculation, whereas any nonzero complementary cohomology sheaf would survive in its positive degree by finiteness. This proves propagation. At the final \(X\) we obtain the assertion at \(x\) for \(M'\), hence for \(M\) by \hyperref[res:i3-refinement]{Lemma~\ref*{res:i3-refinement}}. The floor assertion of \hyperref[formula:V1]{(V1)} follows from the ceiling assertion by proper duality and \({\rm CM}_d\) as in \hyperref[BG-chap-depth-two-adjoint-comparisons-and-duality]{§I.1.15}.
\end{proof}

\subsection{A point floor and ordered transport}\label{BG-chap-vanishing-a-point-floor-and-ordered-transport}

\begin{lemma}[A single plt floor over a closed point]\label{res:i3-point}
Let \(f:X\to Z\) be a contraction with \(\dim Z>0\), \(X\) rationally factorial of Fano type over \(Z\), and \(B\) a relative klt log Fano witness. Work near a closed point \(z\) on an affine base open. There exist a rationally factorial model \(h:Y\to X\) extracting just one prime \(S\) over \(z\), or the identity for an existing \(S\), and a plt witness \(\Gamma\) with floor \(S\), relatively ample negative adjoint and \(\Gamma\ge B^{\rm str}\) away from \(S\).
\end{lemma}
\begin{proof}

Increase the positive coefficients of \(B\) slightly, retaining klt and relative ampleness of the negative adjoint. In the threshold construction of \hyperref[BG-chap-depth-a-single-plt-divisor-on-a-small-modification]{§I.1.14}, principalize the fibre ideal by \(u:M\to X\), with divisor \(F\). For its nonexceptional components \(D_j\) viewed on \(X\), use
\[
 F'=F+\sum_j\eta_j u^*D_j+G'
\]
with small positive rational \(\eta_j\) and the small positive exceptional perturbation \(G'\) there. As there, scale down an ample pullback minus the exceptional divisor, add the generated \(-F\) and perturb, obtaining \(u^*A'-F'\) ample over \(Z\) with \(A'\) small. The free coefficients on \(F\) are independent by the triangular strict and exceptional blocks. Thus the minimum discrepancy ratio is unique on \(F\), since ratios off \(F\) diverge. The diluted transverse addition of Depth \hyperref[BG-chap-depth-a-single-plt-divisor-on-a-small-modification]{§I.1.14} gives a unique zero place \(S\) with ample negative adjoint downstairs. If exceptional, extract it for a slightly lowered boundary. Then \(-S\) is ample over \(X\) as there. Move the crepant plt threshold boundary slightly towards \(S\), using \(K_Y+S=h^*K_X+A_X(S)S\) and the initial strict margins to obtain \(\Gamma\). Otherwise take the threshold boundary itself.
\end{proof}

\begin{lemma}[Adjunction along the program of the point floor]\label{res:i3-floor}
For the model constructed in \hyperref[res:i3-point]{Lemma~\ref*{res:i3-point}}, the relative \(-S\)-program is birational and ends with \(-S_i\) relatively nef. It preserves the floor and a plt principal completion. On every model the normal floor \(S_i\) over \(z\) has a klt log Fano witness \(\Xi_i\ge {\rm Diff}_{S_i}(0)+B_i^{\rm off}|_{S_i}\), where \(B_i^{\rm off}\) consists of the surviving terms of \(B\) away from \(S_i\).
\end{lemma}
\begin{proof}
Complete \(\Gamma\) to a plt principal marking \(\Gamma+P\) by \hyperref[formula:D4]{(D4)}, \(P\sim_{\mathbb Q}-(K_Y+\Gamma)\). The \(-S\)-program starts in relative Fano type by lowering the floor slightly. A nonzero base function vanishing at \(z\) gives an effective representative of a positive multiple of \(-S\), excluding fibre type. Every step is \(S\)-positive, retaining \(S\), and the principal completion stays crepant and plt. Each \(S_i\) is proper over \(z\), normal by \hyperref[formula:D2]{(D2)}, and \(P_i|_{S_i}\) is big by the section ratios of \hyperref[BG-chap-depth-a-single-plt-divisor-on-a-small-modification]{§I.1.14}. Thus \(S_i\) has a rational klt log Fano witness
\[
 \Xi_i\ge{\rm Diff}_{S_i}(0)+B_i^{\rm off}|_{S_i},
\]
where \(B_i^{\rm off}\) denotes surviving strict terms away from \(S_i\). Indeed for \(P_i|_{S_i}\sim_{\mathbb Q} A_i+E_i\), \(A_i\) ample and \(E_i\ge0\), replace a small fraction of \(P_i|_{S_i}\) in the full adjunction boundary by that fraction of \(E_i\), preserving klt.
\end{proof}

\begin{lemma}[Transport through ties and restriction to the floor]\label{res:i3-ordered}
In the setting of \hyperref[res:i3-point]{Lemma~\ref*{res:i3-point}}, for a relatively nef integral Weil \(D\) write \[
 H=h^*D,\qquad L_0=H-aS,\quad 0\le a<1,\qquad L_0\text{ integral}.
\] Then \(Rh_*\mathcal O_Y(L_0)=\mathcal O_X(D)\). Order the \(-S\)-program by the nef supports \(H_i-rS_i\) and take the offsets \(u=a+j\) successively for \(j=0,1,\ldots\). At each offset cross all remaining walls \(r\le u\), including every tie, before advancing. The derived images of \(L_j=H_i-uS_i\) over \(Z\) agree across these walls. On the resulting model \(L_j\) is relatively nef and the higher images for \(L_{j+1}\) surject onto those for \(L_j\).
\end{lemma}
\begin{proof}
The floor comparison \hyperref[formula:V1]{(V1)} on a common resolution gives \(Rh_*\mathcal O_Y(L_0)=\mathcal O_X(D)\), since \((Y,aS)\) is klt. Starting at \(r=0\), increase \(r\) while \(H_i-rS_i\) is relatively nef. At each finite wall rational polyhedrality gives a rational parameter and an \(S_i\)-positive ray on the zero face. Contract or flip it. Numerical descent with the same principal adjustment identifies the two support pullbacks and preserves nefness. Termination yields a finite list of nondecreasing walls and nef final \(-S\).

For \(u=a+j,\ j\in\mathbb Z_{\ge0}\), transport \(L_j=H_i-uS_i\) through all remaining walls \(r\le u\), \emph{including ties}, before restricting. At each,
\[H_i-rS_i=L_j+(u-r)S_i,\qquad 0\le u-r<1.\tag{V2}\label{formula:V2}\]
Indeed \(r>u-1\) since all ties at \(u-1\) were taken, or \(u=a<1\) at the first test. Here \(L_j\) stays integral by pushforward and survival of \(S_i\). The common support thus has floor \(L_j\) and klt fraction on both sides by the plt completion. Apply \hyperref[formula:V1]{(V1)} on a common resolution for divisorial and small steps alike.

On the model after those ties \(L_j\) is relatively nef. By \hyperref[formula:D2]{(D2)} the restriction quotient for \(L_j\) has integral degree \(G_j\) and \(G_j+\delta_j\) is nef on \(S_i\), \(0\le\delta_j\le{\rm Diff}_{S_i}(0)\). With \(\Xi_i\) from \hyperref[res:i3-floor]{Lemma~\ref*{res:i3-floor}}, lower absolute vanishing applied to the boundary \(\Xi_i-\delta_j\) by \hyperref[BG-chap-depth-two-adjoint-comparisons-and-duality]{§I.1.15} kills its positive cohomology. Consequently for each \(k>0\) one obtains \[R^k f_{i*}\mathcal O(L_{j+1})\longrightarrow R^k f_{i*}\mathcal O(L_j)
 \quad\text{surjective},\tag{V3}\label{formula:V3}\] where \(f_i\) is the structure map on that model. One then transports the source to the next offset by \hyperref[formula:V2]{(V2)}.
\end{proof}

\begin{proposition}[Relative nef vanishing over a positive-dimensional base]\label{res:i3-nef}
Under the inputs of \hyperref[BG-chap-vanishing-inputs-and-claims]{§I.3.1}, let \(f:X\to Z\) be a contraction with \(\dim Z>0\), and \(X\) rationally factorial of Fano type over \(Z\). For every relatively nef integral Weil divisor \(D\) one has \(R^{>0}f_*\mathcal O_X(D)=0\).
\end{proposition}
\begin{proof}
Fix a closed point \(z\) and use \hyperref[res:i3-point]{Lemma~\ref*{res:i3-point}} and \hyperref[res:i3-ordered]{Lemma~\ref*{res:i3-ordered}}. On the final model the reduced fibre is \(S_i\) by connectedness and nefness of \(-S_i\), as in \hyperref[formula:D3]{(D3)}. For \(u\) beyond all walls every \(L_{j+h}\), \(h\ge0\) integral, is relatively nef. The quotient vanishings therefore apply on all divisible thickenings of \(S_i\). Formal functions and faithful completion as in \hyperref[BG-chap-depth-two-adjoint-comparisons-and-duality]{§I.1.15} give higher image vanishing for \(L_j\) at \(z\). Descend by \hyperref[formula:V2]{(V2)}--\hyperref[formula:V3]{(V3)} and vary \(z\), obtaining \[\boxed{D\ \text{relatively nef}\quad\Longrightarrow\quad
 R^{>0}f_*\mathcal O_X(D)=0.}\tag{V4}\label{formula:V4}\]
\end{proof}

\subsection{A strictly negative relative endpoint}\label{BG-chap-vanishing-a-strictly-negative-relative-endpoint}

\begin{proposition}[Strictly negative relative vanishing]\label{res:i3-negative}
Under the inputs of \hyperref[BG-chap-vanishing-inputs-and-claims]{§I.3.1}, let \(f:X\to Z\) be a contraction with \(\dim Z>0\) and \(X\) rationally factorial klt. If \(D\) is integral Weil and both \(-D\) and \(D-K_X\) are relatively ample, then \(R^{>0}f_*\mathcal O_X(D)=0\). If the generic fibre has positive dimension, then also \(f_*\mathcal O_X(D)=0\).
\end{proposition}
\begin{proof}
On an affine base neighbourhood take \(B\ge0\), \(B\sim_{\mathbb Q}-D\), klt by \hyperref[formula:D4]{(D4)}, a relative log Fano witness. Construct the floor of \hyperref[res:i3-point]{Lemma~\ref*{res:i3-point}} in \hyperref[BG-chap-vanishing-a-point-floor-and-ordered-transport]{§I.3.3} retaining \(B\) away from \(S\), complete and run the \(-S\)-program to relative nefness. Follow the common rational principal expression \(P^*=D+B\) on every model, writing \[
 P_i^*=J_i+B_i^{\rm off}+b_i S_i,\qquad
 J_i=\lfloor P_i^*\rfloor,\quad 0\le b_i<1 .
\] The correction is klt by comparison with the completed plt pair, lowering its only floor. Thus the second comparison of \hyperref[formula:V1]{(V1)} computes identical derived images over the base throughout, including the extraction. Only \(S\) can be a new prime.

On the last floor take \(\Xi\) from \hyperref[res:i3-floor]{Lemma~\ref*{res:i3-floor}} in \hyperref[BG-chap-vanishing-a-point-floor-and-ordered-transport]{§I.3.3} dominating \({\rm Diff}_S(0)+B^{\rm off}|_S\). Each \hyperref[formula:D2]{(D2)} quotient for \(J-jS\), \(j\ge0\), has degree \[
 G_j\sim_{\mathbb Q}-B^{\rm off}|_S-(b+j)S|_S-\delta_j .
\] Its difference from the adjoint with boundary \(\Xi-B^{\rm off}|_S-\delta_j\) is ample since \(-S\) is relatively nef. Lower absolute vanishing and formal functions give \[\boxed{-D,\ D-K_X\ \text{relatively ample}\quad\Longrightarrow\quad
 R^{>0}f_*\mathcal O_X(D)=0.}\tag{V5}\label{formula:V5}\] For positive-dimensional generic fibre the ordinary image also vanishes by anti-ampleness and torsion-freeness.
\end{proof}

\subsection{Relative D and both signs}\label{BG-chap-vanishing-relative-d-and-both-signs}

\begin{proposition}[Relative vanishing for a nef and big difference]\label{res:i3-relative}
Under the inputs of \hyperref[BG-chap-vanishing-inputs-and-claims]{§I.3.1}, let \(f:X\to Z\) be a relatively Fano type contraction, \(\dim Z>0\), \(D\) integral rational Cartier with \(D-(K_X+\Delta)\) relatively nef and big for rational effective klt \(\Delta\). Then \(R^{>0}f_*\mathcal O_X(D)=0\).
\end{proposition}
\begin{proof}
A small rational factorialization is of Fano type over \(Z\) and \(X\) by Kodaira perturbation of the pulled-back witness, using bigness over a birational base. The integral transform of \(D\) equals its rational pullback. Thus \hyperref[formula:V4]{(V4)} over \(X\) and the ordinary prime test preserve cohomology and derived images.

On the \(\mathbb Q\)-factorial model, work over an affine base and write \[
 D=K_X+C+A,\qquad C\ge0\ \text{big over }Z,\qquad (X,C)\ \text{klt},
 \qquad A\sim_{\mathbb Q}0.
\] For the nef big difference \(N\sim_{\mathbb Q}A_0+E\), \(A_0\) relatively ample and \(E\ge0\), add \(\epsilon E\) to \(\Delta\), then a diluted member of \((1-\epsilon)N+\epsilon A_0\) by \hyperref[formula:D4]{(D4)}. In the \(D\)-program \(C_i\) stays klt by graph comparison and relatively big by inclusion of generic-fibre sections. The same rational principal \(A\) has \(\lceil A_i\rceil-A_i=C_i\), so \hyperref[formula:V1]{(V1)} transports \(D_i\) through each step. Use \hyperref[res:i3-nef]{Proposition~\ref*{res:i3-nef}}, \hyperref[formula:V4]{(V4)}, at a nef end. At a Mori end \(-D_i,D_i-K_i\) are ample over its target, the latter since \(C_i\) has positive degree on the moving ray by testing a general fibre curve outside the effective part of a Kodaira decomposition. The target dominates \(Z\), so \hyperref[formula:V5]{(V5)} and the zero ordinary image in \hyperref[res:i3-negative]{Proposition~\ref*{res:i3-negative}} finish by Leray.
\end{proof}

\begin{corollary}[Relative vanishing on nonfactorial strata]\label{res:i3-nonfactorial}
Under the inputs of \hyperref[BG-chap-vanishing-inputs-and-claims]{§I.3.1}, for a contraction \(f:U\to Z\) with \(\dim Z>0\), let \(\Xi\) be a rational relative log Fano witness, \(0\le\Theta\le\Xi\), and \(G\) integral Weil with \(G-(K_U+\Theta)\) rational Cartier relatively nef and big. Then \(R^{>0}f_*\mathcal O_U(G)=0\). Neither summand of the difference need be rational Cartier. In particular \[0\le\delta\le\Xi,\quad G+\delta\ \text{rational Cartier relatively nef}
 \quad\Longrightarrow\quad R^{>0}f_*\mathcal O_U(G)=0\tag{V6}\label{formula:V6}\]
\end{corollary}
\begin{proof}
On a small factorialization for \(\Xi\), the transform of \(\Theta\) is klt and the difference pulls back. Apply \hyperref[res:i3-relative]{Proposition~\ref*{res:i3-relative}} over \(Z\) and over \(U\), where the difference is trivial and big by birationality. Smallness gives the ordinary image, hence the extension by Leray. For \hyperref[formula:V6]{(V6)} use \(\Theta=\Xi-\delta\).
\end{proof}

\begin{corollary}[The two absolute signs assuming absolute vanishing]\label{res:i3-signs}
Assume the inputs of \hyperref[BG-chap-vanishing-inputs-and-claims]{§I.3.1} and absolute D in dimension \(d\). Let \(U\) be a projective \(d\)-fold with a rational klt log Fano witness \(\Xi\), \(G\) integral Weil and \(0\le\delta\le\Xi\) rational with \(G+\delta\) rational Cartier. If \(G+\delta\) is nef, then \(H^i(U,G)=0\) for \(i>0\). If \(-(G+\delta)\) is nef and big, then \(H^i(U,G)=0\) for \(0<i<d\).
\end{corollary}
\begin{proof}
On a small factorialization of \((U,\Xi)\), of Fano type by Kodaira perturbation, test the transforms of \((G,\Xi-\delta)\) and \((K_U-G,\delta)\), respectively. The differences \(G+\delta-(K_U+\Xi)\) and \(-(G+\delta)\) pull back and are nef and big in their respective cases. Apply D upstairs and \hyperref[res:i3-relative]{Proposition~\ref*{res:i3-relative}} over \(U\), using bigness over a birational base. Smallness and Leray descend the vanishing. Duality and \({\rm CM}_d\) for \(G\) give \(H^i(U,G)=0\) for \(0<i<d=\dim U\).
\end{proof}

\subsection{Absolute endpoints and the strict threshold branch}\label{BG-chap-vanishing-absolute-endpoints-and-the-strict-threshold-branch}

\begin{proposition}[Absolute vanishing with a non-lc completion]\label{res:i3-strict}
Under the inputs of \hyperref[BG-chap-vanishing-inputs-and-claims]{§I.3.1}, let \(X,\Delta,D_X\) satisfy the hypotheses of \hyperref[BG-assertion-D]{Theorem D} with \(d\ge3\). If \(K_X+P\sim_{\mathbb Q}0\) for some effective rational \(P\) with \((X,P)\) non-lc, then \(H^i(X,D_X)=0\) for every \(i>0\).
\end{proposition}
\begin{proof}
Write \(D=D_X\). Over a point the argument of \hyperref[BG-chap-vanishing-relative-d-and-both-signs]{§I.3.5} reduces to nef \(D\) on a rationally factorial Fano type model or \(-D,D-K_X\) ample on a rationally factorial rank-one Fano. A positive-dimensional Mori base uses \hyperref[formula:V5]{(V5)}. An effective non-lc rational completion \(K_X+P\sim_{\mathbb Q}0\) stays effective and non-lc by crepancy since no prime is extracted. The two remaining cases follow from \hyperref[res:i3-nef-absolute]{Lemma~\ref*{res:i3-nef-absolute}} and \hyperref[res:i3-negative-absolute]{Lemma~\ref*{res:i3-negative-absolute}}, using the seeds of \hyperref[BG-chap-assembly-i.-what-is-being-inducted-upon]{Step I}.
\end{proof}

\begin{lemma}[A single threshold place with prescribed lower bounds]\label{res:i3-threshold}
On a projective rationally factorial \(X\) suppose \(B_0\) is a klt log Fano witness and \(C\ge0\) is non-lc with ample negative adjoint. After perturbing the final boundary, the first lc threshold from \(B_0\) has a unique zero place \(S\). Retaining or extracting \(S\) gives a plt log Fano witness with floor \(S\) and a plt principal completion. The witness may retain away from \(S\) a prescribed \(B\) dominated with strict margins at its positive coefficients by both ends.
\end{lemma}
\begin{proof}
On a common resolution use the construction of \hyperref[BG-chap-vanishing-a-point-floor-and-ordered-transport]{§I.3.3} with \(F=u^*C\) and replace \(A'\) there by \(C+\epsilon A_0\) for fixed ample \(A_0\). The residual \(u^*(C+\epsilon A_0)-F'\) is ample for sufficiently small positive perturbations relative to \(\epsilon\), by cancellation of \(F\) and the same exceptional calculation. Independently perturb the coefficients lying over all the components of \(C\), including the strict ones, as in \hyperref[BG-chap-vanishing-a-point-floor-and-ordered-transport]{§I.3.3}. Add a diluted transverse member of the residual and push down the sum with \(F'\) to \(C'\). The sum pulls back unchanged by its rational principal expression relative to \(u^*(C+\epsilon A_0)\). Off \(F\) the old marked discrepancies stay positive for small perturbations by bare klt. The segment from \(B_0\) to \(C'\) keeps negative adjoint ample. Its first threshold remains below one by the original strict violation. For a place with discrepancy \(a>0\) at the initial end and \(b<0\) at the final end the ratio is \(a/(a-b)\). The independent perturbations separate these ratios on the resolution, and the diluted member contributes none. SNC gives just one zero place \(S\) at the threshold. Extract it or use the identity, then obtain the plt witness and principal completion as before. A prescribed boundary \(B\) dominated with strict margin at its positive coefficients by both ends is retained away from \(S\).
\end{proof}

\begin{lemma}[Negative degrees on a rank-one model with a plt floor]\label{res:i3-rank-one}
For \(d\ge3\), on a projective rank-one \(\mathbb Q\)-factorial Fano type \(d\)-fold \(W\) with plt principal completion of floor \(S\) and a log Fano witness on \(S\) dominating \({\rm Diff}_S(0)\), take any anti-ample integral Weil \(T\). Then \[
 H^i(W,T)=0\qquad(1\le i\le d-2).
\] If \(-L,L-K_W\) are ample for an integral Weil \(L\), then \(H^i(W,L)=0\) for all \(i>0\).
\end{lemma}
\begin{proof}
For large divisible \(j\) the displayed vanishing holds for \(T-jS\) by \({\rm CM}_d\), duality and Serre vanishing, since \(S\) is ample. Descend using \hyperref[formula:D2]{(D2)} and the negative sign of \hyperref[res:i3-signs]{Corollary~\ref*{res:i3-signs}} in dimension \(d-1\) for \(G_j+\delta_j=(T-jS)|_S\), anti-ample. If \(-L,L-K_W\) are ample, apply this to \(L\) and \(K_W-L\). Duality supplies the remaining degree \(d-1\), since \(d\ge3\), and the top group vanishes since \(K_W-L\) has no sections.
\end{proof}

\begin{lemma}[The nef endpoint with a non-lc completion]\label{res:i3-nef-absolute}
Let \(X\) be projective rationally factorial of Fano type, \(d=\dim X\ge3\), with \(P\ge0\) rational, \(K_X+P\sim_{\mathbb Q}0\) and \((X,P)\) non-lc. For any nef integral Weil \(D\) one has \(H^i(X,D)=0\) for \(i>0\).
\end{lemma}
\begin{proof}
For a klt log Fano witness \(B_0\), an effective \(C\) sufficiently close to \(P\) on the open segment from \(B_0\) to \(P\) is still non-lc and has ample negative adjoint. For the extraction or identity \(h:Y\to X\) of \hyperref[res:i3-threshold]{Lemma~\ref*{res:i3-threshold}} use \(H=h^*D\), \(L_0=H-aS\) with \(0\le a<1\), and the ordered \(-S\)-program of \hyperref[BG-chap-vanishing-a-point-floor-and-ordered-transport]{§I.3.3}. It now ends at a Mori contraction \(g:W\to T\) at finite \(r_*\ge0\), since a negative nonzero effective class \(-S\) cannot be nef on a projective variety. At the least \(u\in a+\mathbb Z_{\ge0}\) with \(u\ge r_*\), \hyperref[formula:V2]{(V2)}--\hyperref[formula:V3]{(V3)} reduce to \[
 L=H_W-uS_W\equiv_T-(u-r_*)S_W .
\] If \(u=r_*\), first subtract \(S_W\) once using the nef quotient, so the adjusted difference \(u-r_*\) lies in \((0,1]\). Each wall was already crossed at its tie. The completed boundary still has a big effective term off \(S_W\) by inclusion of sections, and its restriction gives a witness on \(S_W\) by \hyperref[BG-chap-vanishing-a-point-floor-and-ordered-transport]{§I.3.3}. Writing the completion as \(S_W+R_W\), we have \(L-K_W\equiv_T (1-u+r_*)S_W+R_W\). The big \(R_W\) has positive degree on the moving ray even at \(u-r_*=1\). Thus \(-L,L-K_W\) are ample over \(T\). Use \hyperref[formula:V5]{(V5)} and zero ordinary image when \(\dim T>0\), or \hyperref[res:i3-rank-one]{Lemma~\ref*{res:i3-rank-one}} over a point.
\end{proof}

\begin{lemma}[The negative endpoint with a non-lc completion]\label{res:i3-negative-absolute}
Let \(X\) be a projective rationally factorial klt Fano \(d\)-fold of rank one, \(d\ge3\), with \(P\ge0\) rational, \(K_X+P\sim_{\mathbb Q}0\) and \((X,P)\) non-lc. If \(D\) is integral Weil and \(-D,D-K_X\) are ample, then \(H^i(X,D)=0\) for \(i>0\).
\end{lemma}
\begin{proof}
Write \(D\sim_{\mathbb Q}tK_X\), \(0<t<1\), by rational numerical descent. Set \(c=\operatorname{lct}(X;P)<1\) and choose \[
 \max(0,c+t-1)<\beta<\min(c,t).
\] Take \(B=\beta P+(t-\beta)G\sim_{\mathbb Q}-D\) klt by a diluted \(G\sim_{\mathbb Q}-K_X\). Choose \(0<\gamma<1-t\) with \(\beta+\gamma>c\). Slightly increase the positive coefficients to \(B_0\) preserving klt and ampleness of both negative adjoints for \(B_0\) and \(C=B_0+\gamma P\). The latter pair is non-lc. Use \hyperref[res:i3-threshold]{Lemma~\ref*{res:i3-threshold}} retaining \(B\), and \hyperref[formula:V1]{(V1)} for the common principal \(D+B\) as in \hyperref[BG-chap-vanishing-a-strictly-negative-relative-endpoint]{§I.3.4}. Run \(-S\) to a Mori contraction \(g:W\to T\), with final integral floor \[
 J\sim_{\mathbb Q}-B^{\rm off}-bS,\qquad 0\le b<1 .
\] When \(-J\) has positive degree on the moving Mori ray, \(J-K_W\) also has positive degree there by the completed boundary with big residual term off \(B^{\rm off}+S\). If the degree of \(-J\) is zero, then \(b=0\), and the same two strict inequalities hold for \(J-S\). To return to \(J\) in this case, the restriction quotient has degree \(G_J\sim_{\mathbb Q}-B^{\rm off}|_S-\delta_J\). Its difference from the adjoint with boundary \(\Xi-B^{\rm off}|_S-\delta_J\) is ample by \hyperref[BG-chap-vanishing-a-point-floor-and-ordered-transport]{§I.3.3}, even when \(T\) has positive dimension. Lower absolute D applies to this quotient. Thus in either case \hyperref[formula:V5]{(V5)} over a positive-dimensional base, or \hyperref[res:i3-rank-one]{Lemma~\ref*{res:i3-rank-one}} over a point, finishes the proof.
\end{proof}

\subsection{A splitting on the actual generic fibre}\label{BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre}

\begin{lemma}[Geometric integrality of the actual generic fibre]\label{res:i3-integral}
Under the inputs of \hyperref[BG-chap-vanishing-inputs-and-claims]{§I.3.1}, let \(g:T\to Z\) be a Fano type contraction with \(\dim Z>0\) as in \hyperref[formula:V4]{(V4)}, allowing also nonfactorial \(T\), and \(K=k(Z)\). For \(p>\dim T+1\), the extension \(k(T)/K\) is regular and the actual generic fibre \(F\) is geometrically integral.
\end{lemma}
\begin{proof}
First pass, if necessary, to the small rational factorialization of \hyperref[BG-chap-vanishing-relative-d-and-both-signs]{§I.3.5}. This preserves Fano type over \(Z\) and the extension \(k(T)/K\). Keep the notation \(g:T\to Z\) for this model. On a projective marked resolution \(u:W\to T\), \[
 R(gu)_*\mathcal O_W=\mathcal O_Z
\] by \hyperref[formula:V1]{(V1)} at zero and \hyperref[formula:V4]{(V4)}. The same equality holds on any projective smooth resolution by a common smooth refinement and \hyperref[res:i3-refinement]{Lemma~\ref*{res:i3-refinement}} at zero. Thus the regular proper generic fibre \(W_K\) has \(\chi(\mathcal O_{W_K})=1\). By \href{https://ems.press/content/serial-article-files/26214\#page=10}{O. Haution, \emph{Invariants of upper motives}, Documenta Math. 18 (2013), 1555--1572, Theorem 5.1(ii), pp.~1564--1565}, on a complete variety over any field of dimension \(<p-1\) the \(p\)-adic valuation of its index equals that of the gcd of all coherent Euler characteristics. Indeed the dimension correction \(\lfloor\dim W_K/(p-1)\rfloor\) is zero here, and the reverse divisibility follows by taking the skyscraper sheaves of closed points. It follows that there is a closed point of degree prime to \(p\). The residue extension is separable, so the cotangent space of the regular local ring surjects onto the fibre of the relative differentials, giving smoothness there by the dimension criterion. Thus \(k(T)/K\) is separably generated with constants \(K\) by properness, normality and contraction. This regular extension gives geometric integrality of every integral model.
\end{proof}

\begin{lemma}[A multisection killing the derived inclusion]\label{res:i3-multisection}
Let \(g:T\to Z\) be a Fano type contraction with \(\dim Z>0\) as in \hyperref[formula:V4]{(V4)}, with \(T\) rationally factorial and \(J'=g^*N'\) an integral Weil divisor, \(N'\) rational Cartier, with \(R^{>0}g_*\mathcal O_T(J')=0\). Write \(\mathcal L'=g_*\mathcal O_T(J')\). Assume \(F_0\) is an effective integral Weil divisor containing in its support a multisection of degree prime to \(p\). Then \[Rg_*\big(\mathcal O_T(J'-F_0)\longrightarrow\mathcal O_T(J')\big)
       \quad\text{is zero in the derived category of } Z.\tag{V7}\label{formula:V7}\] Here \(F_0\) need not be normal or Cartier. A multisection means the closure in \(T\) of a closed point of the actual generic fibre \(F\) with the indicated degree.
\end{lemma}
\begin{proof}

Take a marked resolution \(a:Z_1\to Z\) with SNC support of \(N_1=a^*N'\). Resolve the multisection and the induced rational map to \(Z_1\), obtaining smooth \(W\) with \(b:W\to T\) and \(q:W\to Z_1\), \(gb=aq\). The morphism \(q\) is proper generically finite separable of degree \(s\) prime to \(p\). There is a natural restriction \[
 \mathcal O_T(J')\longrightarrow Rb_*\mathcal O_W(\lfloor q^*N_1\rfloor).
\] At the generic point of the multisection \(J'\) is zero, so a local section restricts there as a regular function. Its \(m\)-th power extends on the corresponding open of \(W\) as a section in degree \(m q^*N_1\) by pulling back the Cartier section for \(mJ'\), for \(mN'\) Cartier. Round by the prime test, then map the ordinary image into the derived image by truncation. The composite from \(\mathcal O_T(J'-F_0)\) vanishes by generic evaluation on the multisection, since these sections vanish along every horizontal component of \(F_0\).

There is a trace to \(\mathcal O_{Z_1}(\lfloor N_1\rfloor)\) on the derived image by \(q\). To see this use \[
 \lfloor q^*\{N_1\}\rfloor\le R_q=K_W-q^*K_{Z_1}
\] for compatible canonical frames. For a prime on \(W\), write \(m_i>0\) for the orders of the SNC coordinates through its image occurring in the fractional support. Pulling back a logarithmic top form gives order at least \(-1\), since only one logarithmic uniformizer can occur in a nonzero wedge. Thus \(R_q\) has coefficient at least \(\sum m_i-1\), sufficient since the fractions are strictly below one. At primes with no such coordinates use regularity of the differential. This proof applies to exceptional primes and allows inseparable residue extensions. Include into \(\omega_{W/Z_1}\otimes q^*\mathcal O_{Z_1}(\lfloor N_1\rfloor)\), then take proper duality trace.

Finally there is a natural map \[
 Ra_*\mathcal O_{Z_1}(\lfloor N_1\rfloor)
     \longrightarrow Rg_*\mathcal O_T(J')=\mathcal L'.
\] Resolve \(T\) and the map to \(Z_1\) simultaneously by \(v:M\to T\), \(h:M\to Z_1\). Pull sections to \(\mathcal O_M(\lfloor h^*N_1\rfloor)\), which equals \(\mathcal O_M(\lfloor v^*J'\rfloor)\). Compute the latter by \hyperref[formula:V1]{(V1)}. After applying \(Rg_*\) to restriction and composing all maps, the endomorphism of the torsion-free sheaf \(\mathcal L'\) is multiplication by \(s\), as seen at the generic point by separable trace. It is invertible. Since restriction kills the map from \(J'-F_0\), this proves \hyperref[formula:V7]{(V7)}. The proof allows \(p\) to divide all the displayed divisor indices.
\end{proof}

\subsection{Rounded comparison on a nonfactorial model}\label{BG-chap-vanishing-changing-a-big-test-on-a-klt-calabiyau-boundary}
\begin{corollary}[Ceiling comparison on a nonfactorial model]\label{res:i3-ceiling}
Under the inputs of \hyperref[BG-chap-vanishing-inputs-and-claims]{§I.3.1} through \(\dim S\), let \((S,\Theta)\) be effective rational klt, \(A\) rational Cartier with \(\lceil A\rceil-A\le\Theta\). Then the ceiling assertion of \hyperref[formula:V1]{(V1)} holds on \(S\) without rational factoriality.
\end{corollary}
\begin{proof}
A point is immediate. In positive dimension, on a small rational factorialization the correction is klt by domination by the crepant transform of \(\Theta\). The source has Fano type over \(S\) by relative Kodaira perturbation. The adjoint difference for this correction is pulled from \(S\), hence nef and big over this birational base. Then \hyperref[res:i3-relative]{Proposition~\ref*{res:i3-relative}} and smallness give the desired derived image. Apply \hyperref[formula:V1]{(V1)} of \hyperref[res:i3-rounded]{Proposition~\ref*{res:i3-rounded}} upstairs on a common resolution and smooth refinement to return to the given resolution. Only inputs through \(\dim S\) enter.
\end{proof}

\subsection{Step III. The relative and strict parts of vanishing}\label{BG-chap-assembly-iii.-the-relative-and-strict-parts-of-vanishing}

First, \hyperref[formula:D2]{(D2)} of \hyperref[res:i1-fi]{Proposition~\ref*{res:i1-fi}} in dimension \(d\) uses only the local trace, local cohomology and \({\rm CM}_{d-1}\) in Depth §§\hyperref[BG-chap-depth-two-local-cohomology-facts]{I.1.12}--\hyperref[BG-chap-depth-exact-plt-restriction-including-nonclosed-centres]{I.1.13}. In particular it is available for the two quotients in \hyperref[formula:D5]{(D5)}. For \(d\ge3\) now apply \hyperref[res:i1-depth]{Proposition~\ref*{res:i1-depth}}, \hyperref[formula:D1]{(D1)}, with \(m=d\), using II and lower absolute vanishing on the closed exceptional divisor of dimension \(d-1\), extended by small modification and large twists. For \(d=2\) use depth two by reflexivity. For \hyperref[formula:V1]{(V1)} of \hyperref[res:i3-rounded]{Proposition~\ref*{res:i3-rounded}}, smooth refinements preserve both floors after the indicated denominator change. Duality splits the higher-image error. Induct on target codimension in the exceptional program, using lower absolute or relative vanishing according as the floor image is a point or positive-dimensional. On the flip side localize only after imposing the global codimension hypothesis, thus covering nonclosed centres.

In Vanishing §§\hyperref[BG-chap-vanishing-a-point-floor-and-ordered-transport]{I.3.3}--\hyperref[BG-chap-vanishing-relative-d-and-both-signs]{I.3.5} a closed point on a positive-dimensional base permits an effective relative representative of the negative floor. Ordered transport in \hyperref[res:i3-ordered]{Lemma~\ref*{res:i3-ordered}} and the lower test there give \hyperref[formula:V4]{(V4)}, then \hyperref[formula:V5]{(V5)} with the strict signs and \hyperref[formula:V6]{(V6)} with the witness of \hyperref[res:i3-nonfactorial]{Corollary~\ref*{res:i3-nonfactorial}}. For a rational Cartier difference apply relative vanishing also over the projective small modification. These results already apply to birational maps onto positive-dimensional targets in absolute problems.

For \(d\ge3\), \hyperref[res:i3-strict]{Proposition~\ref*{res:i3-strict}} in Vanishing \hyperref[BG-chap-vanishing-absolute-endpoints-and-the-strict-threshold-branch]{§I.3.6} handles the absolute branch admitting a non-lc rational anticanonical completion. Its principal marking persists along the program. Use both lower signs on the plt divisor, including the negative sign in degree one, and the ordered wall comparison. This requires neither B nor C in dimension \(d\).

\topic{10--12}{Adjunction and the weak lift}
\subsection{Target, dependencies and order}\label{BG-chap-complements-target-dependencies-and-order}\label{BG-chap-complements}\label{group-B and C}

Use the notation, hypotheses and quantifiers of §§\hyperref[BG-chap-guide-the-question-and-the-meaning-of-a-proof-relative-to-inputs]{1.1}--\hyperref[BG-chap-guide-arithmetic-and-cohomological-conclusions]{1.3}. Coefficients and linear equivalences here are rational unless specified. Put \(N=-(K_X+B)\) and call \((X,B)\) exceptional if every completion is klt.
\begin{lemma}[Complement rounding from a principal relation]\label{res:i3-rounding}
For \hyperref[BG-assertion-B]{Theorem B} it suffices to find an lc completion \(\Psi\) with \(n(K_X+\Psi)=\operatorname{div}w\) for bounded \(n=n(d,R)>0\).
\end{lemma}
\begin{proof}
Take common multiples by powering \(w\), allowing \(p\mid n\). At \(b<1\), \(n\psi\ge\lceil nb\rceil\ge\lfloor(n+1)b\rfloor\), and at one lc forces equality.
\end{proof}

Use marked projective resolution and principalization (through \(d+1\) for the cone in \hyperref[res:i3-lift]{Proposition~\ref*{res:i3-lift}} and its consequences), \(\mathcal M_{\le d}\) of \hyperref[BG-chap-vanishing-inputs-and-claims]{§I.3.1} including rational numerical descent, \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=50}{LB, Lemma 6.3} at closed points and \hyperref[formula:D4]{(D4)} for semiample additions. Before C, \hyperref[BG-chap-complements-a-lift-before-c]{§I.3.12} uses B and both absolute and relative D in dimensions \(<d\), including the extension without factoriality, \hyperref[formula:D2]{(D2)}, \hyperref[formula:D4]{(D4)}, Cohen--Macaulayness and duality of §§\hyperref[BG-chap-depth-two-local-cohomology-facts]{I.1.12}--\hyperref[BG-chap-depth-two-adjoint-comparisons-and-duality]{I.1.15}, and \hyperref[formula:V1]{(V1)}, \hyperref[formula:V4]{(V4)}, \hyperref[formula:V5]{(V5)} of §§\hyperref[BG-chap-vanishing-rounded-comparison-before-relative-vanishing]{I.3.2}--\hyperref[BG-chap-vanishing-a-strictly-negative-relative-endpoint]{I.3.4}. For the absolute surface case use \cite[Theorem~1.1]{ABL}.

Then use C through \(d\), with the \hyperref[BG-chap-grade-log-fano-witnesses-on-the-families-of-original-weak-targets]{§I.4.12.3} witnesses for \hyperref[BG-chap-complements-families-rounding-and-the-nonexceptional-reduction]{§I.5.3}, and the model in A at the big-boundary threshold of \hyperref[BG-chap-complements-horizontal-coefficients-by-induction-on-total-dimension]{§I.5.1} outside Fano type. §§\hyperref[BG-chap-complements-a-generated-moduli-divisor-from-bounded-arithmetic-generic-pairs]{I.5.8} and \hyperref[BG-chap-complements-descent-to-the-mori-base-and-assembly]{I.5.12} use §§\hyperref[BG-chap-grade-an-actual-field-consequence-for-the-last-vertical-case-of-d]{I.4.11}--\hyperref[BG-chap-grade-stronger-boundedness-on-the-rank-one-arithmetic-generic-fibre]{I.4.12.2} and §§\hyperref[BG-chap-vanishing-a-relative-projection-inequality]{I.5.9}--\hyperref[BG-chap-vanishing-descent-to-a-mori-base-with-a-prescribed-fractional-correction]{I.5.10}. As in \hyperref[rev:route]{Joint induction}, include \(5,d+1\) and the dimension-only cutoffs, using \hyperref[BG-chap-complements-a-generated-moduli-divisor-from-bounded-arithmetic-generic-pairs]{§I.5.8} at the reduced data of \hyperref[BG-chap-complements-reduction-to-a-bounded-gap-mori-fibre-problem]{§I.5.6}, before any variable seed, gap or index.

\begin{lemma}[Complements on curves and surfaces]\label{res:i3-seeds}
For \(d=1,2\), \hyperref[BG-assertion-B]{Theorem B} holds for \(p>5\) with an index depending only on \(d,R\).
\end{lemma}
\begin{proof}
On a Fano type curve \(\mathbb P^1\), \(\deg B\le2\). In a sequence with least index tending to infinity the positive minimum in \(\Phi(R)\) bounds the number of marked points. Fix their number and take each coefficient nondecreasing on a subsequence. The limits are eventual values or one and sum to at most two. On each curve use these limits and fill the difference to degree two at new points with coefficients at most one. One denominator makes all resulting adjoints principal, a contradiction. For surfaces use \cite[Corollary~3.26, pp.~19--20]{JF}, for projective lc Fano type surfaces with the stated nef and hyperstandard input, uniformly for \(p>5\). Take common multiples as in \hyperref[res:i3-rounding]{Lemma~\ref*{res:i3-rounding}}.
\end{proof}

\subsection{Marked adjunction and transport}\label{BG-chap-complements-marked-adjunction-and-transport}

\begin{lemma}[Coefficients of marked adjunction on the normalization]\label{res:i3-different}
For a rationally factorial lc pair \((U,S+C)\) with prime floor component \(S\), write on \(T=S^\nu\)
\[
 (K_U+S+C)|_T=K_T+\Theta_0+C|_T .
\] Write \(C=\sum b_iC_i\). At each prime of \(T\), \(0\le\theta=\operatorname{coeff}\Theta_0\le1\). If \(\theta=1\) the total coefficient is one. Otherwise \(\theta=1-1/m\) for a positive integer \(m\) and \hyperref[formula:B1]{(B1)} holds with \(u_i=m\operatorname{coeff}(C_i|_T)\), positive for every \(C_i\) containing the image prime.
\end{lemma}
\begin{proof}
SNC restriction on a crepant resolution gives sub-lc adjunction. At a prime of \(T\) let \(\theta=\operatorname{coeff}\Theta_0\). By the outer trace inclusion in \hyperref[res:i1-markings]{Lemma~\ref*{res:i1-markings}}, before plt or image equality, the fractional restriction coefficient of every integral combination of finitely many Weil degrees framed at order zero along \(S\) is \(\le\theta\). Include \(K_\omega+S\) with \(\operatorname{ord}_S\omega=-1\) and the components of \(C=\sum b_iC_i\). Thus \(0\le\theta\le1\). If \(\theta<1\), its class lies in the finite subgroup generated by these coefficients modulo \(\mathbb Z\) and realizes the largest fraction \(1-1/m\) for the group order \(m\). For this case put \(u_i=m\operatorname{coeff}(C_i|_T)\). Then \[
 \operatorname{coeff}(\Theta_0+C|_T)=1-\frac{1-\sum_i u_i b_i}{m},\qquad
 u_i\in\mathbb Z_{\ge0},\quad\sum_i u_i b_i\le1 .\tag{B1}\label{formula:B1}
\] An effective Cartier multiple gives \(u_i>0\) for each \(C_i\) containing the image prime. The separate case \(\theta=1\) gives coefficient one, since lc forces all positive contributions to vanish.
\end{proof}

\begin{corollary}[DCC and finite seeds for the different]\label{res:i3-dcc}
In \hyperref[res:i3-different]{Lemma~\ref*{res:i3-different}}, coefficients \(b_i\) in a fixed rational DCC set give a rational DCC set of differents. For a finite input set the differents are hyperstandard with a finite seed.
\end{corollary}
\begin{proof}
The positive minimum bounds the number of summands with repetitions. Pass to a subsequence fixing that number and making each summand and \(m\) nondecreasing. The values in \hyperref[formula:B1]{(B1)} are then nondecreasing, strictly so if any participating summand increases strictly. This gives a rational DCC set of differents, hyperstandard with finite seed for a finite coefficient set by the finite list of residual numerators.
\end{proof}

\begin{lemma}[Principal transport and survival of floor components]\label{res:i3-transport}
A principal adjoint remains crepant under birational contraction by the same function, also with a fixed Cartier multiple from the base added. Along birational steps of a \(-(K+B)\)-program an lc completion of the output pulls back to an lc completion of the input with unchanged function and index. An lc output precludes loss of a coefficient-one prime.
\end{lemma}
\begin{proof}
In a \(-(K+B)\)-program negativity gives \(q^*(K'+B')\ge p^*(K+B)\) on the graph in chronological order, strictly on each removed prime. Thus an lc completion on the output pulls back by its function to one dominating the input with unchanged index. An lc output precludes loss of a coefficient-one prime, whose crepant coefficient would exceed one.
\end{proof}

\begin{lemma}[Fano type and the extraction of zero places]\label{res:i3-extract}
On a variety of relative Fano type, prescribed extraction of finitely many exceptional zero places of a relatively log Calabi--Yau lc completion preserves relative Fano type. For projective \(X\) of Fano type and \((X,B)\) lc with \(N=-(K_X+B)\) nef rational Cartier, there is an lc completion whose increment has order zero at every old zero place.
\end{lemma}
\begin{proof}
A klt witness with nef big negative adjoint suffices for Fano type by a small effective Kodaira perturbation, also relatively and after small modification. To extract finitely many zero places of a relatively log Calabi--Yau lc completion, mix it with a small positive fraction of a klt log Fano witness. The chosen discrepancies become positive and at most one. The crepant mixture on the prescribed extraction is effective klt with nef big negative adjoint over the base. Restore the crepant completion there. This also works for small positive discrepancies if the mixed discrepancies stay at most one. Absolutely, LB, Theorem 1.1 with the klt witness makes a Cartier multiple of \(N\) semiample. Thus \hyperref[formula:D4]{(D4)} gives an lc completion, its increment of order zero at every old zero place.
\end{proof}

\subsection{A lift before C}\label{BG-chap-complements-a-lift-before-c}

\begin{proposition}[Vanishing after subtracting a plt floor]\label{res:i3-offset}
Under the inputs before C of \hyperref[BG-chap-complements-target-dependencies-and-order]{§I.3.10}, suppose \(Y\) is projective \(\mathbb Q\)-factorial of dimension \(d\ge3\) with a plt log Fano witness \(\Gamma\) with prime floor \(S\). For a nef integral Weil divisor \(H\) one has \[H^1(Y,H-S)=0 .\tag{B2}\label{formula:B2}\] In every dimension \(d\ge1\), for \(Y\) rationally factorial, one has \(R^1 f_*\mathcal O_Y(H-S)=0\) for a contraction \(f:Y\to Z\) with a relative plt log Fano witness of prime vertical floor \(S\) and a relatively nef integral Weil \(H\).\prooflater{i3-offset}
\end{proposition}

\begin{lemma}[Persistence of a plt log Fano witness]\label{res:i3-persistence}
In the setting of \hyperref[res:i3-offset]{Proposition~\ref*{res:i3-offset}}, run the ordered \(-S\)-program with supports \(H_i-rS_i\) of \hyperref[BG-chap-vanishing-a-point-floor-and-ordered-transport]{§I.3.3}, allowing ties. Lowering the floor gives Fano type, and positivity retains \(S\). More generally a plt log Fano witness persists under any birational contraction retaining \(S\) between these rationally factorial models.
\end{lemma}
\begin{proof}
Complete \(\Gamma\) by a diluted ample addition \(P\) preserving plt by \hyperref[formula:D4]{(D4)}, locally on an affine base. For a global relative choice, twist the ample system by the pullback of a sufficiently positive divisor on the base. This leaves the relative calculation unchanged. The principal completion stays crepant plt. For a very ample \(A_i\) transform it back to \(A\) and represent \(P-cA\) effectively missing \(S\) by ampleness for small \(c>0\). Replacing a small fraction of \(P_i\) by this transformed representative keeps plt by resolution and gives ample negative adjoint. Adjunction supplies a klt log Fano witness \(\Xi_i\ge{\rm Diff}_{S_i}(0)\) on the absolute floor.
\end{proof}

\begin{lemma}[Injection across a wall through offset one]\label{res:i3-wall}
At a birational wall of the ordered \(-S\)-program of \hyperref[res:i3-persistence]{Lemma~\ref*{res:i3-persistence}}, suppose \(L=H_i-rS_i-bS_i\) is integral with \(H_i-rS_i\) the wall support and \(0\le b\le1\). There is an injection \(H^1(Y_i,L)\to H^1(Y^\prime,L^\prime)\) for the transformed degree, also over inverse images of affine opens in the base.
\end{lemma}
\begin{proof}
The issue is the exact offset one at the first wall. Transport \(L=(H_i-rS_i)-bS_i\) integral at a wall, \(0\le b\le1\). For projections \(u,v\) of a marked common resolution \(M\), support descent gives
\[
 u^*L-v^*L'=b(v^*S'-u^*S_i),\qquad
 \lfloor u^*L\rfloor\le K_M+\lceil v^*(L'-K_{Y'})\rceil .
\]
Indeed at every \(v\)-exceptional prime \(D\) the difference is at most \(\operatorname{ord}_D v^*S'<A_{Y',0}(D)\) by effectivity, \(b\le1\) and plt, and \(x<y+1\) implies \(\lfloor x\rfloor\le\lceil y\rceil\). Elsewhere there is equality. By \hyperref[formula:V1]{(V1)} of \hyperref[res:i3-rounded]{Proposition~\ref*{res:i3-rounded}} for the two integral degrees this induces a map on \(H^1\) restricting to the identity comparison on the isomorphism open.

Restriction there is injective for small steps by depth two. For a divisorial step \(a:Y_i\to Y'\) contracting \(E\), \(L=a^*L'+\lambda E\) with \(\lambda=b\,\operatorname{ord}_E a^*S'\ge0\). Every contracted curve lies in \(E\) by relative ampleness of \(-E\), giving an isomorphism off \(E\) by connectedness and normality. No quotient of \(L+jE\) by \(L+(j-1)E\), \(j\ge1\), has a nonzero section. Its generic residue would be nonzero by the prime test. Local lifts raised to a common Cartier power agree generically on \(E^\nu\), giving a nonzero section there, impossible on the generic fibre over \(a(E)\) by relative ampleness of \(-E\) and \(\lambda+j>0\). The direct limit computes cohomology off \(E\) by localization at a Cartier multiple, proving injectivity also at \(b=1\) and over inverse images of affine opens.
\end{proof}

\begin{proof}[Proof of {\hyperref[res:i3-offset]{Proposition~\ref*{res:i3-offset}}}]\phantomsection\label{prf:i3-offset}
Run the program of \hyperref[res:i3-persistence]{Lemma~\ref*{res:i3-persistence}}. Relatively, a local function vanishing on the proper image of \(S\) gives an effective representative of a negative multiple of \(S\), excluding a Mori endpoint. Cross all walls through one at \(H_i-S_i\), then apply \hyperref[formula:V4]{(V4)} at nefness and the injections of \hyperref[res:i3-wall]{Lemma~\ref*{res:i3-wall}}. Off the image use \hyperref[formula:V4]{(V4)} directly. In dimension one the contraction is an isomorphism.

Absolutely \(-S\) has no nef output. Let \(r_*\) be the last parameter and \(g:W\to T\) the Mori endpoint. Use \hyperref[res:i3-wall]{Lemma~\ref*{res:i3-wall}} to cross all birational walls through \(\min(1,r_*)\) at \(H_i-S_i\), including ties at zero. At each integer \(1\le j\le r_*\) after all ties \(H_i-jS_i\) is nef, so its \hyperref[formula:D2]{(D2)} quotient has degree \(G\) with \(G+\delta\) nef and \(0\le\delta\le{\rm Diff}_{S_i}(0)\). Apply the positive sign of \hyperref[res:i3-signs]{Corollary~\ref*{res:i3-signs}} in dimension \(d-1\) to \(G\) with witness \(\Xi_i\) and correction \(\delta\). The test boundary is \(\Xi_i-\delta\), and \(H^1(G)=0\). Thus vanishing at \(j+1\) suffices. Cross the next interval at this latter degree, leaving
\[
 L=H_W-(\lfloor r_*\rfloor+1)S_W\equiv_T-aS_W,\qquad 0<a\le1 .
\]
Both \(-L\) and \(L-K_W\) are relatively ample, since the completed plt boundary has a big residual term off \(S_W\), positive on the moving fibre ray. For \(\dim T>0\) use \hyperref[formula:V5]{(V5)} and zero ordinary image. Over a point \(S_W\) is ample. Use \hyperref[res:i3-rank-one]{Lemma~\ref*{res:i3-rank-one}} of \hyperref[BG-chap-vanishing-absolute-endpoints-and-the-strict-threshold-branch]{§I.3.6} with \(1\le d-2\). It uses only Cohen--Macaulayness, duality, Serre vanishing and \hyperref[formula:D2]{(D2)} with the lower negative sign. This proves \hyperref[formula:B2]{(B2)}.\par\emph{Direct check using Step III.} Lowering \(S\) slightly gives Fano type. For \(H-S\) and the klt boundary \(\Gamma-S\) the difference \(H-(K_Y+\Gamma)\) is ample over the base. For vertical \(S\) apply \hyperref[res:i3-relative]{Proposition~\ref*{res:i3-relative}} since \(\dim Z>0\). Over a point take rational \(\epsilon>0\) so small that \(-(K_Y+\Gamma+\epsilon S)\) remains ample. Adding an effective rational representative of this class to \(\Gamma+\epsilon S\) yields a non-lc completion along \(S\). Apply \hyperref[res:i3-strict]{Proposition~\ref*{res:i3-strict}} for \(d\ge3\).
\end{proof}

\begin{proposition}[Lifting a marked complement from the plt floor]\label{res:i3-lift}
Assume the inputs before C of \hyperref[BG-chap-complements-target-dependencies-and-order]{§I.3.10}, including marked resolution through dimension \(d+1\) for the affine cone. Let \(Y\) be projective rationally factorial of dimension \(d\ge2\) and \((Y,B)\) lc with coefficients in a finite rational set \(I\). Suppose \(S\le B\) and \(N=-(K_Y+B)\) is nef, with a plt log Fano witness \(\Gamma\) of prime floor \(S\). The witness need not dominate \(B\). Write \((K_Y+B)|_S=K_S+\Theta\) with the residue marking. For a common \(n=n(d,I)\), the complement \(\Theta^+\) supplied by B in dimension \(d-1\) lifts to an lc \(B^+\ge B\) with \(n(K_Y+B^+)=\operatorname{div}w\) and adjunction exactly \(\Theta^+\).
\end{proposition}
\begin{proof}
By \hyperref[formula:B1]{(B1)} and \hyperref[res:i3-dcc]{Corollary~\ref*{res:i3-dcc}}, adjunction gives coefficients in a hyperstandard set with a finite seed depending only on \(I\). The variety \(S\) is normal by \hyperref[formula:D2]{(D2)}, of Fano type by the witness, and the marked negative adjoint restricts to a nef divisor there. Choose \(n\) divisible by the denominators in \(I\) and by the lower B index for that seed. Write \(H=nN\), using a canonical residue marking. A function \(w_S\) giving the lower complement has \[
   \operatorname{div} w_S=n(K_S+\Theta^+),\qquad
   \operatorname{div}w_S+\lfloor -n(K_S+\Theta)\rfloor\ge0
\] by monotonicity. For \(d\ge3\), \hyperref[formula:B2]{(B2)} of \hyperref[res:i3-offset]{Proposition~\ref*{res:i3-offset}} gives \(H^1(Y,H-S)=0\). For \(d=2\) use \cite[Theorem~1.1]{ABL}. Lowering \(S\) slightly gives del Pezzo type. The pair \((Y,\Gamma-S)\) is klt and \((H-S)-(K_Y+\Gamma-S)=H-(K_Y+\Gamma)\) is ample. Thus in either case \hyperref[formula:D2]{(D2)} lifts \(w_S\) to \(w\) with \(G=H+\operatorname{div}w\ge0\) avoiding \(S\). The boundary \(B^+=B+G/n\) has precisely the prescribed adjunction by restricting a common Cartier power and dividing as rational divisors. Already \(n(K_Y+B^+)=\operatorname{div}w\), without requiring \(H\) Cartier.

For global lc take a normally generated very ample grading \(A\) with normal affine cone. The blowup of the vertex is \(T=\operatorname{Tot}\mathcal O_Y(-A)\), with projection \(\pi\) and zero section \(E\). Write \(K_Y=\operatorname{div}\omega\). In a fibre coordinate \(z\) the rational top form \(\pi^*\omega\wedge dz/z\) is independent of the trivialization, since wedging with a differential from the base gives zero. Thus
\[
 K_T+\pi^*B^++E=\pi^*(K_Y+B^+)=\tfrac1n\operatorname{div}_T(\pi^*w).
\]
Pushing forward gives a rational Cartier adjoint on the cone, and the equality is crepant. Pull the bundle to a projective marked resolution of \(Y\). This gives a projective log resolution with zero-section coefficient one. The horizontal coefficients are the crepant coefficients from the base. Along the horizontal strict transform of the cone over \(S\) they are at most one by lc adjunction, since distinct incident divisors cut distinct components on the resolved SNC model. This horizontal transform has coefficient one and meets the vertex fibre. Apply \cite[Lemma~6.3]{LB} to it at the closed vertex with the unit ideal and exponent zero. Every horizontal prime meets this fibre, so \((Y,B^+)\) is lc. The cone requires resolution in dimension \(d+1\), with no model theorem in that dimension.
\end{proof}

\begin{proposition}[Choosing a floor from an lc centre and a big divisor]\label{res:i3-centre}
Under the inputs before C of \hyperref[BG-chap-complements-target-dependencies-and-order]{§I.3.10}, let \(X\) be a projective \(\mathbb Q\)-factorial \(d\)-fold of Fano type, \(d\ge2\), and \((X,B)\) lc with \(N=-(K_X+B)\) nef. Suppose there exists an lc centre \(Z_0\) and rational \(0\le F\le B\) such that \(Z_0\not\subset\operatorname{Supp}F\) and \(N+F\) is big. One can retain or extract a zero place \(S\) of \((X,B)\) as the prime floor of a plt log Fano witness. The crepant transform of \(B\) is effective, contains \(S\) and has nef negative adjoint. If the coefficients of \(B\) lie in a finite set \(I\), then \((X,B)\) admits an lc complement of index \(n(d,I)\).
\end{proposition}
\begin{proof}
Write \(N+F\sim_{\mathbb Q}A+G\) with \(A\) ample and \(G\ge0\). Then \(B-\epsilon F+\epsilon G\) is non-klt at the old place, and its negative adjoint is ample since it is rationally equivalent to \((1-\epsilon)N+\epsilon A\). Interpolate from a klt log Fano witness up to the first lc threshold. These parameters tend to one as \(\epsilon\downarrow0\) by strict interpolation on a fixed joint resolution. Thus for small \(\epsilon\) the coefficient-one primes on that resolution at threshold were coefficient-one primes for \(B\).

To separate ties for this threshold boundary \(\Omega\), on the same resolution \(v:V\to X\) take \(G_0=v^*v_*H-H\) for general very ample \(H\). Then \(-G_0\) is relatively ample and \(G_0\) is effective exceptional, positive on each exceptional prime by testing covering contracted curves. Vary those coefficients independently, adding small positive multiples of the strict coefficient-one primes, to obtain \(G'\) still relatively anti-ample. For sufficiently ample \(A'\) add to \(G'\) a diluted transverse member of \(v^*A'-G'\). This sum equals the pullback of its effective pushforward \(J\) by its principal expression. Choose the orders so the ratios \(A_{X,0}(E)/\operatorname{ord}_E J\) on the marked zero primes are positive and distinct. For their minimum \(a\), \((1-\lambda)\Omega+\lambda aJ\) retains ample negative adjoint and exactly one old zero place by SNC for small \(\lambda>0\).

Extract this place alone, using a slightly lowered klt pair, or use the identity if it was present. In the exceptional case \(-S\) is relatively ample over \(X\) by relative rank one and negativity, and \[
          K_Y+S=h^*K_X+A_{X,0}(S)S .
\] Thus mixing the crepant threshold witness slightly toward \(S\) gives a plt log Fano witness with floor \(S\). The restored crepant boundary for \(B\) adds at most the coefficient one and the negative adjoint is still nef. For a finite input coefficient set \hyperref[res:i3-lift]{Proposition~\ref*{res:i3-lift}} now applies, and the principal relation pushes down by \hyperref[res:i3-transport]{Lemma~\ref*{res:i3-transport}}. This proves the above sufficient criterion with a finite set \textbf{before} the use of C.
\end{proof}

\begin{proposition}[A weak complement retaining a threshold place before C]\label{res:i3-weak}
Under the inputs before C of \hyperref[BG-chap-complements-target-dependencies-and-order]{§I.3.10}, let \(X\) be a projective klt \(d\)-fold, \(d\ge2\), with \(-K_X\) nef big and a non-lc \(P\ge0\), \(P\sim_{\mathbb Q}-K_X\). There is an lc complement \(B^+\ge0\) with \(n(K_X+B^+)=\operatorname{div}w\) for \(n=n(d)\), retaining a place computing \(\operatorname{lct}(X;P)\) as a zero place.
\end{proposition}
\begin{proof}
Take a small rational factorialization. At \(t=\operatorname{lct}(X;P)<1\) retain or extract one computing place using \((t-\epsilon)P\). On \(h:V\to X\) the slightly lowered witness gives Fano type and the crepant boundary \(\Omega\) for \(tP\) has nonempty floor \(F\). Complete by an lc addition \(Q\sim_{\mathbb Q}(1-t)h^*(-K_X)\). In the \(-(K_V+F)\)-program the big representative \(Q+\Omega-F\) excludes a Mori endpoint and misses every floor prime, which therefore survives by testing covering curves. The crepant completion dominates \(F_W\) on the nef big output \(W\). Apply \hyperref[res:i3-centre]{Proposition~\ref*{res:i3-centre}} there with subtracted divisor zero and seed \(\{1\}\). Since the marking is reduced, \hyperref[formula:B1]{(B1)} gives standard coefficients, so \hyperref[res:i3-lift]{Proposition~\ref*{res:i3-lift}} uses B in dimension \(d-1\) at this seed. By \hyperref[res:i3-transport]{Lemma~\ref*{res:i3-transport}} in \hyperref[BG-chap-complements-marked-adjunction-and-transport]{§I.3.11} and \(K_V+F\ge h^*K_X\) this gives a complement on the original \(X\) of index depending only on \(d\), before C. Indeed, if the chosen prime \(S\) is exceptional, the difference is \(A_{X,0}(S)S+F-S\ge0\). For a small map the difference is \(F\). The principal relation is therefore transported with the required sign, with unchanged function and index. The complement on \(W\) dominates \(F_W\), so the surviving computing place has coefficient one and remains a zero place by crepancy.
\end{proof}

\clearpage
\section{Arithmetic boundedness and the proof of Theorem C}\label{rev:I4}\markright{I.4\enspace Arithmetic boundedness}
We prove Theorem~\ref{BG-assertion-C} for the original weak models. The
anticanonical model is an intermediate variety. Only after recovering
the original variety do we impose the further conditions needed for
generic fibres and complements.

\topic{1--10}{Bounding the original weak models}
\subsection{Target and reduction to the bare ample model}\label{BG-chap-grade-target-and-reduction-to-the-bare-ample-model}\label{BG-chap-grade}

Prove C of \hyperref[BG-chap-guide-arithmetic-and-cohomological-conclusions]{§1.3} for the original \(X\), with \(P(d)\) fixed before \(0<e\le1\). Neither a marking of the real \(C\) nor a Cartier multiple of \(K_X\) is required. Canonical degree and Riemann--Roch give \(X=\mathbb P^1\) for \(d=1\). For \(d\ge2\) fix \(e\) throughout each sequence. Auxiliary bounds may depend on \(d,e\).

Use A through \(d\), including extraction, scaling over birational bases and closed weak chambers, and stipulated marked projective resolution. The candidate and exact restriction in \hyperref[BG-chap-trace]{Trace} and \hyperref[BG-chap-depth]{Depth} use models through \(d-1\), absolute D through \(d-2\) and \(p>5\). For \hyperref[formula:B2]{(B2)} via \hyperref[formula:V1]{(V1)}, \hyperref[formula:D1]{(D1)} gives \({\rm CM}_d\) using models through \(d\) and absolute D through \(d-1\). In running \hyperref[formula:V1]{(V1)} we also use relative vanishing through \(d-1\) and its nonfactorial extension, both in the induction hypothesis of \hyperref[BG-chap-assembly-i.-what-is-being-inducted-upon]{§I.1.1}. See \hyperref[BG-chap-grade-the-lift-and-its-dependency-order]{§I.4.6.2} for lower B at seed \(\{1\}\).

\begin{lemma}[Reduction to a bare Fano model]\label{res:i4-bare}
For \(X,C\) as in Theorem~\ref{BG-assertion-C}, \(d\ge2\), there is a birational contraction to a \(\mathbb Q\)-Fano \(Y\) with \(A_Y(w)\ge A_{X,C}(w)\ge e\) for every prime order \(w\) and \(A_Y(w)\le1\) at every prime of \(X\).
\end{lemma}
\begin{proof}
Apply the empty extraction to get a projective small rational factorialization \(a:X'\to X\). Put \(C'=a_*^{-1}C,\ M=-a^*(K_X+C),\ L=-K_{X'}=M+C'\). The pullback is crepant with the original gap. A Kodaira decomposition of \(M\), a small effective perturbation and rational approximation on a fixed resolution give a rational log Fano witness \(\Delta\) on \(X'\). For small rational \(t>0\) the boundary \((1+t)\Delta\) stays klt. Add a diluted effective representative of \(-(1+t)(K_{X'}+\Delta)\) preserving klt. The resulting adjoint is rationally equivalent to \(tL\). The big-adjoint case of A gives the birational ample model \(Y\) with \(L_Y=-K_Y\) rational Cartier ample. Cancelling the same rational function on a marked graph with maps \(u,v\) gives \[
 u^*L=v^*L_Y+F,\qquad F\ge0,\qquad v_*F=0.
\] Since \(F-u^*C'=u^*M-v^*L_Y\) is nef over \(Y\) with nonpositive pushforward, negativity gives \(u^*C'-F\ge0\). Hence on every higher model \[A_Y(w)=A_{X,C}(w)+w(u^*C'-F)\ge e,\qquad
 A_Y(w)\le1\ \text{at every prime of }X.\tag{C1}\label{formula:C1}\] At a prime of \(X'\) the coefficient of \(C'\) cancels, giving the second inequality. Only the adjoint on \(X\) was pulled back. We work on the bare \(e\)-lc \(\mathbb Q\)-Fano \(Y\) in the same field and must recover every original prime order of \(X\).
\end{proof}

\subsection{An actual birational grade and a moving subvariety}\label{BG-chap-grade-an-actual-birational-grade-and-a-moving-subvariety}

In §§\hyperref[BG-chap-grade-an-actual-birational-grade-and-a-moving-subvariety]{I.4.2}--\hyperref[BG-chap-grade-volume-by-comparison-and-projection]{I.4.7} set \(L=-K_Y,\ V=L^d,\ E=k(Y)\). Grade \(n\) means the full reflexive system \(H^0(Y,\mathcal O_Y(nL))\), with functions taken in a fixed rational volume frame. At an extended point take the scalar extension of this system for jet and base locus tests. To bound the birational grade \(b\) and \(V\), take any divergent sequence and pass to a fixed prime or primes tending to infinity. A bound even on a subsequence suffices, so \(O(1)\) may depend on that subsequence. Individual Cartier denominators and Serre thresholds are used within one term before taking limits.

\subsubsection{Diagonal exponents and trace}\label{BG-chap-grade-diagonal-exponents-and-trace}

\begin{lemma}[Deletion of exponents and rational realization]\label{res:i4-pivots}
In grade \(n\) there are \(h^0(nL)\) initial exponents at the diagonal, ordered by total degree and then lexicographically. If \(\alpha\) occurs then \(\alpha-\beta\) occurs whenever \(\beta\le\alpha\) and \(\binom\alpha\beta\ne0\) in \(k\). For the closed convex hull \(\mathcal B\) of the positive-grade normalized exponents, the coordinate widths \(\lambda_i\) give \(V\le d!\prod_i\lambda_i\). Every rational interior point is realized in some grade.
\end{lemma}
\begin{proof}
Use the diagonal point \(x\) over \(\bar E\), an algebraic closure of \(E\). On a smooth open take étale coordinates and the associated volume frame. The Taylor columns of a \(k\)-basis in each grade have coefficients in \(E\) by étaleness at the diagonal. Order exponents by total degree, then lexicographically, fixing the tie order throughout. The set of possible initial exponents is the set of pivot rows and has size \(h^0(nL)\), unchanged on extending from \(E\) to \(\bar E\). A finite jet suffices by finite dimensionality and the zero intersection of the jet kernels. The pivot orders grow at most linearly in \(n\) on the given variety by intersecting with \(d-1\) general very ample cuts through \(x\), after Cartier powering.

If \(\alpha\) occurs, so does \(\alpha-\beta\) for \(\beta\le\alpha\) with \(\binom\alpha\beta\ne0\) in \(k\). Move the centre by \(h\) at fixed argument and take the \(h^\beta\)-coefficient in the \(E\)-coordinates of a witness in the constant basis. In the moving expansion in \((z-h)^\gamma\), coefficients expand by étale lifting. At \(z\)-degree \(|\alpha|-|\beta|\) only constant coefficient terms with \(|\gamma|=|\alpha|\) contribute, and none contribute below it. Subtraction preserves the tie order, with first multiplier \((-1)^{|\beta|}\binom\alpha\beta\). Thus whole coordinates can be deleted, and exponents of degree \(<p\) decreased arbitrarily.

For the closed convex hull \(\mathcal B\) of exponents divided by positive grades, relabel coordinate widths \(\lambda_1\ge\cdots\ge\lambda_d>0\) after fixing the order. A very ample grade gives positivity, deletion gives the axis simplex and the box count in large divisible grades gives \(V\le d!\prod_i\lambda_i\). Surround a rational interior point by finitely many realized points, solve the convex combination rationally, clear denominators and multiply. Additivity of initial order realizes it exactly.
\end{proof}

\begin{lemma}[Trace and the actual birational grade]\label{res:i4-diagonal}
For the closed convex hull \(\mathcal B\) of normalized diagonal exponents of \(L=-K_Y\), \(\alpha\in\mathbb Z_{\ge0}^d\) occurs in grade \(a\in\mathbb Z_{\ge0}\) if \((\alpha+\mathbf1)/(a+1)\in\operatorname{int}\mathcal B\). The actual grade \(b=\lceil4d/\lambda_d\rceil\) gives first jets on a dense open and a birational map.
\end{lemma}
\begin{proof}
On the smooth locus the top Cartier operator of \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=21}{LB, Definition--Lemma 4.6} with the projection formula takes grade \((a+1)q-1\) to grade \(a\), \(q=p^s\), by taking the \(q\)-th roots of coefficients at \(q(\alpha+\mathbf1)-\mathbf1\) in the volume frame. This coordinate rule follows from the usual absolute Cartier operator on top forms, or from the free module basis of monomials with exponents below \(q\) and its complementary pairing. It is compatible with change of volume frame and extends across codimension two. It applies on \(Y_{\bar E}\) over the perfect coefficient field. If \((\alpha+\mathbf1)/(a+1)\) is interior, the exponent \(\alpha\) occurs in grade \(a\). Indeed use \hyperref[res:i4-pivots]{Lemma~\ref*{res:i4-pivots}} to realize \((\alpha+\mathbf1)/(a+1-\delta)\) for a small rational \(\delta>0\). Repeat that witness as many times as fit under \(q(\alpha+\mathbf1)-\mathbf1\). Every residual exponent is bounded while the remaining grade tends to infinity. One fixed very ample multiple supplies the bounded residual monomials by products of first jets, and a nonvanishing filler exists by Serre generation in each Cartier residue class. Trace preserves the initial order among survivors. Since grade zero consists of constants, the axis simplex with a unit-vector test gives \(\lambda_d\le d+1\).

Put \[
 b=\left\lceil4d/\lambda_d\right\rceil,\qquad 4d\le b\lambda_d\le 5d+1.
\] Take pure initial powers along all axes with normalized orders \(>\lambda_d/2\) in a common grade. They isolate the diagonal point by monomial reduction in the completed local ring, since the leading monomial ideal contains a power of the maximal ideal. Finite containment modulo the next power spreads to a smooth open and Nakayama gives containment there. On this open any curve through a point \(y\) has \(L\)-degree at least \((\lambda_d/2)\operatorname{mult}_y\) by testing against a Cartier power of a witness not containing the curve. Thus on the blowup of one such point the nef slope is at least \(\lambda_d/2\), and on the blowup of two distinct points the simultaneous nef slope is at least \(\lambda_d/4\) by adding the two inequalities. A slightly smaller rational slope is ample by interpolation with a sufficiently small one. Serre vanishing gives arbitrary jets below this smaller slope times the grade up to a bounded additive loss in every large grade. Indeed clear the slope and index first, apply vanishing on the blowup with the finitely many fixed pulled-back residue sheaves, and restrict to the thickened exceptional divisors. The sheaves are invertible around the points and push forward unchanged by normality.

Because \((b+1)\lambda_d/4>d\) and \((b+1)\lambda_d/2>d+1\), trace from grade \((b+1)q-1\) assigns independent values at the two points, and at one point arbitrary first jets. These require precision \(d(q-1)\) and \(d(q-1)+q\) respectively. Consequently \(\phi_b\) is generically separable and separates points of a dense open, so is birational. This is a statement about grade \(b\) itself.
\end{proof}

\subsubsection{Thresholds and the small component}\label{BG-chap-grade-thresholds-and-the-small-component}

\begin{lemma}[Thresholds and the moving component]\label{res:i4-thresholds}
At the diagonal point \(x\) with \(b\) as in \hyperref[res:i4-diagonal]{Lemma~\ref*{res:i4-diagonal}}, let \(Z_t(x)\) be the simultaneous zero set of all grade-\(n>0\) sections of order \(>tn/b\) at \(x\), and \(T_i=\sup\{t:\operatorname{codim}_xZ_t(x)\ge i\}\). Then \[b\lambda_i\le T_i,\qquad
 \prod_i T_i\le b^dV\le d!\prod_i b\lambda_i,\qquad T_i\le d!b\lambda_i.\tag{C2}\label{formula:C2}\] If \(b^dV\to\infty\), pass to a subsequence with last divergent \(T_j\), \(1\le j<d\), and bounded \(T_{j+1}\). Eventually \(Z_{2T_{j+1}}(x)\) has a unique \((d-j)\)-dimensional component through \(x\). Its reduction \(S\) is smooth there and satisfies \hyperref[formula:C3]{(C3)}--\hyperref[formula:C4]{(C4)} below.
\end{lemma}
\begin{proof}
The first inequality uses pure powers in the first \(i\) axes with complementary parameters. For the second take decreasing strictly lower thresholds. At each step equalize finitely many witness grades by powers, and take a general combination avoiding every preceding component through \(x\). Such a choice exists by the codimension condition. Use Cartier powers in the intersection calculation. Discard components missing \(x\) before the next cut since they have nonnegative degree against the remaining ample classes. The local length of a parameter ideal in a regular local ring is at least the product of the orders. Raise the parameters to common order \(D\), compare Hilbert--Samuel multiplicity inside \(\mathfrak m^D\), and use multiplication of lengths by the powers of a regular sequence. Taking limits gives the second claim, hence the last. The same calculation applies at a generic component of codimension \(j\).

If \(b^dV\) diverges, pass to a subsequence with last divergent \(T_j\), \(1\le j\le d-1\), and \(T_{j+1}\) bounded. Write \(t=2T_{j+1}\), \(r=d-j\) and \(c=d+(d+1)t\). On late terms take a reduced integral component \(S\) of \(Z_t(x)\) through \(x\) of dimension \(r\). For any nonzero grade-\(n\) section let \(R\) be its order at \(x\) and \(u\) its order at \(\eta_S\). Then \[R\le tn/b+cu .\tag{C3}\label{formula:C3}\] For \(h>0,\ hu<1\) trace \(\lfloor hq\rfloor\) copies to grade \(a=\lceil hn+db\rceil\). At a general smooth point of \(S\) in the first-jet open the order of the product is \(\lfloor hq\rfloor u<q\). The complementary monomial to a lowest monomial gives nonzero constant trace there. Realize its multiplier through order \(d(q-1)\) by products of \(d(q-1)\) first-jet systems, using the order filtration, and a unit in the remaining grade \((a+1)q-1-n\lfloor hq\rfloor-bd(q-1)\ge q+bd-1\). At \(x\) the trace order has lower limit at least \(hR-d\). Since the output misses \(S\), this is at most \(ta/b\). Hence \(h(R-tn/b)\le d+t(d+1/b)\le c\). Let \(h\) tend to \(1/u\) or to infinity for \(u=0\). This proves \hyperref[formula:C3]{(C3)}.

Choose the first \(j\) proper cuts with orders \(>3n_i T_i/(4b)\). They contain \(S\), and by \hyperref[formula:C3]{(C3)} their generic orders there are at least \(n_iT_i/(4bc)\) on late terms. The length calculation at \(\eta_S\) and \hyperref[formula:C2]{(C2)} give \[1\le \deg\overline{\phi_b(S)}\le (bL)^r S
 \le d!(4c)^j T_{j+1}^r=O(1).\tag{C4}\label{formula:C4}\] The middle comparison follows on the graph by subtracting the fixed effective part from the pullback of \(bL\) and telescoping with nef factors.

Take \(y\) geometric generic on \(S\) over \(\bar E\), in a larger algebraically closed field. It is generic on \(Y\) over \(k\) since \(x\in S\). By \hyperref[formula:C3]{(C3)} one has \(Z_t(y)\subset Z_{t+ct}(x)\) after extension. Indeed every old section of order \(>(t+ct)n/b\) has generic order \(>tn/b\) on \(S\), and the old order kernels commute with extension by finite jets. Every component of the right side through \(y\) contains \(S\) by genericity and has dimension at most \(r\) at \(x\), since \(T_j\) diverges. Thus it equals \(S\). Transport of the generic point \(x\) to \(y\) over \(k\) supplies a dimension-\(r\) component at \(y\), necessarily \(S\), and proves uniqueness at \(x\). Since \(y\) is smooth on the reduced integral \(S\) over the old algebraically closed field, transport back gives smoothness at \(x\). One extends the field isomorphism of the two copies of \(E\) to their algebraic closures and then extends both constructions to a common overfield.
\end{proof}

\subsection{Reconstruction over the actual intermediate field}\label{BG-chap-grade-reconstruction-over-the-actual-intermediate-field}

\begin{proposition}[Reconstruction of the intermediate field]\label{res:i4-scalar}
On a subsequence in the divergent case of \hyperref[res:i4-thresholds]{Lemma~\ref*{res:i4-thresholds}} there is an intermediate field \(k\subset K\subset E\) of transcendence degree \(j\) over \(k\), relatively algebraically closed in \(E\). One can choose generators \(1,f_1,\ldots,f_s\) of \(K/k\) with a common multiplier giving actual sections of one grade \(a=O(b)\). Their \(k\)-span supplies all intrinsic jets through orders tending to infinity at the geometric diagonal of \(K/k\). Put \(r=d-j\). For \(U\) the actual normal generic fibre of the normalized graph and \(P\) the pullback of \(L\),
\[b^rP^r=O(1).\tag{C5}\label{formula:C5}\]
We keep the full scheme, allowing geometric nonreducedness.
\end{proposition}
\begin{proof}
The field and length calculations of \hyperref[res:i4-field-length]{Proposition~\ref*{res:i4-field-length}} in \hyperref[BG-chap-grade-contraction-and-fields]{§I.4.3.1} give \(K\) and \hyperref[formula:C5]{(C5)}. The restriction calculation of \hyperref[res:i4-restriction-matrix]{Lemma~\ref*{res:i4-restriction-matrix}} in \hyperref[BG-chap-grade-one-multiplier-for-the-restriction-matrix]{§I.4.3.2} and the passage to the intersection in \hyperref[res:i4-intersection]{Proposition~\ref*{res:i4-intersection}} of \hyperref[BG-chap-grade-recovering-the-intersection-rather-than-just-its-powered-subfield]{§I.4.3.3} give a common multiplier for generators of \(K\). The jet argument of \hyperref[res:i4-jet-list]{Corollary~\ref*{res:i4-jet-list}} in \hyperref[BG-chap-grade-intrinsic-jets-of-unbounded-order]{§I.4.3.4} keeps the grade \(O(b)\) both at fixed \(p\) and as \(p\to\infty\).
\end{proof}

\subsubsection{Contraction and fields}\label{BG-chap-grade-contraction-and-fields}

\begin{lemma}[Generic length of the contracted component]\label{res:i4-component-length}
In the divergent case of \hyperref[res:i4-thresholds]{Lemma~\ref*{res:i4-thresholds}}, fix an integer \(R_0>t\) along a subsequence. Eventually the contraction of \(S\) to \(Y_E\) has geometric reduction \(S\) and geometric generic length at most \(N=R_0^j\). The same bound holds for its grade-\(b\) image.
\end{lemma}
\begin{proof}
Choose a fixed integer \(R_0>t\) after passing to a subsequence. Compression supplies grade-\(b\) pure pivots \(R_0 e_i\), \(1\le i\le j\), since \(b\lambda_j\to\infty\) and \(d/\lambda_d\le b/4\). Choose their witnesses over \(E\). With the remaining \(r\) parameters they cut length at most \(N=R_0^j\) at \(x\) by monomial reduction. They vanish on \(S\), hence give a complete intersection there with \(S\) a component near \(x\).

Contract the prime of \(S\) to \(Y_E\). The conjugate geometric components contain the \(E\)-point \(x\) and lie in the common zero set of order spaces defined over \(E\), so uniqueness in \hyperref[BG-chap-grade-an-actual-birational-grade-and-a-moving-subvariety]{§I.4.2} leaves one reduced component. Its generic multiplicity is at most \(N\), since the generic length of the \(j\) equations dominates it and contributes at least that much to the complementary parameter intersection by multiplicity associativity on the Cohen--Macaulay complete intersection. The grade-\(b\) map is an isomorphism near \(x\), so the same holds for the image.
\end{proof}

\begin{lemma}[Descent of the equations of the reduced image]\label{res:i4-row-descent}
Let \(K'\) be generated over \(k\) by canonical reduced row bases of the homogeneous equations of the reduced geometric image, in fixed coordinates. With \(N\) as in \hyperref[res:i4-component-length]{Lemma~\ref*{res:i4-component-length}}, at fixed \(p\) choose a fixed \(p\)-power \(Q\ge N\), and for \(p\to\infty\) take \(Q=1\) eventually. Then \((K')^Q\subset E\), and the rows through the degree \(h\) of the reduced image generate \(K'/k\).
\end{lemma}
\begin{proof}
Indeed nontrivial generic length is at least \(p\). After separable extension adjoining a \(p\)-th root on the residue factor either gives a field or gives length \(p\), and lengths multiply by filtering the old Artinian ring, and nilpotence occurs at a finite stage. Now \(f\) vanishes on the reduction exactly when \(f^Q\) vanishes on the full extension, by injecting each scalar-extended affine domain into the extension of its fraction field. The latter test is linear over \(E\) on the powered coefficients at powered monomials. Echelon reduction commutes with powering, so \((K')^Q\subset E\).

The rows through the bounded degree \(h\) of the image suffice. Over an algebraically closed field, forms of degree \(\le h\) cut out an integral projective \(r\)-fold of degree \(h\) set-theoretically. For any exterior point project generally to \(\mathbb P^{r+1}\) so its fibre misses the variety by incidence, and pull back the image hypersurface of degree at most \(h\). They also cut it generically reduced. Project finitely and generically étale to \(\mathbb P^r\) by linear normalization and the cotangent criterion at a smooth point. Adjoining each remaining linear coordinate gives a hypersurface equation with nonzero derivative in that coordinate by separability, hence independent conormals. In span dimension \(r\) linear equations suffice. Over the field of the rows through \(h\) reduce the scheme they define. It is integral, geometrically irreducible and geometrically generically reduced by the same tests after algebraically closed extension. The fraction-field injection gives geometric reducedness everywhere. Thus the image and all higher ideal spaces descend by flat base change.
\end{proof}

\begin{proposition}[The intermediate field and geometric multiplicity]\label{res:i4-field-length}
For \(K',Q\) of \hyperref[res:i4-row-descent]{Lemma~\ref*{res:i4-row-descent}}, put \(F=EK'\), \(A=(K')^Q\) and \(K=E\cap K'\). Then \(F/K'\) is regular of transcendence degree \(r\), and \(K\) is relatively algebraically closed in \(E\) with \(\operatorname{trdeg}_k K=j\). On the actual generic fibre of a normalized graph for \(K\), the geometric generic length \(\mu\) satisfies \(\mu[F:E]=[K':K]\) and \(b^rP^r=\mu(bL)^r S=O(1)\) for the pullback \(P\) of \(L\).
\end{proposition}
\begin{proof}
The canonical rows at \(x\) and \(y\) coincide by the uniqueness in \hyperref[BG-chap-grade-an-actual-birational-grade-and-a-moving-subvariety]{§I.4.2}. Transport takes the rows to themselves with the coordinates fixed over \(k\). Every relation of the projective coordinates at \(x\) over \(K'\) therefore holds at \(y\), so vanishes on the reduced image. Conversely all image equations vanish at \(x\). Since the ratios generate \(E\) over \(k\), evaluation identifies the field of this geometrically integral model with \(F=EK'\). In particular \(F/K'\) is regular of transcendence degree \(r\). Put \(A=(K')^Q,\ K=E\cap K'\). Then \[
 A\subset K\subset K',\quad \operatorname{trdeg}_k K=j,\quad
 [K':K]\le Q^j,\quad [F:E]\le Q^d,\quad F^Q\subset E.
\] Indeed \(F/E\) is algebraic, hence \(\operatorname{trdeg}_k K'=j\), and the power bounds follow by a separating basis over \(k\). Relative algebraic closedness of \(K'\) in \(F\) gives that of \(K\) in \(E\). The actual generic fibre of a graph for \(K\) has field \(E\), and its geometric generic length satisfies \(\mu[F:E]=[K':K]\). Indeed \(E\otimes_K K'\) is local with residue \(F\) by pure inseparability. Compare dimensions over \(E\) in a composition series. Each residue factor becomes the geometric function field after extending constants and localizing, by regularity of \(F/K'\). The reduced geometric image of the fibre in \(Y\) is \(S\), birationally on the common open by the field evaluation. The projection formula gives \(b^rP^r=\mu(bL)^rS\), proving \hyperref[formula:C5]{(C5)} for any choice of generators.
\end{proof}

\subsubsection{One multiplier for the restriction matrix}\label{BG-chap-grade-one-multiplier-for-the-restriction-matrix}

Call a list in \(E\) clearable if an actual nonzero grade-\(n=O(b)\) coefficient \(h_0\) clears the list and one in that grade. At each prime \(R\) of \(Y\) this means \(v_R(f)\ge-d_{h_0}\), where \(d_{h_0}\) is the effective order of the section there. Bounded products of lists, arbitrary \(k\)-linear combinations with one denominator, division by one common nonzero entry, and taking roots lying in \(E\) of clearable powers preserve this property. No division by an unbounded number of distinct pivots is allowed.

\begin{lemma}[A common multiplier for Taylor coefficients]\label{res:i4-taylor-poles}
Choose separating ratios \(y_i=s_i/s_0\), \(1\le i\le d\), from grade \(b\) and set \(\omega=dy_1\wedge\cdots\wedge dy_d\). With \(D_0\) the effective divisor of \(s_0\), \[J=(d+1)D_0+K_\omega\ge0\tag{C6}\label{formula:C6}\] is an actual section divisor of grade \((d+1)b-1\). For a clearable list, the Taylor coefficients in the increments of \(y\) through any fixed order \(M\) are simultaneously clearable.
\end{lemma}
\begin{proof}
Only one differential of the denominator survives in the wedge. At every prime of \(Y\) the absolute Jacobian in smooth coordinates has order \(d_J-(d+1)d_0\), where \(d_J,d_0\) are the effective orders of \(J,D_0\). The Taylor coefficients through any fixed order \(M\) of a clearable list in increments of \(y\) have orders at least \(-C_M(d_{h_0}+d_J+d_0)\) simultaneously. In smooth local parameters a pole of order \(m>0\) loses at most the Taylor order in addition to \(m\) by expanding a uniformizer to negative powers, and a regular germ stays integral. The cofactor inverse and recursive formal inversion give the asserted loss, with bounded additive terms absorbed if the sum of orders is positive. When it is zero all expansions and the inverse are integral. A bounded power of the three actual sections clears the arrays. This uses formal substitution without division by factorials.
\end{proof}

\begin{lemma}[A common multiplier for the restriction matrix]\label{res:i4-restriction-matrix}
With \(F,K',Q\) as in \hyperref[res:i4-field-length]{Proposition~\ref*{res:i4-field-length}}, express a clearable list on any maximal \(K'\)-independent sublist in \(F\). The sublist has bounded size and the \(Q\)-th powers of all entries of its coordinate matrix are simultaneously clearable in \(E\).
\end{lemma}
\begin{proof}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every nonzero scalar combination on \(S\), with coefficients frozen at the diagonal, has order at \(x\) at most a constant \(B\ge1\). Multiply by the clearing section, a unit there, and take an individual Cartier power. On the graph of \(S\), cut by \(r-1\) general image hyperplanes through \(x\), none for curves. They cut properly away from \(x\) by freeness there and give a smooth local curve testing the divisor since the map is locally an isomorphism. With \(H_0\) the image hyperplane, \(n L H_0^{r-1}\le n b^{r-1}L^rS=O(1)\) bounds the order after dividing by the power. Geometric integrality over \(K'\) preserves independence under extension, so restricted jets through \(B\) detect it with bounded rank.
\item
  Choose grade-\(b\) ratio coordinates whose last \(r\) form parameters on \(S\) and cut length \(\le N\) with the \(j\) special equations. These are separately nonempty open conditions on linear choices. Indeed ratio differentials span, and matching the original complementary linear terms retains the monomial bound. Length \(\le N\) is tested modulo \(\mathfrak m^{N+1}\) by Nakayama. Irreducibility and density permit simultaneous choices over \(k\). Recompute the entire order-\(\ge R_0\) kernel of grade-\(b\) ratios in these coordinates, clearable by one pivot minor since jet rows are bounded. Take \(j\) general \(k\)-combinations of its basis, retaining the open length test witnessed by the old equations. They vanish on \(S\), and their jets through \(NB\) are clearable by \hyperref[res:i4-taylor-poles]{Lemma~\ref*{res:i4-taylor-poles}} with kernel coefficients frozen. This avoids pole estimates for the original coordinates.
\item
  In the complete local ring modulo these equations each first increment satisfies a monic equation of degree \(\le N\) over the series ring of the last \(r\). Lift a basis modulo the latter variables, use completeness for finite generation and apply the determinant trick. Any graph with zero constants solving the equations through degree \(NB\) solves these monic equations to that precision. Extend ordinary order of the last series ring to a splitting field over its fraction field. Each first coordinate differs from some root by order \(>B\), else the product has order \(\le NB\). Thus the graphs through \(B\) have at most \(N^j\) possibilities.
\item
  Adjoin the inverse of a chosen restricted basis jet minor through \(B\) by one product equation. The projected solutions remain finite. Using only these basis jets and special equations gives bounded numbers and degrees of variables, parameters and equations. In this universal diagram over \(\mathbb Z\), finiteness of geometric image is constructible by projection and fibre dimension on the locally closed pieces. On each reduced irreducible parameter piece with finite image the projected coordinates satisfy monic equations over its generic field. Clear poles of their rational coefficients and shrink off the constructible failure locus for all solutions. Noetherian induction gives finitely many formulas.
\item
  The true graph has coefficients in \(F\) by formal lifting at the smooth \(F\)-valued diagonal of the \(K'\)-model. Extend each \(v_R\) to \(F\) with unchanged normalization on \(E\). Monic coefficients of orders \(\ge-D\), \(D\ge0\), force the same bound on roots by the unique least term test. The finite formulas use boundedly many clearing operations, thus controlling the true branch and inverse minor. Cramer's rule inserts all further columns linearly on that minor. Taking \(Q\)-th powers gives entries in \(E\) cleared by a bounded power of one actual section.
\end{enumerate}
\end{proof}

\begin{corollary}[A common multiplier for the powered rows]\label{res:i4-row-coefficients}
The \(Q\)-th powers of the row generators through degree \(h\) in \hyperref[res:i4-row-descent]{Lemma~\ref*{res:i4-row-descent}} give a clearable generating list of \(A=(K')^Q\) over \(k\).
\end{corollary}
\begin{proof}
Apply \hyperref[res:i4-restriction-matrix]{Lemma~\ref*{res:i4-restriction-matrix}} to all monomials in the grade-\(b\) ratios through degree \(h\), grouped by degree with the same denominator column. In each degree take the independent sublist starting from the right. Every dependent column is expressed on columns to its right, giving the corresponding reduced kernel row by signs. This clears the generators of \(A\), including all the linear relations in a potentially large ambient dimension.
\end{proof}

\subsubsection{Recovering the intersection rather than just its powered subfield}\label{BG-chap-grade-recovering-the-intersection-rather-than-just-its-powered-subfield}

\begin{lemma}[Rank and coefficient recovery by Taylor expansion]\label{res:i4-box}
For any \(p\)-power \(q\) let \(T_q(f)\) be the Taylor column of \(f\) modulo the coordinatewise \(q\)-th powers of the \(d\) increments. For a list in \(E\) one has \[
       \operatorname{rank}_E(T_q(f_i))=\dim_{E^q}\langle f_i\rangle_{E^q}.
\] For bounded \(q\) the columns of a clearable list are simultaneously clearable.
\end{lemma}
\begin{proof}
The monomials \(y^I,\ I\in[0,q)^d\) form an \(E^q\)-basis of \(E\). Powered coefficients are constant in this box and translation is invertibly triangular, giving the equality. On independent columns the linear system for an element of their span recovers the actual coefficients in \(E^q\) by uniqueness. For bounded \(q\) apply \hyperref[res:i4-taylor-poles]{Lemma~\ref*{res:i4-taylor-poles}}.
\end{proof}

\begin{proposition}[Recovering generators of the intersection]\label{res:i4-intersection}
In the setting of \hyperref[res:i4-field-length]{Proposition~\ref*{res:i4-field-length}}, the clearable generators of \(A\) from \hyperref[res:i4-row-coefficients]{Corollary~\ref*{res:i4-row-coefficients}} extend to a clearable generating list of \(K=E\cap K'\) over \(k\).
\end{proposition}
\begin{proof}
Choose \(u_1,\ldots,u_j\) among the row generators separating \(K'/k\), put \(t=u^Q\), and use the \(A\)-basis \(u^I,\ I\in[0,Q)^j\). For each \(I\) expand \[
          t^I=\sum_{\nu\in[0,Q)^d} e_{I\nu}^{\,Q}y^\nu
\] in the ambient \(Q\)-box. The \(e_{I\nu}\) are clearable by \hyperref[res:i4-box]{Lemma~\ref*{res:i4-box}} and roots. For \(c_I\in A\), \[
     \sum_I c_Iu^I\in E
        \quad\Longleftrightarrow\quad
     \sum_I c_I e_{I\nu}=0\quad (\nu\ne0)
\] by testing the \(Q\)-th power for membership in \(E^Q\). Apply \hyperref[res:i4-restriction-matrix]{Lemma~\ref*{res:i4-restriction-matrix}} to the bounded list of the \(e_{I\nu}\), giving equations with entries \(\beta\in K'\) for which the \(\beta^Q\) are clearable. To recover \(\beta=\sum_I b_Iu^I\) over \(A\), put \[
        D=E^{Q^2},\qquad L'=F^{Q^2}=D A^Q=D(t^Q).
\] Indeed \(A=A^Q(t)\) and \(A^{Q^2}\subset D\). Select a \(D\)-basis \(d_s\) of \(L'\) from \((t^Q)^J,\ J\in[0,Q)^j\) by the \(Q^2\)-box. The list spans since \((t_i^Q)^Q\in D\). The \(t^I\) are independent over \(L'\) because regularity of \(F/K'\) allows extension of \(u\) to a separating tuple of \(F/k\). Hence \(d_s t^I\) are independent over \(D\). The \(Q^2\)-box of \(\beta^Q=\sum_I b_I^Q t^I\) on this list recovers the \(b_I^Q\in L'\), and roots in \(E\) give the clearable \(b_I\). Solve the resulting bounded linear equations over \(A\). Each solution vector in a basis gives an element of \(K\) by taking the root in \(E\) of \(\sum c_I^Q t^I\). Together with the previous generators of \(A\) this clears a generating list of \(K\). For \(Q=1\) the intersection step is empty.
\end{proof}

\subsubsection{Intrinsic jets of unbounded order}\label{BG-chap-grade-intrinsic-jets-of-unbounded-order}

Write all grade-\(b\) ratios as \(f_i=\sum_{\nu=1}^m z_\nu c_{\nu i}\) on a maximal independent sublist over \(K'\), \(m=O(1)\). Add one and the generators of \(K\) to the list of \(c_{\nu i}^{\,Q}\in A\). The resulting list is clearable by \hyperref[res:i4-restriction-matrix]{Lemma~\ref*{res:i4-restriction-matrix}} and \hyperref[res:i4-intersection]{Proposition~\ref*{res:i4-intersection}}.

\begin{lemma}[Intrinsic rank in fixed characteristic]\label{res:i4-fixed-rank}
At fixed \(p\) there is a constant \(C\) such that for each fixed \(p\)-power \(q\) the enlarged list eventually generates \(K/K^q\) and has rank at least \(q^j/C\) over \(K^q\).
\end{lemma}
\begin{proof}
At fixed \(p\) fix any \(p\)-power \(q\). Eventually all first-\(j\) pivots with coordinates \(<q\) occur in grade \(b\) by compression and \(b\lambda_j\to\infty\). Common unit division and truncation in the original box preserve these leading terms. The box ideal is the Frobenius power of the maximal ideal, hence coordinate independent. Thus the ratios have rank \(\ge q^j\) over \(E^q\). Extension to \(F^q\) costs at most the factor \([F:E]\), so the coefficients have rank \(\ge q^j/(m[F:E])\) over \((K')^q\). Powering then extending \(A^q\) to \(K^q\) costs at most \([K:A]\). The enlarged list therefore generates \(K/K^q\) with rank \(\ge q^j/C\) for \(C\) independent of \(q\).
\end{proof}

\begin{lemma}[Products of a generating subspace]\label{res:i4-products}
In a finite extension of degree \(n_0\) let \(U_0\) be a proper generating subspace of dimension \(d_0\) containing one. Products denote spans. Then \(1+\lceil2n_0/d_0\rceil\) products suffice to span the extension.
\end{lemma}
\begin{proof}
For nonzero \(H\) with \(HU_0\) proper minimize \(\alpha=\dim HU_0-\dim H\), then \(h_0=\dim H\), scaling to \(1\in H\). The product pairing by a nonzero functional is nondegenerate. Since \((HU_0)^\perp U_0\subset H^\perp\), minimality gives \(h_0\le n_0-h_0-\alpha\). For \(0\ne a\in H\) the growths of \(H+aH\) and \(H\cap aH\) sum to at most \(2\alpha\) by the dimension formula. The intersection contains \(a\), so grows by at least \(\alpha\). The sum cannot fill after multiplication, as growth would be \(\ge n_0-2h_0+1>\alpha\). Thus the intersection minimizes growth, forcing \(aH=H\). Now \(H\) is a subfield and \(\dim HU_0\ge\max(2h_0,d_0)\) by generation, so \(\alpha\ge d_0/2\). Hence \(1+\lceil2n_0/d_0\rceil\) products suffice.
\end{proof}
Apply \hyperref[res:i4-products]{Lemma~\ref*{res:i4-products}} to the \(K^q\)-span in \hyperref[res:i4-fixed-rank]{Lemma~\ref*{res:i4-fixed-rank}} if it is proper. For \(n_0=q^j\) take a fixed bounded product length, preserving clearability. Intrinsic Taylor translation for \(K/k\) then supplies all total jets of order \(<q\) eventually for each fixed \(q\).

\begin{lemma}[Intrinsic jets in growing characteristic]\label{res:i4-growing-rank}
As \(p\to\infty\), for each fixed positive integer \(l\) the \(k\)-span of the coefficients \(c_{\nu i}\) eventually supplies all intrinsic jets through order \(l\) at the geometric diagonal of \(K/k\).
\end{lemma}
\begin{proof}
For \(p\to\infty\) we have \(Q=1,\ K=K',\ E=F\). Fix \(l\) and choose \(B_l\) with \[
                 \binom{B_l+j}{j}>mjl(B_l+1)^{j-1}
\] using a uniform upper bound for \(m\). Eventually \(p>B_l\). Compression now gives ambient total jet rank at least the left side. Each fixed \(\nu\) contributes one linear map on the intrinsic jets of the coefficients by substitution into the ambient increments and multiplication by the series of \(z_\nu\), all truncated through \(B_l\). Thus intrinsic rank exceeds \(jl(B_l+1)^{j-1}\). The intrinsic pivot set in these degrees is downward closed by the deletion argument of \hyperref[res:i4-pivots]{Lemma~\ref*{res:i4-pivots}} in \hyperref[BG-chap-grade-diagonal-exponents-and-trace]{§I.4.2.1}, applied to the \(k\)-span of the coefficients on a smooth model open of \(K/k\). The union bound gives a pivot with every coordinate at least \(l\), hence every exponent through degree \(l\). No clearing precision or product length here depends on \(l\).
\end{proof}

\begin{corollary}[One list for all intrinsic jet tests]\label{res:i4-jet-list}
For \(K\) of \hyperref[res:i4-field-length]{Proposition~\ref*{res:i4-field-length}} one clearable generating list per term, containing \(1\), supplies all intrinsic jets through orders tending to infinity on a dense smooth open of its scalar image.
\end{corollary}
\begin{proof}
Use the bounded products following \hyperref[res:i4-products]{Lemma~\ref*{res:i4-products}} at fixed \(p\) and the enlarged list itself by \hyperref[res:i4-growing-rank]{Lemma~\ref*{res:i4-growing-rank}} as \(p\to\infty\). In each regime use this one list, with a common actual multiplier of grade \(a=O(b)\), for all jet tests. Increase the grade by \(b\) with a common nonzero factor if necessary. The orders through which all jets are obtained tend to infinity, by the preceding eventual assertions for each fixed order. On the scalar image the coordinate representing \(1\) trivializes \(\mathcal O(1)\) generically. The geometric diagonal rank therefore gives jet generation on a dense smooth open by openness of full rank.
\end{proof}

\subsection{Bounded regular models and fractional discrepancies}\label{BG-chap-grade-bounded-regular-models-and-fractional-discrepancies}

We work either in \hyperref[formula:C5]{(C5)} or with \(j=0,\ K=k,\ U=Y,\ P=L\) if \(b^dV\) is bounded. In both cases \(r=d-j\), \(b^rP^r=O(1)\). A valuation of \(E/K\) is called horizontal if it is divisorial over \(K\), in particular trivial on \(K\). It is divisorial over \(k\) by the residue dimension formula. In either case use the absolute form \(\omega\) of \hyperref[formula:C6]{(C6)}, available by birationality in \hyperref[BG-chap-grade-diagonal-exponents-and-trace]{§I.4.2.1}.

\subsubsection{Bounded presentations over the actual fields}\label{BG-chap-grade-bounded-presentations-over-the-actual-fields}

\begin{lemma}[Regular models and orders over the actual field]\label{res:i4-regular}
In either case above with \(b^rP^r=O(1)\), the grade-\(b\) image over \(K\) admits regular projective birational models \(W\) of bounded presentation, also resolving bounded marks. With a bounded very ample \(H\) on such a model, \(PH^{r-1}=O(1/b)\) on a common graph. For \(G\ge0\) rational Cartier on \(W\) and \(v\) horizontal divisorial, \(v(G)\le(H^{r-1}G)A_W(v)\).
\end{lemma}
\begin{proof}
The image \(I\) of the grade-\(b\) columns over \(K\) is integral and has field \(E\). On a common graph the free image hyperplane \(H_0\) satisfies \(bP-H_0\ge0\) up to the choice of corresponding divisors. Indeed the individual original columns have effective Cartier powers, and taking \(K\)-linear combinations does not change the minimum of their orders at a horizontal prime. Both classes are nef, hence \(h=H_0^r\le b^rP^r=O(1)\). The linear span over \(K\) has bounded dimension. Cut successively by generic hyperplanes with transcendental coefficients. Each resulting scheme through the zero-dimensional last cut is integral over the new field by the incidence projective bundle and localization at the parameter generic point. On each the constant field has degree at most \(h\) by restriction to the last cut. The hyperplane exact sequences give \(h^0(I,\mathcal O(1))\le (r+1)h\). Retain a \(K\)-basis from the original columns and also the columns of \hyperref[formula:C6]{(C6)}, even when dependent over \(K\). These extra coordinates linearly re-embed \(I\) without changing \(H_0\), and ensure injective differential on a dense open of \(Y/k\).

Here and below bounded presentation includes projective and affine equations, rational maps on specified dense opens, transition maps, finite lists of Cartier subschemes and polarizations, all with bounded dimensions, numbers and degrees. We detail the algebraic boundedness arguments, as relative smoothness need not hold.

\begin{itemize}
\tightlist
\item
  Bounded polynomial input gives bounded tests of ideal membership, matrix kernels and dimension by Gröbner bases, graph modules with elimination, and initial ideals. Run each finite calculation over the generic fields of the universal coefficient space over \(\mathbb Z\), recording expressions and reductions. Shrink to preserve denominators, identities and leading monomials and repeat on closed complements. Similarly bound generators of the geometric radical and an exponent \(M\) with its \(M\)-th power in the ideal. Choose these at a geometric generic point, spread after finite extension on a finite cover of an open and preserve the inclusions and geometrically reduced quotient by generic flatness and constructibility.
\item
  For an integral projective scheme of bounded degree and ambient dimension, \hyperref[BG-chap-grade-contraction-and-fields]{§I.4.3.1} gives set-theoretic equations of at most that degree. For each geometric exterior point choose the projection centre over the infinite ground field by density, using the integral image hypersurface and degree formula there. Proper images commute with extension on supports. At fixed \(p\), \([K:K^p]=p^j\). Recover the radical of an affine chart ideal \(\mathfrak a\) by \(f^q\in\mathfrak a\) for one bounded \(p\)-power \(q\ge M\), by faithful flatness. The polynomial ring is free over its \(q\)-th powers on coordinate monomials of exponents \(<q\) times a \(K^q\)-basis of \(K\) including one. Multiply the generators by this basis, take the kernel in all but the unit row, project to that row and take \(q\)-th roots. This bounds the ground equations. For \(p\to\infty\), bounded degree gives geometric reducedness eventually by the generic length test and fraction-field injection of \hyperref[BG-chap-grade-contraction-and-fields]{§I.4.3.1}. The bounded geometric radical equations then descend as linear spaces.
\item
  Integrality of bounded affine charts thus transfers to ultraproducts. At fixed \(p\) use the ground radical test. For large \(p\) reducedness equals geometric reducedness by successive Bézout bounding component degrees and flat injection of a reduced ring into its component product. In characteristic zero this equality holds automatically. On a reduced reducible chart two polynomials of bounded degree outside the ideal have product inside, by separating one ground component from the others using products of the set-theoretic equations of their closures. Test nonemptiness too.
\item
  A regular projective birational \(W_0\to I\) and further resolutions of bounded lists of closed marks admit bounded presentations. Otherwise take an ultraproduct of diagrams requiring unbounded sizes. The limit is integral by the preceding first-order tests on charts with common nonempty overlaps. At fixed \(p\) the specified \(p\)-basis transfers by the basis condition, retaining \(p\)-rank \(j\). Resolve with the product ideal by \hyperref[BG-chap-guide-external-results-and-their-scope]{Resolution in large characteristic}, 8 December 2026, Theorem A, p.~2 and the agreed marked form. For \(p\to\infty\) use Theorem B there for excellent \(\mathbb Q\)-schemes. Both include the stipulated formal companion dependencies. Projective presentations, maps, inverse opens, Cartier equations and strict normal crossings charts transfer back to almost all terms, a contradiction. Indeed maps and covers use finite identities and ideal tests on affine and principal opens. Take graph closures first for projective comparisons.
\item
  For a fixed-characteristic integral \(K[y_1,\ldots,y_m]/(g_i)\) of dimension \(s\), regularity means rank \(m-s\) at every prime for the equation differentials including the \(p\)-basis columns of \(K\), differentiating coefficients by basis expansion. The residue field \(\kappa\) has \(p\)-rank \(j+\operatorname{trdeg}_K\kappa\) by the tower formula. The local ring modulo the maximal ideal squared admits a section of its residue map over \(\mathbb F_p\). Lift a \(p\)-basis arbitrarily and \(\kappa^p\) by powers of lifts, using the presentation with just the power relations. Thus absolute cotangent dimension is embedding dimension plus that \(p\)-rank, giving the rank test by the dimension formula. Test also the additional independent rows of local stratum equations by minors. In the characteristic-zero limit transfer ordinary smoothness minors. For individual \(K/k\) spread over a smooth base open. The total local rings and strata at horizontal points are the regular localizations just tested, hence smooth nearby over perfect \(k\).
\end{itemize}

Choose a very ample \(H\) on a bounded \(W\to I\) as above. Bounded Cartier lists have finitely many intersection numbers by flattening and Hilbert polynomials. For Cartier marks of bounded degrees record invertibility by local equations on finite covers after stratification. Project \(I\) finitely to \(\mathbb P^r\) and push a general \(H\)-member to a hypersurface cycle of bounded degree \(a_0=H H_0^{r-1}\). The member has no contracted component, so its pushforward pulls back to contain it by the prime degree formula. Thus \(a_0H_0-H\) is effective up to linear equivalence. Telescoping with nef factors on a common graph gives \[P H^{r-1}\le a_0^{r-1}P H_0^{r-1}
                    \le a_0^{r-1}b^{r-1}P^r=O(1/b).\tag{C7}\label{formula:C7}\] Use \(P_W\) for the divisorial trace of the pulled-back rational Cartier representative \(L\). In particular the effective trace of any effective rational representative of \(a'L\) has \(H\)-degree at most \(Ca'/b\). The trace of \(D_0\) in \hyperref[formula:C6]{(C6)} bounds the poles of every retained ratio. Hence \(K_\omega\) on \(W\) has bounded polar degree by the differential wedge, and bounded zero degree as well. Its signed degree is bounded by the Hilbert polynomial using duality for the regular projective model. Indeed the absolute dualizing line on the smooth spread restricts to the dualizing line over \(K\) tensored with the one-dimensional base dualizing space, by transitivity of dualizing complexes. This argument requires no separating tuple of \(E/K\).

For \(G\ge0\) rational Cartier on regular \(W\), set \(G_*=H^{r-1}G\). We claim \(v(G)\le G_* A_W(v)\) for every horizontal divisorial \(v\). By addition take one integral prime. At the centre the local order \(u\) is at most \(G_*\). Indeed on the smooth absolute spread order \(\ge u\) is vanishing of Taylor coefficients below \(u\), also at a nonclosed point by completing local parameters with a separating residue tuple over perfect \(k\) using the conormal sequence. Thus it persists on the closure. Specialize to a closed point of \(W/K\) there and pass to a geometric point. Local pullback preserves membership in the \(u\)-th maximal ideal power even with nilpotents. The divisor multiplicity there is at least \(u\) times ambient multiplicity by subtracting lengths modulo \(\mathfrak m^N\) and \(\mathfrak m^{N-u}\) in the multiplication map, and at most the degree by linear sections.

Take a general closed point of the absolute centre on the smooth spread where the order is still \(u\). The local equation raised to \(l=\lfloor(q-1)/G_*\rfloor\) lies outside the ideal of \(q\)-th powers of parameters. Multiply by a complementary monomial so top Cartier on a regular volume form gives a unit times that form. At \(v\) the input order is at least \(l v(G)+A_W(v)-1\), and output order \(A_W(v)-1\) requires input order \(\le q A_W(v)-1\) by the DVR trace rule. Let \(q\) grow.
\end{proof}

\subsubsection{Counting all normal monomials of the generic curve}\label{BG-chap-grade-counting-all-normal-monomials-of-the-generic-curve}

\begin{lemma}[Degree of the fractional discrepancy locus]\label{res:i4-fractional}
On \(W_0\to I\) of \hyperref[res:i4-regular]{Lemma~\ref*{res:i4-regular}}, with \(H_0\) the pulled image hyperplane, the sum of \(H_0^{r-1}R\) over prime divisors \(R\) with \(A_Y(R)\notin\mathbb Z\) is bounded along the sequence. Degrees are taken over \(K\).
\end{lemma}
\begin{proof}
On \(W_0\) take \(r\) general linear coordinates of the retained grade-\(b\) image over \(k\), giving projection ratios \(t_1,\ldots,t_{r-1}\). Their base locus is finite in the common isomorphism open, avoiding the fixed finite supports of \(P_{W_0},K_\omega\) and the complement of the open where the comparison to \(Y\) is defined with unit frame. This follows by successive image cuts. Require also independent differentials of the ratios on the reduced geometric image. These open choices are possible by the embedding of that image and density of \(k\). For \(r=1\) omit the projection. Normalize the projection graph and take its regular generic curve \(D\) over \(K_1=K(t_1,\ldots,t_{r-1})\). Let \(K_2\) be its full constant field, \(\delta=[K_2:K_1]\). A further general projection coordinate gives a finite linear projection of \(I\) of degree \(h\). Its last ratio gives a map of \(D\) to \(\mathbb P^1_{K_1}\) of total degree \(h\), hence \(\delta\le h\). The hyperplane pulls back to \(H_0|_D\) since the two defining sections have no common zero there. For \(r=1\), \(K_2=K\). For an algebraic closure \(\Omega\subset\bar E\) of \(K_2\) the support of \(D_\Omega=D\times_{K_2}\Omega\) is irreducible by relative algebraic closedness. Let \(m\) be the generic length. The pullback of the hyperplane has degree \(h/\delta\) over the constants and \(h/(\delta m)\) on the reduction. In particular \(\delta m\le h\).

The valuation divisor \(P_D\) defined using \(L\) has degree \[
             0<\ell=(P_{W_0} H_0^{r-1})/\delta=O(1/(b\delta))
\] over \(K_2\). Indeed the rational map to \(Y\) on the generic curve extends by properness and is nonconstant. Points over the projection base have zero order by the open chosen above. On each marked prime \(R\) away from the base, the projection has generic degree \(H_0^{r-1}R\) when dominant and contributes no point otherwise. This counts full residue degrees, divided by \(\delta\) over \(K_2\). The pullback on the geometric reduced curve has \(L\)-degree \(\ell/m\).

Near its reduced generic point the \emph{full} \(D_\Omega\) embeds in \(Y_\Omega\). Indeed the generic fibre on the open of \(Y\) mapping to a model of \(K_2\) equates its generators with their ground values and has field \(E\). Its common open with \(D\) still contains the reduced geometric generic point after extension. The diagonal over \(\bar E\) lies above this point by the unique geometric minimal prime. The retained projective image is birational on the reduction there and has degree \(\le h\).

By \hyperref[BG-chap-grade-contraction-and-fields]{§I.4.3.1} equations of degrees \(\le h\) span the conormal space of the reduced projective image curve at its generic point. They pull back to span the conormal space in \(Y_\Omega\) by the injective differential of \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1} and birationality on the curve. Select \(d-1\) independent pullbacks. This yields normal parameters \(x_i\) of grades \(a_i\le bh\). The reduced ideal modulo the thickening has \(m\)-th power zero there. Order normal monomials of degree \(<m\) by degree then lexicographically. Row reduction of the full ideal leaves exactly \(m\) standard monomials \(x^\alpha,\ \alpha\in\mathcal D\).

Lift an étale parameter \(z\) on the smooth reduced curve open, completing the \(x_i\) to étale coordinates. Modulo the \(m\)-th power, formal étaleness over the \(z\)-line gives coefficients on the reduction. Shrink to retain ideal containment and echelon relations with pivot minors units. After extension and completion at the diagonal these persist over \(\bar E[[Z]]\), \(Z=z-z(x)\). Thus no full ideal element has first normal monomial in \(\mathcal D\) with nonzero coefficient series.

For each \(\alpha\in\mathcal D,\ u\ge0\), realize initial monomial \(x^\alpha Z^u\) in grade \(n\) if \[
               u+1<\left(n+1-\sum_i a_i(\alpha_i+1)\right)\ell/m .
\] Use the normal order first, tangent order last. In trace input take \(q(\alpha_i+1)-1\) copies of the \(i\)-th equation. Supply tangent order \(q(u+1)-1\) on the reduced curve by a divisible very ample grade \(N_q\) on \(Y\) with \(N_q/q\) tending to a number strictly between \(m(u+1)/\ell\) and \(n+1-\sum_i a_i(\alpha_i+1)\). Restriction to the reduced embedded curve is onto in high grades by Serre vanishing, and Riemann--Roch at its smooth point gives the required order since the remaining degree tends to infinity. Here one may use the closure of the curve in \(Y_\Omega\), of \(L\)-degree \(\ell/m\) by birationality on the common open. The strict inequality leaves a growing grade filled by a unit in the relevant Cartier residue. Local frames change by units and the additive monomial comparison is preserved by the common trace shift and division on surviving exponents. The output columns are independent on the thickened curve by the nonpivot assertion. Trace acts on the smooth ambient variety after algebraically closed extension. These columns belong to the extended span of the original genuine sections.

The \(K_2\)-span of the original section coefficients is contained in \(H^0(D,\lfloor nP_D\rfloor)\) by the prime test. The \(K_2\)-values are fixed scheme-theoretically on the full embedded open. Thus the map to the completion at the diagonal factors through this span tensored with \(\bar E\), whose dimension bounds the number of independent columns. Put \(B_*=(m+d-2)bh\), bounding every normal cost above. Counting all \(m\) lists gives dimension at least \((n+1-B_*)\ell-m\) for large \(n\). Riemann--Roch on the regular curve over its full constant field yields \[
 g(D)+\sum_{Q\in D}[\kappa(Q):K_2]\{n(P_D)_Q\}
                \le (B_*-1)\ell+m+1.
\] Use separately large \(n\equiv1,-1\) modulo a common denominator for this individual divisor, and add. Fractional \(P_{W_0}\)-coefficients are exactly nonintegral \(A_Y(R)\), since the canonical coefficients are integers. The projection count gives \[
       \sum_{R\subset W_0,\ A_Y(R)\notin\mathbb Z} H_0^{r-1}R
                  \le 2\delta\big((B_*-1)\ell+m+1\big)=O(1).
\] Normalize the graph before geometric extension. The section space over \(K_2\) still injects into the generic stalk of the full geometric curve after extension. Indeed localize to \(E\) and use flatness. Each finite constant extension gives an Artinian local algebra inside \(E\otimes_{K_2}\Omega\) by relative algebraic closedness, so elements off the unique prime are units in their union. Completion merely tests independence. All \(m\) standard monomials are needed for leading coefficient \(\ell\).
\end{proof}

\subsection{Graph orders and the first bounded grade}\label{BG-chap-grade-graph-orders-and-the-first-bounded-grade}

\subsubsection{The graph estimate}\label{BG-chap-grade-the-graph-estimate}

\begin{lemma}[Fixed orders on the normalized graph]\label{res:i4-graph}
Let \((T,\Delta)\) be a projective rational klt pair and let a linear system of an integral rational Cartier Weil divisor map \(T\) rationally to its reduced image \(Z\) of dimension \(j>0\). Suppose the hyperplanes generate jets through order \(l\ge1\) on a dense smooth open of \(Z\). On the normalized graph \(T\xleftarrow{\pi}G\xrightarrow{g} Z\), write \(F_0\) for the common fixed rational divisor, so each pulled-back section divisor equals \(F_0\) plus its hyperplane pullback. The difference is independent of the column by ratios, and effective by choosing a column missing the generic image of each prime. Then every \(\pi\)-exceptional prime \(E_0\) on \textbf{this graph} dominating \(Z\) satisfies \[
                     v_{E_0}(F_0)\ge\frac{l}{2j}A_{T,\Delta}(E_0).
\]
\end{lemma}
\begin{proof}

Use \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=48}{LB, Proposition 6.1}, which gives connected or empty intersection with each geometric resolution fibre of the union of coefficient-at-least-one divisors after adding the weighted ideal divisor on the resolution. The original pair is rational and its variety of klt type. If the estimate fails, write \(K_G+B^0=\pi^*(K_T+\Delta)\). Near general points of \(E_0\) the signed pair \(B^0+(2j/l)F_0\) is sub-klt with only possible support \(E_0\). Shrink to a smooth open there where the two fibre dimensions of \(g,g|_{E_0}\) are \(\dim T-j,\dim T-1-j\).

For a point \(s\) of the jet open write \(\mathfrak b_s\) for the ideal of hyperplanes vanishing there to order at least \(l\). Its zero locus isolates \(s\) by the pure initial powers. The order kernels vary in a bundle after shrinking. Over a general closed \(x\in\pi(E_0)\) take one positive-dimensional component of the reduced fibre in \(E_0\) meeting the chosen open. Its image in \(Z\) has the same dimension since \((\pi,g)\) is finite onto the graph. On this component choose two general points \(y,y'\) with images \(s,t\) avoiding both cross vanishings. For a fixed good point the other image cannot be forced into the zero locus, since the positive-dimensional image contains the isolated point there. Both cross incidences are closed on the good open, so both can be avoided.

Let \(m\) clear the section index. Form on \(T\) the base ideal of all products of \(m\) columns from each of these two subsystems in the invertible \(2m\)-multiple. On \(G\) this is \(\mathcal O_G(-2mF_0)(\mathfrak b_s\mathfrak b_t)^m\). Apply the cited result with exponent \(j/(ml)\) on a projective resolution dominating \(G\). The image \(N\) of the indicated union has connected or empty intersection with \(\pi^{-1}(x)\). It contains \(y\). Indeed a reduced component of \(g^{-1}(s)\) through \(y\) has codimension \(j\) and extends off \(E_0\) by the fibre dimensions. At its generic point the smooth blowup valuation, or the prime for \(j=1\), has weighted discrepancy \(\le j-j=0\) because of the order \(ml\). The SNC criterion on the resolution and closedness give \(y\in N\). Likewise \(y'\in N\). Near \(y\) off the fibre over \(s\) only the signed sub-klt pair remains, so \(N\) is locally inside that fibre. Finiteness over \((x,s)\) isolates \(y\) in the connected set containing \(y'\), a contradiction. No estimate on arbitrary higher exceptional primes follows.
\end{proof}

\subsubsection{Transfer without a uniform index}\label{BG-chap-grade-transfer-without-a-uniform-index}

\begin{proposition}[Bounded birational grade before complements]\label{res:i4-grade}
For bare \(e\)-lc \(\mathbb Q\)-Fano \(d\)-folds, \(d\ge2\), the grade \(b\) of \hyperref[res:i4-diagonal]{Lemma~\ref*{res:i4-diagonal}} is bounded in terms of \(d,e\) across all \(p>P_0\), with \(P_0\) fixed before \(e\) as in \hyperref[BG-chap-guide-order-of-the-constants]{§2.3}.
\end{proposition}
\begin{proof}
Suppose \(b\to\infty\). Pass to a bounded full scale or to a divergent full scale as in \hyperref[BG-chap-grade-bounded-regular-models-and-fractional-discrepancies]{§I.4.4}. On \(W_0\) set \(B_0=-K_\omega-P_{W_0}\), with coefficients \(1-A_Y(R)\le1-e\). Its positive coefficients are fractional. \hyperref[res:i4-fractional]{Lemma~\ref*{res:i4-fractional}} of \hyperref[BG-chap-grade-counting-all-normal-monomials-of-the-generic-curve]{§I.4.4.2} bounds their supporting degree against \(H_0\). Primes contracted by the image morphism lie in a bounded exceptional set. For a noncontracted prime of bounded image degree, its image has bounded equations by \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1}. The prime is a component of the inverse image, hence has bounded degree against \(H\) by Bézout. The same argument applies to all fractional coefficients. The signed degree of \(B_0\) is bounded by \hyperref[formula:C7]{(C7)} and the canonical degree bound, so its negative integral coefficients also have bounded supporting degree.

Resolve these marked primes on a bounded regular \(W\) over \(K\) with the new exceptional primes included in the SNC marking. The trace \(B_W=-K_\omega-P_W\) still has coefficients \(\le1-e\) and is supported on that marking. For every horizontal divisorial \(v\), \[\begin{aligned}
      0&\le A_{W,B_W}(v)-A_Y(v)\le (C/b)A_W(v),\\
      A_Y(v)&\ge(e-C/b)A_W(v),\\
      v_Y(D)&\le C(a'/b)A_W(v)\qquad(D\ge0,\ D\sim_{\mathbb Q}a'L).
 \end{aligned}\tag{5.1}\label{formula:5.1}\] Indeed the first difference on a higher model is the pullback of \(P_W\) minus the trace there. Replace the representative of \(L\) by an effective rational one missing the centre on \(Y\). The difference is precisely the order of its effective trace on \(W\), bounded by \hyperref[formula:C7]{(C7)} and the order bound of \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1}. The middle inequality uses the signed SNC criterion. For the last, the actual order of \(D\) is at most the order of its trace pulled back from \(W\), by the corresponding multiple of the first difference.

When the full scale diverges, \hyperref[res:i4-graph]{Lemma~\ref*{res:i4-graph}} of \hyperref[BG-chap-grade-the-graph-estimate]{§I.4.5.1} for the scalar system on \(Y\) excludes horizontal exceptional graph primes eventually by \hyperref[formula:5.1]{(5.1)}, since \(l\to\infty,\ a=O(b)\) and any column bounds the fixed order. Take \(U\) on this graph, or \(U=Y\) for bounded full scale. Every prime of \(U\) thus closes to a prime on \(Y\), giving eventually
\[
 A_Y(v)=1,\quad A_W(v)\le2/e,\quad
 A_{W,B_W}(v)\le1+2C/(be)<\min(2,1+e).
\]
Every such exceptional centre is a marked stratum. Indeed a centre off the marking costs at least two by smoothness and one properly inside its smallest stratum costs at least \(1+e\) by an extra local parameter. Blow up the stratum and repeat with the crepant signed marking. New log weights are sums of old ones, hence \(\ge e\). The sum of marked parameter orders drops by at least one from at most \(2/e\), subtracting the minimum from the other stratum coordinates and keeping the exceptional parameter. Bounded presentations of the strata give boundedly many branches of bounded blowup length. Resolve their common graph to display all the valuations, automatic for curves. On this further \(W\) the new exceptional primes are bounded marks and \hyperref[formula:C7]{(C7)} persists, so \(P_W=-K_\omega-B_W\) has bounded support.

For any original grade-\(b\) column with coefficient \(f\) in the absolute frame and free hyperplane divisor \(H_f\), use \[
                  M_b=H_f-\operatorname{div}_W f\sim H_0,\qquad M_b\le bP_W.
\] Ratios make \(M_b\) independent of \(f\). At each prime of \(W\), some column has hyperplane order zero by freeness, so \(bP_W-M_b\) records the minimum effective order. The effective difference has bounded degree by \hyperref[formula:C7]{(C7)} and is integral outside the bounded support of \(P_W\). Hence \(M_b\) has bounded supporting degree even though its coefficients need not be bounded. Mark all these supports, including the canonical one. After a subsequence label their primes in a fixed order, with fixed subset those on \(U\), and fixed bounded integral canonical coefficients \(k_i\). At such retained primes \[
                            (M_b)_i\le-bk_i .
\] Outside the lists both sides are zero. This records only the prime inequalities.

By \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1} fix on a subsequence the intersection matrix of marked primes and \(H,H_0\) against \(H^{r-2}\) over the ground field, just degrees for \(r=1\). Copy the integral coefficients of \(M_b\) at one term \(b_*\) to form \(M\) on each later term. Then \(M\equiv H_0\). Indeed for \(r\ge2\), \(D=M-H_0\) has \(DH^{r-1}=D^2H^{r-2}=0\) by the matrix. Geometric reduction preserves both zeros by the single multiplicity factor from relative algebraic closedness of \(K\) in \(E\). Numerical triviality there descends by curve tests.

For the numerical criterion cut the geometric reduction through any integral curve by \(r-2\) successive generic high hyperplane multiples containing it. Off the curve each generic cut is integral over a transcendental extension by the incidence projective bundle. No component of dimension at least two lies in the curve, so the reduced surface has the required cycle class. Resolve it, retaining both zeros and positive hyperplane square.

On a regular projective surface the intersection matrix of any finite list including very ample \(A\) has at most one positive direction. For integral \(D_1\perp A\) of positive square, \(\chi(mD_1)\) grows quadratically but \(h^0(mD_1)=0\) for \(m>0\) and \(h^2(mD_1)=h^0(\omega(-mD_1))=O(1)\). For this bound subtract a generic integral \(A\)-member after purely transcendental extension, preserving section dimensions. A fixed number of subtractions makes the degree negative, and each restriction with a section has at most \(h^0(\mathcal O)+\deg\) sections by its zero divisor. Rational approximation gives the real signature bound, so a square-zero class orthogonal to a positive-square class is in the radical. Test a curve dominating the chosen one and project down.

In particular \(M\) is nef and big and \(M^r=H_0^r\ge1\). Every prime of \(U\) is displayed. The fixed inequalities imply for every \(m\ge1\) \[
              H^0(W,mM)\subset H^0(U,\lfloor mb_*P\rfloor)
\] as subspaces of the same function field, since \(P\) has order \(-k_i\) at every retained prime. No rational function or principal relation is transported between terms. Letting \(m\) grow through multiples clearing \(P\) on this term alone gives \(1\le M^r\le b_*^rP^r\le C(b_*/b)^r\), a contradiction. Here the nef volume formula follows for example by comparing with an arbitrarily small ample addition, bounding the lost sections by successive restrictions to general very ample cuts with the same upper Hilbert polynomial bound, and letting the addition tend to zero.

This proves \textbf{boundedness of the actual birational grade} at fixed \(d,e\), conditional only on the stated resolution and graph connectedness inputs in the bare ample case. Neither a complement nor an initial volume bound has entered.
\end{proof}

\subsection{One bounded lc principal relation}\label{BG-chap-grade-one-bounded-lc-principal-relation}

\subsubsection{Preparation}\label{BG-chap-grade-preparation}

Seek \(\Delta_Y\ge0\) lc with \(n(K_Y+\Delta_Y)=\operatorname{div}f_n\) for bounded \(n>0\). If every effective rational representative of \(L\) is lc, divide a nonzero grade-\(b\) member by \(b\). Otherwise apply the weak complement construction of \hyperref[BG-chap-complements-a-lift-before-c]{§I.3.12}. At its prepared lift the marking \(B_T\) is reduced, \(N_T=-(K_T+B_T)\) nef, and \(\Gamma\) a plt log Fano witness with prime floor \(S\le B_T\).

\subsubsection{The lift and its dependency order}\label{BG-chap-grade-the-lift-and-its-dependency-order}

\begin{proposition}[A bounded principal relation before Theorem C]\label{res:i4-weak}
For the bare \(Y\) of \hyperref[res:i4-grade]{Proposition~\ref*{res:i4-grade}} there is an effective lc completion \(\Delta_Y\) with \(n(K_Y+\Delta_Y)\) principal for \(n>0\) bounded in terms of \(d,e\), throughout the same prime range.
\end{proposition}
\begin{proof}
The first case of \hyperref[BG-chap-grade-preparation]{§I.4.6.1} follows from \hyperref[res:i4-grade]{Proposition~\ref*{res:i4-grade}}. In the prepared case, by \hyperref[BG-chap-trace-markings-trace-and-adjunction]{§I.1.3} and \hyperref[formula:B1]{(B1)} of Complements the different of \(B_T\) has standard coefficients. Indeed a positive extra contribution to \(1-1/m\) is at least \(1/m\), forcing one by lc. Take the lower B index \(n\) for the seed \(\{1\}\). For \(d\ge3\) use \hyperref[formula:B2]{(B2)} with the nef integral Weil degree \(nN_T\) to obtain \(H^1(T,nN_T-S)=0\). Its wall argument uses \hyperref[formula:V1]{(V1)} through the injection at offset one. For \(d=2\) use Arvidsson--Bernasconi--Lacini \cite[Theorem~1.1]{ABL}. The field is perfect with \(p>5\), \(T\) is of del Pezzo type by lowering \(S\) slightly, \(\Gamma-S\) is klt and the adjoint difference for \(nN_T-S\) is \(nN_T-(K_T+\Gamma)\), ample.

Thus \hyperref[formula:D2]{(D2)} gives the lift in either dimension. The cone test by \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=50}{LB, Lemma 6.3} and the principal transport in \hyperref[BG-chap-complements-a-lift-before-c]{§I.3.12} give the claimed relation on \(Y\) without a model theorem in dimension \(d+1\), C or full B in dimension \(d\).
\end{proof}

\subsection{Volume by comparison and projection}\label{BG-chap-grade-volume-by-comparison-and-projection}

Suppose \(V\to\infty\). Apply §§\hyperref[BG-chap-grade-an-actual-birational-grade-and-a-moving-subvariety]{I.4.2}--\hyperref[BG-chap-grade-bounded-regular-models-and-fractional-discrepancies]{I.4.4} with \(b\) bounded by \hyperref[res:i4-grade]{Proposition~\ref*{res:i4-grade}} and the resulting scalar system of bounded grade \(a\) with jet orders \(l\to\infty\). The completion given by \hyperref[res:i4-weak]{Proposition~\ref*{res:i4-weak}} in \hyperref[BG-chap-grade-one-bounded-lc-principal-relation]{§I.4.6} has bounded index \(n\).

\subsubsection{Signed marking and logarithmic order}\label{BG-chap-grade-signed-marking-and-logarithmic-order}

\begin{lemma}[Bounds for the signed crepant marking]\label{res:i4-signed-trace}
On the bounded regular model \(W\) of \hyperref[res:i4-regular]{Lemma~\ref*{res:i4-regular}}, with \(b,n\) bounded and \(n(K_Y+\Delta_Y)=\operatorname{div}f_n\) as in \hyperref[res:i4-weak]{Proposition~\ref*{res:i4-weak}}, write \(\widehat D\) for the effective trace on \(W\) of an effective rational Cartier divisor \(D\) on \(Y\), and \(G_f\) for the trace of the actual grade section divisor with coefficient \(f\). In the absolute frame of \hyperref[formula:C6]{(C6)} the denominator coefficient \(f_0\) satisfies \[
 \operatorname{div}_W f_0=b\widehat J-((d+1)b-1)G_{f_0},\qquad
 \operatorname{div}_W f_n=(n/b)\operatorname{div}_W f_0+G_{f_n}-(n/b)G_{f_0}.
\] The crepant signed marking \(\Delta_W\) has bounded support and coefficients, also after bounded resolution with the exceptional primes included.
\end{lemma}
\begin{proof}
These are equalities of rational Cartier traces, since \(\operatorname{div}_Y f_0=D_0+bK_\omega\). Both signs have bounded degree by \hyperref[formula:C7]{(C7)}. Consequently the crepant signed \(\Delta_W=\operatorname{div}_W(f_n)/n-K_\omega\) has bounded support and coefficients. Resolve its marking including exceptional primes on a further bounded \(W\) and write \(\Sigma=\sum\Sigma_i\) for the reduced SNC list. The coefficients of \(\Delta_W\) are at most one and bounded below by repeating the degree test. Here \(\widehat{\Delta_Y}=G_{f_n}/n\) and \(\Delta_W\) need not agree.
\end{proof}

\begin{lemma}[Comparison with monomial orders]\label{res:i4-log-order}
Let \(W/K\) be as in \hyperref[res:i4-regular]{Lemma~\ref*{res:i4-regular}}, with bounded reduced SNC marking \(\Sigma\). For a horizontal divisorial order \(v\) take \(u_i=v(\Sigma_i)\) and \(w\) the corresponding monomial valuation at the stratum through the centre, or zero if all weights vanish. Set \(R=A_W(v)-\sum u_i\ge0\). The following bounds hold for effective real \(D\) of \(H\)-degree \(D_*\) on \(W\). \[\begin{aligned}
   &u\longmapsto w_u(D)\ \text{is }CD_*\text{-Lipschitz on each closed stratum cone},\\
   &0\le v(D)-w(D)\le CD_*R .
 \end{aligned}\tag{7.1}\label{formula:7.1}\]
\end{lemma}
\begin{proof}
We include details to handle nonperfect \(K\).

First take a hypersurface section of degree \(a_1\) in the bounded embedding, with local equation \(P_1\). At the generic point of a regular stratum \(S\) of \(s\) incident marks use their bounded equations \(x_1,\ldots,x_s\), and choose \(r-s\) affine coordinates \(z\) whose residues are a transcendence basis of \(K(S)/K\). For rationally independent positive real weights \(u\), a polynomial in \(x,z\) over \(K\) has monomial value the minimum of the weights of its nonzero \(x\)-terms, since the coefficients have nonzero residues and the weights are distinct. In particular \(x,z\) are algebraically independent. This uses no coefficient-field embedding of \(K\) in a completed imperfect local ring.

There is a relation \(\sum_{i=0}^{B_1}L_i(x,z)P_1^i=0\) with \(\deg L_i\le B_1a_1\) for bounded \(B_1\). Indeed the \((B_1+1)\binom{B_1a_1+r}{r}\) candidate monomials after a common denominator have degrees \(\le C B_1a_1\) on a bounded affine chart, with span of dimension at most \(C'(B_1a_1)^r\) by the bounded Hilbert functions. Take \(B_1\) sufficiently large. Two summands must share the least value. If \(\alpha\) is the first exponent of \(P_1\), the independence implies \((i-i')\alpha=\beta'-\beta\) for exponents of two \(L_i\) with \(i\ne i'\). Thus \(|\alpha|\le2B_1a_1\). Approximate an arbitrary nonnegative weight by independent ones and pass to a repeated bounded exponent in the comparisons with all exponents of \(P_1\). This gives a minimum of bounded length on the entire closed cone, hence the Lipschitz bound in maximum norm.

For positive weights the monomial filtration quotients at weight \(h\) are direct sums of the conormal products \(\mathcal O_S(-\sum\alpha_i\Sigma_i)\) for \(u\cdot\alpha=h\), by the regular parameter calculation. Below fixed cutoff the filtration is finite with locally free pieces. Membership at the generic point therefore persists locally on the chosen stratum component. Giving weight zero to some marks gives exactly the test on the larger stratum through it: in a completion collect coefficients in the zero-weight variables, and apply the same membership test for the positive marks. In particular \(v(P_1)\ge w(P_1)\). At the actual positive weights choose a bounded minimizing \(\alpha\) as above. Its nonzero coefficient on \(S\) is a section of \(\mathcal O_S(a_1H-\sum\alpha_i\Sigma_i)\), of divisor degree \(O(a_1)\) by bounded intersections. Its order at the centre is \(O(a_1)\) by the multiplicity argument of \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1}, or zero if the stratum is a point.

On a smooth absolute spread in adapted étale coordinates \(x,z'\), substitute \(x\mapsto x(1+T)\), \(z'\mapsto z'+U\). Some coefficient of total degree \(O(a_1)\) has value exactly \(w(P_1)\). Take the \(T^\alpha\) coefficient: modulo weight strictly above the minimum, this selects just the chosen term, since no other equal-weight exponent dominates \(\alpha\), and multiplicative increments leave coefficients modulo the stratum unchanged. A Hasse coefficient in the \(U\)-variables of degree \(O(a_1)\) makes the selected coefficient a unit at the centre by the absolute smooth Taylor test. With no marks this is the ordinary multiplicity calculation.

On a smooth absolute model displaying \(v\), use multiplicative increments in its uniformizer and additive increments in the other coordinates. The resulting forward substitution into \(T,U\) has integral coefficients at \(v\), since each \(x_i\) is a unit times a uniformizer power. Its linear determinant has order \((A_W(v)-1)+1-\sum u_i=R\) by the Jacobian formula. The inverse formal substitution costs at most \((2h-1)R\) in degree \(h\ge1\) by the adjugate for degree one and recursion, since nonlinear products have at least two factors before the extra linear inverse. On the model displaying \(v\), the expansion of \(P_1\) retains the uniformizer factor of order \(v(P_1)\) in every coefficient. Thus the selected coefficient on the original chart, of total degree \(h>0\), has value \(w(P_1)\ge v(P_1)-(2h-1)R\) by inverse substitution. Degree zero gives equality of orders. This gives the second estimate in \hyperref[formula:7.1]{(7.1)}. For any integral prime of degree \(a_1\) choose a hypersurface of degree at most \(a_1\) containing it without containing \(W\) by the projection argument. Residual differences are nonnegative and additive. Increments of minima are nonnegative and additive on comparable weights, and incomparable weights can be compared via their componentwise maximum and minimum. This proves \hyperref[formula:7.1]{(7.1)} for primes and then for all effective real divisors by addition.
\end{proof}

\subsubsection{The uniform comparison}\label{BG-chap-grade-the-uniform-comparison}

\begin{lemma}[Uniform comparison of horizontal discrepancies]\label{res:i4-comparison}
For the bare \(e\)-lc \(Y\) with \(b,n\) bounded and the signed marking of \hyperref[BG-chap-grade-signed-marking-and-logarithmic-order]{§I.4.7.1}, there are \(\eta,C_2>0\) uniform along the sequence such that \(A_Y(v)\ge\eta A_W(v)\) and \(v_Y(D)\le C_2a'A_W(v)\) for every horizontal divisorial \(v\) and \(0\le D\sim_{\mathbb Q}a'L\). This includes \(K=k\) at bounded full scale.
\end{lemma}
\begin{proof}
For two horizontal divisorial orders, also allowing multiples or zero, take the same rational representative \(J'\ge0\) of \(L\) avoiding both centres on \(Y\), possible by individual ampleness. Then \[A_Y(v)=A_{W,\Delta_W}(v)+v(\widehat{\Delta_Y})-v(\widehat{J'}).\tag{7.2}\label{formula:7.2}\] Indeed \(\Delta_Y-J'\) is rationally principal and \(v_Y(J')=0\). Thus on the rational monomial weights \(A_Y\) is uniformly Lipschitz by \hyperref[formula:C7]{(C7)}, \hyperref[formula:7.1]{(7.1)}, and linearity of the signed SNC term with bounded coefficients from \hyperref[res:i4-signed-trace]{Lemma~\ref*{res:i4-signed-trace}}. Use the same \(J'\) just for the two weights being compared. Every nonzero integral weight has discrepancy \(\ge e\), since a primitive integral monomial order is divisorial, as seen by successive coordinate blowups subtracting the minimal weight.

Normalize a rational direction to maximum coordinate one. For \(s\) coordinates choose a fixed integer \(Q_0>2M/e+1\) with \(M\) the Lipschitz constant. Comparing fractional parts of the first \(Q_0^s+1\) multiples starting at zero gives \(1\le i\le Q_0^s\) whose multiple lies within \(1/Q_0\) of a nonnegative integral vector, nonzero since one coordinate of the direction is one. Hence \(A_Y(w)\ge\eta_0\sum u_i\) with \(\eta_0=e/(2d Q_0^d)\). Apply \hyperref[formula:7.2]{(7.2)} at \(v,w\). The signed term increases by \(R\), the \(\widehat{\Delta_Y}\) increment is nonnegative, and the negative increment costs at most \(C_1R\). Independently \(A_Y(v)\ge A_{Y,\Delta_Y}(v)=A_{W,\Delta_W}(v)\ge R\). Taking the first lower bound with proportion \(\sigma=1/(2+2C_1)\) and the independent one with proportion \(1-\sigma\) gives the first inequality below with \(\eta=\min(\sigma\eta_0,1/2)\). \[A_Y(v)\ge\eta A_W(v),\qquad
 v_Y(D)\le C_2 a' A_W(v)\qquad(0\le D\sim_{\mathbb Q}a'L) .\tag{7.3}\label{formula:7.3}\] The second bound follows by taking \(D-a'J'\) rationally principal and using \hyperref[formula:C7]{(C7)} and \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1}. These estimates are uniform along the sequence for all horizontal divisorial orders. They also hold in the bounded full scale case \(j=0\), where every order is horizontal. The logarithmic proof uses no lower denominator bound for positive fractional discrepancies beyond the gap \(e\).
\end{proof}

\subsubsection{Projection to the scalar base}\label{BG-chap-grade-projection-to-the-scalar-base}

\begin{proposition}[Bounded anticanonical volume]\label{res:i4-volume}
For the bare \(Y\) of \hyperref[res:i4-grade]{Proposition~\ref*{res:i4-grade}}, \(V=(-K_Y)^d\) is bounded in terms of \(d,e\) over all \(p>P_0\).
\end{proposition}
\begin{proof}
Under the divergence assumption of \hyperref[BG-chap-grade-volume-by-comparison-and-projection]{§I.4.7}, use the scalar system of \hyperref[res:i4-scalar]{Proposition~\ref*{res:i4-scalar}} and the constants of \hyperref[res:i4-comparison]{Lemma~\ref*{res:i4-comparison}}. On a small rational factorialization \(Y'\to Y\) the canonical class pulls back crepantly and scalar systems are unchanged. For \(l>2j C_2 a/\eta\), \hyperref[formula:7.3]{(7.3)} bounds a scalar column order by \(C_2 a A_{Y'}(v)/\eta\) at horizontal orders, so \hyperref[BG-chap-grade-the-graph-estimate]{§I.4.5.1} excludes all horizontal exceptional primes of the normalized graph. Thus the map is almost holomorphic. Indeed over a rationally factorial target a relatively ample graph divisor minus the pullback of its pushforward is exceptional, relatively ample and nonpositive by negativity. Its support contains every contracted curve. Connectedness puts each positive-dimensional fibre entirely in that support, since each closed point of it lies on a contracted curve. Elsewhere the projection is an isomorphism by normality. Thus deleting the images of the exceptional primes on the scalar base leaves a graph isomorphic to an open of \(Y'\).

Resolve the scalar image and then the graph closure of its Hilbert map of fibre closures in \(Y'\), obtaining a smooth projective \(Z\) with \(k(Z)=K\) and nef big pulled hyperplane \(M\). The flat universal family equals the schematic graph closure since flatness injects affine rings into their generic localizations. Its Hilbert polynomial gives fibre dimension \(d-j\), an upper bound after finite normalization. Write \(\pi:G\to Y'\), \(g:G\to Z\) for the normalized graph, still almost holomorphic. For very ample \(H'\) on \(Y'\) put
\[
 \beta(B)=(\pi^*H')^{d-1}g^*B .
\]
It vanishes on principal divisors and is nonnegative on effective divisors. Each pullback component over a prime dominates it by the fibre bound. Positive degree therefore gives a nonexceptional prime dominating it by projection formula. Also \(\beta(M)>0\) since a general hyperplane meets the good open in a divisor covered by a nonexceptional prime.

Take a scalar column divisor \(D_0'\) on \(Y'\) and its corresponding \(M_0\) on \(Z\). Write \(B'=\pi_*g^*M_0,\ F'=D_0'-B'\ge0\) by column comparison. Both are rational Cartier on \(Y'\). At horizontal valuations \(F'\) has the same order as \(D_0'\) by the graph isomorphism over the open. Choose one rational \(\tau>0\) with \(\tau a<1,\ \tau C_2a<\eta\) for the whole sequence. Then the rational pair \((Y',\tau F')\) is klt over the arithmetic generic fibre by \hyperref[formula:7.3]{(7.3)}. For \(N=-\tau M\), \[
 g^*N-\pi^*(K_{Y'}+\tau F')
    \sim_{\mathbb Q}(1-\tau a)\pi^*(-K_{Y'})
                         +\tau(\pi^*B'-g^*M_0).
\] The correction is effective since its negative is exceptional and relatively nef over \(Y'\), and it misses the arithmetic generic fibre. A sufficiently divisible multiple is therefore generated along that fibre, by the semiample first term and the unit there from the correction.

Apply \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=20}{LB, Set-ups 4.1(2), 4.2--4.3 and Proposition 4.4}. Here \(P=c=0\) in its notation, the ambient projective pair is effective, and its horizontal resolution coefficients are at most one by the preceding test. The relative algebraic closure, almost holomorphicity, degree lift condition and generation along the arithmetic generic fibre have all been checked. Set-up 3.1 and Construction--Proposition 3.2(1), pp.~6--7, give finite purely inseparable maps \(Z\xrightarrow{\alpha_i}Z_i\xrightarrow{\rho_i} Z^{(q)}\), \(q=p^i\), with composite relative Frobenius. For \(\kappa_i=\beta(\alpha_i^*K_{Z_i})\) they give, by Proposition 4.4, \[
                        \limsup_i\kappa_i/q\le-\tau\beta(M).
\] No sign assumption (T) is used.

For each sufficiently large \(i\) choose separately a general integral complete-intersection curve of \(d-1\) very ample \(H'\)-members on \(Y'\). It avoids the image of \(g^{-1}(\alpha_i^{-1}\operatorname{Sing} Z_i)\) by normality, finiteness and the fibre dimension bound giving dimension at most \(d-2\). It also avoids the nonisomorphism locus of \(\pi\) on \(Y'\) and meets the jet open. Its image \(C_i\) on \(Z_i\) lies in the smooth locus. With total degree \(d_i\) onto that image, \[
 d_i\,\rho_i^*M^{(q)}\cdot C_i=q\beta(M)>0,\qquad
 d_i K_{Z_i}\cdot C_i=\kappa_i<0 .
\] The positive intersection first proves nonconstancy. The canonical pullback computed in codimension one agrees with the Cartier pullback along this chosen curve. \href{https://arxiv.org/pdf/2509.08065v2\#page=1}{Jovinelly--Lehmann--Riedl, Theorem 1.1}, applied with \(\rho_i^*M^{(q)}\) through a point over the jet open gives a rational curve whose finite image on \(Z^{(q)}\) has \(M^{(q)}\)-degree at most \((j+1)q\beta(M)/(-\kappa_i)\). Its degree is at least \(l\) by jet isolation at that point, using a hyperplane vanishing to order at least \(l\) without containing the curve. The twist preserves the test and all projection degrees count inseparable multiplicities. Let \(i\) tend to infinity for this fixed input, obtaining \(l\le(j+1)/\tau\). This contradicts \(l\to\infty\) on the sequence. Thus \(V\) is bounded. No uniform lower bound for \(\beta(M)\) or exchange of the two limits has been used.
\end{proof}

\subsection{A zero-cycle replacement for lifting rational chains}\label{BG-chap-grade-a-zero-cycle-replacement-for-lifting-rational-chains}

\textbf{Positive characteristic.} Use \hyperref[BG-chap-grade-target-and-reduction-to-the-bare-ample-model]{§I.4.1}, LB and the pointed bound of \hyperref[BG-chap-grade-projection-to-the-scalar-base]{§I.4.7.3} over an uncountable algebraically closed field. Call a nonempty proper scheme degree-trivial if \(\deg:\mathrm{CH}_0\otimes\mathbb Q\to\mathbb Q\) is an isomorphism. Nilpotents are immaterial. For a projective Fano type contraction \(T^m\to Z,\ m\le d\), we prove this for every closed fibre and, when \(T\) is rationally factorial, for its inverse image on every projective resolution.

\begin{lemma}[Zero-cycles under a proper surjection]\label{res:i4-multisection}
A proper surjection with degree-trivial closed fibres induces an isomorphism on \(\mathrm{CH}_0\otimes\mathbb Q\) over any proper reduced closed subscheme downstairs, including the whole reduced target when proper.
\end{lemma}
\begin{proof}
Closed points lift uniquely modulo fibre relations. To lift a principal relation on a curve, close a generic closed point upstairs to obtain a multisection of degree \(a>0\). On normalizations the pulled function's divisor pushes to \(a\) times the original by the finite degree formula including inseparability. Divide by \(a\). Also any surjective image of a degree-trivial proper scheme is degree-trivial.
\end{proof}

\subsubsection{The absolute singular model}\label{BG-chap-grade-the-absolute-singular-model}

\begin{lemma}[Closed relations for rational chains]\label{res:i4-chains}
On a projective integral \(T\) of dimension \(m\), form closed symmetric relations \(R_i\subset T\times T\) by closing endpoint pairs of maps from \(\mathbb P^1\) of degree \(\le i\) in a fixed embedding, then composing at most \(i\) links. Composition is closed by properness, \(R_i\circ R_j\subset R_{i+j}\), and constants give the diagonal. Their union is rational-chain equivalence. If \(s\) is the maximum generic first-projection fibre dimension, a component realizing it and dominating the first factor also dominates the second.
\end{lemma}
\begin{proof}
Indeed bounded-degree maps have finite type parameters. Approach a limiting pair by a curve from the constructible image and lift its generic map after finite extension. Resolve the map from the smooth complete base curve times \(\mathbb P^1\) by point blowups. After removing fixed parts each base point blowup decreases the moving self-intersection by a positive integer, and it stays nonnegative by intersecting two general members. The marked sections thus specialize on a connected union of rational curves.

Let \(s\) be the maximum generic first-projection fibre dimension of the \(R_i\). Take an irreducible component of \(R_j\) dominating the first factor and attaining \(s\). It dominates the second, since otherwise its general second fibre would have dimension \(>s\) and lie in \(R_{2j}(x)\) for general first coordinate \(x\). If \(s=m\) then \(R_j=T\times T\).
\end{proof}

\begin{lemma}[A complete family of chain-connected supports]\label{res:i4-incidence}
For \(s<m\) in \hyperref[res:i4-chains]{Lemma~\ref*{res:i4-chains}}, let \(R_j\) attain \(s\). There is a projective parameter space \(B\) with irreducible incidence \(I\subset B\times T\) dominating \(T\). The supports \(I_b\) are pure of dimension \(s\) and irreducible for general \(b\). Every pair on a member lies in \(R_{2j}\), and only finitely many parameters have support in a given closed set of dimension at most \(s\).
\end{lemma}
\begin{proof}
For \(s<m\) spread a reduced geometric generic \(s\)-component of the first-projection fibre of the dominant component of \hyperref[res:i4-chains]{Lemma~\ref*{res:i4-chains}} after finite field extension. These integral members cover a dense open of \(T\) since this component dominates the original correspondence, which dominates the second factor, with every pair on a member in \(R_{2j}\). Parametrize supports by the equation, up to scalar, of the hypersurface of \((s+1)\)-tuples of hyperplanes meeting the member simultaneously. Point incidence is a product of projective bundles of dimension one less than the tuple space, generically finite over its image by taking \(s\) proper cuts then a hyperplane through one remaining point. The irreducible multihomogeneous equation determines the member, since a general tuple through any exterior point misses it by incidence. Spread the generic equation after finite extension, retaining the incidence identity and geometric irreducibility by constructibility and closedness of reducibility in fixed multidegree.

Let \(B\) be the projective closure of the parameter image and \(I\subset B\times T\) the reduced closure of point incidence. Both are irreducible. Over each \(b\in B\) the tuples meeting \(I_b\) are precisely the zeros of its equation. Indeed tuple incidence over \(I\) is a product of projective bundles with proper image, the closure of the generic image. The equation has no vertical component by constant hypersurface dimension and purity of total codimension one. Hence general fibres recover the original members on supports. Every component of \(I_b\) has dimension \(\ge s\) by fibre dimension and \(\le s\) since the specialized equation is nonzero. Thus only finitely many parameters have supports in any fixed closed set of dimension \(\le s\). Its finitely many \(s\)-components give the possible irreducible factors, with bounded multiplicities.

Every pair on \(I_b\) remains in \(R_M\), \(M=2j\). Specialize along a curve from good parameters, taking the flat closure of the generic member over the DVR. The same proper incidence argument identifies its special support with \(I_b\). Its fibre square is flat, so the closed relation persists.
\end{proof}

\begin{lemma}[Very general fibres saturated by rational curves]\label{res:i4-saturation}
For normal \(T\) over the uncountable algebraically closed field above, the parameter of \hyperref[res:i4-incidence]{Lemma~\ref*{res:i4-incidence}} is unique at the geometric generic point. For some \(p\)-power \(q\) it gives a map to \(B^{(q)}\) on the finite locus of \(I\to T\). A very general fibre has support a complete member, containing every rational curve meeting it.
\end{lemma}
\begin{proof}
Put \(M=2j\). For general \(b\) choose \(x\in I_b\) with \(\dim R_{2M}(x)\le s\), possible by dominance and constructibility. All supports meeting \(I_b\) lie in this relation fibre, hence have finitely many parameters. In particular \(I\to T\) is finite near every point of a general member by properness. On the good parameter open distinct supports meet in proper closed subsets by irreducibility and equal dimension, so triples \((b,b',x)\) with \(b\ne b'\) and \(x\in I_b\cap I_{b'}\) have dimension \(\le\dim B+s-1\). Excluded parameters also give a smaller-dimensional locus. Thus the geometric generic point of \(T\) has a unique parameter.

For normal \(T\), on the finite locus the parameter descends to a map to \(B^{(q)}\) for one \(p\)-power \(q\). Indeed \(I\to T\) is generically purely inseparable, and integral \(q\)-th powers in \(k(T)\) lie in its normal rings. The very general fibre has support the complete member \(I_b\). Every rational curve meeting it lies in it. For degree \(i\) all members through points of that curve in the domain lie in \(R_{2M+i}(x)\) where for each \(i\) we choose \(x\in I_b\) with \(\dim R_{2M+i}(x)\le s\). The dimension bound holds on a dense open of \(T\) meeting general members. Only finitely many parameters occur, so the curve has constant parameter on the open. Uncountability allows the dense parameter opens for all \(i\).
\end{proof}

\begin{lemma}[The first step meeting a very general fibre]\label{res:i4-first-step}
Suppose \(T\) is rationally factorial of Fano type with \(m\le d\) and the parameter space of \hyperref[res:i4-saturation]{Lemma~\ref*{res:i4-saturation}} has positive dimension. Take \(D\) the effective closure of the pullback of a general very ample parameter member on the morphism open. At the first contracted locus of a \((-D)\)-program meeting a very general parameter fibre, the fibre remains saturated by rational curves and the transform of \(D\) has degree zero on its curves.
\end{lemma}
\begin{proof}
Run the \((-D)\)-program to a fibre contraction, since \(-D\) has negative degree on an ample complete intersection. Fix the steps before choosing a very general parameter fibre. At the first contracted locus meeting it, previous maps are isomorphisms near it, so the saturation by rational curves persists by strict transform. The transform of \(D\) has degree zero on curves in that fibre.
\end{proof}

\phantomsection\label{BG-contracted-curves}
\begin{lemma}[Curves on the contracted locus]\label{res:i4-contracted}
Let \(h:X\to Y\) be the contraction in \hyperref[res:i4-first-step]{Lemma~\ref*{res:i4-first-step}}, \(A=-r(K_X+B)\) very ample Cartier for a rational log Fano witness and integer \(r>0\). Let \(W\) be a positive-dimensional reduced component of a closed fibre, \(s=\dim W\). For every prescribed dense open of \(W\) there is a rational curve on \(W\) meeting it with \(A\)-degree \(<r(s+1)+1\). Contracted rational curves cover a dense open of each component of the contracted locus.
\end{lemma}
\begin{proof}
For \(\dim Y>0\) take the system of pullbacks of hyperplanes through the point, class \(P\), generating the fibre ideal. On a log resolution with ideal divisor \(F\) take the threshold \(c\) at \(\eta_W\). A minimizer \(E\) maps onto \(W\) by maximality of the component. In \(\mu^*(K_X+B)+cF=K_{\widetilde X}+E+\Gamma\), SNC gives coefficients \(\le1\) on \(\Gamma|_E\) over \(\eta_W\), as required for LB, Set-up 4.1(1). Over a point use 4.1(2) with \(W=X,\ P=c=0\).

For the normalization \(j:S=W^\nu\to X\) take a smooth projective resolution \(\pi:Z\to S\) and use \(S\dashrightarrow Z\). Its graph is \(Z\), its generic fibre a point. Put \(H=\pi^*j^*A,\ \beta=H^{s-1},\ N=-H/r\). Each positive-degree prime comes from \(S\) by projection, and \(N-\pi^*j^*(K_X+B+cP)\sim_{\mathbb Q}0\) as \(P|_W\) is trivial. Thus LB, 3.2 and 4.4 give the \hyperref[BG-chap-grade-projection-to-the-scalar-base]{§I.4.7.3} tower with \(\kappa_i=H^{s-1}\alpha_i^*K_{Z_i}\) and \(\limsup_i\kappa_i/q\le-H^s/r<0\).

On \(S\) take an integral curve cut by \(s-1\) general members of a very ample \(a j^*A\), using \(S\) itself if \(s=1\). It meets any prescribed dense open and avoids the nonisomorphism locus on \(S\) and \(\pi(\alpha_i^{-1}\operatorname{Sing} Z_i)\), of codimension at least two by normality and finiteness. On its image in the smooth locus of \(Z_i\) the canonical and \(\rho_i^*H^{(q)}\) degrees are \(\kappa_i,q H^s\) times \(a^{s-1}/e\), with \(e\) the full degree onto the image. Apply the pointed bound of \hyperref[BG-chap-grade-projection-to-the-scalar-base]{§I.4.7.3} over the prescribed open where \(\pi^{(q)}\) is an isomorphism. Finiteness of \(\rho_i\) and normalization gives nonconstant image in \(W^{(q)}\). Untwisting and Lüroth give a rational curve on \(W\) of \(A\)-degree \(\le(s+1)qH^s/(-\kappa_i)<r(s+1)+1\) for large \(i\).

By connectedness and normality each closed point of the contracted locus lies on such a fibre component. Hence contracted rational curves are dense in each locus component by testing opens avoiding the others. They cover a dense open there by constructibility of evaluation for maps from \(\mathbb P^1\) of bounded positive degree with constant composite to \(Y\).
\end{proof}

\begin{proposition}[Rational chains on the absolute singular model]\label{res:i4-absolute}
Over the uncountable algebraically closed field of \hyperref[BG-chap-grade-a-zero-cycle-replacement-for-lifting-rational-chains]{§I.4.8}, a projective rationally factorial variety \(T\) of Fano type of dimension \(m\le d\) is rationally chain connected and degree-trivial.
\end{proposition}
\begin{proof}
If \(s<m\) in \hyperref[res:i4-chains]{Lemma~\ref*{res:i4-chains}}, the family of \hyperref[res:i4-incidence]{Lemma~\ref*{res:i4-incidence}} has positive-dimensional parameter space since it dominates \(T\). Apply \hyperref[res:i4-first-step]{Lemma~\ref*{res:i4-first-step}} and \hyperref[res:i4-contracted]{Lemma~\ref*{res:i4-contracted}}. A component meeting the very general parameter fibre dominates that parameter space on the relevant open. Its covered open still dominates, so its image contains an open and we can choose a covered point on that fibre. Saturation forces the resulting rational curve into the parameter fibre, contradicting strict positivity of the transform of \(D\) on the step ray. Thus a positive-dimensional parameter space is impossible. It follows that \(s=m\) and \(R_j=T\times T\) for some \(j\) by \hyperref[res:i4-chains]{Lemma~\ref*{res:i4-chains}}, so \(T\) is chain connected and in particular degree-trivial. This absolute argument concerns the normal singular model. It makes no assertion about lifting its rational curves through a resolution.
\end{proof}

\subsubsection{Relative induction and resolutions}\label{BG-chap-grade-relative-induction-and-resolutions}

\begin{proposition}[Zero-cycles on fibres and their inverse images]\label{res:i4-cycles}
Over the uncountable algebraically closed field of \hyperref[BG-chap-grade-a-zero-cycle-replacement-for-lifting-rational-chains]{§I.4.8}, every closed fibre of a projective Fano type contraction \(T^m\to Z\), \(m\le d\), is degree-trivial. If \(T\) is rationally factorial, the inverse image of the fibre on every projective resolution is degree-trivial as well.
\end{proposition}
\begin{proof}
Induct on \(m\), beginning with points and curves. In dimension one a nontrivial absolute Fano type curve is \(\mathbb P^1\), and a contraction of normal curves is an isomorphism. First suppose the statement for positive-dimensional bases and the absolute statement have been proved below \(m\). We prove the following birational lifting assertion in dimension \(m\). For a projective birational morphism from a smooth variety \(W\) to a rationally factorial klt variety \(V\), the inverse image of any degree-trivial closed subset, possibly all of \(V\), is degree-trivial. Take a further marked resolution if necessary, and project down at the end.

Write \(K_W+\sum E_i=\pi^*K_V+\sum a_i E_i\) for its reduced exceptional divisor, with \(a_i>0\). The bare target is klt here by rational factoriality and decrease from a klt boundary. Choose \(0<\delta<1\) rational with \(0<1-\delta a_i<1\) for all \(i\). A terminating klt program over \(V\) for \[
 K_W+\sum(1-\delta a_i)E_i
    =\pi^*K_V+(1-\delta)\sum a_i E_i
\] has the same step signs as the reduced adjoint on every model by pushforward. Use scaling for a big adjoint over a birational base by \hyperref[BG-chap-geography-a-terminating-choice-of-steps]{§I.2.25}. On the normalized step graph the old minus new pullback of the reduced adjoint is effective by negativity. Its negative is ample over the wall by the two step signs and finiteness to the fibre product. Thus its support contains all contracted curves and hence each positive-dimensional graph fibre by connectedness. This gives strict discrepancy improvement over the changed locus, leaving each zero place on its old generic SNC open and preserving dlt. At the nef end the exceptional excess vanishes by negativity. The remaining small map is an isomorphism by descent of a relatively ample divisor to the rationally factorial target.

At each step some reduced exceptional component \(S\) is negative on the ray since \(a_i>0\). Thus \(S\) contains every contracted curve and every nontrivial fibre. Lower the other components slightly to obtain a plt pair with relatively anti-ample adjoint. By (FI) of \hyperref[BG-chap-depth-exact-plt-restriction-including-nonclosed-centres]{§I.1.13}, \(S\) is normal with klt relatively anti-ample adjunction. Over its Stein base this is a lower-dimensional contraction of Fano type. The nontrivial ambient fibres are its fibres on supports by connectedness and finiteness of the Stein base over the image. They are degree-trivial by induction. Going backwards across a flip over \(Z_1\to V\), push the degree-trivial inverse set of \(A\subset V\) on the positive side onto the full support of \(Z_1\times_V A\) by surjectivity. Pull back on the negative side by the multisection argument of \hyperref[res:i4-multisection]{Lemma~\ref*{res:i4-multisection}}, which also handles each divisorial contraction. This proves birational lifting.

For a Fano type contraction \(V^m\to Z\) with \(\dim Z>0\) pass to a small rational factorialization, of Fano type by \hyperref[BG-chap-grade-target-and-reduction-to-the-bare-ample-model]{§I.4.1} with surjective fibre maps. Near a closed point \(z\) on an affine open apply the \hyperref[BG-chap-vanishing-a-point-floor-and-ordered-transport]{§I.3.3} point-floor construction to a relative klt log Fano witness. It permits strict components of the fibre ideal divisor, giving a retained or extracted \(E\) with relative plt log Fano witness. As there, a base function vanishing at \(z\) excludes a Mori endpoint in the \(-E\)-program. The floor and witness survive by \hyperref[BG-chap-complements-a-lift-before-c]{§I.3.12}. At nefness connectedness gives reduced fibre \(E\), since any outside component meeting it carries a curve of positive \(E\)-degree. By (FI) and adjunction \(E\) is normal of Fano type, hence degree-trivial by induction. Lift to a common resolution by the birational assertion for the rationally factorial klt endpoint and push onto the original fibre. Absolutely use \hyperref[res:i4-absolute]{Proposition~\ref*{res:i4-absolute}} of \hyperref[BG-chap-grade-the-absolute-singular-model]{§I.4.8.1} after small modification and the same birational assertion for resolutions.
\end{proof}

\subsubsection{A determinant identity that survives specialization}\label{BG-chap-grade-a-determinant-identity-that-survives-specialization}

\begin{lemma}[Divisor classes after specialization]\label{res:i4-determinant}
Choose a geometric generic point over an algebraically closed \(\Omega\) of uncountable transcendence degree over the finitely generated definition field. Let \(T_0\) be a projective rationally factorial Fano type model over \(\Omega\). After spreading the resolution and cycle relation below and shrinking, \hyperref[formula:C8]{(C8)} holds with a fixed multiple and a fixed list for all integral Weil divisors on the surviving normal geometric fibres \(T_s\). A common multiple makes every such divisor Cartier.
\end{lemma}
\begin{proof}
Take a smooth projective resolution \(U\to T_0\) over \(\Omega\). Matching transcendence bases identifies \(\overline{\Omega(U)}\simeq\Omega\) over a common finitely generated field of definition. Thus \hyperref[res:i4-cycles]{Proposition~\ref*{res:i4-cycles}} in \hyperref[BG-chap-grade-relative-induction-and-resolutions]{§I.4.8.2} gives degree-triviality over this closure without assuming invariance of rational factoriality. In characteristic zero use the result cited in \hyperref[BG-chap-grade-display-and-the-rigid-negative-support]{§I.4.9.2}.

For \(o\in U(\Omega)\) write \(c([\eta_U]-[o])\), \(c>0\), over that closure as a sum of pushed principal curve divisors. Normalize the curves, obtaining smooth projective integral models with finite flat maps to \(\mathbb P^1\) for nonconstant functions. Mark every point over zero and infinity with its multiplicity and descend the diagram to a finite extension of \(\Omega(U)\). Normalize and shrink an open \(O\subset U\) to obtain \(h:O'\to O\) finite locally free of degree \(a>0\). Spread over \(O'\) the curve families with maps to \(U\), finite flat maps to the line and endpoint Cartier fibres as sums of sections with multiplicities, preserving the cancelling maps, \(h\) and constant \(o\). Spread this diagram over the parameter stratum and shrink to keep all boundary primes of \(O\) geometrically integral with fixed image dimensions and the remaining complement of codimension at least two.

For any line bundle \(L\) on a surviving smooth geometric fibre \(U_s\), pull back to the curves and norm to \(O'_s\times\mathbb P^1\) by determinant of finite flat pushforward divided by that of the structure sheaf. These norms commute with arbitrary base change. Indeed locally where a line is free over the finite algebra the transition is the determinant of multiplication by a unit \cite[Tags \href{https://stacks.math.columbia.edu/tag/0BD2}{0BD2} and \href{https://stacks.math.columbia.edu/tag/0BCY}{0BCY}]{Stacks}. Their endpoint restrictions agree even for nonreduced \(O'_s\), since twisting by the negative locally constant fibre degree gives a pullback by cohomology and base change and fibrewise evaluation. Filtering each Cartier sum by successive sections cancels conormal factors in the determinants, giving the tensor product of section pullbacks with full multiplicities. Multiply endpoint identities and cancel common maps to get
\[
 (h_s^*(L|_{O_s}))^{\otimes c}\simeq\mathcal O_{O'_s}.
\]
Norm along \(h_s\) thus trivializes \(L^{\otimes ca}\) on \(O_s\). Apply this to the strict transform of any integral Weil divisor \(D\) on normal \(T_s\) and push down. For the divisorial pushforwards \(L_i\) of boundary primes of \(O\),
\[
 caD\sim\sum_i z_i L_{i,s},\qquad z_i\in\mathbb Z .\tag{C8}\label{formula:C8}
\]
The finitely many generic Cartier multiples spread via local rational equations and codimension-one fibre identities. If \(r\) clears the \(L_i\), \hyperref[formula:C8]{(C8)} makes \(rcaD\) Cartier for every \(D\), including prime divisors that occur only on that fibre. This proves rational factoriality on surviving selected fibres without inverting any multisection degree.
\end{proof}

\subsection{Display and recovery of the original weak prime orders}\label{BG-chap-grade-display-and-recovery-of-the-original-weak-prime-orders}

\begin{lemma}[Uniform discrepancy cost of the fixed divisor]\label{res:i4-fixed-transfer}
In the setting of \hyperref[res:i4-signed-trace]{Lemma~\ref*{res:i4-signed-trace}}, use the full-scale case \(K=k,\ r=d\) with \(b,V,n\) bounded. By §§\hyperref[BG-chap-grade-bounded-regular-models-and-fractional-discrepancies]{I.4.4}--\hyperref[BG-chap-grade-graph-orders-and-the-first-bounded-grade]{I.4.5} and \hyperref[BG-chap-grade-volume-by-comparison-and-projection]{§I.4.7} the smooth bounded projective model \(W\) carries an SNC marking \(\Sigma\) containing the supports of \(B_W=-K_W-P_W\) and \(\Delta_W=\operatorname{div}_W f_n/n-K_W\). The coefficients of \(B_W=\Delta_W-\widehat{\Delta_Y}\) are bounded by the degree estimates, although their denominators need not be. Fix an integer \(c\) with \(B_W+c\Sigma\ge0\), and put \(D=-K_W+c\Sigma\). On a common smooth resolution with maps \(u\) to \(W\), \(v\) to \(Y\), write \[
                       T=u^*D-v^*L.
\] For every divisorial order \(\nu\), \(0\le T_\nu\le C A_W(\nu)\).
\end{lemma}
\begin{proof}
Indeed \(D-P_W=B_W+c\Sigma\) is effective with bounded coefficients, and the remaining difference is the order of a trace of an effective representative of \(L\) avoiding the centre on \(Y\), by \hyperref[BG-chap-grade-transfer-without-a-uniform-index]{§I.4.5.2}.
\end{proof}

\subsubsection{A bounded klt completion by an ideal on the smooth model}\label{BG-chap-grade-a-bounded-klt-completion-by-an-ideal-on-the-smooth-model}

\begin{proposition}[A klt completion of bounded principal index]\label{res:i4-klt}
In the full-scale case above with \(b,V,n\) bounded, \(Y\) admits an effective rational klt completion \(\Omega_Y\) of bounded principal index with bounded signed crepant trace on \(W\).
\end{proposition}
\begin{proof}
For \(D,T\) of \hyperref[res:i4-fixed-transfer]{Lemma~\ref*{res:i4-fixed-transfer}}, let \(r_Y\) be an individual generated Cartier multiple index of \(L\). For fixed integer \(t>0,\ q=p^h\), choose \(m\) the least multiple of \(r_Y\) at least \(qt\). Transfer the grade-\(m\) system to \(mD\) by its functions. Its base ideal \(\mathfrak b\) has order \(mT_\nu\) at every valuation by generation on \(Y\). Define \(\mathcal I\omega_W=\operatorname{Tr}^h(F_*^h(\mathfrak b\omega_W))\). Then \[
      mT_\nu/q-(1-1/q)A_W(\nu)\ \le\ \nu(\mathcal I)\ \le\ mT_\nu/q .
\] For the upper bound complementary monomials before Cartier extract all Frobenius coefficient projections, giving \(\mathfrak b\subset\mathcal I^{[q]}\). For the lower bound the shift from a local top frame to a regular frame at the valuation is \(A_W(\nu)-1\). In a regular frame the output order is at least the floor of the input order divided by \(q\). Subtract the same shift on returning. This proves both inequalities even for wild \(r_Y\).

For \(q\) sufficiently large on the individual model, \(\mathcal I(K_W+tD+(d+1)H)\) is generated. It is a quotient of copies of \[
                F_*^h\big(\omega_W((qt-m)D+(d+1)qH)\big)
\] by the given generators of \(\mathfrak b(mD)\) and the projection formula. These sources are zero-regular by Serre vanishing, testing \((d+1-i)qH\) for \(1\le i\le d\) with the finite list of residual twists. No uniform Serre threshold is needed.

For a grade-\(b\) column put \(R_f=\operatorname{div}_W f+bD-H_f\). This is independent of the column since the ratios agree. At any one valuation choose a hyperplane missing the centre on \(W\) to see \(u^*R_f\ge bT\). In particular \(R_f\ge0\) and its degree is bounded by its class. Choose a uniform integer \(l_0\) with a member \(J_0\ge0\) in \(l_0 H_0-(K_W+(d+1)H)-2\Sigma\). Such a section exists by bigness on each generic bounded diagram, followed by spreading and noetherian induction, enlarging the integer by free members. Put \[
 J'=l_0R_f+2\Sigma+J_0\sim bl_0 D-(K_W+(d+1)H),
 \qquad u^*J'\ge bl_0 T+2u^*\Sigma.
\] Its degree is bounded. For a member \(S_1\) of the generated twisted ideal take \(S_1+J'=\operatorname{div}_W s+(t+bl_0)D\).

This gives an actual grade \(m_0=t+bl_0\) section on \(Y\). At a prime \(\nu\) of \(Y\), \[
               A_W(\nu)-\nu(\Sigma)\le A_{Y,\Delta_Y}(\nu)\le1 .
\] If \(\nu(\Sigma)>0\), \(2\nu(\Sigma)\ge A_W(\nu)\) covers the full loss in the ideal estimate. Otherwise \(\nu\) is a prime of \(W\) by smoothness and \(T_\nu=0\) since it is common and off the marking. This proves effectivity by all original prime tests. The divisor on \(Y\) is rational Cartier, so its pullback is effective everywhere. For each valuation choose \(S_1\) attaining the ideal minimum by generation. At that valuation the section divisor on \(Y\) has order at most \[
               \nu(J')+(r_Y/q)T_\nu\le C_0 A_W(\nu)
\] for \(q\ge r_Y\), using \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1} and a uniform constant independent of \(t\).

Now fix \(t>C_0/\eta\) with \(\eta\) from \hyperref[formula:7.3]{(7.3)} in full scale. Resolve the base ideal of the \textbf{whole transferred} grade-\(m_0\) system together with the marking. The subspaces of \(H^0(W,m_0D)\) have bounded presentations by their Grassmannians after stratification for base change. All resulting marked resolutions are bounded by the generic-resolution and spreading argument of \hyperref[BG-chap-grade-bounded-regular-models-and-fractional-discrepancies]{§I.4.4}. A general section realizes the ideal minima simultaneously on all old zero orders. Indeed the free member after removing the fixed divisor avoids containing any stratum of coefficient-one components on this resolution. Every old zero order has centre the generic point of such a stratum by the signed SNC inequality. The actual order differs from the transferred one by the fixed \(m_0T_\nu\) for each valuation, so the same minima apply. Thus the new grade-\(m_0\) divisor divided by \(m_0\) has strictly positive discrepancy at each old zero order by \hyperref[formula:7.3]{(7.3)}.

On \(W\) its signed trace is the effective transferred member divided by \(m_0\) minus \(c\Sigma\). Resolve again together with the old complement. The resolution coefficients have finitely many possibilities by bounded marked diagrams, bounded denominators and spreading the finite divisor equalities. A fixed sufficiently small positive rational proportion of the new boundary mixed into \(\Delta_Y\) therefore gives an effective klt rational principal completion \(\Omega_Y\) with bounded denominator and bounded signed trace. Smoothness of a general member of the free system was unnecessary.
\end{proof}

\subsubsection{Display and the rigid negative support}\label{BG-chap-grade-display-and-the-rigid-negative-support}

\begin{proposition}[Display of the original prime orders]\label{res:i4-display}
For \(X\dashrightarrow Y\) of \hyperref[res:i4-bare]{Lemma~\ref*{res:i4-bare}}, a bounded smooth model \(W'\) displays every \(X\)-prime and carries a big klt boundary \(\Gamma\) with \(K_{W'}+\Gamma\sim_{\mathbb Q}N\ge0\), where \(N\) misses those orders. At the geometric generic point there is a rationally factorial Fano type model \(T_0\) contracting precisely \(\operatorname{Supp}N\). Its spread \(T_s\) still displays every prime of the selected \(X\).
\end{proposition}
\begin{proof}
On a bounded signed SNC model of the klt completion from \hyperref[res:i4-klt]{Proposition~\ref*{res:i4-klt}}, marked log weights have a uniform lower bound \(0<\zeta\le1\). At every original \(X\)-prime \(\nu\), \(A_{Y,\Omega_Y}(\nu)\le A_Y(\nu)\le1\) by \hyperref[formula:C1]{(C1)}. The stratum blowups of \hyperref[BG-chap-grade-transfer-without-a-uniform-index]{§I.4.5.2}, starting with sum of orders \(\le1/\zeta\), display all these primes on one bounded smooth \(W'\) in the actual field, without bounding a map to \(X\).

Resolve the fixed marks first. Mix into the signed relation a small fixed positive rational proportion of a general grade-\(b\) column divided by \(b\). Its signed trace on \(W'\) is \(H_f/b\) plus a bounded signed fixed divisor by the transferred system and canonical correction. The old positive part is klt by SNC. Resolving the additional bounded member on finite strata keeps the mixture of positive parts klt for a uniform small proportion. It dominates the new positive part, which contains a positive multiple of the big free hyperplane since the general member avoids all fixed components. Test bigness on \(W'\) itself, as strict transform need not preserve it. Write the new signed relation \(\Gamma-N\) with effective parts sharing no prime component. Then
\[
 (W',\Gamma)\text{ klt},\qquad \Gamma\text{ big},\qquad K_{W'}+\Gamma\sim_{\mathbb Q}N .
\]
By \hyperref[formula:C1]{(C1)} and effectivity on \(Y\) every \(X\)-prime has nonnegative signed coefficient, so \(\operatorname{Supp}N\) misses every such order.

Presentation sizes are uniformly bounded at fixed \(d,e\), since a sequence with least sizes tending to infinity would contradict the construction on a fixed-prime or growing-prime subsequence. Take reduced closures of the selected labelled diagrams in finite type spaces over the localized integer ring. Record embeddings, marks, bounded denominators, free birational systems with dense inverse opens and line identities. Test each Cartier difference and its inverse for nonzero sections on integral projective fibres. Resolve geometric generic diagrams and spread on finite strata for signed comparisons and klt. Constructibility and density suffice even for nonconstructible selections.

For every fixed sufficiently divisible \(m>0\), \(h^0(W',mN)=1\) on selected points, since functions with these poles are regular at every original prime and hence constant by normality and properness of \(X\). Upper semicontinuity and effectivity give this generically for each \(m\) separately. Thus all the equalities hold at the geometric generic point. Only the finite data of the model obtained there and its comparison below will be spread out. No intersection of infinitely many open neighbourhoods is required.

Choose the large geometric generic field as in \hyperref[res:i4-determinant]{Lemma~\ref*{res:i4-determinant}} before applying the effective model theorem for \((W',\Gamma)\) with big boundary and adjoint represented by \(N\), or the characteristic-zero input below. The exceptional graph comparison gives Iitaka dimension zero, so the semiample transform is rationally trivial and the effective transform of \(N\) vanishes. Cancelling principal markings identifies the graph difference with the pullback of \(N\). Strict improvement excludes further contracted primes. For \(N=0\) take \(W'\) itself. The rationally factorial output \(T_0\) is of Fano type by Kodaira perturbation of the big klt boundary with trivial adjoint. Bigness persists by inclusion of sections on retained primes. At each retained prime the two normal models have the same DVR, so the map and inverse are regular there. Since no prime is extracted, take isomorphic opens omitting only \(\operatorname{Supp}N\) on the source and sets of codimension at least two on either side. Spread this isomorphism, keeping those codimension bounds by shrinking. Thus every prime off \(N_s\), in particular every prime order of a selected \(X\), occurs on \(T_s\).

For characteristic-zero generic points we can take the large algebraically closed field to be \(\mathbb C\) over the finitely generated data field. Use C. Birkar, P. Cascini, C. D. Hacon and J. McKernan, \href{https://arxiv.org/pdf/math/0610203v2}{Existence of minimal models for varieties of log general type}, arXiv:math/0610203v2, 14 August 2008, Theorem 1.2 (p.~5), Corollaries 1.1.5 (p.~7), 1.3.1 (p.~9), 3.9.2 and Lemma 3.9.3 (p.~45). The first and the last two give the required good model or semiampleness of weak models for klt big boundaries, the middle two give the finite weak geography and Mori dream consequence for a rationally factorial log Fano model. The uses here are projective over a point. For \hyperref[BG-chap-grade-a-determinant-identity-that-survives-specialization]{§I.4.8.3} use Hacon--McKernan \cite[Corollary~1.11, pp.~3--4, and §2]{HM}, over \(\mathbb C\). The contraction is to a point, the witness klt log Fano, \(-K_{T_0}\) big, and \(U\to T_0\) projective birational. This gives the needed zero-cycle degree isomorphism directly.
\end{proof}

\subsection{Finite tests, polarization and the arithmetic family}\label{BG-chap-grade-finite-tests-polarization-and-the-arithmetic-family}

\subsubsection{One half-space test per facet}\label{BG-chap-grade-one-half-space-test-per-facet}

\begin{lemma}[Facet tests for big classes after specialization]\label{res:i4-facets}
Enlarge the divisor list of \hyperref[res:i4-determinant]{Lemma~\ref*{res:i4-determinant}} by a very ample class. In its coefficient space the inverse image \(\mathcal C\) of the pseudo-effective cone of \(T_0\) admits a finite cover by rational weak cones. After shrinking, one test per facet puts every vector representing a big class on a surviving geometric fibre in \(\operatorname{int}\mathcal C\).
\end{lemma}
\begin{proof}
Use \hyperref[formula:C8]{(C8)} from \hyperref[BG-chap-grade-a-determinant-identity-that-survives-specialization]{§I.4.8.3} and adjoin a very ample class to its list of \(L_i\). In the literal coefficient space \(\mathbb R^a\) let \(L(x)=\sum x_i L_i\). Let \(\mathcal C\) be the inverse image of the pseudo-effective cone on \(T_0\). It is full dimensional and rational polyhedral by Fano type geography. Keep negative coordinates, redundancies and lineality. Cover it by finitely many rational weak cones by A, specifically \hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{§I.2.26}. On each take rational generators \(w_j\), including both signs of a basis for lineality, clearing positive multiples so that on one smooth common graph \(a:M\to T_0,\ b:M\to Z\) for the cone, \[a^*L(w_j)\sim b^*P_j+E_j,\qquad
           P_j\text{ generated Cartier},\quad E_j\ge0\text{ exceptional over } Z .\tag{10.1}\label{formula:10.1}\] Here \(Z\) is the birational weak model. To obtain the cones in the literal coefficient space, take a log Fano witness with negative adjoint \(A\). Reserve a common diluted general representative of \(A/2\) and use diluted members of \(A/2\pm\delta L_i\) for small rational \(\delta>0\), keeping klt. The convex combinations give adjoints rationally equivalent to the corresponding combinations of \(\pm\delta L_i\) at rational points. Apply weak geography on the simplex of convex coefficients and project the eligible cells by the rational linear map of coefficient vectors to \(\mathbb R^a\). Their union covers the eligible part of a neighbourhood of zero. Cone out by homogeneity and clear the graph comparisons and semiample periods at the generators, retaining the principal functions. For Corollary 1.1.5 in characteristic zero take the rational affine space through the klt witness spanned by the varying additions and choose the common general ample term disjoint in components from these supports. Use Lemma 3.9.3 on the weak models.

For a facet \(F\) of \(\mathcal C\) pick one rational relative interior point \(x_F\) and a cone containing it. In divisible degrees write \(m a^*L(x_F)\sim b^*P+E\) from \hyperref[formula:10.1]{(10.1)}. If \(k_0=\dim\operatorname{im}|P|\) then \(k_0<d\), since otherwise the given class is big and interior. With \(H\) very ample on \(Z\) use the functional \[
                  \lambda_F(x)=a^* L(x)\,(b^*P)^{k_0}(b^*H)^{d-1-k_0}.
\] It is nonnegative on \(\mathcal C\) by nefness of the test factors and continuity. It vanishes at \(x_F\) by \(P^{k_0+1}\equiv0\) and exceptionality of \(E\). It is positive on big classes: \(P^{k_0}H^{d-k_0}>0\) by the generated image degree and ample fibre degree, and one can subtract a small positive multiple of \(b^*H\) from a big class while retaining bigness. Hence its zero hyperplane is exactly the supporting hyperplane of the facet, including in the presence of lineality.

Spread these finitely many graphs, identities, exceptional image dimensions, generating sections, and the indicated intersections on each coordinate vector. Constancy of the finitely many intersections follows by flatness and polarization of Hilbert polynomials. Keep \(P^{k_0}H^{d-k_0}>0\) as well. The same positivity argument on each surviving geometric fibre gives \[
                         L_s(x)\text{ big}\ \Longrightarrow\ x\in\operatorname{int}\mathcal C .
\] This is a finite collection of tests. No invariance of Picard number or specialization of all graded pieces is asserted.
\end{proof}

\subsubsection{Descent to the selected original variety}\label{BG-chap-grade-descent-to-the-selected-original-variety}

\begin{lemma}[Recovering the original complete system]\label{res:i4-graph-sections}
For \(T_s,X\) as in \hyperref[res:i4-display]{Proposition~\ref*{res:i4-display}}, take an arbitrary very ample Cartier \(A\) on the selected \(X\). For projections \(u,v\) of a normal common graph to \(T_s,X\), put \(D=u_*v^*A\). For all integers \(m\ge0\),
\[
 H^0(T_s,\mathcal O(mD))=H^0(X,\mathcal O(mA))\quad\text{inside }k(X)
\]
and on a spread cone graph \(M_s\) of \hyperref[res:i4-facets]{Lemma~\ref*{res:i4-facets}} the moving system of a suitable multiple of the pullback of \(D\) induces a birational morphism \(g:M_s\to X\).
\end{lemma}
\begin{proof}
The equality follows
by effective pullback and pushdown one way and the presence of every \(X\)-prime on \(T_s\) the other. Thus \(D\) is big. By \hyperref[formula:C8]{(C8)} it is rational Cartier, rationally linearly represented by \(L_s(x)\) for rational \(x\). By \hyperref[BG-chap-grade-one-half-space-test-per-facet]{§I.4.10.1} clear denominators in one cone, giving for \(J\ne\varnothing\), positive integers \(c,c_j\) and \(cD\) Cartier
\[
 ca_s^*D\sim\sum_{j\in J}c_j b_s^*P_{j,s}+\sum_{j\in J}c_j E_{j,s}.
\]
The exceptional sum is exactly fixed by normality of \(Z_s\), birational pushforward and generation of the remainder. The complete moving system gives a birational morphism \(g:M_s\to X\) followed by \(|cA|\), since section ratios agree in the marked field.
\end{proof}

\begin{lemma}[Descent of the product polarization]\label{res:i4-product-descent}
For the graph decomposition in \hyperref[res:i4-graph-sections]{Lemma~\ref*{res:i4-graph-sections}}, the product of the chosen maps for \(P_{j,s}\), \(j\in J\), factors through \(g\) by a finite map from \(X\). The sum \(Q\) of the pulled-back hyperplanes is generated ample and its degree is the top intersection of the unweighted sum on \(M_s\).
\end{lemma}
\begin{proof}
Fix generating sections of each \(P_j\) in \hyperref[formula:10.1]{(10.1)}. The product of their maps followed by the Segre--Veronese embedding of multidegree \((c_j)\) uses a free subsystem of \(g^*|cA|\). It therefore descends to \(X\) by surjectivity and \(g_*\mathcal O_{M_s}=\mathcal O_X\). The descended map to the product is finite since its weighted polarization is \(cA\). For its pulled hyperplanes \(Q_j\), \(Q=\sum Q_j\) is generated ample and
\[
 Q^d=\left(\sum_{j\in J}b_s^*P_{j,s}\right)^d .
\]
\end{proof}

\subsubsection{Recovering the field and spreading all primes}\label{BG-chap-grade-recovering-the-field-and-spreading-all-primes}

\begin{proposition}[Stein recovery over the original field]\label{res:i4-recovery}
For \(d\ge2\) fix \(P_0\) as in \hyperref[BG-chap-guide-order-of-the-constants]{§2.3} before \(0<e\le1\). The product polarizations \(Q\) of \hyperref[BG-chap-grade-descent-to-the-selected-original-variety]{§I.4.10.2} have bounded degree in terms of \(d,e\). The Stein targets of the corresponding product maps recover the original varieties of Theorem~\ref{BG-assertion-C} over \(k\) in one projective family of finite presentation over a finite type \(\mathbb Z[1/(P_0!)]\)-scheme.
\end{proposition}
\begin{proof}
Keep the intersections of \hyperref[res:i4-product-descent]{Lemma~\ref*{res:i4-product-descent}} constant on strata for every nonempty subset in each cone. They give one bound \(v_d(e)\) for \(Q^d\). For each positive intersection the product map from \(Z\) is generically finite. Its Stein target \(W_J\) is normal, finite over the image and birational to \(Z\) by the full generic field. Keep the composite from \(M\).

Descend the geometric generic witnesses to a finite type dominant parameter, shrink for the finite identities and open tests and take a closed point of its nonempty generic fibre. Spread the finite residue extension to an integral finite surjective cover after shrinking, allowing pure inseparability. Retain projective graphs, normal integral geometric fibres, dense birational opens and finite maps. Every selected point lifts over its algebraically closed field, and proper closed subsets upstairs have proper closed image. Continue by Noetherian induction downstairs, including strata in each fixed eligible characteristic.

On \(M_s\) the map to the normal \(W_{J,s}\) remains proper birational, with direct image \(\mathcal O\). By \hyperref[res:i4-product-descent]{Lemma~\ref*{res:i4-product-descent}} of \hyperref[BG-chap-grade-descent-to-the-selected-original-variety]{§I.4.10.2} the same product factors through the original normal \(X\) by a birational morphism followed by a finite one. Writing \(h_s\) for the composite to the product, both targets are the relative spectrum of \((h_s)_*\cO_{M_s}\) there \cite[Tag \href{https://stacks.math.columbia.edu/tag/03H0}{03H0}]{Stacks}. This gives \(X\simeq W_{J,s}\) over its actual field, even for inseparable product maps. Take the finite disjoint union of the projective families of finite presentation with common embedding after finite open refinements. This proves C over the prescribed localization, with no extra exclusions depending on \(e\). \hyperref[res:i4-witnesses]{Lemma~\ref*{res:i4-witnesses}} in \hyperref[BG-chap-grade-log-fano-witnesses-on-the-families-of-original-weak-targets]{§I.4.12.3} retains the witnesses for B.
\end{proof}

\topic{11--13}{Generic fibres and the arithmetic family}
\subsection{An actual-field consequence for the last vertical case of D}\label{BG-chap-grade-an-actual-field-consequence-for-the-last-vertical-case-of-d}

For \hyperref[formula:V9]{(V9)} of \hyperref[BG-chap-vanishing]{Vanishing} we work directly over the arithmetic generic field, independently of §§\hyperref[BG-chap-grade-one-bounded-lc-principal-relation]{I.4.6} and \hyperref[BG-chap-grade-a-zero-cycle-replacement-for-lifting-rational-chains]{I.4.8}--\hyperref[BG-chap-grade-finite-tests-polarization-and-the-arithmetic-family]{I.4.10}.

\subsubsection{Statement and scope}\label{BG-chap-grade-statement-and-scope}

\begin{proposition}[Bounded-degree points on actual lc primes]\label{res:i4-point}
Fix \(d\), \(e>0\) and an integer \(n>0\). Let \(g:T^d\to Z^s\) be a projective contraction of normal projective varieties over an algebraically closed field \(k\) of positive characteristic. Assume \(T\) rationally factorial klt, \(\rho(T/Z)=1\), \(0<s<d\) and \(-K_T\) relatively ample. Put \[
 K_0=k(Z),\quad E=k(T),\quad r=d-s,\quad F=T_{K_0},\quad L=-K_T|_F .
\] Here \(T_{K_0}\) denotes the arithmetic generic fibre. Assume \(E/K_0\) is regular and \(A_T(\nu)\ge e\) at every divisorial order trivial on \(K_0\). On \(F\) suppose there is an effective lc \(\Delta\) with \(n(K_F+\Delta)\) principal. We use the canonical divisor localized from the total space, up to trivializing the base canonical line. The lc hypothesis likewise refers to the actual horizontal orders, equivalently the crepant coefficients on all localized models over \(K_0\).

For \(p\) sufficiently large in terms of \(d,e,n\), each coefficient-one prime of \(\Delta\) has a closed point of degree bounded in those data. Increasing this cutoff yields a multisection of degree prime to \(p\) in its closure.
\end{proposition}
\begin{proof}
We use \hyperref[BG-chap-grade-the-graph-estimate]{§I.4.5.1}, resolution and §§\hyperref[BG-chap-grade-an-actual-birational-grade-and-a-moving-subvariety]{I.4.2}--\hyperref[BG-chap-grade-bounded-regular-models-and-fractional-discrepancies]{I.4.4} and \hyperref[BG-chap-grade-volume-by-comparison-and-projection]{I.4.7}, without further lower-dimensional complements or vanishing. In \hyperref[formula:V9]{(V9)} the gap is \(1/n(d,\{1\})\) and the integral lc relation has index one, so that cutoff depends only on dimension.

It suffices to bound the least degrees on a subsequence whenever \(p\to\infty\), with \(s\) fixed. We bound the full scale \(b^rL^r\) for the actual grade \(b\) of \hyperref[BG-chap-grade-an-actual-birational-grade-and-a-moving-subvariety]{§I.4.2} in dimension \(r\), without a separate grade bound. Use \hyperref[res:i4-arithmetic-grade]{Corollary~\ref*{res:i4-arithmetic-grade}} and, in the divergent case, \hyperref[res:i4-arithmetic-system]{Proposition~\ref*{res:i4-arithmetic-system}}. Then \hyperref[res:i4-scale-comparison]{Lemma~\ref*{res:i4-scale-comparison}} of \hyperref[BG-chap-grade-uniform-comparison-before-bounding-the-grade]{§I.4.11.4} gives \hyperref[formula:11.1]{(11.1)}. \hyperref[res:i4-relative-scale]{Proposition~\ref*{res:i4-relative-scale}} excludes divergence in \hyperref[BG-chap-grade-excluding-divergence-by-relative-rank-one]{§I.4.11.5}. The display and linear cuts of \hyperref[res:i4-lc-display]{Lemma~\ref*{res:i4-lc-display}} in \hyperref[BG-chap-grade-a-bounded-degree-point-on-the-actual-lc-prime]{§I.4.11.6} then give the required point. Its degree is less than \(p\) after increasing the cutoff.
\end{proof}

\subsubsection{Diagonal trace over separable scalar extensions}\label{BG-chap-grade-diagonal-trace-over-separable-scalar-extensions}

\begin{lemma}[Trace after separably generated extension]\label{res:i4-separable-trace}
Under the hypotheses of \hyperref[res:i4-point]{Proposition~\ref*{res:i4-point}}, use the actual \(K_0\)-spaces \(V_m=H^0(F,\mathcal O_F(mL))\). For every finitely generated separably generated \(M/K_0\), \(F_M\) is normal integral with grade-\(m\) space \(V_m\otimes_{K_0} M\). At smooth \(M\)-points the absolute Cartier operator gives the compression and order estimates in \(r\) relative variables.
\end{lemma}
\begin{proof}
These spaces over \(K_0\) are the localized relative systems by flat localization. The following observations justify the calculations of \hyperref[BG-chap-grade-an-actual-birational-grade-and-a-moving-subvariety]{§I.4.2} over the imperfect field.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For finitely generated separably generated \(M/K_0\), \(F_M\) is normal integral and its actual divisorial spaces are \(V_m\otimes_{K_0}M\). Indeed spread a smooth model open of \(M/K_0\) smoothly over a smooth open of \(Z\), then localize generically. The total-space map to \(T\) is smooth before localization, preserving normality and reflexive extensions by depth and codimension. Regularity of \(E/K_0\) gives integrality, flatness commutes with sections, and the canonical class pulls back up to a base frame by the smooth formula, even at regular points not smooth over \(M\).
\item
  At a smooth \(M\)-point use relative étale parameters \(z_1,\ldots,z_r\) vanishing there and a separating basis \(t_1,\ldots,t_h\) of \(M/k\). In the absolute frame \(dt_1\wedge\cdots\wedge dt_h\wedge dz_1\wedge\cdots\wedge dz_r\) Cartier takes grade \((a+1)q-1\) to grade \(a\), extending over regular codimension-one points of the absolute spread. In \(M[[z]]\) the \(z^\alpha\) output coefficient is the projection \(\lambda\) of the \(z^{q(\alpha+\mathbf1)-\mathbf1}\) input coefficient, where \(\lambda\) selects the \(q\)-th root of the coefficient of \((t_1\cdots t_h)^{q-1}\) in the \(M^q\)-basis of \(t\)-monomials. This is the absolute power basis formula by \(z\)-adic continuity. Multiply before trace by \((t_1\cdots t_h)^{q-1}/c\) for one nonzero chosen coefficient \(c\), giving projection one without relative poles. For simultaneous jets prescribe preimages under \(\lambda\) in each frame. The full base wedge kills base differentials from changes of relative parameters. Thus compression and order loss use only \(r\) variables.
\item
  Relative separating parameters of \(E/K_0\) give Taylor columns and pivot witnesses over \(E\) at the diagonal, with centre movement over \(K_0\). Over an algebraic closure use extended jet matrices, actual spaces and Cartier powers for intersection and degree tests. The geometric fibre is integral with diagonal in the smooth open. This requires no geometric normality or trace after inseparable change.
\end{enumerate}
\end{proof}

\begin{corollary}[The arithmetic birational grade]\label{res:i4-arithmetic-grade}
In the setting of \hyperref[res:i4-separable-trace]{Lemma~\ref*{res:i4-separable-trace}}, the actual grade \(b=\lceil4r/\lambda_r\rceil\) gives first jets on a dense smooth open and is birational over \(K_0\).
\end{corollary}
\begin{proof}
With \hyperref[res:i4-separable-trace]{Lemma~\ref*{res:i4-separable-trace}}, the argument of \hyperref[res:i4-diagonal]{Lemma~\ref*{res:i4-diagonal}} in \hyperref[BG-chap-grade-diagonal-exponents-and-trace]{§I.4.2.1} gives \(b=\lceil4r/\lambda_r\rceil\), \(4r\le b\lambda_r\le5r+1\) and first jets. Pure-power isolation spreads on a dense smooth open by rational dependence of the witnesses. At two distinct points there rational over a common \(M\) as above, the nef slopes hold by Cartier powers even on geometric curves. Serre jets and trace separate the points. First jets give generic finiteness and separability. Higher degree would give two such points by distinct embeddings of \(E\) over the image field into a common finite separable extension of \(E\), still separably generated over \(K_0\). Hence the system is birational.
\end{proof}

\subsubsection{Scalar reconstruction in the large-prime regime}\label{BG-chap-grade-scalar-reconstruction-in-the-large-prime-regime}

\begin{lemma}[Separable descent and order before uniqueness]\label{res:i4-arithmetic-order}
Under the hypotheses of \hyperref[res:i4-point]{Proposition~\ref*{res:i4-point}} take a sequence with fixed \(s\), \(p\to\infty\), and \(b^rL^r\to\infty\) for \(b\) of \hyperref[res:i4-arithmetic-grade]{Corollary~\ref*{res:i4-arithmetic-grade}}. Then \(r>1\). On a subsequence take an index \(j<r\) with \(T_j\to\infty\) and \(T_{j+1}\) bounded. For sufficiently late terms put \(t=2T_{j+1}\) and take any reduced dimension-\((r-j)\) component \(S\) of \(Z_t(x)\) through the diagonal \(x\), with thresholds as in \hyperref[res:i4-thresholds]{Lemma~\ref*{res:i4-thresholds}} in dimension \(r\). Such an \(S\) descends to a geometrically integral variety over a finite separable \(E'/E\). For a nonzero geometric grade-\(m\) section with orders \(R,u\) at \(x,\eta_S\) one has \(R\le tm/b+(r+(r+1)t)u\).
\end{lemma}
\begin{proof}
Apply \hyperref[formula:C2]{(C2)} in dimension \(r\), excluding \(r=1\) since \(T_r\) is bounded. We need \hyperref[formula:C3]{(C3)} before uniqueness.

Compression already supplies the grade-\(b\) powers \(R_0e_i\), \(1\le i\le j\), with \(R_0>t\) fixed. With complementary parameters they cut length \(\le N=R_0^j\). As in the length calculation of \hyperref[res:i4-component-length]{Lemma~\ref*{res:i4-component-length}} in \hyperref[BG-chap-grade-contraction-and-fields]{§I.4.3.1} this bounds the generic length at each such component of the extension of its contracted prime over \(E\), even with other components present. Since \(p>N\) eventually, these lengths are one. Over the separable closure purely inseparable extension preserves irreducible supports, and generic reducedness gives geometric reducedness by the fraction-field injection. Thus \(S\) descends geometrically integral over some finite separable \(E'/E\) by its finite equations.

Take its function field \(M/E'\), separably generated over \(K_0\), so \(x\) and the smooth generic point \(y\) are \(M\)-points. Use the proof of \hyperref[formula:C3]{(C3)} for grade-\(m\) columns over \(M\) with orders \(R,u\) at \(x,y\). The \(r(q-1)\) first-jet factors and growing-grade unit give the complementary monomial at \(y\), adjusting the coefficient as in \hyperref[res:i4-separable-trace]{Lemma~\ref*{res:i4-separable-trace}} of \hyperref[BG-chap-grade-diagonal-trace-over-separable-scalar-extensions]{§I.4.11.2}. A trace nonzero there has order \(\le ta/b\) at \(x\), since the order kernel at \(x\) extends the one over \(E\) vanishing at \(y\). The lower bound at \(x\) uses only relative exponents. Thus whenever \(R>tm/b+(r+(r+1)t)u\), the order-\(\ge R\) kernel at \(x\) lies in the order-\(\ge u+1\) kernel at \(y\). This linear inclusion extends to the common overfield. For the original geometric columns, order there equals generic order along \(S\) by smoothness and the normal parameter filtration.
\end{proof}

\begin{lemma}[Regularity of both scalar field extensions]\label{res:i4-arithmetic-field}
For late terms of \hyperref[res:i4-arithmetic-order]{Lemma~\ref*{res:i4-arithmetic-order}}, \(S\) is unique and smooth at \(x\). The row field \(K_1\subset E\) of its reduced grade-\(b\) image has transcendence degree \(j\) over \(K_0\). Both \(K_1/K_0\) and \(E/K_1\) are regular, and the pullback \(P\) of \(L\) to the arithmetic generic scalar fibre satisfies \(b^{r-j}P^{r-j}=O(1)\).
\end{lemma}
\begin{proof}
By \hyperref[res:i4-arithmetic-order]{Lemma~\ref*{res:i4-arithmetic-order}} the cuts, \hyperref[formula:C4]{(C4)}, uniqueness and smoothness by transport over \(K_0\) apply. In the argument of \hyperref[res:i4-field-length]{Proposition~\ref*{res:i4-field-length}} in \hyperref[BG-chap-grade-contraction-and-fields]{§I.4.3.1} eventually \(Q=1\), giving the row field \(K_0\subset K_1\subset E\) of relative transcendence degree \(j\). Regularity of \(K_1/K_0\) follows by inheritance and of \(E/K_1\) by evaluation on the geometrically integral image. Thus \(b^{r-j}P^{r-j}=O(1)\) on the arithmetic generic scalar fibre for \(P\) the pullback of \(L\).
\end{proof}

\begin{proposition}[The scalar system over the arithmetic field]\label{res:i4-arithmetic-system}
In the divergent case of \hyperref[res:i4-arithmetic-field]{Lemma~\ref*{res:i4-arithmetic-field}}, a \(K_0\)-system of actual grade \(a=O(b)\) has ratio field \(K_1\) over \(K_0\) and generates all intrinsic relative jets through orders \(l\to\infty\) at the geometric diagonal.
\end{proposition}
\begin{proof}
For the simultaneous multiplier of \hyperref[res:i4-restriction-matrix]{Lemma~\ref*{res:i4-restriction-matrix}} in \hyperref[BG-chap-grade-one-multiplier-for-the-restriction-matrix]{§I.4.3.2}, take relative separating grade-\(b\) ratios \(y_1,\ldots,y_r\) and use as absolute frame \[
                \omega=dt_1\wedge\cdots\wedge dt_s\wedge dy_1\wedge\cdots\wedge dy_r
\] for a separating basis of \(K_0/k\). Here the \(t_i\) are units at horizontal primes, their absolute differentials regular. Consequently \(J=(r+1)D_0+K_\omega\) is effective on \(F\) by the same denominator wedge, of grade \((r+1)b-1\). Relative Taylor coefficients in the \(y_i\) are obtained by inverting the full absolute Jacobian \((t,y)\) on the smooth total space at each original horizontal prime and setting the increments of \(t\) equal to zero. The determinant order is \(d_J-(r+1)d_0\). This gives exactly the simultaneous denominator estimate even at horizontal primes where relative smoothness fails. The restriction matrix proof uses bounded-length local equations over \(E\), smoothness of \(S\) at \(x\), and geometric integrality over \(K_1\), all just proved. Its open choices can be made over the infinite \(K_0\). The large-prime total-degree test of \hyperref[res:i4-growing-rank]{Lemma~\ref*{res:i4-growing-rank}} in \hyperref[BG-chap-grade-intrinsic-jets-of-unbounded-order]{§I.4.3.4} uses relative Taylor substitutions over \(K_0\), possible by regularity of \(K_1/K_0\). Thus a \(K_0\)-system of grade \(a=O(b)\) gives the field \(K_1\) with all intrinsic relative jets through orders \(l\to\infty\). No field derivative on the coefficients of an inseparable extension has been used.
\end{proof}

\subsubsection{Uniform comparison before bounding the grade}\label{BG-chap-grade-uniform-comparison-before-bounding-the-grade}

\begin{lemma}[Horizontal comparison with the grade retained]\label{res:i4-scale-comparison}
Under the hypotheses of \hyperref[res:i4-point]{Proposition~\ref*{res:i4-point}}, along a subsequence as \(p\to\infty\), take \(K_1,j\) from \hyperref[res:i4-arithmetic-field]{Lemma~\ref*{res:i4-arithmetic-field}} in the divergent case or \(K_1=K_0,\ j=0\) in bounded full scale. On a bounded regular model \(W/K_1\) with signed SNC marking, \hyperref[formula:11.1]{(11.1)} holds with uniform \(\eta,C>0\) for every divisorial order trivial on \(K_1\) and every effective \(D\sim_{\mathbb Q}a'L\) on \(F\).
\end{lemma}
\begin{proof}
Take the bounded \((r-j)\)-fold \(W/K_1\) of \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1}, with \(K_1=K_0,\ j=0\) in bounded full scale. Use the original grade-\(b\) columns over \(K_0\), the characteristic-zero limit and absolute smooth spread over \(k\). For valuations trivial on \(K_1\), \hyperref[formula:C7]{(C7)} bounds the degree of the trace of every effective representative of \(a'L\) on \(F\) by \(O(a'/b)\). In either case choose the frame and denominator of \hyperref[BG-chap-grade-scalar-reconstruction-in-the-large-prime-regime]{§I.4.11.3} using the birationality of \hyperref[res:i4-arithmetic-grade]{Corollary~\ref*{res:i4-arithmetic-grade}} in \hyperref[BG-chap-grade-diagonal-trace-over-separable-scalar-extensions]{§I.4.11.2}. Since \(dt_i\) have no horizontal poles, the denominator calculation bounds the polar degree of \(K_\omega\) and absolute duality bounds its zero degree.

In \hyperref[BG-chap-grade-signed-marking-and-logarithmic-order]{§I.4.7.1} replace \(d\) by \(r\). The two signs of \(\operatorname{div}_W f_0\) have degree \(O(b)\), hence those of \(\operatorname{div}_W f_n=(n/b)(\operatorname{div}_W f_0-G_{f_0})+G_{f_n}\) have degree \(O(1)\) even for unbounded \(b\). Thus the signed \(\Delta_W=\operatorname{div}_W f_n/n-K_\omega\) has bounded support and coefficients, also after bounded resolution by the same estimates. These coefficients are \(\le1\) by actual lc. Apply \hyperref[formula:7.1]{(7.1)} of \hyperref[res:i4-log-order]{Lemma~\ref*{res:i4-log-order}} with \(K_1\) for degrees and \(k\) for absolute Taylor derivatives. In \hyperref[formula:7.2]{(7.2)} individual ampleness over infinite \(K_0\) gives a rational member avoiding the two centres. The bare gap applies to monomial orders trivial on \(K_1\), hence on \(K_0\). Retaining \(1/b\) gives uniformly \[
 A_T(\nu)\ge\eta A_W(\nu),\qquad
 \nu_F(D)\le C(a'/b)A_W(\nu)
 \quad(0\le D\sim_{\mathbb Q}a'L)\tag{11.1}\label{formula:11.1}
\] for all divisorial orders trivial on \(K_1\), with \(\eta>0\).
\end{proof}

\subsubsection{Excluding divergence by relative rank one}\label{BG-chap-grade-excluding-divergence-by-relative-rank-one}

\begin{lemma}[From relative to absolute jets on the scalar image]\label{res:i4-absolute-jets}
In the divergent case of \hyperref[res:i4-arithmetic-system]{Proposition~\ref*{res:i4-arithmetic-system}}, base twisting and multiplication give a \(k\)-system of \(-aK_T+g^*A\) for Cartier \(A\) on \(Z\). Its image \(B\to Z\) has field \(K_1\), dimension \(s+j\) and all absolute jets through \(l\) on a dense smooth open.
\end{lemma}
\begin{proof}
Extend the finite \(K_0\)-list of grade-\(a\) sections from \hyperref[res:i4-arithmetic-system]{Proposition~\ref*{res:i4-arithmetic-system}} to \(T\). Negative terms of their divisors in degree \(-aK_T\) are vertical, cleared simultaneously by a high ample base section vanishing sufficiently on their finitely many base images. Multiply by all base products of degree \(l\) in a very ample embedding of \(Z\). The resulting \(k\)-system of \(-aK_T+g^*A\) for Cartier \(A\) has ratios generating \(K_1/k\). Its Segre image \(B\to Z\) has dimension \(s+j\).

On a dense smooth open over a smooth base open, available by regularity of \(K_1/K_0\), relative jet surjectivity spreads by the generic test. At a closed point the scalar columns span relative jets modulo the base maximal ideal and the products span base jets through \(l\). Filtering the truncated local ring by powers of the base ideal thus gives all absolute jets through \(l\), prescribing coefficients successively in each base degree.
\end{proof}

\begin{lemma}[Horizontal primes on the arithmetic scalar graph]\label{res:i4-graph-open}
With \hyperref[res:i4-absolute-jets]{Lemma~\ref*{res:i4-absolute-jets}} and the estimates of \hyperref[res:i4-scale-comparison]{Lemma~\ref*{res:i4-scale-comparison}}, eventually no graph prime dominating \(B\) is exceptional over \(T\). For rationally factorial \(T\) the scalar map is then almost holomorphic.
\end{lemma}
\begin{proof}
At each graph prime dominating \(B\), \hyperref[formula:11.1]{(11.1)} bounds any nonzero product column order by \(C(a/b)A_W\), since base twists are units. If exceptional over \(T\), \hyperref[res:i4-graph]{Lemma~\ref*{res:i4-graph}} of \hyperref[BG-chap-grade-the-graph-estimate]{§I.4.5.1} bounds the fixed order below by \(l A_T/(2(s+j))\), impossible eventually by \hyperref[formula:11.1]{(11.1)}, bounded \(a/b\) and \(l\to\infty\). Rational factoriality now gives almost holomorphicity by \hyperref[BG-chap-grade-projection-to-the-scalar-base]{§I.4.7.3} before flattening.
\end{proof}

\begin{proposition}[Bounded full scale in relative rank one]\label{res:i4-relative-scale}
Under the hypotheses of \hyperref[res:i4-point]{Proposition~\ref*{res:i4-point}} with \(d,e,n,s\) fixed, \(b^rL^r\) stays bounded along sequences with \(p\to\infty\).
\end{proposition}
\begin{proof}
If the scale is unbounded, pass to a divergent subsequence and use \hyperref[res:i4-graph-open]{Lemma~\ref*{res:i4-graph-open}}. The pushdown on \(T\) of a general hyperplane pullback from \(B\) has a horizontal component over \(Z\) since \(j>0\) and the hyperplane meets the good open of the generic base fibre in a divisor. This effective rational Cartier divisor has positive degree against a general ample curve cut on a general \(g\)-fibre, hence is relatively ample by \(\rho(T/Z)=1\). Yet it restricts to zero on a complete graph fibre over a general point of \(B\) outside the hyperplane. This fibre lies in the isomorphism open over \(T\), inside a \(g\)-fibre since \(B\to Z\) is a morphism, and has dimension \(r-j>0\). A curve in it contradicts ampleness. This bounds \(b^rL^r\).
\end{proof}

\subsubsection{A bounded-degree point on the actual lc prime}\label{BG-chap-grade-a-bounded-degree-point-on-the-actual-lc-prime}

\begin{lemma}[Displaying a coefficient-one prime over the base]\label{res:i4-lc-display}
In the sequence argument of \hyperref[res:i4-relative-scale]{Proposition~\ref*{res:i4-relative-scale}}, after passing to a subsequence each coefficient-one prime of \(\Delta\) is displayed in bounded degree on a birational model over \(K_0\) and has a closed point of bounded degree on \(F\).
\end{lemma}
\begin{proof}
By \hyperref[res:i4-relative-scale]{Proposition~\ref*{res:i4-relative-scale}} the full scale is bounded, so use \hyperref[res:i4-scale-comparison]{Lemma~\ref*{res:i4-scale-comparison}} with \(K_1=K_0\). Then a coefficient-one prime \(E_0\) has \(A_T(E_0)=1\), so \hyperref[formula:11.1]{(11.1)} gives \(A_W(E_0)\le1/\eta\), while \(A_{W,\Delta_W}(E_0)=0\). On the bounded signed SNC model its centre, if exceptional, must be a stratum of coefficient-one marks, since any positive log weight or extra local parameter would give positive discrepancy. Apply \hyperref[BG-chap-grade-transfer-without-a-uniform-index]{§I.4.5.2}, retaining all exceptional marks. Each new crepant weight is zero and each blowup drops the sum of positive parameter orders by at least one from at most \(1/\eta\). By \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1} this displays the prime in bounded degree over \(K_0\).

Properness defines the map to \(F\) at its generic point, with image \(\eta_{E_0}\) by equality of valuation rings. General complementary linear cuts over infinite \(K_0\) miss the complement of the open mapping to \(E_0\), producing a nonempty scheme of bounded length, with no cuts in dimension zero. A closed point and its image thus have bounded residue degree.
\end{proof}

For \hyperref[formula:V9]{(V9)}, \hyperref[res:i3-integral]{Lemma~\ref*{res:i3-integral}} in \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7} gives regularity by lower induction and the index argument. The bounded-degree point of \hyperref[res:i4-lc-display]{Lemma~\ref*{res:i4-lc-display}} on a coefficient-one prime then gives the prime-to-\(p\) multisection inside \(F_0\) for \hyperref[formula:V7]{(V7)} of \hyperref[res:i3-multisection]{Lemma~\ref*{res:i3-multisection}} without a Cartier index bound.

\subsection{Canonical recovery of bare and marked Fano models}\label{BG-chap-grade-canonical-recovery-of-bare-and-marked-fano-models}

\subsubsection{The horizontal input H for absolute vanishing}\label{BG-chap-grade-the-horizontal-input-h-for-absolute-vanishing}

\begin{proposition}[Horizontal families for bare Fano models]\label{res:i4-horizontal}
For \(p\) sufficiently large in terms of \(d,e\), bare \(e\)-lc \(\mathbb Q\)-Fano \(d\)-folds occur in horizontal families with normal integral geometric fibres, klt Fano characteristic-zero geometric generic fibres and a common very ample Cartier multiple of the anticanonical class.
\end{proposition}
\begin{proof}
For bare ample \(Y\) the \hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{§I.6.1} input H follows from \hyperref[BG-chap-grade-display-and-the-rigid-negative-support]{§I.4.9.2} without zero-cycles or facets. On the bounded \(W'\) displaying all \(Y\)-primes, mark \(\mathcal E=\sum_{R\subset W',\ A_Y(R)>1} R\). These primes lie among the bounded support of \(B_W\) and later exceptional primes, so only a finite choice of labels is needed. All \(Y\)-primes lie outside \(\mathcal E\) and \(\operatorname{Supp}N\subset\mathcal E\) by effectivity of the mixed completion on \(Y\).

By bounded marked resolutions a small uniform rational \(\epsilon>0\) keeps \(\Gamma+\epsilon\mathcal E\) klt. Its adjoint is rationally equivalent to \(N+\epsilon\mathcal E\). Integral multiples of this effective divisor admit only constant functions by the original prime test, hence also generically for each multiple by \hyperref[BG-chap-grade-display-and-the-rigid-negative-support]{§I.4.9.2}. Thus the construction there contracts exactly \(\mathcal E\), giving rationally factorial Fano type \(T_0\) with precisely the remaining prime orders. For H only characteristic-zero generic strata are needed.

Take the ample model \(Y_0\) of \(-K_{T_0}\) by the same adjoint realization as in \hyperref[BG-chap-grade-target-and-reduction-to-the-bare-ample-model]{§I.4.1}, using the big klt model theorem over \(\mathbb C\). In the marked field \(-K_{Y_0}\) is rational Cartier ample by pushforward of the semiample principal comparison. With \(a,b\) the maps of a common resolution to \(T_0,Y_0\), \[
                 a^*(-K_{T_0})=b^*(-K_{Y_0})+G,\qquad G\ge0
\] with \(G\) exceptional over \(Y_0\). This alone gives \(A_{Y_0}(R)\le1\) for every prime \(R\) of \(T_0\). To see that \(Y_0\) is klt as well, take a klt rational log Fano witness on \(T_0\), complete it by a diluted ample addition to an effective big klt boundary with rationally trivial adjoint, and push to \(Y_0\). Its principal relation keeps the completion crepant and klt since no new primes occur. Decrease the boundary to zero on the rational Gorenstein \(Y_0\).

Spread these graphs, dense isomorphic opens, divisorial complements with image dimensions, graph identity and a simultaneous resolution with the klt test for \(Y_0\). Spread a very ample \(-mK_{Y_0}\) by its Cartier identity on the fibrewise smooth locus, retaining normal integral geometric fibres and complement of codimension at least two. Record divisor equalities by top forms or line identities and local equations. Thus all \(Y_s\)-primes occur on \(T_s\), and each \(T_s\)-prime has \(A_{Y_s}\le1\), requiring explicit checks only on finitely many exceptional primes. For \(W'\dashrightarrow T_0\) retain isomorphic opens omitting only \(\mathcal E\) and sets of codimension at least two on the source, and no divisor on the target. Thus the \(T_s\)-primes are precisely the \(W'_s\)-primes off \(\mathcal E_s\), giving both claims for the selected \(Y\) as well.

For either target the grade-\(j\) anticanonical space in a common frame \(\omega\) is therefore given by \[
 \operatorname{ord}_R f\ge j\operatorname{ord}_R\omega
 \qquad (R\text{ a prime of }T_s).
\] All target primes occur, and an effective member pulls back effectively by individual Cartier powering, with additional correction \(j(1-A_{\rm target}(R))\ge0\). Hence the rings agree in every degree, and Proj identifies \(Y\simeq Y_s\) over its field.

Use \hyperref[BG-chap-grade-recovering-the-field-and-spreading-all-primes]{§I.4.10.3} for finite descent and stratification. On horizontal strata the SNC resolution and fibrewise identities retain klt comparisons on characteristic-zero subfamilies. Treat proper closed remainders in turn. Discarding the finitely many vertical primes gives H with cutoff depending on the fixed gap, itself dimension-only for D.
\end{proof}

\subsubsection{Stronger boundedness on the rank-one arithmetic generic fibre}\label{BG-chap-grade-stronger-boundedness-on-the-rank-one-arithmetic-generic-fibre}

\begin{proposition}[Polarization of the rank-one generic fibre]\label{res:i4-rank-one}
Under the hypotheses of \hyperref[BG-chap-grade-an-actual-field-consequence-for-the-last-vertical-case-of-d]{§I.4.11} there is in fact a common \(m=m(d,e,n)>0\) such that for all sufficiently large \(p\) depending on these data, \(-mK_F\) is a very ample Cartier divisor of bounded degree over \(K_0\). The marked prime components of \(\Delta\) have bounded degrees as well, giving bounded projective presentations over the actual field.
\end{proposition}
\begin{proof}
We prove this strengthening separately, since it is unnecessary for \hyperref[formula:V9]{(V9)}.

\textbf{The grade and fractional marking.} As before work on a sequence \(p\to\infty\), where \hyperref[res:i4-relative-scale]{Proposition~\ref*{res:i4-relative-scale}} and \hyperref[res:i4-scale-comparison]{Lemma~\ref*{res:i4-scale-comparison}} of \hyperref[BG-chap-grade-an-actual-field-consequence-for-the-last-vertical-case-of-d]{§I.4.11} have given bounded full scale and \hyperref[formula:11.1]{(11.1)} for \(K_1=K_0\). There is a prime component \(R\) of \(\Delta\), since \(L\) is ample in positive dimension. Then \[
                 1/n\le\Delta_R\le (C/b) A_W(R)\le C/(b\eta).
\] Thus \(b\) is bounded. The actual degree \(h\) of the \(K_0\)-image of the grade-\(b\) system is bounded by the full scale.

Apply \hyperref[BG-chap-grade-counting-all-normal-monomials-of-the-generic-curve]{§I.4.4.2} over \(K_0\) on a bounded regular model \(W_0\) of the image, choosing the \(r\) projection coordinates with the same avoidance of \(P_{W_0},K_\omega\) and the bad comparison locus at the base points. Complete the \(r-1\) ratios \(t'_i\) by a final ratio to a separating system and finite projection of degree \(h\), possible by regularity of \(E/K_0\) and birationality. For the full constants \(K_2\) of the normalized generic projection curve \(D\), \(\delta=[K_2:K_0(t'_i)]\le h\). Thus \(E/K_0(t'_i)\) is separably generated, its algebraic constants \(K_2\) are finite separable and \(E/K_2\) is regular. The curve over \(K_2\) is geometrically integral of \(L\)-degree \(\ell=P_{W_0}H_0^{r-1}/\delta>0\) by the same prime count.

Over \(M=E\) the rational diagonal of \(D_M\) lies in the smooth graph open in \(F_M\). The factor specified by \(K_2\hookrightarrow M\) is open and closed in the scalar extension from \(K_0(t'_i)\) by separability. Thus freezing the \(t'_i\) gives \(r-1\) independent normal equations of grade \(b\) there. Complete by a relative tangent parameter. For \(u+1<(a+1-(r-1)b)\ell\) use \(q-1\) copies of each normal equation, tangent order \(q(u+1)-1\) and a unit in the growing remainder as in \hyperref[BG-chap-grade-counting-all-normal-monomials-of-the-generic-curve]{§I.4.4.2}. Serre restriction and Riemann--Roch supply that tangent order over \(M\) on the embedded curve closure of degree \(\ell\), birational on the open. Normalize the coefficient by an \(M\)-scalar before absolute trace by \hyperref[res:i4-separable-trace]{Lemma~\ref*{res:i4-separable-trace}} of \hyperref[BG-chap-grade-diagonal-trace-over-separable-scalar-extensions]{§I.4.11.2}. On this factor the \(K_2\)-coefficients are constant. The restrictions with distinct tangent orders are independent, so the \(K_2\)-span of the actual grade-\(a\) sections in \(H^0(D,\lfloor aP_D\rfloor)\) has dimension at least \((a+1-(r-1)b)\ell-1\) for large \(a\). Thus the two-residue count of \hyperref[BG-chap-grade-counting-all-normal-monomials-of-the-generic-curve]{§I.4.4.2} on \(D\) with geometric length one and normal cost \((r-1)b\) gives
\[
 \sum_{A_T(R)\notin\mathbb Z,\ R\subset W_0}H_0^{r-1}R
 \le 2\delta\big(((r-1)b-1)\ell+2\big)=O(1).
\]
Use one denominator per input. For \(r=1\), \(K_2=K_0\) with no normal equations or projection base.

By \hyperref[BG-chap-grade-transfer-without-a-uniform-index]{§I.4.5.2} this bounds the support of \(B_W=-K_W-P_W\), including negative integral terms. The signed \(\Delta_W\) is bounded by \hyperref[BG-chap-grade-uniform-comparison-before-bounding-the-grade]{§I.4.11.4}. Over \(K_0\) take bounded resolutions as in \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1}, smooth with geometrically SNC strata on a growing-prime subsequence by the characteristic-zero limit. Geometric components can be separated on finite covers.

\textbf{Signed completion.} Apply §§\hyperref[BG-chap-grade-a-bounded-klt-completion-by-an-ideal-on-the-smooth-model]{I.4.9.1}--\hyperref[BG-chap-grade-display-and-the-rigid-negative-support]{I.4.9.2} to \(F\) with \(r\) for twists. Compute absolute top Cartier on the smooth spread over \(k\) localized at the generic base point, using a base frame. Complementary monomials in the full absolute parameters, including base directions, give the same coefficient extraction and horizontal DVR bounds. Frobenius is finite by finite \(p\)-rank of \(K_0\), with unchanged additive cohomology before twisting. Thus Serre vanishing gives the same regularity and generation on the \(r\)-fold. The prime tests give actual systems and transferred subspaces over infinite \(K_0\), where general members can avoid the finitely many strata. Bounded simultaneous resolutions give uniform klt margins without assuming geometric klt of \(F\).

Thus a bounded smooth \(W'/K_0\) displays all primes of \(F\), with \(\Gamma,N,\mathcal E\) as in \hyperref[BG-chap-grade-the-horizontal-input-h-for-absolute-vanishing]{§I.4.12.1}. Record the geometric klt and SNC tests via those resolutions and the free birational hyperplane with dense inverse opens for bigness. For each eligible \(j\), \(h^0(j(N+\epsilon\mathcal E))=1\) by the actual prime test and constants \(K_0\). Flat base change preserves this equality on the bounded model.

\textbf{Separable descent.} For large \(p\) the preceding diagrams, including denominators of the mixed relation and resolution witnesses, have uniformly bounded presentations. Otherwise take \(p>i\) requiring size \(>i\), contrary to the bounded subsequence just constructed. Parametrize these diagrams over \(\mathbb Z\) with their ground-field markings. At the characteristic-zero geometric generic point of each selected horizontal stratum the finite tests persist, as does the section equality for each \(j\) by density and semicontinuity. Repeat the construction in the proof of \hyperref[res:i4-horizontal]{Proposition~\ref*{res:i4-horizontal}} on \((W',\Gamma+\epsilon\mathcal E)\). By BCHM as in \hyperref[BG-chap-grade-display-and-the-rigid-negative-support]{§I.4.9.2} the big klt boundary and rigidity of \(N+\epsilon\mathcal E\) give \(T_0\) contracting exactly \(\mathcal E\). Take the ample model of \(-K_{T_0}\) as in \hyperref[BG-chap-grade-the-horizontal-input-h-for-absolute-vanishing]{§I.4.12.1}. Descend the finite diagram as in \hyperref[BG-chap-grade-recovering-the-field-and-spreading-all-primes]{§I.4.10.3}. In characteristic zero the residue extension is separable, giving a finite étale cover after shrinking. Separate geometric components of the marked schemes and retain their degrees, normal integral geometric fibres of the ample models, very ample anticanonical identities on smooth loci, graphs, prime correspondences, exceptional images and simultaneous resolutions with the klt comparisons of \hyperref[BG-chap-grade-the-horizontal-input-h-for-absolute-vanishing]{§I.4.12.1}. Continue on closed complements and discard the finitely many vertical primes. Each remaining \(K_0\)-point lifts over a bounded finite separable extension \(M/K_0\) by a residue field of the cover.

By \hyperref[res:i4-separable-trace]{Lemma~\ref*{res:i4-separable-trace}} of \hyperref[BG-chap-grade-diagonal-trace-over-separable-scalar-extensions]{§I.4.11.2}, \(F_M\) is normal integral. On an individual normal common graph between \(W'\) and \(F\), étale extension preserves normality, codimensions, canonical coefficients and rational Cartier pullbacks with ramification index one. Thus every \(F_M\)-prime is displayed and all \(W'_M\)-primes off \(\mathcal E_M\) still have \(A_{F_M}\le1\). The ring test of \hyperref[BG-chap-grade-the-horizontal-input-h-for-absolute-vanishing]{§I.4.12.1} identifies the recovered model over \(M\) with \(F_M\) in its field. The reflexive anticanonical multiple pulls back to the bounded very ample line there. Invertibility descends faithfully flatly, as does the closed immersion by the complete system since sections commute with extension. Degree is unchanged.

Take a common multiple \(m\) of the finitely many indices. Its degrees are bounded by the family intersection numbers, and \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1} bounds the dimensions of the complete systems. After stratification for base change, a choice of basis over \(K_0\) differs over \(M\) from a family basis by a projective linear change, so the resolved comparisons still have bounded presentations over \(M\). Each positive coefficient of \(\Delta\) is at least \(1/n\) and \(n\Delta\sim-nK_F\). Intersection with the \((r-1)\)-st power of the polarization bounds counts and degrees of the marked primes. \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1} gives bounded ground-field equations and hence one finite presentation family over a finite type integer base. The cutoff depends on \(d,e,n\), dimension-only when \(e,n\) were fixed in terms of \(d\) before the arbitrary seed.
\end{proof}

\subsubsection{Log Fano witnesses on the families of original weak targets}\label{BG-chap-grade-log-fano-witnesses-on-the-families-of-original-weak-targets}

\begin{lemma}[Log Fano witnesses for the original families]\label{res:i4-witnesses}
The families of \hyperref[res:i4-recovery]{Proposition~\ref*{res:i4-recovery}} can be chosen with rational klt log Fano witnesses on their geometric fibres, including the vertical strata, over the same localization.
\end{lemma}
\begin{proof}
The product Stein targets \(W_J\) of \hyperref[BG-chap-grade-recovering-the-field-and-spreading-all-primes]{§I.4.10.3} are birational contractions of \(T_0\) extracting no prime, by the weak mark \(T_0\dashrightarrow Z\) and birationality of \(Z\to W_J\). Complete a klt log Fano witness on \(T_0\) by a diluted ample member to an effective big klt \(B_0\) with rationally principal adjoint. Its pushforward \(B_J\) is effective klt by the principal marking. For very ample \(A\) on \(W_J\) with strict transform \(A'\), push an effective rational representative of the big \(B_0-\delta A'\) for small rational \(\delta>0\) to \(B'_J\sim_{\mathbb Q}B_J-\delta A\). The difference is rational Cartier. A small positive rational move toward \(B'_J\) stays klt by a common resolution and gives ample negative adjoint even for merely Weil \(K_{W_J}\).

Include this witness, resolution, strict inequalities and ample Cartier identity in \hyperref[BG-chap-grade-recovering-the-field-and-spreading-all-primes]{§I.4.10.3}. They persist on geometric fibres and at geometric generic points of subfamilies, including vertical strata. Thus \hyperref[BG-chap-complements-families-rounding-and-the-nonexceptional-reduction]{§I.5.3} applies throughout the original prime range, independently of the fixed-data exclusions of §§\hyperref[BG-chap-grade-an-actual-field-consequence-for-the-last-vertical-case-of-d]{I.4.11}--\hyperref[BG-chap-grade-stronger-boundedness-on-the-rank-one-arithmetic-generic-fibre]{I.4.12.2}.
\end{proof}

\subsection{Step IV. The weak lift and arithmetic boundedness}\label{BG-chap-assembly-iv.-the-weak-lift-and-arithmetic-boundedness}

\begin{proof}[Proof of Theorem~\ref{BG-assertion-C}]
In \hyperref[BG-chap-grade]{Arithmetic boundedness}, \hyperref[formula:C1]{(C1)} of \hyperref[res:i4-bare]{Lemma~\ref*{res:i4-bare}} pulls back only \(K_X+C\) from the input. The bare ample model retains the gap, with bare discrepancy at most one at each original prime.

Arithmetic boundedness §§\hyperref[BG-chap-grade-an-actual-birational-grade-and-a-moving-subvariety]{I.4.2}--\hyperref[BG-chap-grade-graph-orders-and-the-first-bounded-grade]{I.4.5} bound an actual birational grade by \hyperref[res:i4-grade]{Proposition~\ref*{res:i4-grade}}, giving the principal relation when every rational completion is lc. Otherwise \hyperref[BG-chap-grade-one-bounded-lc-principal-relation]{§I.4.6} uses \hyperref[res:i3-weak]{Proposition~\ref*{res:i3-weak}} in \hyperref[BG-chap-complements-a-lift-before-c]{§I.3.12} with lower B at seed \(\{1\}\) on the standard different. Use \hyperref[formula:B2]{(B2)} with its offset-one injection for \(d\ge3\), the surface seed for \(d=2\). The cone needs resolution but no induction in dimension \(d+1\).

\hyperref[BG-chap-grade-volume-by-comparison-and-projection]{§I.4.7} proves \hyperref[res:i4-volume]{Proposition~\ref*{res:i4-volume}} on volume without excluding primes for the gap-dependent index. In \hyperref[BG-chap-grade-a-zero-cycle-replacement-for-lifting-rational-chains]{§I.4.8} use lower floor fibres, II and the determinant along the entire finite correspondence. In §§\hyperref[BG-chap-grade-display-and-recovery-of-the-original-weak-prime-orders]{I.4.9}--\hyperref[BG-chap-grade-finite-tests-polarization-and-the-arithmetic-family]{I.4.10} the negative support misses all original prime tests, giving a one-dimensional system at the generic parameter for each divisible degree separately. Only finitely many model and semiample comparisons need a common open. Use effective big-boundary models by II in fixed characteristic over algebraically closed extensions and by BCHM in characteristic zero.

On each selected fibre in \hyperref[BG-chap-grade-recovering-the-field-and-spreading-all-primes]{§I.4.10.3}, both normal targets factor the same product map into a proper birational map and a finite one. Stein uniqueness in \hyperref[res:i4-recovery]{Proposition~\ref*{res:i4-recovery}} recovers the original weak model. Include the closed complements and vertical strata in the fixed-prime and growing-prime arguments. Finite disjoint union gives C at \(P_0\), with \hyperref[BG-chap-grade-log-fano-witnesses-on-the-families-of-original-weak-targets]{§I.4.12.3} retaining log Fano witnesses for B.
\end{proof}

Only at fixed data do we use §§\hyperref[BG-chap-grade-an-actual-field-consequence-for-the-last-vertical-case-of-d]{I.4.11}--\hyperref[BG-chap-grade-stronger-boundedness-on-the-rank-one-arithmetic-generic-fibre]{I.4.12.2} for arithmetic generic fibres, \hyperref[BG-chap-grade-the-horizontal-input-h-for-absolute-vanishing]{§I.4.12.1} for horizontal splitting, and \hyperref[BG-chap-fibre-g1.-statement]{G1--4 and G6} without a relative rank restriction. Regularity follows from Vanishing \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7} or is part of the auxiliary data.

\topic{14--18}{Anticanonical models over the actual generic field}
\subsection{G1. Statement}\label{BG-chap-fibre-g1.-statement}\label{BG-chap-fibre}\label{group-D.2}

\begin{proposition}[Polarized generic fibres in arbitrary relative rank]\label{res:i4-generic}
Fix positive integers \(t,n\) and \(e_0>0\). Let \(u_T:T^t\to C\) be a contraction of normal projective varieties, \(T\) klt, \(L=-K_T\) rational Cartier and relatively ample. Write \(K=k(C)\), \(s=\dim C\), \(r=t-s>0\). Assume \(k(T)/K\) regular, \(A_T(v)\ge e_0\) for every divisorial order trivial on \(K\), and \(n(K_T+\Sigma)=\operatorname{div}w\) near the generic fibre for an effective lc marking. Then in sufficiently large characteristic in terms of these data and the indicated inputs, the actual polarized generic model with its marking is bounded, with a uniformly very ample multiple of \(L_K\). In particular,
\[
                         L_K^r\le C(t,n,e_0).\tag{G1}\label{formula:G1}
\]
No relative Picard number is prescribed.
\end{proposition}
\begin{proof}
Use the localized canonical frame after dividing out a base top form. All degrees count the full arithmetic multiplicity. For a point base use Arithmetic boundedness \hyperref[BG-chap-grade-the-horizontal-input-h-for-absolute-vanishing]{§I.4.12.1} at gap \(e_0\). In the resulting polarization the marked degrees are bounded by \(n\Sigma\sim nL\), as in \hyperref[BG-chap-grade-stronger-boundedness-on-the-rank-one-arithmetic-generic-fibre]{§I.4.12.2}. In positive base dimension, regularity in the applications follows from \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7}, using \hyperref[formula:V1]{(V1)}, \hyperref[formula:V4]{(V4)} at zero and the index test for \(p>t+1\). If the full scale diverges, the scalar system of \hyperref[res:i4-arbitrary-system]{Lemma~\ref*{res:i4-arbitrary-system}} in \hyperref[BG-chap-fibre-g2.-locating-the-estimate-that-needs-a-new-argument]{G2} gives a bounded grade by \hyperref[res:i4-arbitrary-grade]{Lemma~\ref*{res:i4-arbitrary-grade}} of \hyperref[BG-chap-fibre-g3.-one-prime-bounds-the-grade]{G3}. The fibrewise degree of \hyperref[res:i4-fibre-degree]{Lemma~\ref*{res:i4-fibre-degree}} in \hyperref[BG-chap-fibre-g4.-the-degree-on-the-scalar-base-is-taken-along-the-original-fibres]{G4} then bounds the jet order by \hyperref[res:i4-full-scale]{Proposition~\ref*{res:i4-full-scale}}, a contradiction. With bounded full scale, \hyperref[res:i4-marked-polarization]{Corollary~\ref*{res:i4-marked-polarization}} of \hyperref[BG-chap-fibre-g6.-an-lc-marking-on-the-bare-ample-model]{G6} applies the recovery argument of \hyperref[res:i4-rank-one]{Proposition~\ref*{res:i4-rank-one}}.
\end{proof}

\subsection{G2. The scalar system}\label{BG-chap-fibre-g2.-locating-the-estimate-that-needs-a-new-argument}

\begin{lemma}[A scalar system without a rank restriction]\label{res:i4-arbitrary-system}
Assume the hypotheses of \hyperref[res:i4-generic]{Proposition~\ref*{res:i4-generic}} with \(s>0\). For the relative birational grade \(b\ge1\) constructed as in \hyperref[res:i4-arithmetic-grade]{Corollary~\ref*{res:i4-arithmetic-grade}} suppose along a sequence with \(s\) fixed that \(p\to\infty\) and \(b^rL_K^r\to\infty\). Then \(r>1\) and on a subsequence a scalar system of grade \(a=O(b)\) has field \(K_1/K\) of transcendence degree \(0<j<r\), with \(K_1/K\) and \(k(T)/K_1\) regular. After base twisting and multiplication its image \(B\to C\) has absolute jets through \(l\to\infty\) on a dense open. The estimates \hyperref[formula:G2]{(G2)} hold and eventually no prime of the normalized graph dominating \(B\) is exceptional over \(T\), also after small rational factorialization.
\end{lemma}
\begin{proof}
Apply §§\hyperref[BG-chap-grade-diagonal-trace-over-separable-scalar-extensions]{I.4.11.2}--\hyperref[BG-chap-grade-excluding-divergence-by-relative-rank-one]{I.4.11.5} up to the rank-one argument. We specify the outputs and the hypotheses needed here.

\begin{itemize}
\tightlist
\item
  The diagonal calculation of \hyperref[res:i4-arithmetic-grade]{Corollary~\ref*{res:i4-arithmetic-grade}} and the argument of \hyperref[res:i4-arithmetic-system]{Proposition~\ref*{res:i4-arithmetic-system}} with actual sections, geometric integrality and the localized absolute Cartier operator give \(r>1\) and, on a subsequence, a scalar system of grade \(a=O(b)\) with field \(K_1/K\) of transcendence degree \(0<j<r\). Both \(K_1/K\) and \(k(T)/K_1\) are regular. On the normalized generic graph fibre \(U\) over \(K_1\) the pulled class \(P\) satisfies \(b^{r-j}P^{r-j}=O(1)\), with bounded free grade-\(b\) image degree. The scalar columns generate relative jets through \(l\to\infty\) on a dense open of their image.
\item
  As in the argument of \hyperref[res:i4-absolute-jets]{Lemma~\ref*{res:i4-absolute-jets}} in \hyperref[BG-chap-grade-excluding-divergence-by-relative-rank-one]{§I.4.11.5}, twisting and multiplying by base coordinates through degree \(l\) gives a \(k\)-system of \(aL+u_T^*A_0\), \(A_0\) Cartier on \(C\), generating absolute jets through \(l\). Its image \(B\to C\) has field \(K_1\), dimension \(s+j\). These operations and birational base modifications leave \(U\) unchanged.
\item
  The arguments of \hyperref[res:i4-regular]{Lemma~\ref*{res:i4-regular}} and \hyperref[res:i4-scale-comparison]{Lemma~\ref*{res:i4-scale-comparison}} in Arithmetic boundedness §§\hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{I.4.4.1} and \hyperref[BG-chap-grade-uniform-comparison-before-bounding-the-grade]{I.4.11.4} give a bounded smooth model \(W/K_1\) with SNC signed crepant marking from the given \(n\)-principal marking and with the free grade-\(b\) hyperplane. For \(0\le D\sim_{\mathbb Q}a'L_K\), the trace of its pullback on \(W\) has auxiliary degree \(O(a'/b)\) by \hyperref[formula:C7]{(C7)}. Thus \hyperref[formula:11.1]{(11.1)} with gap \(e_0\) and the order bound give \[A_T(v)\ge\eta A_W(v),\qquad
           v(D)\le C_0(a'/b) A_W(v)
                           \qquad(v\text{ trivial on }K_1) .\tag{G2}\label{formula:G2}\] This includes every zero place trivial on \(K_1\). Both bounds persist by crepant pullback on a small model.
\item
  At any horizontal graph prime exceptional over \(T\) and dominating \(B\), \hyperref[res:i4-graph]{Lemma~\ref*{res:i4-graph}} of \hyperref[BG-chap-grade-the-graph-estimate]{§I.4.5.1} bounds the fixed order below by \(lA_T(v)/(2(s+j))\), while \hyperref[formula:G2]{(G2)} bounds a nonzero product column above by \(C_0(a/b)A_W(v)\), since the base factors are units. This excludes such primes eventually, also after small rational factorialization.
\end{itemize}

These tests use the given principal marking, the bare gap and the rational Cartier polarization. Rational factoriality will first be needed for almost holomorphicity in \hyperref[BG-chap-fibre-g4.-the-degree-on-the-scalar-base-is-taken-along-the-original-fibres]{G4}.
\end{proof}

\subsection{G3. One prime bounds the grade}\label{BG-chap-fibre-g3.-one-prime-bounds-the-grade}

\begin{lemma}[Bounding the grade from one horizontal prime]\label{res:i4-arbitrary-grade}
Along the subsequence in \hyperref[res:i4-arbitrary-system]{Lemma~\ref*{res:i4-arbitrary-system}}, the induced marking on the normalized generic scalar graph fibre \(U\) is effective and nonzero. A component gives \hyperref[formula:G3]{(G3)}, bounding both grades \(b,a\).
\end{lemma}
\begin{proof}
By the horizontal exclusion of \hyperref[res:i4-arbitrary-system]{Lemma~\ref*{res:i4-arbitrary-system}}, the closure in the normalized graph of each prime of \(U\) represents a prime of \(T\). Thus \(\Sigma_U=P+\operatorname{div}_U(w)/n\ge0\) for the original principal function \(w\). On a common graph with the grade-\(b\) image the pullback of \(bP\) dominates the free birational hyperplane by Arithmetic boundedness \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1}. Thus \(P\) is big, and \(r-j>0\) gives \(\Sigma_U\ne0\). At a component \(v\), \(A_T(v)=1\). Apply \hyperref[formula:G2]{(G2)} to \(D=\Sigma|_{T_K}\) to get \[1/n\ \le\ v(\Sigma)\ \le\ (C_0/b)A_W(v)
                     \ \le\ C_0/(b\eta).\tag{G3}\label{formula:G3}\] This bounds \(b\), hence \(a\).
\end{proof}

\subsection{G4. The degree on the scalar base is taken along the original fibres}\label{BG-chap-fibre-g4.-the-degree-on-the-scalar-base-is-taken-along-the-original-fibres}

\begin{lemma}[Degree along the original fibres]\label{res:i4-fibre-degree}
After small rational factorialization and flattening, the scalar map of \hyperref[res:i4-arbitrary-system]{Lemma~\ref*{res:i4-arbitrary-system}} is almost holomorphic with normalized graph \(T'\xleftarrow{\pi}R\xrightarrow{v}Z\). Here \(Z\) is a smooth projective model of \(B\) over \(k\) with a morphism \(g:Z\to C\), and \(v\) has fibre dimensions at most \(r-j\). The functional \(\beta\) of \hyperref[formula:G4]{(G4)} is nonnegative on effective divisors, vanishes on principal divisors and Cartier pullbacks from \(C\), and is positive on the pulled scalar hyperplane \(M\). Each prime of positive degree is dominated by a \(\pi\)-nonexceptional prime.
\end{lemma}
\begin{proof}
Take a small rational factorialization \(T'\to T\), with pullback \(L'\) and map \(u':T'\to C\). By \hyperref[res:i4-arbitrary-system]{Lemma~\ref*{res:i4-arbitrary-system}} of \hyperref[BG-chap-fibre-g2.-locating-the-estimate-that-needs-a-new-argument]{G2} and Arithmetic boundedness \hyperref[BG-chap-grade-projection-to-the-scalar-base]{§I.4.7.3} the scalar map is almost holomorphic. Indeed subtracting the pullback of the pushforward of a relatively ample graph divisor gives a relatively ample exceptional divisor, nonpositive by negativity. Its support contains every contracted curve and misses the generic fibre over \(B\). Connectedness and normality give the isomorphism there.

Resolve \(B\), flatten the fibre closures in \(T'\) by the Hilbert graph construction in \hyperref[BG-chap-grade-projection-to-the-scalar-base]{§I.4.7.3} and resolve again, calling the resulting smooth projective base \(Z\). Put \(g:Z\to C\) for the morphism, and \(M\) for the pulled hyperplane class of the scalar system. Use the normalized graph \(T'\xleftarrow{\pi} R\xrightarrow{v}Z\). Thus \[
       u'\pi=gv,\qquad
       \dim v^{-1}(z)\le r-j
\] by flatness of the universal family, properness and finiteness of normalization. For very ample Cartier \(H\) on \(T'\) and \(J\) on \(C\) take \[\beta(D)=(\pi^* H)^{r-1}
                              (\pi^*u'^*J)^s\,v^*D .\tag{G4}\label{formula:G4}\] This is nonnegative on effective divisors and vanishes on principal divisors and Cartier pullbacks from \(C\), since \(J^s\) already has top degree there. A prime of positive degree has a nonexceptional component over it by projection, dominating it by the fibre bound. The graph projection is an isomorphism over the generic point of its image prime on \(T'\). Also \(\beta(M)>0\). As \(j>0\), a general hyperplane meets the good open of the generic image fibre in a divisor. Its pullback pushes to a divisor on \(T'\) with a component dominating \(C\), of positive degree against \(H^{r-1}u'^*J^s\).
\end{proof}

\begin{lemma}[Generation along the generic scalar fibre]\label{res:i4-scalar-generation}
With the grades bounded as in \hyperref[res:i4-arbitrary-grade]{Lemma~\ref*{res:i4-arbitrary-grade}}, one rational \(\tau>0\) works along the sequence for the following tests. For the effective fixed divisor \(D_2\) below, \((T',\tau D_2)\) has positive log discrepancies at all divisorial orders trivial on \(k(Z)\). For \(N=-\tau M+g^*A_1\) with \(A_1\) sufficiently positive on \(C\), a Cartier multiple of \(v^*N-\pi^*(K_{T'}+\tau D_2)\) is generated along the generic fibre over \(Z\).
\end{lemma}
\begin{proof}
On the graph of \hyperref[res:i4-fibre-degree]{Lemma~\ref*{res:i4-fibre-degree}}, for an original scalar column write \(D_0\sim aL'+u'^*A_0\) for its effective divisor and \(M_0\) for its corresponding hyperplane on \(Z\). Set \[
                   D_1=\pi_*v^*M_0,\qquad D_2=D_0-D_1\ge0 .
\] The inequality is the fixed-part comparison, and these degrees are rational Cartier on \(T'\). Choose a single rational \(\tau>0\) on the sequence with \(\tau a<1\) and \(\tau C_0a/b<\eta\), using \hyperref[res:i4-arbitrary-grade]{Lemma~\ref*{res:i4-arbitrary-grade}} of \hyperref[BG-chap-fibre-g3.-one-prime-bounds-the-grade]{G3}. Then \(K_{T'}+\tau D_2\) has klt horizontal discrepancy tests above the generic point of \(Z\), by \hyperref[formula:G2]{(G2)}. In this computation a column is viewed as a section over \(K\), and factors from the base are units. For \(A_1\) sufficiently positive on \(C\) put \[
 N=-\tau M+g^*A_1 .
\] In the line-bundle calculation one has \[
\begin{aligned}
 v^*N-\pi^*(K_{T'}+\tau D_2)
  \sim_{\mathbb Q}{}&
       \pi^*\!\big((1-\tau a)L'+u'^*(A_1-\tau A_0)\big)\\
       &+\tau(\pi^*D_1-v^*M_0).
\end{aligned}
\] The first term is semiample since it comes from a relatively ample class on \(T\) with a sufficiently positive base twist. The second is effective by negativity over \(T'\), exceptional over \(T'\), and misses the generic fibre over \(Z\). A Cartier multiple of the sum is generated along this fibre.
\end{proof}

\begin{lemma}[Negative canonical degree in the Frobenius tower]\label{res:i4-scalar-tower}
For each fixed input of \hyperref[res:i4-scalar-generation]{Lemma~\ref*{res:i4-scalar-generation}}, the purely inseparable tower \(Z\xrightarrow{\alpha_i}Z_i\xrightarrow{\rho_i}Z^{(q)}\) below, \(q=p^i\), satisfies \(\limsup_i\beta(\alpha_i^*K_{Z_i})/q\le-\tau\beta(M)<0\).
\end{lemma}
\begin{proof}
Apply \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=7}{LB, Construction--Proposition 3.2(1)} and \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=20}{Set-ups 4.1(2), 4.2--4.3 and Proposition 4.4}. Take \(P=c=0\). Regularity gives algebraic closure of \(K_1\) in \(k(T)\). Resolve the effective pair on the projective total space, using the generic coefficient and generation tests of \hyperref[res:i4-scalar-generation]{Lemma~\ref*{res:i4-scalar-generation}} and the positive-degree test of \hyperref[res:i4-fibre-degree]{Lemma~\ref*{res:i4-fibre-degree}}. For the purely inseparable factorization \(Z\xrightarrow{\alpha_i}Z_i\xrightarrow{\rho_i} Z^{(q)}\) of relative Frobenius, \(q=p^i\), this gives \[\kappa_i=\beta(\alpha_i^*K_{Z_i}),\qquad
      \limsup_{i\to\infty} \kappa_i/q
                     \le\beta(N)=-\tau\beta(M)<0 .\tag{G5}\label{formula:G5}\]
\end{proof}

\begin{lemma}[Curve degrees from base and fibre cuts]\label{res:i4-scalar-cuts}
For each sufficiently large \(i\) in \hyperref[res:i4-scalar-tower]{Lemma~\ref*{res:i4-scalar-tower}}, the cuts of \hyperref[formula:G4]{(G4)} give a cycle on \(Z_i\) in the smooth locus of respective \(K_{Z_i}\)- and \(\rho_i^*M^{(q)}\)-degrees \(\kappa_i\) and \(q\beta(M)\), counting full degrees. Each nonconstant image curve meets the prescribed open over the jet locus.
\end{lemma}
\begin{proof}
For each sufficiently large \(i\), cut by \(s\) general base members of \(J\) and \(r-1\) general \(H\)-members on \(T'\). The exceptional image of \(\pi\) and the image of \(v^{-1}\alpha_i^{-1}(\operatorname{Sing} Z_i)\) have dimension at most \(t-2\) by normality, finiteness and the fibre bound. The cuts miss both. Indeed the base cuts avoid nondominant components, and dominant ones have general fibre dimension at most \(r-2\). Likewise every curve component meets the prescribed good open, including the jet condition, since its complement has dimension at most \(t-1\). Map the lifted cycle to \(Z_i\), counting full degrees. Its nonconstant images lie in the smooth locus, so canonical pullback agrees there with Cartier pullback. The respective \(K_{Z_i}\)- and \(\rho_i^*M^{(q)}\)-degrees are \(\kappa_i,q\beta(M)\), with constant images contributing zero.
\end{proof}

\begin{proposition}[The jet bound in arbitrary relative rank]\label{res:i4-full-scale}
In the divergent case of \hyperref[res:i4-arbitrary-system]{Lemma~\ref*{res:i4-arbitrary-system}}, \hyperref[res:i4-scalar-tower]{Lemma~\ref*{res:i4-scalar-tower}} forces \(l\le(s+j+1)/\tau\). Thus under the hypotheses of \hyperref[res:i4-generic]{Proposition~\ref*{res:i4-generic}} with \(s>0\) the full scale \(b^rL_K^r\) is bounded for sufficiently large \(p\), giving \hyperref[formula:G1]{(G1)}.
\end{proposition}
\begin{proof}
Use \hyperref[res:i4-scalar-cuts]{Lemma~\ref*{res:i4-scalar-cuts}}. For \(\kappa_i<0\) some image curve \(D_i\) has negative canonical degree and \[
       \frac{\rho_i^*M^{(q)}\cdot D_i}{-K_{Z_i}\cdot D_i}
                    \le \frac{q\beta(M)}{-\kappa_i} .
\] Indeed keep only negative canonical degrees for the denominator and use nonnegativity of the numerator. Apply \href{https://arxiv.org/pdf/2509.08065v2\#page=1}{Jovinelly--Lehmann--Riedl, Theorem 1.1} with this nef Cartier class at a closed point of \(D_i\) over the jet open where the modification of \(B\) is an isomorphism. The rational curve so obtained has nonconstant image in \(B^{(q)}\), since \(\rho_i\) is finite and this image passes through the indicated open. Its hyperplane degree there is at least \(l\) by the jet test and is at most \[
                      (s+j+1)q\beta(M)/(-\kappa_i).
\] For the lower bound one uses a hyperplane vanishing through order \(l-1\) and with leading degree \(l\) nonzero in the initial cone of the curve. The finite projection can only increase the corresponding degree upstairs. Let \(i\to\infty\) for this fixed input. By \hyperref[formula:G5]{(G5)}, \(l\le(s+j+1)/\tau\), contradicting \(l\to\infty\) in the original sequence.

This bounds the full scale \(b^rL_K^r\) and proves \hyperref[formula:G1]{(G1)} since \(b\ge1\).
\end{proof}

\subsection{G6. Recovery of the polarized model}\label{BG-chap-fibre-g6.-an-lc-marking-on-the-bare-ample-model}
\begin{corollary}[Recovery from bounded full scale]\label{res:i4-marked-polarization}
Under the hypotheses of \hyperref[res:i4-generic]{Proposition~\ref*{res:i4-generic}} with \(s>0\), the full-scale bound of \hyperref[res:i4-full-scale]{Proposition~\ref*{res:i4-full-scale}} gives a uniformly very ample Cartier multiple of \(L_K\) and bounded projective presentations of the marked generic models over \(K\).
\end{corollary}
\begin{proof}
Apply the recovery argument of \hyperref[res:i4-rank-one]{Proposition~\ref*{res:i4-rank-one}} in \hyperref[BG-chap-grade-stronger-boundedness-on-the-rank-one-arithmetic-generic-fibre]{§I.4.12.2} to this bare ample generic model. At full scale use \hyperref[formula:11.1]{(11.1)} with \(K_1=K\) and the fixed marking. Testing at a component of \(\Sigma_K\) of coefficient at least \(1/n\) bounds \(b\) as in \hyperref[formula:G3]{(G3)}. The projection count over \(K\) uses the actual diagonal over \(k(T)\). The signed completion, prime-test identification, finite separable extension and descent of the Cartier and very ample tests there use ampleness on this fibre and the bounded data just obtained, independently of relative rank. More precisely \hyperref[formula:G2]{(G2)} at full scale is \hyperref[formula:11.1]{(11.1)} with the prescribed tensor, and \hyperref[formula:G1]{(G1)} together with the bounded grade gives the bounded degree of the birational image used in \hyperref[BG-chap-grade-stronger-boundedness-on-the-rank-one-arithmetic-generic-fibre]{§I.4.12.2}. All subsequent prime comparisons are on this same actual generic model.
\end{proof}

In the lower-dimensional application in \hyperref[BG-chap-dfield-base-tower-bt3.-bare-gap-on-the-arithmetic-generic-fibre]{BT3}, a bounded-index marking when \(\dim C>0\) is supplied by \hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4} in total dimension at most \(d-1\) for the zero boundary near one closed point. The neighbourhood contains the generic point. In the ambient application \hyperref[BG-chap-poles-p3.-actual-field-consequences]{P3} uses the marking of \hyperref[formula:P1]{(P1)} and the gap of \hyperref[formula:P2]{(P2)} directly.

\clearpage
\section{Bounded lc complements and the proof of Theorem B}\label{rev:I5}\markright{I.5\enspace Bounded lc complements}
We first work over a neighbourhood of a point and keep track of an lc
place. To finish the projective assertion, we pass to a Mori fibre space
and compare the discriminant and moduli parts over all birational models
of its base. Theorem~\ref{BG-assertion-C} is available at the same prime cutoff for every gap.
In Theorem~\ref{BG-assertion-B} only the reduced horizontal gap and generic index enter the further prime exclusions. The final index may depend on the original seed.

\topic{1--4}{Horizontal coefficients and local complements}
\subsection{Horizontal coefficients by induction on total dimension}\label{BG-chap-complements-horizontal-coefficients-by-induction-on-total-dimension}

\begin{theorem}[Finiteness of horizontal coefficients]\label{res:i5-horizontal}
Fix a rational DCC set \(I\subset[0,1]\). In total dimension \(m\) we have the following implication. \[\begin{gathered}
  V^m\to Z\text{ a contraction},\quad (V,D)\ {\rm lc},\quad
  K_V+D\sim_{\mathbb Q,Z}0,\qquad D\text{ with coefficients in }I\\
  \Longrightarrow\quad
  \text{the coefficients of primes dominating }Z\text{ lie in a finite set.}
 \end{gathered}\tag{B3}\label{formula:B3}\] The set is uniform over all fields and bases in \hyperref[BG-chap-complements-target-dependencies-and-order]{§I.3.10}. Assuming the model package and bare C through \(m\), we prove this for \(m<d\) and for \(m=d\) with \(V\) of Fano type over \(Z\). The general case in dimension \(d\) likewise follows with the threshold model below.\prooflater{i5-horizontal}
\end{theorem}

In relative dimension one the actual generic curve is normal projective with constants \(K=k(Z)\). The total canonical class restricts to its canonical class up to a base frame by localization of the dualizing complex over the smooth generic base. Its degree is \(2h^1(\mathcal O)-2\) by duality and Riemann--Roch. Thus for nonempty horizontal marking the sum of coefficients weighted by the full closed point degrees is two. The positive minimum bounds counts and weights. Fixing them and making all entries nondecreasing by subsequence excludes a strictly increasing entry. This starts \(m=1\), as relative dimension zero has no horizontal primes. By DCC it always suffices to exclude a strictly increasing sequence.

\begin{lemma}[A crepant dlt modification]\label{res:i5-dlt}
Under the model and resolution inputs of \hyperref[BG-chap-complements-target-dependencies-and-order]{§I.3.10}, a rational lc pair \((V,D)\) of dimension at most \(d\) admits a projective \(\mathbb Q\)-factorial crepant dlt modification extracting only zero places.
\end{lemma}
\begin{proof}
On a marked blowup resolution \(h:W\to V\) take \(F\) exceptional positive on every exceptional prime with \(-F\) relatively ample as in \hyperref[BG-chap-effective]{effective models}, allowing \(F=0\) with no exceptionals. Write
\[
 \Lambda=D^{\rm str}+\sum_{E\ {\rm exceptional}}E,\qquad
 K_W+\Lambda=h^*(K_V+D)+J,\qquad J=\sum A_{V,D}(E)E\ge0 .
\]
Represent \(-F+\delta\lfloor\Lambda\rfloor\), relatively ample for small \(\delta>0\), by a diluted transverse effective \(A\) up to base twist. Then \(Q=A-\delta\lfloor\Lambda\rfloor\) is relatively ample with \(\Lambda+tQ\) klt for small \(t>0\), even for non-Cartier strict floor downstairs.

Take a strict rationally factorial klt model \(W\dashrightarrow Y\) over \(V\) for this birational big adjoint. The transform of \(J-tF\) is exceptional relatively nef, hence nonpositive, so for small \(t\) only zero places survive among the exceptional primes. The restored marking is effective crepant. With graph projections \(u,v\) to \(W,Y\), model comparison and negativity over \(Y\) give
\[
 u^*J\ge t(v^*Q_Y-u^*Q)\ge0.
\]
At every zero place \(w\) of \((V,D)\), \(0\le A_{W,\Lambda}(w)=-w(J)\). Choose \(l\) with \(lQ\) very ample over \(V\) and \(lQ_Y\) Cartier. Locally over \(V\) push an embedding system for \(lQ\) to \(Y\). Its minimum order at \(w\) is \(l\,w(v^*Q_Y-u^*Q)=0\) by freeness on \(W\), so some section is a unit at the centre on \(Y\). Thus the inverse map is regular there. On the normalized graph every contracted curve over smooth \(W\) lies in an exceptional divisor by the ample pushdown argument of \hyperref[BG-chap-complements-a-lift-before-c]{§I.3.12}. Each such divisor is exceptional over \(Y\) since the model extracts nothing. Hence on the open where the graph is isomorphic to \(Y\) the projection to \(W\) is also locally an isomorphism by connectedness and normality. As \(w(J)=0\), the restored marking agrees there with \(\Lambda\), giving SNC at generic lc centres and hence dlt.
\end{proof}

\begin{lemma}[Preserving a coefficient in the Mori program]\label{res:i5-reduction}
Assume \hyperref[formula:B3]{(B3)} through \(m-1\) for all rational DCC sets. Under the model hypotheses of \hyperref[res:i5-horizontal]{Theorem~\ref*{res:i5-horizontal}}, a failure of horizontal finiteness in dimension \(m\) for a fixed rational DCC set \(I\) gives a sequence of \(\mathbb Q\)-factorial klt pairs on Mori fibre spaces \(W\to T\) of Fano type over \(T\), with relatively rationally trivial adjoints. The surviving coefficients belong to \(I\) and one horizontal coefficient increases strictly.
\end{lemma}
\begin{proof}
In a violating sequence fix a horizontal prime \(P\) with strictly increasing coefficient below one. Shrink about the generic point of \(Z\), removing vertical components and images of vertical zero primes on a fixed resolution, and shrinking again after modification. If the pair is non-klt take the dlt modification of \hyperref[res:i5-dlt]{Lemma~\ref*{res:i5-dlt}} with \(F\) its full floor. Otherwise take a small rational factorialization and \(F=P\). Write \(X,D\) for the new crepant pair. For rational \(0<\epsilon<\operatorname{coeff}_P D\), \(D-\epsilon F\) is klt and its adjoint, relatively equivalent to \(-\epsilon F\), is not pseudo-effective by an ample power on the actual generic fibre. For \(V\) of Fano type over \(Z\), \hyperref[res:i3-extract]{Lemma~\ref*{res:i3-extract}} in \hyperref[BG-chap-complements-marked-adjunction-and-transport]{§I.3.11} gives the same for \(X\). Set \(Y=X,\ Z_1=Z\), with \(F_Y\) horizontal, omitting \hyperref[formula:B3a]{(B3a)} and the following extraction.

For general \(V\), add \(tH\) for an ample Cartier class, taking a diluted effective representative by \hyperref[formula:D4]{(D4)} so that the pair stays klt through a parameter with ample adjoint. Let \(t_0>0\) be the first pseudo-effective parameter. By A for this big-boundary pair take a strict rationally factorial good model \(Y\) with contraction \(Y\to Z_1\) over \(Z\). The relative dimension over \(Z_1\) is positive, since a big output and an effective graph difference would give bigness at the threshold.

The full marking stays crepant. On the graph \(X\xleftarrow a M\xrightarrow b Y\), strict model comparison after cancelling its principal expression and negativity for the ample source class give
\[
 \epsilon(b^*F_Y-a^*F)\ge t_0(b^*H_Y-a^*H)\ge0 .\tag{B3a}\label{formula:B3a}
\]
The first inequality is strict on contracted primes. Since \(H_Y\) remains big over \(Z\) by inclusion of sections, hence big over \(Z_1\), so is \(\epsilon F_Y\sim_{\mathbb R,Z_1}t_0H_Y\). The klt relatively trivial marking \(D_Y-\epsilon F_Y+t_0H_Y\) gives Fano type over \(Z_1\) by replacing a small fraction of its big boundary by the effective part of a Kodaira decomposition and approximating rationally.

For \(F=P\), \hyperref[formula:B3a]{(B3a)} prevents loss of \(P\). Otherwise if contracted it has centre in \(F_Y\). For small \(\delta>0\) the pair with \(D_Y-\delta F_Y\) is klt by decreasing the klt threshold boundary then interpolating with the full lc marking. Its discrepancy at \(P\) is \(1-\operatorname{coeff}_P D+\delta\operatorname{ord}_P F_Y\in(0,1]\). Extract only \(P\), restoring its original coefficient by crepancy. The strict transform of \(F_Y\) meets \(P\) over its generic centre, which dominates \(Z\), since subtracting the positive multiple of \(P\) from the pullback makes it relatively ample by rational factoriality of \(Y\) and negativity.

\textbf{The non-klt case.} If \(P\) meets a floor over the generic point of \(Z\) infinitely often, even on the extraction, pass to those terms. By rational factoriality there is an intersection prime on the normalized floor dominating \(Z\), hence also its finite Stein base. Adjunction is lc and relatively rationally trivial there, and \hyperref[formula:B1]{(B1)} gives a strictly increasing coefficient on a subsequence, contrary to lower \hyperref[formula:B3]{(B3)}. Thus after discarding finitely many terms retain \(P\) disjoint from the floor over that generic point.

Run the \(K_Y+D_Y-\epsilon F_Y\) program over \(Z_1\). Fano type and a horizontal component of \(F_Y\) give a Mori endpoint \(g:W\to T\). The full marking stays crepant. Positive ray degree preserves the last floor component, and loss of \(P\) would force a meeting by a covering contracted curve. A meeting over the generic point of \(Z\) at any step for infinitely many terms would give the same adjunction contradiction by choosing one such step per term. As the final floor sum is relatively ample, no positive-dimensional fibre of \(P\to T\) remains over the generic point of \(Z\). Dimension forces \(P\) to dominate \(T\) and \(g\) to have relative dimension one, already excluded.

\textbf{The klt case.} The same program with \(F_Y=P_Y\) preserves \(P\) by positivity, with full marking crepant klt. At the Mori endpoint \(P\) is relatively ample, so the lowered pair gives Fano type over \(T\).
\end{proof}

\begin{lemma}[Specialization over a positive-dimensional base]\label{res:i5-specialize}
Assume \hyperref[formula:B3]{(B3)} through \(m-1\) for all rational DCC sets. In dimension \(m\) it holds for \(\mathbb Q\)-factorial klt pairs of Fano type over \(T\) when \(\dim T>0\).
\end{lemma}
\begin{proof}
Suppose a horizontal coefficient increases strictly. On the smooth open choose a prime \(D_0\) whose generic point avoids all vertical images, a closed point for a curve. Shrink there. The lc threshold \(\tau>0\) of \(g^*D_0\) is a rational minimum by resolution. Retain or extract one computing prime \(S\) dominating \(D_0\) by \hyperref[BG-chap-complements-marked-adjunction-and-transport]{§I.3.11}, preserving relative Fano type and the crepant threshold marking.

Run the program over \(T\) for the sum \(J\) of the remaining fibre components over \(D_0\). Effectivity preserves \(S\) and excludes a Mori endpoint. Horizontal primes survive since the program is supported over \(D_0\). The semiample output \(J'\) vanishes near \(\eta_{D_0}\). Indeed sections of a generated multiple are base functions by the projective generic fibre, regular at \(D_0\) by their order on \(S\), so cannot generate at any remaining component. Thus \(S\) supports the whole Cartier pullback. Every horizontal prime meets it over \(\eta_{D_0}\) by properness. Adjunction on \(S^\nu\) is relatively trivial over the finite Stein base, with only \(S\) vertical in the ambient marking. Hence \hyperref[formula:B1]{(B1)} uses the original DCC set irrespective of fibre multiplicity. The intersection prime for the increasing mark dominates that base, even for inseparable Stein extension, again contradicting lower \hyperref[formula:B3]{(B3)}. Only rank one over a point remains.
\end{proof}

\subsection{The rank-one case and exceptional gap}\label{BG-chap-complements-the-rank-one-case-and-exceptional-gap}

In dimension one a divisor with coefficients in \(I\) is already lc. For an exceptional pair on \(\mathbb P^1\) with \(N\) nef the largest possible coefficient in any completion is \(2-\sum_{i\ne j} b_i\), putting the residual degree at a largest mark \(j\). The empty marking is never exceptional. By exceptionality the sums \(\sum_{i\ne j}b_i\) exceed one and form a DCC set by the bounded count in \hyperref[BG-chap-complements-target-dependencies-and-order]{§I.3.10}, giving a uniform gap. All prime orders are points. Take \(m\ge2\) in the threshold and rank-one arguments.

\begin{lemma}[A uniform threshold below one]\label{res:i5-threshold}
Fix a rational DCC set \(I\subset[0,1]\) and assume \hyperref[formula:B3]{(B3)} through \(m-1\) for all such sets. In dimension \(m\) there is \(\eta_0(I)>0\) such that, for \(\mathbb Q\)-factorial klt \(X\) and \(C\ge0\) with coefficients in \(I\), lc of \((X,(1-\eta_0)C)\) implies lc of \((X,C)\).
\end{lemma}
\begin{proof}
Otherwise take thresholds \(t_i<1\) increasing strictly to one. A prime already on \(X\) cannot compute a threshold below one because coefficients are at most one. Extract a single computing prime \(S\) using the slightly lowered klt pair. Its restored boundary is \(S+t_i C^{\rm str}\). Since \(-S\) is relatively ample and \[
        C^{\rm str}=h^*C-\operatorname{ord}_S(C)S,\qquad
        \operatorname{ord}_S(C)>0 ,
\] some strict component meets \(S\) over the generic point of its image. The normalization of \(S\) has lc adjunction relatively rationally trivial over the Stein factor of that image. The coefficients \(t_i b\) lie in a fixed DCC set and the participating positive one strictly increases along a subsequence. Formula \hyperref[formula:B1]{(B1)} contradicts lower \hyperref[formula:B3]{(B3)}. No closed-centre restriction or local ACC over residue fields is needed.
\end{proof}

\begin{lemma}[At most one small discrepancy per completion]\label{res:i5-two}
Fix \(m\ge2\) and a rational DCC set \(I\subset[0,1]\). Assume \hyperref[formula:B3]{(B3)} through \(m-1\) for all rational DCC sets. For exceptional Fano type pairs with \(N\) nef and coefficients in \(I\), each completion has at most one divisorial order of log discrepancy below a uniform \(\eta(I)>0\). If one discrepancy tends to zero, a subsequence gives rank-one \(\mathbb Q\)-factorial Fano type models with klt markings \(C+tS\) of rationally trivial adjoint, \(S\) prime outside \(C\), coefficients of \(C\) in \(I\) and \(t\to1\) from below.
\end{lemma}
\begin{proof}
Let \((X,B)\) be exceptional of Fano type with \(N\) nef and coefficients in the rational DCC set \(I\). Suppose in a sequence of completions \(\Psi\) that \(h=1\) or \(2\) distinct orders have discrepancies \(a_i>0\) tending to zero. Pass to small rational factorializations, preserving completion spaces, and retain or extract just these orders \(S_i\) by \hyperref[BG-chap-complements-marked-adjunction-and-transport]{§I.3.11}. On the Fano type model \(f:Y\to X\), writing \(C\) for the strict boundary off these primes, we have \[
 \Psi_Y\ge C+\sum(1-a_i)S_i,\qquad
 K_Y+C+\sum S_i\ge f^*(K_X+B).
\] Run the negative adjoint program for \(C+\sum S_i\). The crepant completion dominates this marking scaled by \(1-\max a_i\) throughout. The threshold test of \hyperref[res:i5-threshold]{Lemma~\ref*{res:i5-threshold}} for \(I\cup\{1\}\) makes all rounded pairs lc for late terms, so every \(S_i\) survives. A nef output gives a completion with a zero place by \hyperref[BG-chap-complements-marked-adjunction-and-transport]{§I.3.11}, violating exceptionality.

At the Mori endpoint \(W\to T\) the rounded adjoint has positive degree on the ray and the unrounded one nonpositive by the completion on a moving fibre curve. The crepant klt completion dominates the unrounded marking, which is thus klt. Interpolate to degree zero at a rational parameter, retaining positive weight on this klt end, and descend numerically to get \[
 K_W+C+\sum(1-a'_i)S_i\sim_{\mathbb Q,T}0,\qquad a'_i=\lambda a_i,\quad 0<\lambda\le1.
\] At least one \(S_i\) is horizontal by the degree change. Fix such a label on a subsequence and take the deficits strictly decreasing together, giving a single DCC set. \hyperref[res:i5-specialize]{Lemma~\ref*{res:i5-specialize}} in \hyperref[BG-chap-complements-horizontal-coefficients-by-induction-on-total-dimension]{§I.5.1} forces \(T\) a point.

For \(h=2\) both primes are ample. Relabel with \(S_1\equiv cS_2\), \(0<c\le1\) rational. The marking \(C+S_1+(1-a'_2-ca'_1)S_2\) is effective lc for late terms by the rounded pair and has rationally trivial adjoint by descent. The primes meet since \(m\ge2\), and the last coefficient approaches one from below. After taking this coefficient strictly increasing, adjunction on \(S_1^\nu\) and \hyperref[formula:B1]{(B1)} contradict lower \hyperref[formula:B3]{(B3)}. Thus some \(\eta(I)>0\) allows at most one discrepancy below \(\eta(I)\) per completion.
\end{proof}

\begin{proposition}[A uniform gap for exceptional completions]\label{res:i5-gap}
Under the hypotheses of \hyperref[res:i5-two]{Lemma~\ref*{res:i5-two}} and bare C in dimension \(m\), every completion of every such exceptional pair is \(e(I)\)-lc for some uniform \(e(I)>0\).
\end{proposition}
\begin{proof}
A rank-one rationally factorial klt Fano type pair \(W,C+tS\) with rationally trivial adjoint and prime \(S\) outside \(C\) is exceptional, since an effective rationally trivial increment is zero. For a sequence with the other coefficients in a fixed rational DCC set and \(t<1\) strictly increasing to one, adjoin these \(t\) to that set. By \hyperref[res:i5-two]{Lemma~\ref*{res:i5-two}} only \(S\) can have small discrepancy for late terms. Its bare discrepancy is one, giving a uniform bare gap by effectivity. Rank one and Fano type make \(-K_W\) ample.

At any such bare gap C gives a bounded very ample \(H\). General complete intersection curve adjunction in the smooth locus and the finitely many Hilbert polynomials bound the integer \[
 -K_W H^{m-1}=\sum c_j H^{m-1}C_j+tH^{m-1}S .
\] The positive minimum bounds counts and positive integral weights. Fix them and the left side and take all \(c_j\) nondecreasing, contradicting strict increase of \(t\). This excludes the remaining \(h=1\) endpoint of \hyperref[res:i5-two]{Lemma~\ref*{res:i5-two}}.
\end{proof}

\begin{proof}[Proof of {\hyperref[res:i5-horizontal]{Theorem~\ref*{res:i5-horizontal}}}]\phantomsection\label{prf:i5-horizontal}
After the curve case, \hyperref[res:i5-reduction]{Lemma~\ref*{res:i5-reduction}} and \hyperref[res:i5-specialize]{Lemma~\ref*{res:i5-specialize}} reduce the induction to rank one over a point. Apply the gap of \hyperref[res:i5-gap]{Proposition~\ref*{res:i5-gap}} to the sole completion of any rank-one klt rationally trivial pair in \hyperref[BG-chap-complements-horizontal-coefficients-by-induction-on-total-dimension]{§I.5.1}. Bare C and the same degree equality now exclude every strictly increasing sequence, whatever its limit. This closes \hyperref[formula:B3]{(B3)}, using unrestricted adjunction inputs only in strictly lower dimension.
\end{proof}

\begin{corollary}[Positive horizontal discrepancies]\label{res:i5-positive}
On a \(\mathbb Q\)-factorial Fano type model over \(Z\) as in \hyperref[formula:B3]{(B3)}, there is a uniform lower bound for the positive discrepancies of all orders dominating \(Z\). If a crepant dlt model has reduced generic marking, its bare discrepancies over the generic point have a dimension-only positive lower bound.
\end{corollary}
\begin{proof}
If the first bound fails, extract one order with small positive discrepancy by the mixture in \hyperref[BG-chap-complements-marked-adjunction-and-transport]{§I.3.11} if it is absent. In the crepant relatively trivial boundary its coefficient tends to one from below. After a subsequence the enlarged set is DCC, contradicting \hyperref[res:i5-horizontal]{Theorem~\ref*{res:i5-horizontal}}, \hyperref[formula:B3]{(B3)}. In particular this gives a uniform bare gap on a crepant dlt model over the generic point if all generic boundary coefficients are one. Each zero place has centre in the generic SNC locus of the corresponding lc stratum. There the local bare discrepancy is a positive integer. At positive places use effectivity. This gap only depends on the dimensions when the horizontal seed is \(\{1\}\), since all vertical terms can first be discarded by shrinking.
\end{proof}

\subsection{Families, rounding and the nonexceptional reduction}\label{BG-chap-complements-families-rounding-and-the-nonexceptional-reduction}

\begin{lemma}[Complements on the arithmetic families]\label{res:i5-families}
Fix a gap \(e\) and a family of C with the geometric log Fano witnesses of \hyperref[BG-chap-grade-log-fano-witnesses-on-the-families-of-original-weak-targets]{§I.4.12.3}. For each finite seed \(R\), the lc pairs on its fibres with coefficients in \(\Phi(R)\) and nef rational Cartier \(N\) have a common monotonic lc complement index depending only on the family and \(R\), including at fixed primes.
\end{lemma}
\begin{proof}
Retain the klt log Fano witnesses of \hyperref[BG-chap-grade-log-fano-witnesses-on-the-families-of-original-weak-targets]{§I.4.12.3} at geometric generic points of the closures of selected fibres, including vertical strata. In positive characteristic use the model package over algebraically closed extensions. In characteristic zero work over \(\mathbb C\) and descend the finite witnesses as in \hyperref[BG-chap-complements-a-finite-collection-of-compact-families]{§I.5.8.1}. Use C. Birkar, P. Cascini, C. D. Hacon and J. McKernan, \href{https://arxiv.org/pdf/math/0610203v2}{\emph{Existence of minimal models for varieties of log general type}}, arXiv:math/0610203v2, 14 August 2008, Corollaries 1.4.3 and 3.9.2. The former gives a small model with empty prescribed set. For semiampleness write the rational nef class as a klt adjoint with big boundary by adding to a log Fano witness a diluted ample member representing the class minus its adjoint. Bertini on a resolution gives lc semiample addition.

For lc pairs with coefficients in \(\Phi(R)\) and nef negative rational Cartier adjoint on such a family, suppose the least monotonic complement indices tend to infinity, allowing infinity for failure. By \hyperref[BG-chap-complements-the-rank-one-case-and-exceptional-gap]{§I.5.2} and \(H^{d-1}B\le-H^{d-1}K_X\), the positive minimum bounds counts and degrees. Record ordered prime markings by \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1}, stratifying for flatness, geometric integrality, dimension, distinctness and inclusion. Fix the count and take coefficients nondecreasing, each eventually constant or tending to one. On a minimal reduced closed subset containing infinitely many terms every proper closed subset contains only finitely many. This persists on integral finite dominant covers after shrinking.

Take a small rational factorialization at the geometric generic point, of Fano type by the witness. Spread the morphism and isomorphism in codimension one, Cartier multiples of canonical and strict marked divisors upstairs and a marked resolution. As in Arithmetic \hyperref[BG-chap-grade-recovering-the-field-and-spreading-all-primes]{§I.4.10.3} the finite data descend after shrinking and a finite dominant cover. Each selected geometric point lifts, even for an inseparable cover. Smallness makes the selected transforms crepant. The rational limit marking upstairs is lc by the linear resolution tests, with nef negative adjoint since a negative curve gives one over a finite extension by taking a closed point of a Hilbert stratum with the same Cartier degrees. This curve would spread with negative degree on late terms. Semiampleness and lc addition give one rational principal lc completion. Spread the function, identity, effectivity and lc tests, and push to the selected original fibres. Its index works for late terms by monotonicity, a contradiction.
\end{proof}

\begin{corollary}[Klt complements in the exceptional case]\label{res:i5-exceptional}
In Theorem~\ref{BG-assertion-B}, exceptional pairs admit klt complements of common index depending only on \(d,R\).
\end{corollary}
\begin{proof}
For exceptional pairs, existence of a completion and \hyperref[res:i5-gap]{Proposition~\ref*{res:i5-gap}} (in dimension one, the curve argument in \hyperref[BG-chap-complements-the-rank-one-case-and-exceptional-gap]{§I.5.2}) give a uniform gap already for the pair. Mixing slightly with a klt log Fano witness preserves half this gap by linearity and gives ample negative adjoint. C and \hyperref[res:i5-families]{Lemma~\ref*{res:i5-families}} therefore apply, giving a klt complement.
\end{proof}

\begin{lemma}[Rounding to a finite coefficient set]\label{res:i5-round}
A \(\mathbb Q\)-factorial input of Theorem~\ref{BG-assertion-B} reduces to a pair with nef negative adjoint and coefficients in a finite set depending only on dimension and seed. The same holds relatively given a relative lc completion. Floor primes and a given plt log Fano witness with prime floor contained in the boundary persist. Principal complements transfer back at unchanged index.
\end{lemma}
\begin{proof}
On a rationally factorial Fano type input round coefficients above \(1-\epsilon\) to one, obtaining \(C\), and run the \(-(K+C)\)-program. A crepant lc completion dominates \((1-\epsilon)C_i\) throughout. For small \(\epsilon\) in terms of seed and dimension, \hyperref[res:i5-threshold]{Lemma~\ref*{res:i5-threshold}} in \hyperref[BG-chap-complements-the-rank-one-case-and-exceptional-gap]{§I.5.2} gives lc and survival of all floors. For Mori endpoints with \(\epsilon\downarrow0\), interpolate from transformed \(B\), of nonpositive adjoint degree by the completion, to \(C_i\) of positive degree. The transformed \(B\) is lc by domination, so interpolation to zero degree on the ray gives an lc rational pair, relatively rationally trivial by numerical descent. Some changing coefficient is horizontal and approaches one from below. All changing coefficients together form a DCC set by uniform convergence and finite support per term, contradicting \hyperref[res:i5-horizontal]{Theorem~\ref*{res:i5-horizontal}}, \hyperref[formula:B3]{(B3)}. Thus \hyperref[BG-chap-complements-marked-adjunction-and-transport]{§I.3.11} reduces to nef output with finite coefficients. Rounding also works relatively given a relative lc completion. Any given plt log Fano witness with floor \(S\le B\) persists by \hyperref[BG-chap-complements-a-lift-before-c]{§I.3.12}, extending the absolute prepared lift to hyperstandard inputs.
\end{proof}

\begin{lemma}[Reduction to a nonempty floor]\label{res:i5-floor}
For a nonexceptional input of Theorem~\ref{BG-assertion-B} it suffices to construct the complement on a \(\mathbb Q\)-factorial Fano type model with lc boundary of finite coefficient set, nonempty floor and nef negative adjoint.
\end{lemma}
\begin{proof}
For a nonexceptional pair take a small rational factorialization. For an existing zero place use \hyperref[BG-chap-complements-marked-adjunction-and-transport]{§I.3.11} to extract it crepantly if necessary, preserving Fano type by a completion. Otherwise take a non-klt completion \(B+P\), put \(t=\operatorname{lct}(X,B;P)\le1\) and choose a computing place \(S\). Complete \(B+tP\) by an lc semiample addition in \((1-t)N\), zero at equality. It avoids \(S\). Retain or extract \(S\) by \hyperref[BG-chap-complements-marked-adjunction-and-transport]{§I.3.11}. Put coefficient one on \(S\) and keep the strict original coefficients elsewhere, obtaining \(B'\). The crepant threshold completion exceeds \(B'\) by an effective divisor missing \(S\), so the \(-(K+B')\)-program ends nef and retains \(S\), with lc preserved by domination. Transfer by \hyperref[BG-chap-complements-marked-adjunction-and-transport]{§I.3.11} and \(K+B'\ge h^*(K_X+B)\). In both cases apply \hyperref[res:i5-round]{Lemma~\ref*{res:i5-round}} to retain a floor with a finite coefficient set.
\end{proof}

\subsection{Local complements above an arbitrary base}\label{BG-chap-complements-local-complements-above-an-arbitrary-base}

\begin{theorem}[Local complements retaining a threshold place]\label{res:i5-local}
Use the inputs of \hyperref[BG-chap-complements-target-dependencies-and-order]{§I.3.10} and strictly lower absolute B. Bare C enters through \hyperref[formula:B3]{(B3)} of \hyperref[res:i5-horizontal]{Theorem~\ref*{res:i5-horizontal}}. Let \(f:X^m\to Z\) be a contraction, \(1\le m\le d,\ \dim Z>0\), with \(X\) of Fano type over \(Z\), \((X,B)\) lc with coefficients in \(\Phi(R)\), \(N=-(K_X+B)\) rational Cartier relatively nef. For all algebraically closed \(k\) of characteristic \(p>P_0\) as in \hyperref[BG-chap-guide-order-of-the-constants]{§2.3}, one index \(n(m,R)>0\) works for a monotonic lc complement near any closed point of \(Z\). More generally, near the generic point of any proper integral closed \(D\subset Z\) it works retaining a prime order \(S\) computing \[t=\operatorname{lct}_{\eta_D}(X,B;\mathcal I_D\mathcal O_X).\tag{B4}\label{formula:B4}\] We choose a minimizer dominating \(D\) with positive ideal order and \(A_{X,B^+}(S)=0\), also at \(t=0\). This is an existence assertion among minimizers. No valuation is prescribed in advance. Take \(D=\{z\}\) for a closed point.\prooflater{i5-local}
\end{theorem}

\begin{lemma}[A threshold place with a relative plt witness]\label{res:i5-select}
In the setting of \hyperref[res:i5-local]{Theorem~\ref*{res:i5-local}} one can select a minimizer \(S\) of \hyperref[formula:B4]{(B4)}, including at \(t=0\), and pass near \(\eta_D\) to a \(\mathbb Q\)-factorial model with lc boundary, relatively nef negative adjoint, coefficients in a finite set depending only on \(m,R\), and a relative plt log Fano witness with floor \(S\) contained in the boundary.
\end{lemma}
\begin{proof}
Shrink about \(\eta_D\) on an affine neighbourhood. A small rational factorialization preserves the threshold by crepancy and ideal pullback, and principal markings descend unchanged. Fix a relative klt log Fano witness \(\Gamma\). On a joint resolution \(u:M\to X\) of \(B,\Gamma\) principalize the ideal as \(\mathcal O_M(-F)\) and write \(K_M+\Lambda=u^*(K_X+B)\). Shrink so every component of \(F\) dominates \(D\). By the SNC test, \(t=\min_{F_E>0}(1-\Lambda_E)/F_E\), where subscripts denote prime coefficients. This includes \(t=0\). Terms with \(F_E=0\) impose no condition since \((X,B)\) is lc. Thus \(\Lambda+tF\le1\) coefficientwise. LB, Theorem 1.1 gives relative semiampleness of \(N\) since \(aN-(K_X+\Gamma)\) is relatively ample for a positive Cartier multiple \(aN\). As \(-F\) is generated over the affine base, \hyperref[formula:D4]{(D4)} gives \(Q\ge0\) in \(u^*N-tF\) preserving sub-lc for \(\Lambda+tF\). The principal expression makes \(tF+Q\) the actual pullback of its effective pushforward. This gives an lc completion retaining the computing places. Omitting \(tF\) gives ordinary relative completions as well.

\textbf{Selecting the prime and a witness.} Start with \(B_s=(1-s)B+s\Gamma\). As in \hyperref[BG-chap-complements-a-lift-before-c]{§I.3.12} perturb \(F\) to \(F_s\) with independent small positive increments on exceptional primes and strict components of \(F\), and complete to \(u^*J_s\) by a diluted transverse member of
\[
 u^*(\alpha_s A)-F_s,\qquad 0<\alpha_s=o(s),
\]
for fixed relatively ample \(A\). Indeed add to generated \(-F\) the scaled ample class \(u^*(\alpha_s A)-(F_s-F)\) of \hyperref[BG-chap-complements-a-lift-before-c]{§I.3.12}, choosing \(F_s-F=\alpha_s G\) with \(-G\) relatively ample over \(X\) as in \hyperref[BG-chap-complements-a-lift-before-c]{§I.3.12}. Scale \(G\) down until \(u^*A-G\) is ample and vary its coefficients within ampleness. For a fixed small \(s>0\) the klt mixture gives positive numerators even at \(t=0\). As \(s\to0\) the ratios for components of \(F\) converge to the old ratios and can be made distinct since their numerators are positive. Outside \(F\) exceptional discrepancies are at least a positive constant times \(s\) and increments are \(o(s)\). Thus for small \(s\) the new threshold selects a unique old minimizer \(S\), also when \(t=0\). Choose the transverse member with coefficient below the reciprocal of an upper bound on the minimum ratio. For the new threshold \(t_s\) the negative adjoint is equivalent to \((1-s)N+s[-(K_X+\Gamma)-(t_s\alpha_s/s)A]\), relatively ample. Retain or extract \(S\) with a slightly lowered pair and obtain a relative plt log Fano witness as in \hyperref[BG-chap-complements-a-lift-before-c]{§I.3.12}.

Restore the first completion, which retained all old minimizers and hence the selected \(S\). Keeping only \(S\) with coefficient one and the strict original terms off it gives an adjoint above the original pullback. As in \hyperref[BG-chap-complements-families-rounding-and-the-nonexceptional-reduction]{§I.5.3} the completion supplies an effective representative of its negative missing \(S\). Run to nefness and round by \hyperref[res:i5-round]{Lemma~\ref*{res:i5-round}}, using \hyperref[formula:B3]{(B3)} over the actual Mori base. The witness persists and the finite coefficient set depends only on \(m,R\).
\end{proof}

\begin{proof}[Proof of {\hyperref[res:i5-local]{Theorem~\ref*{res:i5-local}}}]\phantomsection\label{prf:i5-local}
Induct on total dimension and apply \hyperref[res:i5-select]{Lemma~\ref*{res:i5-select}}. The normal floor \(S\) has a log Fano witness over its Stein image \(D'\), finite dominant over \(D\), and a hyperstandard different by \hyperref[formula:B1]{(B1)}. For \(\dim D=0\) apply lower absolute B, with index one on a point. Otherwise apply the closed-point assertion in dimension \(m-1\) over \(D'\) at any closed point, even for a generically finite floor map. The complement open contains the generic point. Delete from \(D\) the image of the closed complement under the finite map and shrink on \(Z\), giving the complement on the entire remaining floor. Take a common multiple of both lower indices and the finite input denominators. Here is the relative vanishing in \hyperref[formula:B2]{(B2)} directly. For the rounded boundary \(B'\) and its surviving plt log Fano witness \(\Gamma\) with floor \(S\), put \(H=-n(K+B')\). This is an integral rational Cartier divisor, nef over the base. The boundary \(\Gamma-S\) is klt and
\[
 (H-S)-(K+\Gamma-S)=H-(K+\Gamma)
\]
is relatively ample. The positive-base result of \hyperref[BG-chap-vanishing-relative-d-and-both-signs]{§I.3.5} gives vanishing for \(H-S\), so \hyperref[formula:D2]{(D2)} gives the residue lift on the affine open exactly as in \hyperref[BG-chap-complements-a-lift-before-c]{§I.3.12}.

For a nonzero function \(g\) vanishing on the floor image, \(\operatorname{div}(f^*g)-S\ge0\). Thus \(-S\) has a relative effective representative. Run a further \(-S\)-program to nefness. The floor and witness survive, the effective lift stays crepant by its principal identity and its adjunction stays lc by common resolution with the same residue. Each closed fibre over the floor image lies in the final floor by connectedness, since an outside component meeting it would carry a contracted curve of positive floor degree by cutting. Apply \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=50}{LB, Lemma 6.3} at each closed point of the final floor, whose resolution fibre meets the strict floor by properness, with coefficient bound nearby by SNC restriction and lc adjunction. Shrink off the proper image of the non-lc locus. Crepancy returns lc before the last program and \hyperref[BG-chap-complements-marked-adjunction-and-transport]{§I.3.11} gives the original monotonic complement of the same index retaining \(S\).
\end{proof}

\begin{corollary}[Discriminant coefficients and principal indices]\label{res:i5-prime}
In \hyperref[res:i5-local]{Theorem~\ref*{res:i5-local}} assume \(K_X+B\sim_{\mathbb Q,Z}0\). For each prime \(P\) on \(Z\), let \(t_P\) be the threshold in \hyperref[formula:B4]{(B4)} with \(D=P\). The selected local complement adds exactly \(t_P f^*P\) over the DVR. The \(1-t_P\) lie in a hyperstandard set with finite seed depending only on \(m,R\), and \hyperref[formula:B5]{(B5)}--\hyperref[formula:B6]{(B6)} hold at the full index \(n(m,R)\). For reduced horizontal marking, \hyperref[formula:B5]{(B5)} alone admits a dimension-only index.
\end{corollary}
\begin{proof}
The local increment of any such complement is vertical, since it is effective and rationally trivial on the projective generic fibre. It is an actual pullback of a rational Cartier divisor after shrinking. Indeed its rational class is from the base and a principal adjustment of zero divisor on the generic fibre comes from the base function field by the constants condition. At a prime \(P\) write \(t_P\) for the threshold of \(f^*P\) over \(\eta_P\) and use the complement from \hyperref[formula:B4]{(B4)} for this \(P\). Over the base DVR its increment is \(c f^*P\), and \(c\operatorname{ord}_S(f^*P)=A_{X,B}(S)=t_P\operatorname{ord}_S(f^*P)\). Thus \(c=t_P\) by positive order.

For a component of multiplicity \(a\) in \(f^*P\) with coefficient \(b=1-r/j\) in \(B\), include \(r=1\) to allow zero. If \(t_P=0\), the discriminant coefficient is one. Otherwise \[
                  b^+=b+a t_P,\qquad nb^+\in\mathbb Z .
\] When \(b^+=1\), \(t_P=r/(ja)\). Otherwise \(1/n\le1-b^+\le r/j\), so \(j\le n\) and \(a t_P\) belongs to a finite set. Thus all \(1-t_P\) belong to a single hyperstandard set of finite seed. This is a coefficient assertion for the primes on the given base.

A single local complement gives a rational function \(\alpha\) on \(X\) with \[n(K_X+B)+\operatorname{div}\alpha=f^*L\tag{B5}\label{formula:B5}\] for some rational Cartier \(L\) on \(Z\), by the original relative triviality and the constants argument just given. The generic fibre therefore has an actual principal marking of index \(n\). For the local function \(w_P\) with \(\operatorname{div}w_P=n(K_X+B^+_P)\), one has \(\operatorname{div}(\alpha w_P)=f^*(L+n t_P P)\) over the DVR. Thus \(\alpha w_P\in k(Z)^\times\) by generic constants. Comparing at any component and cancelling its positive multiplicity gives \[\operatorname{coeff}_P L+n t_P\in\mathbb Z .\tag{B6}\label{formula:B6}\] In particular if a discriminant \(\Delta_Z=\sum_P(1-t_P)P\) has finite support, the Weil divisor \(L-n(K_Z+\Delta_Z)\) is integral. This calculation alone does not prove finite support, descent on higher models, positivity or generation of the moduli part. For a reduced horizontal boundary one may first remove the vertical components by shrinking and obtain the generic principal index from the fixed seed \(\{1\}\), independent of the vertical data.
\end{proof}

\topic{5--6}{Reduction to a Mori fibre space}
\subsection{The horizontal remainder and the conic case}\label{BG-chap-complements-the-horizontal-remainder-and-the-conic-case}

\begin{lemma}[Reduction to a single horizontal mark]\label{res:i5-remainder}
On the rationally factorial output of \hyperref[res:i5-floor]{Lemma~\ref*{res:i5-floor}} in \hyperref[BG-chap-complements-families-rounding-and-the-nonexceptional-reduction]{§I.5.3} write \(B=S+E\) with \(S\) a prime floor. Let \(X\to Z\) be the semiample contraction of \(N\). If \(E\) is big over \(Z\), the criterion of \hyperref[BG-chap-complements-a-lift-before-c]{§I.3.12} applies with \(F=E\) and centre \(S\). Otherwise there is a crepant birational contraction to a model \(W\) admitting a contraction \(W\to T\) over \(Z\) of positive relative dimension with sole horizontal mark \(S_W\).
\end{lemma}
\begin{proof}
If \(E\) is big over \(Z\), relative Kodaira decomposition gives bigness of \(E+aN\) for \(a\gg1\), hence of \(E+N\) by effectivity. Apply \hyperref[BG-chap-complements-a-lift-before-c]{§I.3.12} with \(F=E\) and centre \(S\).

Otherwise run the \(E\)-program over \(Z\). Effectivity excludes a Mori endpoint and preserves \(S\) by testing covering curves. The steps are absolute Fano type steps on the face exposed by an ample pullback. The full adjoint keeps its principal expression up to base pullback, so stays crepant with nef negative adjoint. Exceptional graph errors preserve divisible generic sections of \(E\), so on the nef output \(W\) its semiample contraction \(g:W\to T\) over \(Z\) has positive relative dimension. Descend the section of a generated multiple by \(g_*\mathcal O_W=\mathcal O_T\), giving \(E_W=g^*H\) for \(H\ge0\) rational Cartier. Thus \(S_W\sim_{\mathbb Q,T}-K_W\) is generically big by Fano type and is the sole horizontal mark.
\end{proof}

\begin{lemma}[A logarithmic generator on a marked conic]\label{res:i5-conic}
For use in \hyperref[BG-chap-complements-descent-to-the-mori-base-and-assembly]{§I.5.12}, take any contraction of relative dimension one with relatively rationally trivial adjoint and nonempty reduced horizontal marking. For \(p>2\) the generic curve is a smooth conic whose two marks split over a separable extension of degree at most two. The squared logarithmic generator descends.
\end{lemma}
\begin{proof}
By \hyperref[BG-chap-complements-horizontal-coefficients-by-induction-on-total-dimension]{§I.5.1} the actual generic curve \(C/K\), \(K=k(T)\), is regular of genus zero with constants \(K\), and the marking has degree two. Riemann--Roch gives \(h^0(-K_C)=3\) and no base point, since subtracting a closed point leaves degree at most one with at most two sections. The nondegenerate plane image has degree two and the finite birational map is an isomorphism by equality of arithmetic genera. A singular conic in characteristic \(p>2\) would have a rational singular point by the kernel of its quadratic form, contradicting regularity. The marks are rational or split over a separable quadratic extension. There \(C\) is a projective line. Put the marks at zero and infinity in a coordinate \(x\). The relative generator \((dx/x)^{\otimes2}\) descends since interchanging the marks sends \(x\) to \(c/x\), reversing the sign of \(dx/x\) relative to the base. Equivalently wedging with a base top form kills \(dc/c\).
\end{proof}

\subsection{Reduction to a bounded-gap Mori fibre problem}\label{BG-chap-complements-reduction-to-a-bounded-gap-mori-fibre-problem}

\begin{proposition}[The reduced marking on a Mori fibre space]\label{res:i5-mori}
In the second case of \hyperref[res:i5-remainder]{Lemma~\ref*{res:i5-remainder}}, it suffices to treat a Mori contraction \(f:Y\to U\) with \(Y\) projective \(\mathbb Q\)-factorial of Fano type, lc marking \(B_Y\), nef negative adjoint and \(K_Y+B_Y\sim_{\mathbb Q,U}0\). The coefficients of \(B_Y\) belong to a finite set depending only on \(d,R\). The horizontal marking is reduced and nonempty. The bare gap over the generic point and the generic principal index can be chosen in terms of \(d\) alone. For \(\dim U>0\), \hyperref[formula:B6]{(B6)} uses the full marking at its own index, which may depend on \(R\). The point case is settled by C and \hyperref[res:i5-families]{Lemma~\ref*{res:i5-families}}.
\end{proposition}
\begin{proof}
By \hyperref[res:i5-dlt]{Lemma~\ref*{res:i5-dlt}} in \hyperref[BG-chap-complements-horizontal-coefficients-by-induction-on-total-dimension]{§I.5.1}, take a crepant dlt modification \(W_0\to W\) of the \hyperref[BG-chap-complements-the-horizontal-remainder-and-the-conic-case]{§I.5.5} pair. A semiample lc addition has order zero at the extracted places, so \hyperref[BG-chap-complements-marked-adjunction-and-transport]{§I.3.11} gives absolute Fano type on \(W_0\). Restore the original crepant marking \(B_0\). Above the generic point of \(T\) it is reduced. After shrinking away vertical terms, \hyperref[res:i5-positive]{Corollary~\ref*{res:i5-positive}} in \hyperref[BG-chap-complements-the-rank-one-case-and-exceptional-gap]{§I.5.2} thus gives a dimension-only bare gap.

Run the canonical program over \(T\). As in \hyperref[BG-chap-complements-the-horizontal-remainder-and-the-conic-case]{§I.5.5} the steps lie on the face exposed by an ample pullback from \(T\), preserving absolute Fano type and rational factoriality. The anticanonical class is big there by Fano type and the relative dimension is positive, so the program reaches a Mori contraction \(f:Y\to U\). On every common resolution with projections \(a,b\) to \(W_0,Y\), negativity at the steps gives
\[
 a^*K_{W_0}-b^*K_Y\ge0,\qquad
 a^*(K_{W_0}+B_0)=b^*(K_Y+B_Y).
\]
Indeed the full adjoint keeps the same rational Cartier pullback from \(Z\) plus principal term, hence its negative stays nef. No canonical class of \(T\) is pulled back. Thus \(A_Y(v)\ge A_{W_0}(v)\) at every divisorial order by pulling the effective difference to a model displaying it. Every order dominating \(U\) dominates \(T\), so the same gap holds generically over \(U\). Since \(-K_Y\) is relatively ample and \(K_Y+B_Y\sim_{\mathbb Q,U}0\), some mark dominates \(U\) and every such mark has coefficient one.

For \(U\) a point, C and \hyperref[res:i5-families]{Lemma~\ref*{res:i5-families}} in \hyperref[BG-chap-complements-families-rounding-and-the-nonexceptional-reduction]{§I.5.3} apply to the bare Fano with reduced marking. Rational triviality forces zero increment. Otherwise \hyperref[res:i5-prime]{Corollary~\ref*{res:i5-prime}} in \hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4} off the vertical marks gives \hyperref[formula:B5]{(B5)} at the dimension-only index for \(\{1\}\), extending by the original base pullback and generic constants. At each prime apply \hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4} separately to the full pair with all fibre multiplicities for the discriminant seed depending on \(R\). The integrality \hyperref[formula:B6]{(B6)} for the full pair need only hold at its own index. Transfer principal complements back by \hyperref[BG-chap-complements-marked-adjunction-and-transport]{§I.3.11} and crepancy, since the graph increment pulls back \(B_Y^+-B_Y\ge0\).
\end{proof}

\topic{7--8}{The moduli divisor and its specialization}
\subsection{Discriminant and moduli orders}\label{BG-chap-complements-a-product-construction-for-the-moduli-divisor}

Write \(f:(Y,B)\to U\) for the remaining contraction and \(t=\dim U>0\). For the application of lower B to the product assume \(U\) of Fano type. The definition below and the generation argument of \hyperref[BG-chap-complements-a-generated-moduli-divisor-from-bounded-arithmetic-generic-pairs]{§I.5.8} require no such assumption. In \hyperref[formula:B5]{(B5)} write \(n(K_Y+B)+\operatorname{div}\alpha=n f^*L_0\). For every normal birational model \(\mu:U'\to U\) define \[\tau_P=\inf_{v|_{k(U)}=a\operatorname{ord}_P,\ a>0}
                       \frac{A_{Y,B}(v)}a,\quad
    D_{U'}=\sum_P(1-\tau_P)P,\quad
    M_{U'}=\mu^*L_0-K_{U'}-D_{U'}.\tag{B8}\label{formula:B8}\] Throughout the threshold and moduli formulas take normalized divisorial orders on arbitrary models, with restriction multiplicities shown explicitly and compatible canonical markings. For the product in \S\ref{rev:binary} we will need finite support on every model and descent of \(\mathbf M\) on some \(U_1\) with \(bM_{U_1}\) integral Cartier and generated for bounded \(b=b(d,R)>0\), without changing the characteristic cutoff.

\subsection{A generated moduli divisor from bounded arithmetic generic pairs}\label{BG-chap-complements-a-generated-moduli-divisor-from-bounded-arithmetic-generic-pairs}

\begin{lemma}[The moduli divisor for bounded generic pairs]\label{res:i5-moduli}
Assume the characteristic-zero inputs stated below. Let \(f:(Y,B)\to U\) be a projective contraction of normal projective varieties over our algebraically closed field, \(K=k(U)\), \(E=k(Y)\), with \(E/K\) regular. Assume \((Y,B)\) is lc and \hyperref[formula:B5]{(B5)} holds, with \(n\) fixed. Write \(F=Y_K,\ C=B|_F\ge0\). Suppose the projective presentations \textbf{over \(K\)} of \(F\) and the ordered prime components of \(C\) belong to a bounded family of marked schemes of finite presentation over a finite type integer base. Then \hyperref[formula:B8]{(B8)} has finite support on each model and there is a bounded integer \(b\), divisible by \(n\), for which \(b\mathbf M\) is Cartier and generated on some birational model and pulls back on all higher models. The lower bound on \(p\) here depends on the presentations, \(n\) and the dimension, \textbf{not} the vertical coefficients, the degeneration, or any ambient Cartier index. There is no bound on the complexity of the classifying rational map from \(U\). We assume the same resolution and local inversion inputs as in \hyperref[BG-chap-complements-target-dependencies-and-order]{§I.3.10}. It suffices to have such a bounded normal projective \(K\)-model of \(E\) with bounded effective marking defined by the same relative tensor \(\rho\) of \hyperref[BG-chap-complements-matching-the-marked-divisor-and-descent]{§I.5.8.3}.
\end{lemma}
\begin{proof}
In relative dimension zero \(E=K\), and \hyperref[formula:B5]{(B5)} gives \(K_{U'}+D_{U'}=\mu^*L_0-\operatorname{div}(\alpha)/n\) on every model, by the single normalized order above each prime. Thus \(n\mathbf M\) is principal. Assume positive relative dimension below.

For the alternative presentation, at every horizontal divisorial order \(w\), localization of the canonical sheaf in a base frame gives \(1+\operatorname{ord}_w(\rho)/n=A_{Y,B}(w)\). This gives the same horizontal lc tests and principal relation in \hyperref[BG-chap-complements-a-finite-collection-of-compact-families]{§I.5.8.1}, while \hyperref[formula:B12]{(B12)} retains the original tensor. If no cutoff and single multiple work, choose successively \(p_i>i\) with no working multiple \(\le i\), since such integers would combine by taking their least common multiple. Include failure of finite support in this test. Thus a bounded working integer on a subsequence suffices. For either presentation, \hyperref[res:i5-compact]{Lemma~\ref*{res:i5-compact}} reduces a sequence of failures to the families of \hyperref[formula:B10]{(B10)}. By \hyperref[res:i5-trait]{Lemma~\ref*{res:i5-trait}} and \hyperref[res:i5-scalar]{Lemma~\ref*{res:i5-scalar}} one section computes the orders after bounded extension. The norm in \hyperref[res:i5-norm]{Lemma~\ref*{res:i5-norm}} gives a bounded working multiple on the subsequence, a contradiction.
\end{proof}

Over \(\mathbb C\) use Z. Hu, K. Liu and Y. Shen, \href{https://arxiv.org/pdf/2611.12744v1\#page=34}{\emph{Semiampleness of Hodge line bundles and b-semiampleness of the moduli part}}, v1, 9 November 2026, Lemmas 5.1--5.2 and Corollary 5.10 (pp.~34--37, 42). For a projective lc-trivial fibration over a normal projective base with effective geometric generic boundary these give a smooth projective alteration and a projective locally stable family with connected fibres, normal total space and effective marking, crepant birational on the geometric generic fibre. They also give the relative line identification and semiampleness used below. For the latter see also B. Bakker, S. Filipazzi, M. Mauri and J. Tsimerman, \href{https://arxiv.org/pdf/2508.19215v2\#page=4}{\emph{Baily--Borel compactifications of period images and the b-semiampleness conjecture}}, v2, 18 December 2025, Theorem 1.5, Definitions 6.18, 6.20--6.21, Remark 6.22, Theorem 6.28 and Remark 6.30. Only generic effectivity is required in the lc-trivial statement. The characteristic-zero fibration may have signed vertical coefficients. The invariant under crepant base change is the log canonical divisor of the base together with its moduli class. Thus the compatible pullbacks are those of the sum of the canonical and discriminant divisors and of the descended moduli divisor. The discriminant alone need not pull back.

\subsubsection{A finite collection of compact families}\label{BG-chap-complements-a-finite-collection-of-compact-families}

\begin{lemma}[Crepant comparison on a compact parameter space]\label{res:i5-compact}
Under the hypotheses of \hyperref[res:i5-moduli]{Lemma~\ref*{res:i5-moduli}}, in positive relative dimension along a sequence \(p_i\to\infty\), one may pass to a subsequence and bounded finite separable extensions of the actual fields \(K\). There are geometric marked resolutions and a crepant comparison with specializations of \hyperref[formula:B10]{(B10)} for fixed \(m\) divisible by \(n\), with \(P\) generated. The normalization, conductor and lc tests below are available over the entire compact parameter fibre.
\end{lemma}
\begin{proof}
Fix the number and \(1/n\)-grid coefficients of marks by \hyperref[formula:B5]{(B5)}. A minimal reduced closed stratum containing infinitely many terms is integral and dominates \(\operatorname{Spec}\mathbb Z\). Shrinking loses only finitely many terms, also on integral finite dominant covers. Generic finite extensions become finite étale after shrinking by characteristic zero, with bounded residue degrees.

At the geometric generic point we verify normality, integrality, effectivity, lc and principality of \(n(K_F+C)\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Geometric integrality follows by constructibility and regularity of the selected extensions. A nontrivial generic normalization in characteristic zero would spread with its isomorphism open and nonzero quotient by generic flatness, contradicting normality even after finite étale extension of the selected fields. Keep geometrically normal integral fibres. After such a cover retain the split prime components, reduced generically by the same component and multiplicity tests since separable extension preserves reducedness. Keep smoothness in codimension one.
\item
  On the big smooth open with marked components Cartier, use the line bundles for \(\pm n(K+C)\). Spread their reflexive extensions as kernels between sums of vector bundles by dualizing presentations of their duals. Shrink for flat images and cokernels and fibrewise codimension at least two of the excluded locus. The fibre kernels are reflexive by depth and agree on that open. On selected fibres localization of the dualizing sheaf over the smooth base open and a base top frame identify \hyperref[formula:B5]{(B5)} with the \(n\)-canonical relation. Thus both sheaves have nonzero sections there, hence also generically by upper semicontinuity and density. Their product is a nonzero constant by projectivity and integrality. Mark and spread this principal identity.
\item
  Spread a geometric generic log resolution with the crepant coefficients in this identity. They are at most one on the selected fields even after finite separable extension, which is étale and preserves normality and canonical divisors on models displaying the restricted orders. Indeed the original horizontal orders are lc and correspond by localization or spreading to divisorial orders over the actual generic fibre. This proves generic lc.
\end{enumerate}

Over \(\mathbb C\) take a normal projective model over a normal projective compactification of the parameter base, keeping the family on an open. Tensor the generic log trivialization in power \(n\) with a base top form in that power. Its negative divisor divided by \(n\) gives the prescribed boundary generically, allowing signed vertical coefficients. Generic constants give the contraction condition. On a resolution of the geometric generic pair, delete discrepancies \(-1\) and round up the rest. The remaining discrepancies are \(>-1\), and at nonexceptional primes they are \(\le0\). The rounded divisor is therefore effective exceptional. Its sheaf pushes forward to the structure sheaf by normality, giving rank one by the constants condition. This supplies the lc-trivial input.

By Hu--Liu--Shen \cite[Lemma~5.1]{HLS} take the smooth projective alteration \(T\) and locally stable family
\[
 \pi:(V,\Gamma)\to T,\qquad
 \omega_{V/T}^{[m]}(m\Gamma)\simeq\pi^*P,\qquad n\mid m .\tag{B10}\label{formula:B10}
\]
Here Lemma 5.2 gives the line identity for divisible \(m\) by relative rational triviality, identifies \(P\) with the line of \(m\) times the moduli trace and gives descent of the moduli b-divisor to \(T\). This identification of lines does not prescribe a scalar for a generic generator. The scalar is recorded in \hyperref[formula:B12]{(B12)}--\hyperref[formula:B13]{(B13)}. Corollary 5.10 gives generation after a power on a higher model, hence here by projection formula and normality. Increase \(m\) accordingly. Define a common generic crepant resolution after further finite extension if needed, resolving the altered base and retaining \hyperref[formula:B10]{(B10)} by local stability and Lemma 5.2. Normality persists by flatness over the smooth base, \(S_2\) fibres, normal geometric generic fibre and reducedness at generic points of vertical fibres. Over a parameter open the cover is finite étale with fibrewise crepant comparison and geometrically normal integral model fibres. \textbf{Keep all of the projective \(T\) for specialization.}

Spread these finite data on the whole compact base.
\begin{itemize}
\tightlist
\item
  Retain projectivity, flatness, fibre dimension, geometric reducedness and \(S_2\) by stratification and constructibility. Keep the relative Gorenstein open of smooth and nodal fibre charts with complement of codimension at least two in every fibre. There the dualizing line commutes with base change. On this open \hyperref[formula:B10]{(B10)} supplies a section of \(\omega_{V/T}^{-m}\otimes\pi^*P\) cutting out the effective relative Cartier divisor \(m\Gamma\), missing generic points of components and double loci. Use this Cartier description only on that open. The pluriform from a local frame of \(P\) has divisor \(-m\Gamma\).
\item
  On strata of \(T\), after finite étale covers, retain the geometric fibre normalizations componentwise, conductors, pulled markings and log resolutions testing lc with conductor. Obtain these at geometric generic points and continue by Noetherian induction. More precisely, spread the finite maps, their componentwise dense inverse opens and the condition that the complements have smaller fibre dimension. Retain geometrically normal sources and reduced targets, so on each geometric fibre the maps are its normalizations. The conductor in codimension one is read on the nodal charts, and the remaining complements have codimension at least two on both sides by finiteness. Keep the resolved sources smooth over each stratum, with relative SNC support and the fixed orders of the marking, conductor and rational frames. These are finitely many equalities of divisors and of maps on the indicated opens. Record the pluriform and its canonical identities on the normalized components and resolutions. Its divisor is \(-m\) times the sum of marking and conductor, by the simple logarithmic poles with opposite residues at a node. The crepant coefficients are \(\le1\). No smoothing parameter bound enters.
\item
  Spread these diagrams, line identities, generation and comparison with smooth geometric resolutions, SNC support, orders and dense inverse opens. Record nodal charts by relative hypersurface presentations with nondegenerate transverse quadratic terms. Descend the complex data to a finitely generated algebra and specialize in the good open over the algebraic closure of the generic constant field. Thus a number field suffices for the extra constants including the parameter component and generically finite maps. Spread over a localization of its integer ring, removing from the constant base the images of the failed constructible tests. Test coverage of the whole compact fibre by the strata, surjectivity of their finite étale covers and the fibre dimensions of the omitted loci. Each constructible bad image misses the characteristic-zero generic point, hence is finite. Thus we discard finitely many primes and no open of the compact fibre. The bounded lift degrees on the parameter open include the finite constant extension over the original stratum.
\end{itemize}

Thus each surviving \(K\)-point has a bounded finite separable extension giving crepant comparison to \hyperref[formula:B10]{(B10)}. At every specialization on \(T\), including imperfect residue fields, the étale covers supply the tests over finite separable extensions. Their geometric smooth SNC data persist under arbitrary further extension, without general invariance of lc under inseparable extension.
\end{proof}

\subsubsection{The specialization test at arbitrary orders}\label{BG-chap-complements-the-specialization-test-at-arbitrary-orders}

Take the normal closure \(K'/K\) of the extension of \hyperref[res:i5-compact]{Lemma~\ref*{res:i5-compact}}, of degree \(D\) bounded by the factorial of the degree bound, and \(p>D\). By regularity \(E'=EK'\) has degree \(D\) over \(E\). For any divisorial order \(v'\) of \(K'/k\) with DVR \(R\), properness extends the parameter map to \(\operatorname{Spec}R\), hence to a smooth neighbourhood of the generic point of the displayed divisor \(Q\) on a normal model. Shrink there.

\begin{lemma}[Threshold one at every divisorial specialization]\label{res:i5-trait}
For every \(v^\prime\) as above the family over \(R\) has normal total space and reduced special fibre of lc threshold one, as in \hyperref[formula:B11]{(B11)}.
\end{lemma}
\begin{proof}
The integral normal generic fibre and flatness give integrality of \(V_R\), and \(S_2\) follows by depth. The reduced special fibre \(V_Q\) gives \(R_1\), since the uniformizer generates the maximal ideal at its generic points. This normality holds near \(\eta_Q\) before localization. The horizontal marking \(\Gamma_R\) and the canonical identity from \hyperref[formula:B10]{(B10)} extend from the Gorenstein open in codimension one, giving a rational Cartier log divisor. Using discrepancies of the total model over \(k\) localized along \(Q\), it remains to show
\[
 (V_R,\Gamma_R+V_Q)\ \text{is lc}.\tag{B11}\label{formula:B11}
\]
With a base canonical frame of order zero at \(Q\), divide the absolute pluriform by the uniformizer to power \(m\). Cartier adjunction in the Gorenstein charts gives on each normalized special component the fibre dualizing pluriform times the residue base frame. At smooth points this gives the marked restriction, at nodes conductor coefficient one by the two branch generators \(dx/x,-dy/y\) for \(xy=0\), after finite separable splitting. This checks every codimension-one coefficient without total smoothness. The \hyperref[BG-chap-complements-a-finite-collection-of-compact-families]{§I.5.8.1} normalization and resolution diagrams give lc by étale descent, also for absolute tests over \(\eta_Q\) since the base frame on \(Q\) contributes a unit there.

On a marked log resolution the strict special components have sub-lc crepant restrictions over \(\eta_Q\) by common resolution. Shrink off the images of bad strata. By SNC every coefficient near these transforms is at most one. For each closed point \(x\) of the total model over the remaining open of \(Q\), choose a special component containing \(x\). Its strict transform meets the resolution fibre over \(x\) by properness and has coefficient one. Apply \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=50}{LB, Lemma 6.3} with unit ideal and exponent zero. This proves \hyperref[formula:B11]{(B11)}, and reducedness gives threshold exactly one, independently of contact orders or separability of the parameter map.
\end{proof}

\subsubsection{Matching the marked divisor and descent}\label{BG-chap-complements-matching-the-marked-divisor-and-descent}

\begin{lemma}[The moduli order and the rational section]\label{res:i5-scalar}
For \(K^\prime/K\) as above of Galois degree \(D<p\), the order in \hyperref[formula:B12]{(B12)} scales by \(e\) at \(v^\prime|_K=ev\). A single rational section of the pulled-back \(P\) realizes \hyperref[formula:B13]{(B13)} at all divisorial orders.
\end{lemma}
\begin{proof}
Use the rational top forms \(\omega\) in \hyperref[formula:B5]{(B5)} and \(\sigma\) on \(U\), with \(K_{U'}=\operatorname{div}_{U'}\sigma\) in \hyperref[formula:B8]{(B8)}. Regularity of \(E/K\) allows the determinant quotient. The relative \(n\)-canonical form \[
                         \rho=\alpha(\omega/\sigma)^{\otimes n}
\] is a generator for the generic log pluricanonical line. For an order \(v\) of \(K\) take a base top frame \(\sigma_v\) of order zero there. The coefficient of \hyperref[formula:B8]{(B8)} is \[M(v)=\inf_{w|_K=a v,\ a>0}
    \left\{\frac{1+\operatorname{ord}_w(\rho\wedge\sigma_v^{\otimes n})/n}{a}
                  -1\right\}.\tag{B12}\label{formula:B12}\] Here the wedge is the determinant identification in tensor power \(n\). Indeed its order divided by \(n\) is \(a(v(L_0)-\operatorname{ord}_v\sigma)-1+A_{Y,B}(w)\). This verifies the sign of the discriminant term and the precise principal adjustment in the moduli divisor.

For \(v'|_K=e v\), the expression \hyperref[formula:B12]{(B12)} for the pulled form on \(E'\) equals \(eM(v)\). To check it, let \(w'|_E=h w\), \(w'|_{K'}=a' v'\), hence \(ha=e a'\). Both field extensions are tame with separable residue extensions, since they are finite Galois of degree \(D<p\). At the codimension-one DVRs the order of a pulled top form is scaled by the ramification index plus correction the ramification index minus one. This follows by lifting a separating basis of the residue field and differentiating a unit times the corresponding power of the new uniformizer. On making the base frame a unit at \(v'\), the numerator in \hyperref[formula:B12]{(B12)} becomes \[
     h\big(1+\operatorname{ord}_w(\rho\wedge\sigma_v^{\otimes n})/n\big)
                 -a'(e-1).
\] Dividing by \(a'\) and subtracting one gives the asserted scaling. Every \(w\) in the infimum admits an extension over the chosen \(v'\), by extension of DVR orders and Galois transitivity, since \(\operatorname{Gal}(E'/E)=\operatorname{Gal}(K'/K)\). Restrictions and prolongations remain divisorial by residue transcendence degree.

Take a projective model \(U'\) over the normalization of \(U\) in \(K'\), birational to it and carrying the map to \(T\). By crepant comparison and generic constants \(K'\), \(\rho^{\otimes m/n}\) corresponds in \hyperref[formula:B10]{(B10)} to a rational section \(s\) of the pulled-back \(P\). A local frame at the centre of \(v'\) gives zero in \hyperref[formula:B12]{(B12)} by \hyperref[res:i5-trait]{Lemma~\ref*{res:i5-trait}}, \hyperref[formula:B11]{(B11)}, with equality at any reduced special component. A scalar of order \(c\) adds \(c/m\). Thus on all orders, including on higher models,
\[
 m e M(v)=\operatorname{ord}_{v'}s.\tag{B13}\label{formula:B13}
\]
\end{proof}

\begin{lemma}[Descent by norms at all orders]\label{res:i5-norm}
In \hyperref[res:i5-scalar]{Lemma~\ref*{res:i5-scalar}}, a finite-dimensional subspace of \(K\) realizes \hyperref[formula:B14]{(B14)}. Hence \(mD\mathbf M\) descends to a generated Cartier divisor, and both divisors of \hyperref[formula:B8]{(B8)} have finite support on each model.
\end{lemma}
\begin{proof}
On \(U^\prime\) take a finite-dimensional generating space of the pulled-back line. Divide its nonzero sections by \(s\) and take norms to \(K\). They span a finite-dimensional \(A\subset K\) since norm is polynomial of degree \(D\) in the coefficients. Then
\[
 \min_{0\ne a\in A}v(a)=-mD M(v).\tag{B14}\label{formula:B14}
\]
Indeed \hyperref[formula:B13]{(B13)} and the norm formula give the lower bound, since \(\sum_{v'|v}e(v'/v)[\kappa(v'):\kappa(v)]=D\) by length in the finite DVR normalization. A general section misses the finitely many centres above \(v\) simultaneously, attaining equality.

On the normalized graph of the system \(A\), use a chart with nonzero coordinate \(a_i\) in a basis of \(A\). The ratios \(a_j/a_i\) are regular, so the fractional ideal is generated there by \(a_i\), even after any further pullback. Hence the divisor with coefficients minus the minima is Cartier and generated with these same pullback coefficients on higher models. This gives finite support on every model for \(\mathbf M\) and then for \(\mathbf D\) by \hyperref[formula:B8]{(B8)}, at bounded multiple \(mD\).
\end{proof}

\textbf{Application to \hyperref[BG-chap-complements-reduction-to-a-bounded-gap-mori-fibre-problem]{§I.5.6}.} Regularity follows from \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7}, using \hyperref[formula:V1]{(V1)}, \hyperref[formula:V4]{(V4)} and their lower-dimensional inputs. The reduced generic gap and index of \hyperref[BG-chap-complements-reduction-to-a-bounded-gap-mori-fibre-problem]{§I.5.6} give bounded actual presentations by \hyperref[BG-chap-grade-an-actual-field-consequence-for-the-last-vertical-case-of-d]{§I.4.11} and \hyperref[BG-chap-grade-stronger-boundedness-on-the-rank-one-arithmetic-generic-fibre]{§I.4.12.2}. Thus by \hyperref[res:i5-moduli]{Lemma~\ref*{res:i5-moduli}} the additional cutoff for \hyperref[formula:B8]{(B8)} depends only on \(d\).

\topic{9--10}{Projection and descent to the base}
\subsection{A relative projection inequality}\label{BG-chap-vanishing-a-relative-projection-inequality}

Use \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=21}{LB, Definition--Lemma 4.6} and \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=33}{Lemma 4.17}.

\begin{proposition}[A relative projection inequality]\label{res:i5-projection}
Let \(g:T\to Z\) be a contraction of normal projective varieties over \(k\), \(s=\dim Z>0\), with integral normal geometric generic fibre \(F\). Over the regular base open use \(\omega=\mathcal O_T(K_T-g^*K_Z)\). Suppose there, or above a big regular open, that
\[
             K_{T/Z}+C\sim_{\mathbb Q}g^*L
\]
by one rational principal adjustment, \(C\ge0\) rational, \(L\) rational Weil on \(Z\). Assume the induced marked pair \((F,C_F)\) lc and take a projective log resolution there. For any real degree \(\beta\) on Weil divisors of \(Z\) vanishing on principal divisors and nonnegative on effective ones,
\[\boxed{\ \beta(L)\ge0.\ }\tag{V18}\label{formula:V18}\] Thus \(K_T+C\sim_{\mathbb Q}g^*N\) tests \(N-K_Z\).\prooflater{i5-projection}
\end{proposition}

\subsubsection{The relative lattice map}\label{BG-chap-vanishing-the-relative-lattice-map}

Put \(K=k(Z)\), \(E=k(T)\). For a sufficiently ample Cartier divisor \(J\) on \(T\) use the lattices in the generic spaces of \[
 V_i=g_*\mathcal O_T(iJ),\quad i\ge0,\qquad W=g_*\omega(J).
\] A lattice means a stalk at a base prime or its indicated scalar extension. The sheaves are coherent torsion free over the big open. For reflexive extensions take double duals, using \(g_*\mathcal O_T(K_T+J)\otimes\mathcal O_Z(-K_Z)\) for \(W\).

\begin{lemma}[Relative Cartier on the direct image lattices]\label{res:i5-lattice}
Write \(\varphi\) for absolute Frobenius on the base, \(q=p^e\). For \(g\) as in \hyperref[res:i5-projection]{Proposition~\ref*{res:i5-projection}} there is a rational bilinear map regular in the lattices \[
                       V_{q-1}\otimes W\longrightarrow \varphi^{e*}W .
\] Its generic formula commutes with finite extension of \(K\), including inseparable extension.
\end{lemma}
\begin{proof}
Multiply to obtain relative top forms twisted by \(qJ\). At any base prime choose a separating basis \(t=(t_1,\dots,t_s)\) of \(K/k\) regular there with \(dt=\bigwedge_i dt_i\) a canonical generator. Wedging on the left with \(dt\) identifies rational relative with absolute top forms since \(E/K\) is separably generated. At primes above the DVR this uses the quotient of canonical lines even where \(g\) is singular. In a frame of \(J\) send \(\sigma\) to \[
          \sum_{0\le I_j<q} t^I
          \left[\frac{{\rm Car}_e\big(t^{(q-1)\mathbf1-I}\,dt\wedge\sigma\big)}
                           {dt}\right]^{(q)} .
\] Here \([v]^{(q)}=1\otimes v\) in the Frobenius pullback. A frame change extracts a \(q\)-th power as a first power under absolute Cartier. Each bracket belongs to the direct image lattice of \(W\) by LB, Definition--Lemma 4.6, tested at all primes over the base DVR.

For independence and scalar extension, choose any separating relative parameters \(z_1,\ldots,z_r\) of \(E/K\), \(r=d-s\) with \(d=\dim T\) in this lemma. Put \(\lambda=\bigwedge_j d\log z_j\). Since \(k\) is perfect, \(t,z\) form an absolute \(p\)-basis. With each exponent in \(\{0,\ldots,q-1\}\) write \[
                       \sigma=\sum_{I,J'} c_{I,J'}^q t^I z^{J'}\lambda .
\] As \(dt=(\prod t_j)\bigwedge d\log t_j\), Cartier selects exactly the indicated base exponent and relative exponent zero. The result is \(\sum_I t^I[c_{I,0}\lambda]^{(q)}\). Thus \(b c^q z^{J'}\lambda\), \(b\in K\), goes to zero for \(J'\ne0\) and to \(b[c\lambda]^{(q)}\) otherwise. This gives \(K\)-linearity and independence of \(t\), while the absolute formula is independent of the relative parameters. After finite extension \(K'/K\), \(E\otimes_K K'\) is a field, the old relative parameters still separate and the rules extend by additivity of \(q\)-th powers. Recomputing with a separating basis of \(K'/k\) allows arbitrary separating relative parameters there, even for inseparable \(K'/K\). In particular the extended map sends \[
                     (a^{q-1},a\lambda)\longmapsto [a\lambda]^{(q)} .
\]
\end{proof}

\subsubsection{Weights and the valuation test}\label{BG-chap-vanishing-weights-and-the-valuation-test}

\begin{proof}[Proof of {\hyperref[res:i5-projection]{Proposition~\ref*{res:i5-projection}}}]\phantomsection\label{prf:i5-projection}
On a smooth projective marked resolution \(b:R\to F\) write \(K_R+\Gamma=b^*(K_F+C_F)\), with signed SNC \(\Gamma\le1\) coefficientwise. Cover \(R\) by finitely many étale coordinate charts adapted to \(\Gamma\), with \(\lambda_\sigma\) the wedge of logarithmic coordinate differentials on each. For sufficiently ample \(J\) choose \(0\ne a\in H^0(F,J_F)\) clearing their poles downstairs, so each \(y_\sigma=a\lambda_\sigma\) belongs to \(H^0(F,\omega_F(J_F))\). These are the scalar extensions of the generic spaces. Indeed geometric normality gives a big smooth open, and a kernel presentation as dual of the dual stays reflexive after flat field extension to a normal scheme and agrees there. Global sections commute with flat extension.

Choose one finite field extension \(K'/K\) defining all these data, including a point of \(F\) where \(a\) is nonzero. The resolution and SNC tests may be kept geometric. Use the normalization \(Z'\) of \(Z\) in \(K'\), with degree \(\beta'\) given by pushforward divided by \([K':K]\) followed by \(\beta\). This is nonnegative on effective divisors and vanishes on principal ones by the field norm. Pull back the given lattices at all primes of \(Z'\). In particular these are scalar extensions of the original lattices. Their Frobenius pullbacks commute with this operation.

For any of these systems of lattices \(V\) and a nonzero generic vector \(x\), let \[
 d_V(x)=\sum_Q\beta'(Q)\operatorname{ord}_{V_Q}(x),\qquad
 b_V(x)=\sup\{l\in\mathbb R\mid
 x\in {\rm Span}_{K'}\{y\ne0\mid d_V(y)\ge l\}\}.
\] Order in a lattice is the minimum coordinate order in a lattice basis. Use the following stabilized weight, with \(\varphi\) now on \(Z'\): \[
 \tau_V(x)=\sup_{j\ge0}p^{-j} b_{\varphi^{j*}V}([x]^{(p^j)}),
 \qquad \tau_V(0)=+\infty .
\] These terms increase weakly since spanning expressions pull back and orders multiply by \(p\). Clearing poles of a rational dual basis embeds \(V\) in codimension one into a sum of divisorial lines \(\mathcal O(H)\). After pullback each nonzero coordinate bounds degree by \(p^j\beta'(H)\), so the supremum is finite off zero. The weight is scalar invariant. A line has weight its degree, in particular \(V_0\) has weight zero. We have \[
 \tau_{\varphi^{e*}V}([x]^{(q)})=q\tau_V(x),\quad
 \tau_V(x+x')\ge\min(\tau_V(x),\tau_V(x')) .
\] A lattice-preserving bilinear map gives the product inequality \(\tau(xy)\ge\tau(x)+\tau(y)\), first by multiplying spanning lists at a common Frobenius level, then by taking limits. The analogous inequality for a linear map follows in the same way.

Apply these rules on the graded domain \(\bigoplus_i (V_i)_{K'}\), using the minimum over homogeneous components. The values on \(a^i\) have a linear upper bound. Indeed the chosen point gives a rational section of the base-changed family defined at every base DVR by properness. Evaluation of \(V_i\) therefore maps to the \(i\)-th power of a single divisorial line lattice, the rational pullback of \(J\) by the section. Its value on \(a^i\) is nonzero. Write \(\gamma=\lim_i\tau(a^i)/i\), finite by superadditivity and this bound. By \hyperref[res:i5-lattice]{Lemma~\ref*{res:i5-lattice}} of \hyperref[BG-chap-vanishing-the-relative-lattice-map]{§I.5.9.1}, \[
 q\tau_W(y_\sigma)\ \ge\ \tau(a^{q-1})+\tau_W(y_\sigma),\qquad
                         \tau_W(y_\sigma)\ge\gamma .
\]

Fix \(l>0\) clearing the marked relation and denominators. Since \(C\ge0\), multiplication gives \[
             W^{\otimes l}\otimes\mathcal O_Z(-lL)\longrightarrow V_l
\] in the original lattices. Use the relation in the relative canonical frame and test at primes over the regular base open. On \(y_\sigma^{\otimes l}\) with a fixed nonzero rational generator of the line, the image is \(a^l h_\sigma\) where on the resolution \[
                 \operatorname{div}_R h_\sigma
                       =l(\operatorname{div}_R\lambda_\sigma+\Gamma).
\] This follows by pulling back the marked relation, so holds at exceptional orders too. In particular \(h_\sigma^{-1}\) is regular on its chart. The weight of \(a^l h_\sigma\) is at least \(l(\gamma-\beta(L))\).

For rational \(\gamma'>\gamma\) apply LB, Lemma 4.17, with distinguished element \(a\). Use a rational frame of \(J\) to embed the graded domain into a polynomial ring in one variable over the function field of the resolution over \(K'\). Extend the resulting Krull valuation \(w\) to that field with its grading variable and the auxiliary rational powers in the lemma. It is trivial on \(K'\). For some \(e_0>0\) in its value group, \[
             w(a)\le\gamma'e_0,\qquad
             w(x)\ge b e_0\quad(0\ne x,\ b\in\mathbb Q,\ b\le\tau(x)).
\] Take the chart of the centre on the proper resolution. There \(w(h_\sigma)\le0\), so \(w(a^lh_\sigma)\le l\gamma'e_0\). It follows that \(\gamma-\beta(L)\le\gamma'\), by using rational intermediate bounds. Let \(\gamma'\) decrease to \(\gamma\). This proves \hyperref[formula:V18]{(V18)}.
\end{proof}

\subsection{Descent to a Mori base with a prescribed fractional correction}\label{BG-chap-vanishing-descent-to-a-mori-base-with-a-prescribed-fractional-correction}

\begin{lemma}[Vertical primes in relative rank one]\label{res:i5-vertical}
Keep the inputs of \hyperref[BG-chap-vanishing-inputs-and-claims]{§I.3.1} through \(d=\dim T\). Let \(g:T\to Z\) be a projective contraction with \(T\) projective rationally factorial of Fano type, \(\rho(T/Z)=1\), \(0<s=\dim Z<d\). Then \(Z\) is \(\mathbb Q\)-factorial and vertical primes correspond bijectively to primes \(Q\) of \(Z\), with \(g^*Q=m_QV_Q\).
\end{lemma}
\begin{proof}
A vertical prime has degree zero on the ray by testing general fibres. A Cartier multiple descends by \hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{§I.2.26}, including its section by contraction. Its image is therefore a prime \(Q\) supporting a Cartier multiple, with just this prime \(V_Q\) above it. Every \(Q\) occurs by the principal ideal theorem over its DVR. Thus \(Z\) is rationally factorial and \(g^*Q=m_QV_Q\).
\end{proof}

\begin{lemma}[A log Fano witness with prescribed lower bound]\label{res:i5-descent}
In the setting of \hyperref[res:i5-vertical]{Lemma~\ref*{res:i5-vertical}}, assume the following data.
\begin{itemize}
\tightlist
\item
  There is an effective rational lc marking \(\Sigma\) with \(K_T+\Sigma\sim_{\mathbb Q}g^*N_0\), where \(-N_0\) is nef and semiample. It suffices that this relation hold with nef \(-N_0\) and that the pair admit an lc principal completion \(\Lambda\ge\Sigma\). In the semiample case use \hyperref[formula:D4]{(D4)} on the projective lc pair to obtain such a completion.
\item
  The geometric generic fibre \(F\) is integral normal. The marked generic fibre admits a log resolution over a \textbf{finite separable} extension of \(K=k(Z)\), remaining smooth with SNC marking geometrically and giving the marked lc relation on \(F\). The reduced total marking on this resolution must stay reduced SNC after geometric base change. Its components may split. The bounded presentations in both applications give this property by smoothness of the marked strata.
\item
  On \(Z\) take \(0\le U<1\) rational with \[
                          G=\{g^*U\}\le\alpha\Sigma,\qquad 0\le\alpha<1 .
  \] These include \(U=0\).
\end{itemize}

Then \[\boxed{\text{there is a klt log Fano witness }\Xi_Z\ge U
                              \text{ on } Z.}\tag{V19}\label{formula:V19}\] The proof uses no same-dimensional absolute D and no generation theorem for the moduli part.\prooflater{i5-descent}
\end{lemma}

\subsubsection{A generic perturbation}\label{BG-chap-vanishing-a-generic-perturbation}

\begin{lemma}[A klt perturbation on the geometric generic fibre]\label{res:i5-perturb}
Under the hypotheses of \hyperref[res:i5-descent]{Lemma~\ref*{res:i5-descent}}, there exist an ample rational \(A\) on \(Z\) and an effective klt \(\Pi\) with \(K_T+\Pi\sim_{\mathbb Q}-g^*A\). For all sufficiently small rational \(u>0\), \[
 C=(1-u)\Sigma+u\Pi,\quad C\ge G,\qquad
 K_T+C\sim_{\mathbb Q}g^*N,\quad N=(1-u)N_0-uA ,
\] and \((F,C_F)\) is klt.
\end{lemma}
\begin{proof}
Choose \(A\) small, subtract its pullback from the ample negative adjoint of a klt witness, and apply the diluted ample addition. The assertion about \(F\) needs proof since \(\Pi_F\) can be unbounded.

On a joint resolution over \(F\), only the finitely many zero tests for \(\Sigma_F\) require positivity for \(\Pi_F\), by linearity. On the given geometric SNC presentation each such order is centred on a coefficient-one stratum by the logarithmic parameter bound of \hyperref[BG-chap-trace-the-smallest-marked-candidate]{§I.1.4}. Blowing up the stratum decreases the sum of incident orders until the prime is displayed. The marked strata are geometrically smooth, so their components split over a finite separable extension, and likewise after each such blowup. Spread this finite chain over an étale base change on an open. There \(\Pi\) stays klt by étale pullback of a log resolution. Localizing at the generic base point preserves the discrepancy in a base frame. A Cartier multiple gives the same order after geometric extension since the displayed prime is geometrically reduced. Thus these discrepancies are positive, without any uniform lower bound on \(u\).
\end{proof}

\subsubsection{The cost of a multiple fibre}\label{BG-chap-vanishing-the-cost-of-a-multiple-fibre}

\begin{lemma}[The contribution of multiple fibres]\label{res:i5-cost}
With \(C,N\) as in \hyperref[res:i5-perturb]{Lemma~\ref*{res:i5-perturb}} one has \[\beta(N-K_Z-U)\ge0\tag{V20}\label{formula:V20}\] for every degree of \hyperref[BG-chap-vanishing-a-relative-projection-inequality]{§I.5.9}. Consequently \(D=-(K_Z+U)\) is big.
\end{lemma}
\begin{proof}
For \(U=0\) use \hyperref[res:i5-projection]{Proposition~\ref*{res:i5-projection}}, \hyperref[formula:V18]{(V18)}. At a prime \(Q\) of \(U\) put \(m=m_Q\), \(b=G(V_Q)\), \(mU_Q=j+b\). As \(C(V_Q)\ge b\) and \(0\le j\le m-1\), it suffices to gain \(m-1\) from normalization.

Adjoin an \(m_Q\)-th root of a uniformizer at each of these finitely many \(Q\). Let \(Z_1\) be the finite normalization, \(T_1\) the normalization of the main component over \(Z_1\), with maps \(\pi,\rho\) to \(Z,T\). The generic fibre stays geometrically integral and normal. Around each base DVR we may assume both bases regular and both finite base change and original morphism flat. The product there is integral by flatness and generic integrality. Finiteness of \(\rho\) and the original vertical prime test exclude divisors over omitted loci.

At those primes the relative canonical line before normalization is the pulled-back one. Indeed on the regular total and base charts the morphism is a local complete intersection by its graph, and flatness preserves the regular equations on base change. The determinant of the conormal sequence in the ambient smooth presentation gives the canonical line with precisely this base change, with the usual identification of relative top forms on the smooth generic open. After normalization one has \[
                  K_{T_1/Z_1}=\rho^*K_{T/Z}-D_{\rm cond},\qquad
                  D_{\rm cond}\ge0
\] in the same relative frames. At a local ring \(R\) of the fibre product with normalization \(R^\nu\), finite duality gives \({\rm Hom}_R(R^\nu,\omega_R)\). In the common fraction field, after trivializing the Gorenstein canonical line, this is \(\{x:xR^\nu\subset R\}\). See \href{https://stacks.math.columbia.edu/tag/0AU3}{Stacks Project, Duality for Schemes §48.19, items 4, 6 and 8} for duality, finite maps and regular immersions. One may first take a single root change and then the further finite change. The effective conductor terms add with pullback in these frames, since the intermediate normalized total space is again regular at its primes. This argument uses no separable trace on the base.

For the single root at \(Q\), the base extension at that DVR is given by \(s^m=t\), \(t\) its uniformizer. This is a DVR by the Eisenstein equation, also when \(p\mid m\). At \(V_Q\) the old total DVR \(A_0\) has \(t=c x^m\) with \(x\) its parameter and \(c\) a unit. The ring \(R=A_0[s]/(s^m-t)\) before normalization is a domain, and \(s/x\) is an integral unit on its normalization. For any conductor element \(\xi=\sum_{i=0}^{m-1}a_i s^i\), the product \(\xi(s/x)^{m-1-i}\) belongs to \(R\). Its coefficient at \(s^{m-1}\) is \(a_i/x^{m-1-i}\). Thus \(x^{m-1-i}\) divides \(a_i\) for every \(i\). At any normalized prime above this one, \[
                    v(\xi)\ge (m-1)v(x).
\] The bound persists on the composite cover. Taking each root first in turn proves \(D_{\rm cond}+\rho^*C\ge \rho^*g^*U\).

Consequently the effective marking \(C_1=\rho^*C+D_{\rm cond}-\rho^*g^*U\) on \(T_1\) has the same geometric generic pair and satisfies \[
          K_{T_1/Z_1}+C_1\sim_{\mathbb Q}g_1^*\pi^*(N-K_Z-U).
\] Here \(g_1:T_1\to Z_1\) is a contraction since its geometric generic fibre is integral and \(Z_1\) is normal. Apply \hyperref[res:i5-projection]{Proposition~\ref*{res:i5-projection}}, \hyperref[formula:V18]{(V18)} with the degree induced by pushforward and division by the finite field degree. The prime pull-push formula proves \hyperref[formula:V20]{(V20)}.

Every functional on numerical classes nonnegative on effective divisors gives such a degree since \(Z\) is rationally factorial. By separation \(N-K_Z-U\) is pseudo-effective. Adding the ample \(-N\) makes \(D=-(K_Z+U)\) big.
\end{proof}

\subsubsection{The ample model and vertical primes}\label{BG-chap-vanishing-the-ample-model-and-vertical-primes}

\begin{lemma}[The ample model and its vertical primes]\label{res:i5-ample}
In \hyperref[res:i5-cost]{Lemma~\ref*{res:i5-cost}} there is a Fano type model \(g^\prime:T^\prime\to W\) over the ample model of \(D\), with the vertical prime correspondence and multiplicities inherited from \hyperref[res:i5-vertical]{Lemma~\ref*{res:i5-vertical}}. The map \(Z\dashrightarrow W\) extracts no prime. The divisor \(D_W=-(K_W+U_W)\) is ample rational Cartier and \(a^*D\ge b^*D_W\) on a common smooth graph \(a,b\).
\end{lemma}
\begin{proof}
Run a \(g^*D\)-program on \(T\) to a nef semiample end with contraction to \(W\). Effectivity up to rational equivalence excludes Mori type. Projection and the effective exceptional comparisons identify the divisible section ring throughout with that of \(D\). Thus \(k(W)=k(Z)\) by bigness, using a very ample summand in a multiple of \(D\).

The primes now mapping into codimension at least two of \(W\) are finite by flatness on an open and Noetherianity. Run the program of their reduced sum over \(W\). Effectivity excludes fibre type and only summands can contract. At the semiample end every divisible multiple has ordinary image \(\mathcal O_W\) by generic constants and the height-one tests. Generation by \(1\) excludes any remaining summand. Absolute Fano type persists since these are steps on the face exposed by an ample pullback from \(W\).

Write \(g':T'\to W\) for the result. A vertical prime on \(T'\) is a surviving prime over some \(Q\) on \(Z\), by equality of the base fields. Each prime \(Q'\) on \(W\) has a prime above it, by the principal ideal theorem over its generic point. Thus its order on \(k(Z)\) was a prime order on \(Z\), and the corresponding prime on \(T'\) is unique with unchanged multiplicity. This proves that \(Z\dashrightarrow W\) extracts no prime. It also proves, writing \(U_W\) for the pushforward, that \[
                 D_W=-(K_W+U_W)\ \text{is ample rational Cartier}.
\] Indeed the transformed \(g^*D\) is an ample pullback up to a rational principal adjustment. The function has zero divisor on the generic fibre, hence belongs to \(k(W)\). Absorb it downstairs and compare coefficients over each \(Q'\), obtaining \(g'^*D_W\). On a common smooth graph \(a,b\) over \(Z,W\), \(a^*D\ge b^*D_W\). At each prime use a divisible member on \(W\) avoiding its centre, also a section on \(Z\) by ring equality.
\end{proof}

\subsubsection{A derived splitting at the canonical marking}\label{BG-chap-vanishing-a-derived-splitting-at-the-canonical-marking}

\begin{lemma}[Derived splitting at the canonical marking]\label{res:i5-split}
On the model of \hyperref[res:i5-ample]{Lemma~\ref*{res:i5-ample}}, put \(M=K_W+U_W\). For a marked resolution \(v:W_1\to W\), the map \(\omega_W\to Rv_*\mathcal O_{W_1}(\lfloor v^*M\rfloor)\) splits and \((W,U_W)\) is klt.
\end{lemma}
\begin{proof}
The principal completion \(\Lambda\) remains lc and crepant on \(T'\) since no prime was extracted. Set \[
 M=K_W+U_W,\qquad P=g'^*M,\qquad J=\lfloor P\rfloor .
\] By the prime calculation \(\{P\}\) is the transform of \(G\), so \(\{P\}\le\alpha\Lambda'\). It is klt on the bare klt rationally factorial \(T'\). A klt log Fano witness dominating \(\{P\}\) is obtained by mixing \(\Lambda'\) with a small fraction of a klt witness. Relative \hyperref[formula:V6]{(V6)} applies since \(P\) is a pullback, giving \[
                         Rg'_*\mathcal O_{T'}(J)=\omega_W .
\] For the ordinary image the generic constants and the prime inequalities give exactly \(\mathcal O_W(\lfloor M\rfloor)\).

For a marked resolution \(v:W_1\to W\), pull back effective rational Cartier divisors \({\rm div} f+M\) to obtain
\[
 \omega_W\longrightarrow Rv_*\mathcal O_{W_1}(\lfloor v^*M\rfloor).
\]
For the retraction resolve the graph by \(u:R\to T'\), \(h:R\to W_1\) with \(vh=g'u\), including the markings. Pull sections from \(W_1\) to \(\mathcal O_R(\lfloor h^*v^*M\rfloor)\) and pass from ordinary to derived image by truncation. Since \(h^*v^*M=u^*P\), \hyperref[formula:V1]{(V1)} on \(T'\) for the klt fraction \(\{P\}\) computes the pushforward by \(u\) as \(\mathcal O_{T'}(J)\) in degree zero. Pushing to \(W\) gives the retraction by the preceding derived identity. The composite on the torsion-free \(\omega_W\) is generically the identity.

Apply proper duality and take cohomological degree \(-s\) for the normalized dualizing complexes. The resulting split surjection is \[
 v_*\mathcal O_{W_1}(K_{W_1}-\lfloor v^*M\rfloor)
                   \longrightarrow {\mathcal H}om(\omega_W,\omega_W)=\mathcal O_W .
\] Indeed the lowest possible dualizing degree on \(W\) is \(-s\), with cohomology \(\omega_W\) there. The map is generically the identity, so \(1\) passes all prime tests upstairs. Thus \(K_{W_1}-\lfloor v^*M\rfloor\ge0\), exactly klt for \((W,U_W)\), without Cohen--Macaulay or prime-to-\(p\) index assumptions on \(W\).
\end{proof}

\begin{proof}[Proof of {\hyperref[res:i5-descent]{Lemma~\ref*{res:i5-descent}}}]\phantomsection\label{prf:i5-descent}
Apply \hyperref[res:i5-perturb]{Lemma~\ref*{res:i5-perturb}} and \hyperref[res:i5-cost]{Lemma~\ref*{res:i5-cost}}. On the ample model of \hyperref[res:i5-ample]{Lemma~\ref*{res:i5-ample}}, \hyperref[res:i5-split]{Lemma~\ref*{res:i5-split}} gives klt of \((W,U_W)\). Complete by \(E_W\sim_{\mathbb Q}D_W\) preserving klt by \hyperref[formula:D4]{(D4)}. In the same principal frame the increment over \(U\) on \(Z\) is
\[
 a_*(a^*D-b^*D_W+b^*E_W)\ge0.
\]
The resulting adjoint is crepant to \(M+E_W\), hence klt. The increment is big, rationally equivalent to \(D\). Replace a small fraction by the effective part of its Kodaira decomposition, preserving klt. The remaining negative adjoint is ample. This proves \hyperref[formula:V19]{(V19)}.
\end{proof}

\topic{11--13}{From the base to the complement}
\subsection{A product with a line and transfer of the principal relation}\label{rev:binary}
We return to \hyperref[formula:B8]{(B8)}. The two assumptions needed for the product are now available in the application, by \S\ref{BG-chap-complements-a-generated-moduli-divisor-from-bounded-arithmetic-generic-pairs} and \S\ref{BG-chap-vanishing-descent-to-a-mori-base-with-a-prescribed-fractional-correction}. In the construction below we use only those assumptions and lower-dimensional B. In relative dimension at least two, \(t+1\le d-1\).

\begin{lemma}[A sub-lc marking on the product with a line]\label{res:i5-binary}
In \hyperref[formula:B8]{(B8)} let \(p>t>0\) and suppose \(b\mathbf M\) descends as a generated Cartier divisor, with discriminant traces of finite support. For each multiple \(q\ge2t\) of \(b\), a smooth higher base \(U_1\) carries a product \(U_1\times\mathbb P^1\) with sub-lc marking \(\Xi_1\) satisfying \hyperref[formula:B9]{(B9)} at \(q_0=4q\).
\end{lemma}
\begin{proof}
Take a multiple \(q\ge2t\) of \(b\) and a smooth higher \(U_1\) with \(D_1=D_{U_1}\) of SNC support, since \(K+D\) pulls back above descent. All coefficients are \(\le1\) by lc. Choose \(t+1\) sections \(s_0,\ldots,s_t\) generating \(qM_1\) for \(M_1=M_{U_1}\), decreasing common zero dimension by general choices. On \(\pi_1:X_1=U_1\times\mathbb P^1\to U_1\) take the Cartier divisor \(J_1\) given by \[
                        \sum_{i=0}^t s_i x_0^{t-i}x_1^i=0 .
\] All fibres see a nonzero binary form. Put \(\lambda=(2-t/q)/4\) and let \(H_1,\ldots,H_4\) be four distinct constant sections of this product over \(U_1\). With \(\Xi_1=\pi_1^*D_1+J_1/q+\lambda\sum H_i\), one has \[K_{X_1}+\Xi_1=\pi_1^*\mu^*L_0+q_0^{-1}\operatorname{div}\gamma,\qquad
       q_0=4q,\tag{B9}\label{formula:B9}\] for a rational function \(\gamma\), by the displayed degree sum. Indeed \(J_1\) has class \(\pi_1^*(qM_1)+tH\), \(H\) the class of a constant section, and \(t/q+4\lambda=2\). Clearing by \(4q\) gives the displayed function, with no index of \(L_0\) in the clearing.

\textbf{Sub-lc test.} At a divisorial valuation \(v\) above a product chart with line coordinate \(z\), let \(A\) be the log discrepancy for the product pullback of the reduced SNC support of \(D_1\). Then
\[
 v(\partial_z h)\ge v(h)-A .
\]
Indeed for a local top logarithmic base generator \(\omega\), the order of \(\omega\wedge dz\) is \(A-1\). At the DVR the pullback of \(\omega\) is logarithmic and \(dh\) lies in the logarithmic module times the uniformizer to \(v(h)\), so \(\omega\wedge dh\) has order \(\ge v(h)-1\).

Differentiate the local polynomial of \(J_1\) as many times as the highest degree with unit coefficient at the base centre. This gives a unit since \(p>t\), so \(v(J_1)\le tA\). At most one constant section contributes, with order \(\le A\) by its linear equation. The discrepancy for \(\pi_1^*D_1\) is at least \(A\ge0\), and \(t/q+\lambda\le1\), proving sub-lc without separability.
\end{proof}

\begin{proposition}[Transfer of the principal complement]\label{res:i5-transfer}
In \hyperref[res:i5-mori]{Proposition~\ref*{res:i5-mori}} assume \(U\) is of Fano type, \(t>0\), the relative dimension is at least two and the conclusion of \hyperref[res:i5-moduli]{Lemma~\ref*{res:i5-moduli}} holds with bounded \(b\). Then \hyperref[res:i5-binary]{Lemma~\ref*{res:i5-binary}} with bounded \(q\) and Theorem~\ref{BG-assertion-B} in dimension \(t+1\) give an lc complement \(B+f^*G\) of bounded principal index.
\end{proposition}
\begin{proof}
For the application to complements, the thresholds on \(U\) in \hyperref[formula:B8]{(B8)} are the ordinary thresholds by resolution, so \(D_U\) is effective hyperstandard by \hyperref[res:i5-prime]{Corollary~\ref*{res:i5-prime}} in \hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4}. Push \hyperref[formula:B9]{(B9)} to \(X=U\times\mathbb P^1\). Its pair \((X,\Xi)\) is effective lc by crepancy. The \(J_1\) term has no vertical prime and contributes only bounded multiples of \(1/q\) to horizontal coefficients. Even if a constant section is a component, the total horizontal coefficients are \(i/q+j\lambda\) with \(0\le i\le t\), \(j=0,1\). For each occurring value \(a\) adjoin \(1-a\) to the finite seed for \(D_U\). The variety \(X\) is of Fano type by the product witness. Its negative adjoint is nef since \(-L_0\) is nef by pullback and lifting curves. Apply absolute B in dimension \(t+1\).

The increment of that complement is vertical by degree zero on the generic projective line, hence an actual \(\pi^*G\) for some effective rational Weil \(G\) on \(U\). At a common multiple \(l\) of the lower index, \(q_0\) and \(n\), \hyperref[formula:B9]{(B9)} gives \[
                              l(L_0+G)=\operatorname{div}w
\] since the resulting function on the generic line is constant. Thus \(G\) is rational Cartier. On each model above \(U_1\) the product prime over \(P\) in \hyperref[formula:B9]{(B9)} gives \(\operatorname{ord}_P\mu^*G\le\tau_P\), as no horizontal term contains its generic point. Every base order occurs there after refinement. A divisorial order of \(k(Y)\) nontrivial on \(k(U)\) restricts to a multiple of a divisorial order. Indeed residue transcendence degree rises by at most \(\operatorname{trdeg}_{k(U)}k(Y)\) by lifting independent residues, giving at least \(t-1\) downstairs and at most that by adjoining a positive-value element. Normalizing in \(k(U)\) over a uniformizer and residue basis lifts displays the order. Thus \hyperref[formula:B8]{(B8)} gives lc of \(B+f^*G\), and \hyperref[formula:B5]{(B5)} gives the principal relation at index \(l\).
\end{proof}

\subsection{Descent to the Mori base and assembly}\label{BG-chap-complements-descent-to-the-mori-base-and-assembly}

\begin{corollary}[Fano type of the Mori base]\label{res:i5-base}
The positive-dimensional base in \hyperref[res:i5-mori]{Proposition~\ref*{res:i5-mori}} is of Fano type after a dimension-only cutoff.
\end{corollary}
\begin{proof}
Apply \hyperref[res:i5-projection]{Proposition~\ref*{res:i5-projection}} and \hyperref[res:i5-descent]{Lemma~\ref*{res:i5-descent}}, \hyperref[formula:V18]{(V18)}--\hyperref[formula:V19]{(V19)} of §§\hyperref[BG-chap-vanishing-a-relative-projection-inequality]{I.5.9}--\hyperref[BG-chap-vanishing-descent-to-a-mori-base-with-a-prescribed-fractional-correction]{I.5.10} with zero fractional correction. In \hyperref[BG-chap-complements-reduction-to-a-bounded-gap-mori-fibre-problem]{§I.5.6} the total space is projective rationally factorial of Fano type, \(\rho(Y/U)=1\), the marking is lc with \(K_Y+B\sim_{\mathbb Q}f^*L_0\), \(-L_0\) nef, and \hyperref[BG-chap-complements-marked-adjunction-and-transport]{§I.3.11} supplies an lc principal completion. Steps 1--3 in the proof of \hyperref[res:i5-compact]{Lemma~\ref*{res:i5-compact}} in \hyperref[BG-chap-complements-a-finite-collection-of-compact-families]{§I.5.8.1} give geometric normality and integrality and a marked log resolution over a finite separable extension of \(k(U)\) with smooth geometric SNC data and the lc identity, uniformly at the reduced data by the same subsequence argument. Thus \hyperref[formula:V19]{(V19)} gives a klt log Fano witness on \(U\). Its perturbation requires no application of \hyperref[BG-chap-complements-a-generated-moduli-divisor-from-bounded-arithmetic-generic-pairs]{§I.5.8} to the auxiliary klt marking.
\end{proof}

\begin{lemma}[Principal moduli for the conic case]\label{res:i5-line}
In relative dimension one over the base of \hyperref[res:i5-base]{Corollary~\ref*{res:i5-base}}, one function makes a bounded multiple of \(\mathbf M\) principal on all models. Theorem~\ref{BG-assertion-B} in dimension \(t\) then gives the required complement.
\end{lemma}
\begin{proof}
In relative dimension one the squared form of \hyperref[res:i5-conic]{Lemma~\ref*{res:i5-conic}} in \hyperref[BG-chap-complements-the-horizontal-remainder-and-the-conic-case]{§I.5.5} gives zero in \hyperref[formula:B12]{(B12)} at every base order. Indeed after splitting in degree at most two the product of the DVR with the projective line marked at zero and infinity has reduced special fibre of threshold one by SNC, with generator \((dx/x)^{\otimes2}\). Apply tame scaling from \hyperref[res:i5-scalar]{Lemma~\ref*{res:i5-scalar}} in \hyperref[BG-chap-complements-matching-the-marked-divisor-and-descent]{§I.5.8.3}. At a common multiple of two and the \hyperref[formula:B5]{(B5)} index the generators have the same generic divisor, hence differ by a base function. Thus this multiple of \(\mathbf M\) is principal on all models by one function. By \hyperref[formula:B8]{(B8)} the ordinary pair \((U,D_U)\) is lc with nef rational Cartier negative adjoint, crepant higher traces and the \hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4} seed. Apply lower B and transfer as in the proof of \hyperref[res:i5-transfer]{Proposition~\ref*{res:i5-transfer}} in \S\ref{rev:binary} using every base order, clearing also the principal moduli index.
\end{proof}

In higher relative dimension apply \hyperref[res:i5-transfer]{Proposition~\ref*{res:i5-transfer}} in \S\ref{rev:binary} directly. The further cutoffs use only the reduced gap and index, resulting presentations and extension degrees, and \(p>d\) for differentiation. Take common multiples for each seed as in \hyperref[BG-chap-complements-target-dependencies-and-order]{§I.3.10}. These reductions use the \hyperref[BG-chap-grade-log-fano-witnesses-on-the-families-of-original-weak-targets]{§I.4.12.3} witnesses and, for \(d\ge3\), no absolute D in dimension \(d\).

\subsection{Step V. Complements after boundedness}\label{BG-chap-assembly-v.-complements-after-boundedness}

\begin{proof}[Proof of Theorem~\ref{BG-assertion-B}]
The cases of dimensions one and two are given in \hyperref[BG-chap-complements-target-dependencies-and-order]{§I.3.10}. For \(d\ge3\), start at \(P_0\) of \hyperref[BG-chap-guide-order-of-the-constants]{§2.3}. From curves and C, \hyperref[res:i5-horizontal]{Theorem~\ref*{res:i5-horizontal}}, \hyperref[res:i5-threshold]{Lemma~\ref*{res:i5-threshold}} and \hyperref[res:i5-gap]{Proposition~\ref*{res:i5-gap}} in §§\hyperref[BG-chap-complements-horizontal-coefficients-by-induction-on-total-dimension]{I.5.1}--\hyperref[BG-chap-complements-the-rank-one-case-and-exceptional-gap]{I.5.2} give horizontal coefficients, thresholds and the exceptional gap. General \hyperref[formula:B3]{(B3)} uses the model from II at the klt big-boundary threshold. In \hyperref[BG-chap-complements-families-rounding-and-the-nonexceptional-reduction]{§I.5.3} retain the witnesses of Arithmetic boundedness \hyperref[BG-chap-grade-log-fano-witnesses-on-the-families-of-original-weak-targets]{§I.4.12.3}. At each fixed prime the generic model results apply there, and finite purely inseparable parameter extensions preserve geometric points. Thus \hyperref[res:i5-families]{Lemma~\ref*{res:i5-families}} and \hyperref[res:i5-exceptional]{Corollary~\ref*{res:i5-exceptional}} cover the family and exceptional cases for arbitrary seeds without further exclusions.

For \hyperref[res:i5-local]{Theorem~\ref*{res:i5-local}} in \hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4} induct on total dimension. Apply the lower local assertion over the finite Stein base of the floor for positive-dimensional image (the excluded set has closed image), lower absolute B for point image. For the relative lift in that proof put \(H=-n(K+B')\). Apply \hyperref[res:i3-relative]{Proposition~\ref*{res:i3-relative}} to \(H-S\) with klt boundary \(\Gamma-S\), since \(H-(K+\Gamma)\) is relatively ample. Use \hyperref[formula:D2]{(D2)} over the affine open. After the final \(-S\)-program apply LB, Lemma~6.3 at closed points of the floor and shrink away from the image of the non-lc locus. Retaining the ideal threshold, including zero, realizes the normalized minimum at each base prime. The principal relation in \hyperref[res:i5-prime]{Corollary~\ref*{res:i5-prime}} gives \hyperref[formula:B5]{(B5)}--\hyperref[formula:B6]{(B6)} with full multiplicity over the actual base.

In the nonexceptional case apply \hyperref[res:i5-floor]{Lemma~\ref*{res:i5-floor}}, \hyperref[res:i5-remainder]{Lemma~\ref*{res:i5-remainder}} and \hyperref[res:i5-mori]{Proposition~\ref*{res:i5-mori}}. For the rounded \(S+E\) in §§\hyperref[BG-chap-complements-the-horizontal-remainder-and-the-conic-case]{I.5.5}--\hyperref[BG-chap-complements-reduction-to-a-bounded-gap-mori-fibre-problem]{I.5.6}, relative bigness of \(E\) gives \hyperref[BG-chap-complements-a-lift-before-c]{§I.3.12}. Otherwise contract its semiample transform, take the crepant dlt modification and run the canonical program over that contraction. On the modification the reduced horizontal marking gives a fresh generic bare gap by \hyperref[BG-chap-complements-the-rank-one-case-and-exceptional-gap]{§I.5.2}. Bare discrepancies do not decrease in the subsequent program. The full marking stays crepant throughout. For a point Mori base use C and \hyperref[BG-chap-complements-families-rounding-and-the-nonexceptional-reduction]{§I.5.3}. Otherwise apply \hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4} at the reduced seed on a dense open for the generic index, and with the full seed at individual primes for coefficients. Only the reduced index and fixed gap affect the cutoff.

Apply \hyperref[res:i5-moduli]{Lemma~\ref*{res:i5-moduli}}. Complements §§\hyperref[BG-chap-complements-a-finite-collection-of-compact-families]{I.5.8.1}--\hyperref[BG-chap-complements-matching-the-marked-divisor-and-descent]{I.5.8.3} give \hyperref[formula:B8]{(B8)} at all orders, bounding the extension of constants independently of the degree of the parameter map. For Fano type of the Mori base use \hyperref[res:i5-base]{Corollary~\ref*{res:i5-base}}, which applies Vanishing §§\hyperref[BG-chap-vanishing-a-relative-projection-inequality]{I.5.9}--\hyperref[BG-chap-vanishing-descent-to-a-mori-base-with-a-prescribed-fractional-correction]{I.5.10}, \hyperref[formula:V18]{(V18)}--\hyperref[formula:V19]{(V19)}, with zero fractional correction, III, the geometric tests of Complements \hyperref[BG-chap-complements-a-finite-collection-of-compact-families]{§I.5.8.1} and the perturbation in Vanishing \hyperref[BG-chap-vanishing-a-generic-perturbation]{§I.5.10.1}. The latter checks only the old zero places on a common resolution and does not invoke bounded presentations for the auxiliary klt pair. In relative dimension one apply \hyperref[res:i5-line]{Lemma~\ref*{res:i5-line}} using the rational or separable quadratic marks and squared generator of \hyperref[BG-chap-complements-descent-to-the-mori-base-and-assembly]{§I.5.12}. Otherwise \hyperref[res:i5-transfer]{Proposition~\ref*{res:i5-transfer}} of \S\ref{rev:binary} uses the product of the \(t\)-dimensional base with a line, so \(B_{t+1}\) is available since \(t+1\le d-1\). Transfer by equality at all orders. Thus \(P_1\) of \hyperref[BG-chap-guide-order-of-the-constants]{§2.3} is fixed before \(R\). For each seed raise the finitely many principal relations to a common index. Integrality and monotonicity give the rounding inequality, and exceptionality forces klt. This proves B.
\end{proof}

\clearpage
\nextcontentspage
\section{Vanishing on a log Calabi--Yau stratum}\label{rev:I6}\markright{I.6\enspace Restriction and positive tests}
We now use Theorem~\ref{BG-assertion-B} at a single seed. We dispose
of the remaining negative degrees, reduce to a stratum carrying a
positive degree and establish the trace estimates needed after restriction.
The absolute positive case is concluded in \chref{I9}.

\topic{1--3}{The fixed index, splitting and negative degrees}
\subsection{The fixed seed, transfer and the splitting input}\label{BG-chap-vanishing-the-fixed-gap-input-actually-needed}

\begin{lemma}[Transfer of the fixed complement to a Fano type model]\label{res:i6-transfer}
\phantomsection\label{BG-transfer-complement} Fix \(n=n(d,\{1\})\). Under Theorem B and the reduction \hyperref[formula:C1]{(C1)}, every projective Fano type \(d\)-fold \(X\) admits an effective lc completion \(\Sigma_X\) with \(n(K_X+\Sigma_X)\sim0\). The transfer from the bare ample model preserves the principal tensor and needs no uniform gap for the initial witness. Every effective completion on \(X\) pushes to an effective one on that model.
\end{lemma}
\begin{proof}
A rational klt log Fano witness has some positive discrepancy gap on a fixed log resolution. Apply the reduction \hyperref[formula:C1]{(C1)} with this witness. It gives a birational contraction to a klt Fano \(Z\) with \(A_Z(v)\le1\) at every prime of \(X\). Apply B to \((Z,0)\), obtaining \(\Pi\) with \(n(K_Z+\Pi)=\operatorname{div}_Z w\). In compatible canonical frames put
\[
 \Sigma_X=\tfrac1n\operatorname{div}_X w-K_X,\qquad
 \operatorname{coeff}_v\Sigma_X=1-A_Z(v)+v(\Pi)\ge0 .
\]
The same principal tensor computes every discrepancy on both sides, so \((X,\Sigma_X)\) is lc. Conversely any effective completion on \(X\) pushes to an effective one on \(Z\), since no prime is extracted. The test uses no separate pullback of \(K_X\). Only the reduction is needed, independently of the witness gap.
\end{proof}

\textbf{Actual generic inputs.} Use §§\hyperref[BG-chap-grade-an-actual-field-consequence-for-the-last-vertical-case-of-d]{I.4.11}--\hyperref[BG-chap-grade-canonical-recovery-of-bare-and-marked-fano-models]{I.4.12} at gap \(1/n\), taking the fixed-data cutoffs and \(p>d+1\). In the two programs of §§\hyperref[BG-chap-vanishing-a-natural-inclusion-through-the-negative-rank-one-program]{I.6.2}--\hyperref[BG-chap-vanishing-closing-the-strictly-negative-and-non-big-endpoints]{I.6.3} starting with extraction below \(1/n\), the gap persists on Mori outputs, \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7} gives regularity of the field extension over a positive-dimensional base and localization gives the lc marking with its \(n\)-th principal identity. Thus \hyperref[BG-chap-grade-an-actual-field-consequence-for-the-last-vertical-case-of-d]{§I.4.11} gives the points of \hyperref[formula:V9]{(V9)}, and \hyperref[BG-chap-grade-the-horizontal-input-h-for-absolute-vanishing]{§I.4.12.1} gives \textbf{H} for point outputs.

For \hyperref[formula:V19]{(V19)} apply the transfer tests of \hyperref[BG-chap-complements-a-finite-collection-of-compact-families]{§I.5.8.1} to the bounded marked presentations of Arithmetic boundedness \hyperref[BG-chap-grade-stronger-boundedness-on-the-rank-one-arithmetic-generic-fibre]{§I.4.12.2} on the fixed \(1/n\) grid. In any sequence of failures with \(p\to\infty\), pass to a minimal horizontal closure containing infinitely many terms. Normalization, components, the two reflexive kernels for the principal identity and the marked resolution give geometric normality, integrality and lc on an open after finite étale change. Its residue extensions are separable and the smooth marked strata remain SNC geometrically, contradicting failure of the \hyperref[BG-chap-vanishing-descent-to-a-mori-base-with-a-prescribed-fractional-correction]{§I.5.10} presentation.

\begin{lemma}[Uniform global F-regularity under H]\label{res:i6-splitting}
Use \textbf{H} of \hyperref[BG-chap-grade-the-horizontal-input-h-for-absolute-vanishing]{§I.4.12.1} at a fixed gap \(e=e(d)>0\). After stratification, finite-type dominant parameter changes and finitely many prime exclusions, the relevant bare \(e\)-lc Fanos occur in horizontal families with normal integral projective geometric fibres and klt Fano characteristic-zero geometric generic fibre. The relative smooth locus contains every codimension-one point of every fibre and carries the canonical identity for a common relatively ample Cartier \(-mK\). After increasing the cutoff in terms of the fixed data, these bare Fanos are globally \(F\)-regular over the algebraically closed field.
\end{lemma}
\begin{proof}

Apply
\cite[Theorem~5.1]{SS} to the bare characteristic-zero klt Fano on
each horizontal component of \textbf{H}. For the quantifier see
\cite[Definition~2.13(i), Remark~2.14 and Proposition~2.15(2)]{GOST}.
On a model over a finitely generated \(\Z\)-algebra, every closed fibre
in a dense open is globally \(F\)-regular. Recall the reduction.
Take a sufficiently divisible anticanonical polarization with normal
klt section cone, as in \cite[Proposition~5.4(1) and its proof]{SS}.
Its vertex has zero boundary and rational Cartier canonical class.
By \cite[Definition~1.4(2), §3, pp.~17--18, and Corollary~3.4]{Tak},
the vertex local rings are strongly \(F\)-regular on the closed fibres
of a dense open. Here one spreads the finitely generated cone algebra
and the vertex section and localizes at the vertex in each fibre. The section ring specializes after shrinking by relative Serre vanishing and base change in the remaining finitely many degrees. For a homogeneous test of degree \(l\), clear denominators in a local splitting at the vertex for \(q=p^a\). Its value on the test has nonzero constant term. Taking the homogeneous component of degree \(-l/q\) and rescaling gives a splitting which sheafifies by Schwede--Smith, Lemma 5.6, after shifting the grading by \(l\). Such tests dominate every effective divisor by ampleness. Spread the isomorphism to the given generic Fano over an enlarged ring of definition. The image of this open contains a dense open by constructibility, with closed points lifting over finite extensions. Repeat on closed complements, retaining the resolution and discrepancy identities of \textbf{H} on every horizontal remainder so that its geometric generic fibre is again klt and excluding finitely many vertical primes and divisors of the finitely many \(m\). This gives global \(F\)-regularity on geometric closed fibres. Indeed a test over the algebraic closure of a finite field is dominated by the descended sum of its conjugates, whose splitting extends over the perfect field extension.

For an arbitrary geometric point spread a test over an integral parameter scheme dominating its closure in the surviving characteristic, retaining flatness. It suffices by ampleness to use \(H\in|lA|\) effective, \(A=-mK\), allowing finitely generated field extension. Split along \(H\) on one geometric closed fibre. Iteration and restriction to the smaller test permit arbitrarily large \(q=p^a\) with \(m\mid q-1\). By smooth trace and normality the splitting is represented by a section of \[
 \mathcal O((1-q)K-H)\simeq \mathcal O(((q-1)/m-l)A).
\] On an affine parameter open relative Serre vanishing and flatness give base change for large such exponents. Lift a section with nonzero trace on \(1\), using a finite residue extension or a basis element with this property. On the relative smooth locus include the lifted section using \(H\), then take relative Frobenius trace. The coordinate formula commutes with base change. The nonvanishing open on the Frobenius twist dominates the integral parameter scheme by smoothness. On the geometric generic fibre its extended value is constant by normality and projectivity, so rescaling gives the splitting, also over the original algebraically closed field.
\end{proof}

\begin{lemma}[Splitting and vanishing on a birational model]\label{res:i6-splitting-signs}
Let \(d>0\). Suppose a normal projective \(d\)-fold \(U\) in the same field as a Fano \(Y\) of \hyperref[res:i6-splitting]{Lemma~\ref*{res:i6-splitting}} satisfies \(A_Y(v)\le1\) for every prime order on \(U\). For each effective integral Weil divisor \(G\), some \(q=p^a\) gives split inclusions \(\mathcal O_U(L)\to F_*^a\mathcal O_U(qL+G)\) for all integral Weil \(L\). If \(L\) is nef rational Cartier then \(H^{>0}(U,L)=0\). If \(-L\) is ample and \(\mathcal O_U(q^jL)\) are maximal Cohen--Macaulay for the bare splitting, then \(H^i(U,L)=0\) for \(i<d\), also for \(i=d\) if \(L-K_U\) is ample.
\end{lemma}
\begin{proof}
To split along any effective \(G\) on \(U\), take on \(Y\) an effective Cartier \(H\) with \(v(H)\ge v(G)\) at all finitely many primes in its support, by hypersurfaces containing the centres. For a splitting section \(b\) put \(J=\operatorname{div}_Y b+(1-q)K_Y\ge H\). In consistent canonical frames, \[
 v(b)+(1-q)\operatorname{coeff}_v K_U
       = v(J)+(q-1)(1-A_Y(v))\ge v(G).
\] The rational Frobenius-linear map therefore gives a splitting on \(U\) itself by the prime test. Twisting on the smooth open and extending by normality gives split inclusions for every integral Weil \(L\), \[
 \mathcal O_U(L)\longrightarrow F_*^a\mathcal O_U(qL+G).
\] If \(L\) is rational Cartier nef, take an ample effective Cartier \(G\) and iterate. The degrees reached are \(L+(1+q+\cdots+q^{j-1})((q-1)L+G)\). Serre vanishing in the finitely many residue classes of the ample rational Cartier increment kills all positive cohomology, with no restriction on the index of \(L\).

For \(-L\) ample use the bare splitting \(G=0\). If \(\mathcal O_U(q^jL)\) are maximal Cohen--Macaulay, duality and Serre vanishing for \(K_U-q^jL\) in finitely many residue classes kill \(H^i(U,L)\) for \(i<d\). The top group vanishes too when \(L-K_U\) is ample. This covers \hyperref[BG-chap-vanishing-a-natural-inclusion-through-the-negative-rank-one-program]{§I.6.2} over a point with \(Y=U=T,\ e=1/n\), using \({\rm CM}_d\) and the nef case when \(G=\{P\}=0\).
\end{proof}

\begin{lemma}[The ample image of a birational contraction]\label{res:i6-birational-image}
A birational semiample contraction of a projective rationally factorial Fano type variety has Fano type target. Its defining semiample integral Weil degree is the rational pullback of its ample pushforward.
\end{lemma}
\begin{proof}
The first assertion follows from \hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{§I.2.26}. For the second, push down the principal adjustment in a generated multiple.
\end{proof}

\subsection{A natural inclusion through the negative rank-one program}\label{BG-chap-vanishing-a-natural-inclusion-through-the-negative-rank-one-program}

\begin{lemma}[Extraction of a fixed bare gap]\label{res:i6-fixed-gap}
Let \(X\) be a rationally factorial klt rank-one Fano \(d\)-fold, \(D\) integral with \(-D,D-K_X\) ample, and \(\Sigma_X\) an effective lc completion with \(n(K_X+\Sigma_X)\sim0\). Use \(n=n(d,\{1\})\) and the program inputs of \hyperref[BG-chap-vanishing-inputs-and-claims]{§I.3.1}. Extracting precisely the exceptional primes of bare discrepancy \(<1/n\) gives a Fano type model \(Y\) with bare gap \(1/n\). This gap and the effective principal lc marking persist through a \(K_Y\)-negative program to a Mori space \(g:T\to Z\).\prooflater{i6-fixed-gap}
\end{lemma}

\begin{lemma}[Stratum blowups for small discrepancies]\label{res:i6-monomial-orders}
On a fixed signed SNC resolution of a klt marking, the undisplayed exceptional orders of log discrepancy below one are finite and can be displayed by stratum blowups. For an lc marking the same procedure displays each specified zero order, without a uniform weight bound.
\end{lemma}
\begin{proof}
Use the SNC test of \hyperref[BG-chap-grade-transfer-without-a-uniform-index]{§I.4.5.2}. On a signed klt resolution discrepancy is the sum of coordinate orders times log weights plus a nonnegative integer. A proper subcentre costs at least one more. Below one the centre is therefore a stratum and the order sum is bounded by the reciprocal minimum weight. Blowing up intersections of two positive coordinates subtracts the smaller order from the larger until the order is displayed. For an lc marking the same descent displays each zero order, without a uniform bound on its weights.
\end{proof}

\begin{proof}[Proof of {\hyperref[res:i6-fixed-gap]{Lemma~\ref*{res:i6-fixed-gap}}}]\phantomsection\label{prf:i6-fixed-gap}
By \hyperref[res:i6-monomial-orders]{Lemma~\ref*{res:i6-monomial-orders}} the exceptional primes with \(A_X(E)<1/n\) are finite. Extract precisely these primes by \(\mathcal M_d\). Every extracted prime is a zero place of \((X,\Sigma_X)\) by the \(1/n\) discrepancy grid. On the extraction \(h:Y\to X\) the crepant \(\Sigma_Y\) is effective, with the new primes of coefficient one. The bare \(Y\) is \(1/n\)-lc, because \(h^*K_X-K_Y\) is effective and all missing orders had bare discrepancy at least \(1/n\), while the extracted primes themselves now have bare discrepancy one. It is Fano type by the crepant pullback of the bare klt pair, whose boundary is effective and whose negative adjoint is nef and big, and a Kodaira perturbation. Run a \(K_Y\)-negative program to a Mori space \(g:T\to Z\). The bare gap persists by graph comparison, and the complement persists by the marked principal relation. A nef endpoint is excluded since the bare canonical class of a Fano type variety has negative degree on a general complete intersection curve.
\end{proof}

\textbf{Two principal systems.} Write \(D\sim_{\mathbb Q}tK_X\), \(0<t<1\), and on \(X\) choose \[
 P=D+t\Sigma_X,\qquad P'=K_X-D+(1-t)\Sigma_X .
\] Both are rational principal. Take the divisors of the same two rational principal expressions through the extraction and the program, computing new coefficients by valuation, so \(P+P'=K+\Sigma\) on each model. Put \(J=\lfloor P\rfloor,\ J'=\lfloor P'\rfloor,\ G=\{P\},\ G'=\{P'\}\). There is \(\alpha<1\) with \(G,G'\le\alpha\Sigma\) on all models of this finite run. This follows on strict primes from \(t,1-t<1\), and on every new prime from its coefficient one in \(\Sigma\). In particular the corrections are klt. One has \[
 J+J'=K+F_0,\qquad
 F_0=\sum_{\operatorname{coeff}_E\Sigma=1,\ G_E=G'_E=0} E .
\] Indeed on old primes the two fractions sum to the original coefficient, and on new ones they sum to zero or one. The divisors \(J,J'\) and \(K-J\) have cohomology preserved along the entire run by \hyperref[formula:V1]{(V1)} on the same common resolutions, for \(P,P'\) and \(-P\) respectively.

\begin{lemma}[The natural inclusion across flips]\label{res:i6-natural-inclusion}
For the two floors \(J,J'\) of the principal systems above, along the extraction and program of \hyperref[res:i6-fixed-gap]{Lemma~\ref*{res:i6-fixed-gap}}, the inclusion \[\mathcal O(K-J)\longrightarrow\mathcal O(J')\tag{V8}\label{formula:V8}\] induces cohomology isomorphisms on each model.
\end{lemma}
\begin{proof}
On \(X\) the sheaves agree. Across \(h\) or a divisorial step both images are ordinary by \hyperref[formula:V1]{(V1)}, and their map is determined generically by torsion-freeness. Across a flip \hyperref[formula:V1]{(V1)} identifies the two derived wall images of each degree. To identify the maps by the same generic test we prove concentration in degree zero.

For \(K-J\) use relative D with boundary \(G\), since the difference \(-P\) is trivial and big over the birational base. For \(J'\) use \(C=\Sigma-G'\), also giving difference \(-P\). Lower this lc boundary by a small effective \(R\) with the same support. If some component has nonzero ray degree, choose its positive side and take the other decreases sufficiently smaller. Then \(-P+R\) is relatively nef and big, also when every component is trivial by birationality. Strict decrease gives klt by interpolation with the bare pair. Relative D there and \hyperref[formula:V1]{(V1)} on the graph give concentration on both sides. Thus \hyperref[formula:V8]{(V8)} propagates, and all-degree vanishing for either floor implies it for the other by duality.
\end{proof}

\begin{proposition}[All-degree vanishing at the negative rank-one end]\label{res:i6-negative}
Under the inputs of \hyperref[BG-chap-vanishing-inputs-and-claims]{§I.3.1} and \hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{§I.6.1}, let \(X\) be a rationally factorial klt rank-one Fano \(d\)-fold with the fixed lc completion of \hyperref[res:i6-fixed-gap]{Lemma~\ref*{res:i6-fixed-gap}}. If \(D\) is integral with \(-D,D-K_X\) ample, then \(H^i(X,D)=0\) for all \(i\).
\end{proposition}
\begin{proof}
Use \hyperref[res:i6-natural-inclusion]{Lemma~\ref*{res:i6-natural-inclusion}} on the Mori output. Over a point use \hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{§I.6.1} at gap \(1/n\), since \(J-K_T\sim_{\mathbb Q}\Sigma-G\) is ample and \(J\sim_{\mathbb Q}-G\) nef or anti-ample. Even in the nef case \(H^0(T,J)=H^0(X,D)=0\) by \hyperref[formula:V1]{(V1)}. Over \(\dim Z>0\), horizontal support of \(G\) or \(G'\) gives both strict signs for the corresponding floor. Indeed a horizontal prime has positive degree on the moving ray and \(\Sigma-G\ge(1-\alpha)\Sigma\), likewise for \(G'\). Use \hyperref[formula:V5]{(V5)}, zero ordinary image and duality.

Suppose both fractions vertical. Then \(F_0\) contains the horizontal part of \(\Sigma\), and \hyperref[formula:V4]{(V4)} applies to both floors. Absence of either generic section gives zero ordinary image by torsion-freeness. Otherwise make both floors vertical by principal changes, since an effective torsion class on a proper normal integral variety has only the zero representative.

Every vertical prime \(V\) has degree zero on the ray by testing general fibres. A multiple descends by numerical descent, including its section by contraction. Thus \(V\) dominates a prime \(Q\). Conversely every \(Q\) has such a prime above it by the principal ideal theorem over its DVR. The descended Cartier multiple is supported on \(Q\) and pulls back with support just \(V\), proving rational factoriality of \(Z\) and uniqueness. Write \(g^*Q=m_QV\). Thus \(J'=g^*N'\) with \(N'\) rational Cartier, and \(g_*\mathcal O_T(J')=\mathcal O_Z(\lfloor N'\rfloor)\) by generic constants and the prime test. Change the canonical frame by the sum of the principal changes of \(J,J'\). Thus the source and target of \hyperref[formula:V8]{(V8)} change by the same principal divisor.

On the actual generic fibre \(F=T_{k(Z)}\) we now have
\[
  0\ne E=\Sigma|_F=F_0|_F\text{ reduced},\qquad K_F+E\sim 0 .
  \tag{V9}\label{formula:V9}
\]
Indeed \(-K_F\) is ample in positive dimension, and \(J+J'=K+F_0\) gives the integral equivalence in a generic base frame. For \(p>d+1\) the extension is regular by \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7}. At gap \(1/n\), \hyperref[BG-chap-grade-an-actual-field-consequence-for-the-last-vertical-case-of-d]{§I.4.11} gives a bounded-degree point on each prime of \(E\), hence a multisection in \(F_0\) of degree prime to \(p\) at the cutoff of \hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{§I.6.1}. By \hyperref[formula:V7]{(V7)} the derived pushforward of \hyperref[formula:V8]{(V8)} is zero. The induced maps on global cohomology are therefore zero, yet are isomorphisms by the wall calculation. Duality gives vanishing for \(J\) in every degree.
\end{proof}

\subsection{The non-big endpoint and the remaining test}\label{BG-chap-vanishing-closing-the-strictly-negative-and-non-big-endpoints}

\begin{proposition}[Vanishing for a non-big nef Weil degree]\label{res:i6-nonbig}
With the vanishing and arithmetic inputs of \hyperref[res:i6-negative]{Proposition~\ref*{res:i6-negative}}, the fixed completion of \hyperref[res:i6-transfer]{Lemma~\ref*{res:i6-transfer}} and \hyperref[formula:V19]{(V19)}, let \(D\) be a nef non-big integral rational Cartier Weil divisor on a projective Fano type \(X\). Then \(H^{>0}(X,D)=0\).
\end{proposition}
\begin{proof}
Pass to a small rational factorialization using \hyperref[formula:V4]{(V4)} as in \hyperref[BG-chap-vanishing-relative-d-and-both-signs]{§I.3.5}. Let \(f:X\to V\) be its semiample contraction, possibly to a point. With the fixed completion of \hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{§I.6.1}, extract exactly the exceptional primes with \(A_X<1/n\) as in \hyperref[BG-chap-vanishing-a-natural-inclusion-through-the-negative-rank-one-program]{§I.6.2}. The bare gap calculation is unchanged. For Fano type mix the crepant completion with a small fraction of the crepant pullback of a klt log Fano witness and perturb by Kodaira decomposition. Every new prime had coefficient one, ensuring effectivity.

Run a canonical program over \(V\). The canonical class is negative on general complete intersection curves in the positive-dimensional generic fibre by relative Fano type, so the program ends at a Mori contraction \(g:T\to Z\). Absolute Fano type persists by \hyperref[BG-chap-vanishing-the-ample-model-and-vertical-primes]{§I.5.10.3}, as do the bare gap by comparison and the effective lc marking \(\Sigma\) by crepancy. On every model use \[
          P=(\text{pullback of }A_V)+\tfrac1m\operatorname{div}a,
          \qquad J=\lfloor P\rfloor,\qquad G=\{P\},
\] beginning with \(P=D\) on \(X\), where \(A_V\) is ample rational Cartier or zero on a point. Only the extracted primes can have nonzero fractional part. Thus \(G\le\alpha\Sigma\) for some \(\alpha<1\), and \hyperref[formula:V1]{(V1)} for \(P\) identifies the cohomology on all models by a common resolution. In particular it suffices to treat \(J\) on \(T\).

On the Mori ray \(J\sim_{\mathbb Q,Z}-G\) and \(J-K_T\sim_{\mathbb Q,Z}\Sigma-G\) is relatively ample. For a point use \hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{§I.6.1} and \textbf{H}, since \(J\) is nef or anti-ample. Otherwise a horizontal component of \(G\) gives \hyperref[formula:V5]{(V5)} and zero ordinary image. For vertical \(G\) use \hyperref[formula:V4]{(V4)}, leaving only a nonzero generic section. As in \hyperref[BG-chap-vanishing-a-natural-inclusion-through-the-negative-rank-one-program]{§I.6.2} the torsion generic class is then principal. Make \(J\) vertical by a common principal change and write \[
              J=g^*N,\qquad G=g^*B,\qquad U=B+\{N\}.
\] For a prime \(Q\) of \(Z\), \(m_Q N_Q\) is integral and \(0\le m_Q B_Q<1\). Consequently \(U_Q<1\) and \(\{g^*U\}=G\). Also \(N+B\) is nef by lifting curves from \(Z\), since its pullback is \(P\) in the new frame. By \hyperref[formula:V19]{(V19)} there is a klt log Fano witness \(\Xi_Z\ge U\), applying the lemma with \(N_0=0\) and the fixed-index marking. The ordinary image of \(\mathcal O_T(J)\) is \(\mathcal O_Z(\lfloor N\rfloor)\) by the prime test. Lower absolute D with boundary \(\Xi_Z-U\) applies since \(\lfloor N\rfloor+U=N+B\) is nef. This proves \[H^{>0}(X,D)=0\qquad(D\ \text{nef and non-big}).\tag{V21}\label{formula:V21}\] Together with \hyperref[BG-chap-vanishing-relative-d-and-both-signs]{§I.3.5} and the negative endpoint above this covers all non-big inputs of D, without initial nefness. An effective exceptional graph difference in the adjoint program would carry bigness of an output back to the input.
\end{proof}

\textbf{Remaining test.} For a big nef degree take its birational semiample contraction. By \hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{§I.6.1} the target has Fano type and its ample integral rational Cartier degree pulls back in the given marking. By \hyperref[formula:V4]{(V4)} and the prime test cohomology is preserved. Thus §§\hyperref[BG-chap-vanishing-extraction-and-wall-order]{I.6.4}--\hyperref[BG-chap-vanishing-several-places-and-a-marked-quotient-on-a-dlt-model]{I.6.6} reduce the ample case with an lc place and all completions lc to the quotient at \(u<r_*\).

\topic{4--7}{Restriction at a prescribed zero place}
\subsection{Extracting a prescribed place and ordering the walls}\label{BG-chap-vanishing-extraction-and-wall-order}

\begin{lemma}[Extraction and rounding at a prescribed lc place]\label{res:i6-prescribed-place}
Let \(X\) be projective of Fano type with every effective rational anticanonical completion lc. Fix one such \(\Sigma\) with \(n(K_X+\Sigma)\sim0\) and choose any lc place \(S\). Let \(D\) be ample integral rational Cartier Weil on \(X\). Take a small rational factorialization and, if necessary, extract just \(S\). In the common marking write \[
 \pi:V\to X,\quad K_V+S+B=\pi^*(K_X+\Sigma),\qquad
 H=\pi^*D,\quad L_0=H-aS,\quad 0\le a<1,\quad L_0\text{ integral}.
\] The model \(V\) can be chosen of Fano type with effective crepant marking, and \(R\pi_*\mathcal O_V(L_0)=\mathcal O_X(D)\).
\end{lemma}
\begin{proof}
On the small model a slight lowering of \(\Sigma\) towards the bare klt pair makes the discrepancy of an exceptional \(S\) positive and at most one. The crepant lc marking on \(V\) is effective. Its mixture with a small fraction of a pulled-back klt log Fano witness stays effective since the only possible new prime \(S\) has coefficient one. The mixture is klt with nef big negative adjoint, giving Fano type by Kodaira perturbation. On a common resolution \(w:M\to X\), \hyperref[BG-chap-vanishing-changing-a-big-test-on-a-klt-calabiyau-boundary]{§I.3.8} with \(A=-D\) computes \(\mathcal O_X(K_X-D)\). By \({\rm CM}_d\) with the klt witness and zero correction this sheaf is \(R\mathcal Hom_X(\mathcal O_X(D),\omega_X^\bullet)[-d]\). Dualizing back gives \(Rw_*\mathcal O_M(\lfloor w^*D\rfloor)=\mathcal O_X(D)\). Thus \(R\pi_*\mathcal O_V(L_0)=\mathcal O_X(D)\) by \hyperref[formula:V1]{(V1)}, since \((V,aS)\) is klt.
\end{proof}

\begin{lemma}[Ordered transport and the terminal offset]\label{res:i6-offsets}
In the setting of \hyperref[res:i6-prescribed-place]{Lemma~\ref*{res:i6-prescribed-place}}, run the ordered \(-S\)-program, transporting each \(u=a+j\), \(j\in\mathbb Z_{\ge0}\), through all birational ties before testing. The terminal wall has finite parameter \(r_*>0\). For \(u<r_*\) the nef support is big, and for \(0<u<r_*\) it is big also on \(S_i\). At the first \(u\ge r_*\) the integral degree \(H_W-uS_W\) on the final model has no positive cohomology.
\end{lemma}
\begin{proof}
Run the ordered \(-S\)-program of \hyperref[BG-chap-vanishing-a-point-floor-and-ordered-transport]{§I.3.3}. The rays are \(S\)-positive and the principal marking stays crepant and effective. Thus \(S\) survives and \((V_i,tS_i)\) is klt for \(0\le t<1\) by convexity with the bare pair. Use \hyperref[formula:V2]{(V2)} at \(u=a+j\) through all birational ties before testing, including at zero.

As \(-S\) cannot be nef absolutely, the program ends at a Mori contraction \(W\to T\) at finite \(r_*\), with semiample non-big \(H_W-r_*S_W\). The initial class stays big by inclusion of divisible sections, so \(r_*>0\). On any preceding model the terminal support is pseudo-effective. At every later birational wall \(s\le r_*\) it differs from the descending support by \(-(r_*-s)S_i\), nonpositive on the ray. Thus the old graph pullback exceeds the new one by an effective divisor by negativity. Convexity gives bigness of the nef support at every \(u<r_*\).

At \(0<u<r_*\) the support is big also on \(S_i\). Immediately before any ties, \(H_i-(u-\epsilon)S_i\) is nef for small \(\epsilon>0\). Thus \(S_i\) is nef over the birational semiample image and cannot be exceptional there by negativity. Its centre on that image is unchanged by ties. At zero the image of \(S\) is a divisor if \(S\) was already a prime of \(X\).

At the first \(u\ge r_*\) the integral degree \(L=H_W-uS_W\) is numerically \(-(u-r_*)S_W\) over \(T\). Equality gives the non-big nef case of \hyperref[BG-chap-vanishing-closing-the-strictly-negative-and-non-big-endpoints]{§I.6.3}. Otherwise \(0<u-r_*<1\), and both \(-L\) and \(L-K_W\) are ample over \(T\) by \(K_W+S_W+B_W\sim_{\mathbb Q}0\) and nonnegativity of \(B_W\) on the moving ray. Apply \hyperref[formula:V5]{(V5)} and zero ordinary image over a positive-dimensional base. Over a point take a fresh completion of \(W\) by \hyperref[res:i6-transfer]{Lemma~\ref*{res:i6-transfer}} and apply \hyperref[res:i6-negative]{Proposition~\ref*{res:i6-negative}}, which includes its own gap extraction.
\end{proof}

\subsection{The exceptional initial test}\label{BG-chap-vanishing-the-exceptional-initial-test}

\begin{lemma}[Relative bigness at the exceptional initial test]\label{res:i6-initial-test}
In \hyperref[res:i6-offsets]{Lemma~\ref*{res:i6-offsets}} suppose \(a=0\) and \(S\) is exceptional over \(X\). After the zero ties the \(B\)-program over \(X\) is small and ends with \(B|_S\) big over the image of \(S\), on the normalization if necessary.
\end{lemma}
\begin{proof}
On the model after the zero ties, still denoted by \(V\), the pullback of \(D\) is integral and \(S\) is the only exceptional prime over \(X\). Run a \(B\)-program over \(X\) to nefness. No step contracts \(S\), since \(B\) is effective without an \(S\)-term and a divisorial step contracts a covering family of curves of its exceptional prime. Thus the steps are small. On the resulting model \(B|_S\) is big over the image of \(S\), taking the restriction on the normalization if necessary. In fact for a log Fano witness \(C\) on \(X\), \[
 B\sim_{\mathbb Q,X} C^{\rm str}-a_C S,\qquad a_C=A_{X,C}(S)>0.
\] The effective strict transform has no \(S\)-term. For \(-S|_S\), work over the generic point of its centre. Lift a transcendence basis of \(k(S)\) over the centre field to units of the DVR of \(S\). Write them as fractions of regular functions in the local ring of the centre with a common denominator, using the common function field. The numerators and denominator have equal order \(m\) at \(S\), made positive by multiplying by a common element vanishing on the centre. After taking equal powers to clear the Cartier index they are sections of \(-mS\) with the adjusted \(m\), by the absence of other exceptional primes. Their restrictions retain the required ratios up to powers. This proves the relative bigness claim.
\end{proof}

\subsection{The quotient on the tested model}\label{BG-chap-vanishing-several-places-and-a-marked-quotient-on-a-dlt-model}

For \(u<r_*\) in \hyperref[BG-chap-vanishing-extraction-and-wall-order]{§I.6.4} write \(Y\) for the model after the ties, \(H\) for the current integral semiample support, \(S\) for the current prime and \(S+B=\Sigma_Y\). In view of \hyperref[formula:V2]{(V2)} and the long exact sequence as in \hyperref[formula:V3]{(V3)}, it suffices to prove vanishing in positive degrees for the actual quotient \[
 Q=\mathcal O_Y(H)/\mathcal O_Y(H-S)
\] Here \(S\) may be nonnormal.

\begin{lemma}[A dlt modification retaining the displayed zeros]\label{res:i6-dlt}
For an effective lc marking on a variety of klt type, there is a rationally factorial dlt modification extracting precisely the exceptional zero orders displayed on a given marked resolution.
\end{lemma}
\begin{proof}
For \hyperref[BG-chap-vanishing-perturbing-at-tied-supports-and-at-the-exceptional-initial-test]{§I.6.7} repeat the exceptional program of \hyperref[BG-chap-vanishing-rounded-comparison-before-relative-vanishing]{§I.3.2} for an effective lc marking on a variety of klt type, using its strict transform plus all reduced exceptional primes. Mix slightly towards the signed crepant pullback of a klt witness. This gives an effective klt boundary with proportional relative adjoint. The exceptional excess has coefficients the lc discrepancies. A contracted prime must occur with positive coefficient in this excess, by testing a covering family of contracted curves. At the nef end negativity removes every positive component. The resulting rationally factorial dlt modification retains precisely the exceptional zero orders displayed on the resolution.
\end{proof}

\subsection{Perturbing at tied supports and at the exceptional initial test}\label{BG-chap-vanishing-perturbing-at-tied-supports-and-at-the-exceptional-initial-test}

\subsubsection{The model over the support image}\label{BG-chap-vanishing-the-model-over-the-support-image}

\begin{lemma}[The support image and the single order test]\label{res:i6-support}
For \(u<r_*\) take a test \textbf{after} the tied steps, with its notation \(Y,H,S,B\) from \hyperref[BG-chap-vanishing-several-places-and-a-marked-quotient-on-a-dlt-model]{§I.6.6}. Write \(g:Y\to Z\) for the contraction of \(H\). The derived images of the two sheaves defining the quotient are ordinary. Passing from \(H\) to \(H-S\) imposes only the extra order test at \(S\). There is a Fano type model \(C\to Z\) retaining \(S\) with integral \(H_C\), effective principal lc marking \(S_C+B_C\) of index dividing \(n\), and \(B_C\) rational Cartier ample over \(Z\).
\end{lemma}
\begin{proof}
We have \(H=g^*H_Z\) in the marked frames with \(H_Z\) integral ample rational Cartier. Here \(g\) is birational, and \(-S\) is \(g\)-nef because \(H-\epsilon S\) is nef for small positive \(\epsilon\). Thus by \hyperref[formula:V4]{(V4)} \[
 Rg_*\mathcal O_Y(H)=\mathcal O_Z(H_Z),\qquad
 Rg_*\mathcal O_Y(H-S)=\mathcal J\subset\mathcal O_Z(H_Z).
\] In these frames \(\mathcal J\) imposes the single extra test \(\operatorname{ord}_S f+H_S\ge1\) on the sections of \(\mathcal O_Z(H_Z)\). This uses effectiveness of the rational Cartier pullback for the remaining orders. In particular no Cartier hypothesis on the image of \(S\) is implicit here.

If \(S\) maps to a prime, push the principal lc marking to a small rational factorialization \(Y_0\to Z\), of Fano type by \hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{§I.6.1} and Kodaira perturbation of a crepant witness. Otherwise \hyperref[BG-chap-vanishing-extraction-and-wall-order]{§I.6.4} gives \(u=0\) and \(Z\) the original ample target. Take \(Y_0=Y\). The zero ties preserved \(S\) and extracted nothing, so it is the sole exceptional prime and \(H\) is integral.

Write the marking on \(Y_0\) as \(S_0+B_0\). Run the \(B_0\)-program over \(Z\). Its steps are small since \(B_0\ge0\) omits \(S_0\) and no other prime can contract. The relative semiample image \(C\to Z\) retains \(S\), by \hyperref[res:i6-initial-test]{Lemma~\ref*{res:i6-initial-test}} in \hyperref[BG-chap-vanishing-the-exceptional-initial-test]{§I.6.5} in the exceptional case. By \hyperref[res:i6-birational-image]{Lemma~\ref*{res:i6-birational-image}} in \hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{§I.6.1} it has Fano type, with \[
 \begin{gathered}
 H_C\text{ integral and pulled back from }H_Z,\qquad
 P_C=K_C+S_C+B_C\sim_{\mathbb Q}0,\qquad nP_C\sim0,\\
 S_C\text{ the prescribed prime},\qquad B_C\text{ rational Cartier ample over }Z .
 \end{gathered}
\] Descend \(B_C\) in a generated multiple, including its section. It can be zero for \(C=Z\). Neither \(K_C\) nor \(S_C\) need be rational Cartier.
\end{proof}

\subsubsection{An ample perturbation on a resolution}\label{BG-chap-vanishing-an-ample-perturbation-on-a-resolution}

\begin{lemma}[Separating the active orders by an ample perturbation]\label{res:i6-perturbation}
For \(C\to Z\) of \hyperref[res:i6-support]{Lemma~\ref*{res:i6-support}} one can choose a small rationally factorial model \(C^+\to C\) with \(S^+\) nef over \(C\), a marked resolution \(\pi:R\to C\) through \(C^+\) and an effective \(G\) supported exactly on the exceptional primes of \(\pi\) with \(-G\) ample over \(C\). Take as active orders \(S\) and the exceptional zero orders on \(R\) with zero order on \(B_C\) and integral order on \(H_C\). Relatively ample directions \(Q(x)\) over \(C\) can separate them with \(S\) last. At each test the selected coefficient is zero, earlier active coefficients are negative and later ones positive. A sufficiently large multiple of the pullback of \(B_C\) can be added without changing these tests.
\end{lemma}
\begin{proof}
Over \(C\) take a projective small rationally factorial model \(C^+\) on which the strict \(S^+\) is nef over \(C\). Run its relative program from a small model, using Fano type. It can have only small steps. Choose a marked resolution \(\pi:R\to C\) also mapping to \(C^+\) by \(r\), with \[
             -G\text{ ample over }C,\qquad G=\sum g_E E
\] supported on all exceptional primes with \(g_E>0\). Use \hyperref[res:i2-negativity]{Lemma~\ref*{res:i2-negativity}} with \(C^+\) and a klt witness on \(C\) in the data. In the first blowup, Theorem~A of \cite{Res} with unit ideal makes the centre ideal trivial on \(\operatorname{Reg}(C)\). Then dominate the marked graphs as in that lemma. Ampleness is open, so the coefficients of \(G\) can be varied independently.

Write \(H_R=\pi^*H_C\). The active orders are now \(S\) and the exceptional primes \(E\) on \(R\) with \[
 A_{C,S_C+B_C}(E)=0,\qquad v_E(B_C)=0,\qquad (H_R)_E\in\mathbb Z .
\] Even without the integrality test, each such exceptional order has \(s_E=v_E(r^*S^+)>0\). Indeed the crepant pair on \(C^+\) is lc, the bare variety klt and the order of its remaining boundary, pulled from \(B_C\), is zero. Thus \(s_E=A_{C^+}(E)>0\) and the centre lies in \(S^+\). Choose the \(g_E\) so that the numbers \[
         x_E=\frac{s_E}{s_E+g_E}
\] of the active exceptional primes are distinct. Order them by increasing \(x_E\) and put \(x_S=1\) last. For \(0<x\le1\) use \[
       Q(x)=(1-x)r^*S^+-xG .
\] It is ample over \(C\). At a test \(x_i\) the selected order has coefficient zero, all earlier active orders have negative coefficient, and all later ones have positive coefficient. Adding \(t\pi^*B_C\) with \(t\) large makes the coefficient positive on every floor order on \(R\) with positive order on \(B_C\), and also on its positive strict fractional components. The active tests are unchanged.
\end{proof}

\subsubsection{Dlt modifications with a one-sided nef interval}\label{BG-chap-vanishing-dlt-modifications-with-a-one-sided-nef-interval}

\begin{lemma}[One-sided nefness on the dlt modifications]\label{res:i6-nef-interval}
For each \(x_i\) of \hyperref[res:i6-perturbation]{Lemma~\ref*{res:i6-perturbation}} there is a rationally factorial dlt modification \(U_i\to C\) such that the transforms of \(Q(x_i)\) and of \(Q(x_i^-)\) for some rational \(x_i^-<x_i\) sufficiently close are both nef over \(C\). All the modifications extract exactly the same primes, namely the exceptional zero orders on \(R\). At both parameters, after adding a sufficiently large multiple of the pullback of \(B_C\) to the direction, a sufficiently small positive rational perturbation of \(H_i\) in that direction is semiample and big on \(U_i\) and on every lc stratum.
\end{lemma}
\begin{proof}

For rational \(0<x\le1\) put \(\Lambda=(S_C+B_C)^{\rm str}+\sum E\) on \(R\). Mix slightly towards the signed crepant pullback of a klt log Fano witness. Only exceptional coefficients there can be negative, and all start at one in \(\Lambda\), so the mixture is effective klt. Its adjoint differs from a positive multiple of \(K_R+\Lambda\) by a pullback throughout. Run the program of \hyperref[res:i6-dlt]{Lemma~\ref*{res:i6-dlt}} in \hyperref[BG-chap-vanishing-several-places-and-a-marked-quotient-on-a-dlt-model]{§I.6.6} with scaling by \(Q(x)\) using \hyperref[BG-chap-geography-a-terminating-choice-of-steps]{§I.2.25} over the birational base. Dilute a large multiple of this relatively ample direction after ample base twist by \hyperref[formula:D4]{(D4)}, keeping klt and starting nef. This rescales the relative parameters. Retain the original \(Q\) for the coefficient tests.

For each zero order \(v\) on the output the discrepancies satisfy
\[
 0\le A_{R,\Lambda}(v)\le A_i(v)\le A_{\rm out}(v)=0.
\]
On the normalized graph of a step the effective adjoint difference is negative on every curve over a point of the step base, since at least one projection maps it to a curve. It therefore contains every positive-dimensional connected fibre, giving strict increase over the affected locus. Thus equality identifies its generic centre throughout with a generic SNC stratum on \(R\). By \hyperref[BG-chap-vanishing-several-places-and-a-marked-quotient-on-a-dlt-model]{§I.6.6} exactly the exceptional zero orders on \(R\) survive. At the last step the scaling parameter is positive and its support remains nef. The final adjoint is relatively trivial, so the transform of \(Q(x)\) is nef over \(C\), also immediate for an empty program.

All outputs have Fano type by mixing the crepant completion with a small fraction of a pulled-back log Fano witness and applying Kodaira perturbation. They are small birational to one another, hence finite as marked models by \hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{§I.2.26} applied to any one. Choose a constant subsequence for rational \(x\uparrow x_i\). Closedness gives nefness also at \(x_i\). Choose \(x_i^-\) from this subsequence after the preceding test, positive for the first.

Write \(H_i,P_i,\Sigma_i\) for the marked pullbacks of \(H_C,P_C\) and the crepant boundary on \(U_i\), and \(Q_i(x)\) for the transform of \(Q(x)+t\pi^*B_C\). For \(x=x_i^-,x_i\) and sufficiently large rational \(t\), then sufficiently small rational \(\eta>0\), the classes \[
                 H_i+\eta Q_i(x)
\] are nef semiample. Indeed use the finite cones, first \(B_C\) ample over \(Z\), then \(H_Z\) ample. On \(R\) the corresponding classes are ample by relative ampleness over \(C\), enlarging \(t\) and shrinking \(\eta\) as needed. Their divisible systems survive on \(U_i\) and retain their ratios at generic lc strata by the unchanged SNC charts. This proves bigness on \(U_i\) and every lc stratum, even at the limit \(x_i\).
\end{proof}

\subsubsection{The actual maps and the remaining test}\label{BG-chap-vanishing-the-actual-maps-and-the-remaining-test}

\begin{lemma}[The decreasing filtration of ordinary images]\label{res:i6-filtration}
Use the models and nef parameters of \hyperref[res:i6-nef-interval]{Lemma~\ref*{res:i6-nef-interval}} with \(0<x_i^-<x_i\) after the preceding test, if any. Let \(Q_i(x)\) be the transform of \(Q(x)+t\pi^*B_C\). Choose \(t\) sufficiently large and then \(\eta>0\) sufficiently small, both rational. Set \(I_i=\lfloor H_i\rfloor\) and use \(F_{<i},F_{\le i}\) for the sums of the indicated active primes, using strict transforms. With \(E_i\) the selected prime, put \[
 \begin{aligned}
 C^-&=\Sigma_i-\{H_i\}-F_{<i}-\eta Q_i(x_i^-),\\
 C^+&=\Sigma_i-\{H_i\}-F_{\le i}-\eta Q_i(x_i).
 \end{aligned}
\] Both are effective klt and \(C^++E_i\) is plt. Over \(Z\) the sheaves of degrees \(I_i-F_{<i}\) and \(I_i-F_{\le i}\) have zero higher images. The ordinary inclusions form a decreasing filtration from \(\mathcal O_Z(H_Z)\) to the subsheaf \(\mathcal J\) of \hyperref[res:i6-support]{Lemma~\ref*{res:i6-support}}.
\end{lemma}
\begin{proof}
At active primes the assertions about the boundaries follow from the signs on the indicated side of the test, with zero coefficient in \(C^+\) at \(E_i\). At any exceptional prime with fractional \(H_i\) the fractional part lies strictly between zero and one and its coefficient in \(\Sigma_i\) is one. At the other floor orders with positive order on \(B_C\), and at positive strict fractional components, use the large \(t\) choice. All other strict primes have integral \(H_i\) and zero perturbation. These finitely many strict inequalities allow one sufficiently small \(\eta\). The resulting boundaries are dominated by the dlt boundary with all floor coefficients lowered except the indicated one in the plt assertion.

The differences of \(I_i-F_{<i}\) and \(I_i-F_{\le i}\) from the adjoints with \(C^-\) and \(C^+\), respectively, are \[
 H_i-P_i+\eta Q_i(x_i^-),\qquad H_i-P_i+\eta Q_i(x_i).
\] Thus relative D kills higher images of both sheaves over \(Z\). The second ordinary image at \(i\) is the first at \(i+1\) by identical prime tests on models small birational to each other. The initial image is \(\mathcal O_Z(H_Z)\) by effective pullback. The final image is \(\mathcal J\). Indeed an effective marked divisor on \(C\) containing \(S_C\) pulls back with positive order at every active exceptional prime, since its centre lies in \(S_C\). Integrality gives order at least one. Conversely \(S_C\) itself is tested. Hence the composite inclusion is the one defining the original quotient on \(Y\).
\end{proof}

\begin{proposition}[The integral quotient on the selected stratum]\label{res:i6-residue}
At a step of \hyperref[res:i6-filtration]{Lemma~\ref*{res:i6-filtration}} choose a canonical frame of order \(-1\) along \(E_i\). Move the integral coefficient of \(H_i\) there to zero by an integral principal change. Use \hyperref[formula:D2]{(D2)} for the pair with prime \(E_i\) and the degree \(I_i-F_{<i}\). The quotient has the form \(\mathcal O_{E_i}(J_i)\), with \[\begin{aligned}
 &K_{E_i}+\Theta_i=P_i|_{E_i},\qquad n(K_{E_i}+\Theta_i)\sim0,\\
 &J_i=K_{E_i}+D_i+L_i,\qquad L_i=(H_i-P_i+\eta Q_i(x_i))|_{E_i},\\
 &D_i={\rm Diff}_{E_i}(C^+)-\epsilon_i,\qquad
       0\le\epsilon_i\le {\rm Diff}_{E_i}(0),\qquad
       0\le D_i\le{\rm Diff}_{E_i}(C^+)\le\Theta_i .
 \end{aligned}\tag{V22}\label{formula:V22}\] Here \(L_i\) is big semiample. The adjunction \((E_i,\Theta_i)\) is dlt, \(D_i\) is dominated by a klt boundary and \(J_i=K_{E_i}+\lceil L_i\rceil\). Vanishing in positive degrees for these quotients suffices for the original test.
\end{proposition}
\begin{proof}
Plt adjunction gives the klt upper boundary \({\rm Diff}_{E_i}(C^+)\) with rational Cartier adjoint, usable for small factorialization. On a marked resolution the signed crepant SNC trace restricts to the strict transform of \(E_i\). Each zero centre there is a floor stratum, hence also an ambient zero centre. Its image is generically SNC by \hyperref[BG-chap-vanishing-dlt-modifications-with-a-one-sided-nef-interval]{§I.6.7.3}, giving dlt for \(\Theta_i\). The function for \(nP_i\) has order zero at \(E_i\) and restricts to give the index assertion by residue. Since \(0\le D_i<1\) and \(J_i\) is integral, \(J_i=K_{E_i}+\lceil L_i\rceil\). Vanishing of \(H^{>0}(E_i,J_i)\) suffices by the exact sequences, ordinary images and \hyperref[formula:V4]{(V4)} on \(Y\).
\end{proof}

The tests \hyperref[formula:V22]{(V22)} in dimension \(d-1\) require the bounded comparisons of \hyperref[BG-chap-induction-wd2.-an-auxiliary-induction-statement]{WD2--6}, since the strata need not come with Fano type witnesses. No cutoff depends on the perturbations or tested indices.

\topic{8--11}{Polarized generic fibres and bounded targets}
\subsection{Bounded presentations of marked fields}\label{BG-chap-vanishing-bounded-presentations-of-marked-fields}

\subsubsection{The height problem}\label{BG-chap-vanishing-the-height-problem}

A marking of an \(a\)-dimensional field is a rational tensor \(\xi\) in the \(n\)-th power of the top differentials. Its trace on a normal model is \(-\operatorname{div}(\xi)/n\), possibly signed. The determinant formula gives the crepant traces on all models. The marking on a zero place is the logarithmic residue in an order minus one frame. A bounded presentation gives the field by an integral fibre in one of finitely many families over finite type integer schemes, with the tensor given in rational coordinates.

\begin{proposition}[A bounded presentation retaining the generic tensor]\label{res:i6-height}
Let \(Z\) be a bounded normal projective base of dimension \(b>0\), with bounded very ample \(H\), and \(K=k(Z)\). Consider a normal projective \(S\) whose rational map to \(Z\) gives a projective dominant morphism over an open \(U\subset Z\) containing all codimension-one points. Assume its absolute tensor has effective trace over \(U\) and its actual generic fibre \(F/K\) has positive dimension \(h_0\), with \(k(S)/K\) regular. Suppose \(F\) has a bounded polarized presentation over \(K\), is geometrically normal, and has effective trace \(\Gamma\) with \(n(K_F+\Gamma)\sim0\) and \((F_{\overline K},\Gamma_{\overline K})\) klt. The tensor marks \(n\Gamma\sim-nK_F\), integral of bounded degree by curve adjunction on the geometric smooth locus. Use the geometric characteristic-zero tests of \hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{§I.6.1} for the bounded presentations, with strict inequalities for klt. The constants and prime cutoffs in §§\hyperref[BG-chap-vanishing-bounded-presentations-of-marked-fields]{I.6.8}--\hyperref[BG-chap-vanishing-from-the-curves-to-the-original-field]{I.6.10} depend only on these bounded data, dimensions and \(n\).

The marked field has a bounded smooth signed SNC presentation retaining the base coordinates and the actual tensor. It retains the generic polarization up to a bounded multiple. \hyperref[BG-chap-vanishing-alt-height-and-polarization]{§I.6.20} treats the case where the chosen polarized generic fibre differs from that of the effective total model and records the polarized descent. In the application to D the initial \(n\) is the dimension-dependent zero-boundary index.\prooflater{i6-height}
\end{proposition}

\subsubsection{Finite covers of the bounded base}\label{BG-chap-vanishing-finite-covers-of-the-bounded-base}

\begin{lemma}[Finite normalizations with bounded branch degree]\label{res:i6-finite-covers}
For the bounded normal projective base \(Z\) with bounded very ample \(H\) of \hyperref[BG-chap-vanishing-the-height-problem]{§I.6.8.1}, let \(h:V\to Z\) normalize a finite separable extension of bounded degree, with reduced divisorial branch locus of bounded \(H\)-degree. In sufficiently large characteristic \(V\) is bounded with its map to \(Z\) and, in the Galois case, its action. A bounded multiple of \(h^*H\) gives a free birational system.
\end{lemma}
\begin{proof}
For \(p\) above the factorial of the degree bound we have tame ramification and separable residues at divisors. Thus \(K_V=h^*K_Z+R_h\), with coefficients \(e-1\) in \(R_h\). Take \(J\in|cH|\) containing the reduced branch divisor for bounded \(c\), giving \(0\le R_h\le h^*J\). Indeed a finite linear projection to projective space of the same dimension sends each divisor to a hypersurface of at most its degree. Pull back the equations, repeating factors for prescribed multiplicities.

For \(H_V=h^*H\), the Weil divisor \(aH_V-K_V\) has an effective representative for bounded \(a\). It suffices to have one for \((a-c)H-K_Z\), since a Weil prime pulls back by the DVR multiplicities under the finite map. On the bounded normal embedded diagrams use \(\mathcal{H}om(\bigwedge^b\Omega_Z^1,\mathcal O_Z)\). It equals \(\mathcal O_Z(-K_Z)\) on the regular open and is reflexive by the kernel description with torsion-free image. Formation of the kernel commutes with passage to the selected fibres after stratification by flatness of the intermediate images and cokernels, as in \hyperref[BG-chap-complements-a-finite-collection-of-compact-families]{§I.5.8.1}. Uniform Serre generation supplies the required bounded twist.

Set \(b=\dim Z\), \(l=a+b+1\). The complete series \(|lH_V|\) is birational, with bounded image degree. Choose an effective representative of \(aH_V-K_V\) and use \(q-1\) copies for \(q=p^e\). The absolute trace, in the corresponding rational frames, gives a generically onto map \[
 F_*^e\mathcal O_V\big((ql-(q-1)a)H_V\big)\longrightarrow
                                    \mathcal O_V(lH_V).
\] Push by \(h\). For \(q\gg1\) the source on \(Z\) is generated by Castelnuovo--Mumford regularity, since twists by \(-iH\), \(1\le i\le b\), give coefficients \(q(l-a-i)+a\to\infty\) on \(V\). Thus \(h_*\mathcal O_V(lH_V)\) is generically generated. The series contains the base series and in a base frame spans the whole extension over \(K\), proving birationality. It is base point free and finite onto its image by ampleness. Image degree is bounded by \(l^b\deg(h)H^b\), hence ambient dimension is bounded by nondegeneracy. The map to \(Z\) is recorded by the base sections and a Galois action is projectively linear by pullback. Arithmetic boundedness \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1} bounds the image equations. Bound \(V\) by spreading the finite normalization, induced action and birational open on geometric characteristic-zero diagrams, retaining normal fibres and repeating on closed remainders with finitely many prime exclusions.
\end{proof}

\subsection{Heights of a polarized generic fibre along curves}\label{BG-chap-vanishing-heights-of-a-polarized-generic-fibre-along-curves}

Use the data of \hyperref[BG-chap-vanishing-the-height-problem]{§I.6.8.1}. Divide the absolute tensor on \(k(S)/K\) by the \(n\)-th power of a rational base top form \(\sigma\), giving a relative tensor \(\rho\). Choose \(\sigma\) by wedging a separating choice of affine ratios from the bounded embedding of \(Z\). Its zero and pole divisors have bounded degree by the denominator wedge and the bounded canonical degree. On \(F\), \(\operatorname{div}\rho=-n\Gamma\). We retain the scalar of this tensor over \(K\).

\subsubsection{Two uniform local and global trace tests}\label{BG-chap-vanishing-two-uniform-local-and-global-trace-tests}

\begin{proposition}[Global trace and traces with a moving divisor]\label{res:i6-trace-tests}
Under the polarized generic hypotheses of \hyperref[BG-chap-vanishing-the-height-problem]{§I.6.8.1}, choose a very ample normally generated polarization \(A_0\) on \(F\) over \(K\), using a fixed multiple in the bounded family. We may arrange the following two tests on the geometric fibres of the bounded data after raising the cutoff.

\begin{itemize}
\tightlist
\item
  For \(A=m_0 A_0\) with fixed \(m_0\) and every \(q=p^e\equiv1\bmod n\), the trace for \(\Gamma\), twisted by \(A\), is onto on global sections.
\item
  Fix \(d_0\ge n(h_0+1)\) also bounding the degrees of homogeneous ideal generators in the complete embedding by \(A\). There is a fixed integer \(l>d_0\) such that for \(1\le d'\le d_0\) and \textbf{every} \(D\in|d'A|\), the trace for \(\Gamma+D/l\) is locally onto for \(q\equiv1\bmod nl\).
\end{itemize}\prooflater{i6-trace-tests}
\end{proposition}

Here the trace for \(B\) at \(q\) has source \(F_*^e\mathcal O((1-q)(K+B))\) and target \(\mathcal O\). We give details of the high-characteristic input to avoid a dimension restriction on local strong \(F\)-regularity.

\begin{lemma}[Uniform local trace for bounded geometric klt pairs]\label{res:i6-local-trace}
For a bounded family of effective geometric klt pairs \((P,B)\) with fixed Cartier multiple of the adjoint and the characteristic-zero generic klt tests, after increasing the cutoff the trace \(F_*^e\mathcal O_P((1-q)(K_P+B))\to\mathcal O_P\) is locally onto for every \(q=p^e\) clearing the multiple in \(q-1\).
\end{lemma}
\begin{proof}
Use the spread marked resolutions \(v:R\to P\) with an effective exceptional \(G\), positive on every exceptional prime, \(-G\) relatively ample as in \hyperref[BG-chap-vanishing-an-ample-perturbation-on-a-resolution]{§I.6.7.2}. Keep a lift of the smooth SNC pair to \(W_2\) after increasing the prime cutoff. Indeed stratify and spread each geometric characteristic-zero presentation over a scheme smooth over a localization of the integers, and use the infinitesimal lifting criterion at each geometric point. Witt Frobenius then gives the required lift of the Frobenius twist. The finite diagrams may be chosen after finite covers of the strata. Use Noetherian induction on the complements. On the resolution write \(v^*(K_P+B)=K_R+B_R\) with signed boundary and put \[
                   L=-v^*(K_P+B)-\epsilon G
\] for a fixed small rational \(\epsilon>0\) on the stratum, so \(B_R+\epsilon G<1\). Choose the marked SNC divisor \(N\) to contain all fractional support. The logarithmic Deligne--Illusie decomposition in Esnault--Viehweg, \href{https://page.mi.fu-berlin.de/esnault/books/esvibuch.pdf\#page=119}{Theorem~10.16} (pp.~115--116) applies since the ground field here is perfect, the pair lifts and \(p>\dim R\). For \(L'=p^j L\) it gives a split projection in top degree of \[
           F_*\Omega_R^\bullet(\log N)(\lceil pL'\rceil-N)
                                  \quad\text{onto}\quad
                          \omega_R(\lceil L'\rceil)[-\dim R].
\] Use the differential on rational forms. Start with twist \(p(\lceil L'\rceil-N)\) by projection formula. The additional coefficients along \(N\) lie between \(0\) and \(p-1\) because \(\lceil pz\rceil-p\lceil z\rceil\in[1-p,0]\). The inclusion is a quasi-isomorphism by the logarithmic coordinate calculation. For an inserted pole of order \(1\le i<p\) in coordinate \(t\) the graded normal differential is \(-i\,d\log t\wedge\). Thus \(-\iota_{t\partial_t}/i\) contracts the graded complex, since it anticommutes with the tangential differential. Take the canonical quotient to the top cohomology sheaf in degree \(\dim R\) followed by the Cartier isomorphism. It splits in the derived category by the logarithmic decomposition and the quasi-isomorphism just proved. In the rational frames its composite with the top term is the ordinary Cartier trace. No choice of a lift of Frobenius on \(R\) enters this identification.

After \(Rv_*\), the cohomology sheaf of the source in degree \(\dim R\) is a quotient of the ordinary top-form image. Indeed relative Serre kills higher images of all terms before Frobenius for \(p^{j+1}\ge p\) sufficiently large uniformly. Clear a fixed relatively ample multiple of \(L\) and separate the finitely many rounding residues. For a relative embedding on the spread diagram, over finitely many affine target opens take graded free-twist presentations through the ambient projective dimension. Generic flatness of kernels and quotients retains exactness on fibres and hence a uniform Serre bound. Thus the ordinary top-form trace is onto. Iterate in \(j\). The source on \(P\) before Frobenius lies in \(\mathcal O_P((1-q)(K_P+B))\) by strict transforms, since \(\lfloor qB\rfloor=(q-1)B\). The target contains \(1\) since \(K_R+\lceil L\rceil=-\lfloor B_R+\epsilon G\rfloor\ge0\), proving local surjectivity.
\end{proof}

\begin{proof}[Proof of {\hyperref[res:i6-trace-tests]{Proposition~\ref*{res:i6-trace-tests}}}]\phantomsection\label{prf:i6-trace-tests}
Apply \hyperref[res:i6-local-trace]{Lemma~\ref*{res:i6-local-trace}} first to \(B=\Gamma\). The source sheaf is isomorphic as a module to \(F_*^e\mathcal O\) by the principal multiple. Choose \(s_0\ge1\) with vanishing of all positive cohomology of twists \(u A_0\), \(u\ge s_0\), in the bounded family. For \(a=s_0+h_0\), regularity therefore generates the source twisted by \(aA_0\) for every such \(q\). The image on global sections has no base points. Choose \(h_0+1\) of its sections without common zero. Their Koszul complex twisted by \(m_0 A_0\), \(m_0=(h_0+1)a+s_0\), is exact on global sections by the same vanishing. Lift products via projection formula. This proves the first test. For the second, parametrize the finitely many universal linear systems after this choice of \(m_0\). Stratified resolution of the characteristic-zero generic pairs and divisors gives \(l\) with all the pairs \((P,\Gamma+D/l)\) klt. The strict inequalities on those finite SNC tests spread. Apply the local assertion again.
\end{proof}

\subsubsection{Slicing the actual marking}\label{BG-chap-vanishing-slicing-the-actual-marking}

\begin{lemma}[The effective boundary on a normalized curve slice]\label{res:i6-slicing}
With the data and tensor frames of \hyperref[BG-chap-vanishing-heights-of-a-polarized-generic-fibre-along-curves]{§I.6.9}, take a general complete intersection curve \(C\) of \(b-1\) members of \(|H|\) on \(Z\), with \(C=Z\) for \(b=1\). It is smooth integral of bounded genus and lies in the smooth part of \(U\). We may avoid any fixed finite list of further closed subsets of codimension at least two. For each given pair spread its actual polarized generic fibre and tensor over a dense open satisfying the tests of \hyperref[BG-chap-vanishing-two-uniform-local-and-global-trace-tests]{§I.6.9.1} and take the generic point of \(C\) there. On the normalized slice \(f:P\to C\), the adjusted boundary \(\Delta=(b-1)f^*H_C-\operatorname{div}_P\xi_C/n\) is effective and satisfies \hyperref[formula:V24]{(V24)}, including at inseparable vertical components.
\end{lemma}
\begin{proof}

Normalize the pullback of \(C\) to \(S\), obtaining \(f:P\to C\). By properness and flatness over each DVR the family is flat after omitting codimension at least two on \(Z\). Hence the slice is integral by flatness and generic integrality. Its codimension-one points lie in the smooth locus of \(S\). Indeed a fixed subset of codimension at least two either misses the slice or, for components dominating the base or a divisor there, is cut in expected dimension. Retain this for all markings. On the smooth ambient open flatness gives a complete intersection. Adjunction and the conductor under normalization give an effective boundary \(\Delta\) with
\[n(K_P+\Delta)=n(b-1)f^*H_C+\operatorname{div}w_C .\tag{V24}\label{formula:V24}\]
Use ratios of the cutting equations to a fixed hyperplane defining \(H_C\) and let \(\sigma_C\) be the residue of \(\sigma\) divided by their product. The zero and pole degrees are bounded by the original intersections and the \(b-1\) hyperplane terms. With \(\omega_C=\sigma_C\wedge\lambda\) on \(P\) for a rational relative top form \(\lambda\), adjunction on the smooth generic open gives \(w_C=\lambda^{\otimes n}/\rho_C\) for the restricted tensor \(\rho_C\). Here \(\xi_C=\sigma_C^{\otimes n}\wedge\rho_C\), with the wedge taken in each tensor factor, is the absolute tensor on the slice. Thus \(w_C=\omega_C^{\otimes n}/\xi_C\). With \(K_P=\operatorname{div}\omega_C\) the boundary in \hyperref[formula:V24]{(V24)} is
\[
 \Delta=(b-1)f^*H_C-\tfrac1n\operatorname{div}_P\xi_C.
\]
The second term alone is the trace of \(\xi_C\) in the sense of \hyperref[BG-chap-vanishing-bounded-presentations-of-marked-fields]{§I.6.8}. The first term accounts for the denominators in the ratios of cutting equations. Indeed, in codimension one adjunction before normalization adds \((b-1)f^*H_C\) to the restricted canonical divisor. Normalization then subtracts the conductor as in \hyperref[BG-chap-vanishing-the-cost-of-a-multiple-fibre]{§I.5.10.2}, so \(\Delta\) is the pullback in codimension one of the old trace restricted to the slice plus the effective conductor, also at inseparable vertical components. More explicitly, at these points the complete intersection is Gorenstein. For its finite normalization the canonical module is the original canonical line multiplied by the conductor, by finite duality in the common fraction field. Thus the normalized canonical divisor loses the conductor and the boundary gains it. For \(b=1\) there is no hyperplane correction.
\end{proof}

\subsubsection{Bounding the coordinates over each curve}\label{BG-chap-vanishing-bounding-the-coordinates-over-each-curve}

\begin{lemma}[Bounds for the section lattices on the curve]\label{res:i6-lattices}
On the slice of \hyperref[res:i6-slicing]{Lemma~\ref*{res:i6-slicing}}, with the polarization and trace tests of \hyperref[res:i6-trace-tests]{Proposition~\ref*{res:i6-trace-tests}}, extend the actual generic polarization \(A\) to an integral Weil divisor \(J\) on \(P\) by closure in some rational frame. Write \(V_j=f_*\mathcal O_P(jJ)\), a vector bundle. Let \(a_j\) be the least integer \(t\) such that \(V_j(tH_C)\) is generated at the generic point by global sections and \(b_j\) the largest integer \(t\) for which \(V_j(-tH_C)\) has a nonzero section. Normalize \(b_1=0\) by twisting \(J\) from the base. Then \(a_j,b_j\) are bounded for \(1\le j\le d_0\) in terms of the fixed data.
\end{lemma}
\begin{proof}
Normal generation on the generic fibre gives \[
      a_{i+j}\le a_i+a_j,\qquad a_i\ge-b_i,\qquad
                 \lambda_*=\lim a_i/i=\inf a_i/i .
\] The limit may initially be minus infinity.

For \(1\le d'\le d_0\), write \(D=d'J+\operatorname{div}s-b_{d'}f^*H_C\ge0\) using the defining section. With \(q=p^e\equiv1\bmod nl\), \(v=(q-1)/l\), Cartier gives a map \[F^e_{C*}\left(V_{qj-vd'}\big((vb_{d'}-(q-1)(b-1))H_C\big)\right)
                  \longrightarrow V_j .\tag{V25}\label{formula:V25}\] In the frame of \hyperref[formula:V24]{(V24)} this is \(z\mapsto{\rm Tr}_{\omega_C,q}(w_C^{(q-1)/n}s^vz)\) by the prime tests for \(qjJ+(1-q)(K_P+\Delta+D/l)\). For fixed \(q\) this is generically onto for all large \(j\) by \hyperref[BG-chap-vanishing-two-uniform-local-and-global-trace-tests]{§I.6.9.1} and Serre vanishing for the kernel on the geometric generic fibre. Omitting \(D/l\), \hyperref[BG-chap-vanishing-two-uniform-local-and-global-trace-tests]{§I.6.9.1} gives this at \(j=1\) for every such \(q\). Indeed relative trace from the indicated line before Frobenius to sections on the Frobenius twist commutes with field extension by the smooth Cartier calculation and normality in codimension one. Descend surjectivity by faithful flatness. In the power basis of \hyperref[BG-chap-vanishing-the-relative-lattice-map]{§I.5.9.1} absolute trace follows relative trace by \(a\otimes u\mapsto{\rm Tr}_{\sigma_C,q}(a)u\) on \(E\otimes_{\varphi^e,E} H^0(P_E,jJ)\), \(E=k(C)\). This is onto since the scalar Cartier functional is nonzero.

Write \(m=qj-vd'\). A separating ratio of two embedding coordinates on \(C\) supplies a basis of its field over \(q\)-th powers by exponents \(0,\ldots,q-1\), all with poles bounded by \((q-1)H_C\) after choosing the denominator hyperplane. Thus \hyperref[formula:V25]{(V25)} and the definition of \(a_m\) give \[
                  a_j\le q^{-1}a_m+(1-q^{-1})(b-b_{d'}/l)+1 .
\] Indeed twist the target by the least integer giving \(qx+vb_{d'}-(q-1)(b-1)\ge a_m+q-1\) for the coefficient \(x\) of the twist. Multiply the generating columns by the parameter basis before taking trace. Iteration with fixed \(q\) at the increasing indices \(q^i(j-d'/l)+d'/l\) gives \[
            a_j\le (j-d'/l)\lambda_*+b+2-b_{d'}/l .
\] In particular the limit is finite, and \(b_{d'}\le (b+2)l-d'\lambda_*\). Omitting \(D/l\) in the first inequality at \(j=1\) and letting \(q\to\infty\) gives \(0\le a_1\le\lambda_*+b+1\). Taking \(d'=1\) therefore bounds \(\lambda_*\) from both sides. Subadditivity and \(-b_j\le a_j\) bound all \(a_j,b_j\) for \(1\le j\le d_0\).
\end{proof}

\begin{lemma}[Heights of multiplication and tensor coordinates]\label{res:i6-curve-coordinates}
In \hyperref[res:i6-lattices]{Lemma~\ref*{res:i6-lattices}} one can choose a basis of the generic degree-one space among sections of \(V_1(hH_C)\) for a bounded \(h\ge0\). The multiplication equations through degree \(d_0\) in that frame have bounded heights, where height is degree of a rational function's polar divisor on \(C\). The coordinates of the tensor map \hyperref[formula:V26]{(V26)} in a product basis also have bounded height, including the actual scalar.
\end{lemma}
\begin{proof}
In fact Riemann--Roch and \(H^0(V_j(-(b_j+1)H_C))=0\) bound \(\deg V_j\) above in the indicated range, and the ranks are bounded. Choose an independent basis of products in degree \(j\). Coordinates of the other products in that basis are ratios of determinants with bounded degrees, since all columns are in \(V_j(jhH_C)\).

Retain the tensor as well. On the generic fibre put \(V=H^0(F,A)\) and \(m_1=n(h_0+1)\). There is a multilinear map \[\Psi_\rho:\big(\textstyle\bigwedge^{h_0+1}V\big)^{\otimes n}
                            \longrightarrow H^0(F,m_1 A)\tag{V26}\label{formula:V26}\] given by the product of \(n\) determinants \(s_0^{h_0+1}d(s_1/s_0)\wedge\cdots\wedge d(s_{h_0}/s_0)\) divided by \(\rho\). The forms are relative. Each determinant is alternating by expansion in first derivatives. The rational expressions are sections by the prime test and \(\operatorname{div}\rho=-n\Gamma\). On the curve the same columns have bounded heights in the product basis. In a local frame of \(J+h f^*H_C\) the differentiated ratios use the denominator differential at most once. Thus their determinant after multiplication by \(s_0^{h_0+1}\) is regular there in the corresponding power of that frame. Wedge with the pullback of \(\sigma_C\), allowing its bounded polar divisor. By \hyperref[formula:V24]{(V24)} and \(\Delta\ge0\) the product of the \(n\) resulting top forms times \(w_C\) in the canonical frame gives a section of \(V_{m_1}\) twisted by a divisor of bounded degree, allowing also \(n(b-1)H_C\). Equivalently this is the column of \hyperref[formula:V26]{(V26)}. The same determinant calculation bounds its coordinates. This last check controls the actual scalar in the principal relation.
\end{proof}

\subsection{From the curves to the original field}\label{BG-chap-vanishing-from-the-curves-to-the-original-field}

\subsubsection{Recording a polarized tensor and its orbit}\label{BG-chap-vanishing-recording-a-polarized-tensor-and-its-orbit}

In any \(K\)-frame of \(V=H^0(F,A)\), \(N=\dim_K V\), form a point \(z\) in a product of Grassmannians. Record the kernels of multiplication from \({\rm Sym}^j V\) for \(1\le j\le d_0\), and the kernel of the difference between \hyperref[formula:V26]{(V26)} and multiplication on
\[
 (\textstyle\bigwedge^{h_0+1}V)^{\otimes n}\oplus{\rm Sym}^{m_1}V.
\]
The former recover the embedding and the latter the tensor via a separating list of coordinate ratios. The last two summands have equal scalar weight, so the action factors through \(G={\rm PGL}_N\). Plücker and Segre coordinates give polynomial matrices in linear representatives. By \hyperref[BG-chap-vanishing-heights-of-a-polarized-generic-fibre-along-curves]{§I.6.9} some \(k(C)\)-frame on a general complete intersection curve gives bounded coordinate heights.

\begin{lemma}[Finite stabilizers of the polarized tensor]\label{res:i6-stabilizer}
For the polarized geometrically klt data of \hyperref[BG-chap-vanishing-the-height-problem]{§I.6.8.1}, the geometric stabilizers in \({\rm PGL}_N\) of the points \(z\) recording multiplication and \hyperref[formula:V26]{(V26)} are finite étale of bounded order after raising the cutoff.
\end{lemma}
\begin{proof}
At a characteristic-zero geometric generic point a nonzero stabilizer tangent would yield an additive or multiplicative one-parameter subgroup. Indeed embed a field of definition in \(\mathbb C\) and exponentiate a representing matrix. Its infinitesimal action preserves the Plücker--Segre line, so the exponential fixes the point and is nonconstant modulo scalars. In Jordan coordinates the Zariski closure contains its torus part defined by integer relations among eigenvalue differences and any nontrivial unipotent one-parameter part. The two parts separate since the functions \(t^j\exp(\alpha t)\) for distinct pairs are linearly independent by successive constant-coefficient differentiation. The action on the integral spanning variety is faithful.

For the additive subgroup, take in a nontrivial linear chain two coordinates \(x,y\) with \(y/x\) translated by the parameter and \(x\) invariant. Translating the generic point by \(-y/x\) gives invariant coordinates, so the field is \(K_1(t)\) over its invariants, with \(t=y/x\). For the torus use ratios of eigenvectors to one fixed coordinate and a monomial in the ratios of weight the positive gcd of their weights. Divide the ratios by appropriate powers of this monomial \(t\) to get invariant generators. Again the field is \(K_1(t)\). In both cases the tensor is invariant, since \hyperref[formula:V26]{(V26)} records it. On the smooth generic projective line over \(K_1\), after dividing by a base frame, the resulting signed boundary is supported at the fixed points, at most two. Indeed on the open translation or multiplication orbit an invariant divisor is empty. Its degree must be two since the tensor is \(n\)-canonical. But each coefficient is strictly below one by the klt test at these divisorial orders on a product model. This is impossible.

Thus the tangent space vanishes and the stabilizer is finite étale in characteristic zero. This spreads on an open, by the equations for the stabilizer, retaining dimension zero and étaleness. Use the same bounded presentations with the characteristic-zero generic klt tests on the closed remainders. One can include \hyperref[formula:V26]{(V26)} in these families by using the one-dimensional log pluricanonical space in power \(n\), a rational trivialization and its arbitrary scalar, as in \hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{§I.6.1}. Changing the scalar does not affect the stabilizer. Noetherian induction and deletion of finitely many primes prove the assertion.
\end{proof}

\subsubsection{Equations of the orbit closure on the bounded base}\label{BG-chap-vanishing-equations-of-the-orbit-closure-on-the-bounded-base}

\begin{lemma}[Orbit equations and a bounded splitting field]\label{res:i6-orbit}
Under the hypotheses of \hyperref[res:i6-height]{Proposition~\ref*{res:i6-height}} let \(z\) be as in \hyperref[res:i6-stabilizer]{Lemma~\ref*{res:i6-stabilizer}}. For \(G={\rm PGL}_N\), the orbit closure has equations of bounded degrees, with frame-independent degree pieces of bounded height on \(Z\). Cutting by \(\dim G\) general hyperplanes defined over \(k\) gives a finite étale \(K\)-scheme in the orbit. The splitting field \(L/K\) of the finite étale scheme of pairs \((z',g)\), with \(z'\) a point of the section and \(g\in G\) taking \(z'\) to \(z\), is Galois of bounded degree prime to \(p\) after raising the cutoff.
\end{lemma}
\begin{proof}
On each integral parameter stratum take homogeneous generators of the kernel of substitution \(g\mapsto gz\) in matrix entries at the generic point. They spread as identities. Shrink so their zero scheme has geometrically integral fibres of dimension \(\dim G\), by generic flatness and geometric integrality of the generic orbit closure. Constant orbit dimension gives equality fibrewise. Repeat on closed complements.

The corresponding degree pieces are frame-independent Grassmannian points. Their Plücker ratios have bounded height against \(H^{b-1}\). Indeed these kernels use bounded polynomials in \(z\). On general \(C\) ranks persist, so \hyperref[res:i6-curve-coordinates]{Lemma~\ref*{res:i6-curve-coordinates}} in \hyperref[BG-chap-vanishing-heights-of-a-polarized-generic-fibre-along-curves]{§I.6.9} gives bounded heights by minors. Polar degrees there equal the intersections with \(H^{b-1}\) since \(C\) avoids indeterminacy in codimension at least two. Each such function on \(Z\) is a ratio of bounded-degree homogeneous expressions. Contain its poles with multiplicities in a hypersurface by \hyperref[BG-chap-vanishing-finite-covers-of-the-bounded-base]{§I.6.8.2} and multiply to obtain a section by normality. Raise the bounded twist if needed to lift sections to ambient polynomials by uniform Serre. On the bounded finite normalizations one may measure poles against \(h^*H\). A fixed multiple dominates a bounded very ample class in nef order by relative ampleness on each stratum, so the same argument applies.

Cut the orbit closure by \(\dim G\) general hyperplanes with coefficients in \(k\). This gives a finite étale \(K\)-scheme of bounded degree contained in the orbit. Indeed the orbit is smooth over the geometric field by the stabilizer test, its complement has smaller dimension, and the cut is transverse there by general linear sections. General choices over \(k\) suffice since \(k\) is infinite. Call the points \(z'\). Over them the scheme of frames \(g\in G\) taking \(z'\) to \(z\) is finite étale of bounded degree, by the geometric description as a torsor under the stabilizer. Take the Galois splitting field \(L/K\) of this whole finite étale scheme, of degree at most the factorial of its degree. We increase the cutoff so that this is prime to \(p\).
\end{proof}

\subsubsection{Controlling the branch and frames}\label{BG-chap-vanishing-controlling-the-branch-and-frames}

\begin{lemma}[Branch degree and heights of changes of frame]\label{res:i6-branch-height}
For the splitting field in \hyperref[res:i6-orbit]{Lemma~\ref*{res:i6-orbit}}, the normalization \(V_L\) of \(Z\) in \(L\) has reduced branch divisor of bounded \(H\)-degree. The normalization with its action and map to \(Z\) is bounded. For a section point \(z'\) and frame \(g:z'\to z\) over \(L\), the heights of \(z'\) and \(\gamma(g)^{-1}g\) for \(\gamma\in{\rm Gal}(L/K)\) are bounded.
\end{lemma}
\begin{proof}
First use the product of the normalizations for the fields of the finite étale scheme of pairs \((z',g)\) over \(K\), before taking the splitting field. Over the generic point of a general \(C\) the same algebra specializes to the algebra defined by the restricted equations, using a common open for the original frame, finite étale scheme and its finite normalizations. A change of frame of \(z|_C\) acts by left multiplication on \(g\) and does not change the equations of the orbit closure. Thus this finite algebra over \(k(C)\) has presentations with bounded numbers and degrees of equations and bounded coefficient heights, by the frame of \hyperref[BG-chap-vanishing-heights-of-a-polarized-generic-fibre-along-curves]{§I.6.9}. Its total branch degree on \(C\) is bounded.

Indeed finite separable algebras given by bounded equations admit multiplication tables on monomial bases by boundedly many rational operations on finitely many constructible pieces. On the generic field of each integral coefficient stratum with finite étale fibre use an affine chart containing the points, choose a monomial basis and express all products. The identities, finiteness, basis and étale tests spread after shrinking. Include the chart as a parameter if necessary, chosen over the infinite \(k\), and adjoin an inverse for the nonzero matrix determinant. Repeat on the complements. Thus table entries have bounded polar degree. Off their poles and the zeros of the trace determinant the free algebra is finite étale, hence the normalization. This bounds branch degree for all factors.

Off codimension at least two, branch components and their reduced preimages are smooth and disjoint on each side, with the latter étale over the former by separability of residues. A transverse general \(C\) preserves each ramification index \(e\). Indeed a branch parameter pulls back to a unit times a parameter to power \(e\), and the \(b-1\) curve equations restrict to regular parameters on the branch divisor and its reduced preimage. Thus the total curve is smooth there and normalization retains the ramification. The branch count on \(C\) therefore bounds the divisorial branch degree. Passing to the splitting field adds no branch since finite étale algebras over a DVR stay étale under tensor products and passage to field factors. Apply \hyperref[res:i6-finite-covers]{Lemma~\ref*{res:i6-finite-covers}} in \hyperref[BG-chap-vanishing-finite-covers-of-the-bounded-base]{§I.6.8.2} to bound \(V_L\) with its Galois action and map to \(Z\).

Choose one \(z'\) and \(g:z'\to z\) over \(L\). The coordinates of \(z'\) are of bounded height on \(V_L\), by the bounded finite intersection equations over \(K\). For each \(\gamma\in{\rm Gal}(L/K)\), the change of frame \[
                          \gamma(g)^{-1}g:z'\longrightarrow\gamma(z')
\] has bounded height too. It solves the finite étale isomorphism equations between the two indicated points, both now bounded. For these height inferences use the same finite-algebra argument as on the curve. A coordinate is a root of a monic polynomial of bounded degree and bounded coefficients as rational functions. At a pole of the root some lower term must have order no larger than that of the highest power, so its polar divisor is bounded by the sum of the coefficient polar divisors. This works for all divisorial orders on the given normal model and needs no bound for the original \(g\) itself.
\end{proof}

\subsubsection{Descending the marked field}\label{BG-chap-vanishing-descending-the-marked-field}

\begin{proof}[Proof of {\hyperref[res:i6-height]{Proposition~\ref*{res:i6-height}}}]\phantomsection\label{prf:i6-height}
Take the orbit section and splitting field of \hyperref[res:i6-orbit]{Lemma~\ref*{res:i6-orbit}} with the bounds of \hyperref[res:i6-branch-height]{Lemma~\ref*{res:i6-branch-height}}. Over \(L\) the point \(z'\) now supplies equations of bounded degree and height for the actual polarized variety in the new coordinates. The relative tensor is recovered from \hyperref[formula:V26]{(V26)} on any separating list of ratios, by taking the product of its determinant \(n\) times. The absolute tensor uses in addition the pullback of \(\sigma^{\otimes n}\). Take the closure of the corresponding family in the product with the bounded base \(V_L\), clearing denominators and keeping the dominating component. Its degree is bounded by the equations and Bézout. Its field \(E'=k(S)L\) has the descent action in the indicated frames, given by the base action and the preceding bounded changes of frame, with inverses if using the contravariant convention. The tensor is invariant. All coordinates and their conjugates are therefore rational functions of bounded degree in this presentation.

For completeness, take a list \((y_j)\) of coordinate generators of \(E'\) and the coefficients in the indeterminates \(T_j,U\) of \[
               \prod_{\gamma\in{\rm Gal}(L/K)}
                   \left(U-\sum_j T_j\gamma(y_j)\right).
\] They generate the invariant field. Indeed one may specialize to a basis of linear combinations separating the distinct conjugate tuples, so all \(y_j\) are separable algebraic over the coefficient field. Each embedding over that field sends the tuple to one of the conjugate tuples by unique factorization of the polynomial with the indeterminates retained. The extension degree is thus at most the order of the group, proving the assertion. The invariant field is exactly \(k(S)\) by regularity of \(k(S)/K\).

Choose a separating transcendence basis among the invariant generators. The ratio of its differential wedge in power \(n\) to the absolute tensor is invariant of bounded degree on the covering presentation, by differentiating bounded rational functions and solving by a nonzero Jacobian minor on the smooth generic chart. Here the ground field is perfect and the finite extension separable. Include this ratio and the base coordinates among the generators. The image closure has bounded degree by the graph equations, with actual field and tensor in bounded coordinates.

To retain the polarized generic map, take the ambient anticanonical system in the new frame, a degree-\(N\) Veronese with natural \({\rm PGL}_N\)-linearization. For a monomial basis \(e_j\) and a \(K\)-basis \(a_i\) of \(L\) of bounded height from \hyperref[BG-chap-vanishing-finite-covers-of-the-bounded-base]{§I.6.8.2}, the invariant sums \(\sum_\gamma\gamma(a_i e_j)\) have bounded height by \hyperref[BG-chap-vanishing-controlling-the-branch-and-frames]{§I.6.10.3}. They span over \(L\) since \((\gamma(a_i))_{i,\gamma}\) is invertible by separability. Choose a basis among them. Its projective coordinates descend in the original frame. Include this map in the image closure above, with bounded degree by the same graph argument. Projection now gives a generic birational morphism to the original polarized variety, retaining the indicated power. Spread a resolution marking the ratio and differential wedge as in \hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{§I.6.1}, giving the bounded smooth signed SNC presentation after finitely many prime exclusions.
\end{proof}

\begin{corollary}[Bounded display at positive log weights]\label{res:i6-klt-display}
On the signed SNC presentation of \hyperref[res:i6-height]{Proposition~\ref*{res:i6-height}}, if all log weights are positive, the \(1/n\) grid gives a bounded refinement displaying all exceptional orders of discrepancy at most one.
\end{corollary}
\begin{proof}
At such a centre meeting positive support the coordinate orders there sum to at most \(n\), so the integral excess in \hyperref[BG-chap-vanishing-a-natural-inclusion-through-the-negative-rank-one-program]{§I.6.2} is zero. Off this support discrepancy is at least the codimension. The finitely many strata and bounded order sums thus give bounded stratum blowups. Every prime of an effective trace model is then displayed.
\end{proof}

\subsection{Vanishing on bounded marked targets}\label{BG-chap-vanishing-vanishing-on-bounded-targets}

\begin{proposition}[Vanishing on a bounded marked klt target]\label{res:i6-bounded-vanishing}
Let \((T,\Theta)\) be a normal projective klt pair of dimension \(t\) over the algebraically closed field, in a bounded marked family with the characteristic-zero generic klt tests of \hyperref[BG-chap-vanishing-two-uniform-local-and-global-trace-tests]{§I.6.9.1}. Use the comparison hypotheses of \hyperref[BG-chap-vanishing-changing-a-big-test-on-a-klt-calabiyau-boundary]{§I.3.8} in dimension \(t\). In sufficiently large characteristic depending only on the bounded diagrams, every ample rational Cartier divisor \(D_1\) with \(\lceil D_1\rceil-D_1\le\Theta\) satisfies
\[
                       H^{>0}(T,K_T+\lceil D_1\rceil)=0 .
\]\prooflater{i6-bounded-vanishing}
\end{proposition}
In \hyperref[BG-chap-saturation-ra4.-the-klt-case-including-degrees-of-smaller-numerical-dimension]{RA4--5} use the bounded principal marking on the source and then the one constructed on the base. Retain its fixed principal multiple on each stratum. Over each horizontal component of the closure of the marked data, take a resolution of the geometric generic pair. After a finite cover, spread the resolution, the SNC strata and the crepant equality as in \hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{§I.6.1}. A coefficient at least one would persist on a dense open meeting the chosen klt fibres. This verifies the tests of \hyperref[BG-chap-vanishing-two-uniform-local-and-global-trace-tests]{§I.6.9.1}.

\begin{proof}[Proof of {\hyperref[res:i6-bounded-vanishing]{Proposition~\ref*{res:i6-bounded-vanishing}}}]\phantomsection\label{prf:i6-bounded-vanishing}
Take the spread marked resolutions \(u:R\to T\) of §§\hyperref[BG-chap-vanishing-an-ample-perturbation-on-a-resolution]{I.6.7.2} and \hyperref[BG-chap-vanishing-two-uniform-local-and-global-trace-tests]{I.6.9.1}, with \(G\) effective exceptional, positive at every exceptional prime, and \(-G\) relatively ample. Include the strict transforms of the marks together with the exceptional divisors in the reduced SNC divisor \(N_R\). After increasing the cutoff the smooth SNC pairs lift to \(W_2\) and \(p>t\). All fractional coefficients of \(u^*D_1\) are supported on \(N_R\) by the prime test and the bound on the correction. At the given point choose a sufficiently small positive rational \(\eta\), allowed to depend on \(D_1\), so that \[
                   L=u^*D_1-\eta G\text{ is ample},\qquad
                   \lceil L\rceil=\lceil u^*D_1\rceil .
\] This perturbation works also at integral exceptional coefficients.

By the logarithmic decomposition and twist calculation of \hyperref[BG-chap-vanishing-two-uniform-local-and-global-trace-tests]{§I.6.9.1} each \[
     H^h\big(R,\Omega_R^a(\log N_R)(\lceil p^jL\rceil-N_R)\big)
\] is a summand up to scalar Frobenius of hypercohomology in degree \(h+a\) of the next logarithmic complex twisted by \(\lceil p^{j+1}L\rceil-N_R\). For large \(j\) Serre kills the groups with \(h>0\), separating rounding residues for this individual \(L\). Descend in \(j\). The hypercohomology spectral sequence gives zero in total degree \(>t\), hence vanishing of all summands there. Take \(j=0,\ a=t\) to obtain \[
                       H^{>0}(R,K_R+\lceil u^*D_1\rceil)=0 .
\] Apply \hyperref[BG-chap-vanishing-changing-a-big-test-on-a-klt-calabiyau-boundary]{§I.3.8} with \(\lceil D_1\rceil-D_1\le\Theta\). Only the bounded smooth pair lifts. The Serre bound may depend on \(D_1\) and its index.
\end{proof}

\topic{12--23}{Positive tests on a log Calabi--Yau stratum}
\subsection{Scope}\label{BG-chap-vanishing-alt-scope}\label{BG-chap-vanishing-alt}

Use \hyperref[BG-chap-vanishing-inputs-and-claims]{§I.3.1} through \(m\le d-1\), including full absolute D there, relative D, \hyperref[formula:D2]{(D2)}, \hyperref[formula:V1]{(V1)} with Vanishing \hyperref[BG-chap-vanishing-changing-a-big-test-on-a-klt-calabiyau-boundary]{§I.3.8}, marked resolution and §§\hyperref[BG-chap-geography-a-terminating-choice-of-steps]{I.2.25}--\hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{I.2.26} with scaling. Keep the principal and Cartier markings, allowing indices divisible by \(p\). For the first restriction in HC and EC, \hyperref[formula:J9]{(J9)} and \hyperref[formula:J16]{(J16)} use \hyperref[formula:B8]{(B8)}, \hyperref[formula:B10]{(B10)}--\hyperref[formula:B11]{(B11)}, bounded tame splitting and resolution through \(d\), independently of the following test for fixed \(n\).
\[
 \begin{gathered}
   (Y,\Sigma)\text{ lc projective},\qquad n(K_Y+\Sigma)\sim0,\qquad
   H\text{ ample rational Cartier},\\
   D=\lceil H\rceil-H\le\Sigma,\qquad D\le\Psi
       \text{ for an effective klt boundary }\Psi,\\
   H^j(Y,K_Y+\lceil H\rceil)=0\qquad(j>0).
 \end{gathered}\tag{J1}\label{formula:J1}
\]
The first two lines give the hypotheses of the test, also used with big semiample \(H\). Its vanishing conclusion will use in addition the bounded comparison \hyperref[formula:WA2]{(WA2)} or \hyperref[formula:WD2]{(WD2)}--\hyperref[formula:WD3]{(WD3)}. The two dominations are separate.

\subsection{Preparing the marked model}\label{BG-chap-vanishing-alt-preparing-the-marked-model}

\begin{lemma}[Ceiling cohomology on a crepant dlt modification]\label{res:i6-prepare}
Under \hyperref[BG-chap-vanishing-alt-scope]{§I.6.12} assume the first two lines of \hyperref[formula:J1]{(J1)}, allowing big semiample \(H\). One can pass to a rationally factorial crepant dlt model displaying a chosen zero order if present, extracting only zeros. Pulling back \(H\) preserves the cohomology of \(K_Y+\lceil H\rceil\). The new correction is dominated by the crepant marking and by an effective klt boundary.
\end{lemma}
\begin{proof}
Use Vanishing \hyperref[BG-chap-vanishing-several-places-and-a-marked-quotient-on-a-dlt-model]{§I.6.6} to take a rationally factorial crepant dlt modification extracting only zero orders, displaying a chosen one if needed by first including it on the resolution. Pull back \(H\). At each new prime the correction is \(<1\) and the marking one, so lowering all floors slightly gives a klt upper boundary. Thus \hyperref[formula:V1]{(V1)} and Vanishing \hyperref[BG-chap-vanishing-changing-a-big-test-on-a-klt-calabiyau-boundary]{§I.3.8} preserve ceiling cohomology. Retain \(Y,\Sigma,H,D\) for this model.
\end{proof}

\subsection{Ordered interior walls}\label{BG-chap-vanishing-alt-ordered-interior-walls}

\begin{lemma}[Ordered walls with a single jumping prime]\label{res:i6-ordered-walls}
In \hyperref[res:i6-prepare]{Lemma~\ref*{res:i6-prepare}} suppose there is a zero order. Display one such \(S\) by \hyperref[BG-chap-vanishing-alt-preparing-the-marked-model]{§I.6.13} and put \(F=S+\sum_j c_jR_j\), where the \(R_j\) are the other components of \(\Sigma-D\) and the positive weights \(c_j\), together with one, are linearly independent over \(\mathbb Q\). Before ordering the walls choose them with \(b c_j<(\Sigma-D)(R_j)\), where \(b=(H\cdot L^{m-1})/(S\cdot L^{m-1})>0\) on the initial \(m\)-fold for a fixed ample Cartier \(L\). The ordered program for \(H_x=H-xF\) reaches its first non-big support in finitely many steps, stopping before ties there. Every reached parameter satisfies \(x\le b\). Only \(S\) can have a ceiling jump, and the wall ceiling transports through all intervening birational ties.
\end{lemma}
\begin{proof}
Each open interval permits avoidance of the rational span of the earlier choices and one. Use supports \(H_x=H-xF\) in increasing \(x\), carrying the original markings. For small rational \(\epsilon>0\), \(K+\Sigma-\epsilon F\sim_{\mathbb R}-\epsilon F\) is a klt adjoint since all floors are lowered.

First clear the zero wall over the birational contraction of \(H\). The adjoint is big over this base, and the program ends with \(-F\) nef and semiample there by the real nef argument. Thus \(H-\delta F\) is nef semiample and big for sufficiently small rational \(\delta>0\), by adding a large ample pullback to the relative semiample description. The initial \(-F\) has negative ample degree. It cannot become pseudo-effective, even at the zero wall, since its old graph pullback equals the new one plus an effective error at each step. Use klt scaling with a big effective divisor in the class of \((\epsilon/\delta)H\), preserving klt by \hyperref[formula:D4]{(D4)}. The scaling walls are bounded away from zero and \(t\) corresponds to \(x=\delta/t\). Thus the program is finite and the positive wall supports are semiample by the klt big-boundary nef argument. A final fibre contraction forces a non-big support. Stop at the first non-big support, before steps tied there. The preceding interval is big by convexity on each nef interval and equality of pullbacks at ties.

Now at any reached \(x\) the current nef support gives pseudo-effectivity of the initial \(H-xF\). Across an earlier step at \(s\le x\) the graph difference is \(x-s\) times that for \(-F\), by equality at \(s\). Intersecting initially gives \(x\le b\), hence \(D(R_j)+xc_j<\Sigma(R_j)\). On surviving \(R_j\) the correction increases by \(xc_j\) without a ceiling change, remaining below \(\Sigma(R_j)\). Only \(S\) can jump. All corrections are klt by domination at each test by \(\Sigma-\epsilon'F\) for small \(\epsilon'>0\), interpolating between the crepant lc marking and the transported klt lowering. Transport the ceiling at the wall through all birational ties by \hyperref[formula:V1]{(V1)} on common resolutions. Returning from larger \(x\), first transport the right-hand degree, then add \(S\) at a jump on the model preceding the ties. For real supports approximate the common descending presentation in Cartier divisors and principal functions by rational coefficients. Both ceilings, all integral equalities, the coefficients off \(F\) and strict inequalities on \(F\) persist by rational linear algebra. At zero use the initial ample image.
\end{proof}

\begin{lemma}[The two ordinary images at an interior jump]\label{res:i6-big-jump}
At a positive jump with big support in \hyperref[res:i6-ordered-walls]{Lemma~\ref*{res:i6-ordered-walls}}, let \(g:Y\to Z\) be the support contraction immediately before ties. Then \(Y\) is of Fano type over \(Z\) and \(S\) is relatively nef and nonexceptional. For the rationalized support \(A\) preserving the contraction and the rounding tests, \(J=K_Y+\lceil A\rceil\) and \(J+S\) both have zero higher images under \(g\).
\end{lemma}
\begin{proof}
A positive jump occurs at rational \(x\) with \(H_S-x\) integral. Work immediately before ties. For big support let \(g:Y\to Z\) be its contraction. On contracted curves \((H-xS)\cdot C=x\sum_j c_j R_j\cdot C\) forces every \(R_j\cdot C=0\) by independence. Thus \(F,S\) are relatively nef by the preceding nef interval. Negativity excludes exceptional \(S\). The lowered klt pair has nef big negative adjoint over the birational base, giving relative Fano type by Kodaira perturbation and rational approximation.

Rationalize the descending \(A=H_x\) as above, retaining the ample base class up to small perturbation, hence its contraction, and all indicated rounding tests. Set \[
            D_A=\lceil A\rceil-A,\qquad J=K_Y+\lceil A\rceil .
\] We have \(D_A\le\Sigma-S,\ D_A<1\). The jump requires the positive cohomology of \(J+S\) given that of \(J\). It will suffice to show vanishing for a filtration of the ordinary image quotient over \(Z\). Indeed \(\mathcal O_Y(J)\) and \(\mathcal O_Y(J+S)\) both have zero higher images there. For the first use relative D with correction \(D_A\). For the second use the correction \(D_A+(1-\delta)S\), with \(0<\delta\ll1\), and the nef big difference \(A+\delta S\). Both corrections are klt by interpolation as above.
\end{proof}

\subsection{A filtration relative to the support image}\label{BG-chap-vanishing-alt-a-filtration-relative-to-the-support-image}

\begin{lemma}[One-sided nefness for the ascending filtration]\label{res:i6-ascending}
For the ascending filtration used in \hyperref[BG-chap-weighted-wa6.-ascending-over-a-birational-support]{WA6--7} suppose given the klt type target \(Z\) with the pushed lc principal marking, a small model with relatively nef rational Cartier strict transform \(S^\dagger\), and a marked resolution \(R\to Z\) through it. Use the pullback of \(S^\dagger\) on \(R\). Take \(G=\sum g_E E\) as in Vanishing \hyperref[BG-chap-vanishing-an-ample-perturbation-on-a-resolution]{§I.6.7.2}, positive on all exceptional primes with \(-G\) relatively ample. For the prescribed exceptional zero orders on \(R\) with \(s_E=v_E(S^\dagger)>0\), separate \(y_E=g_E/(g_E+s_E)\) by small rational perturbations. Put \(y_S=0\). In increasing order the relatively ample perturbation
\[
 Q(y)=y S^\dagger-(1-y)G,\qquad 0\le y<1
\]
on \(R\) has coefficient zero at the selected order, positive at earlier ones and negative at later ones. At each \(y_i\) one can take a dlt modification extracting precisely the exceptional zero orders on \(R\) with the direction nef over \(Z\) at \(y_i\) and just to its right. At both parameters a sufficiently small positive rational perturbation of the pulled-back ample support is semiample and big on the model and every lc stratum.
\end{lemma}
\begin{proof}

Apply \hyperref[BG-chap-vanishing-dlt-modifications-with-a-one-sided-nef-interval]{§I.6.7.3} with \(x=1-y,\ C=Z\), full strict marking plus reduced exceptional divisor, and no \(B_C\)-term in \(Q\). The klt witness on \(Z\) suffices since the crepant mixture gives relative Fano type by birationality and Kodaira perturbation. All outputs extract the same exceptional primes. They are small birational to one another, hence finite as marks by Geography \hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{§I.2.26} over \(Z\). Along a rational sequence \(y\downarrow y_i\) one dlt output \(U_i\) recurs, extracting exactly the exceptional zero orders on \(R\). By closedness \(Q_i(y_i),Q_i(y_i^+)\) are relatively nef for some \(y_i^+>y_i\) before the next test. For \(A_i\) pulled back from the ample degree on \(Z\) and either value, \(A_i+\eta Q_i(y)\) is semiample for small rational \(\eta>0\) by relative generation and ample base twist from the rationalized support. It is big on \(U_i\) and all lc strata, even at the limit, since a sufficiently divisible very ample system on \(R\) survives by absence of extraction and still embeds the unchanged generic stratum charts of Vanishing \hyperref[BG-chap-vanishing-dlt-modifications-with-a-one-sided-nef-interval]{§I.6.7.3}.
\end{proof}

\subsection{The endpoint over the full support image}\label{BG-chap-vanishing-alt-the-endpoint-over-the-full-support-image}

\begin{lemma}[The preceding degree at the first non-big wall]\label{res:i6-endpoint}
In \hyperref[res:i6-ordered-walls]{Lemma~\ref*{res:i6-ordered-walls}} use the model \(W\) immediately \textbf{before} the first non-big wall \(x_*\), with \(h:W\to T\) the contraction of \(A=H-x_*F\). After rationalizing \(A\), put \(P=K_W+\Sigma+A\). The preceding integral degree is \(J=\lfloor P\rfloor\) as in \hyperref[formula:J4]{(J4)}, including the extra \(S_*\) at a jump. There is a relative klt log Fano witness dominating \(G=\{P\}\) and \(R^{>0}h_*\mathcal O_W(J)=0\). A nonzero ordinary image requires \(G\) vertical and \(J\) principal on the actual generic fibre.
\end{lemma}
\begin{proof}
We have \(\dim T<\dim W\). The class \(F\) is nef and big over \(T\), since \(A+\epsilon F\) is nef and big for small \(\epsilon>0\). Rationalize \(A\) in its descending presentation as in \hyperref[BG-chap-vanishing-alt-ordered-interior-walls]{§I.6.14} without requiring \(x_*\) rational. Keep the contraction, all ceilings, the coefficients outside \(F\), the strict inequalities on moving primes away from a jump and any integral jump at \(S\). Denote the result again by \(A\).

Put \(S_*=S\) if \(S\) survives and jumps at \(x_*\), and \(S_*=0\) otherwise. For \(D_A=\lceil A\rceil-A\) the integral degree needed on the preceding interval is
\[\begin{aligned}
 J&=K_W+\lceil A\rceil+S_*=\lfloor P\rfloor,\qquad P=K_W+\Sigma+A,\\
 G&=\{P\}=\Sigma-D_A-S_* .
\end{aligned}\tag{J4}\label{formula:J4}\]
Every nonjumping floor has correction strictly between zero and one. The same strict inequalities with upper bound \(\Sigma(R_j)\) hold on all surviving \(R_j\) by \hyperref[BG-chap-vanishing-alt-ordered-interior-walls]{§I.6.14}. At a jumping floor the subtraction is one. Thus \(0\le G\le\Sigma-\epsilon F\) for sufficiently small \(\epsilon>0\). The extra \(S_*\) in \(J\) is essential at an endpoint jump.

The lowered klt pair has nef and big negative adjoint over \(T\). Relative Kodaira perturbation and rational approximation give a rational log Fano witness still dominating \(G\). Thus \(R^{>0}h_*\mathcal O_W(J)=0\) by \hyperref[formula:V6]{(V6)} if \(\dim T>0\), or \hyperref[res:i3-signs]{Corollary~\ref*{res:i3-signs}} at \(m<d\) over a point. The ordinary image is torsion free. If nonzero, a nonzero section on the actual generic fibre, where \(J\sim_{\mathbb Q}-G\), forces \(G\) vertical and \(J\) principal there, since effective torsion divisors vanish.
\end{proof}

\begin{lemma}[Descent of the rounded endpoint degree]\label{res:i6-pullback}
In \hyperref[res:i6-endpoint]{Lemma~\ref*{res:i6-endpoint}}, if \(h_*\mathcal O_W(J)\ne0\), an integral principal change gives \(P=h^*P_T\) for an ample rational Cartier degree \(P_T\). For any contraction with this pullback and a relative klt log Fano witness dominating \(\{P\}\), the derived identity \hyperref[formula:J5]{(J5)} holds under the vanishing inputs of \hyperref[BG-chap-vanishing-alt-scope]{§I.6.12}.
\end{lemma}
\begin{proof}
Subtract an integral principal divisor so that both \(J\) and \(P\) are vertical. Then \[
 P=h^*P_T,\qquad P_T\text{ ample rational Cartier on }T.
\] The function in a cleared pullback relation has no horizontal divisor, hence lies in \(k(T)\) by normality, properness and contraction. Absorb it downstairs. For any such pullback with the stated witness, apply \hyperref[formula:V6]{(V6)} if \(\dim T>0\), or \hyperref[res:i3-signs]{Corollary~\ref*{res:i3-signs}} at \(m<d\) over a point. Ordinary prime tests give
\[Rh_*\mathcal O_W(\lfloor P\rfloor)=\mathcal O_T(\lfloor P_T\rfloor).\tag{J5}\label{formula:J5}\]
Generic sections are base functions, every base prime has a dominating prime by the DVR test, and conversely an effective rational Cartier \(\operatorname{div}f+P_T\) pulls back effectively. This finishes the point case.
\end{proof}

\subsection{Relative descent of the prescribed fraction}\label{BG-chap-vanishing-alt-relative-descent-of-the-prescribed-fraction}

\begin{lemma}[Transport and descent of the prescribed fraction]\label{res:i6-fraction}
Let \(h:W\to T\) be as in \hyperref[formula:J5]{(J5)} with \(\dim W>\dim T>0\), \(W\) rationally factorial, \(n(K_W+\Sigma)\sim0\) lc effective and \(G=\{h^*P_T\}\le\Sigma\). Write \(\Theta\ge G\) for the relative klt log Fano witness. Under a birational contraction over \(T\) to a rationally factorial model \(W'\), the relative log Fano witness can be replaced by one still dominating the transformed fraction \(G\). If \(g:W'\to Z\) is a contraction over \(T\), \(M=K_Z+U\) rational Cartier, \(0\le U<1\) and \(\{g^*M\}\) is this transformed fraction, then \((Z,U)\) is klt. These are the two facts used in \hyperref[BG-chap-dfield-endpoint-ne4.-a-small-model-for-the-rounded-base]{NE4}.
\end{lemma}
\begin{proof}

\textbf{Changing models.} Equivalently use a klt \(\Pi\ge G\) with adjoint rationally trivial over \(T\) and \(\Pi-G\) relatively big. Add to \(\Theta\) a diluted member of its ample negative adjoint after base twist. Conversely replace a small fraction of \(\Pi-G\) by the effective part of a Kodaira decomposition. Under every birational contraction over \(T\) to a rationally factorial model both adjoint relations stay crepant, \(\Pi-G\) stays big by inclusion of sections, and \(\Pi,\Sigma\) still dominate \(G\), computed on surviving primes by the same pullback of \(P_T\).

\textbf{Canonical marking on a new base.} Suppose the resulting total space admits a contraction \(g:W'\to Z\) over \(T\) and \(M=K_Z+U\) is rational Cartier with \(0\le U<1\) and \(\{g^*M\}\) equal to the transformed \(G\). The relative witness over \(T\) also works over \(Z\). Thus \hyperref[formula:V6]{(V6)} and the prime tests of \hyperref[formula:J5]{(J5)} give \(Rg_*\mathcal O_{W'}(\lfloor g^*M\rfloor)=\omega_Z\). The fraction upstairs is klt by domination. The splitting and lowest-degree duality of \hyperref[BG-chap-vanishing-a-derived-splitting-at-the-canonical-marking]{§I.5.10.4} apply verbatim and give klt of \((Z,U)\).
\end{proof}

\subsection{The binary form and its zero orders}\label{BG-chap-vanishing-alt-adding-a-line-while-decreasing-the-induction-parameter}

\begin{lemma}[Zero orders and rounding on the product with a line]\label{res:i6-product-orders}
Use \hyperref[formula:B8]{(B8)} with \(L_0=0\) on a normal projective \(Z\) of dimension \(t>0\), \(p>t\), with effective discriminant trace \(D\). Product orders on \(W_+=Z\times\mathbb P^1\) are prime orders on birational base models extended by the minimum rule on polynomial coefficients.

Take the binary divisor and four distinct constant sections \(H_j\) of \S\ref{rev:binary} on \(Z_1\times\mathbb P^1\), with \(Z_1\) smooth carrying the descended moduli part and SNC discriminant \(D_1\). For a bounded multiple \(q\ge2t\) of the generated index, \hyperref[formula:B9]{(B9)} gives, with binary pushforward \(J_b\) and projection \(\pi\),
\[\begin{gathered}
 \Sigma_+=\pi^*D+J_b/q+\lambda\sum_{j=1}^4 H_j,\qquad
 \lambda=(2-t/q)/4,\qquad
             4q(K_{W_+}+\Sigma_+)\sim0 .
 \end{gathered}\tag{J7}\label{formula:J7}\] Only the construction and discrepancy estimate of \hyperref[formula:B9]{(B9)} enter here.

Every zero order of \(\Sigma_+\) is a product order over a base order of discriminant coefficient one. For rational Cartier \(P_Z\) with \(\{P_Z\}\le D\) and rational \(0<b<\lambda\), the degree \(P_+=\pi^*P_Z+bH_1\) has fraction dominated by \(\Sigma_+\) and its floor has the cohomology of \(\lfloor P_Z\rfloor\).
\end{lemma}
\begin{proof}
Let \(A_v\) be the discrepancy for the reduced SNC support of \(D_1\) pulled to the product with the line. The differential inequality of Complements \S\ref{rev:binary} gives \[
       A_{\Sigma_+}(v)\ge A_{\pi_1^*D_1}(v)-(t/q+\lambda)A_v
                         \ge (1-t/q-\lambda)A_v .
\] Since \(t/q+\lambda\le7/8\), a zero order has \(A_v=0\) and zero discrepancy for the pulled discriminant. The stratum blowups displaying it by Vanishing \hyperref[BG-chap-vanishing-a-natural-inclusion-through-the-negative-rank-one-program]{§I.6.2} are products with the line. Thus it is the product of a base order of discriminant coefficient one, even for an inseparable generated system.

For any rational Cartier \(P_Z\) with \(U=\{P_Z\}\le D\) and rational \(0<b<\lambda\), put \(P_+=\pi^*P_Z+bH_1\). Then
\[
   \{P_+\}=\pi^*U+bH_1\le\Sigma_+,\qquad
   \lfloor P_+\rfloor=\pi^*\lfloor P_Z\rfloor .
\]
Cohomology of the floor is unchanged in all degrees by flat pullback, the prime test on the product and the cohomology of the structure sheaf of the line.
\end{proof}

\subsection{Equality of thresholds at a horizontal order}\label{BG-chap-vanishing-alt-equality-of-thresholds-at-a-horizontal-order}

\begin{claim}[Equality of attained thresholds after residue]\label{res:i6-horizontal-threshold}
Assume the bounded generic hypothesis of \hyperref[BG-chap-complements-a-generated-moduli-divisor-from-bounded-arithmetic-generic-pairs]{§I.5.8}. Let \(Y\to Q\) be a contraction with rational principal lc marking \(n(K_Y+\Sigma)\sim0\). Use the bounded geometrically lc generic presentations of the same marked field, regularity of \(k(Y)/k(Q)\) and \hyperref[formula:B10]{(B10)}--\hyperref[formula:B11]{(B11)} there, taking the cutoff larger than the indicated finite extension degrees. Let \(S\) be a horizontal zero place. Give \(k(S)\) the signed principal marking \(\Theta\) by the residue of the same log pluriform. For any divisorial order \(v\) of \(k(Q)\), the infima over the two marked fields are equal and attained, \[\inf_{w|_{k(Q)}=a v}\frac{A_{Y,\Sigma}(w)}a
     =
 \inf_{u|_{k(Q)}=b v}\frac{A_{S,\Theta}(u)}b ,\qquad a,b>0 .\tag{J9}\label{formula:J9}\] Here orders upstairs are divisorial and normalized. The right side is computed in the residue field even when the displayed horizontal prime on the original variety was nonnormal. No specified model of \(Q\) need carry \(v\).
\end{claim}
\begin{proof}

The charts of \hyperref[formula:B10]{(B10)}--\hyperref[formula:B11]{(B11)} exist with a uniform degree bound. Otherwise take \(p_i>i\) with no such chart after splitting of degree at most \(i\). The subsequence construction of \hyperref[BG-chap-complements-a-finite-collection-of-compact-families]{§I.5.8.1} yields a single bound there, and properness of the retained base gives the test at every order. For the later refinement \hyperref[formula:J16]{(J16)} enlarge this bound to allow the normal closure of a bounded separable constants extension. No assertion on constants is needed here. Take the Galois extension \(K'/K\) of Complements \hyperref[BG-chap-complements-the-specialization-test-at-arbitrary-orders]{§I.5.8.2}, \(K=k(Q)\), and any \(v'\) above \(v\). The DVR of \(S\) contains \(K\), so scalar extension is finite étale. Its extended orders have index one and residue fields the factors of \(k(S)\otimes_K K'\). In logarithmic frames residue commutes with this pullback. The generic crepant comparison identifies each such horizontal order with a zero order on the stable family.

Over the DVR of \(v'\) take \hyperref[formula:B11]{(B11)} with effective horizontal \(\Gamma_R\) and reduced special fibre \(V_Q\). The pair with \(V_Q\) of coefficient one is lc. Resolve this marking, displaying a prescribed extension \(S'\) of the horizontal order and principalizing the fibre. By properness \(S'\) meets the special fibre. Some component of the pullback of \(V_Q\) meeting \(S'\) has crepant coefficient one.

Add \(\delta V_Q\) for rational \(\delta>0\) with \(m\delta<1-b\) at each resolved vertical prime of coefficient \(b<1\) and fibre multiplicity \(m\). Only coefficients initially one can exceed one. The strict transforms of the special components do so and their images cover the fibre. At the image of \(S'\), still of coefficient one, \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=50}{LB, Lemma 6.3} with unit ideal forces a component of coefficient \(>1\) meeting \(S'\). For the closed-point test spread the resolution and coefficient tests around the generic point of the base divisor. Remove by properness the images of intersections failing to dominate it and use a closed point on the remaining image of the special locus of \(S'\). The meeting then persists after localization.

By SNC adjunction on \(S'\) the signed residue marking is sub-lc and this component cuts it with coefficient one. Thus both thresholds in the stable frame equal one and are attained. In a common tensor power the original absolute tensor differs from the stable relative generator times a unit base frame by a scalar in \(K'^*\), by generic crepancy and the contraction condition. The residue changes by the same scalar up to sign. Its \(v'\)-order divided by the exponent shifts both normalized infima equally, for every factor and every \(v'\).

If \(v'|_K=e v,\ u'|_{k(S)}=h u,\ u'|_{K'}=b'v'\), then \(hb=e b'\). The extension of \(k(S)\) is separable of degree at most \([K':K]<p\), hence tame with separable residues. By Complements \hyperref[BG-chap-complements-matching-the-marked-divisor-and-descent]{§I.5.8.3} the pulled discrepancy is \(hA(u)\), so normalized ratios scale by \(e\), likewise in the total field. For fixed \(v'\) every ambient order over \(v\) prolongs over \(v'\) by regularity and Galois transitivity. Thus the common minimum upstairs is \(e\) times the ambient infimum downstairs for every \(v'\) and every residue factor. Each residue order prolongs to some factor over some \(v'\), and attaining orders restrict to divisorial orders by residue dimension. This proves \hyperref[formula:J9]{(J9)} without assuming separability of the algebraic constants in \(k(S)\).
\end{proof}

\subsection{Heights with selected vertical tests}\label{BG-chap-vanishing-alt-height-and-polarization}

\begin{proposition}[A bounded presentation from selected vertical tests]\label{res:i6-selected-height}
Use the polarized geometric generic hypotheses and trace tests of §§\hyperref[BG-chap-vanishing-heights-of-a-polarized-generic-fibre-along-curves]{I.6.9}--\hyperref[BG-chap-vanishing-from-the-curves-to-the-original-field]{I.6.10}, allowing a different birational model for vertical tests. Here \(k\) is algebraically closed. For finitely generated constant fields over \(k\), see \hyperref[res:i7-intermediate]{Proposition~\ref*{res:i7-intermediate}}.
Let \(K=k(B)\) for a bounded normal projective \(B\) of positive dimension \(b\) with bounded very ample \(H\). Let \(L/K\) be regular of positive transcendence degree with absolute principal tensor \(\xi\) of fixed exponent \(n\), and denote its log discrepancies by \(A_\xi\). Suppose \(P/K\) with field \(L\) is a bounded polarized normal geometrically integral projective presentation over \(K\) with effective geometrically klt \(n\)-principal trace. As in Vanishing \hyperref[BG-chap-vanishing-heights-of-a-polarized-generic-fibre-along-curves]{§I.6.9}, divide \(\xi\) by a base frame in power \(n\). Suppose that over each prime \(v\) of \(B\) there is at least one divisorial order \(w\) of \(L\) with \(w|_K=m_w v\), \(m_w>0\), and \(A_\xi(w)\le1\). We obtain a bounded smooth projective signed SNC presentation
\[
           R\longrightarrow B,\qquad R_K\longrightarrow P
                    \text{ birational},                                     \tag{J12}\label{formula:J12}
\]
retaining the polarization of \(P\) up to a bounded multiple.
\end{proposition}
\begin{proof}

\textbf{Choice of lattices.} Take a normal projective \(f:S_1\to B\) with generic fibre \(P\) by closure and normalization. Away from finitely many base divisors all vertical primes on this model over base primes have effective trace by finite support of the divisor of the tensor. For each remaining base divisor display a promised order on a common normal projective model over \(B\) without changing the generic fibre. Over its generic DVR, lift a transcendence basis of the residue field of the order over the residue of its centre to fractions of regular elements of equal order on an affine neighbourhood. Blow up the ideals of their numerators and denominators, adjoining to each a power of the base parameter of strictly higher order. On the normalized graph the centre has the required residue transcendence degree and is a divisor. Extend the ideals from the affine chart by scheme closure inside the corresponding thickening of the special fibre, spreading first over a base open where the divisor is principal. Close over \(B\) and take a finite common refinement, still denoted \(S_1\).

Keep all horizontal inequalities and all inequalities over base primes with effective trace. At least one is kept above every prime, and only finitely many are discarded there. Slice by a general complete intersection curve as in Vanishing \hyperref[BG-chap-vanishing-slicing-the-actual-marking]{§I.6.9.2}, avoiding the singular locus of \(B\), the images of primes over codimension at least two and the intersections of the finitely many exceptional base divisors. Each selected prime over an exceptional divisor has a component over every point of the slice on that divisor by properness and the dimension calculation over a dense open. On the normalized slice it is the adjusted boundary \(\Delta=(b-1)f^*H_C-\operatorname{div}(\xi_C)/n\) of \hyperref[formula:V24]{(V24)} that is effective at the retained tests, by the same conductor calculation. We impose no sign at discarded tests.

On this normalized sliced model keep the corresponding inequalities for the section lattices \(V_j\) of vanishing \hyperref[BG-chap-vanishing-bounding-the-coordinates-over-each-curve]{§I.6.9.3}, dropping the others. They give vector bundles on \(C\). Indeed they contain the ordinary direct images and agree away from finitely many points. At a missing test, use a common regular model over the curve, with a Cartier divisor extending the generic polarization by rational Cartier pullback on the resolved generic fibre, and with prescribed coefficients at the strict transforms of the retained vertical primes. The horizontal orders are effective there by the Cartier test on the normal generic fibre. \href{https://jihaoliu.org/drafts/base-point-freeness-and-contractions-klt-positive-characteristic-2026-12-12-v2.pdf\#page=26}{LB, Lemma 4.10(3)} applied over the corresponding DVR bounds the orders divided by multiplicities at all other components below by \(-c_xj\), since one retained test has nonnegative order. Here the constant may depend on the curve, the marked model and the point. The resolved map has geometrically connected fibres by the generic constant field and normality of the curve. Hence the allowed lattice lies inside the ordinary direct image from that resolution with a finite twist for this \(j\). It is finite free over the DVR and the asserted vector bundles follow.

The retained inequalities are multiplicative. The prime tests of \hyperref[formula:V25]{(V25)}, including the extra divisor \(D\), and \hyperref[formula:V26]{(V26)} use effectivity only at the prime tested. Generic surjectivity persists. Thus Vanishing \hyperref[BG-chap-vanishing-bounding-the-coordinates-over-each-curve]{§I.6.9.3} bounds \(a_j,b_j\), frame heights and tensor scalar independently of the \(c_x\). Apply Vanishing §§\hyperref[BG-chap-vanishing-finite-covers-of-the-bounded-base]{I.6.8.2} and \hyperref[BG-chap-vanishing-from-the-curves-to-the-original-field]{I.6.10}.

\textbf{Retaining the chosen polarization.} Apply the invariant anticanonical sections of Vanishing \hyperref[BG-chap-vanishing-descending-the-marked-field]{§I.6.10.4} with actual generic fibre \(P\). They give a bounded Veronese in the descended frame. Include this projective map and the map to \(B\) in the image closure before resolving. Its generic projection is birational onto the embedded \(P\), as checked over the splitting field. The resolution retains this morphism and \hyperref[formula:V26]{(V26)} retains the scalar, giving \hyperref[formula:J12]{(J12)}.
\end{proof}

\subsection{Displaying prescribed zero orders}\label{BG-chap-vanishing-alt-displaying-zero-orders}

\begin{lemma}[Successive extraction of prescribed zero orders]\label{res:i6-zero-orders}
For effective lc \((X,\Sigma)\) of klt type with \(n(K_X+\Sigma)\sim0\), \hyperref[BG-chap-vanishing-alt-preparing-the-marked-model]{§I.6.13} displays any finite list of zero orders on a rationally factorial dlt modification by starting on a common resolution. We can also add them successively.
\end{lemma}
\begin{proof}

On a rationally factorial dlt model a zero order is monomial in the floor coordinates at a generic stratum. Blow up successive intersections until it appears, using the decreasing sum of the positive monomial weights as in Vanishing \hyperref[BG-chap-vanishing-a-natural-inclusion-through-the-negative-rank-one-program]{§I.6.2}. Globally each step extracts just the order of the ordinary blowup at the generic point of the chosen stratum, by lowering the floor slightly to make its discrepancy lie in \((0,1]\). The negative exceptional prime is relatively ample by relative rank one and negativity. The relative section ring is defined by its order inequalities, which on the smooth chart are the powers of the centre ideal. Thus the extraction agrees near every generic lc stratum with this smooth blowup or is trivial there. Every new zero centre lies above an old lc centre, so the pair stays dlt and crepant. The residue marking is computed in the same field by logarithmic residue.
\end{proof}

\subsection{A change of base with a prescribed local model}\label{BG-chap-vanishing-alt-a-change-of-base-with-a-prescribed-local-model}

\begin{lemma}[Dominating a prescribed model after changing the base]\label{res:i6-graph}
Let \(f:Y\to Q\) be a contraction of projective varieties, with \(Y\) of klt type and \((Y,\Sigma)\) effective lc and principal. Let \(Q'\) be another normal projective model of the base field. Suppose every prime of \(Q'\) exceptional over \(Q\) has a zero prolongation. There is a projective contraction \[f':Y'\longrightarrow Q'\tag{J13}\label{formula:J13}\] with the same marked extension of fields, \(Y'\) of klt type, with effective trace, and extracting over \(Y\) only zero orders. None of the old primes is required to survive. We can impose the following further condition. Let \(P\) be a normal projective model of the extension over the generic point of \(Q'\), or over the DVR of a prime there, integral and dominant over that local base. Suppose every prime of \(P\) is either a prime of \(Y\) or a zero order. Then \(Y'\) over this local base can be made to \textbf{dominate} \(P\) by a morphism. The output may be further modified by any projective birational morphism extracting only zero orders and preserving klt type, for example a dlt modification. The generic case without a prescribed model uses the old generic fibre.\prooflater{i6-graph}
\end{lemma}

\begin{lemma}[A coefficient estimate for fixed divisors on a graph]\label{res:i6-fixed-divisor}
For a contraction \(f:Y\to Q\) of projective varieties and a normal projective model \(Q'\) of \(k(Q)\), let \(p:R\to Y\), \(q:R\to Q'\) resolve the rational map, with \(R\) smooth projective. Suppose \(D\ge0\) is \(p\)-exceptional and over every prime of \(Q'\) some prime of \(R\) outside \(D\) dominates it. Fix finitely many rational Cartier divisors \(L_j\) on \(R\). If \[
    M\ge0,\qquad M\equiv_{Q'}D+\textstyle\sum_j c_j L_j,\qquad
                             |c_j|\le\delta ,
\] then \(M\ge D-O(\delta)\) coefficientwise on the support of \(D\). Constants may depend on all the models, divisors and morphisms. The assertion over an open of the base is the same at points with image in that open, for effective divisors over this open. For a birational morphism \(q:R\to P\) with normal target the assertion applies to any effective \(q\)-exceptional \(D\) by taking \(p=q\). Localized tests below can be spread to opens or computed over generic fibres.
\end{lemma}
\begin{proof}

Both \(p,q\) are contractions by normality and the generic constants. Estimate horizontal components first on the common base open of \(Q,Q'\), shrinking away from the vertical components. Use \(u=p\) there. The components tested are exceptional over \(Y\), and every curve contracted by \(p\) there is contracted by \(q\). For the remaining components use \(u=q\), decreasing the horizontal coefficients of \(D\) by the established \(O(\delta)\) errors so \(M-D\) is nonnegative there. This changes fixed curve degrees by \(O(\delta)\). In both calculations the components to estimate are vertical for \(u\) and above each base prime some component is outside them.

Choose an effective Cartier divisor on the target containing the images of all the remaining components, and denote its pullback by \(J=\sum_i j_i V_i\) with \(j_i>0\). Set \[
              \lambda=\max\bigl(0,\max_i (D_i-M_i)/j_i\bigr),\qquad
                        N=M-D+\lambda J=\sum_i n_i V_i+N_0 ,
\] taking coefficients in the indicated primes. This is effective with residual divisor \(N_0\) sharing no component with \(J\). If \(\lambda>0\), some component of \(D\) has \(n_i=0\). Starting there we propagate \(n_i=O(\delta)\) along a finite path to a component outside \(D\).

From a component with image \(I\) take the fibre over a general point of \(I\). The components of \(J\) with image containing \(I\) cover this fibre and give a connected incidence graph by connectedness. A prime of the chosen Cartier divisor containing \(I\) has a dominating component outside \(D\), meeting every fibre over \(I\) by properness. Follow the graph until leaving \(D\) or reaching a strictly larger image, then restart if necessary. This terminates. The edges meet over a dense open of \(I\) since the finitely many proper images missing its generic point can be avoided.

At an edge from \(V_i\) to \(V_h\), the starting component has image \(I\), is in \(D\) and has positive relative dimension there. Indeed for a birational contraction a component over a prime would be unique, contrary to the outside component condition. On \(V_i\) cut curves by general hyperplanes in its general fibre over \(I\), retaining the whole curve cycle if reducible. This moving test \(C\) avoids containment in any component of \(N_0\) or the other \(V_j\), and \(V_h\cdot C>0\). Indeed the intersection with \(V_h\) is a nonempty effective Cartier divisor on \(V_i\) dominating \(I\), so it has positive degree against the indicated ample powers in the general fibre. The degrees of the fixed divisors in these tests depend only on the fixed data by generic flatness, also for fibres with multiplicities. Hence \[
                 n_h(V_h\cdot C)\ \le\ N\cdot C-n_i(V_i\cdot C)
                                                   = O(\delta)
\] when \(n_i=O(\delta)\). At the last component \(\lambda j_i\le n_i\), proving the estimate. The tests use only general fibres over the relevant images, so apply unchanged on base opens.
\end{proof}

\begin{proof}[Proof of {\hyperref[res:i6-graph]{Lemma~\ref*{res:i6-graph}}}]\phantomsection\label{prf:i6-graph}
\textbf{The global model.} Take a smooth marked graph \(R\) displaying a selected zero prolongation above every new base prime, and carrying the local model \(P\) by a morphism after localization. To do this choose an embedding of \(P\) into projective space over the local base and resolve also the resulting rational map to projective space. Retain the pullback \(H\) of a hyperplane, so \(H\) is generated on all of \(R\) and becomes the pullback of a relatively very ample divisor \(H_P\) on \(P\). Take SNC support for the strict and exceptional divisors for the two original markings below, and write \[
 K_R+\Gamma=p^*(K_Y+\Sigma)+D,\qquad
 \Gamma=\Sigma^{\rm str}+\textstyle\sum_{p\text{-exceptional }V} V .
\] Then \(D\) is effective exceptional with coefficients the original log discrepancies. Above each old base prime keep any strict component dominating it. Together with the new selected prolongations these give the hypotheses of \hyperref[res:i6-fixed-divisor]{Lemma~\ref*{res:i6-fixed-divisor}}.

Let \(\Xi\) be an effective klt witness on \(Y\), with signed crepant pullback \(\Xi_R\). Choose a sufficiently positive ample rational Cartier class \(A\) so \[
                      L=p^*(K_Y+\Xi)-D+A
\] is ample. For small positive rational \(\tau,\delta\) the divisor \[D+\delta L+\tau H\tag{J14}\label{formula:J14}\] is the rational class of a big klt adjoint. Indeed take \((1-\delta)\Gamma+\delta\Xi_R\) and use \hyperref[formula:D4]{(D4)} to add one diluted member of the ample class \(\delta A+\tau H\), preserving klt on the fixed resolution. Its adjoint is \hyperref[formula:J14]{(J14)} up to the principal adjustment from \(K_Y+\Sigma\). Use its ample model over \(Q'\). By the fixed divisor estimate with \(\tau,\delta\) sufficiently small every component of \(D\) is contracted. A surviving prime would have an effective representative avoiding it, by taking a free multiple of the ample model degree and using the graph comparison with its effective exceptional error. The map to the ample model is a birational contraction and the ample model is of klt type by the same klt comparison. Only old primes and zero orders remain, so the original marked trace is effective and principal, hence lc. The generic constants give the contraction assertion.

\textbf{Retention of the local model.} Over the local base write \(a:R_{\rm loc}\to P\) for the morphism. The divisor \(D\) there is \(a\)-exceptional by the prime hypothesis on \(P\). Consider the relative section rings of \(L+cD\) over \(P\). In divisible degrees they are all the same for sufficiently large rational \(c\). Indeed apply the fixed divisor estimate over \(P\) to \(D+c^{-1}L\). For an effective representative of \(j(L+cD)\) the coefficient along each component of \(D\) is at least \(jcD_i-Cj\), with \(C\) fixed on a finite cover by opens. Hence each rational section satisfies already the inequalities of \(j(L+c_0D)\) as soon as \(c\ge c_0\) and \(c_0D_i>C\) on this finite support. The converse is immediate. We use common multiples throughout. Existence of the relative ample model for one sufficiently large \(c_0\) follows from the klt construction for \(D+c_0^{-1}L\) over \(P\). The localized statement follows by spreading the morphism, the klt data and the fixed tests over a neighbourhood of the chosen base point, or by localizing the relative finitely generated algebra on that neighbourhood.

Let \(V\to P\) be this fixed ample model with degree \(L_V\). Equality of the algebras in common divisible grades gives the same relative Proj and descended degree for all \(c\ge c_0\). For \(c=1/\delta\) twist that algebra by \((\tau/\delta)H_P\). When \(\tau/\delta\) is sufficiently large, the twisted \(L_V\) is ample over the local base. Thus taking sections over that base recovers \(V\), which is the localization of the global ample model of \hyperref[formula:J14]{(J14)} since the algebra commutes with localization. Choose \(\tau>0\) small first, then \(\delta>0\) sufficiently small. This proves \hyperref[formula:J13]{(J13)}.
\end{proof}

\subsection{Horizontal orders and prescribed branches}\label{BG-chap-vanishing-alt-prescribed-branches}
For the bounded presentations of primes used in TT2, \hyperref[res:i6-residue-constants]{Lemma~\ref*{res:i6-residue-constants}} supplies the field hypothesis for the branch calculation in \hyperref[res:i6-prescribed-branch]{Proposition~\ref*{res:i6-prescribed-branch}}. For the separate question of horizontality after taking residue, see \hyperref[res:i6-transverse]{Lemma~\ref*{res:i6-transverse}}.

\begin{lemma}[Constants of a prime on a bounded presentation]\label{res:i6-residue-constants}
Under \hyperref[BG-chap-vanishing-alt-equality-of-thresholds-at-a-horizontal-order]{§I.6.19} put \(K=k(Q)\) and let \(K_0\) be its algebraic closure in \(k(S)\). For the constants test take the bounded actual presentation of a selected prime used in \hyperref[BG-chap-dfield-tower-comparison-tt2.-restriction-with-an-algebraically-trivial-twist]{TT2} and its normalization. Then \(K_0/K\) is finite separable of bounded degree and \(k(S)/K_0\) is regular. A bounded power of the pulled polarization embeds the normalization over \(K_0\).
\end{lemma}
\begin{proof}
On characteristic-zero generic diagrams split it into geometrically integral normal components after finite separable change. Spread the finite normalizations, birational opens and disjoint geometrically normal components over a finite étale cover. Repeating on closed remainders as in Complements \hyperref[BG-chap-complements-a-finite-collection-of-compact-families]{§I.5.8.1} gives bounded splitting degree outside finitely many characteristics. Normalization commutes with the étale change. The finite algebra of global functions, equal to \(K_0\) by normality and properness, thus splits as a product of copies of the splitting field by flat base change. Thus \(K_0/K\) is finite separable of bounded degree and \(k(S)/K_0\) regular. A bounded power of the pulled polarization embeds over \(K_0\) by the split test and base change of complete sections.
\end{proof}

\begin{proposition}[The attained threshold on a prescribed branch]\label{res:i6-prescribed-branch}
In \hyperref[res:i6-horizontal-threshold]{Claim~\ref*{res:i6-horizontal-threshold}} let \(K=k(Q)\) and let \(K_0\) be its algebraic closure in \(k(S)\). Whenever \(K_0/K\) is finite separable of bounded degree and \(k(S)/K_0\) is regular, for every normalized divisorial \(v_0\) of \(K_0\) restricting to \(e_0v\) on \(K\) we have
\[
  \min_{u|_{K_0}=b_0v_0}\frac{A_{S,\Theta}(u)}{b_0}
   =e_0\min_{w|_K=a v}\frac{A_{Y,\Sigma}(w)}a,\qquad b_0,a>0 .\tag{J16}\label{formula:J16}
\]
\end{proposition}
\begin{proof}
The lower bound follows from \hyperref[formula:J9]{(J9)} by restriction to \(K\). Enlarge the bounded Galois extension \(K'/K\) there to split \(K_0/K\), taking the prime cutoff above the resulting degree. Repeat the specialization test \hyperref[formula:B11]{(B11)} from the compact family for these new DVRs. In \(k(S)\otimes_K K'\) choose the factor for the specified embedding of \(K_0\), and extend \(v_0\) to \(K'\). The argument of \hyperref[BG-chap-vanishing-alt-equality-of-thresholds-at-a-horizontal-order]{§I.6.19} gives an attaining order on this factor above that extension. Its restriction lies on the prescribed branch. If \(v'|_{K_0}=e'v_0\), the upstairs ratio is \(e'e_0\) times the ambient minimum by \hyperref[BG-chap-vanishing-alt-equality-of-thresholds-at-a-horizontal-order]{§I.6.19}. On the chosen factor \(hb_0=e'b'\), so descent divides this ratio by \(e'\). For a point base the order tests are empty. This calculation uses the marked field and the bounded generic comparison of \hyperref[BG-chap-vanishing-alt-equality-of-thresholds-at-a-horizontal-order]{§I.6.19}, independently of the model displaying \(S\).
\end{proof}

\begin{lemma}[Transverse orders and horizontality of residue zeros]\label{res:i6-transverse}
Let \(S\) be a horizontal zero place as in \hyperref[res:i6-horizontal-threshold]{Claim~\ref*{res:i6-horizontal-threshold}}, and \(u\) a zero order of its residue marking. On any finite list of functions of order zero at \(S\), an ambient zero order can realize the orders of their restrictions at \(u\). If all ambient zeros are horizontal, all residue zeros are horizontal.
\end{lemma}
\begin{proof}
Take a smooth model displaying \(S\) and \(u\) at a generic codimension-two point with SNC marking. To arrange this, lift rational functions on \(S\) giving a residue transcendence basis at \(u\) to units at \(S\) and resolve their graph along with the marking. Their residues give a divisorial centre on the strict transform. In parameters cutting \(S\) and the transverse prime there, the monomial orders of weights \((N,1)\) are zero orders by adjunction. For any finite list of rational functions of order zero at \(S\), these orders read the orders of the restrictions at \(u\) for all sufficiently large \(N\). Write each as a quotient of local elements not divisible by the equation of \(S\). For each element the least exponent of the transverse parameter modulo that equation computes its weighted order as soon as \(N\) exceeds this exponent. In particular, if every ambient zero order is horizontal, so is every residue zero order, by applying this to elements of \(K^*\).
\end{proof}
\par\bigskip

\clearpage
\section{Marked models over the generic field}\label{rev:I7}\markright{I.7\enspace Marked models over the generic field}
To iterate the reduction one must control a diagram over the actual
function field. We bound the models, preserve the specified lc place
and normalize the polarization. The last issue involves the connected part
of the Picard scheme, even when the numerical class is already bounded. We use the preliminary results on families starting in \hyperref[BG-chap-fibre-g1.-statement]{§I.4.14}.

\topic{1--6}{Spreading and recovery by finitely many supports}
\subsection{Z4. Recovery from a displayed divisor}\label{BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor}\label{BG-chap-vertical}
\begin{lemma}[Recovery of an ample model by prime tests]\label{res:i7-displayed}
Consider bounded diagrams of smooth projective integral varieties \(R\) over algebraically closed fields, presented over schemes of finite type over the integers. Use a signed SNC marking with fixed index and finitely many rational coefficients, given by \[
        \Psi=\Psi^+-N,\quad n(K_R+\Psi)\sim0,\quad
          \Psi^+\text{ klt},\quad \Psi^+,N\ge0
\] with no common prime component of \(\Psi^+\) and \(N\). Allow additional bounded effective prime supports with no SNC assumption. Let \(P\) be a big semiample rational Cartier class on some normal model \(T\) of the marked field, with the induced trace of \(\Psi\) effective and klt there. Assume that every prime of \(T\) is displayed on \(R\), meaning that its normalized order occurs as a prime. Write \(P_R\) for the trace of the rational Cartier pullback, using a fixed frame. If a rational divisor \(U\) on \(R\) satisfies \[U\ge P_R,\qquad U=P_R\ \text{at all primes of }T,\tag{Z3}\label{formula:Z3}\] then for every rational \(\lambda>0\) \[
                   N+\lambda U
\] has the same ample model as \(P\), with the field identification.
\end{lemma}
\begin{proof}
The divisor \(N\) is zero at all primes of \(T\) and effective. In divisible degrees, pull back an effective section divisor of \(P\) and use the inequalities, or test all primes of \(T\) for the converse. Precisely, the systems in degrees \(m\) and \(m\lambda\), respectively, agree inside the function field, compatibly with multiplication. The big semiample contraction is birational, so the effective marking pushes forward with the same principal tensor. The comparison of systems is unchanged by a rational principal adjustment with its associated multiplication of sections.
\end{proof}

\begin{lemma}[Specialization of the vertex comparisons]\label{res:i7-vertex}
Work on the bounded diagrams above, independently of the marking, allowing also lc cells. At the geometric generic point of each horizontal component of the closure of the selected diagrams, including those arising on closed remainders, suppose a rational affine family on a smooth source has finitely many rational cells, each with a common weak mark and semiample vertex transforms. After finite stratification and finite covers, away from finitely many residue characteristics, the vertex comparisons and product Stein targets persist on the surviving fibres. The vertices of positive weight determine the target. Bigness is preserved on these cells, and the comparisons compute the divisible section algebras for rational parameters.
\end{lemma}
\begin{proof}
Retain any signed principal relation by its trivialization or by section tests on the line and its inverse. On a smooth common graph record the vertex pullback identities in common frames, the effective errors exceptional over the weak model with their image dimensions, and base point free multiples of the rational Cartier transforms. For the birational contraction record isomorphic opens with complement of codimension at least two on the target, possible since no prime is extracted.
For each nonempty vertex subset record the product of its generated maps, its normal Stein target finite over the product image, and the hyperplane pullbacks. Retain dimensions and geometric normality and integrality of the models and targets. The first map to the Stein target has geometrically integral generic fibre by the Stein field condition in characteristic zero. Retain a dense open of flat geometrically integral fibres meeting each specialized target densely. On each surviving geometric fibre the first map is therefore still a contraction by normality. In the birational case retain also the common opens as above. This product argument applies equally to a bounded list of generated systems on a bounded normal model.

Descend the finite witnesses from \(\mathbb C\) to a finite extension of the generic field by spreading over a finitely generated algebra and taking a closed point of a suitable open. Only the rational vertex data are needed. Spread over a finite cover, étale after shrinking, to which geometric points lift. Use \href{https://stacks.math.columbia.edu/tag/01ZM}{Stacks, Lemma 32.10.1} for finite presentations and maps over affine stages, and finite transition functions for line bundles. After \href{https://stacks.math.columbia.edu/tag/052A}{generic flatness, Proposition 29.28.1}, use \cite[Theorem~12.2.4(iv),(viii)]{EGA} for openness of geometric normality and integrality in proper flat finitely presented families. Spread proper images, preserving image and complement dimensions by constant Hilbert polynomials after shrinking. Surjectivity, support identities and finiteness persist by removing constructible failures, using properness and zero-dimensional fibres for finiteness. As in \hyperref[BG-chap-grade-recovering-the-field-and-spreading-all-primes]{§I.4.10.3}, repeat on closed complements and discard the finitely many vertical characteristics.

The vertices of positive weight in a convex combination specify its Stein target. The weighted sum there is ample by finite pullback. For a rational parameter one can retain precisely these positive vertices with rational weights. Indeed the equations, including the unit sum, are rational affine, so their rational solutions are dense in the solution space. For rational weights, clear denominators and apply exceptional pushforward to the weak model, then the contraction identity. This computes the actual divisible section algebra in the given field, including multiplication. The period can vary. Only the recorded Cartier multiples are needed on the specialized weak models. In full dimension the Stein map is birational since its generic fibre is geometrically integral of dimension zero. Bigness is equivalent to full image dimension, also for real weights by ample pullback and effective error in full dimension, and otherwise by rational approximation with unchanged positive subset and openness of bigness. Thus generically eligible parameters remain eligible with unchanged bigness.
\end{proof}

If the ample image carries the pushed effective klt marking with \(n\)-principal adjoint, it is bounded with that marking as well. Use very ample hyperplanes of the resulting families. The canonical degree is bounded on the normal fibres by cutting to smooth complete intersection curves, and positive boundary coefficients are at least \(1/n\). Boundedness of the divisor degrees in this embedding suffices to add their cycles and take marked resolutions on further strata.

\subsection{N4. Bounding the base polarization}\label{BG-chap-crossing}\label{BG-chap-crossing-n4.-bounding-the-fractional-map}

\begin{proposition}[A uniform very ample multiple on the base]\label{res:i7-polarization}
Let \(g':(W',S'+g'^*A)\to V\) be a projective contraction of normal projective varieties over the algebraically closed field, with \(0<\dim V<\dim W'\le d\). Suppose that \(A\) is effective ample rational Cartier on \(V\), that \(S'\) is a prime dominating \(V\), that the pair is lc and every zero place is horizontal, and that \(n(K_{W'}+S'+g'^*A)\sim0\). Assume the regular function field extension and the bounded actual generic presentation with its marking required by \hyperref[BG-chap-complements-a-generated-moduli-divisor-from-bounded-arithmetic-generic-pairs]{§I.5.8}. For fixed \(d,n\) and these bounded data a uniform multiple of \(A\) is very ample Cartier of bounded degree in sufficiently large characteristic. We use lower C with its witness property.
\end{proposition}
\begin{proof}

Apply \hyperref[formula:B8]{(B8)} and the bounded generic lemma with \(L_0=0\). For a uniform multiple \(q\) of \(n\) we have \[
          K+\mathbf D+\mathbf M=0,\qquad
          1-D(v)\ge1/q
\] on all base models in compatible frames, with \(q\mathbf M\) Cartier and generated on a higher model. Display a base order and resolve the graph with the marking and the divisor of a local parameter over its DVR. The SNC test gives the threshold as the minimum of discrepancy divided by order of the parameter on components of positive multiplicity. Each is positive by horizontality of the zero places. The formula for \(K+\mathbf D\) then puts the threshold in \(q^{-1}\mathbb Z_{>0}\). The discriminant on \(V\) satisfies \(D_V\ge A\), by a prime test over each base prime. More explicitly, for a prime above \(Q\) with multiplicity \(e\) on \(W'\) the corresponding ratio for the threshold is \(1/e-A_Q\). Thus \(e\le q\), and \(neA_Q\) is integral by the given marking. Every base prime has such a prime above it by working in its DVR. In particular \(n q! A\) is integral Weil.

Take a smooth higher base where the moduli divisor descends and the signed discriminant is SNC. For an effective representative \(G\sim_{\mathbb Q}2q M\) with \((V_1,G)\) lc use \hyperref[formula:D4]{(D4)} on the smooth projective \(V_1\) with zero boundary. Then \(D_{V_1}+G/(2q)\) has every log discrepancy at least \(1/(2q)\). In fact the positive part of \(D_{V_1}\) costs at most \((1-1/q)A_{V_1}(v)\) by SNC, and \(G\) costs at most \(A_{V_1}(v)\) before division. Since \(K_{V_1}+D_{V_1}=-M\), the adjoint after addition is rationally principal. The same function on \(V\) gives the pushed adjoint, so the comparison is crepant and gives an effective completion with this gap. The period of this relation can vary. Subtract \(A\) from its boundary. This preserves effectivity and the gap, and yields ample negative adjoint \(A\).

Consequently lower C and the witness property of \hyperref[BG-chap-grade-log-fano-witnesses-on-the-families-of-original-weak-targets]{§I.4.12.3} apply to \(V\). The marked cycles \(n q! A\) have bounded degree in this family by the effective completion and the canonical degree. We include the argument from bounded cycles to a bounded Cartier and very ample multiple, since ordinary boundedness does not by itself supply a Cartier index. At the horizontal geometric generic point of a closure of these diagrams the base has a klt log Fano witness. In characteristic zero take a small rational factorialization \(j:V^+\to V\) by \href{https://arxiv.org/pdf/math/0610203v2\#page=10}{BCHM}, Corollary 1.4.3 with the empty list. The strict transform \(A^+\) is rational Cartier. It is numerically trivial over \(V\). Otherwise a witnessing curve spreads together with the small projective map, the Cartier identity for a multiple and the strict divisor transform. The map remains small and the degree on the contracted curve is nonzero. On selected points the transform must be the pullback of \(A\) by smallness and rational Cartierness downstairs, a contradiction. If the curve was selected over an extension, descend the finite witnesses as in \hyperref[BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor]{Z4}.

For completeness this numerical statement gives rational descent. The pullback of the klt witness is crepant since the map is small. Add a small positive rational multiple of an effective representative of \(A^+\) over the base, retaining klt. The new adjoint is nef over \(V\) by the numerical assertion, and the boundary is big over \(V\) since \(j\) is birational. BCHM Corollary 3.9.2, p.~45, gives relative semiampleness. The contraction over \(V\) has point images on all connected fibres by numerical triviality and hence is \(V\) by normality. Subtract the pulled witness adjoint and clear denominators. A multiple of \(A^+\) is linearly equivalent to a Cartier pullback. Pushing down, including the principal term, gives a Cartier multiple of \(A\) at this generic point. Spread its local equations with the marked codimension-one equality. Ampleness on the selected points gives ampleness at the generic point by openness, and a very ample multiple there spreads as well. Noetherian induction yields a common multiple \(m\) with \(mA\) very ample Cartier and of bounded presentation on all remaining diagrams.
\end{proof}

The Cartier step uses only the bounded family with its generic witnesses, a bounded effective marked cycle for a fixed multiple, and rational Cartierness on selected fibres. Ampleness enters in the very ample test.

\subsection{U1. The characteristic-zero good-model input}\label{BG-chap-support-u1.-the-additional-characteristic-zero-premise}\label{BG-chap-support}

\textbf{(GM0)} For a projective klt pair over \(\mathbb C\) with effective real boundary and pseudo-effective real Cartier adjoint, there is a good log minimal model.

\begin{lemma}[A small factorialization of the good model]\label{res:i7-absolute-model}
For the pairs in \textup{(GM0)} the good model may be taken \(\Q\)-factorial, without extraction and with strict improvement at the contracted primes. The original adjoint has an effective real representative.
\end{lemma}
\begin{proof}
Apply Hu--Ji--Liu \cite[Theorem~1.1 and §2.1]{HJL} over a point. Their convention, from \cite[Definition~2.2]{LM}, excludes extraction and gives strict improvement on contracted primes, but does not require the target \(Y\) to be rationally factorial. Let \(D=K_T+\Gamma\) and \(D_Y=K_Y+\Gamma_Y\). On a smooth common graph with maps \(a,b\) to \(T,Y\), respectively, put \(F=a^*D-b^*D_Y\). Then \(a_*F\ge0\), with strict inequality on every contracted prime, and \(-F\) is \(a\)-nef. Negativity gives \(F\ge0\). Non-extraction gives \(b_*F=0\), so every log discrepancy on \(Y\) is at least the corresponding discrepancy on \(T\). In particular \(Y\) is klt. Apply \cite[Corollary~1.4.3]{BCHM} with empty extraction to \((Y,\Gamma_Y)\) and the same klt boundary as auxiliary boundary. This gives a projective small rational factorialization. The real adjoint pulls back crepantly by smallness, so the graph comparison and strictness persist. A positive real combination of semiample Cartier divisors remains semiample after pullback, by the product construction in \S\ref{rev:notation}. A nonzero section of a generated multiple of each summand, followed by pushforward on the graph, gives an effective real representative of \(D\).
\end{proof}

For the earlier formulation see \cite[Theorem~11.1, p.~73]{OAL}, conventions in §2, p.~7. The argument of \cite{HJL} builds on that nonvanishing argument. The citation specifies the source of (GM0), without presuming independent verification of both proofs.

\begin{proposition}[Relative good models for complex klt pairs]\label{res:i7-relative-klt}
Under (GM0) let \(D=K_X+\Delta\) be a klt real adjoint on a normal projective complex variety, pseudo-effective over a normal projective contraction base \(Z\). Then \(D\) has a good model with a strict mark over \(Z\) in the sense of \S\ref{BG-chap-geography-scope-of-the-implication}.
\end{proposition}
\begin{proof}
A very general fibre is normal with klt adjoint by generic normality in characteristic zero, canonical restriction in codimension one and generic smoothness on a marked resolution and its strata. It remains pseudo-effective by restricting a sequence of effective numerical approximants, avoiding countably many proper closed subsets. Apply \hyperref[res:i7-absolute-model]{Lemma~\ref*{res:i7-absolute-model}} on this fibre.

For the graph comparison also used in \hyperref[BG-chap-lc-geography-lc2.-the-central-program]{LC2}, write \(E=p^*D-q^*D_Y\) on a common resolution of the source and a log minimal model. Strictness at contracted primes gives \(p_*E\ge0\), and \(-E\) is \(p\)-nef. Negativity gives \(E\ge0\). An extracted prime would have coefficient in \(E\) equal to minus its positive source log discrepancy, since its new coefficient is one. Thus no prime is extracted and \(E\) is \(q\)-exceptional.

By Hashizume--Hu, \href{https://arxiv.org/pdf/1906.00769v4\#page=8}{arXiv:1906.00769v4}, Definitions 2.6--2.7, 2.9 and Remark 2.8, both dimensions on the fibre equal the dimension of its semiample image, by this graph comparison. Lemma 2.10 gives relative abundance and \(D\sim_{\mathbb R,Z}D'\ge0\). Apply Lemma 2.13 (pp.~10--11). For a Mori output their discrepancy inequalities give \(E\ge0\) directly at every order, so again it is \(q\)-exceptional. Thus \(D_Y\) is relatively equivalent to the effective \(q_*p^*D'\), impossible by anti-ampleness on a very general positive-dimensional Mori fibre. Here an effective real Cartier divisor pulls back effectively by rational approximation in its fixed support and Cartier presentation. The good model therefore gives the strict mark of \hyperref[BG-chap-geography-scope-of-the-implication]{§I.2.21}, by their model conventions on pp.~6--7.
\end{proof}

\begin{corollary}[Finite weak cells without boundary bigness]\label{res:i7-klt-cells}
Under \textup{(GM0)}, the finite weak cover of \hyperref[BG-chap-geography-finite-cover-by-parameter-induction]{§I.2.22} holds in characteristic zero on a rationally factorial source for any compact rational polytope of klt adjoints on fixed support over the projective base above.
\end{corollary}
\begin{proof}
At each eligible centre take the strict model of \hyperref[res:i7-relative-klt]{Proposition~\ref*{res:i7-relative-klt}}. Over its semiample base push forward an effective real representative of the eligible point and remove the central pullback to get relative pseudo-effectivity in the exit direction. The descent box, facet induction, gluing and contracted-prime comparison there require no boundary bigness, giving finitely many closed rational weak cells including on the non-big face.
\end{proof}

\subsection{U2. Signed supports}\label{BG-chap-support-u2.-signed-supports}

\begin{proposition}[Bounded ample images from signed supports]\label{res:i7-signed}
With the hypotheses of \hyperref[res:i7-displayed]{Lemma~\ref*{res:i7-displayed}} in \hyperref[BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor]{Z4} let \(\mathcal L\) be the bounded additional effective prime supports, allowing bounded stratification and finite base changes. Write \(Q,Q_R\) for the big semiample rational Cartier degree on \(T\) and its trace on \(R\). Suppose up to common rational principal change that a rational divisor \(U\) satisfies \[\begin{gathered}
      U\ge Q_R,\qquad U(v)=Q_R(v)\ \text{at all primes of }T,\\
      {\rm Supp}\,U^+\subseteq\mathcal L\cup{\rm Supp}\,\Psi^+,
                \qquad {\rm Supp}\,U^-\subseteq{\rm Supp}\,\Psi^+ .
 \end{gathered}\tag{U1}\label{formula:U1}\] All coefficients of \(U\) may be unbounded. Under (GM0), for sufficiently large primes depending only on the bounded data, the normal ample images of \(Q\) with their effective markings are bounded.
\end{proposition}
\begin{proof}

On each horizontal geometric generic diagram take a small rational box around \(\Psi^+\), with nonnegative additions off its support, including a general very ample member. A common resolution gives klt throughout. Apply \hyperref[res:i7-klt-cells]{Corollary~\ref*{res:i7-klt-cells}} of \hyperref[BG-chap-support-u1.-the-additional-characteristic-zero-premise]{U1} there and spread by \hyperref[res:i7-vertex]{Lemma~\ref*{res:i7-vertex}} in \hyperref[BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor]{Z4}. Since \(K_R+\Psi^+\sim_{\mathbb Q}N\), the extra ample direction supplies a fixed big parameter both generically and on the selected fibres.

A parameter outside the generic eligible locus cannot become big there. Otherwise the line segment from the fixed big parameter to it would be big on that fibre. At the last generic eligible point of the segment the generic adjoint is non-big, a contradiction. Thus all special big parameters have the required finite diagrams. For rational parameters multiply through and use \hyperref[formula:Z3]{(Z3)}, taking \(\lambda>0\) small enough that \(\Psi^++\lambda U\) is in the box. The adjoint is equivalent to \(N+\lambda U\), which computes exactly the ample image of \(Q\) in its field. The choice of \(\lambda\) is made for each input after the finite diagrams have been chosen. Finish the marking and arithmetic assertions by \hyperref[BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor]{Z4}. In particular there is no prime bound depending on \(\lambda\).
\end{proof}

\subsection{U3. Bounded generators on a smooth model with vanishing obstruction group}\label{BG-chap-support-u3.-bounded-generators-on-a-smooth-model-with-vanishing-obstruction-group}

\begin{lemma}[Generators of the Néron--Severi group]\label{res:i7-ns}
In a bounded smooth projective family over integer schemes, restrict to geometric points where \(H^2(R,\mathcal O_R)=0\). After excluding finitely many primes and stratifying with finite dominant changes, there are finitely many Cartier divisors \(L_i\) on each diagram whose restrictions generate \({\rm NS}(R)\) at the selected points.
\end{lemma}
\begin{proof}

Spread generators at each horizontal geometric generic point after finite extension and shrinking. Use Maulik--Poonen \cite[Propositions~3.1, 3.3 and 3.6]{MP}, for invariance under algebraically closed extension and specialization compatible with lines. Finite generation follows from \cite[Theorem~7.7]{CJLO} applied to the projective geometric fibre. To see surjectivity, complete a specialization DVR as in Proposition 3.6. A representative of a geometric special class descends to a finite residue extension, realizable by finite extension of complete traits even in the inseparable case by successively adjoining roots of monic lifts. On successive fibre thickenings the kernel on units is the additive structure sheaf of the special fibre. Thus \(H^2=0\) lifts the line at every step. By \href{https://stacks.math.columbia.edu/tag/088E}{Grothendieck existence, Stacks, Theorem 30.27.1} the compatible lines algebraize. Invertibility follows near the special fibre by the formal local criterion and everywhere by properness. This proves surjectivity and hence generation by the spread list.
\end{proof}

If also \(H^1(R,\mathcal O_R)=0\), then \({\rm Pic}^0(R)(k)=0\), by the tangent space to the Picard scheme. In general for smooth projective \(R/k\) with \(k\) algebraically closed, \({\rm Pic}^0(R)(k)\) is divisible. It is the group of points of the reduced identity component, an abelian variety, and multiplication by any positive integer is surjective on geometric points, even when divisible by the characteristic.

\subsection{U4. Moving all vertical coefficients into bounded supports}\label{BG-chap-support-u4.-moving-all-vertical-coefficients-into-bounded-supports}

\begin{lemma}[Extending a horizontal majorant to all primes]\label{res:i7-vertical}
In sufficiently large characteristic use the signed diagrams of \hyperref[res:i7-signed]{Proposition~\ref*{res:i7-signed}} with a contraction to a base of Fano type. Write \(Q_R\) for the trace of \(Q\), allowing \(Q\) to be non-big. Assume only the horizontal majorant specified below. Let \(r:R\to V\) on the bounded diagrams have geometrically integral generic fibre. Suppose \(V\) has a bounded very ample Cartier multiple of an effective ample rational Cartier divisor \(A\), with the divisor and the multiple marked. Suppose on smooth resolutions of \(V\) the first and second structure sheaf cohomologies vanish. In the application this follows from \hyperref[formula:V1]{(V1)}, the small model extension and the lower absolute theorem for Fano type. Suppose that at every prime of \(T\) displayed on \(R\) \[\operatorname{coeff}_v r^*A\le\Psi(v) .\tag{U2}\label{formula:U2}\] We write \(\Psi(v)\) for the signed coefficient, so in particular it is nonnegative on these primes. Assume that after a rational principal change the \textbf{horizontal} part of \(Q_R\) admits a majorant as in \hyperref[formula:U1]{(U1)}, agreeing at all horizontal primes of \(T\). Then the same holds on the whole \(R\), with an enlarged bounded list. For this conclusion it suffices in place of \hyperref[formula:U2]{(U2)} that \(v(A)=0\) at every prime \(v\) of \(T\) with \(\Psi(v)=0\). There is no bound on the number, height or sign of the original vertical coefficients.
\end{lemma}
\begin{proof}

First make a bounded smooth model \(\sigma:V_1\to V\) displaying the restrictions of every vertical prime of \(R\) as a prime, up to its positive ramification factor. This applies to the vertical primes of the fixed model \textbf{before} resolving the map to \(V_1\). Here are details of boundedness. A vertical prime restricting to a centre of codimension at least two must lie outside the flat open over which the fibres have constant dimension, so there are finitely many such primes on the geometric generic diagram. Record the components, the dimensions of their images, and a flat open with geometrically integral fibres. Use generic flatness and the dense geometric integrality to obtain the open, stratifying the diagrams so these statements hold on the surviving fibres. For each exceptional image the restricted order is divisorial by the residue transcendence degree inequality. Display it on a smooth birational base model. Take a common resolution of \(R\dashrightarrow V_1\), and spread the maps and the assertion that each indicated strict transform dominates the corresponding base divisor, by marking image dimensions. Components above divisors of \(V\) still dominate their strict transforms. Noetherian induction gives the bounded diagrams. A rational map \(R\dashrightarrow V_1\) now suffices, using traces of pullbacks of rational Cartier divisors on \(V_1\). We continue to test only primes on \(R\).

For a vertical prime \(P\) of \(R\) write its restriction as \(e_P v\), \(v\) a prime order on \(V_1\). For each represented \(v\) put \[
                  b_v=\min_{P|v} Q_R(P)/e_P,\qquad
                  L=\sum b_v[v].
\] Use zero at unrepresented orders. This is a finite rational divisor on the smooth \(V_1\). Subtraction of the trace of \(L\) leaves a nonnegative vertical part, supported only where there is more than one prime over \(v\). Such primes form a bounded list. Indeed over the flat geometric integral open there is a single prime above each base divisor, and all exceptions are among the recorded components of the closed inverse image. These assertions do not replace ramification indices by one.

By \hyperref[BG-chap-support-u3.-bounded-generators-on-a-smooth-model-with-vanishing-obstruction-group]{U3} on \(V_1\) choose a bounded finite list \(J_i\) spanning the Picard group rationally. The class of \(\sigma^*A\) is big, with a recorded free birational multiple. For one bounded integer \(c>0\), \(c\sigma^*A\pm J_i\) have effective representatives in the bounded diagrams. Choose these on the horizontal generic points by twisting the nonzero \(\sigma_*\mathcal O_{V_1}(\pm J_i)\) by a high power of the base polarization, and spread, increasing \(c\) by further free multiples as needed. Consequently every \(L\) is rationally linearly equivalent to a nonnegative rational combination of this list of effective divisors minus a nonnegative multiple of \(\sigma^*A\). Pull the associated rational function to the total field. This changes no horizontal coefficient. The new positive terms are traced pullbacks of the bounded effective list or the multiple-fibre residual terms already described. Their supports are bounded by the same marked graph construction. All possible negative vertical coefficients are now on the support of \(r^*A\). Increase to zero any such coefficient outside \({\rm Supp}\,\Psi^+\). This changes no prime of \(T\) by \hyperref[formula:U2]{(U2)}. Only vanishing of \(r^*A\) at such primes outside the positive marking is needed here. It gives the required vertical majorant. Combining with the given horizontal part proves \hyperref[formula:U1]{(U1)}.
\end{proof}

\topic{7--14}{Linear systems and a controlling lc place}
\subsection{L1. What has to be bounded}\label{BG-chap-restricted-l1.-what-has-to-be-bounded}\label{BG-chap-restricted}

We bound the supports needed to restrict variable ample rational degrees from the surrounding field. \hyperref[BG-chap-restricted-l3.-the-bounded-polarization-over-the-actual-field]{L3} supplies a polarization over the actual field. \hyperref[BG-chap-restricted-l4.-rigidity-of-a-list-of-generated-classes]{L4} assumes its bounded presentation over a base open, as obtained under the height hypotheses of Vanishing §§\hyperref[BG-chap-vanishing-heights-of-a-polarized-generic-fibre-along-curves]{I.6.9}--\hyperref[BG-chap-vanishing-from-the-curves-to-the-original-field]{I.6.10} and Positive adjoint tests \hyperref[BG-chap-vanishing-alt-height-and-polarization]{§I.6.20}. We use the arithmetic Fano recovery of \hyperref[BG-chap-grade]{Arithmetic boundedness}, the model program inputs of \hyperref[BG-chap-vanishing]{Vanishing} and the hypotheses named below. It does not require (GM0).

\begin{proposition}[Recovery of models and generated classes over a field]\label{res:i7-lists}
Let \(K=k(V)\), where \(V\) is an integral variety over an algebraically closed field of large positive characteristic. Allow \(K=k\). Consider a bounded arithmetic presentation of normal projective geometrically integral klt \(r\)-dimensional Fanos \(Z/K\), with a fixed very ample Cartier \(-mK_Z\) and a fixed positive bare gap. Assume the horizontal marked-resolution tests of Arithmetic boundedness \hyperref[BG-chap-grade-stronger-boundedness-on-the-rank-one-arithmetic-generic-fibre]{§I.4.12.2} for this presentation. In particular at the characteristic-zero geometric generic points the marked targets are klt, and bounded smooth resolutions with canonical comparisons exist over finite separable extensions of bounded degree on the surviving strata. These are the outputs of \hyperref[BG-chap-fibre-g6.-an-lc-marking-on-the-bare-ample-model]{G6} for the bare ample model.

Suppose \(Z_1\) is any normal projective model of its field over \(K\) with \[A_Z(v)\le1 \quad(v\text{ a prime of }Z_1).\tag{L1}\label{formula:L1}\] Let \(D_1\) be an ample rational Cartier divisor on \(Z_1\). Then the following hold.

\begin{itemize}
\tightlist
\item
  There is a bounded polarized presentation of \(Z_1\) over \(K\), with bounded graph to the given embedding of \(Z\).
\item
  After a finite separable extension of bounded degree, \(D_1\) is rationally linearly equivalent to a nonnegative rational combination of a bounded list of generated Cartier divisors on \(Z_1\), each with bounded presentation in the same polarized diagrams. If \(D_1\) changes, the weights need not be bounded.
\item
  A prime \(S_1\) on \(Z_1\) which corresponds to a bounded marked prime of \(Z\) can be included, with the indicated restrictions of the generated classes. Here the prime is required to persist on both sides. The result also covers a marked effective divisor \(S_1\) of bounded degree in the resulting embedding.
\end{itemize}
\end{proposition}
\begin{proof}
The construction over a bounded separable extension is given in \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2}. The descent of the polarization and the bounds for the graphs and markings follow from \hyperref[res:i7-descent]{Lemma~\ref*{res:i7-descent}} in \hyperref[BG-chap-restricted-l3.-the-bounded-polarization-over-the-actual-field]{L3}.
\end{proof}

\subsection{L2. Finite recovery over a separable extension}\label{BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension}

\begin{lemma}[Displaying all orders of log discrepancy at most one]\label{res:i7-order-display}
Under the hypotheses on \(Z/K\) in \hyperref[res:i7-lists]{Proposition~\ref*{res:i7-lists}}, after a finite separable extension of bounded degree there is a bounded model \(T_0\to Z\) whose primes are precisely the divisorial orders with \(A_Z\le1\). This description persists after further finite separable extension. The model carries the class, facet and Stein map data listed below.
\end{lemma}
\begin{proof}
On each horizontal geometric generic diagram of Arithmetic boundedness \hyperref[BG-chap-grade-stronger-boundedness-on-the-rank-one-arithmetic-generic-fibre]{§I.4.12.2} display all exceptional \(A_Z(v)\le1\) by the stratum blowups of \hyperref[BG-chap-grade-transfer-without-a-uniform-index]{§I.4.5.2} there. Spread the canonical pullback identity, coefficients, SNC charts and a common resolution of all branches. Indeed any such undisplayed order must be centred at a stratum of positive coefficients and the sum of its parameter orders is at most the reciprocal gap. This finite test works on surviving geometric fibres and over the actual fields after finite étale splitting of the strata. For the latter, spread the resolution and any tested order over a smooth open of the base of the field. Localizing at the generic base point preserves codimensions and discrepancies in the absolute canonical frame divided by a base frame. Thus the logarithmic parameter inequality applies over \(k\), even for inseparable centre residues.

On the geometric generic diagram extract just those exceptional orders on a rationally factorial projective model \(T_0\) by \href{https://arxiv.org/pdf/math/0610203v2\#page=10}{BCHM}, Corollary 1.4.3, characteristic zero. The pulled bare adjoint gives an effective klt boundary with nef big negative adjoint. Hence \(T_0\) is of Fano type by Kodaira perturbation. Spread \(T_0\to Z\) and the graph to the smooth display, including common opens, divisorial complements and image dimensions of all their primes. Thus the exceptional list is exact on the selected fibres after the separable change. The primes of \(T_0\) are precisely all orders with \(A_Z\le1\), also after further finite separable extension by the same split display. Retain on this \(T_0\) the following witnesses of §§\hyperref[BG-chap-grade-a-determinant-identity-that-survives-specialization]{I.4.8.3}, \hyperref[BG-chap-grade-finite-tests-polarization-and-the-arithmetic-family]{I.4.10}, and \hyperref[BG-chap-grade-log-fano-witnesses-on-the-families-of-original-weak-targets]{I.4.12.3}.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  By \hyperref[formula:C8]{(C8)} with the spread point relation, norm and finite flat determinant, the boundary of the chosen open spans the rational classes on the smooth resolution. Split these finitely many components on the parameter cover, push down with recorded Cartier multiples on \(T_0\) and adjoin a very ample class.
\item
  In the space of these coefficients the pseudo-effective cone of the generic \(T_0\) has the finite weak cones and identities \hyperref[formula:10.1]{(10.1)} there. The facet tests using pullbacks of the generated polarizations give \[
             L_s(x)\text{ big on a geometric fibre }
                    \ \Longrightarrow\ x\in{\rm int}\mathcal C_0,
  \] where \(\mathcal C_0\) is the generic cone. Retain for each facet the intersection of a non-big generated relative interior sum in its image dimension with complementary ample factors, as in \hyperref[BG-chap-grade-one-half-space-test-per-facet]{§I.4.10.1}.
\item
  For each nonempty subset of generators of one weak cone retain the product Stein map of \hyperref[BG-chap-grade-recovering-the-field-and-spreading-all-primes]{§I.4.10.3} with the separate pulled hyperplanes, graph errors and generators. For a big sum the Stein map is birational with normal target. Retain a very ample multiple of the unweighted sum there. Every strictly positive rational weighting of the subset gives the same target by finiteness over the product image.
\end{enumerate} A point of the parameter cover gives a finite separable \(K'/K\) of bounded degree.
\end{proof}

\begin{lemma}[Recovery of the model over the splitting field]\label{res:i7-order-recovery}
For \(Z_1,D_1\) as in \hyperref[res:i7-lists]{Proposition~\ref*{res:i7-lists}}, work over the extension \(K'/K\) of \hyperref[res:i7-order-display]{Lemma~\ref*{res:i7-order-display}}. The trace \(D_0\) on \(T_0\) of the pullback of \(D_1\) is rational Cartier and big, with the same systems in divisible degrees. One of the recorded Stein maps recovers \(Z_{1,K'}\) in the marked field and expresses \(D_1\) up to rational linear equivalence as a nonnegative rational sum of its generated classes.
\end{lemma}
\begin{proof}
Keep the field marked by \(Z_{K'}\). Étaleness and geometric integrality of the field give normal integral \(Z_{1,K'}\). Its primes restrict to old primes with unchanged \hyperref[formula:L1]{(L1)}, since on a model displaying such an order the DVR extension is étale. Thus the list on \(T_{0,K'}\) suffices. Work over \(K'\).

Take on \(T_0\) the trace \(D_0\) of the pullback of \(D_1\). On the smooth resolution express its strict transform by \hyperref[formula:C8]{(C8)} over the algebraic closure. After clearing denominators the linear equivalence descends by testing sections of the difference and its inverse. Push down to obtain the rational span by recorded \(L_i\), hence rational Cartierness of \(D_0\). In divisible grades the systems of \(D_0,D_1\) agree in the field by effective pullback and the presence of every \(Z_{1,K'}\)-prime on \(T_0\). Thus \(D_0\) is big, also geometrically by flat base change. Item 2 in the proof of \hyperref[res:i7-order-display]{Lemma~\ref*{res:i7-order-display}} expresses its coordinates as a positive rational combination of a subset of generators. On the graph the weighted exceptional error is fixed by normality. The remaining sum of item 3 has birational normal ample image. The common divisible Proj identifies this image with \(Z_{1,K'}\) preserving the field, and its Cartier identity gives the required expression for \(D_1\).
\end{proof}

\subsection{L3. The bounded polarization over the actual field}\label{BG-chap-restricted-l3.-the-bounded-polarization-over-the-actual-field}

\begin{lemma}[Descent of the polarization and marked graphs]\label{res:i7-descent}
In the situation of \hyperref[res:i7-order-recovery]{Lemma~\ref*{res:i7-order-recovery}}, the bounded embedding over \(K^{\prime}\) yields a bounded polarized presentation over \(K\), with the graph and the markings required in \hyperref[res:i7-lists]{Proposition~\ref*{res:i7-lists}}.
\end{lemma}
\begin{proof}
Over the normal closure \(M/K\) of \(K'/K\), still separable of bounded degree, tensor the conjugates of the recorded very ample \(H_1\) on \(Z_{1,K'}\). Permutation descent gives a very ample line on \(Z_1\) by flat descent of the complete embedding. All conjugate maps have rational coordinates of bounded degree in the same embedding of \(Z_M\), by the common field marking and stratification of the birational opens. Thus Bézout bounds the simultaneous graph and its image, the product embedding of \(Z_{1,M}\). This bounds the descended degree including mixed intersections.

One may use the descended Segre subspace, or the complete embedding. The latter has bounded dimension by nondegeneracy and degree. To retain the tuple of generated Cartier divisors with this embedding, keep the individual maps of item 3 in the simultaneous graph. They descend their hyperplanes to the indicated target over \(K'\). The product with the embedding is their graph, hence bounded, also on using the complete embedding since the sum of the corresponding degrees is bounded. If a prime of \(Z\) of bounded presentation persists, its strict transform is bounded. Properness defines the rational map at its generic point. In the simultaneous graph its strict transform is a component over the given prime, obtained by intersecting with its bounded equations and retaining the component dominating it. The corresponding graph bounds its image and the restrictions of the generated maps. An effective cycle of given bounded degree may also be marked directly by Arithmetic boundedness \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1}. These arguments give the claimed arithmetic presentations. Nonemptiness of covers and finiteness of the resulting list follow as in \hyperref[BG-chap-grade-stronger-boundedness-on-the-rank-one-arithmetic-generic-fibre]{§I.4.12.2} by Noetherian induction on closed complements, discarding finitely many vertical primes.
\end{proof}

\subsection{L4. Rigidity of a list of generated classes}\label{BG-chap-restricted-l4.-rigidity-of-a-list-of-generated-classes}

\begin{lemma}[Horizontal supports by rigidity on a marked prime]\label{res:i7-rigid}
Let \(F\subset Z_1\) be a normal geometrically integral marked prime over \(K\) as in the last assertion of \hyperref[res:i7-lists]{Proposition~\ref*{res:i7-lists}}, with \(H^1(F,\mathcal O_F)=0\). Let \(\mathcal A\) be the just constructed bounded very ample class restricted to \(F\), permitting a bounded further power. Suppose the actual polarized \(F\) has a bounded presentation over a dense open of a bounded \(V\), in the sense of Vanishing §§\hyperref[BG-chap-vanishing-heights-of-a-polarized-generic-fibre-along-curves]{I.6.9}--\hyperref[BG-chap-vanishing-from-the-curves-to-the-original-field]{I.6.10}. More precisely we have a finite type arithmetic diagram with base family \(V\), and on a dense open of each selected \(V\) a family whose generic fibre with polarization is \((F,\mathcal A)\). One may replace \(\mathcal A\) by a common fixed power, retaining the bounded graphs in \hyperref[BG-chap-restricted-l3.-the-bounded-polarization-over-the-actual-field]{L3}. Let \(R\to V\) be a bounded smooth projective diagram with a birational morphism \(R_K\to F\) in this same presentation. For a class \(D_1\) as in \hyperref[BG-chap-restricted-l1.-what-has-to-be-bounded]{L1}, the pullback of \(D_1|_F\) to \(R_K\) has an effective rationally equivalent representative supported in a bounded list of horizontal divisors on \(R\). No degree bound for \(D_1|_F\) is asserted.
\end{lemma}
\begin{proof}

Over the arithmetic open of \(V\) parameterize the restrictions \(L_j\) of the generated classes of \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2} with all identifications of the polarized fibres. This is finite type by the bounded graphs of \hyperref[BG-chap-restricted-l3.-the-bounded-polarization-over-the-actual-field]{L3}. Indeed after stratification and base change for sections use complete embeddings in finitely many dimensions, where polarized isomorphisms are changes of frame. Keep the lines as hyperplane pullbacks.

The line class is locally constant in these parameters on each geometric fibre with \(H^1(F,\mathcal O_F)=0\). Tensor with the inverse of the class at a given point. Its unit section lifts locally by cohomology and base change and stays nowhere zero after shrinking by properness. Finite type gives finitely many classes on that fibre.

Semicontinuity and density give the vanishing at each relevant geometric generic point. Choose representatives and nonzero sections over a finite separable extension in characteristic zero, and spread to a finite étale cover of a dense open. Equality to a listed class is constructible by the section tests on the difference and inverse. Remove the image of the failure locus after shrinking. For each horizontal parameter component this open still contains the generic point of each \(V\) over a dense open of parameters, by constructibility. Induct on the remainder. The selected section divisors and their pullbacks to \(R\) are now bounded.

Over a finite Galois extension \(M/K\) splitting these covers and the extension of \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2}, replace the classes for \(D_1|_F\) by the chosen representatives, again using the two-section test. Clear coefficients and take divisor norms divided by the extension degree to recover rational equivalence over \(K\). For a representative from \(L\subset M\) the norm is \([M:L]\) times its norm from \(L\), so only the bounded representative covers contribute, regardless of branching in \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2}. Their marked equations bound the dominating components of the closures on \(R\) after stratification.
\end{proof}

\subsection{P1. An order of smallest bare discrepancy}\label{BG-chap-poles-p1.-an-order-of-smallest-bare-discrepancy}\label{BG-chap-poles}

\begin{proposition}[An ample model retaining a minimizing lc place]\label{res:i7-pole-model}
Take the \hyperref[BG-transfer-complement]{anticanonical reduction} \(X\dashrightarrow Z\) of a projective Fano type \(d\)-fold on which every effective rational anticanonical completion is lc. The prime test there identifies the completions in their common field. Fix one \(\Sigma\) on \(Z\) with a zero place and \(n(K_Z+\Sigma)\sim0\). There is a model \(u:U\to V\) with a prime \(S_U\) representing a zero place \(S\) of \((Z,\Sigma)\) for which \(a=A_Z(S)\) is minimal among these places. There is an effective ample rational Cartier divisor \(A\) on \(V\), zero for a point, satisfying \hyperref[formula:P1]{(P1)}. Every zero place of \((U,S_U)\) is horizontal over \(V\).
\end{proposition}
\begin{proof}
Among all divisorial orders \(v\) with \(A_{Z,\Sigma}(v)=0\), take one \(S\) minimizing \[
                          a=A_Z(S)>0 .
\] Such a choice exists because the values lie on the positive grid given by any Cartier index of \(K_Z\). We do not bound that index or assume \(a\) bounded below. A small factorialization and extraction over \(Z\) give a rationally factorial Fano type model \(Y\to Z\) with no new prime other than \(S\). For this, mix the marked boundary with a small positive fraction of a rational klt log Fano witness. The resulting klt pair has ample negative adjoint, and the log discrepancy of the specified order belongs to \((0,1)\). The crepant extraction has effective boundary and nef big negative adjoint. A small Kodaira perturbation gives Fano type. If \(S\) is already a prime, only the small model is needed. Write \[
                             K_Y+S+B\sim_{\mathbb Q}0
\] for the effective crepant marking. Run the program of the \textbf{entire} \(B\), including its other coefficient-one components. Every divisorial step contracts a component of the transform of \(B\), since negative curves lie in its support. The prime \(S\) survives. Let \(g:W\to V\) be the contraction of the nef transform \(B_W=g^*A\), in the actual rational frame. The defining section of a generated multiple descends by \(g_*\mathcal O_W=\mathcal O_V\), giving this equality of divisors with \(A\) effective ample rational Cartier, zero on a point.

Every effective rational replacement \(A'\sim_{\mathbb Q}A\) gives an lc pair \((W,S_W+g^*A')\). Indeed the effective exceptional graph difference for \(B\) gives an effective replacement on \(Y\). The original principal expression, modified by the replacing function, pushes to an effective completion on \(Z\). It is lc by hypothesis and its principal pullback gives the claimed lc comparison on \(W\). Consequently \textbf{every zero order of \((W,S_W)\) is horizontal over \(V\)}. At a vertical order one can take a divisor in a very ample multiple containing its proper closed centre on \(V\), then divide by that multiple. The resulting positive order would violate lc. In particular \(S_W\) dominates \(V\).

Over \(V\) take the ample model \(U\) of \(-K_W\sim_{\mathbb Q,V}S_W\). The only possible negative divisorial step before the final semiample contraction would contract \(S_W\). On the positive-dimensional generic fibre this prime is big by relative Fano type. Its pushforward under a birational contraction is big by inclusion of sections in divisible degrees, so it survives both the program and the final semiample contraction. Thus the program is small up to the last birational morphism. A multiple of the negative canonical divisor there pulls back from a relatively ample Cartier divisor on \(U\), up to a principal term. Pushing down identifies that divisor with the corresponding multiple of \(-K_U\) up to the same term, proving bare crepancy. Write \(u:U\to V\) and \(S_U\) for the induced map and prime. Thus \[\begin{gathered}
   -K_U\ \text{relatively ample},\quad S_U\ \text{rational Cartier},\\
          n(K_U+S_U+u^*A)\sim0,\qquad (U,S_U+u^*A)\ \text{lc}.
 \end{gathered}\tag{P1}\label{formula:P1}\] The total spaces have Fano type by Geography \hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{§I.2.26}, and \hyperref[BG-chap-poles-p3.-actual-field-consequences]{P3} below treats the base. The pair with just \(S_U\) is crepant to \((W,S_W)\), since \(A\) comes from the same base. There is exactly one prime of the boundary on the generic fibre. No plt assumption has been made.
\end{proof}

\subsection{P2. The pole comparison}\label{BG-chap-poles-p2.-the-pole-comparison}

\begin{lemma}[Pole comparison and the horizontal discrepancy gap]\label{res:i7-poles}
In the construction of \hyperref[res:i7-pole-model]{Proposition~\ref*{res:i7-pole-model}}, at every zero place \(v\) of \((U,S_U)\) one has \[A_U(v)\ \ge\ A_Z(v)/a\ \ge\ 1.\tag{P2}\label{formula:P2}\] Consequently every divisorial order horizontal over \(V\) has \(A_U(v)\ge1/n\). At every divisorial order, including vertical ones, one has \(v(\Sigma)\le a\,v(S_U)+v(u^*A)\) as in \hyperref[formula:P6]{(P6)}.
\end{lemma}
\begin{proof}

Fix a zero place \(v\) of \((U,S_U)\). It is horizontal by \hyperref[BG-chap-poles-p1.-an-order-of-smallest-bare-discrepancy]{P1}. With the principal markings fixed, \(A_{Z,\Sigma}(v)=0\). For a sufficiently divisible \(m\), choose \(G\in|-mK_Z|\) avoiding the generic centres of \(S\) and \(v\), using ampleness. Write \[
                         \operatorname{div} f=G-m\Sigma .
\] The equality makes sense as an equality of rational divisors in one field. By the two zero discrepancies, \[S(f)=-ma,\qquad v(f)=-m A_Z(v).\tag{P3}\label{formula:P3}\] Here \(S(f)\) denotes the normalized order, even if \(S\) is exceptional over \(Z\). At every other horizontal prime of \(U\) the function has nonnegative order. In fact such a prime is a prime of \(Y\) different from \(S\), hence a prime of \(Z\). The coefficient of its pushed marking is zero by \hyperref[formula:P1]{(P1)}, so its coefficient in \(\Sigma\) is zero. It follows that \[\operatorname{div}_U f+ma S_U\ge0
                       \quad\text{over the generic point of }V .\tag{P4}\label{formula:P4}\] Pull back this effective rational Cartier divisor at the horizontal order \(v\). Since \(v(S_U)=A_U(v)\), \hyperref[formula:P3]{(P3)} gives the first inequality of \hyperref[formula:P2]{(P2)}. The second is exactly the minimizing property. At all remaining horizontal orders the full principal marking has positive discrepancy on the \(1/n\) grid. Its boundary is effective rational Cartier, proving the horizontal \(1/n\) gap.

There is also an absolute comparison. For each divisorial order \(v\), choose \(G\) afresh avoiding the generic points of both centres on \(Z\). Then \(v(f)=-m v(\Sigma)\) and \(S(f)=-ma\). At any prime of \(U\) other than \(S_U\) the order of \(f\) is at least the negative of \(m\) times the corresponding coefficient of \(u^*A\), since this prime occurred on \(Z\). Thus \[v(\Sigma)\le a\,v(S_U)+v(u^*A)
                          \quad\text{at every order in the field}.\tag{P6}\label{formula:P6}\] This includes vertical orders, by applying the rational Cartier pullback to the corresponding effective divisor on \(U\).
\end{proof}

\subsection{P3. Actual-field consequences}\label{BG-chap-poles-p3.-actual-field-consequences}

\begin{corollary}[Bounded generic model and base thresholds]\label{res:i7-bare-fibre}
In the construction of \hyperref[res:i7-pole-model]{Proposition~\ref*{res:i7-pole-model}}, use the fixed-gap inputs of \hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{§I.6.1} and the \hyperref[res:i4-generic]{generic bound in arbitrary relative rank} at \(1/n\). Over \(K=k(V)\) the marked \(U_K\) is bounded with a uniformly very ample multiple of \(-K_{U_K}\). For \(\dim V>0\) use the \hyperref[res:i5-moduli]{bounded generic lemma} with \(L_0=0\). Then the thresholds for \(S_U\) satisfy \hyperref[formula:P7]{(P7)} and \(V\) is of Fano type. If in addition every zero place of the full marking is horizontal, lower C with its witness property bounds the marked base \(V,A\) as in \hyperref[res:i7-polarization]{Proposition~\ref*{res:i7-polarization}}.
\end{corollary}
\begin{proof}
For \(\dim V>0\), Vanishing \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7} on \(W\to V\) gives regularity over \(K=k(V)\) in the common field. Fano type and rational Cartierness of \(K_U\) give bare klt. We have relatively ample \(-K_U\), the given \(n\)-principal lc marking by \hyperref[formula:P1]{(P1)} and horizontal bare gap \(1/n\) by \hyperref[formula:P2]{(P2)}. Apply \hyperref[BG-chap-fibre-g1.-statement]{G1--4} and \hyperref[BG-chap-fibre-g6.-an-lc-marking-on-the-bare-ample-model]{G6} to these data. The ample model over the actual field \(K\) is bounded with its marking and a uniformly very ample multiple of \(-K_{U_K}\). For \(V\) a point use \textbf{H} of \hyperref[BG-chap-grade-the-horizontal-input-h-for-absolute-vanishing]{§I.4.12.1} and \hyperref[formula:P2]{(P2)}, bounding the marking by \(n\) and the anticanonical degree. If one first makes any small changes of \(W\) or \(U\) over \(V\) and then a contraction defined by a big relatively semiample class from the resulting small model, every surviving generic prime has bare discrepancy at most one on \(U_K\). Indeed on the model before the final anticanonical morphism each prime has bare discrepancy one on the source and the morphism is bare crepant. Small changes preserve the available set of prime orders. In particular \hyperref[BG-chap-restricted-l1.-what-has-to-be-bounded]{L1--3} apply to such birational images with their arbitrary relative ample polarizations. This last implication concerns the ambient varieties. Their boundary images need not be normal.

There is a precise partial base calculation. Apply \hyperref[formula:B8]{(B8)} to the full marking in \hyperref[formula:P1]{(P1)} using this bounded presentation. It supplies the signed discriminant \(\mathbf D\) and generated moduli part \(\mathbf M\), with \[
                q\mathbf M\ \text{Cartier and generated on a higher model},
                  \qquad q(1-D(v))\in\mathbb Z_{\ge0}
\] for a bounded \(q\). The threshold for just \(S_U\) above a base order \(v\) is \[1-D(v)+v(A)>0.\tag{P7}\label{formula:P7}\] The equality follows by shifting the threshold by the full base pullback, including its ramification indices. Positivity follows from \hyperref[BG-chap-poles-p1.-an-order-of-smallest-bare-discrepancy]{P1} by computing the threshold on a marked resolution at that DVR. Each replacement \(A'\) of \hyperref[BG-chap-poles-p1.-an-order-of-smallest-bare-discrepancy]{P1} remains lc on \(U\) by the same marked comparison, so \(v(A')\le1-D(v)+v(A)\). In particular \(D_V\ge A\), by the prime calculation on \(U\). Thus the generalized pair after subtracting \(A\) from the discriminant has a klt log Fano witness as an ordinary pair. Indeed take a smooth higher model where the moduli divisor descends and \(D-\bar A\) has SNC support. Take a diluted representative of the generated system as in \hyperref[BG-chap-crossing-n4.-bounding-the-fractional-map]{N4}, with dilution permitted to depend on the finitely many strict tests on that resolution. The resulting sub-klt comparison pushes to an effective klt boundary with negative adjoint rationally equivalent to \(A\).

If all the zero places of the full marking in \hyperref[formula:P1]{(P1)} are horizontal, \(1-D(v)\ge1/q\) and the argument of \hyperref[BG-chap-crossing-n4.-bounding-the-fractional-map]{N4} gives a bounded marked \(V,A\). In general \hyperref[formula:P7]{(P7)} does not yet give a uniform positive lower bound at the orders with \(D(v)=1\). The integer period on all the \emph{actual} coefficients of \(u^*A\) does not give a period for the pullback of \(A\) on every model of \(V\).
\end{proof}

\subsection{P5. Which original primes can escape the bare test?}\label{BG-chap-poles-p5.-which-original-primes-can-escape-the-bare-test}

\begin{lemma}[The discrepancy alternatives for original primes]\label{res:i7-original-primes}
For fixed input data of \hyperref[res:i7-pole-model]{Proposition~\ref*{res:i7-pole-model}} there exist positive integers \(m,l,N\) such that \[m\,w(S_U)+l\,w(u^*A)\ \le\ N w(\Sigma)
                         \quad\text{for every order }w.\tag{P8}\label{formula:P8}\] Here the right hand side is computed by pullback from \(Z\). The constants in \hyperref[formula:P8]{(P8)} are allowed to depend on the original data. For each prime \(w\) of the original \(X\) one has \(A_U(w)=1\) or \(A_{U,S_U+u^*A}(w)<1\) as in \hyperref[formula:P9]{(P9)}. In the second alternative the order is monomial on any fixed marked SNC resolution of \(U\), with weights at most \(n\) off the reduced floor.
\end{lemma}
\begin{proof}

In fact every prime \(P\) of \(Z\) of coefficient zero in \(\Sigma\) is different from \(S\), survives to \(W\) since it is outside \(B\), and is still present before the last semiample map to \(U\). That map is bare crepant. Consequently \(A_U(P)=1=A_{Z,\Sigma}(P)\), so both terms on the left of \hyperref[formula:P8]{(P8)} vanish there. Take a very ample Cartier \(mS_U+l u^*A\) by relative ampleness. For any \(w\), choose a section with effective divisor \[
                      \operatorname{div}_U f+mS_U+lu^*A
\] avoiding its generic centre. Testing on a graph shows that \(P(f)\ge0\) for all the unmarked \(P\) just considered. On the finite list of other primes choose \(N\) so that \[
               N\Sigma_P\ge mP(S_U)+lP(u^*A) .
\] Now \(\operatorname{div}_Z f+N\Sigma\ge0\), giving \hyperref[formula:P8]{(P8)}. This argument does not use a bounded Cartier or section period on the base. In conjunction with \hyperref[formula:P6]{(P6)} of \hyperref[res:i7-poles]{Lemma~\ref*{res:i7-poles}} it gives equality of the zero sets of the two nonnegative valuation functions \(w(\Sigma)\) and \(w(S_U+u^*A)\).

For a prime \(w\) of the \textbf{original} \(X\), the discrepancy comparison \hyperref[formula:C1]{(C1)} says \(A_Z(w)\le1\). Consequently \[A_U(w)=1\qquad\text{or}\qquad A_{U,S_U+u^*A}(w)<1 .\tag{P9}\label{formula:P9}\] Indeed if the second alternative fails then \(A_Z(w)=1,\ w(\Sigma)=0\). Apply \hyperref[formula:P8]{(P8)} and the common marked comparison. The same assertion holds on models produced from \(X\) by extracting only zero orders of the completion and making birational contractions. For the new orders one simply uses the second alternative.

On any fixed marked SNC resolution of \(U\), every order in the second alternative is a monomial order in its stratum parameters. To check this, if its centre has codimension \(c\) and is in \(s\) boundary components of signed coefficients \(b_i\), its discrepancy is at least \[
                        c-s+\sum_i(1-b_i)w(x_i)
\] by the logarithmic differential inequality. Here \(x_i\) are parameters of the components at the generic centre. All the displayed quantities are nonnegative. Thus the centre is a stratum. Blow up its generic intersection and take the chart of a coordinate of smallest positive order, subtracting its order from all other orders. The centre remains a stratum for the crepant trace, by the same inequality. Positive entries of the new tuple have strictly smaller sum when \(s>1\). At length one the order is the normalized order of a component. Reversing the charts gives a primitive weight vector. Indeed the monomial changes are unimodular and tied leading monomials have distinct residue monomials in the free ratios at the generic stratum, so cannot cancel. The coefficients of the signed trace belong to \(n^{-1}\mathbb Z\). Thus entries on all components of coefficient strictly below one are bounded by \(n\). Only entries on the reduced floor can be unbounded. In particular no arbitrary collection of discrepancy-one blowups away from the marking can contribute new primes outside the bare test in \hyperref[formula:P9]{(P9)}.
\end{proof}

\topic{15--19}{Weak geography of lc adjoints}
\subsection{LC1. Statement and scope}\label{BG-chap-lc-geography-lc1.-statement-and-scope}\label{BG-chap-lc-geography}

\begin{proposition}[Finite weak cells for lc adjoints over a base]\label{res:i7-lc-cells}
Use the klt input (GM0) of \hyperref[BG-chap-support-u1.-the-additional-characteristic-zero-premise]{U1}. Work over \(\mathbb C\). Let \(X\) be projective, normal and rationally factorial with \((X,0)\) klt, and \(X\to U\) a morphism to a normal projective variety. Let \(\mathcal P\) be a compact rational polytope with a rational affine family \(B(b)\) of effective boundaries of fixed finite support on \(X\). Suppose each pair \((X,B(b))\) is lc. Write \[
                   D(b)=K_X+B(b),\qquad
       \mathcal E=\{b\in\mathcal P:D(b)\text{ pseudo-effective over }U\}.
\] There is a finite cover of \(\mathcal E\) by closed rational polytopes contained in \(\mathcal E\). Each has a fixed birational contraction \(X\dashrightarrow Y\) over \(U\) to a projective normal rationally factorial model with \((Y,0)\) klt. On that whole cell the transform \(D_Y(b)\) is semiample over \(U\) and on a common graph \(p,q\) one has \[p^*D(b)-q^*D_Y(b)\ge0,\qquad
             q_*\big(p^*D(b)-q^*D_Y(b)\big)=0.\tag{LC1}\label{formula:LC1}\] Each eligible parameter has at least one such mark strict at that parameter, meaning strict positivity of the difference at every contracted source prime.
\end{proposition}
\begin{proof}
The program in \hyperref[BG-chap-lc-geography-lc2.-the-central-program]{LC2} gives a strict mark at the centre. The discrepancy calculation in \hyperref[BG-chap-lc-geography-lc3.-the-lc-inequalities-on-the-target]{LC3} preserves log canonicity nearby. The parameter induction in \hyperref[BG-chap-lc-geography-lc4.-the-finite-cells]{LC4} gives the finite cover.
\end{proof}

No bigness or klt point in the polytope is required. \hyperref[BG-chap-lc-geography-lc5.-spreading-the-absolute-calculations]{LC5} needs only the weak cells.

\subsection{LC2. The central program}\label{BG-chap-lc-geography-lc2.-the-central-program}

Let HH denote K. Hashizume and Z.-Y. Hu, \href{https://arxiv.org/pdf/1906.00769v4}{\emph{On minimal model theory for log abundant lc pairs}, arXiv:1906.00769v4}, 28 August 2019. We use Theorems 1.2, 1.4, the conventions on pp.~5--8, Remark 2.8, Lemmas 2.10, 2.17 and Theorem 2.14. BCHM denotes C. Birkar, P. Cascini, C. D. Hacon and J. McKernan, \cite{BCHM}, \href{https://arxiv.org/pdf/math/0610203v2\#page=9}{Corollary~1.3.2} and \href{https://arxiv.org/pdf/math/0610203v2\#page=10}{Corollary~1.4.3} with empty extraction. In passing to a small \(\Q\)-factorialization, a non-pseudo-effective adjoint remains non-pseudo-effective. Indeed, if its pullback were pseudo-effective, adding an arbitrarily small ample pullback would make it big. Approximate downstairs in a fixed Cartier presentation by rational classes whose pullbacks stay big. Equality of divisible sections gives bigness downstairs, hence pseudo-effectivity in the limit. Smallness preserves all primes and crepancy preserves discrepancies. Negative steps increase discrepancies weakly by negativity, strictly at contracted primes by their negative ray degree. Thus the output satisfies the HH Mori comparison. Dimension zero is immediate.

\begin{lemma}[Numerical pushforward over the base]\label{res:i7-numerical-push}
For birational morphisms between projective rationally factorial varieties over a base \(U\) as in \hyperref[BG-chap-lc-geography-lc1.-statement-and-scope]{LC1}, including a point, pushforward respects numerical equivalence over \(U\).
\end{lemma}
\begin{proof}
Subtract the pullback of the pushforward from a relatively numerically trivial class and use negativity in both directions on the exceptional difference. Numerical triviality downstairs then follows by lifting curves. A lift can be obtained by cutting a dominating component of the inverse image of the curve.
\end{proof}

\begin{lemma}[A relative good model from the Stein fibre]\label{res:i7-relative-good}
Assume (GM0) and the hypotheses of \hyperref[res:i7-lc-cells]{Proposition~\ref*{res:i7-lc-cells}}. For \(b\in\mathcal E\), the adjoint \(D(b)\) on a very general Stein fibre has a good minimal model. The adjoint is abundant over \(U\) and has a relative good minimal model in the sense of HH, allowing extractions.
\end{lemma}
\begin{proof}
For the absolute klt hypothesis of HH use (GM0) when the adjoint is pseudo-effective and the preceding BCHM argument for a Mori fibre space otherwise. For an eligible \(D=K_X+B\), restrict to a very general fibre of the Stein factorization. It is geometrically integral by the Stein field condition in characteristic zero. Normality and the lc adjoint restriction follow on an open by geometric generic normality, canonical restriction in codimension one and generic smoothness on a marked resolution and its strata. Avoid countably many proper closed subsets for a sequence of effective numerical approximants. Their classes restrict continuously from the relative numerical space, giving pseudo-effectivity.

Even allowing HH extractions, on a smooth graph \(p,q\) for a Mori output \(Y\) the discrepancy inequality gives \(p^*D-q^*D_Y\ge0\). At extracted primes the target log discrepancy is zero, hence the source log discrepancy too. The source, possibly the fibre above, need not be rationally factorial. The pullback of an effective real Cartier approximant is effective by rational approximation in its fixed support and Cartier presentation. Numerical pushforward uses only the smooth graph and rationally factorial \(Y\). Thus \(D_Y=q_*p^*D\) is pseudo-effective over the base by \hyperref[res:i7-numerical-push]{Lemma~\ref*{res:i7-numerical-push}}, contradicting negativity on a very general Mori fibre. For a good minimal model the same difference is anti-nef over \(X\) with nonnegative pushforward by strictness at contracted primes. Negativity gives effectivity, forcing zero at each extracted prime since its coefficient is minus the source log discrepancy.

On a positive-dimensional very general Stein fibre \(F\) we derive the point-base case of \href{https://arxiv.org/pdf/1906.00769v4\#page=3}{HH, Theorem 1.4} with \(n=\dim F\). Add a general member of a sufficiently ample system so that the adjoint becomes ample and the enlarged pair is lc by Bertini on the resolved strata. Both dimensions are then \(n\). Apply \href{https://arxiv.org/pdf/1906.00769v4\#page=11}{HH, Lemma 2.17} to the identity from the enlarged pair to the original, since removal only increases discrepancies. The original fibre adjoint is therefore abundant and every lc centre has dimension at most \(n\), so \href{https://arxiv.org/pdf/1906.00769v4\#page=24}{HH, Theorem 4.2} applies. The Mori alternative was excluded above. A point already has a good model.

The fibrewise good model gives abundance by the invariance of the invariant Iitaka and numerical dimensions under birational pullback and effective exceptional error, by \href{https://arxiv.org/pdf/1906.00769v4\#page=8}{HH, Remark 2.8}. On the semiample model both dimensions equal the dimension of the semiample image by that remark and ampleness there. Thus \(D\) is abundant over \(U\) by \href{https://arxiv.org/pdf/1906.00769v4\#page=9}{HH, Lemma 2.10}. Apply \href{https://arxiv.org/pdf/1906.00769v4\#page=2}{HH, Theorem 1.2} with \(n=\dim X\), so the required bound on the relative dimensions of all lc centres is automatic. This gives the relative good minimal model. It need not be the birational map required for the cells.
\end{proof}

\begin{lemma}[A strict semiample model without extractions]\label{res:i7-lc-scaling}
Under the hypotheses of \hyperref[res:i7-relative-good]{Lemma~\ref*{res:i7-relative-good}}, fix \(b\in\mathcal E\) and put \(D=D(b)\). A \(D\)-program with ample scaling over \(U\) terminates at a rationally factorial \(M\) with \((M,0)\) klt. The transform is semiample over \(U\), and \(X\dashrightarrow M\) satisfies \hyperref[formula:LC1]{(LC1)} strictly at the contracted source primes.
\end{lemma}
\begin{proof}
Run a \(D\)-program over \(U\) with scaling of an ample divisor. We detail its applicability. Take a diluted general member \(C\) of a sufficiently positive class with \(B+C\) lc and \(D+C\) nef over \(U\). This is possible by a log resolution and Bertini. Use Fujino \cite[Theorems~18.9, 16.4 and 16.6, pp.~57, 47--49]{Fuj}, for an extremal ray at the supporting parameter and its contraction. The non-lc locus in the contraction theorem is empty. A Cartier divisor of degree zero on this ray descends. The same holds for real Cartier classes up to real linear equivalence, by taking rational solutions spanning the kernel of the single rational equation of this ray in a finite presentation. At the next step use the preceding threshold times the transform of \(C\) as upper scaling divisor. The supporting adjoint pulls back from the wall by the descent just proved. Thus its lc property and nefness over \(U\) are preserved after the step.

Every negative ray used here is negative also for a klt perturbation, obtained by lowering the boundary by a sufficiently small proportion using klt of the underlying variety, followed by sufficiently close rational approximation. Each birational step can thus be taken as a rationally factorial klt step. In a divisorial contraction the exceptional prime has negative degree on the contracted ray by negativity, so contains every contracted curve and is unique. Subtracting a rational multiple of it from a strict transform to kill that degree and descending proves rational factoriality downstairs. For a flip use \href{https://arxiv.org/pdf/math/0610203v2\#page=10}{BCHM, Corollary 1.4.1}. On the new side every Weil divisor is the transform of a rational Cartier divisor on the old side. There the latter is the sum over the rationals of a descended class and a multiple of the rational klt adjoint, giving rational Cartierness of the transform. The original real adjoint transforms into an ample direction over the wall, since it differs from a positive multiple of that klt adjoint by a descended class. The ambient variety stays klt by the klt comparison and effectivity of the transformed perturbation. The full lc comparison follows by negativity for the original adjoint. Pseudo-effectivity excludes a fibre type step.

By \href{https://arxiv.org/pdf/1906.00769v4\#page=11}{HH, Theorem 2.14} this actual program terminates, since the source is rationally factorial lc with klt underlying variety and a log minimal model exists over \(U\) by \hyperref[res:i7-relative-good]{Lemma~\ref*{res:i7-relative-good}}. Its nef end \(M\) is also semiample over \(U\). Indeed compare the pulled adjoints of \(M\) and of the good model \(Y\) on one common graph. Each differs from the initial pullback by an effective error exceptional over its own target. The pullback from \(Y\) minus that from \(M\) has nonpositive pushforward and is nef over \(M\), and the opposite difference has these properties over \(Y\). Negativity in both directions gives equality. Semiampleness descends to \(M\), since the common semiample contraction is constant on connected fibres over \(M\) by numerical triviality there, and hence factors through \(M\) by the graph test and normality. Push the pullback expression and its real principal terms down to \(M\). Thus \(M\) gives a strict mark without extractions.
\end{proof}

\subsection{LC3. The lc inequalities on the target}\label{BG-chap-lc-geography-lc3.-the-lc-inequalities-on-the-target}

\begin{lemma}[Strict increase over the inverse exceptional locus]\label{res:i7-lc-step}
At a negative step of the program in \hyperref[BG-chap-lc-geography-lc2.-the-central-program]{LC2}, every divisorial order whose centre on the \textbf{new} side lies in the inverse exceptional locus has strictly larger log discrepancy.
\end{lemma}
\begin{proof}
For a divisorial contraction the difference of pullbacks is a strictly positive multiple of the exceptional divisor. The inverse image of the exceptional centre is contained in that divisor. Indeed each closed point in that inverse image lies on a contracted curve by connectedness and the local finite birational test over a normal target. All contracted curves lie in the exceptional divisor by its negative intersection on the ray. The closed-point test suffices for containment by density.

For a flip over \(Z\) work over a suitable affine open of \(Z\) and write \(p,q\) for the graph projections to the old and new models. First take a rational Cartier degree \(L_+\) ample over the wall on the new model and strictly negative in its transform \(L_-\) on the old side, for example the rational perturbation of \hyperref[BG-chap-lc-geography-lc2.-the-central-program]{LC2}. Choose a member \(G_+\) of a sufficiently divisible multiple \(mL_+\) missing the generic centre of the order on the new side. Then \[
                        m(p^*L_--q^*L_+)=p^*G_--q^*G_+
\] with \(G_-\) its effective strict transform. The latter contains every contracted curve by negative degree. Both small contractions have the same exceptional image on the wall, since over any open where one is an isomorphism the other is a small projective birational morphism to a rationally factorial variety, hence is itself an isomorphism. In fact a relatively ample Cartier degree in such a small morphism is the pullback of a rational Cartier degree. Each closed point of the old inverse image of this exceptional image lies on a contracted curve by connectedness and projectivity. Its closed points suffice to test containment in the support of the strict transform. Thus the displayed difference is strictly positive at the chosen order. The same holds for the original real adjoint by positive proportionality and descent of the remainder. This also checks strictness on contracted source primes in \hyperref[BG-chap-lc-geography-lc2.-the-central-program]{LC2}.
\end{proof}

\begin{lemma}[Persistence of log canonicity on the central model]\label{res:i7-lc-nearby}
Fix \(b_0\in\mathcal E\) and the program of \hyperref[res:i7-lc-scaling]{Lemma~\ref*{res:i7-lc-scaling}} at \(b_0\). On a relative neighbourhood of \(b_0\) in \(\mathcal P\) the transformed pairs on \(M\) remain lc and the graph difference stays strictly positive at every contracted source prime.
\end{lemma}
\begin{proof}
By \hyperref[res:i7-lc-step]{Lemma~\ref*{res:i7-lc-step}}, every order of log discrepancy zero on \(M\) at \(b_0\) has its generic centre in the common isomorphism locus of the program, by following the steps backwards and using nonnegativity of all source discrepancies. In particular at each such order the discrepancy for the \textbf{transformed family} equals the original discrepancy for every parameter. On a fixed log resolution of the union of the target supports, all zero inequalities at the central parameter persist by this observation. The finitely many strict inequalities persist in a relative neighbourhood by continuity. Thus the transformed pairs remain lc on a sufficiently small rational box in the parameter polytope, with contracted-prime strictness still holding there.
\end{proof}

\subsection{LC4. The finite cells}\label{BG-chap-lc-geography-lc4.-the-finite-cells}

Use the parameter induction of \hyperref[BG-chap-geography-finite-cover-by-parameter-induction]{§I.2.22} simultaneously over all projective bases. \hyperref[BG-chap-lc-geography-lc2.-the-central-program]{LC2}, specifically \hyperref[res:i7-lc-scaling]{Lemma~\ref*{res:i7-lc-scaling}}, settles a point. At an eligible centre \(b_0\), take its strict mark \(X\dashrightarrow M\) with semiample map \(r:M\to Z\). By \hyperref[BG-chap-lc-geography-lc3.-the-lc-inequalities-on-the-target]{LC3} and \hyperref[res:i7-lc-nearby]{Lemma~\ref*{res:i7-lc-nearby}}, choose a small closed rational polytope \(\mathcal P_1\subseteq\mathcal P\) containing a relative neighbourhood of \(b_0\) on which the transforms remain lc and strict at the contracted primes. The underlying \(M\) is rationally factorial klt.

The descent box there gives a rational \(\mathcal P_0\subseteq\mathcal P_1\) through \(b_0\) with \(D_M(c)\sim_{\mathbb R}r^*H_c\), \(H_c\) ample over \(U\), and rational vertex witnesses. Indeed fix the principal and Cartier lists for the central expression, absorb base terms in \(H_c\) and project the rational coefficient equations in small boxes preserving ampleness. The contracted-prime test gives \hyperref[formula:LC1]{(LC1)} by negativity over the source.

\begin{lemma}[Joining the descent polytope to the facet cells]\label{res:i7-lc-facet}
With the preceding descent polytopes and strict central mark, assume the induction hypothesis in smaller parameter dimension over all projective bases. For each facet of \(\mathcal P_1\) not containing \(b_0\), apply induction to the transformed family on \(M\) over \(Z\). Each resulting cell \(\mathcal C\) carries a weak mark \(M\dashrightarrow V\) over \(Z\), with map \(r_V:V\to Z\). For \(c\in\mathcal P_0\) the graph difference on this second map is zero by the common pullback. For a common small rational \(0<\lambda<1\), the composite is a weak mark over \(U\) on \[
           \operatorname{conv}\big(\mathcal P_0\ \cup\
                          ((1-\lambda)\mathcal P_0+\lambda\mathcal C)\big).
\] For \(c\in\mathcal P_0\), \(v\in\mathcal C\) and \(0<t\le\lambda\), the composite is strict at \((1-t)c+tv\) if the second mark is strict at \(v\).
\end{lemma}
\begin{proof}
For each pair of vertices \(c,v\) use \[
                    (1-\lambda)r_V^*H_c+\lambda D_V(v).
\] The second term comes from an ample degree over \(Z\) on its semiample image. A large pullback of \(H_c\) gives ampleness over \(U\), uniformly for the finitely many pairs. Use convexity. Every point of this hull is \((1-t)c+tv\) with \(c\in\mathcal P_0,\ v\in\mathcal C,\ 0\le t\le\lambda\). There the differences at primes lost first are strictly positive plus a nonnegative contribution. At primes lost second they are \(t\) times the second differences at \(v\). The total difference is exceptional over \(V\) and anti-nef over \(X\) by final nefness. Thus the source-prime tests and negativity give \hyperref[formula:LC1]{(LC1)}, strict for \(t>0\) if the second mark is strict at \(v\). Keep \(\mathcal P_0\) with its own strict mark.
\end{proof}

For eligible \(b\ne b_0\) nearby, extend the segment to its first exit \(v\) on a facet not containing \(b_0\). Positive distances to those facets give \(b=(1-t)b_0+tv\), \(0<t\le\lambda\). By \hyperref[BG-chap-lc-geography-lc2.-the-central-program]{LC2} and HH, Lemma 2.10, take an effective representative of \(D(b)\) up to base twists and real principal terms. Push it to \(M\). Since \(D_M(b_0)\) is trivial over \(Z\), \(D_M(v)\) is pseudo-effective there. Induction gives a strict cell at \(v\), hence a strict mark at \(b\) by \hyperref[res:i7-lc-facet]{Lemma~\ref*{res:i7-lc-facet}}. These cells cover a neighbourhood in \(\mathcal E\) and are eligible by \hyperref[formula:LC1]{(LC1)}. Compactness gives the finite cover and convexity gives rational polyhedrality.

\subsection{LC5. Spreading the absolute calculations}\label{BG-chap-lc-geography-lc5.-spreading-the-absolute-calculations}

\begin{proposition}[Specialization of lc cells and their ample images]\label{res:i7-lc-spread}
Assume (GM0) and take \(U\) a point in \hyperref[res:i7-lc-cells]{Proposition~\ref*{res:i7-lc-cells}}. Consider finite-type families over integer schemes of smooth projective geometrically integral \(X\) with a rational affine family \(B(b)\) as in \hyperref[BG-chap-lc-geography-lc1.-statement-and-scope]{LC1} in a fixed compact rational polytope. The finitely many support divisors are marked. Restrict to selected geometric points where the whole family is lc. The same argument works with finitely many polytopes. One may first take bounded smooth presentations and impose this test there. After finite stratification and finite dominant changes, excluding finitely many residue characteristics, the following hold on the surviving selected diagrams.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The eligible locus of the original box equals the characteristic-zero generic eligible locus on the stratum. Its finite weak cells and the semiample vertex comparisons with effective exceptional errors compute on the selected fibres. This asserts neither rational factoriality nor a singularity type for the specialized weak models.
\item
  For every eligible rational parameter the normal Proj of a divisible Veronese of its complete section ring occurs in a bounded family, with the rational map in the indicated field. This includes non-big parameters. The ring Veronese may depend on the parameter. The very ample classes used to bound the images need not be multiples of the tested class by any uniform factor.
\end{enumerate}
\end{proposition}
\begin{proof}

As in \hyperref[BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor]{Z4}, work on a horizontal geometric generic diagram. Resolve the union of supports and spread the smooth model, birational open, SNC charts, marked and exceptional components with image dimensions, and all rational vertex discrepancies in a common relative canonical frame. Thus the resolution tests the vertices on a dense open after finite cover. Any failure of lc at a generic vertex would persist at selected points.

On this generic diagram enlarge the box to \[B(b)+uA,\qquad (b,u)\in\mathcal P\times[0,1/2],\tag{LC2}\label{formula:LC2}\] with \(A\) a general member of a sufficiently large very ample system. Take it transverse on the fixed resolution, by Bertini for the pulled system there and on its strata. This preserves log canonicity throughout the box. Take the system sufficiently positive that at a fixed rational \(b_*\) the adjoint at \((b_*,1/2)\) is ample. Spread this member, its ampleness, and the latter ample test.

Embed the geometric generic field in \(\mathbb C\) and apply \hyperref[BG-chap-lc-geography-lc1.-statement-and-scope]{LC1} to \hyperref[formula:LC2]{(LC2)}. At rational vertices rationalize the semiample presentations on their fixed Cartier and principal lists inside the ample cone, as in Geography \hyperref[BG-chap-geography-scope-of-the-implication]{§I.2.21}. Spread these data by \hyperref[BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor]{Z4}, keeping the Stein maps for every nonempty vertex subset. The exceptional errors are over the birational weak models, so their pushforward computes sections even when the product Stein map drops dimension. A positive weighting on any such subset gives an ample class on its Stein target by finite pullback from the product image. This gives the asserted bounded Proj for rational eligible parameters, preserves the absence of extractions on birational outputs and preserves eligibility and bigness of every generic eligible parameter. No uniform Cartier index on the specialized weak models is used.

The segment argument of \hyperref[BG-chap-support-u2.-signed-supports]{U2} from \((b_*,1/2)\) excludes bigness outside the generic eligible locus. If \((b,0)\) is eligible on a selected fibre, \((b,u)\) is big there for \(0<u\le1/2\), hence generically eligible. Closedness gives generic eligibility of \((b,0)\). Intersect the cells with \(u=0\). The induction on complements and cutoffs is that of \hyperref[BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor]{Z4}.
\end{proof}

For a signed principal marking \(K_R+\Psi^+\sim_{\mathbb Q}N\), \(N\ge0\), on a fixed log resolution, use only perturbations in the lc polytope. Adding an effective direction through the generic point of a coefficient-one stratum can violate this hypothesis.

\par\bigskip

\topic{20--24}{Retaining a prescribed zero place}
\subsection{RA1. Data for one restriction}\label{BG-chap-saturation-ra1.-data-for-one-restriction}\label{BG-chap-saturation}\label{group-D.3}

The construction in \hyperref[BG-chap-saturation-ra2.-proof-by-perturbing-on-the-smooth-display]{RA2} uses the finite lc comparison of \hyperref[BG-chap-lc-geography-lc1.-statement-and-scope]{LC1--5} under (GM0). \hyperref[BG-chap-saturation-ra3.-restricting-the-comparison]{RA3} restricts a given comparison and is independent of this construction. We work with projective varieties over an algebraically closed field in the indicated large characteristic. The same calculation on split geometric diagrams will be used separately over function fields. A \textbf{bounded} marked diagram in this argument includes the signed principal tensor, its SNC resolution and graph, and any listed divisors and morphisms, as in \hyperref[BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor]{Z4}. It need not bound the coefficients in a nonnegative sum of listed generated divisors.

\begin{proposition}[Equality at prescribed coefficient-one primes]\label{res:i7-retention}
Over an algebraically closed ground field of sufficiently large characteristic fix one function field with an lc marking given by a rational tensor of fixed order \(n\). Suppose the following data are given.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A bounded normal projective model \(C\) has effective trace \(\Gamma\). Thus \(n(K_C+\Gamma)\sim 0\) in the specified frame. A semiample rational Cartier divisor \(P\) on \(C\) is, up to rational linear equivalence, a nonnegative rational combination of a bounded list of generated Cartier classes.
\item
  A normal projective model \(Y\) has effective trace \(\Sigma\). A semiample rational Cartier divisor \(Q\) on \(Y\) satisfies \[0\le P-Q,\qquad P(v)=Q(v)
                  \quad(v\text{ a prime of }Y,\ \Sigma(v)=0).\tag{RA1}\label{formula:RA1}\] The first inequality is on a common graph, with pullbacks in a common frame. We call such a prime \textbf{unmarked}. We do not assume \(P\) or \(Q\) big.
\item
  A prime \(E\) of coefficient one on \(Y\) occurs on the bounded smooth marked resolution \(R\to C\), as a specified member of its floor. No bound is given for the map to \(Y\).
\end{enumerate}

Under (GM0) there is a bounded normal projective model \(C'\) with effective trace retaining \(E\), and a semiample rational Cartier \(P'\), again a nonnegative sum of bounded generated classes up to rational linear equivalence, with \[Q\le P'\le P,\qquad P'(E)=Q(E).\tag{RA2}\label{formula:RA2}\] Unmarked equalities thus persist. We can impose equality simultaneously at finitely many specified primes of \(Y\) displayed on the bounded floor.
\end{proposition}
\begin{proof}
The perturbation and the limiting comparison are given by \hyperref[res:i7-floor-separation]{Lemma~\ref*{res:i7-floor-separation}} and \hyperref[res:i7-floor-limit]{Lemma~\ref*{res:i7-floor-limit}} in \hyperref[BG-chap-saturation-ra2.-proof-by-perturbing-on-the-smooth-display]{RA2}, using \hyperref[res:i7-lc-spread]{Proposition~\ref*{res:i7-lc-spread}}.
\end{proof}

\subsection{RA2. Proof by perturbing on the smooth display}\label{BG-chap-saturation-ra2.-proof-by-perturbing-on-the-smooth-display}

\begin{lemma}[Perturbation separating the prescribed floors]\label{res:i7-floor-separation}
Under the hypotheses of \hyperref[res:i7-retention]{Proposition~\ref*{res:i7-retention}} one can choose \(\lambda>0\) rational so the boundaries defining \hyperref[formula:RA4]{(RA4)} lie in a fixed lc box for \(0\le s\le1\). For rational \(0<s\le1\) the adjoint is big and its sufficiently divisible systems separate a neighbourhood of the generic point of each prescribed \(E_j\).
\end{lemma}
\begin{proof}
On \(R\) write \(\Psi=\Psi^+-N\) for the signed marking with \(\Psi^+,N\) effective and sharing no prime component. Thus \(N\) is exceptional over \(C\). Write \(Q_R\) for the trace of the Cartier pullback from \(Y\), and \(P_R\) for the pullback from \(C\). For the specified primes \(E_j\) put \[\begin{aligned}
      c_j&=P_R(E_j)-Q_R(E_j)\ge0,\\
      U&=P_R-\sum_j c_j E_j,\qquad Q_R\le U\le P_R.
 \end{aligned}\tag{RA3}\label{formula:RA3}\] Use a common rational principal change of \(P,Q\) to represent \(P_R\) by nonnegative coefficients on fixed general generated members. Such a change has no effect on the differences. One can take the members on the geometric generic diagrams, general with respect to the SNC marking and one another, and spread. A trivial summand can just be omitted. Include a general very ample member \(L\) on \(R\). Use a small rational box at \(\Psi^+\) with the indicated additions of members and decreases of floor coefficients. On the geometric generic points the box is log canonical by Bertini on the strata. All coefficients at its centre, including those of \(N\), are fixed on each bounded diagram. Choose a rational \(\lambda>0\), depending on the individual expressions, so that for \(0\le s\le1\) the boundaries \[
                    \Psi^++\lambda(U+s L)
\] are in this box. In the principal frame their adjoints are equivalent to \[D_s=N+\lambda(U+sL).\tag{RA4}\label{formula:RA4}\] For rational \(s>0\) these are big. Indeed after clearing denominators their systems contain sums of sections from \(Q\) and \(\lambda sL\) with an effective error on \(R\). More precisely, pulling a general member from \(Y\) and taking its trace on \(R\) gives a member of the corresponding system of \(Q_R\). For any \(E_j\) a member can be chosen with zero order there, by generation at its centre on \(Y\). The error \(N+\lambda(U-Q_R)\) has zero order at all the \(E_j\). Thus the systems separate a neighbourhood of the generic point of each \(E_j\) by the very ample factor. This argument uses actual rational functions in the common field.
\end{proof}

\begin{lemma}[The limiting degree on one Stein target]\label{res:i7-floor-limit}
For the perturbation of \hyperref[res:i7-floor-separation]{Lemma~\ref*{res:i7-floor-separation}}, along a rational sequence \(s\downarrow0\) the comparison \hyperref[formula:RA5]{(RA5)} uses one birational Stein target \(C'\) retaining the \(E_j\). The degree \(M_0\) descends to it, satisfies \(Q\le M_0\le P\) on graphs and agrees with \(Q\) at every \(E_j\). The components of \(N\) are contracted.
\end{lemma}
\begin{proof}
By \hyperref[BG-chap-lc-geography-lc5.-spreading-the-absolute-calculations]{LC5} each positive rational \(s\le1\) gives a generically eligible parameter. Triangulate each weak cell using only its vertices and take a sequence of rational \(s\downarrow0\) in one relative simplex interior. On the common graph to its weak model and the product Stein target \(C'\) of the positive vertex contractions write \[D_s=\lambda M_s+F_s.\tag{RA5}\label{formula:RA5}\] Here \(M_s\) is pulled from the sum of vertex classes with barycentric weights divided by \(\lambda\), incorporating the principal changes of frame. The effective error \(F_s\), exceptional over the weak model, is fixed in divisible grades. All maps and error supports belong to the finite diagrams. The equality extends affinely to \(s=0\). Each vertex line pulls back from its factor to the same product Stein target, so \(M_0\) still descends even as weights vanish. For \(s>0\) in the sequence the map to \(C'\) is birational by bigness, extracts no prime as a weak contraction followed by a birational morphism, and retains the \(E_j\) by \hyperref[res:i7-floor-separation]{Lemma~\ref*{res:i7-floor-separation}}.

For each \(s\) of the sequence we have \[
                           M_s\ \ge\ Q+sL
\] on every common graph. Indeed at any given order choose generated members from \(Q,L\) simultaneously avoiding its centres. Their sum gives a section on \(R\) in the cleared degree of \hyperref[formula:RA4]{(RA4)} by \hyperref[formula:RA3]{(RA3)}. For its function \(f\) in degree \(m\), at the given order \(w\) this says \[mF_s(w)\le mD_s(w)+w(f)=mD_s(w)-m\lambda(Q+sL)(w).\] The inequality is fixedness in \hyperref[formula:RA5]{(RA5)} and the equality is avoidance. Passing to the limit gives \(M_0\ge Q\).

By \hyperref[formula:RA3]{(RA3)}--\hyperref[formula:RA5]{(RA5)}, \(M_0\le N/\lambda+P_R\). Since \(N\) is exceptional over \(C\), sections of divisible multiples of \(M_0\) pass the prime tests for \(P\) there. Avoiding each centre in turn by generation gives \(M_0\le P\) on graphs. At \(E_j\), \(M_0(E_j)\le U(E_j)=Q(E_j)\), giving \hyperref[formula:RA2]{(RA2)} with \(P'=M_0\). At each component of \(N\) we have \(U=P_R\) in coefficient, so \(F_0\ge N\) there by \(M_0\le P\). These components persist in \(F_s\) for small \(s\). They disappear from \(C'\), whose trace is thus effective and lc with the original principal relation. Undo the common principal change.

The ample direction is fixed on the bounded resolution. No prime cutoff depends on \(c_j,\lambda,s\) or the periods of the rational frames.
\end{proof}

\subsection{RA3. Restricting the comparison}\label{BG-chap-saturation-ra3.-restricting-the-comparison}

\begin{lemma}[Restriction of a comparison to a retained floor]\label{res:i7-restriction}
Take the two models of items 1 and 2 of \hyperref[BG-chap-saturation-ra1.-data-for-one-restriction]{RA1} with \(C',P'\) in place of \(C,P\). Assume the comparison \hyperref[formula:RA1]{(RA1)} for these degrees and equality also at \(E\), a floor on \(Y\) retained as a prime on \(C'\). We need no upper bound by the original \(P\). Suppose \(Y\) is rationally factorial and \((Y,\Sigma)\) dlt with the usual plt restriction after lowering the other floors. Thus the specified \(E\) is normal by \hyperref[formula:D2]{(D2)}. Let \(T'\) be the normalization of its image prime on \(C'\). Then \(T'\), with the residue marking \(\Theta'\) and the restriction of \(P'\), again satisfies item 1 of \hyperref[BG-chap-saturation-ra1.-data-for-one-restriction]{RA1}. The model \(E\) with its dlt adjunction \(\Theta\) and the restriction of \(Q\) satisfies item 2 for this new comparison. The field is \(k(E)\), with no passage to a finite extension.
\end{lemma}
\begin{proof}

Restriction of a rational Cartier degree at a prime uses a rational frame of order zero in a sufficiently divisible grade. For comparing two degrees with the same coefficient at the prime, make the same change. The maps of the restricted models are compared on the strict transform of that prime in a common resolution.

We verify effectivity on \(T'\) without a rational factoriality assumption on \(C'\). In fact on any normal variety carrying an effective principal lc marking, the logarithmic residue tensor at a coefficient-one prime has effective boundary on the normalization. It suffices to work at a codimension-two point of the variety, where its local ring is Cohen--Macaulay of dimension two by normality. Denote the local reduced prime by \(D\), its ideal by \(I\), its normalization by \(\nu\), and the ambient dualizing module by \(\omega\). Dualizing its ideal sequence gives a surjection \[
              {\rm Hom}(I,\omega)=\omega(D)\longrightarrow\omega_D.
\] This is ordinary residue at the generic point, using the compatible canonical modules. The one-dimensional local domain of \(D\) is Cohen--Macaulay. Finite duality embeds \(\nu_*\omega_{D^\nu}\) in \(\omega_D\) by evaluation at one, injective by torsion freeness and generic equality. At any chosen point of \(D^\nu\) above the closed point, take a local canonical section which generates there, using the finite semilocal ring, and lift its image by the surjection to \(\alpha\). If \(\xi\) is the given tensor, then \(\alpha^{\otimes n}/\xi\) is regular on the ambient normal local ring by the prime tests. Its restriction to \(D^\nu\) is regular. Generically it equals the quotient of the residue tensors. Since the numerator on \(D^\nu\) generates at the chosen point, the residue of \(\xi\) has nonpositive order there. This proves effectivity, including at a conductor. The canonical modules used here can be taken as the top nonzero canonical cohomology sheaves for the ground-field dualizing complexes, localized with the corresponding dimension shifts. The maps agree with the indicated differential residues on the smooth dense open.

The SNC comparison gives sub-lc for the residue tensor on a resolution and hence lc on \(T'\). In detail the pullback of the tensor to any common log resolution has boundary the signed crepant marking. Near the strict transform of \(E\), its residue has boundary the restriction of the remaining SNC components, all with coefficients at most one. This is a log smooth sub-lc presentation, and pushforward to \(T'\) is the tensor just tested. Its order is \(n\) in the principal expression. Normalization, resolution and the restrictions of the finitely many generated classes belong to the bounded diagrams. These can all be chosen on the horizontal geometric generic points and spread with their birational opens, normal fibres, finite maps and marked equations. The standard horizontal induction of \hyperref[BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor]{Z4} suffices.

For the inequality on \(E\), put \(D_Y=(P'-Q)_Y\), an effective rational Cartier divisor supported on \({\rm Supp}\,\Sigma\) and avoiding \(E\) as a component. On a common graph with map \(b\) to \(Y\), \[0\le P'-Q\le b^*D_Y.\tag{RA6}\label{formula:RA6}\] Indeed \(P'-Q-b^*D_Y\) has zero pushforward and is nef over \(Y\), so the upper bound follows by negativity. Since the coefficients at \(E\) vanish, restrict both inequalities there. Every prime of \(E\) with positive order of \(D_Y|_E\) belongs to \({\rm Supp}\,\Theta\). To see this, \(D_Y\le c(\Sigma-E)\) for some \(c\ge0\) and \((\Sigma-E)|_E\le\Theta\) by the effective bare different. The latter also follows by the preceding local argument for the bare pair, replacing the tensor locally by a generator of a divisible principal relation. Thus \hyperref[formula:RA1]{(RA1)} holds on the residue field.
\end{proof}

For any finite collection of bounded diagrams one can display all the zero places on a subsequent klt or plt presentation \textbf{when there are finitely many zero places}. On a bounded signed SNC resolution, every zero place is monomial in the coefficient-one parameters by the monomial test in the proof of \hyperref[res:i7-original-primes]{Lemma~\ref*{res:i7-original-primes}} in \hyperref[BG-chap-poles-p5.-which-original-primes-can-escape-the-bare-test]{P5}. If two such components meet there are infinitely many distinct zero places. Otherwise the displayed list is complete. This verifies the availability of the next selected divisor in the finite case. It gives no such assertion for an unbounded subdivision when floors meet.

\subsection{RA4. The klt case, including degrees of smaller numerical dimension}\label{BG-chap-saturation-ra4.-the-klt-case-including-degrees-of-smaller-numerical-dimension}

\begin{proposition}[Exact recovery of a semiample degree in the klt case]\label{res:i7-klt-equality}
Assume (GM0) and items 1 and 2 of \hyperref[BG-chap-saturation-ra1.-data-for-one-restriction]{RA1} in the indicated large characteristic. If \((Y,\Sigma)\) is klt, a bounded model \(C'\) with effective trace and a semiample degree \(P'\) as in item 1 can be chosen with \(P'=Q\) on common graphs. The Stein contraction is recovered also for non-big \(Q\).
\end{proposition}
\begin{proof}
We record the klt consequence of \hyperref[BG-chap-saturation-ra1.-data-for-one-restriction]{RA1--3}. One may put any finite list of \textbf{positive} coefficients on the bounded signed display into \hyperref[formula:RA3]{(RA3)}, provided they are primes of \(Y\). The proof decreases them inside the box and uses only that the primes are not components of \(N\). It does not need coefficient one until restriction. Suppose now \((Y,\Sigma)\) is klt. Display every exceptional order of discrepancy at most one on the bounded diagram as in \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2}, here for the signed klt marking. The positive log discrepancies of the SNC marking are at least \(1/n\). A centre of codimension at least two with discrepancy at most one must be a stratum of positive coefficients with bounded parameter orders, by the calculation of \hyperref[BG-chap-poles-p5.-which-original-primes-can-escape-the-bare-test]{P5} applied just to its positive components. In fact a centre strictly smaller than the stratum costs at least one in addition to the positive weight sum. A centre contained in none of these components has discrepancy at least its codimension. Repeated stratum blowups give the required list. In particular \textbf{every marked prime of \(Y\)} occurs on this bounded diagram. Use the whole list of those marked primes of \(Y\) in \hyperref[formula:RA3]{(RA3)}. By \hyperref[formula:RA2]{(RA2)} and equality at unmarked primes, \(P'-Q\) is effective and exceptional over \(Y\), nef over \(Y\). Hence \[P'=Q\tag{RA7}\label{formula:RA7}\] on graphs. If the list is empty the same conclusion already follows from \(P,Q\). This recovers the semiample contraction of the actual degree, including its Stein image when it has positive fibre dimension.

Apply the product construction of \hyperref[BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor]{Z4} to all subsets of the generated lists on the bounded normal \(C'\), retaining the Stein targets, their finite maps and geometric generic fibre integrality. The positive subset determines the contraction, birational for a big degree. By \hyperref[formula:RA7]{(RA7)} the divisible systems agree on a common graph, so the contractions from \(Y\) and \(C'\) coincide in the actual fields.
\end{proof}

\begin{corollary}[Vanishing for the rounded degree on the Stein image]\label{res:i7-rounded-vanishing}
In \hyperref[res:i7-klt-equality]{Proposition~\ref*{res:i7-klt-equality}} let \(h:Y\to T\) denote the contraction of \(Q\) and suppose \[Q=h^*A,\qquad A\text{ ample rational Cartier},\qquad
                  \{Q\}\le\Sigma .\tag{RA8}\label{formula:RA8}\] An integral principal change of \(Q\) giving this expression is harmless. Then under the characteristic-zero canonical bundle formula in \hyperref[BG-chap-saturation-ra5.-the-base-of-a-bounded-klt-diagram]{RA5}, the bounded-model lifting and rounded comparisons of \hyperref[BG-chap-vanishing]{Vanishing} and the inputs of \hyperref[BG-chap-saturation-ra1.-data-for-one-restriction]{RA1}, \[H^{>0}(T,\lfloor A\rfloor)=0.\tag{RA9}\label{formula:RA9}\] No Fano type condition on \(T\) is required.
\end{corollary}
\begin{proof}

If \(T\) is a point there is nothing to show. In the birational case \(\Sigma_T=h_*\Sigma\) is also the pushforward of the bounded marking on \(C'\) by the same tensor, hence bounded by the retained maps. It is effective klt, has the fixed principal index and dominates \(\{A\}\) by the prime tests. For the remaining case the bounded morphism \(C'\to T\) has an effective klt principal marking of index \(n\), the crepant trace of the original tensor. It has regular generic extension by the preceding diagrams. Write \(\mathbf B\) for its discriminant defined by the lc thresholds of the base primes. The thresholds can equally be computed on \(Y\) since the tensor and base subfield are unchanged. At a prime \(D\) of \(T\) choose a prime \(w\) over it on \(Y\), with multiplicity \(e\). Such a prime exists by base change to the DVR of \(D\) and the principal ideal theorem. One obtains \[\{A\}_D\le \frac{e-1+\{Q\}_w}{e}
              \le \frac{e-1+\Sigma_w}{e}\le \mathbf B(D).\tag{RA10}\label{formula:RA10}\] The first inequality uses \(\lfloor e\{A\}_D\rfloor\le e-1\). This calculation requires no rounding control on primes added by changing to \(C'\). For the boundary on \(T\) use \hyperref[res:i7-klt-base]{Lemma~\ref*{res:i7-klt-base}}. The deduction of \hyperref[formula:RA9]{(RA9)} in both cases follows its proof in \hyperref[BG-chap-saturation-ra5.-the-base-of-a-bounded-klt-diagram]{RA5}.
\end{proof}

\subsection{RA5. The base of a bounded klt diagram}\label{BG-chap-saturation-ra5.-the-base-of-a-bounded-klt-diagram}

\begin{lemma}[A bounded klt boundary dominating the discriminant]\label{res:i7-klt-base}
Take the bounded contraction \(C'\to T\) of positive relative dimension in \hyperref[BG-chap-saturation-ra4.-the-klt-case-including-degrees-of-smaller-numerical-dimension]{RA4}, with regular generic extension and effective klt principal marking of index \(n\). Let \(\mathbf B\) be its discriminant. Under the characteristic-zero canonical bundle formula below one has a bounded marked presentation of an effective klt boundary \(\Sigma_T\ge\mathbf B_T\) with a bounded principal index for \(K_T+\Sigma_T\).
\end{lemma}
\begin{proof}
We include the proof because the effective rational representative from \hyperref[formula:D4]{(D4)} has no specified period.

On each horizontal geometric generic diagram the bounded tensor is klt by the spread SNC tests and the map is a contraction. In positive relative dimension pass as in \hyperref[BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor]{Z4} to \(\mathbb C\). Apply Bakker--Filipazzi--Mauri--Tsimerman, \href{https://arxiv.org/pdf/2508.19215v2\#page=4}{arXiv:2508.19215v2}, Theorem 1.5, Definitions 6.18, 6.20--6.21, Theorem 6.28 and Remarks 6.19, 6.22, 6.30 (pp.~4, 42, 44). Equivalently use \href{https://arxiv.org/pdf/2611.12744v1\#page=42}{Hu--Liu--Shen, Corollary~5.10 and the proof of Corollary~5.11}. The adjoint is rationally trivial and the effective klt generic boundary gives rank one as in Complements \hyperref[BG-chap-complements-a-finite-collection-of-compact-families]{§I.5.8.1}. On a high smooth projective base the moduli part is semiample with compatible pullbacks. Use the normalized main component there with crepant trace. The generic pair is unchanged, and the formula gives a rationally trivial sum of canonical, discriminant and moduli divisors by the projection formula for the contraction. Resolve the signed discriminant, whose coefficients are below one by klt and the threshold test. On refinement any new support is exceptional. Add a general member of a sufficiently divisible free multiple of the moduli part divided by that multiple. By Bertini on the strata the result is sub-klt with rationally trivial adjoint. Its pushforward dominates the discriminant on \(T\), effective by prime testing, and is klt by the common principal frame. Retain this boundary, index, equations and klt tests.

For the discriminant comparison spread a marked resolution of \(C'\), smooth with relatively SNC signed marking over a dense smooth base open by generic smoothness on strata and properness. After specialization each base prime meeting that open has threshold one by the relative SNC test on a local parameter. Near the generic point of each divisorial component of the complement resolve also its local equation. Retain the orders, signed coefficients and components dominating the prime. The threshold is the minimum of discrepancy divided by positive multiplicity on this list. Spread the identities and SNC tests over the parameter schemes and preserve the geometric components and image dimensions over each base. This keeps the minima and prevents extra divisorial components of the complement. Finish by the induction of \hyperref[BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor]{Z4}.
\end{proof}

\emph{Conclusion of the proof of \hyperref[res:i7-rounded-vanishing]{Corollary~\ref*{res:i7-rounded-vanishing}}.} We now have the bounded klt \((T,\Sigma_T)\) with \(\{A\}\le\Sigma_T\), in both cases of \hyperref[BG-chap-saturation-ra4.-the-klt-case-including-degrees-of-smaller-numerical-dimension]{RA4}. Write \(L=A-(K_T+\Sigma_T)\). Then \[
                 \lfloor A\rfloor=K_T+\lceil L\rceil,\qquad
                  \lceil L\rceil-L=\Sigma_T-\{A\}.
\] The marked lifting argument of \hyperref[BG-chap-vanishing-vanishing-on-bounded-targets]{§I.6.11} gives \hyperref[formula:RA9]{(RA9)}. In the birational case the nonfactorial ceiling comparison of Vanishing \hyperref[BG-chap-vanishing-changing-a-big-test-on-a-klt-calabiyau-boundary]{§I.3.8} applied to \(L\) and \(h^*L\) gives the same cohomology on \(Y\) for \(\lfloor Q\rfloor\). Indeed \(h^*L=Q-(K_Y+\Sigma)\) in the common principal frame. Its ceiling correction is \(\Sigma-\{Q\}\), so \(K_Y+\lceil h^*L\rceil=\lfloor Q\rfloor\). We make no analogous higher-image claim for \(Y\to T\) when its generic fibre is positive dimensional.

\topic{25--35}{The relative Picard scheme and translation}
\subsection{RP1. The target}\label{BG-chap-dfield-relative-picard-rp1.-the-target}\label{BG-chap-dfield-relative-picard}

\begin{proposition}[Néron--Severi kernel and cohomology restriction]\label{res:i7-picard}
Use the conventions on bounded marked diagrams of \hyperref[BG-chap-support-u1.-the-additional-characteristic-zero-premise]{Support U1--3} and the allowed characteristic-zero input (GM0). Work at selected algebraically closed field points \(k\) of finitely many finite-type parameter spaces over the integers, after finite stratifications and finite dominant changes. Let \[
 r:R\longrightarrow T,\qquad \Psi=\Psi^+-N,\qquad n(K_R+\Psi)\sim0
\] be a bounded marked diagram. Here \(R\) is smooth projective integral, \(T\) normal projective integral, \(r\) surjective with geometrically integral smooth generic fibre, and the signed rational marking has SNC support with every coefficient strictly below one. We fix \(n\). A bounded effective ample rational Cartier divisor \(D\) on \(T\) is marked, including a fixed generated Cartier multiple, taken very ample after enlargement. The case \(T\) a point uses \(D=0\). For \(T\) of positive dimension the smoothness hypothesis on the generic fibre can be arranged on bounded diagrams with geometrically integral generic fibre. Spread generic smoothness and properness from the horizontal characteristic-zero generic points and repeat over the complements.

At each selected input suppose there is a projective normal model \(Y\) in this field with effective trace \(\Theta\) of the given tensor, satisfying \[\Theta(v)\ \ge\ c\,(r^*D)(v)
                            \quad(v\text{ a prime of }Y) .\tag{RP1}\label{formula:RP1}\] The right side tests the Cartier pullback on a common graph. The positive rational \(c\), the model \(Y\), and the birational identification need no bounds. In particular \hyperref[formula:RP1]{(RP1)} applies if there is a model \(h:Y\to T\) with \(\Theta\ge c h^*D\). Only vanishing of the order on every unmarked prime is needed, since each side has finite support on \(Y\).

Under these hypotheses, for sufficiently large characteristic depending only on the bounded inputs, the rational kernel \[\mathcal K_R=
  \ker\left({\rm NS}(R)_{\mathbb Q}
       \longrightarrow {\rm NS}(R_{\overline{k(T)}})_{\mathbb Q}\right)\tag{RP2}\label{formula:RP2}\] is generated by a bounded list of marked Cartier divisors on \(R\). In \hyperref[formula:RP2]{(RP2)} the right side is the geometric generic \textbf{fibre} of \(r\). Also \[H^i(R,\mathcal O_R)\longrightarrow
              H^i(R_{\overline{k(T)}},\mathcal O)
                    \quad\text{is injective for all }i .\tag{RP3}\label{formula:RP3}\] Here injectivity is on the original vector space over \(k\), with no assertion that extending the source to \(\overline{k(T)}\) gives an injective linear map. The assertion about \hyperref[formula:RP2]{(RP2)} implies a bounded rational span of the possible restrictions of line classes that are geometrically algebraically trivial on the generic fibre, up to restrictions of \({\rm Pic}^0(R)(k)\). The coefficients need not be bounded. No such generation of the entire Néron--Severi group is asserted.
\end{proposition}
\begin{proof}
The model constructed in \hyperref[BG-chap-dfield-relative-picard-rp2.-removing-the-vertical-primes-with-nonpositive-trace]{RP2} gives the characteristic-zero restriction argument of \hyperref[BG-chap-dfield-relative-picard-rp3.-restriction-in-characteristic-zero]{RP3}. The finite tests in \hyperref[BG-chap-dfield-relative-picard-rp4.-a-finite-set-of-test-fibres]{RP4} give \hyperref[formula:RP3]{(RP3)} after specialization. The lifting argument of \hyperref[res:i7-kernel-lifting]{Lemma~\ref*{res:i7-kernel-lifting}} in \hyperref[BG-chap-dfield-relative-picard-rp5.-simultaneous-lifting]{RP5} then gives the generators in \hyperref[formula:RP2]{(RP2)}.
\end{proof}

\subsection{RP2. Removing the vertical primes with nonpositive trace}\label{BG-chap-dfield-relative-picard-rp2.-removing-the-vertical-primes-with-nonpositive-trace}

Work on a horizontal irreducible component of the closure of the selected points, always shrinking and splitting finite lists when needed. Take a bounded higher display as in \hyperref[res:i6-klt-display]{Corollary~\ref*{res:i6-klt-display}} in \hyperref[BG-chap-vanishing-descending-the-marked-field]{§I.6.10.4} with the signed marking and \(r^*D\) simultaneously SNC, by resolving their union in characteristic zero and spreading. Use the crepant trace of the signed marking and the SNC test of \hyperref[BG-chap-poles-p5.-which-original-primes-can-escape-the-bare-test]{Poles P5}. We prove the characteristic-zero cohomology assertion on the original \(R\) using a common resolution. \hyperref[BG-chap-dfield-relative-picard-rp4.-a-finite-set-of-test-fibres]{RP4--5} will then apply to that original diagram.

\begin{lemma}[Exceptionality of the full pullback over the model]\label{res:i7-bad-primes}
Under the hypotheses of \hyperref[res:i7-picard]{Proposition~\ref*{res:i7-picard}}, denote the higher display above by \(R\), with the crepant signed marking. Let \(B\) be the reduced sum of primes in \(r^*D\) having \(\Psi(v)=0\). Then \[
                       {\rm Supp}(N+B)
\] is exceptional over \(Y\). In fact on a common normal graph \(p:W\to R,\ q:W\to Y\), the whole pullback \(p^*(N+B)\) is \(q\)-exceptional.
\end{lemma}
\begin{proof}
The signed marking \(\Psi+N+B\) is lc by SNC, so any prime \(v\) of \(Y\) satisfies
\[
                1-\Theta(v)\ge v(N+B).
\]
If its centre is in \(N\), a component there of negative trace \(-t\) alone costs at least \(1+t\) in log discrepancy, by raising that coefficient to one in the SNC test. If its centre is in \(B\), then \(v(B)\ge1\) forces \(\Theta(v)=0\), contradicting \hyperref[formula:RP1]{(RP1)} since \(v(r^*D)>0\).
\end{proof}

\begin{lemma}[An effective klt trace dominating the base trace]\label{res:i7-klt-image}
Assume (GM0) and work on a horizontal component of the closure of the selected points satisfying the hypotheses of \hyperref[res:i7-bad-primes]{Lemma~\ref*{res:i7-bad-primes}}. On its geometric generic diagram there is a birational ample image \(C\) contracting all components of \(N+B\) without extracting primes. Its effective klt marking \(\Theta_C\) dominates a positive rational multiple of the trace \(G_C\) of \(r^*D\).
\end{lemma}
\begin{proof}
Choose a very ample general \(H\) on the bounded display. At the horizontal geometric generic point choose a fixed small rational \(\tau>0\) and a short rational interval \(0\le s\le s_0\) such that \[
            (R,\Psi^++\tau B+sH)\quad\text{is klt}.
\] The fixed supports and tests spread. Its adjoint is equivalent in a fixed rational frame to \(N+\tau B+sH\). Use the finite weak comparison and spreading of \hyperref[BG-chap-lc-geography-lc1.-statement-and-scope]{LC1--5}, in the klt case. For all \(0<s<s_1\), shrinking \(s_1>0\), there is one common birational ample image with a fixed rational map, since all parameters are big and one may work in the relative interior of a single segment cell. This conclusion also holds on the surviving geometric specializations. It uses the product map of the two vertices of that segment with Stein factorization. Retain the dimensions of images of the specified primes on the graph as part of the finite diagrams.

On one selected fibre in this open all components of \(N+B\) are contracted for sufficiently small rational \(s>0\). Here is the birational case of the fixed divisor estimate of \hyperref[BG-chap-vanishing-alt-a-change-of-base-with-a-prescribed-local-model]{§I.6.22}. With \(p,q\) as in \hyperref[res:i7-bad-primes]{Lemma~\ref*{res:i7-bad-primes}}, put \(Z=p^*(N+\tau B)\) and take an effective Cartier divisor \(C_Y\ge q_*p^*H\) on \(Y\), using hypersurfaces through the finitely many components. For any effective \(Z+sp^*H+\operatorname{div}(h)/m\), push down to obtain \(sC_Y+\operatorname{div}(h)/m\ge0\). Pulling back gives
\[
    Z+sp^*H+\operatorname{div}(h)/m\ \ge\ Z+s(p^*H-q^*C_Y).
\]
Thus the components are fixed, with constants allowed to depend on this fibre. A surviving prime has a representative with order zero, by a free multiple on the ample image and the effective exceptional comparison. This proves contraction. Since the map is fixed on the interval and the indicated dimensions were retained, contraction holds at the geometric generic point as well. The argument only needs this one selected point after shrinking. Existence follows by density, also after finite dominant changes made étale over a dense open.

Let \(C\) be that ample image in characteristic zero. It extracts no primes, so the pushed tensor has an effective klt boundary \(\Theta_C\), by contraction of \(N\) and the principal identity. Moreover the trace \(G_C\) of \(r^*D\) satisfies \[
                              \Theta_C\ge aG_C
\] for some rational \(a>0\), since all primes of \(C\) come from \(R\) and the bad primes have disappeared. This proves a characteristic-zero statement without any assumption of specialization of Picard ranks or of uniform \(c\). We may work over \(\mathbb C\) by extending the generic field as in \hyperref[BG-chap-lc-geography-lc5.-spreading-the-absolute-calculations]{LC5}.
\end{proof}

\subsection{RP3. Restriction in characteristic zero}\label{BG-chap-dfield-relative-picard-rp3.-restriction-in-characteristic-zero}

\begin{lemma}[A semiample trace and inclusion of base fields]\label{res:i7-base-field}
Over \(\mathbb C\), under (GM0), the variety \(C\) of \hyperref[res:i7-klt-image]{Lemma~\ref*{res:i7-klt-image}} has a model \(C'\) isomorphic in codimension one, with effective klt principal marking \(\Theta'\ge aG'\) for some \(a>0\). The trace \(G'\) of \(r^*D\) is semiample, and its contraction \(b:C'\to T'\) satisfies \(k(T)\subseteq k(T')\) in the common field.
\end{lemma}
\begin{proof}
Take a small rational factorialization crepant for the klt marking, by \href{https://arxiv.org/pdf/math/0610203v2\#page=10}{BCHM, Corollary 1.4.3} with empty extraction. Keep \(G\) for the trace there and \(\Theta\) for the new klt marking. For a small positive rational \(\delta\), the klt pair with boundary \(\Theta+\delta G\) has adjoint equivalent to \(\delta G\). Use (GM0) for its good model. There are no extractions by the klt comparison, and in fact no contracted source primes. Indeed the systems of \(G\) in divisible degrees contain the pullbacks of the systems of \(D\) tested as rational functions at every source prime. Such members have no common fixed prime since a member can avoid each chosen centre on \(T\). A prime contracted by a strict good model would be fixed by the positive exceptional comparison. One can equivalently use the strict model of \hyperref[BG-chap-lc-geography-lc2.-the-central-program]{LC2}.

On the good model \(C'\) the transforms still satisfy \(G'\ge0,\ \Theta'\ge aG'\). The original tensor gives an effective klt principal marking \(\Theta'\). There is a contraction \(b:C'\to T'\) with \(G'\sim_{\mathbb Q}b^*J\) for an ample rational Cartier \(J\). For a rational semiample degree one can take a sufficiently divisible generated multiple, by rationalizing the finite pullback expression if needed. Moreover \[
                            k(T)\subseteq k(T')
\] inside the common field, because the ratios of a sufficiently divisible very ample multiple of \(D\) occur in the systems of \(G'\). The pullback description only needs this inclusion of fields. There need be no morphism \(T'\to T\).
\end{proof}

\begin{lemma}[Cohomology restriction in characteristic zero]\label{res:i7-cohomology-zero}
In the construction of \hyperref[res:i7-base-field]{Lemma~\ref*{res:i7-base-field}}, on the original \(R\) of the horizontal geometric generic diagram, restriction of \(H^i(R,\mathcal O_R)\) to the geometric generic fibre of \(r\) is injective as in \hyperref[formula:RP3]{(RP3)} for every \(i\), with the source taken over the ground field.
\end{lemma}
\begin{proof}
Take a common smooth projective resolution \(W\) over \(C'\) and the original \(R\), writing \(p:W\to C'\), \(f=b p\). Resolve also the indicated boundaries. With rational \(0<a'<a\), put \[
 K_W+\Lambda=p^*(K_{C'}+\Theta'-a'G'),\qquad
                     L=-\lfloor\Lambda\rfloor .
\] The integral divisor \(L\) is effective \(p\)-exceptional, because the pair below is effective klt. On \(W\) we have \[
            L-(K_W+\{\Lambda\})\sim_{\mathbb Q} f^*(a'J).
\] Use O. Fujino, \href{https://arxiv.org/pdf/0909.4445v3\#page=9}{\emph{Fundamental theorems for the log minimal model program}, arXiv:0909.4445v3, §3.4(i)--(ii), p.~9}, the fractional SNC form of Kollár's torsion-freeness and vanishing theorems. The source is smooth projective, the fractional boundary has zero floor, and \(f\) is surjective projective with projective target. It follows that \(R^i f_*\mathcal O_W(L)\) is torsion free and has zero higher cohomology for every \(i\). Thus \[
      H^i(W,\mathcal O_W(L)) \longrightarrow
                    H^i(W_{k(T')},\mathcal O_W(L))
\] is injective by Leray and restriction to the generic point.

The natural map \(H^i(W,\mathcal O_W)\to H^i(W,\mathcal O_W(L))\) is an isomorphism. Indeed \cite[§3.4(i)]{Fuj} for \(p\) gives \(R^i p_*\mathcal O_W(L)=0\) for \(i>0\), and the ordinary image is \(\mathcal O_{C'}\) by exceptionality. The composition \(\mathcal O_{C'}\to Rp_*\mathcal O_W\to Rp_*\mathcal O_W(L)\) is the identity after that identification. Thus \(C'\) has rational singularities by Kovács \cite[Theorem~1]{Kov}, applied to the smooth \(W\). This gives the assertion for the natural cohomology map.

Consequently restriction of \(\mathcal O_W\)-cohomology to the generic fibre over \(T'\) is injective by the square of restriction maps. Any class on the original \(R\) that restricts to zero over \(k(T)\) restricts to zero on \(W_{k(T')}\) by pullback. Indeed the two maps from \(W\) agree after composition with the field-induced \(T'\dashrightarrow T\) wherever the latter is defined. Restriction to the generic fibre is unchanged by a field extension for this vanishing test. The map \(H^i(R,\mathcal O_R)\to H^i(W,\mathcal O_W)\) is injective by rationality of the smooth \(R\). This proves \hyperref[formula:RP3]{(RP3)} over the horizontal geometric generic point. Checking it after extension to \(\mathbb C\) suffices by flat base change.
\end{proof}

\subsection{RP4. A finite set of test fibres}\label{BG-chap-dfield-relative-picard-rp4.-a-finite-set-of-test-fibres}

\begin{lemma}[Joint restriction to finitely many smooth fibres]\label{res:i7-cohomology-tests}
On the diagram of \hyperref[res:i7-cohomology-zero]{Lemma~\ref*{res:i7-cohomology-zero}} choose a dense smooth-fibre open of \(T\) with geometrically integral fibres. Shrink it so the cohomology of the fibres is given by vector bundles commuting with base change. The joint restriction \[H^2(R,\mathcal O_R)\longrightarrow
               \bigoplus_{\nu=1}^s H^2(G_\nu,\mathcal O_{G_\nu})\tag{RP4}\label{formula:RP4}\] is injective for a suitable finite list of fibres \(G_\nu\) at closed points in this open. One nonempty finite list suffices for all cohomology degrees, and the joint injections persist on the surviving diagrams after finite cover and shrinking.
\end{lemma}
\begin{proof}
The restrictions of any nonzero class give a nonzero section on the open by \hyperref[BG-chap-dfield-relative-picard-rp3.-restriction-in-characteristic-zero]{RP3}, hence a nonzero value at some point there. Iterate on the decreasing kernels. Use a nonempty list even for the zero source space, and take the union of the finite tests for all the other cohomology degrees as well. A single fibre need not suffice for the linear injection.

Enlarge the horizontal function field by a finite extension so these points, one marked point on each \(G_\nu\), and the finitely many divisors to be chosen in \hyperref[BG-chap-dfield-relative-picard-rp5.-simultaneous-lifting]{RP5} are defined. Spread over a finite cover of an open. Retain smoothness, integrality and the chosen cohomology maps by generic flatness, cohomology and base change and the rank conditions. In particular retain the dense relative opens carrying the vector bundles, the restriction maps on them, and all the test sections. The same injections hold on every surviving diagram. Conversely a section of each of these bundles zero at the generic point vanishes on the open, in particular at all the test sections. This extends the conclusion of \hyperref[BG-chap-dfield-relative-picard-rp3.-restriction-in-characteristic-zero]{RP3} to the selected characteristics, proving \hyperref[formula:RP3]{(RP3)}.
\end{proof}

\begin{lemma}[A single test fibre for the rational kernel]\label{res:i7-kernel-test}
On any diagram of \hyperref[res:i7-cohomology-tests]{Lemma~\ref*{res:i7-cohomology-tests}}, a line on \(R\) represents a class in \hyperref[formula:RP2]{(RP2)} if and only if its restriction to one chosen \(G_\nu\) is zero in \({\rm NS}(G_\nu)_{\mathbb Q}\).
\end{lemma}
\begin{proof}
For specialization use D. Maulik and B. Poonen, \href{https://arxiv.org/pdf/0907.4781v3\#page=5}{\emph{Néron--Severi groups under specialization}, arXiv:0907.4781v3, §3, Propositions 3.1, 3.3 and 3.6(a)--(b) and their constructions}, 30 October 2010. In a smooth proper family the geometric specialization maps can be taken by extending along a discrete valuation ring, are injective after tensoring with \(\mathbb Q\), and agree with restriction for line bundles defined on the family. Extending algebraically closed fields does not change the group. Hence for the restriction of a line from \(R\), vanishing in the rational Néron--Severi group of the geometric generic fibre is equivalent to vanishing on any one of the \(G_\nu\), and then holds on all of them. Apply this over the smooth-fibre open of \(T\) on the diagram in use. The use of several fibres in \hyperref[formula:RP4]{(RP4)} is for coherent cohomology.
\end{proof}

\subsection{RP5. Simultaneous lifting}\label{BG-chap-dfield-relative-picard-rp5.-simultaneous-lifting}

Choose a basis of the rational kernel \hyperref[formula:RP2]{(RP2)} on the horizontal geometric generic diagram, represented by finitely many lines after clearing denominators. Spread them as Cartier divisors in the preceding data. By \hyperref[res:i7-kernel-test]{Lemma~\ref*{res:i7-kernel-test}} in \hyperref[BG-chap-dfield-relative-picard-rp4.-a-finite-set-of-test-fibres]{RP4} and specialization on each \(G_\nu\) they remain in the rational kernel. We prove they span it on the surviving diagrams.

\begin{lemma}[Picard lifting on the test fibres]\label{res:i7-picard-lifting}
For each test family \(G_\nu/B\) of \hyperref[res:i7-cohomology-tests]{Lemma~\ref*{res:i7-cohomology-tests}}, after shrinking the stratum, points of the special geometric identity component of the Picard scheme lift over a finite extension of a complete lifting trait. Infinitesimal lifts reducing to that component can be lifted one stage further.
\end{lemma}
\begin{proof}
Writing \(B\) for the parameter stratum, each \(G_\nu/B\) is smooth projective with geometrically integral fibres and a section. By Kleiman \cite[Theorems~4.8 and 2.5, Propositions~5.3 and 5.10, Corollary~5.14]{Kl}, its relative Picard scheme is locally of finite type and represents lines modulo base lines. The universal structure-sheaf condition follows by cohomology and base change. After shrinking, an open neighbourhood of the zero section is smooth by \href{https://arxiv.org/pdf/math/0504020v1\#page=44}{Corollary 5.14 (Cartier's theorem)} in characteristic zero (Corollary 5.14, p.~44), flatness on the generic fibre and openness of smoothness.

Over a finite extension of a complete lifting trait this lifts any point of the special geometric identity component, including infinitesimal lifts from previous stages. Indeed that component is smooth by translation and irreducible by connectedness. A nonempty open meets every translate of itself, so the point is a difference of two points of the smooth identity neighbourhood. Over a finite residue extension lift both by smoothness and completeness. Translating by the resulting section reduces each infinitesimal problem to the smooth neighbourhood.
\end{proof}

\begin{lemma}[Lifting kernel classes by joint obstruction tests]\label{res:i7-kernel-lifting}
With the tests of \hyperref[res:i7-cohomology-tests]{Lemma~\ref*{res:i7-cohomology-tests}} and the spread basis above, a positive multiple of each special rational kernel class lifts after finite extension of the specialization trait to a line whose geometric generic class is in the kernel. Thus the basis spans the special rational kernel. After a common multiple the generators have geometrically algebraically trivial restrictions to the generic fibres of \(r\).
\end{lemma}
\begin{proof}
Use the complete specialization trait and finite extensions of \hyperref[BG-chap-support-u3.-bounded-generators-on-a-smooth-model-with-vanishing-obstruction-group]{U3}. By Maulik--Poonen \cite[Proposition~3.1]{MP} work over the algebraic closure of the parameter residue field. Clear denominators and torsion in the restrictions to represent a multiple of a kernel element by \(L_0\) algebraically trivial on all test fibres. Extend the trait finitely to define this line on the special fibre and arrange the Picard lifts of \hyperref[res:i7-picard-lifting]{Lemma~\ref*{res:i7-picard-lifting}}.

Let \(R_j\) denote reduction modulo \(\varpi^{j+1}\) for the final uniformizer \(\varpi\). The obstruction to lifting \(L_j\) one stage is the units boundary in \(H^2(R_0,\mathcal O_{R_0})\) as in \hyperref[BG-chap-support-u3.-bounded-generators-on-a-smooth-model-with-vanishing-obstruction-group]{U3}. Flatness over the trait and naturality identify its restrictions with the test obstructions. These vanish by Picard lifting since each point reduces to the identity component and lines on local Artin bases are trivial. Hence \hyperref[formula:RP4]{(RP4)} kills the obstruction itself. No prescribed lifts on the tests have to match.

Algebraize the line as in \hyperref[BG-chap-support-u3.-bounded-generators-on-a-smooth-model-with-vanishing-obstruction-group]{U3} by \href{https://stacks.math.columbia.edu/tag/088E}{Grothendieck existence}. The algebraized sheaf is invertible by the formal local test and properness. Its geometric generic class restricts to zero in rational Néron--Severi on each \(G_\nu\) by injectivity of specialization. By \hyperref[BG-chap-dfield-relative-picard-rp4.-a-finite-set-of-test-fibres]{RP4} and invariance under algebraically closed extension it belongs to the original kernel, hence is spanned by the chosen lines. Specialize this equality.

Repeat on the closed complements of the parameter opens, dropping finitely many vertical characteristics. This proves generation in \hyperref[formula:RP2]{(RP2)} from the construction begun in \hyperref[BG-chap-dfield-relative-picard-rp2.-removing-the-vertical-primes-with-nonpositive-trace]{RP2}. In particular after a common rational scaling the fixed lines can be chosen to have geometrically algebraically trivial restrictions. Indeed on the smooth proper open for \(r\) in the total finite-type diagram, \cite[Theorem~7.7]{CJLO} bounds the order of the geometric Néron--Severi torsion uniformly. The base is Noetherian. The factorial of a common bound kills every torsion restriction, including on each retained geometric generic fibre. See also \href{https://arxiv.org/pdf/math/0504020v1\#page=59}{Kleiman, Corollary~6.17} for the flat projective family with geometrically integral fibres. Alternatively, over the geometric generic parameter first clear the finitely many torsion classes on one test fibre. Triviality in rational Néron--Severi already spreads as above. For actual algebraic triviality on the generic fibre of \(r\) one can instead clear the classes there on the generic diagram and spread a finite chain of connected curve families of line bundles witnessing their algebraic equivalence to zero. Spread the witnesses over a finite cover of a dense open of the total base, retaining geometrically connected smooth parameter curves and the marked endpoints, then shrink so this open meets each retained base fibre densely.
\end{proof}

\subsection{RP6. The case where the only zero orders lie over the marked divisor}\label{BG-chap-dfield-relative-picard-rp6.-the-case-where-the-only-zero-orders-lie-over-the-marked-divisor}

\begin{proposition}[Picard restriction with finitely many zero places]\label{res:i7-picard-floors}
Retain the hypotheses of \hyperref[res:i7-picard]{Proposition~\ref*{res:i7-picard}} used in \hyperref[BG-chap-dfield-relative-picard-rp2.-removing-the-vertical-primes-with-nonpositive-trace]{RP2--5} except for the strict upper bound on the coefficients. Suppose the signed SNC marking in \hyperref[BG-chap-dfield-relative-picard-rp1.-the-target]{RP1} is lc, all its zero orders \(E_i\) are actual primes on \(Y\), finitely many, and \[
                  (r^*D)(E_i)>0\quad\hbox{for every }i .
\] Include all these primes in the bounded diagram. A point base is excluded if any \(E_i\) exists. Both \hyperref[formula:RP2]{(RP2)} and \hyperref[formula:RP3]{(RP3)} still hold.
\end{proposition}
\begin{proof}
We give the adjustments, including the choice of a klt type intermediate model.

Use the simultaneous SNC display of \hyperref[BG-chap-dfield-relative-picard-rp2.-removing-the-vertical-primes-with-nonpositive-trace]{RP2}. The floors are disjoint, since two meeting floors would give infinitely many zero orders by stratum blowups. The proof of exceptionality in \hyperref[BG-chap-dfield-relative-picard-rp2.-removing-the-vertical-primes-with-nonpositive-trace]{RP2} still works, since it used only the signed lc test and \hyperref[formula:RP1]{(RP1)}, even at centres contained in floors. In particular it requires no bound on the weights of other prime orders along the floors.

Take the same \(B\) on this display. It contains no floor. The box with small additions of \(B,H\) and small decreases of the disjoint floors at \(\Psi^+\) is lc on the characteristic-zero geometric generic diagrams. Indeed a fixed log resolution suffices, and the additions have zero order at all zero places, namely the disjoint floors. They are all the zero places since the SNC inequalities force a zero place to be monomial in floor parameters. Choose the positive rational \(\tau\) as in \hyperref[BG-chap-dfield-relative-picard-rp2.-removing-the-vertical-primes-with-nonpositive-trace]{RP2} and use the path \[
        \Psi^++\tau B+sH-s^2\textstyle\sum E_i,\qquad 0<s\ll1 .
\] The adjoint is equivalent to \(N+\tau B+s(H-s\sum E_i)\). Here \(H-s\sum E_i\) is ample, using smallness of \(s\), and the path is klt. With the finite cells of \hyperref[BG-chap-lc-geography-lc5.-spreading-the-absolute-calculations]{LC5} the map is fixed on a sufficiently short interval, since membership in the relative interior of a cell is tested by signs of finitely many polynomials in \(s\). On a selected fibre the estimate in \hyperref[BG-chap-dfield-relative-picard-rp2.-removing-the-vertical-primes-with-nonpositive-trace]{RP2} remains valid with \(-s^2 p^*\sum E_i\) added to both sides, by effectivity of its opposite. Use it to contract \(N+B\) for all sufficiently small positive rational \(s\). Each \(E_i\) survives by separation near its generic point using the ample summand, since \(N+B\) omits it. This also works over an imperfect field with the bounded diagrams split after finite separable extension. Indeed use the normal graph over the actual field after finite separable splitting, taking all components. For the SNC inequalities over a function field spread an order and the charts over a smooth base open and localize as in \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2}. Equality of complete section spaces commutes with field extension. Retention and contraction are geometric image dimension tests on these fixed diagrams. In particular one does not need \(Y\) normal after purely inseparable field extension. The same retained orders and contractions follow in characteristic zero by spreading their dimensions as in \hyperref[BG-chap-dfield-relative-picard-rp2.-removing-the-vertical-primes-with-nonpositive-trace]{RP2}.

The resulting characteristic-zero ample image \(C\) is of klt type, by the positive rational klt parameter used to define it. Take its small rational factorialization with a klt witness as in \hyperref[BG-chap-dfield-relative-picard-rp3.-restriction-in-characteristic-zero]{RP3}. The effective principal marking \(\Theta\) there has just the surviving floors as zero orders, since the signed field has that property, and the trace \(G\) has positive coefficient at each of them. Thus \[
               \Theta-aG\ge0,\qquad (C,\Theta-aG)\ \text{klt}
\] on this small model for any sufficiently small positive rational \(a\). Replace the invocation of (GM0) in \hyperref[BG-chap-dfield-relative-picard-rp3.-restriction-in-characteristic-zero]{RP3} by its application to \(\Theta-aG+2aG_1\), where \(G_1\) is the trace of a sufficiently divisible general base member divided by its multiplicity. The trace \(G_1\) avoids all floor generics. Fix this member first, then take \(a\) small, using a log resolution of the finite support for strict klt. The adjoint is rationally equivalent to \(aG\). As in \hyperref[BG-chap-dfield-relative-picard-rp3.-restriction-in-characteristic-zero]{RP3} there is no contracted prime. The same inequalities and klt test hold on the good model, since the principal marking there is effective with the same floor orders and \(G'\) still covers them. The remainder of \hyperref[BG-chap-dfield-relative-picard-rp3.-restriction-in-characteristic-zero]{RP3--5} applies unchanged. In particular a geometric generic fibre of dimension one implies \(H^2(R,\mathcal O_R)=0\) in this setting.
\end{proof}

\subsection{AG1. The problem over the actual field}\label{BG-chap-translation-ag1.-the-problem-over-the-actual-field}\label{BG-chap-translation}

A tuple of generated classes on an irregular variety need not be rigid even with one polarization fixed. We will normalize \textbf{one positive combination}, including a combination giving a map of smaller dimension. We do not assert simultaneous bounded height for all original maps.

\begin{proposition}[Bounded horizontal supports after translation]\label{res:i7-translation}
Let \(k\) be algebraically closed of sufficiently large characteristic. Put \(K=k(B)\) with \(B\) a normal projective variety. In bounded arithmetic diagrams let \(r:R\to B\) be a surjective morphism from a smooth projective variety with smooth geometrically integral generic fibre \(R_K\). Suppose \[
                    R_K\xrightarrow{\,j\,}F
\] is a birational morphism to a geometrically normal integral projective variety with effective geometrically klt marking \(\Gamma\) and principal \(n(K_F+\Gamma)\) for a fixed \(n\). The diagrams include the morphism, the marked pair and a fixed very ample polarization on \(F\) over the generic point in the sense of \hyperref[BG-chap-restricted-l4.-rigidity-of-a-list-of-generated-classes]{L4}. Thus the equations and maps spread on an open of \(B\) in a bounded presentation. The principal marking comes from the specified tensor, allowing a scalar in \(K^*\). On the geometric generic fibres of the characteristic-zero parameter strata assume that the marked pair is klt, its \(n\)-th adjoint has the indicated trivialization up to a scalar, and the smooth marked resolution and its morphism give the indicated comparison. No vanishing of \(H^1(\cO)\) is assumed.

Assume the following relative Picard assertion. \[\ker\bigl({\rm NS}(R)_{\mathbb Q}\longrightarrow
            {\rm NS}(R_{\overline K})_{\mathbb Q}\bigr)
       \ \text{is spanned by a bounded list of marked line bundles}.\tag{AG1}\label{formula:AG1}\] Here \(R_{\overline K}\) denotes the geometric generic fibre of \(r\). These generators have algebraically trivial restrictions after a fixed multiple on the diagrams in use. The hypotheses providing this assertion are considered separately in the relative Picard calculation.

Let \(M\) be a rational Cartier degree on \(F\) over \(K\). Over \(\overline K\) suppose its class in \({\rm Pic}(F_{\overline K})\otimes\mathbb Q\) is a nonnegative rational combination of generated line bundles whose graphs with the fixed polarized fibre belong to a bounded family. The point selecting a particular graph may have arbitrary height over \(B\). Then there is a \(K\)-automorphism \(u\) of the marked \(F\), preserving the tensor, such that \(j^*u^*M\) has an effective rationally equivalent representative whose support on \(R\) has bounded horizontal presentation. This means one of a bounded list of horizontal supports with arbitrary nonnegative rational coefficients. We require no lower bound on positive weights or on the distance of the class to a non-big face.

\end{proposition}
\begin{proof}
We use \hyperref[formula:AG1]{(AG1)}, the bounded presentations and the characteristic-zero input below. The group and the translation images are constructed by \hyperref[res:i7-isogeny]{Lemma~\ref*{res:i7-isogeny}} and \hyperref[res:i7-images]{Lemma~\ref*{res:i7-images}} in \hyperref[BG-chap-translation-ag2.-a-group-acting-on-each-bounded-diagram]{AG2} and \hyperref[BG-chap-translation-ag3.-the-image-of-a-generated-line-and-its-twists]{AG3}. The descent of \hyperref[res:i7-rational-translation]{Lemma~\ref*{res:i7-rational-translation}} in \hyperref[BG-chap-translation-ag4.-reference-lines-and-arithmetic-descent]{AG4} and the reduction of the coefficients by \hyperref[res:i7-translation-cube]{Lemma~\ref*{res:i7-translation-cube}} in \hyperref[BG-chap-translation-ag5.-reduction-to-a-bounded-cube]{AG5} give the required automorphism over \(K\).
\end{proof}
\par\noindent\emph{Checking \hyperref[formula:AG1]{(AG1)}.} If \(H^2(R,\mathcal O_R)=0\), \hyperref[res:i7-ns]{Lemma~\ref*{res:i7-ns}} in \hyperref[BG-chap-support-u3.-bounded-generators-on-a-smooth-model-with-vanishing-obstruction-group]{U3} also gives the bounded list after taking the kernel on the geometric generic fibre by specialization. Indeed with \(h\) ample on a geometric fibre of dimension \(r\ge2\), use \(Lh^{r-1}=L^2h^{r-2}=0\) on the restricted list after clearing denominators (Kleiman, \emph{The Picard scheme}, Theorem 6.3(a),(b),(h), pp.~52--53). These pairings are constant on strata. Use degree for curves and the zero group for points. The proof here uses \hyperref[formula:AG1]{(AG1)} directly.

\subsection{AG2. A group acting on each bounded diagram}\label{BG-chap-translation-ag2.-a-group-acting-on-each-bounded-diagram}

\begin{lemma}[The marking-preserving action and Picard isogeny]\label{res:i7-isogeny}
Use only the bounded marked polarized diagrams \((F,j)\) over \(K\) from \hyperref[BG-chap-translation-ag1.-the-problem-over-the-actual-field]{AG1}, including the characteristic-zero tests. This requires neither a bounded spread over a base open nor the kernel hypothesis \hyperref[formula:AG1]{(AG1)}. An abelian variety \(G/K\) acts on \(F\) preserving the marking and its tensor, with finite geometric orbit maps. For the fixed very ample line \(H\) the map \(g\mapsto j^*(g^*H-H)\) is an isogeny from \(G\) to \({\rm Pic}^0(R_K)\).
\end{lemma}
\begin{proof}
Spread the field diagrams on their parameter schemes alone. This bounds the equations over the field without bounding their heights.

Use Jinsong Xu \cite{JX}, Theorems 3.1(1), 4.5(1)--(2) and §2 conventions over \(\mathbb C\). On the characteristic-zero geometric generic diagrams the identity component \(G\) preserving the reduced marking is an abelian variety of dimension \(h^1(F,\mathcal O_F)\), and the action induces the isogeny to the Albanese variety described there. In particular the orbit map \(o_x:G\to F\) at any geometric point is finite onto its image, since its composition to the Albanese is an isogeny followed by a translation. This group preserves each component of the marking. It preserves the principal tensor itself. The action on the one-dimensional space of log pluricanonical sections gives a character to the multiplicative group, which is constant by properness.

In each characteristic-zero generic \textbf{field of definition} one can use the identity component of the automorphism scheme of the marked variety, with its given action. These data descend without a change of that function field. Indeed they are defined by the identity component of the automorphism functor preserving the closed reduced marking, represented by the graphs of isomorphisms in the Hilbert scheme. Formation of the identity component commutes with extension here, since the identity is rational and the geometric identity component is Galois invariant in characteristic zero. After a field extension giving the geometric data this is equivalently the canonical descent on that component and action. One may descend the finite projective presentation by taking conjugate products of ample bundles. Spread the abelian variety, its laws, its action and the tensor identity over an open of the total base. The identity on tensors is an identity of rational sections on the corresponding product, so checking and spreading it does not require smoothness of \(F\) everywhere. On each retained geometric fibre the tensor identity holds first on a dense group open, hence everywhere by the group law. Record the finiteness of the orbit maps by the map \[
                         G\times F\longrightarrow F\times F,\qquad
                                  (g,x)\longmapsto(gx,x).
\] It is proper and quasi-finite on the geometric generic diagram. On spreading, we use this one abelian variety acting on \(F\), regardless of any other automorphisms that appear in positive characteristic. Its dimension is \(h^1(R_{\overline K},\mathcal O)\) at the selected generic points, since in characteristic zero klt singularities are rational by the resolution argument of \hyperref[BG-chap-dfield-relative-picard-rp3.-restriction-in-characteristic-zero]{RP3} and the latter dimension can be kept constant on an open by cohomology and base change. Shrinking the total base to such an open still retains the generic point of \(B\) after restricting the parameter scheme to a dense open. Proceed by induction on the closed complements, as in \hyperref[BG-chap-restricted-l4.-rigidity-of-a-list-of-generated-classes]{L4}.

For the Picard schemes we use Kleiman \cite{Kl}, Theorems \href{https://arxiv.org/pdf/math/0504020v1\#page=27}{4.8}, \href{https://arxiv.org/pdf/math/0504020v1\#page=37}{5.4}, \href{https://arxiv.org/pdf/math/0504020v1\#page=42}{5.11} and \href{https://arxiv.org/pdf/math/0504020v1\#page=44}{Corollary~5.13}, in particular geometric normality for projectivity of the identity component and the coherent tangent-space formula. Here are the group facts needed also on the reductions. For rigidity, isogenies and the degree and separability of multiplication see Milne \cite{Mil}, Chapter I, Theorem~1.1, Proposition~7.1 and Theorem~7.2.

Work geometrically and put \(G^\vee=\operatorname{Pic}^0(G)_{\rm red}\) for an abelian variety \(G\) of dimension \(g\). It is an abelian variety by the Picard results above and smoothness of reduced groups over perfect fields. Translation acts trivially on \(G^\vee\) by rigidity, so \(\lambda_N(x)=t_x^*N-N\) is additive by the cocycle identity and is unchanged by algebraically trivial twists. For \(N\) ample its kernel is finite. Indeed the reduced connected kernel acts projectively on the complete system of a very ample power, by see-saw as in the next subsection. Its map to the affine projective linear group is constant by properness, and an embedding separates translations.

For completeness, \(\dim G^\vee\le g\) follows by counting prime-to-characteristic torsion. For a prime \(\ell\ne\operatorname{char} k\), every \(M\in G^\vee[\ell]\) pulls back trivially by \([\ell]\). In fact addition pulls \(M\) back to the external product \(M\boxtimes M\), by translation invariance and see-saw on \(G\times G\) with its zero section \href{https://arxiv.org/pdf/math/0504020v1\#page=18}{(Kleiman, Theorem~2.5)}. Iterate and restrict to the diagonal. A trivialization after the finite étale covering \([\ell]\) gives a character of \(G[\ell]\), since all units on \(G\) are constant. Its kernel in the group of line classes is trivial by faithfully flat descent. There are \(\ell^{2g}\) characters and \(\ell^{2\dim G^\vee}\) such line classes by Milne's Theorem~7.2. The finite kernel of an ample polarization gives the reverse inequality. Thus \(\lambda_N\) is an isogeny for ample \(N\), also in positive characteristic.

 We use additive notation for tensor products. For a bundle \(L\) on \(F\) let \[
                 \phi_L:G\longrightarrow {\rm Pic}^0(F),
                       \qquad g\longmapsto g^*L-L .
\] It is a homomorphism. Over an algebraic closure it takes values in the reduced identity component. A connected group acts trivially on that abelian variety as a group of line classes, by rigidity of pointed maps, so the cocycle identity is additive. Write \(\mathcal P={\rm Pic}^0(R_K)\). The natural pullback from \({\rm Pic}(F)\) to \({\rm Pic}(R_K)\) is injective on geometric line classes by the normal birational direct image and projection formula.

For the fixed very ample line \(H\) on \(F\), the homomorphism \[\alpha=j^*\phi_H:G\to\mathcal P\tag{AG2}\label{formula:AG2}\] is an isogeny. The family obtained by translating \(H\), subtracting \(H\) and pulling back by \(j\) defines this map over \(K\) even without a rational point of \(F\). Indeed \(o_x^*\phi_H=\lambda_{o_x^*H}\) is an isogeny over an algebraic closure by finiteness of the orbit map. Thus the image of \(\alpha\) has dimension \(\dim G\). The tangent space at zero of \(\mathcal P\) has exactly that dimension by the preceding cohomology check. Consequently the identity component is smooth after geometric extension and is an abelian variety over \(K\). The geometric reduced Picard variety of \(F\) has dimension at most \(\dim\mathcal P\) by injectivity on geometric lines, and maps onto \(G^\vee\) by the orbit test. Thus \(o_x^*\) there is an isogeny. We use this last assertion only over algebraically closed fields.
\end{proof}

\subsection{AG3. The image of a generated line and its twists}\label{BG-chap-translation-ag3.-the-image-of-a-generated-line-and-its-twists}

\begin{lemma}[Translation images of generated line bundles]\label{res:i7-images}
Work over an algebraically closed field with the action of \hyperref[res:i7-isogeny]{Lemma~\ref*{res:i7-isogeny}}. Put \(P_F={\rm Pic}^0(F)_{\rm red}\). Fix a point \(x\) and write \(\tau=o_x^*:P_F\to G^\vee\). Suppose \(L\) is generated, \(N=o_x^*L\) and \(J=(\ker\lambda_N)^0_{\rm red}\). Then \[\tau({\rm im}\,\phi_L)={\rm im}\,\lambda_N
         =\ker(G^\vee\longrightarrow J^\vee)^0_{\rm red}.\tag{AG3}\label{formula:AG3}\] Every member of a connected family of generated lines containing \(L\) is a translate of \(L\). For generated lines with nonnegative rational weights, their translation images satisfy \hyperref[formula:AG4]{(AG4)} after clearing denominators.
\end{lemma}
\begin{proof}
To verify the second equality of \hyperref[formula:AG3]{(AG3)}, the morphism given by \(N\) is constant on translates of \(J\). Indeed \(J\) preserves the line class, so acts projectively on its complete system. This action is algebraic. Local choices of an isomorphism of the line with a translate differ by scalars, which cancel on projectivizing. Equivalently use the line pulled back by the action on \(J\times G\), which differs from the second pullback by a line from \(J\) by the see-saw principle. A morphism from the proper connected \(J\) to the affine projective linear group is constant. The translates of \(J\) therefore have trivial restricted \(N\). This proves inclusion. The restriction to \(J^\vee\) is onto since an ample bundle on \(G\) restricts to one on \(J\), and its polarization composed with restriction is onto already on \(J\). Both sides now have dimension \(\dim G-\dim J\), as required.

For another generated \(L'\) algebraically equivalent to \(L\), the restriction of \(o_x^*L'\) to \(J\) is numerically trivial and generated, hence trivial. For a \textbf{connected family} of generated lines containing \(L\), all their differences from \(L\) are therefore in \({\rm im}\,\phi_L\). Indeed the image is in the identity component of the kernel of the composite \(P_F\to G^\vee\to J^\vee\), and that reduced component is \({\rm im}\,\phi_L\) by \hyperref[formula:AG3]{(AG3)} and the isogeny \(\tau\). Thus on such a family each line is a translate of \(L\).

We will also use the equality of connected images \[{\rm im}\,\phi_{\sum a_i L_i}
                         =\sum_{a_i>0}{\rm im}\,\phi_{L_i}\tag{AG4}\label{formula:AG4}\] for generated lines with nonnegative integer weights. The inclusion into the right side is additivity. In the opposite direction let \(N_i=o_x^*L_i\) and take \(J\) for \(\sum a_i N_i\). Each positive summand is numerically trivial on \(J\), by nefness and the zero intersection of their sum with ample powers there. It is generated, hence trivial there. The restriction of \(t_g^*N_i\) to \(J\) is also generated and numerically trivial for every \(g\). Thus \({\rm im}\,\phi_{L_i}\) is contained in the same connected kernel as above. This proves \hyperref[formula:AG4]{(AG4)}, including sums with positive-dimensional fibres. When \(J=0\) the assertion about the kernel is immediate. For rational weights use any common positive multiple, since multiplication on an abelian variety is surjective on geometric points.
\end{proof}

\subsection{AG4. Reference lines and arithmetic descent}\label{BG-chap-translation-ag4.-reference-lines-and-arithmetic-descent}

\begin{lemma}[Reference lines and bounded norm sections]\label{res:i7-norms}
For the bounded diagrams and generated lines of \hyperref[res:i7-translation]{Proposition~\ref*{res:i7-translation}}, a bounded list of reference lines \(L_a^0\) over a finite separable extension of bounded degree suffices up to geometric translation. Their norm bundles \(D_a\) over \(K\) are generated and have nonzero sections with bounded presentations over \(B\).
\end{lemma}
\begin{proof}
Over the open on which the polarized \(F\) is presented, consider the finite-type space of the additional generated lines in the hypothesis, with their maps and their identification with this polarized fibre. Use graphs and changes of frames as in \hyperref[BG-chap-restricted-l4.-rigidity-of-a-list-of-generated-classes]{L4}. At a geometric generic point choose one line \(L_a^0\) from each connected component, with a generating system. The parameter space on that fibre has finitely many connected components. By \hyperref[res:i7-images]{Lemma~\ref*{res:i7-images}} in \hyperref[BG-chap-translation-ag3.-the-image-of-a-generated-line-and-its-twists]{AG3}, every admitted line is a translate of one of the \(L_a^0\). Spread the representatives with a nonzero section each, on a finite étale cover of a dense open in the base of the family. The assertion that a line is isomorphic to some \(g^*L_a^0\) is constructible. Use nonzero sections of the difference and its inverse on the geometrically integral projective fibre, and project from the product with \(G\). The locus of failure of the universal assertion is the image of a constructible complement. We can therefore shrink the open to retain the assertion for \textbf{every} allowed line on every geometric fibre under consideration. As in \hyperref[BG-chap-restricted-l4.-rigidity-of-a-list-of-generated-classes]{L4} the open need only meet the generic fibre over each parameter point in the selected stratum. No bound on the height of \(g\) in this construction is asserted.

At the actual generic point take a finite Galois extension splitting the finite étale cover. One can take the cover of labellings, of bounded degree. For each chosen representative take the sum of its conjugates on the factor being used, writing \(D_a\) for the resulting norm bundle on \(F/K\), with its norm section. It is generated, as is seen after separable extension by multiplying generating sections and using base change. These lines and sections have bounded presentations over \(B\). Indeed the cover is the restriction of a finite étale morphism on the bounded open. Its geometric irreducible components over each parameter point can be retained on strata by spreading them and their generic degrees after finite parameter changes. Over the open where the maps are finite étale the norms are the determinants of multiplication for the sections with the corresponding determinant lines. Taking closures of their horizontal parts uses the same bounded equations. Repetitions in the Galois sum only give bounded integral factors.
\end{proof}

\begin{lemma}[Descent of the translation in rational classes]\label{res:i7-rational-translation}
For the degree \(M\) of \hyperref[res:i7-translation]{Proposition~\ref*{res:i7-translation}} and the norms of \hyperref[res:i7-norms]{Lemma~\ref*{res:i7-norms}}, averaging over conjugates gives \[M=M^0+b,\qquad M^0=\sum_a t_a D_a,\quad t_a\in\mathbb Q_{\ge0},
       \qquad b\in {\rm im}\,\phi_{m M^0}(\overline K)\otimes\mathbb Q,\tag{AG5}\label{formula:AG5}\] with \(m\) any positive common clearing multiple of the coefficients and line classes. More precisely the last group denotes geometric points of the image abelian variety tensored with \(\mathbb Q\). There exists \(g\in G(K)\otimes\mathbb Q\) with \(\phi_{M^0}(g)=b\) in rational line classes.
\end{lemma}
\begin{proof}
For a Galois group of order \(h\), a term of weight \(r\) with reference \(L_a^0\) contributes \((r/h)D_a\), counting repetitions. Every conjugate line minus its reference is in its reference's translation image, and \hyperref[formula:AG4]{(AG4)} for all occurring conjugates proves the assertion. To justify averaging if an individual translating point is only defined over an inseparable extension, use one extension of each automorphism to the algebraic closure. Only the reference lines are being normed, and these come from the specified separable cover. Equality \hyperref[formula:AG5]{(AG5)} is in rational line classes. A needed equality between two actual \(K\)-lines tested after scalar extension descends by the two-section test.

To obtain \(g\in G(K)\otimes\mathbb Q\) with \(\phi_{M^0}(g)=b\), choose a geometric preimage of a multiple by \hyperref[formula:AG5]{(AG5)}, clearing torsion. Let \(z\) be this lift over a finite extension \(E/K\), and let \(E_s\) be the maximal separable subextension. The ring \(E\otimes_{E_s}E\) is local Artinian with residue field \(E\), by pure inseparability. The two pullbacks of \(z\) differ by a point reducing to zero. Since \(d[p]=0\), multiplication by \(p\) pulls the ideal of the identity into its square. Iteration kills this difference by nilpotence, so \([p]^e z\) descends to \(E_s\) by faithful flatness for some \(e\). In characteristic zero simply take \(E_s=E\). Sum over a finite Galois closure and divide by the degree and the clearing factors in rational classes. No uniform exponent is needed.
\end{proof}

\subsection{AG5. Reduction to a bounded cube}\label{BG-chap-translation-ag5.-reduction-to-a-bounded-cube}

\begin{lemma}[Bounded generators modulo a divisible subgroup]\label{res:i7-translation-span}
Use the action of \hyperref[res:i7-isogeny]{Lemma~\ref*{res:i7-isogeny}} on the bounded diagrams of \hyperref[res:i7-translation]{Proposition~\ref*{res:i7-translation}}, with the kernel hypothesis \hyperref[formula:AG1]{(AG1)} and the fixed multiples specified there. There are finitely many points \(g_j\in G(K)\) with bounded presentations over dense opens of the bounded bases \(B\), and a divisible subgroup \(D\) of \(G(K)\), such that \[G(K)\otimes\mathbb Q
                   ={\rm im}(D)+\sum_j\mathbb Q\,g_j .\tag{AG6}\label{formula:AG6}\] The equality concerns rational spans, with \(D\) mapped to the tensor product.
\end{lemma}
\begin{proof}

In fact \(\alpha\) in \hyperref[formula:AG2]{(AG2)} has an inverse up to a positive integer factor, defined over \(K\). A multiple killing its finite kernel descends through the isogeny, which is faithfully flat. For the existence of the multiple, after geometric extension first kill the finite group of components of the kernel and then its local part by a power of \(p\). The differential of multiplication by \(p\) vanishes, so its iterates kill the maximal ideal of the finite local group. The vanishing of the resulting homomorphism on the kernel descends. Let \(\beta:\mathcal P\to G\) be such an inverse up to an integer and take \[
         D=\beta\bigl({\rm im}({\rm Pic}^0(R)(k)\to\mathcal P(K))\bigr).
\] This group is divisible by \hyperref[BG-chap-support-u3.-bounded-generators-on-a-smooth-model-with-vanishing-obstruction-group]{U3}. For \(z\in G(K)\), the line for \(\alpha(z)\) on \(R_K\) is an actual line, namely \(j^*(z^*H-H)\). It extends to a line on \(R\) by closure of a divisor and regularity. Its numerical class is in the kernel of \hyperref[formula:AG1]{(AG1)}. Hence \(\alpha(z)\) in rational classes is the sum of a restriction from \({\rm Pic}^0(R)(k)\) and a rational combination of the restricted generators of \hyperref[formula:AG1]{(AG1)}.

For each generator \(L_j\) take the fixed multiple geometrically algebraically trivial on the fibre. On the characteristic-zero generic diagram choose a preimage under \hyperref[formula:AG2]{(AG2)} over a finite extension. Existence can also be tested by constructibility of equality of lines via the two-section test with \(G\), using density of the selected diagrams. After shrinking to a finite étale cover, sum conjugates and descend to obtain \(g_j\) mapping to a positive multiple of \(L_j|_{R_K}\). Spread these finite equations, points and cleared line identities, then induct on complements. This gives bounded presentations, and applying \(\beta\) to the rational expression above gives \hyperref[formula:AG6]{(AG6)}.
\end{proof}

\begin{lemma}[Reduction to finitely many translated sums]\label{res:i7-translation-cube}
With \(M^0\) from \hyperref[res:i7-rational-translation]{Lemma~\ref*{res:i7-rational-translation}} and the \(g_j\) of \hyperref[res:i7-translation-span]{Lemma~\ref*{res:i7-translation-span}}, some \(u\in G(K)\) makes \(u^*M\) a rational convex combination of the translates of \(M^0\) by subset sums of the \(g_j\). Their pullbacks along \(j:R_K\to F\) admit effective representatives with bounded horizontal supports.
\end{lemma}
\begin{proof}
Write the point \(g\) of \hyperref[res:i7-rational-translation]{Lemma~\ref*{res:i7-rational-translation}} in \hyperref[BG-chap-translation-ag4.-reference-lines-and-arithmetic-descent]{AG4} as \(g_D+\sum r_jg_j\) in \hyperref[formula:AG6]{(AG6)}, \(g_D\) the image of an actual point of the divisible subgroup and \(r_j\) rational. Take the actual automorphism corresponding to \[
                 u=-g_D-\sum_j\lfloor r_j\rfloor g_j\in G(K).
\] The action on algebraically trivial classes is trivial. Consequently, in rational line classes, \[
           u^*M=M^0+\sum_j\{r_j\}\phi_{M^0}(g_j).
\] The right side is a convex combination of the finitely many classes \[
                \Big(\sum_{j\in I} g_j\Big)^*M^0
                   =\sum_a t_a\Big(\sum_{j\in I}g_j\Big)^* D_a
                        \qquad (I\subseteq\{1,\ldots,\#j\}).
\] Each \(D_a\) comes with a section and the points used in these vertices have bounded presentations. Pull the resulting effective divisors back along \(j:R_K\to F\) and take their horizontal closures. They belong to bounded presentations by the finite equations and diagrams, and give precisely the horizontal assertion of \hyperref[BG-chap-translation-ag1.-the-problem-over-the-actual-field]{AG1}. The original integer parts and the point \(g_D\) have disappeared from the list. The action preserves the absolute tensor as well, by wedging the relative tensor with a top frame of the base. In using the conclusion for a boundedness argument we compose the identification of fields with the indicated automorphism. This leaves the subfield \(K\), the marked discrepancies and every order on that subfield intact.
\end{proof}

\begin{corollary}[Translation of an effective class with a twist]\label{res:i7-twisted}
Keep the other hypotheses of \hyperref[res:i7-translation]{Proposition~\ref*{res:i7-translation}} and suppose instead that \(M\) is effective up to rational linear equivalence, and differs from a nonnegative rational combination of the bounded generated classes by a geometrically algebraically trivial rational class. The same conclusion holds.
\end{corollary}
\begin{proof}
The same averaging gives \(M-M^0\) geometrically algebraically trivial in rational classes. Clear denominators and take \(J\) for the reference sum, choosing \(x\) off an effective representative of the corresponding multiple of \(M\). The pullback of that representative to \(J\) in \hyperref[BG-chap-translation-ag3.-the-image-of-a-generated-line-and-its-twists]{AG3} has a nonzero section and numerically trivial class, so is trivial. Hence the difference from the corresponding reference sum is in the kernel of \(P_F\to J^\vee\). A multiple lies in its reduced identity component, which is exactly the translation image of the reference sum. This is all \hyperref[formula:AG5]{(AG5)} requires. If the sum is zero, effectivity and numerical triviality give rational linear triviality directly. The variant uses a single effective \textbf{total} class and still permits zero weights.
\end{proof}

\topic{36--42}{Recovery over a bounded base}
\subsection{HA1. Statement}\label{BG-chap-horizontal-base-ha1.-statement}\label{BG-chap-horizontal-base}

Let \(V\) be normal projective, \(A\) effective ample rational Cartier, \(K=k(V)\), allowing \(V\) a point and \(A=0\). An order is horizontal if trivial on \(K\). Given a model \(Y\) whose field contains \(K\) and a semiample rational Cartier degree \(Q\) on \(Y\), pull back to the normalized graph over \(V\) and localize at its generic point to define \(Q_K\). This definition allows a rational map to \(V\). In \hyperref[BG-chap-poles-p3.-actual-field-consequences]{P3} the ambient \(U_K\) is bounded with its marking and bare gap \(1/n\). Only \hyperref[BG-chap-horizontal-base-ha5.-from-a-horizontal-comparison-on-a-klt-residue-to-an-absolute-one]{HA5--6} require a bounded base. Their use and the subsequent TT operations are in total dimension at most \(d-1\), with the model, vanishing and comparison inputs of \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1}.

\subsection{HA2. The open where comparison is required}\label{BG-chap-horizontal-base-ha2.-the-open-where-comparison-is-required}

\begin{lemma}[The regular open and unmarked primes on a floor]\label{res:i7-open}
In the setting of \hyperref[BG-chap-horizontal-base-ha1.-statement]{HA1}, suppose \(Y\) has an effective principal marking \(\Sigma\) and
\[
             v(A)=0\quad(v\text{ an unmarked prime of }Y).\tag{HA1}\label{formula:HA1}
\] Then \(Y\dashrightarrow V\) is regular off the support of the trace of \(A\), with image there in \(V\setminus{\rm Supp}\,A\). If \(Y\) is rationally factorial and the pair is dlt, \hyperref[formula:HA1]{(HA1)} passes to each horizontal floor with its adjunction marking.
\end{lemma}
\begin{proof}
For \(U_i\) in \hyperref[BG-chap-vanishing-perturbing-at-tied-supports-and-at-the-exceptional-initial-test]{§I.6.7} the new primes come only from extracting zero orders. Small changes preserve primes, and the contractions extract none. At each unmarked prime we thus have \(A_Z(v)\le1\) on the original anticanonical model by \hyperref[formula:C1]{(C1)}. The marked discrepancy is one, giving \(v(\Sigma_Z)=0\), hence \hyperref[formula:HA1]{(HA1)} by \hyperref[formula:P8]{(P8)}.

Let \(G\) be the trace on \(Y\) of the Cartier pullback of \(A\), and let \(Y^\circ=Y\setminus{\rm Supp}\,G\). The rational map to \(V\) is regular on \(Y^\circ\) with image in \(V\setminus{\rm Supp}\,A\). Indeed the latter open is affine, and every function regular there has poles bounded by a multiple of \(A\) on \(V\). On \(Y^\circ\) all its prime orders are nonnegative, so the function is regular by normality. This gives the required morphism in the indicated field.

Assume \(Y\) rationally factorial dlt with its marking. Let \(E\) be a horizontal floor, with adjunction \(\Theta_E\). The open \(Y^\circ\) contains its generic point. More precisely \(G\le c(\Sigma-E)\) on \(Y\) for some finite \(c\). Therefore the complement of \(E\cap Y^\circ\) in \(E\) is supported on \(\Theta_E\) by \hyperref[formula:D2]{(D2)}. In particular every unmarked prime of \(E\) has its generic point in this open and its order on \(A\) vanishes. One can also work on a graph, where \[
                       0\le \overline A\le \overline G
\] for the Cartier pullbacks from \(V,Y\), by negativity as in \hyperref[formula:RA6]{(RA6)}. Thus every horizontal zero order of \(E\) has its base field inclusion given by the residue of the original one. A small factorialization or a birational contraction extracting no primes preserves \hyperref[formula:HA1]{(HA1)}.
\end{proof}

\subsection{HA3. The bounded comparison on the actual generic field}\label{BG-chap-horizontal-base-ha3.-the-bounded-comparison-on-the-actual-generic-field}

We use the following generic counterpart of \hyperref[formula:RA1]{(RA1)}. On a bounded effective normal projective model of the generic marked field, let \(P_K\) be semiample and a nonnegative rational combination of a bounded list of generated lines after a bounded separable extension, up to rational linear equivalence. Require \[Q_K\le P_K,\qquad
       Q_K(v)=P_K(v)
               \quad(v\text{ an unmarked horizontal prime on }Y).\tag{HA2}\label{formula:HA2}\] The inequality uses all generic orders on a common projective graph. The equalities concern only actual primes on \(Y\). Boundedness of the generic model means a polarized presentation \textbf{over its field}, as in \hyperref[BG-chap-restricted-l3.-the-bounded-polarization-over-the-actual-field]{L3}. As usual the graphs of the separate generated classes with that polarization have bounded presentations geometrically.

When a geometrically algebraically trivial twist is allowed, a merely geometric expression for \(P_K\) suffices. In the finite-type graph spaces used in the proof of \hyperref[res:i7-rigid]{Lemma~\ref*{res:i7-rigid}} in \hyperref[BG-chap-restricted-l4.-rigidity-of-a-list-of-generated-classes]{L4}, split the geometric generic irreducible components and choose one point on each. Spread their covers of the fibres, geometric irreducibility and chosen points after finite étale change and shrinking, then induct on complements. Each given line differs from a chosen line by an algebraically trivial class by connectedness. Average the chosen lines with their weights over a bounded Galois splitting field, dividing the norms by its degree. This gives an actual generated rational sum \(P_K^0\) with bounded graphs after splitting. Its difference from \(P_K\) is geometrically algebraically trivial since \(P_K\) is defined over \(K\). Add \(P_K-P_K^0\) to the allowed twist on the resolution once before all simultaneous comparisons. This preserves the total divisor in its frame.

\begin{proposition}[A comparison over the actual generic field]\label{res:i7-generic}
Use \hyperref[res:i7-pole-model]{Proposition~\ref*{res:i7-pole-model}} and the arithmetic inputs of \hyperref[res:i7-bare-fibre]{Corollary~\ref*{res:i7-bare-fibre}}. Construct \(U_i\) in \hyperref[BG-chap-vanishing-perturbing-at-tied-supports-and-at-the-exceptional-initial-test]{§I.6.7} starting from the same \(X\) with the completion transferred from the bare ample model. For any big semiample rational Cartier degree \(Q\) on \(U_i\), the degree \(Q_K\) admits the comparison \hyperref[formula:HA2]{(HA2)} on a bounded effective model over \(K=k(V)\), with the generated list after bounded separable extension.
\end{proposition}
\begin{proof}
For the big semiample degrees \(Q\) on \(U_i\), the birational system in divisible degrees stays generically finite on the generic graph. Use the display and cones of \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2} after its finite separable extension of bounded degree. Each unmarked horizontal prime of \(U_i\) has \(A_U=1\) by \hyperref[formula:P9]{(P9)}, unchanged by localization and étale extension of constants. Thus it lies on the model \(T_0\) displaying the exceptional orders with \(A_{U_K}\le1\). The trace of the principal marking there is effective since its discrepancies are at most the bare ones.

Let \(Q_0\) be the trace of the pullback of \(Q_K\) on \(T_0\). As in \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2}, express the strict transform on the smooth display geometrically by \hyperref[formula:C8]{(C8)}, descend the cleared line identity by the two-section test and push down. Thus \(Q_0\) is rational Cartier in the recorded span. Its divisible systems contain those of \(Q_K\) by the prime tests, so it is big. By the weak cones and product maps of \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2} its positive part \(P_K\) is a combination of the bounded generated list on a birational ample image with effective marking. At any order take a cleared section of \(Q_K\) avoiding its centre. Its order in the system of \(Q_0\) is at least the fixed error, giving \(P_K\ge Q_K\) on graphs. On \(T_0\) the effective fixed part gives \(P_K\le Q_0\), hence equality at every required prime. This proves \hyperref[formula:HA2]{(HA2)} after splitting. We record the descent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Over a finite Galois splitting extension of bounded degree the prime tests for the divisible systems of \(Q_0\) are invariant. They use precisely the generic bare primes and exceptional orders of bare discrepancy at most one, with the trace coefficients of \(Q_K\). Descend these spaces of functions with their multiplication, using one Veronese for the finitely many conjugates. Proj descends the ample model in the field. The positive part in its frame is the negative minimum section order divided by the grade in generated degrees, so both divisor and comparisons descend without descending the small factorialization.
\item
  The conjugate product of \hyperref[BG-chap-restricted-l3.-the-bounded-polarization-over-the-actual-field]{L3} gives a bounded polarization over the actual field, with the graph to the initial presentation. Indeed the conjugate maps have bounded degrees in the same coordinates. This also bounds the graphs of the split generated list jointly with the descended polarization, unchanged by a common rational principal adjustment.
\item
  Resolve bounded diagrams with their graphs, marked tensors and specified orders over the \textbf{actual} characteristic-zero function field of each parameter stratum. Centres need not split. To separate conjugate branches of an SNC arrangement, blow up crossing strata in decreasing codimension, taking whole disjoint orbits at each depth. Intersecting branches in the barycentric subdivision have different depths, so cannot be conjugate. Spread the resulting smooth projective resolution, strict SNC support, birational opens, equations and orders, using finite separable extension only to label geometric components and verify tests. As in \hyperref[formula:J16]{(J16)}, induction on closed complements excludes finitely many characteristics depending only on the diagrams.
\end{enumerate}
\end{proof}

\subsection{HA4. Generic restriction and a finite change of constants}\label{BG-chap-horizontal-base-ha4.-generic-restriction-and-a-finite-change-of-constants}

\begin{proposition}[Generic restriction and the field of constants]\label{res:i7-constants}
Assume (GM0) and use the bounded generic diagrams of \hyperref[BG-chap-horizontal-base-ha3.-the-bounded-comparison-on-the-actual-generic-field]{HA3}. Suppose \hyperref[formula:HA1]{(HA1)} and \hyperref[formula:HA2]{(HA2)} hold on the rationally factorial dlt model and a horizontal floor \(E\) of \(Y\) is displayed in a bounded generic signed resolution, with the bounded comparison map to the effective model of \(P_K\). Then \hyperref[formula:HA2]{(HA2)} holds for the restriction to \(E\), over the algebraic closure \(K_E\) of \(K\) in \(k(E)\). This is a finite separable extension of bounded degree, and \(k(E)/K_E\) is regular.
\end{proposition}
\begin{proof}

Compute \hyperref[formula:RA2]{(RA2)} over \(K\) on the \hyperref[BG-chap-horizontal-base-ha3.-the-bounded-comparison-on-the-actual-generic-field]{HA3} resolution. Use all split components of the specified prime with common decrease \(P_K(E)-Q_K(E)\). Only the graph inequality of \hyperref[formula:HA2]{(HA2)} enters \hyperref[formula:RA3]{(RA3)}, so the graph presentation of \(Q_K\) suffices. Choose general representatives after bounded separable splitting and a common sufficiently positive very ample member over \(K\). Before the common principal changes, \hyperref[formula:RA4]{(RA4)} is defined over \(K\), with its actual \(P_K\), signed negative part, specified decreases and ample member. Its divisible section algebra commutes with field extension. Hence the positive-\(s\) ample image descends. The limit Cartier degree descends by affine interpolation of two small positive rational parameters in the same relative interior, whose ample degrees are defined over \(K\) on the same normal model in the field. Indeed the Proj polarizations in divisible degrees have coefficients in their frames given by negative minimum section orders divided by degree. Thus the interpolation is of divisors. Apply \hyperref[BG-chap-restricted-l3.-the-bounded-polarization-over-the-actual-field]{L3} to the bounded split graph to bound the descended presentation, retaining the generated summands after splitting.

Normalize the retained prime and apply \hyperref[res:i7-restriction]{Lemma~\ref*{res:i7-restriction}} in \hyperref[BG-chap-saturation-ra3.-restricting-the-comparison]{RA3}, giving effective lc generic marking. As in \hyperref[formula:J16]{(J16)}, on the horizontal geometric generic diagrams split the normalization into geometrically integral normal components. Spread their finite maps, birational opens and geometric normality over finite étale covers. These compute normalization after the chosen étale extension by the same properties. Global functions on the projective integral normalization form \(K_E\) by normality. They commute with field extension and split as one copy of the splitting field per component, proving separability and the degree bound. Over it the function field is regular, with bounded polarization and generated restrictions. Divide the absolute tensor by the \(n\)-th power of a base top frame. That frame remains a basis under separable extension and the determinant identity commutes with logarithmic residue up to sign, preserving the scalar and discrepancy grid.

Restrict the globally effective difference \(P'_K-Q_K\) on the generic graph at \(E\), where it has coefficient zero. For the reverse estimate \hyperref[formula:RA6]{(RA6)} apply negativity only over the generic fibre of \(Y^\circ\to V\). There the trace is rational Cartier by closure on the rationally factorial \(Y\), effective and supported on \(\Sigma-E\) by \hyperref[formula:HA2]{(HA2)}. Thus the graph difference is bounded above there by pullback of a multiple of \(\Sigma-E\). This gives the \hyperref[BG-chap-saturation-ra3.-restricting-the-comparison]{RA3} equalities after restriction since \hyperref[res:i7-open]{Lemma~\ref*{res:i7-open}} in \hyperref[BG-chap-horizontal-base-ha2.-the-open-where-comparison-is-required]{HA2} places every horizontal unmarked prime of \(E\) in this open. These tests use normalized graphs over the actual fields and only the bounded resolutions.

The same proof with \(K\) replaced by \(K_E\) applies at a next horizontal floor. Use the normalization of \(V\) in \(K_E\) if necessary. Pulling the given base class to a finite normalization does not change its zero tests. On the open of a normal model where the map to \(V\) is regular it factors through this normalization by integral closure. The degrees of the constant extensions are multiplied only as many times as there are residues.
\end{proof}

\subsection{HA5. From a horizontal comparison on a klt residue to an absolute one}\label{BG-chap-horizontal-base-ha5.-from-a-horizontal-comparison-on-a-klt-residue-to-an-absolute-one}

\begin{proposition}[Absolute recovery over a bounded base]\label{res:i7-absolute}
Work in total dimension at most \(d-1\) with (GM0) and the model, vanishing and comparison inputs specified in \hyperref[BG-chap-horizontal-base-ha1.-statement]{HA1}. Let \((T,\Theta)\) be a projective normal klt residue pair with effective principal marking of index \(n\). Its field contains \(K=k(V)\), and write \(K_*\) for the algebraic closure of \(K\) in it. Assume \(K_*/K\) is finite separable of bounded degree. In these hypotheses only an \textbf{ample effective rational} class \(A\) on \(V\) is needed initially. Let \(B\) denote the normalization of \(V\) in \(K_*\) and \(A_B\) the finite pullback. Assume the following.

\begin{itemize}
\tightlist
\item
  At each unmarked prime of \(T\) the order on \(A\) is zero. There is a projective model \(T_0\to B\) in the same marked field with effective trace dominating \(c h^*A_B\) for some \(c>0\), \(h:T_0\to B\) the structural morphism.
\item
  A semiample rational Cartier degree \(Q\) on \(T\) has \hyperref[formula:HA2]{(HA2)} over \(K_*\), with a bounded actual effective geometrically klt generic presentation \(F/K_*\). We allow \(Q\) non-big.
\end{itemize}

Then, provided \(V,A\) are bounded with a fixed very ample multiple of \(A\), there is a bounded \textbf{absolute} effective model with a semiample degree equal to \(Q\) on common graphs, up to the specified field identification, and presented by the generated list of \hyperref[BG-chap-saturation-ra1.-data-for-one-restriction]{RA1}. We also allow the upper degree in \hyperref[formula:HA2]{(HA2)} to be \(P+\gamma\), with \(P\) as in \hyperref[BG-chap-horizontal-base-ha3.-the-bounded-comparison-on-the-actual-generic-field]{HA3} and \(\gamma\) a rational Cartier class over \(K_*\), geometrically algebraically trivial on a bounded smooth generic resolution.
\end{proposition}
\begin{proof}
For the twist, \hyperref[formula:AG2]{(AG2)} makes \(\gamma\) a pullback from \(F\) geometrically. After clearing the twist, a geometric preimage under \hyperref[formula:AG2]{(AG2)} gives the difference of two actual lines over some finite extension. For its finite flat projection \(u\) use \({\rm Nm}_u L=\det(u_*L)\otimes\det(u_*\cO)^{-1}\). Formation commutes with base change by local freeness. After geometric extension, filtering the Artinian factors gives the sum of conjugates with their lengths. Its pullback is the extension degree times the cleared twist, by the projection formula. Divide in rational classes and absorb the principal adjustment in the frame. The resulting total upper degree is effective up to rational equivalence by comparison with \(Q\) and generation, so \hyperref[res:i7-twisted]{Corollary~\ref*{res:i7-twisted}} from \hyperref[BG-chap-translation-ag5.-reduction-to-a-bounded-cube]{AG5} applies.

For \(V\) a point, \(K_*=k\). In the twisted case the kernel in \hyperref[formula:AG1]{(AG1)} is zero, so after translation \hyperref[BG-chap-translation-ag5.-reduction-to-a-bounded-cube]{AG5} gives a nonnegative sum of bounded generated classes on \(F\), by injectivity of pullback on line classes. Use the same field identification for \(Q\). In either case \hyperref[formula:HA2]{(HA2)} now gives \hyperref[formula:RA1]{(RA1)}, so \hyperref[BG-chap-saturation-ra4.-the-klt-case-including-degrees-of-smaller-numerical-dimension]{RA4} gives the graph equality. Now assume \(\dim V>0\). We prove this first assuming \(B,A_B\) are bounded with a bounded very ample multiple and \(B\) is of Fano type. We justify these assumptions in \hyperref[BG-chap-horizontal-base-ha6.-bounding-the-base-of-constants]{HA6}. If the generic field over \(K_*\) has dimension zero use \(F={\rm Spec}\,K_*\) and the bounded base model, with its effective marked trace from the birational \(T_0\to B\). There is no horizontal class in that case. The effective klt principal marking on the bounded \(B\) is bounded by its canonical degree. Its signed resolution can display all primes of discrepancy at most one as in \hyperref[BG-chap-saturation-ra4.-the-klt-case-including-degrees-of-smaller-numerical-dimension]{RA4} and one applies \hyperref[BG-chap-support-u4.-moving-all-vertical-coefficients-into-bounded-supports]{U4} directly, omitting the generic height and AG steps.

In positive relative dimension apply \hyperref[res:i6-selected-height]{Proposition~\ref*{res:i6-selected-height}} in \hyperref[BG-chap-vanishing-alt-height-and-polarization]{§I.6.20} and Vanishing §§\hyperref[BG-chap-vanishing-heights-of-a-polarized-generic-fibre-along-curves]{I.6.9}--\hyperref[BG-chap-vanishing-from-the-curves-to-the-original-field]{I.6.10} to the polarized \(F\). The generic extension over \(K_*\) is regular by geometric integrality. The effective model \(T_0\) supplies a prolongation of discrepancy at most one at every base prime. General complete intersection curves on the bounded normal base avoid its singular set and the other codimension-two exceptions. They have bounded genus. All lattice tests are over base DVRs. Use the bounded twist \(bH-K_B\) of Vanishing \hyperref[BG-chap-vanishing-finite-covers-of-the-bounded-base]{§I.6.8.2} with \(H\) very ample. The descended polarization of \hyperref[formula:J12]{(J12)} from the invariant anticanonical sections of \hyperref[BG-chap-vanishing-descending-the-marked-field]{§I.6.10.4} is a bounded power of the original one, so the generated list retains bounded graphs. A marked resolution gives the bounded smooth signed presentation \(R\to B\) with generic morphism to \(F\) needed for \hyperref[BG-chap-translation-ag1.-the-problem-over-the-actual-field]{AG1}.

On the smooth signed resolution we may display every order of discrepancy at most one. All primes of \(T\) and \(T_0\) are then displayed. Apply \hyperref[BG-chap-dfield-relative-picard-rp1.-the-target]{RP1--5} with \(A_B\) and \(T_0\), to obtain \hyperref[formula:AG1]{(AG1)}. Apply \hyperref[BG-chap-translation-ag1.-the-problem-over-the-actual-field]{AG1--5} to the generic upper degree of \hyperref[formula:HA2]{(HA2)}, using the effective variant for a twisted sum. Change the field identification by this automorphism over \(K_*\). It preserves the tensor and hence the set of all orders of discrepancy at most one. Thus every prime of the reidentified \(T\) is still displayed, without requiring an automorphism of the resolution. It also preserves their order on \(A_B\). After a common rational principal change the upper degree now has effective horizontal representative on a bounded list. On \(R\) this dominates the horizontal trace of \(Q\) with equality at all horizontal unmarked primes of \(T\) by \hyperref[formula:HA2]{(HA2)}. At the finitely many horizontal marked primes of \(T\), insert the exact coefficients of \(Q\). These are on the positive support of the signed trace. We have obtained the horizontal majorant of \hyperref[res:i7-vertical]{Lemma~\ref*{res:i7-vertical}} in \hyperref[BG-chap-support-u4.-moving-all-vertical-coefficients-into-bounded-supports]{U4}.

Apply \hyperref[BG-chap-support-u4.-moving-all-vertical-coefficients-into-bounded-supports]{U4} over \(B\). Its proof needs only that an unmarked prime of \(T\) have zero order on \(A_B\). Indeed that is precisely the condition ensuring that increasing a negative coefficient outside the positive marking changes no prime test of \(T\). Resolutions of \(B\) have the required first and second vanishing by lower D at zero, small factorialization and \hyperref[formula:V1]{(V1)} as in \hyperref[BG-chap-support-u4.-moving-all-vertical-coefficients-into-bounded-supports]{U4}, since \(B\) is of Fano type. This gives the full \hyperref[formula:U1]{(U1)} with equality at every prime of \(T\).

We explain the non-big refinement of \hyperref[BG-chap-support-u2.-signed-supports]{U2} that finishes \hyperref[BG-chap-horizontal-base-ha5.-from-a-horizontal-comparison-on-a-klt-residue-to-an-absolute-one]{HA5}. With the notation \(U_R\) for the majorant of the trace \(Q_R\) on \(R\), take a sufficiently small rational \(\lambda>0\). The bounded klt support box of \hyperref[BG-chap-support-u2.-signed-supports]{U2} contains the boundaries corresponding to \[
                 N+\lambda(U_R+sL),\qquad 0\le s\le1 ,
\] where \(L\) is a bounded general very ample member. Here \(N\) is the negative part of the signed trace. Even when \(Q\) is non-big, these parameters are big for \(s>0\), by \(U_R\ge Q_R\). Use the fixed cell and positive product image for a sequence \(s\downarrow0\) from \hyperref[BG-chap-saturation-ra2.-proof-by-perturbing-on-the-smooth-display]{RA2}. In its notation the same section test gives \(M_0\ge Q\). Conversely \(M_0\le U_R+N/\lambda\) on \(R\), and this last bound equals the coefficients of \(Q\) at \textbf{all primes of \(T\)} displayed there. Indeed \(N\) vanishes at those orders. Thus every section of a divisible multiple of \(M_0\) is a section of the corresponding multiple of \(Q\), giving \(M_0\le Q\) on graphs by generation. The fixed error at zero contains \(N\) since \(U_R\ge Q_R\). As in \hyperref[BG-chap-saturation-ra2.-proof-by-perturbing-on-the-smooth-display]{RA2} every component of \(N\) is absent from the positive product image. We have produced an absolute bounded effective model carrying \(Q\) exactly, with all the generated classes. A field reidentification from \hyperref[BG-chap-translation-ag5.-reduction-to-a-bounded-cube]{AG5} can now be undone. This proves the assertion of \hyperref[BG-chap-horizontal-base-ha5.-from-a-horizontal-comparison-on-a-klt-residue-to-an-absolute-one]{HA5}, and in particular it gives \hyperref[formula:RA9]{(RA9)} of \hyperref[res:i7-rounded-vanishing]{Corollary~\ref*{res:i7-rounded-vanishing}} whenever the rounding hypothesis there holds.
\end{proof}

\subsection{HA6. Bounding the base of constants}\label{BG-chap-horizontal-base-ha6.-bounding-the-base-of-constants}

\begin{lemma}[The normalized base of constants]\label{res:i7-normalization}
In the setting of \hyperref[BG-chap-horizontal-base-ha5.-from-a-horizontal-comparison-on-a-klt-residue-to-an-absolute-one]{HA5} with \(\dim V>0\), assume \(V,A\) bounded with fixed very ample \(mA\) and \([K_*:K]\) bounded. Then \(B\) is of Fano type and \(B,A_B\) are bounded with a bounded very ample Cartier multiple of \(A_B\).
\end{lemma}
\begin{proof}
The extension over \(K_*\) is regular by geometric integrality of \(F\), so \(T_0\to B\) is a contraction by Stein factorization and normality. In positive generic dimension use the bounded generic lemma of Complements \hyperref[BG-chap-complements-a-generated-moduli-divisor-from-bounded-arithmetic-generic-pairs]{§I.5.8} for \hyperref[formula:B8]{(B8)} with \(L_0=0\) and the bounded effective generic model \(F/K_*\), possibly birational to the given generic fibre. Divide the same tensor by the base frame on \(F\). The alterations, relative forms and generated line of Complements \hyperref[BG-chap-complements-a-generated-moduli-divisor-from-bounded-arithmetic-generic-pairs]{§I.5.8} require only this marked fibre, and \hyperref[formula:B12]{(B12)} uses the same field extension and tensor, so the thresholds, generation and denominator conclusions apply to \(T_0\). Changing the scalar adds a principal divisor divided by \(n\) to the moduli calculation. In generic dimension zero the fields coincide. With \(L_0=0\) the discriminant is the crepant trace of the original marking, effective on \(B\), and \(n(K_{B^\prime}+D_{*,B^\prime})=-\operatorname{div}_{B^\prime}\alpha\) on every model \(B^\prime\) by \hyperref[formula:B5]{(B5)}. Thus \(n\mathbf M_*=\operatorname{div}\alpha\) is principal and generated.

The discriminant \(\mathbf D_*\) has bounded denominator \(q\), with positive thresholds by klt and the SNC minimum over each DVR, hence thresholds at least \(1/q\). Above each base prime \(D\) a prime on \(T_0\) of multiplicity \(e\) gives \(1-D_{*,B}(D)\le 1/e-cA_B(D)\), so \(D_{*,B}\ge cA_B\). The diluted representative of \hyperref[BG-chap-crossing-n4.-bounding-the-fractional-map]{N4} therefore gives a completion with gap \(1/(2q)\). Subtract \(cA_B\) to get a log Fano witness and apply lower C with its family assertion. The reduced support of \(A_B\) has degree at most \(q\) times the completion boundary degree, bounded by the canonical degree. The Cartier cycle \(mA_B\) has coefficients bounded by the finite normalization degree times the maximum coefficient of \(mA\). Mark its divisorial ideal by reflexive extension on normal fibres as in Complements \hyperref[BG-chap-complements-a-finite-collection-of-compact-families]{§I.5.8.1}. Openness of invertibility and properness give the Cartier test on whole fibres, hence on horizontal generic diagrams by density. Ampleness follows by finite pullback. Apply the open tests and induction of \hyperref[BG-chap-crossing-n4.-bounding-the-fractional-map]{N4}, recording the morphism by the pulled system of \(mA\).
\end{proof}

\subsection{SB6. The actual field of the intermediate base}\label{BG-chap-height-sb6}\label{BG-chap-height}

\begin{proposition}[Height bounds over a finitely generated field]\label{res:i7-intermediate}
For \hyperref[BG-chap-dfield-tower-comparison-tt4.-height-over-a-finite-normalization]{TT4} we need the construction of §§\hyperref[BG-chap-vanishing-finite-covers-of-the-bounded-base]{I.6.8.2} and \hyperref[BG-chap-vanishing-heights-of-a-polarized-generic-fibre-along-curves]{I.6.9}--\hyperref[BG-chap-vanishing-from-the-curves-to-the-original-field]{I.6.10} over a finitely generated field \(K/k\). When resolving a model over \(k\), include \(\operatorname{trdeg}_k K\) in the dimension bound. In TT4 the total dimension is at most \(d-1\). Let \(B/K\) be a bounded geometrically normal, geometrically integral projective base of dimension \(s>0\), \(L=K(B)\). We use the finite normalization bound over \(B\) and, in positive relative dimension, the height bound of \hyperref[BG-chap-vanishing-alt-height-and-polarization]{§I.6.20}. Assume there a bounded polarized geometrically klt generic presentation over \(L\) of a regular extension \(\mathcal F/L\) with effective geometrically klt trace of the prescribed principal tensor of exponent \(n\), the two tests of Vanishing \hyperref[BG-chap-vanishing-two-uniform-local-and-global-trace-tests]{§I.6.9.1}, and a prolongation of discrepancy at most one over each prime of \(B\). With the characteristic bounds of those sections, finite separable extensions of bounded degree with reduced divisorial branch of bounded degree give bounded normalizations over \(K\). In positive relative dimension one obtains a bounded smooth signed resolution over \(K\) retaining the map to \(B\), the relative tensor and the polarized generic presentation up to a bounded Veronese.
\end{proposition}
\begin{proof}

Divide the absolute tensor by the \(n\)-th power of a rational top form of \(K/k\). At orders trivial on \(K\), localization over a smooth \(k\)-model of \(K\) in that frame computes the relative dualizing marking in codimension one. The lattice construction of Positive adjoint tests \hyperref[BG-chap-vanishing-alt-height-and-polarization]{§I.6.20} with these prolongations uses closures, normalizations and blowups over the actual DVRs. All fields have finite \(p\)-bases.

\textbf{Universal linear sections.} Take \(s-1\) hyperplanes with coefficients \(\lambda_{ji}\) algebraically independent over \(K\), and \(K'=K(\lambda_{ji})\). When \(s=1\) no parameters are needed. The resulting curve \(C\) over \(K'\) is smooth geometrically integral of bounded genus by general hyperplane sections of the normal geometric base, avoiding its singular set of codimension at least two. These bounded tests can equally be retained by spreading from characteristic-zero generic diagrams. The incidence over \(B\subset\mathbb P^N\) for all affine coefficients is a vector bundle, locally obtained by solving for one coefficient in each equation. The incidence over any normal model over \(B\) or finite normalization of \(B\) is the pullback vector bundle, hence normal. Localization at the generic coefficient point thus gives normal sliced models. The extension \(K'(C)/L\) is purely transcendental by the same solving. The geometric generic tests and tensors are unchanged by this extension. In applying the lattice argument of Positive adjoint tests \hyperref[BG-chap-vanishing-alt-height-and-polarization]{§I.6.20} a regular resolution can be taken before slicing by spreading to \(k\), resolving, localizing over \(K\), pulling back the vector bundle and then localizing at the generic coefficient point. This also works for the graph of a resolution of the given generic polarization. The argument therefore needs no resolution input of dimension enlarged by the number of parameters.

For any prime of \(B\) the slice is a closed integral point over \(K'\) of degree its intersection with \(H^{s-1}\), with \(H\) the embedding hyperplane. In fact its incidence is integral, and the generic cuts have the expected dimension and intersection degree, including inseparable degrees. A prime on the total model dominating that divisor survives on the slice by the same incidence calculation. Orders of functions from the old field are unchanged by the vector bundle pullback and localization. In particular a ramified prime of a finite normalization keeps its index above this sliced point. A parameter and the unit times its \(e\)-th power giving the index still have exactly those orders. This proves the branch comparison without geometric reducedness of the initial divisorial branch. Other closed points of \(C\) lie over the generic point of \(B\) by dimension. Vertical primes there dominate the old total model, since a non-dominating bundle divisor comes from a divisor and horizontal divisors still dominate \(C\).

For the canonical frames let \(x_0\) be the denominator coordinate. In the chart \(x_0\ne0\) wedge an old absolute top form with the differentials of the independent coefficients \(\lambda_{ji}\) for \(i\ne0\). In the chart \(x_l\ne0\), expressing this in the corresponding independent coordinates gives determinant \(\pm(x_0/x_l)^{s-1}\), by solving the linear equations. Thus the added divisor is exactly \((s-1)H_C\). Divide at the smooth generic point by the wedge of the old constant-field basis and \textbf{all} coefficient differentials, obtaining the adjunction frame over \(K'\). The same calculation on the total model gives \hyperref[formula:V24]{(V24)} at the retained prime tests for the old tensor extended by the \(n\)-th power of the independent coefficient wedge. After removing the added canonical term in \hyperref[formula:V24]{(V24)}, the adjusted trace is zero at the new vertical tests and unchanged at pullbacks. The relative generic tensor is unchanged.

\textbf{Trace and descent.} Use absolute Cartier in \hyperref[formula:V25]{(V25)} at the retained primes. A regular codimension-one point here is essentially smooth over the perfect \(k\) and Cartier on its absolute top differentials preserves regularity. The relative geometric trace tests of \hyperref[BG-chap-vanishing-two-uniform-local-and-global-trace-tests]{§I.6.9.1} are unchanged. For the scalar functional on \(K'(C)\) use a \(p\)-basis of \(K'\) and one separating embedding ratio on \(C\). The monomials with exponents between zero and \(p^e-1\) give the full basis over \(p^e\)-powers. Only the ratio costs poles, at most \((p^e-1)H_C\). Thus the bounds on \(a_j,b_j\) and \hyperref[formula:V26]{(V26)} retain the same constants. For \hyperref[formula:V26]{(V26)} wedge with the absolute base form including the constant-field differentials, whose poles were just computed. Riemann--Roch on the smooth curve counts the actual closed-point degrees.

The orbit and Galois frame calculation of \hyperref[BG-chap-vanishing-from-the-curves-to-the-original-field]{§I.6.10} takes place over the original \(L\). Bounded polar degrees of frame-independent Plücker ratios on the universal curve bound their original polar intersections on \(B\) by the incidence calculation. The finite étale orbit and frame algebra just base changes to \(K'(C)\), and the change of frame over the curve gives the same algebra. Use the trace determinant of \hyperref[BG-chap-vanishing-controlling-the-branch-and-frames]{§I.6.10.3} to bound its branch degree there. The ramification comparison above bounds the original branch on \(B\), including residue degrees. Passing to the splitting field adds no divisorial branch. Its degree is bounded and taken below \(p\) as in \hyperref[BG-chap-vanishing-equations-of-the-orbit-closure-on-the-bounded-base]{§I.6.10.2}.

For the finite normalization step of \hyperref[BG-chap-vanishing-finite-covers-of-the-bounded-base]{§I.6.8.2} take an effective representative of \(aH-K_B\) for bounded \(a\) by the reflexive sheaf argument there, using \(\Omega^1_{B/K}\) since geometric normality gives smoothness in codimension one. For a finite normalization \(B'\to B\) in a finite separable extension of bounded degree with bounded divisorial branch, the DVR formula in the absolute top frames has coefficient \(e-1\) by tameness and separable residue extension. Hence \(a'H_{B'}-K_{B'}\) is effective up to linear equivalence for bounded \(a'\) as there. Use the same absolute Cartier calculation. The Frobenius sheaves are finite over these \(F\)-finite fields, and the projection formula and Serre argument generate the source after the fixed target twist. This gives the uniform birational series, degree and bounded algebraic normalization with its map and action as in \hyperref[BG-chap-vanishing-finite-covers-of-the-bounded-base]{§I.6.8.2}. If the constants split after finite extension, their degree is at most the field degree, and geometric presentations can retain the separate components. In spreading the finite normalization one may work over the characteristic-zero field of definition of a parameter stratum, keeping its finite map and birational opens. Geometric normality of the normalization, including disconnected normal schemes, holds there in characteristic zero and spreads. The resulting finite birational map with a dense open on each component is the normalization on the selected diagrams.

In the degree calculation of \hyperref[BG-chap-vanishing-finite-covers-of-the-bounded-base]{§I.6.8.2} a finite normalization may have several geometric components. Since \(B\) is geometrically integral, the finite separable extension of \(K(B)\) is separably generated over \(K\). The image is geometrically reduced, by tensoring the inclusion of each affine coordinate ring into this field with \(\overline K\). The number of geometric components is bounded by the extension degree. The dimension of the vector space spanning the affine cone of the image is at most the sum of the dimensions of the corresponding spans for those components. Each summand is at most the degree of that component image plus its dimension by nondegeneracy in its own span. This gives the same boundedness conclusion when the constants split.

The invariant coordinates of \hyperref[BG-chap-vanishing-descending-the-marked-field]{§I.6.10.4} now include the relative tensor over \(K\) in bounded coordinates. Take a separating basis relative to \(K\) among the invariant generators, available by regularity of \(\mathcal F/K\), and do the differential calculation on the smooth dense chart relative to \(K\). Retain the base map and the polarized generic presentation as in \hyperref[formula:J12]{(J12)}, up to a bounded Veronese. The invariant anticanonical sections of \hyperref[BG-chap-vanishing-descending-the-marked-field]{§I.6.10.4} give this map over \(L\), hence its graph closure over \(K\). A bounded smooth signed resolution with its map to \(B\) can be taken over \(K\) itself. Resolve over the characteristic-zero generic field of definition of each parameter stratum. Use Bierstone--Milman \cite[Theorems~1.1 and 1.3]{BM}, for resolution and principalization on the smooth resolution, marking graphs first. On the smooth model \(M\) take the product ideal of the marks and exceptional support with \(N=M\), empty initial boundary and order one. The final transform is the unit ideal, so the total pullback has SNC support. Morphisms, smoothness, geometric SNC charts and the divisor identities spread. Finitely many components and further tests can be split over finite separable extensions of bounded degree. For disjoint smooth components inside the geometric splitting one may blow up their union before splitting. In particular one can use successive barycentric subdivisions of the entire SNC complex for bounded monomial vectors. This construction is defined over the original field, blowing the strata in order of decreasing codimension with separated strict transforms. In a barycentric subdivision the coordinates of a vector in its new smooth cone are the successive differences of the sorted old coordinates, including the least coordinate. With more than one positive integer coordinate their sum strictly decreases. Boundedly many such subdivisions therefore display all required bounded vectors.
\end{proof}

\par\bigskip

\clearpage
\nextcontentspage
\section{Comparisons over successive bases}\label{rev:I8}\markright{I.8\enspace Comparisons over successive bases}
The preceding comparison is first applied in smaller dimension. We
specify that dimension before passing through auxiliary bases. The descent
argument tracks the degree as well as its supporting model.

\topic{1--8}{The entry comparison and its dimension}
\subsection{HC12. A bounded open in the actual generic field}\label{BG-chap-horizontal-hc12.-a-bounded-open-in-the-actual-generic-field}\label{BG-chap-horizontal}\label{group-D.4}

Use \hyperref[BG-chap-poles-p1.-an-order-of-smallest-bare-discrepancy]{P1--3}, \hyperref[BG-chap-poles-p5.-which-original-primes-can-escape-the-bare-test]{P5}, \hyperref[BG-chap-restricted-l1.-what-has-to-be-bounded]{L1--3} and Vanishing \hyperref[BG-chap-vanishing-perturbing-at-tied-supports-and-at-the-exceptional-initial-test]{§I.6.7} with the indicated model and arithmetic hypotheses, including the bounded generic Fano diagrams. In \hyperref[res:i6-prescribed-place]{Lemma~\ref*{res:i6-prescribed-place}} and the subsequent construction use the same \(X\), the transferred completion and the minimizing place \(S\) of \hyperref[res:i7-pole-model]{Proposition~\ref*{res:i7-pole-model}}. Use \(Z\) for the \textbf{support} image of \hyperref[BG-chap-vanishing-perturbing-at-tied-supports-and-at-the-exceptional-initial-test]{§I.6.7}, \(C\to Z\) for its intermediate model, and \(U\to V\) for \hyperref[formula:P1]{(P1)}. Put \(K=k(V)\), allowing \(K=k\). We retain the possibly nonzero vertical marking \(u^*A\) in \hyperref[formula:P1]{(P1)}. No bound on \(V\) or on \(A\) is assumed.

\begin{lemma}[An open immersion at all active centres]\label{res:i8-generic-open}
Under the hypotheses of HC12 let \(O=C\setminus{\rm Supp}\,B_C\). The map to \(V\) is regular on \(O\) with image disjoint from \({\rm Supp}\,A\). Every zero order with centre meeting \(O\) is horizontal. Over \(K=k(V)\) the actual generic fibre \(O_K\) embeds as an open in a bounded normal projective model \(Z_0\) with effective lc trace. The graph with \(U_K\) and the two transforms of \(S\) are bounded, though the open may vary.
\end{lemma}
\begin{proof}
On every common graph we have \[0\le \overline A\le c\,\overline B_C\tag{HC13}\label{formula:HC13}\] for some \(c\), using actual Cartier pullbacks. Indeed a prime of \(C\) is either an original prime of the variety at the ample test or the added order \(S\), by \hyperref[BG-chap-vanishing-the-model-over-the-support-image]{§I.6.7.1}. At an unmarked original prime, marked discrepancy one and \hyperref[formula:C1]{(C1)} force zero pullback order for the marking on the anticanonical model. Thus \hyperref[formula:P8]{(P8)} gives order zero on \(A\). At \(S\) the same holds by horizontality. Hence the trace of \(\overline A\) on \(C\) is supported on \(B_C\). On the graph \(\overline A-c\overline B_C\) is nef over \(C\), so negativity proves \hyperref[formula:HC13]{(HC13)}. The rational map to \(V\) is regular on \(O\) with image in \(V\setminus{\rm Supp}\,A\), by the affine argument of \hyperref[BG-chap-horizontal-base-ha2.-the-open-where-comparison-is-required]{HA2}. \textbf{Every zero order with centre meeting \(O\) is horizontal.} In fact by \hyperref[formula:HC13]{(HC13)} it has order zero on \(A\), so it is a zero order of \((U,S_U)\), and \hyperref[BG-chap-poles-p1.-an-order-of-smallest-bare-discrepancy]{P1} applies. This includes all active tests on every resolution in \hyperref[BG-chap-vanishing-an-ample-perturbation-on-a-resolution]{§I.6.7.2}.

Take \(Q_C=H_C+\epsilon B_C\) for small positive rational \(\epsilon\). It is ample since \(H_C\) comes from an ample degree on \(Z\) and \(B_C\) is ample over \(Z\). For \(C=Z\) use openness of ampleness. Take the normalized graph of \(C\dashrightarrow V\), and let \(Y\) be its generic fibre over \(K\). Write \(Q_Y\) for the pullback from \(C\). There is a morphism \(j:Y\to C\times_k K\) by the graph, and \(Q_Y\) is the pullback of the ample degree there. The graph before normalization is a closed subscheme of \(C\times_k V\). Thus \(j\) is finite onto its image and \(Q_Y\) is ample. Over \(O\) the generic graph is the actual generic fibre \(O_K\) of \(O\to V\), an open of \(Y\).

Use the construction of \hyperref[BG-chap-horizontal-base-ha3.-the-bounded-comparison-on-the-actual-generic-field]{HA3} with \(Q_Y\). The hypotheses for the bare list in that construction hold for the unmarked primes of \(O_K\) by \hyperref[formula:P9]{(P9)}, since each is the generic localization of an unmarked prime of \(C\). The one remaining prime of the marking on \(O_K\) is \(S\), and \textbf{it too lies on that list}, since it is a prime on \(U_K\). Localization over a smooth base open divides the absolute dualizing frame by a base top frame. In tensor power \(n\) this preserves discrepancies at horizontal orders even for inseparable centre residues. Thus there is a bounded normal projective model \(Z_0/K\) of the same field with effective lc trace, and an ample rational Cartier degree \(P_0\), with \[\Delta=q^*P_0-p^*Q_Y\ge0,\qquad
                     (p_*\Delta)|_{O_K}=0\tag{HC14}\label{formula:HC14}\] on a normal projective graph \(Y\xleftarrow{p}\Gamma\xrightarrow{q} Z_0\). Indeed in \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2}, inclusion of the \(Q_Y\)-systems gives the first inequality at all orders. The fixed effective error for the trace on \(T_0\) gives the reverse inequality at every prime on \(T_0\), hence equality at all primes of \(O_K\). The trace on \(T_0\) is effective for the principal marking because its discrepancy there is at most the bare one. The weak cone image extracts nothing. The descent of the complete systems, polarization, graph to \(U_K\) and generated list follows from items~1--2 in the proof of \hyperref[res:i7-generic]{Proposition~\ref*{res:i7-generic}}. This does not require any assertion about primes on \(Y\setminus O_K\). In particular one uses the weak cone construction \textbf{before} any saturation at a chosen floor.

The birational identification induces an open immersion \[O_K\ \longrightarrow\ Z_0 .\tag{HC15}\label{formula:HC15}\] By negativity on \(O_K\) the effective relatively nef difference in \hyperref[formula:HC14]{(HC14)} vanishes over this open, including entire inverse images. Thus \(q\) contracts each \(p\)-fibre there. Conversely \(\Delta\) is anti-nef over \(Z_0\). On a geometric \(q\)-fibre meeting the complement of \({\rm Supp}\,\Delta\), the support misses the whole fibre. Indeed an irreducible component meeting both the support and its complement would carry a nonzero effective Cartier divisor in a divisible multiple, of positive degree against general ample complete intersections, contrary to anti-nefness. Propagate across components by connectedness. We use \href{https://stacks.math.columbia.edu/tag/03H2}{Stacks, Theorem 37.53.5, Tag 03H2}, since both graph projections have direct image of the structure sheaf equal to the structure sheaf by normality. On such a fibre \(p^*Q_Y\) is numerically trivial, so \(p\) contracts it to one point. In particular \(p^{-1}(O_K)\) consists of full \(q\)-fibres. Their image is open by properness. The two projections descend through one another over these opens. Indeed a map constant on each geometric fibre lands above a neighbourhood of any base point in a single affine chart of its target, by properness applied to the complement of the chart. The chart functions descend by the direct image identity. The descended maps are inverse by the common dense open. This proves \hyperref[formula:HC15]{(HC15)} over \(K\).

Denote by \(S_0\) the closure of \(S\) in \(Z_0\). The open in \hyperref[formula:HC15]{(HC15)} may depend on the unbounded data. The pair of diagrams \(U_K,Z_0\) with \(S_U,S_0\) and their birational graph is bounded over \(K\) by \hyperref[BG-chap-restricted-l3.-the-bounded-polarization-over-the-actual-field]{L3}, since this prime survives. In particular \hyperref[formula:HC15]{(HC15)} gives a bounded local model simultaneously at the generic centres of \textbf{all} the active orders, without a bound on their monomial weights.
\end{proof}

\subsection{HC13. The relative ample model of the chosen prime}\label{BG-chap-horizontal-hc13.-the-relative-ample-model-of-the-chosen-prime}

Write \(C^+\to C\) as in \hyperref[BG-chap-vanishing-an-ample-perturbation-on-a-resolution]{§I.6.7.2}. Factor the relatively semiample \(S^+\) through its relative ample model \[
                   C^+\longrightarrow C^\dagger\longrightarrow C .
\] Both arrows are birational and small, by smallness of the composite. The effective strict transform \(S^\dagger\) is rational Cartier and ample over \(C\), and its pullback to \(C^+\) is \(S^+\) in actual frames. These assertions follow by using a generated multiple, descending the corresponding section and comparing at every prime. For a normal small model with relatively ample rational Cartier transform of a prescribed Weil divisor, each divisible grade of the relative section algebra is the divisorial sheaf of that grade on the base, by the prime test. Hence the small model is unique over the base, as relative Proj, also on restriction to any open. The same calculation commutes with localization at the generic point of \(V\) over \(O\).

\begin{lemma}[A bounded small model of the chosen prime]\label{res:i8-small-prime}
For the diagram of \hyperref[res:i8-generic-open]{Lemma~\ref*{res:i8-generic-open}} there is a bounded small projective model \(Z_0^\dagger\to Z_0\) over \(K\) with relatively ample rational Cartier transform \(S_0^\dagger\). By uniqueness its restriction to \hyperref[formula:HC15]{(HC15)} gives \(C^\dagger\) on the generic fibre of \(O\) with its actual marked degree. A bounded smooth projective resolution \(R_0\to Z_0\) over \(K\) can be chosen through this model and the graph to \(U_K\), with strict SNC markings and exceptional primes, and an effective exceptional Cartier divisor \(G_*\) with \(-G_*\) ample over \(Z_0\).
\end{lemma}
\begin{proof}

On the characteristic-zero geometric generic diagrams of \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2}, working over \(\mathbb C\) as in \hyperref[BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor]{Z4}, the big weak cone image \(Z_0\) is of klt type. Complete a log Fano witness on \(T_0\) by a general diluted ample member and push down the klt principal relation, crepant and effective since the map extracts nothing. Take a small rational factorialization, then add a sufficiently small positive rational multiple of the strict transform of \(S_0\), including all conjugates. This preserves klt and gives a big adjoint over the birational base. By \href{https://arxiv.org/pdf/math/0610203v2}{BCHM, Corollary 1.4.3 with empty set and Theorem 1.2(2)}, the factorialization and relative log canonical model exist. The latter is a birational contraction of the small factorialization (Definition 3.6.6), hence small over \(Z_0\). The principal relation makes the transform of \(S_0\) rational Cartier relatively ample.

Retain the prime, transforms and maps of \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2}. Survival is tested by dimensions of proper images. By \hyperref[BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor]{Z4} spread normality, birational opens with complements of codimension at least two on both sides and a relative embedding recording the chosen Cartier multiple and section. This gives the small model on selected fibres without testing rational factoriality there. Induction on complements gives bounded split diagrams after separable extensions of bounded degree. For descent to \(K\), the divisible divisorial sheaves on \(Z_0\) commute with finite separable extension by étale pullback of prime tests. Thus finite generation and relative Proj descend faithfully flatly, preserving the field and strict divisor. The \hyperref[BG-chap-restricted-l3.-the-bounded-polarization-over-the-actual-field]{L3} conjugate product bounds the descended maps in the same \(U_K\)-coordinates.

Choose a bounded smooth projective resolution \(R_0\to Z_0\) over the actual field, factoring through \(Z_0^\dagger\), with strict SNC union of the markings and all exceptional primes. Include the graph to \(U_K\). Require an effective exceptional Cartier \(G_*\) with \(-G_*\) ample over \(Z_0\). On the descended generic diagrams in characteristic zero use Bierstone--Milman, \href{https://arxiv.org/pdf/math/0702375v1\#page=2}{\emph{Functoriality in resolution of singularities}, arXiv:math/0702375v1, Theorem 1.1 with (2\(\prime\)) and Theorem 1.3}. Resolve \(Z_0\) first by blowups over the singular locus, of codimension at least two by normality. Their effective tautological divisors are exceptional. Add successively large pullbacks of earlier divisors for the ample negative. Over this smooth model resolve the graph and principalize the markings including all exceptional supports, using the construction over a regular model in the proof of \hyperref[res:i2-negativity]{Lemma~\ref*{res:i2-negativity}} for the ample negative on further refinements. Separate conjugate branches as in item~3 in the proof of \hyperref[res:i7-generic]{Proposition~\ref*{res:i7-generic}}, and spread the smooth SNC charts, maps, supports and ample sign.
\end{proof}

\subsection{HC14. Extending the controlled resolution}\label{BG-chap-horizontal-hc14.-extending-the-controlled-resolution}

\begin{lemma}[Extension of the prescribed generic resolution]\label{res:i8-extend-resolution}
With \(O_K\) as in \hyperref[BG-chap-horizontal-hc12.-a-bounded-open-in-the-actual-generic-field]{HC12} and \(R_0\) as in \hyperref[res:i8-small-prime]{Lemma~\ref*{res:i8-small-prime}}, there is a smooth projective model \(R_*\to C\), restricting over \(O_K\) to \(R_0|_{O_K}\), with an effective exceptional rational divisor \(G_0\) such that \(-G_0\) is ample over \(C\). On a neighbourhood of this generic open the map to \(C^\dagger\) is regular. We only require the SNC data of \hyperref[BG-chap-horizontal-hc13.-the-relative-ample-model-of-the-chosen-prime]{HC13} on this neighbourhood.
\end{lemma}
\begin{proof}

Over the preimage \(O'\subset O\) of a dense smooth open of \(V\), spread the resolution of \(O_K\), its map to \(C^\dagger\), smooth and SNC charts, birational opens and \(G_*\) by finite presentation as in \hyperref[BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor]{Z4}. Shrink away from vertical bad loci, vertical components of the crepant trace and the base frame divisor. Relative SNC then gives absolute SNC with unchanged coefficients. Generic dimensions give codimension at least two for the complement of the birational open downstairs and retain exceptionality. A relative embedding in divisible grade preserves ampleness of the negative. This individual open requires no degree bound, and contains the generic centres of all active orders by \hyperref[BG-chap-horizontal-hc12.-a-bounded-open-in-the-actual-generic-field]{HC12}. Over a point no shrinking is needed.

The resulting projective birational morphism \(f:X'\to O'\) is the blowup of an ideal whose zero locus has codimension at least two. In fact put \(\mathcal I=f_*\mathcal O_{X'}(-mG_*)\subseteq\mathcal O_{O'}\) for sufficiently large \(m\), using the spread divisor. The containment follows from normality of \(O'\). The assertion is local over a finite affine cover. There the generating sections give a closed embedding by relative very ampleness, and the closure of the graph of the resulting rational map is the blowup of their ideal. In detail, one may take generators including sections giving the closed embedding. The larger system still gives a closed embedding by projection to those coordinates on its image and properness. The Rees algebra embeds in the polynomial algebra over the integral base, hence its Proj is integral and is the scheme-theoretic closure of the graph. This identifies the two models, since they coincide on the dense open where the ideal is the unit ideal. The ideal is the unit ideal at all codimension-one points.

Extend this ideal to \(C\) by scheme-theoretic closure of its closed subscheme. The closure still has codimension at least two, by taking closures of the finitely many irreducible components. Blow it up, obtaining an integral model \(X_1\) isomorphic to \(X'\) over \(O'\). Its tautological relatively ample invertible ideal is the negative of an effective Cartier divisor exceptional over \(C\). Resolve \(X_1\) at the unit ideal by \hyperref[BG-chap-guide-external-results-and-their-scope]{\emph{Resolution in large characteristic}, 8 December 2026, Theorem A}. The prescribed regular open includes \(X'\), and the new centre maps into codimension at least two in \(C\) because \(C\) is normal and \(X_1\to C\) is an isomorphism over all codimension-one points of \(C\). This proves the required assertion for \(R_*\), by adding to the last tautological divisor a sufficiently large pullback of the first with the same sign. In particular every exceptional prime occurs in \(G_0\) with positive coefficient, by testing contracted curves as in Depth \hyperref[BG-chap-depth-a-single-plt-divisor-on-a-small-modification]{§I.1.14}. As \(R_*\) is smooth these coefficients can be perturbed independently while retaining the sign and support.
\end{proof}

Finally take \textbf{any} further projective marked resolution \(h:R\to R_*\) also dominating \(C^+\), as in \hyperref[BG-chap-vanishing-an-ample-perturbation-on-a-resolution]{§I.6.7.2}, with the original klt witness included. Denote the resulting morphisms by \(\pi:R\to C\), \(r:R\to C^+\). A positive exceptional divisor \(G_1\) with \(-G_1\) ample over \(R_*\) exists by Depth \hyperref[BG-chap-depth-a-single-plt-divisor-on-a-small-modification]{§I.1.14}. No preservation of a pre-existing SNC open by this last resolution is needed. This is essential to allow the other markings and graphs to be entirely unbounded.

\subsection{HC15. Additional orders with zero quotient}\label{BG-chap-horizontal-hc15.-additional-orders-with-zero-quotient}

\begin{proposition}[Bounded display of the nonzero quotients]\label{res:i8-active-orders}
Use \hyperref[BG-chap-horizontal-hc12.-a-bounded-open-in-the-actual-generic-field]{HC12--14} in Vanishing §§\hyperref[BG-chap-vanishing-an-ample-perturbation-on-a-resolution]{I.6.7.2}--\hyperref[BG-chap-vanishing-the-actual-maps-and-the-remaining-test]{I.6.7.4}. The choice of \(G\) can be made so that \[\begin{gathered}
  \text{every active order with nonzero ordinary quotient over }Z\\
  \text{is displayed on the bounded }R_0\text{ over }K .
 \end{gathered}\tag{HC16}\label{formula:HC16}\] In particular the unbounded global resolution and its orders do not have to be carried through \hyperref[formula:RA2]{(RA2)}. There is no restriction here on the minimum dimension of an lc stratum.
\end{proposition}
\begin{proof}

Consider the finitely many zero orders \(w\) displayed on \(R_*\) with centre meeting \(O\). They are horizontal by \hyperref[BG-chap-horizontal-hc12.-a-bounded-open-in-the-actual-generic-field]{HC12}, so are displayed on \(R_0\) over \(O_K\). They are the strict \(S\) and some exceptional primes over \(C\). Put \(s_w=w(S^\dagger)\) and \(g_w=w(G_0)\), with \(s_S=1,\ g_S=0\). All \(s_w\) are positive by \hyperref[BG-chap-vanishing-an-ample-perturbation-on-a-resolution]{§I.6.7.2} and \hyperref[BG-chap-horizontal-hc13.-the-relative-ample-model-of-the-chosen-prime]{HC13}. Vary the positive exceptional coefficients of \(G_0\) on \(R_*\) so that the ratios \(g_w/s_w\) are pairwise distinct. At this stage \textbf{no integrality condition} on \(H\) is imposed on \(w\).

Let \(v\) be an active exceptional order on \(R\) not displayed on \(R_*\). Over \(O_K\) its centre on \(R_*\) is the generic point of a crossing of at least two distinct coefficient-one divisors \(w_1,\ldots,w_b\) of the crepant trace. These are distinct over \(K\) since conjugate branches were separated in \hyperref[BG-chap-horizontal-hc13.-the-relative-ample-model-of-the-chosen-prime]{HC13}. Indeed on a smooth strict SNC presentation the local parameter bound for the discrepancy forces a zero order to have centre a floor stratum and no other divisor of the SNC support through its generic point. A codimension-one centre would give the displayed order itself. The same calculation can be made on the smooth total space over \(O'\) of \hyperref[BG-chap-horizontal-hc14.-extending-the-controlled-resolution]{HC14}, since \(v\) is horizontal. It applies to the signed crepant trace, including negative exceptional coefficients. The full exceptional support is in the SNC charts. Every \(w_j\) lies on the preceding list. Write \(a_j>0\) for the order at \(v\) of its local equation.

Over this open \(r^*S^+\) comes from \(R_*\) by the morphism to \(C^\dagger\), since the two maps from \(R\) to \(C^\dagger\) coincide in the common field and the target is separated. Its trace on \(R_*\) is supported on the strict \(S\) and exceptional divisors there. Hence \[
                s_v=\sum_j a_j s_{w_j},\qquad
                    v(h^*G_0)=\sum_j a_j g_{w_j}.
\] The ratio \(v(h^*G_0)/s_v\) is a strict weighted average of at least two distinct ratios. Choose \[
                             G=h^*G_0+\tau G_1
\] for a sufficiently small positive rational \(\tau\). This retains ampleness of \(-G\) over \(C\), by composition. There are only finitely many extra \(v\) on the chosen final resolution. Thus for every one of them \[\frac{v(G)}{s_v}<\max_j\frac{g_{w_j}}{s_{w_j}}.\tag{HC17}\label{formula:HC17}\] The positive contribution of \(\tau G_1\) increases the average, which is why the strict gaps are arranged first. Perturb only the \(h\)-exceptional coefficients further, rationally and within ampleness and \hyperref[formula:HC17]{(HC17)}. This fixes all generator ratios and separates all active ratios by avoidance of finitely many proper hyperplanes. Use these perturbed coefficients in \hyperref[BG-chap-vanishing-perturbing-at-tied-supports-and-at-the-exceptional-initial-test]{§I.6.7}. The larger ratio corresponds to the \textbf{earlier} test, since \(x_v=(1+v(G)/s_v)^{-1}\).

Suppose the ordinary quotient of the two ambient images in \hyperref[BG-chap-vanishing-the-actual-maps-and-the-remaining-test]{§I.6.7.4} were nonzero at such a \(v\). On some open of \(Z\) there would be a section of the preceding image failing the additional test at \(v\). In the frames of \hyperref[BG-chap-vanishing-the-model-over-the-support-image]{§I.6.7.1} it gives an effective rational Cartier divisor \(D_f=H_Z+\operatorname{div}f\) there with \(v(D_f)=0\), by integrality at \(v\). The open meets the image of \(v\). This image is contained in the image of each \(w_j\), and the centre of \(v\) on \(R_*\) lies on every \(w_j\). Effectiveness and the pullback of a local equation in a Cartier multiple give \(w_j(D_f)=0\) for every \(j\). Consequently \(w_j(H_Z)=-w_j(f)\) is integral. All these generators are therefore active, since their centres meet \(O\). The generator giving the strict inequality in \hyperref[formula:HC17]{(HC17)} has already imposed \(w_j(D_f)\ge1\), a contradiction. The argument uses the pulled Cartier multiple only to test vanishing of a coefficient, so it requires no invertibility of the Cartier period in the field.

This proves \hyperref[formula:HC16]{(HC16)}. The two relative vanishings of \hyperref[BG-chap-vanishing-the-actual-maps-and-the-remaining-test]{§I.6.7.4} identify the ordinary image of the restriction sheaf with the quotient of ambient images by the long exact sequence, and kill its higher images over \(Z\). If its ordinary image vanishes too, all its cohomology vanishes. Thus the only remaining tests of \hyperref[formula:V22]{(V22)} come from the bounded list in \hyperref[formula:HC16]{(HC16)}, with their actual perturbed degrees.
\end{proof}

\subsection{HC16. The perturbed comparison and the original base}\label{BG-chap-horizontal-hc16.-the-perturbed-comparison-and-the-original-base}

\begin{proposition}[Generic comparison for the perturbed degree]\label{res:i8-perturbed-comparison}
We retain the hypotheses of \hyperref[BG-chap-horizontal-hc12.-a-bounded-open-in-the-actual-generic-field]{HC12} and now use \hyperref[BG-chap-saturation-ra1.-data-for-one-restriction]{RA1--3}, \hyperref[BG-chap-lc-geography-lc1.-statement-and-scope]{LC1--5} including (GM0), and the generic comparison arguments \hyperref[BG-chap-horizontal-base-ha3.-the-bounded-comparison-on-the-actual-generic-field]{HA3--4}. No restriction is placed on vertical zero orders of the full marking. Let \(E=E_i\) be an active test with nonzero ordinary quotient in \hyperref[BG-chap-horizontal-hc15.-additional-orders-with-zero-quotient]{HC15}. Set \[
               Q=H_i+\eta Q_i(x_i),\qquad K_E=\overline K\cap k(E),
\] where the latter denotes the relative algebraic closure in the residue field, using the inclusion given by horizontality. Then \(K_E/K\) is finite separable of bounded degree, \(k(E)/K_E\) is regular, and the degree \(L_i\) of \hyperref[formula:V22]{(V22)} on \(E\) satisfies the generic comparison \hyperref[formula:HA2]{(HA2)} over \(K_E\). This holds with its effective principal residue marking and in the common rational frame for \(L_i\). In addition the following two properties hold.

\begin{itemize}
\tightlist
\item
  At each unmarked prime of \(E\) the order on \(A\) is zero.
\item
  With \(V_E\) the normalization of \(V\) in \(K_E\), there is a projective normal model \(T_0\to V_E\) of \(k(E)\) whose principal trace dominates a positive multiple of the pullback of \(A\).
\end{itemize}
\end{proposition}
\begin{proof}

By \hyperref[BG-chap-horizontal-base-ha2.-the-open-where-comparison-is-required]{HA2} the trace \(G\) of \(A\) on \(U_i\) is supported on \(\Sigma_i\) and avoids the horizontal \(E\) of \hyperref[BG-chap-horizontal-hc12.-a-bounded-open-in-the-actual-generic-field]{HC12}. Hence \(G\le c(\Sigma_i-E)\). The graph bound of \hyperref[BG-chap-horizontal-base-ha2.-the-open-where-comparison-is-required]{HA2} gives the unmarked equalities for \(A\) on \(E\).

The degree \(Q\) is big semiample by \hyperref[BG-chap-vanishing-dlt-modifications-with-a-one-sided-nef-interval]{§I.6.7.3}. Its generic degree on the normalized graph over \(V\) is big semiample, since its morphism is generically finite on the original variety and the graph projects generically birationally. Use \hyperref[res:i7-generic]{Proposition~\ref*{res:i7-generic}} in \hyperref[BG-chap-horizontal-base-ha3.-the-bounded-comparison-on-the-actual-generic-field]{HA3} once more on this degree, now on \(U_i\). The only prime tests needed for \hyperref[formula:HA2]{(HA2)} are the unmarked horizontal primes. They lie on the bare list by \hyperref[formula:P9]{(P9)}. This gives a bounded effective upper presentation over \(K\) with its graph to \(U_K\). It may differ from \(Z_0\) of \hyperref[BG-chap-horizontal-hc12.-a-bounded-open-in-the-actual-generic-field]{HC12}. By \hyperref[formula:HC16]{(HC16)}, \(E\) is displayed on \(R_0\) with bounded graph to that same \(U_K\). The two graphs can therefore be resolved jointly in bounded diagrams, by items~2--3 in the proof of \hyperref[res:i7-generic]{Proposition~\ref*{res:i7-generic}}, retaining the specified order. This uses bounded rational maps in common coordinates, with no bound on the maps from \(U_i\).

For the point-base entry with (GM0) only below \(d\), replace the following saturation by \hyperref[BG-chap-entry-ec1.-an-extra-displayed-order-on-the-fano-presentation]{EC1--3}. Apply \hyperref[res:i7-constants]{Proposition~\ref*{res:i7-constants}} in \hyperref[BG-chap-horizontal-base-ha4.-generic-restriction-and-a-finite-change-of-constants]{HA4} using this display and \hyperref[formula:RA2]{(RA2)} over the generic field, simultaneously at all conjugate components. Only the graph inequality enters \hyperref[formula:RA3]{(RA3)}, allowing signed trace at extra generic graph primes. Equality at \(E\) after saturation permits restriction. \hyperref[BG-chap-saturation-ra3.-restricting-the-comparison]{RA3} and the split SNC test give effective geometrically lc residue on the normalization. \hyperref[BG-chap-horizontal-base-ha4.-generic-restriction-and-a-finite-change-of-constants]{HA4} gives the assertions on constants and regularity and \hyperref[formula:HA2]{(HA2)} for \(Q|_E\). In particular over the complement of \(G\) the upper difference is bounded by a pullback of a multiple of \(\Sigma_i-E\), whereas the lower bound holds on the full graph. Subtract the rationally principal restriction of \(P_i\) of \hyperref[BG-chap-vanishing-perturbing-at-tied-supports-and-at-the-exceptional-initial-test]{§I.6.7} in an order-zero frame on both sides to obtain the comparison for \(L_i\).

Finally take over \(U\) of \hyperref[formula:P1]{(P1)} a dlt modification retaining \(E\), using the zero-order construction of \hyperref[BG-chap-vanishing-dlt-modifications-with-a-one-sided-nef-interval]{§I.6.7.3} on a marked resolution displaying that order, with \(-G^\prime\) ample over \(U\) for an effective exceptional \(G^\prime\) as in \hyperref[BG-chap-vanishing-an-ample-perturbation-on-a-resolution]{§I.6.7.2}. The effective trace on the dlt modification dominates \(c'\) times the pullback of \(A\) for some \(c'>0\). In fact on strict primes this holds with \(c'=1\), and every extra prime has coefficient one. Decrease \(c'\) for the finitely many extra primes if necessary. The pullback of the base divisor does not have \(E\) as a component. After removing \(E\) the same inequality holds, so restricting it and adding the effective bare different of \hyperref[formula:D2]{(D2)} gives the claimed domination on \(E\). Lowering the other floors gives a plt pair, hence a klt boundary on the adjunction. This gives \(T_0\) with the required morphism by normality and integral closure. The two adjunctions have the same principal tensor by the prescribed residue order. This proves both additional properties.
\end{proof}

When \(V\) is a point, the comparison just proved is already \hyperref[formula:RA1]{(RA1)} on the \hyperref[formula:V22]{(V22)} test. Otherwise it is a comparison over the actual generic field, together with the stated two absolute properties. An absolute bounded comparison on \(E\) with general lc marking does not follow from the generic one alone.

\subsection{EC1. An extra displayed order on the Fano presentation}\label{BG-chap-entry-ec1.-an-extra-displayed-order-on-the-fano-presentation}\label{BG-chap-entry}

For the entry to \hyperref[BG-chap-induction]{the vanishing induction} over a point, \hyperref[BG-chap-horizontal-hc16.-the-perturbed-comparison-and-the-original-base]{HC16} saturates \emph{before} restriction in dimension \(d\). To keep (GM0) below \(d\), replace \hyperref[BG-chap-lc-geography-lc1.-statement-and-scope]{LC1} here by the following enlargement of \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2}.

\begin{lemma}[Enlarging the bare list by specified zero orders]\label{res:i8-extra-orders}
On the bounded bare klt Fanos \(U\) of \hyperref[BG-chap-restricted-l1.-what-has-to-be-bounded]{L1} over \(k\), with fixed positive bare gap, take a bounded effective rational Cartier marking \(S\) with \((U,S)\) lc and \(n(K_U+S)\sim0\) for fixed \(n\). Besides the exceptional orders of bare discrepancy at most one we may require on the model \(T_0\) of \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2} finitely many specified zero orders displayed on the bounded smooth diagrams over \(U\), with finitely many types of list and maps.
\end{lemma}
\begin{proof}

At the characteristic-zero geometric generic points of \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2} retain this list and the principal marking. The canonical and marked identities on a common resolution, with the prime and incidence tests, preserve bare klt, marked lc and the zero equalities by stratification and density. The pair \[
                   (U,(1-\epsilon)S),\qquad 0<\epsilon<1,
\] is klt and has ample negative adjoint. On the bare list its log discrepancies are at most one by effectivity. At a specified zero order \(E\) the discrepancy is \(\epsilon A_U(E)\). For a single sufficiently small positive rational \(\epsilon\) on this finite list all the requisite exceptional orders thus have discrepancy in \((0,1]\). By \href{https://arxiv.org/pdf/math/0610203v2\#page=10}{BCHM, arXiv:math/0610203v2, Corollary 1.4.3} extract precisely the exceptional orders in the union, the condition at discrepancy one being vacuous for this klt pair. Primes already on \(U\) persist by strict transform. The crepant boundary for the decreased marking is effective klt and the negative adjoint is nef and big. The resulting rationally factorial \(T_0\) is of Fano type by a small Kodaira perturbation. The \textbf{original} principal marking is effective on \(T_0\), by the same upper bound of one on discrepancies. Spread this enlarged list with the cone comparisons, class span and generated systems of \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2}.
\end{proof}

\subsection{EC2. Comparison with a semiample degree}\label{BG-chap-entry-ec2.-comparison-with-a-semiample-degree}

\begin{lemma}[An upper comparison retaining the chosen prime]\label{res:i8-retain-prime}
With \(T_0\) as in \hyperref[res:i8-extra-orders]{Lemma~\ref*{res:i8-extra-orders}}, let \(Y\) be another normal projective model in the same marked field. Let \(Q\) be big semiample rational Cartier on \(Y\), with a chosen rational frame. We require that the unmarked primes of \(Y\) occur on \(T_0\), that the chosen prime \(E\) of coefficient one on \(Y\) occurs on \(T_0\), and that \(Q\) restricts to a big class on the normalization of \(E\). We impose no realization requirement on the remaining primes of \(Y\). Then a bounded birational image \(C'\) of \(T_0\) with effective trace retains \(E\) and carries an ample upper degree \(P\ge Q\) on graphs, with equality at every prime of \(T_0\). The marked normalization of the image of \(E\) is bounded.
\end{lemma}
\begin{proof}

Take the trace \(Q_0\) on \(T_0\) of the Cartier pullback of \(Q\). Rational Cartierness of \(Q_0\) and its expression in the list of recorded classes follow from the spread span argument in \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2}. In divisible degrees there is an inclusion of section spaces, in the indicated field, \[
                        H^0(Y,mQ)\subseteq H^0(T_0,mQ_0).
\] Pull back the effective section divisor on the left and push to \(T_0\). Thus \(Q_0\) is big. Apply the finite cone comparison of \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2} to \(Q_0\), writing on a graph \[
                    Q_0=P+F,\qquad F\ge0
\] with \(F\) fixed in divisible degrees and \(P\) pulled up from an ample degree on the bounded birational image \(C'\). As throughout \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2}, this image is a birational contraction of \(T_0\), with its actual field identification. In particular the original principal marking has effective trace on \(C'\).

At each order \(w\) choose a section function \(f\) of a sufficiently divisible \(mQ\) avoiding its centre. By inclusion and fixedness,
\[
 mF(w)\le mQ_0(w)+w(f)=mQ_0(w)-mQ(w).
\]
On \(T_0\) one also has \(P\le Q_0\) and \(Q_0(w)=Q(w)\) at its primes. Hence
\[Q\le P,\qquad Q(w)=P(w)\quad(w\text{ a prime on }T_0).\tag{EC1}\label{formula:EC1}\]
Use a common frame of order zero at \(E\). By equality there the difference restricts effectively on its strict transform. Thus \(P|_E\) is big and the image of \(E\) on \(C'\) has dimension \(\dim Y-1\). Retain its strict transform and image in the bounded graphs of \(T_0,C'\) by the prime and dimension tests of \hyperref[BG-chap-restricted-l3.-the-bounded-polarization-over-the-actual-field]{L3}, even when \(E\) is exceptional over \(U\). Spread its marked normalization as in \hyperref[BG-chap-saturation-ra3.-restricting-the-comparison]{RA3}.
\end{proof}

\subsection{EC3. Application and field range}\label{BG-chap-entry-ec3.-application-and-field-range}

\begin{proposition}[The dimension needed for good models]\label{res:i8-entry-dimension}
In the vanishing induction for \(d\ge3\), keep the entry hypotheses of \hyperref[BG-chap-horizontal-hc12.-a-bounded-open-in-the-actual-generic-field]{HC12--15}. For \(V\) a point the comparison for each surviving \(L_i\) holds with equality at every prime where \(\Theta_i=D_i\), using \hyperref[res:i8-retain-prime]{Lemma~\ref*{res:i8-retain-prime}} in place of saturation in dimension \(d\). With the other indicated inputs, the comparisons throughout the induction require (GM0) only through \(d-1\). The moduli inputs retain their own dimension ranges.
\end{proposition}
\begin{proof}
In \hyperref[BG-chap-horizontal-hc16.-the-perturbed-comparison-and-the-original-base]{HC16} (\hyperref[res:i8-perturbed-comparison]{Proposition~\ref*{res:i8-perturbed-comparison}}) take \(V\) a point and use \(Y=U_i\) with its effective crepant marking \(\Sigma_i\), \(Q=H_i+\eta Q_i(x_i)\), and \(E=E_i\). The model \(U\) and its prime \(S_U\) of \hyperref[formula:P1]{(P1)} are bounded by \hyperref[formula:P2]{(P2)}, H and the fixed canonical marking. Every unmarked prime of \(U_i\) is on the bare list by \hyperref[formula:P9]{(P9)}. The selected \(E_i\) with nonzero ordinary quotient occurs on a bounded diagram over \(U\) by \hyperref[formula:HC16]{(HC16)}, before the application of \hyperref[formula:RA2]{(RA2)}. The bigness of \(Q\) and of its restriction is exactly \hyperref[BG-chap-vanishing-dlt-modifications-with-a-one-sided-nef-interval]{§I.6.7.3}. Hence \hyperref[BG-chap-entry-ec1.-an-extra-displayed-order-on-the-fano-presentation]{EC1--2} give the required upper comparison retaining \(E_i\). Restrict by the local duality, SNC and negativity arguments of \hyperref[BG-chap-saturation-ra3.-restricting-the-comparison]{RA3} alone. On the graph \hyperref[formula:RA6]{(RA6)} bounds \(P-Q\) above by the pullback of a multiple of \(\Sigma_i-E_i\), by \hyperref[formula:EC1]{(EC1)} at the selected and unmarked primes. The signs of §§\hyperref[BG-chap-vanishing-an-ample-perturbation-on-a-resolution]{I.6.7.2}--\hyperref[BG-chap-vanishing-the-actual-maps-and-the-remaining-test]{I.6.7.4} give \(\Sigma_i-E_i-C^+\ge a_i(\Sigma_i-E_i)\) for some \(a_i>0\). Indeed the earlier tests contribute one before the small perturbation, the later tests have positive direction, and on remaining marked primes either the fractional part is positive or the large \(B_C\) term gives positive direction. By \hyperref[formula:V22]{(V22)},
\[
 \Theta_i-D_i=(\Sigma_i-E_i-C^+)|_{E_i}+\epsilon_i
                  \ge a_i(\Sigma_i-E_i)|_{E_i}.
\]
Thus after restriction and the common principal adjustment by \(-P_i|_{E_i}\) in the order-zero frame we get comparison with \(L_i\) and equality at every prime with \(\Theta_i=D_i\), including positive fractional coefficients. For a point there is no base order.

For \(\dim V>0\) the generic presentation has dimension at most \(d-1\), so \hyperref[BG-chap-horizontal-hc16.-the-perturbed-comparison-and-the-original-base]{HC16} can use \hyperref[BG-chap-saturation-ra2.-proof-by-perturbing-on-the-smooth-display]{RA2}. For \(m\le d-1\), a repetition in \hyperref[BG-chap-induction-wd3.-obtaining-the-starting-prime]{WD3} decreases the auxiliary base dimension. An interior restriction has dimension \(m-1\). At an endpoint of fibre dimension \(r\), the absolute reduction of \hyperref[BG-chap-weighted-wa8.-the-endpoint-with-g-vertical]{WA8} uses \(m-r\), and the generic reduction uses \(m-1\) for \(r=1\) and \(m-r+1\) for \(r\ge2\) by the product with a line.

In \hyperref[BG-chap-generic-endpoint-ge8.-a-bounded-comparison-for-the-smaller-test]{GE8} the auxiliary resolution may still have dimension \(m+1\). Use the fixed birational case of \hyperref[BG-chap-small-spread-sp2.-detecting-a-cartier-multiple-on-the-total-space]{SP2}, requiring (GM0) only through \(m\). Other finite lc comparisons have dimension at most \(m\), and the initial bare Fano comparisons in dimension \(d\) use big-boundary geography. Thus (GM0) through \(d-1\) suffices. The moduli inputs for \hyperref[formula:B8]{(B8)} retain their own ranges.
\end{proof}

\topic{9--12}{Reduction of the generalized base}
\subsection{BT1. Hypotheses}\label{BG-chap-dfield-base-tower-bt1.-hypotheses}\label{BG-chap-dfield-base-tower}

We construct the bases using lower B and C, the local complement of \hyperref[BG-chap-fibre-g6.-an-lc-marking-on-the-bare-ample-model]{G6}, \hyperref[formula:B8]{(B8)} and \hyperref[BG-chap-restricted-l1.-what-has-to-be-bounded]{L1--3}. The comparison of degrees over these bases is proved in \hyperref[BG-chap-dfield-tower-comparison]{TT}.

Let \(V\) be normal integral projective of dimension \(m\le d-1\), with \[
  K+\mathbf D+\mathbf M=0,\qquad
  \tau(v)=1-\mathbf D(v)\ge0,\qquad q\tau(v)\in\mathbb Z
\] in the compatible frames of \hyperref[formula:B8]{(B8)}. Here \(q\mathbf M\) descends as a Cartier generated divisor to a higher model and \(\mathbf D\) has finite support on each model. Let \(0\le A\le\mathbf D_V\) be ample rational Cartier, allowing the point base with \(A=0\). Assume \[\begin{array}{ll}
 \tau(v)=0 &\Longrightarrow\quad
       v(A)>0,\quad v(A')\le v(A)
             \quad(0\le A'\sim_{\mathbb Q}A),\\
 \tau(P)>0,\quad P\text{ a prime of }V
       &\Longrightarrow\quad b\,{\rm coeff}_P(A)\in\mathbb Z
 \end{array}\tag{BT1}\label{formula:BT1}\] for some fixed \(b\). Here \(q,b\) are positive integer clearing factors. The second assertion need hold only at actual primes with strictly positive threshold. Prime cutoffs and resulting bounds may depend on \(d,q,b\) and the preceding fixed inputs.

These data hold for the \hyperref[BG-chap-poles-p1.-an-order-of-smallest-bare-discrepancy]{P1--3} base with \textbf{no restriction on the horizontal or vertical zero sets}. The shift by \(v(A'-A)\) in the threshold gives the first line by \hyperref[formula:P7]{(P7)} and replacement lc. For a prime \(v\) of positive threshold choose a prime above it on \(U\) with multiplicity \(e\). By \hyperref[formula:P1]{(P1)}, \(1/q\le\tau(v)\le1/e-v(A)\) and \(ne\,v(A)\) is integral. Thus \(e\le q\) and \(b=nq!\) works. In this setup either there is a bounded marked presentation of \(V,A\) with a bounded very ample Cartier multiple, or there is a strictly smaller base satisfying the same assumptions with new bounded \(q',b'\). In the latter case one has a bounded arithmetic presentation of the intervening generic map and of a single big semiample floor on its generic fibre. Here only the fibre is bounded, with no assertion about the height of the original field over the smaller base. Iteration stops in at most \(m\) reductions.

\subsection{BT2. Selecting one order}\label{BG-chap-dfield-base-tower-bt2.-selecting-one-order}

\begin{proposition}[Ordinary completion and reduction of the base]\label{res:i8-minimal-order}
Under \hyperref[BG-chap-dfield-base-tower-bt1.-hypotheses]{BT1} there is an ordinary lc completion \(\Delta_V\ge A\) with \(\tau(v)/2\le A_{V,\Delta_V}(v)\le\tau(v)\) at every order \(v\). If \(\tau\) has no zero, \(V,A\) are bounded with a bounded very ample Cartier multiple of \(A\). Otherwise an order \(F\) minimizing \(F(A)\) among the zeros survives on a birational model \(W\) with a contraction \(h:W\to T\), \(\dim T<\dim V\). The prime \(F\) is horizontal, big and semiample over \(T\). For some effective ample rational Cartier \(D\) on \(T\) (zero on a point), the trace and graph bounds of \hyperref[formula:BT2]{(BT2)} hold with \(a=F(A)\) and an individual \(c_1\).
\end{proposition}
\begin{proof}
The point already satisfies the bounded alternative. On a smooth model \(X\) with \(\mathbf M\) descended and \(\mathbf D_X\) SNC put \(I=\sum_{\mathbf D(P)=1}P\), since the trace can have negative coefficients. Take \(0\le G\sim_{\mathbb Q}2qM\) with \((X,I+G)\) lc by \hyperref[formula:D4]{(D4)}. Here \(\overline G\) denotes Cartier pullback followed by pushforward, and \(\tau(v)=A_{X,\mathbf D_X}(v)\) by descent of \(\mathbf M\). For \(R\) the reduced support of \(\mathbf D_X\), one has \(\mathbf D_X\le (1-1/q)R+I/q\) on this model. Hence \(v(G)\le A_I(v)\le q\tau(v)\) by lc of \(R\), and the ordinary completion \(\Delta\) obtained from \(\mathbf D+\overline G/(2q)\) has discrepancy between \(\tau(v)/2\) and \(\tau(v)\) at every order. Indeed \(K_X+\mathbf D_X+G/(2q)\) is rationally principal, so the same function gives the crepant comparison on every model. In particular \(\Delta_V\ge A\). Removing \(A\) gives a klt log Fano witness by \hyperref[formula:BT1]{(BT1)}. If there is no zero then every discrepancy is at least \(1/(2q)\). Lower C bounds \(V\), and \(bA\le b\Delta_V\) bounds this integral cycle by the canonical degree. The Cartier and ampleness argument of \hyperref[BG-chap-crossing-n4.-bounding-the-fractional-map]{N4} gives the first alternative. There is no need for a bounded denominator of \(G\).

Otherwise choose a divisorial order \(F\) minimizing \[
                  a=F(A)\quad\text{among all orders with }\tau=0 .
\] This is a positive minimum by an individual Cartier multiple of \(A\). Take a rationally factorial model \(\pi:W_0\to V\) adding just this order if it was exceptional. Use the extraction after mixing \(\Delta_V\) with a klt log Fano witness. With a small enough witness weight the selected discrepancy lies in \((0,1)\). The crepant mixture is effective with nef big negative adjoint, so Kodaira perturbation gives absolute Fano type as in \hyperref[BG-chap-poles-p1.-an-order-of-smallest-bare-discrepancy]{P1}. Put \[
                 A_0=\pi^*A,\qquad B_0=A_0-aF .
\] Then \(0\le B_0\le\mathbf D_{W_0}-F\). The program of \(B_0\) contracts only primes in \(B_0\), ends with a semiample transform \(h^*D\) over \(h:W_1\to T\), and retains \(F\) horizontal over \(T\). Here \(D\) is effective ample rational Cartier (zero on a point), by descent of the section of a generated multiple of the transform. Indeed a replacement of \(B_0\) positive at \(F\) is excluded by \hyperref[formula:BT1]{(BT1)} after adding back all of \(aF\), since each effective replacement of \(A_0\) descends by its principal expression and normality. Bigness of \(B_0\) would allow subtraction of a small multiple of \(F\) while retaining bigness. Verticality of \(F\) would allow a multiple of \(D\) through its image. Either supplies the forbidden replacement, in the latter case by the effective graph difference of the program. In particular \(\dim T<\dim V\). The trace of \(A_0\) is movable, since its generated multiples transfer and can avoid every surviving prime. Its program over \(T\) has only small steps. On the output \(h:W\to T\) one has \[\begin{gathered}
    A_W=aF+h^*D,\qquad \Delta_W\ge\mathbf D_W\ge F+h^*D,\\
    0\le h^*D\le A_0\le A_W\le c_1 A_0
 \end{gathered}\tag{BT2}\label{formula:BT2}\] with the first line on \(W\) and the second on graphs for some individual \(c_1\). The first upper bound follows from the effective graph difference for \(B_0\). Sections of divisible \(A_0\) avoiding the given centre transfer to \(W\), giving \(A_0\le A_W\). Since \(A_W\) is relatively semiample, twisting a generated relative multiple from \(T\) gives \(l\ge0\) with \(A_W+lh^*D\) nef. Its graph trace on \(W_0\) is supported on \(A_0\), since the lost primes lie in \(B_0\). Negativity over \(W_0\) bounds the nef pullback by a sufficiently large multiple of \(A_0\). Drop \(lh^*D\). Since the transferred systems of \(A_0\) give bigness of \(A_W\), the equality over \(T\) gives bigness and semiampleness of \(F\) there. All primes of \(W\) are primes of \(W_0\). We make no dlt or disjointness assertion on this model.
\end{proof}

\subsection{BT3. Bare gap on the arithmetic generic fibre}\label{BG-chap-dfield-base-tower-bt3.-bare-gap-on-the-arithmetic-generic-fibre}

\begin{lemma}[A bare gap and a free multiple on the generic fibre]\label{res:i8-horizontal-gap}
In the reduction of \hyperref[res:i8-minimal-order]{Proposition~\ref*{res:i8-minimal-order}}, put \(K=k(T)\). On the relative bare anticanonical ample model \(Z\) of \(W\), every order \(v\) trivial on \(K\) has \(A_Z(v)\ge1/(2q)\). The extension \(k(W)/K\) is regular. The actual generic fibre \(W_K\) has a bounded presentation with its graph to \(Z_K\), marked \(F_K\) and a bounded free birational multiple of \(F_K\).
\end{lemma}
\begin{proof}
Take the relative bare anticanonical ample model \(Z\to T\) of \(W\). Write \(K=k(T)\). The prime \(F\) survives on the generic fibre since it is big and a birational contraction pushes big degrees to big ones. Equivalently the relative anticanonical ring contains the divisible systems of \(F\) in the principal marking since \(\Delta_W\ge F\). The image carries the pushed effective lc marking \(\Delta_Z\) in the same field. For every order \(v\) trivial on \(K\) with \(\tau(v)=0\) the minimizing choice and \hyperref[formula:BT2]{(BT2)} give \[v(F)=v(A_W)/a\ge v(A)/a\ge1 .\tag{BT3}\label{formula:BT3}\] Thus \(F\) is the only actual horizontal prime of \(W\) with zero threshold. There can still be exceptional horizontal zero orders. For each such order and a divisible \(l\), choose \(f\) with \[
                 {\rm div} f+lF\ge0,\qquad v(f)=-l\,v(F)
\] over the generic point, by relative generation. Push the effective divisor \({\rm div} f+l\Delta_W\) to \(Z\) and test its rational Cartier pullback at \(v\). This gives \[A_Z(v)=v(\Delta_Z)\ge v(F)\ge1 .\tag{BT4}\label{formula:BT4}\] At all other horizontal orders the ordinary gap gives \(A_Z(v)\ge1/(2q)\). This lower bound used no gap at vertical orders of \(Z\).

The generic extension \(k(W)/K\) is regular by Vanishing \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7} on \(W\). The graph proof of \hyperref[formula:C1]{(C1)} over \(T\) with a log Fano witness on \(W\) gives bare klt on \(Z\) and \(A_Z\le1\) at all \(W\)-primes. The last paragraph of \hyperref[BG-chap-fibre-g6.-an-lc-marking-on-the-bare-ample-model]{G6}, using the lower local complement at zero when \(T\) has positive dimension, therefore bounds the actual generic presentation of \(Z\), or use the fixed-gap bound for \(T\) a point. The bounded index supplied by \hyperref[BG-chap-fibre-g6.-an-lc-marking-on-the-bare-ample-model]{G6} is independent of \(G\) in \hyperref[BG-chap-dfield-base-tower-bt2.-selecting-one-order]{BT2}. Apply \hyperref[BG-chap-restricted-l1.-what-has-to-be-bounded]{L1--3} to obtain the bounded arithmetic presentation of \(W_K\) with its graph. The effective \(\Delta_W\) bounds the degrees of the marked \(F_K\) and the effective \(q\mathbf D_{W_K}\) by the canonical degree. Here the latter notation means the restriction of the trace on \(W\).

The generic \(W_{k(T)}\) also has a bounded free birational multiple of \(F\), with this divisor marked. Indeed the geometric generic diagrams of \hyperref[BG-chap-restricted-l2.-finite-recovery-over-a-separable-extension]{L2} are normal Fano type targets of the fixed birational contractions, as in Arithmetic boundedness \hyperref[BG-chap-grade-log-fano-witnesses-on-the-families-of-original-weak-targets]{§I.4.12.3}. Apply the small-factorialization argument of \hyperref[BG-chap-crossing]{N4} to \(F\) there. The selected divisors are rational Cartier, so the strict transform on a generic small factorialization is numerically trivial over the base of that map by specialization of any witnessing curve. It is rational Cartier downstairs by relative semiampleness as in \hyperref[BG-chap-crossing-n4.-bounding-the-fractional-map]{N4}. Nefness follows by spreading a hypothetical negative curve, and bigness by the positive top degree, recorded after the Cartier identity. Fano type supplies a generated birational multiple on the geometric generic diagrams. Spread the fixed identities and maps, keeping the actual components and fields as in \hyperref[BG-chap-restricted-l3.-the-bounded-polarization-over-the-actual-field]{L3}. Generation of a line descends by flat base change, and the Cartier test is faithful flat local. Thus the assertion holds also over the actual field. One may take its normal Stein target with ample image as a bounded base bearing an effective ample marked divisor whose pullback is \(F\).
\end{proof}

\subsection{BT4. Passing the assumptions to the new base}\label{BG-chap-dfield-base-tower-bt4.-passing-the-assumptions-to-the-new-base}

\begin{proposition}[Attainment and the hypotheses on the smaller base]\label{res:i8-descend-base}
For \(h:W\to T\) and \(D\) in \hyperref[res:i8-minimal-order]{Proposition~\ref*{res:i8-minimal-order}}, the smaller base \(T,D\) satisfies \hyperref[BG-chap-dfield-base-tower-bt1.-hypotheses]{BT1} with bounded new indices. At every divisorial order \(t\) of \(K=k(T)\), its threshold \(\tau'(t)\) is the attained infimum in \hyperref[formula:BT5]{(BT5)}, including when positive.
\end{proposition}
\begin{proof}
For \(T\) a point take zero traces and both indices one. Otherwise apply \hyperref[formula:J7]{(J7)} to \(W\) with \hyperref[formula:B8]{(B8)} in the original fields, taking \(L_0=0\) and taking a bounded multiple \(q\ge2m\), so \(m/q+(2-m/q)/4<1\). The compatibility in \hyperref[formula:B8]{(B8)} persists on all models, the trace is effective by \hyperref[formula:BT2]{(BT2)}, and the product field stays regular over \(K\). The marking on \(W\times\mathbb P^1\) satisfies \(4q(K+\Sigma_+)\sim0\) and dominates the pullback of \(h^*D\). Its generic presentation over \(K\) is bounded by \hyperref[res:i8-horizontal-gap]{Lemma~\ref*{res:i8-horizontal-gap}} in \hyperref[BG-chap-dfield-base-tower-bt3.-bare-gap-on-the-arithmetic-generic-fibre]{BT3} and the canonical degree on the product, since \(4q\Sigma_+\) is integral. Apply the bounded generic lemma \hyperref[formula:B8]{(B8)} over \(T\) to obtain \(\mathbf D',\mathbf M'\) with generated index \(q'\) and grid \(q'\tau'(t)\in\mathbb Z_{\ge0}\), where \(\tau'=1-\mathbf D'\). The discriminant satisfies \(\mathbf D'_T\ge D\).

For clarity the exact threshold relation is \[\tau'(t)=\inf_{v|_K=e t}\frac{\tau(v)}e .\tag{BT5}\label{formula:BT5}\] All orders on the right belong to \(k(W)\). Indeed product orders give one inequality. For the reverse, suppose a product-field order \(w\) restricts as \(a'v\) on \(k(W)\), with \(v|_K=e t\). Use the usual residue transcendence inequality for divisoriality. Display \(v\) on a smooth base model above the descent of \(\mathbf M\), and work over its DVR. The binary system in \hyperref[formula:J7]{(J7)} still generates there. Let \(B_w\ge0\) be the log discrepancy of the reduced fibre at \(v\) on this product. Then before the horizontal binary and constant-section additions the discrepancy is \(B_w+a'\tau(v)\). The derivative test in Complements \S\ref{rev:binary}, using this reduced fibre, bounds the additions by \((m/q+\lambda)B_w\) where \(\lambda=(2-m/q)/4\). Thus the final discrepancy is at least \(a'\tau(v)\). This proves \hyperref[formula:BT5]{(BT5)}. Resolve the product marking and the divisor of a parameter over the DVR of \(t\). The SNC test takes the minimum ratio on the components of positive multiplicity. Restricting an attaining order gives equality on the right by the two bounds, also for positive threshold.

When \(\tau'(t)=0\), take an attaining \(v\), so \(\tau(v)=0\). For every effective \(D'\sim_{\mathbb Q}D\), transfer \(h^*D'\) back through the \(B_0\)-program, obtaining an effective replacement of \(B_0\). Add \(aF\) on \(W_0\). This is the pullback of an effective replacement \(A'\) on \(V\). The difference is the same rational principal change from the field \(K\), so \[
              e\bigl(t(D')-t(D)\bigr)=v(A')-v(A)\le0 .
\] A replacement positive at \(t\) exists by ampleness, hence \(t(D)>0\). This proves the first line of \hyperref[formula:BT1]{(BT1)} on the new base.

Finally, at any actual prime \(t\) of \(T\) with \(\tau'(t)>0\), choose a prime \(v\) of \(W\) above it of multiplicity \(e\). By \hyperref[formula:BT5]{(BT5)}, \[
                  0<1/q'\le\tau'(t)\le\tau(v)/e\le1/e .
\] In particular \(v\ne F\), \(v\) is an old prime on \(V\) and \(\tau(v)>0\). Thus \(b e\,{\rm coeff}_t D\) is integral by the transform of \(B_0\) and \hyperref[formula:BT1]{(BT1)}. This proves the second line with \(b'=bq'!\). The unknown coefficients at old zero-threshold primes cannot enter this test. All assumptions for the next stage have now been checked. The strict dimension drop gives the stated bound on the number of stages.
\end{proof}

\topic{13--22}{Comparison through successive bases}
\subsection{TT1. Hypotheses and operations}\label{BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations}\label{BG-chap-dfield-tower-comparison}

Use \hyperref[BG-chap-dfield-base-tower-bt1.-hypotheses]{BT1--4}, \hyperref[BG-chap-dfield-relative-picard-rp1.-the-target]{RP1--6}, \hyperref[BG-chap-horizontal-base-ha2.-the-open-where-comparison-is-required]{HA2--6}, \hyperref[BG-chap-translation-ag1.-the-problem-over-the-actual-field]{AG1--5} including its variant, \hyperref[BG-chap-height-sb6]{SB6} and \hyperref[BG-chap-lc-geography-lc1.-statement-and-scope]{LC1--5} including (GM0). Use the programs, relative and lower vanishing of \hyperref[BG-chap-vanishing-inputs-and-claims]{§I.3.1}. After entry by HC and EC one has \(\operatorname{trdeg}_k\mathcal F=\dim Y\le d-1\). Use U and marked resolution in these dimensions. No absolute D in dimension \(d\) is used.

Keep \(V,A,\tau\) of \hyperref[BG-chap-dfield-base-tower-bt1.-hypotheses]{BT1}, writing \(L=k(V)\). Use the following comparison data.

\begin{itemize}
\tightlist
\item
  An actual marked function field \(\mathcal F/k\) has principal tensor of exponent \(n\), lc. It contains \(L\). Its algebraic constants \(L_1\) over \(L\) form a finite separable extension of bounded degree, and \(\mathcal F/L_1\) is regular. Write \(V_1\) for the normalization of \(V\) in \(L_1\). For every normalized divisorial order \(v_1\) of \(L_1\) restricting to \(e_1v\) on \(L\), one has \[\min_{w|_{L_1}=l v_1} \frac{A_{\mathcal F}(w)}{l}
                            = e_1\tau(v),\qquad l>0 .\tag{TT1}\label{formula:TT1}\] Here \(A_{\mathcal F}\) denotes the marked log discrepancy, and the minimum asserts attainment. There is a projective normal model \(Y^\circ\to V_1\) of klt type with effective marked trace dominating \(c\) times the pullback of \(A\), for some individual \(c>0\).
\item
  A projective rationally factorial dlt testing model \((Y,\Sigma)\) in this field has effective trace. A semiample rational Cartier degree \(Q\) is given there. At every \textbf{unmarked} prime of \(Y\), meaning coefficient zero in \(\Sigma\), the Cartier pullback of \(A\) has order zero. The map from \(Y\) to \(V_1\) may be rational.
\item
  The generic marked field over \(L_1\) has a bounded actual geometrically integral normal polarized presentation \(C\) with effective geometrically lc trace. There is a semiample rational Cartier \(P\) on it given, geometrically, by a nonnegative combination of bounded generated classes with bounded graphs in this polarization as in \hyperref[BG-chap-horizontal-base-ha3.-the-bounded-comparison-on-the-actual-generic-field]{HA3}. Allow a rational Cartier twist \(\gamma\), geometrically algebraically trivial, on a bounded smooth resolution of \(C\). The \textbf{line class of this twist need not be marked in the bounded diagram}. On graphs in the generic field, in common rational frames, require \[P+\gamma\ge Q,\qquad
        (P+\gamma)(w)=Q(w)
             \quad\text{at all unmarked primes of }Y
                              \text{ trivial on } L_1 .\tag{TT2}\label{formula:TT2}\] Pullbacks from \(Y\) are computed on the generic fibre of a graph as in \hyperref[BG-chap-horizontal-base-ha1.-statement]{HA1}. The mark uses the absolute tensor divided by a top base frame in the stated tensor power. Its scalar need not have bounded height. If the generated sum is given only geometrically, use the norm representatives of \hyperref[BG-chap-horizontal-base-ha3.-the-bounded-comparison-on-the-actual-generic-field]{HA3} and move the algebraically trivial difference into \(\gamma\) once for all simultaneous comparisons. This keeps \(P+\gamma\) unchanged.
\end{itemize}

The first operation is restriction to a \textbf{specified horizontal floor} of \(Y\), meaning that the prime is trivial on \(L\) and displayed on a bounded smooth signed generic resolution including the comparison maps. We use horizontal in this sense throughout, relative to the base currently under discussion. The new field is its residue, the new degree the restriction of \(Q\), and the base is unchanged.

The second operation is available if the generic marking is klt but \(\tau\) has a zero. Replace the base by the smaller \(T,D,\tau'\) of \hyperref[BG-chap-dfield-base-tower-bt2.-selecting-one-order]{BT2--4}. Keep \(Y,Q\). This produces the data with the same properties, after a possible change of field identification preserving \(L_1\) and the tensor. In particular the new generic field has a bounded effective presentation over its own constants over \(k(T)\), and \hyperref[formula:TT2]{(TT2)} holds there. If the generic marking is klt and \(\tau\) has \textbf{no} zero, there is an exact absolute comparison as in \hyperref[formula:RA7]{(RA7)} of \hyperref[BG-chap-saturation]{Saturation}.

No bound on the volume, denominator, heights of the coefficients or positive lower bound on the weights of \(P,Q\) is required. Bounds and characteristic cutoffs depend on the fixed input bounds, including the initial finite list of diagrams, \(d,n\) and \hyperref[BG-chap-dfield-base-tower-bt1.-hypotheses]{BT1}. The dimensions of the field and of the base drop in the two operations respectively. We do not assume that an arbitrary requested floor is specified.

\subsection{TT2. Restriction with an algebraically trivial twist}\label{BG-chap-dfield-tower-comparison-tt2.-restriction-with-an-algebraically-trivial-twist}

\begin{proposition}[Adjunction with an algebraically trivial twist]\label{res:i8-adjunction}
Assume \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1} and let \(E\) be a specified horizontal floor. A bounded generic model with effective trace retains \(E\) and carries a semiample degree \(P'\) with \(Q\le P'+\gamma\le P+\gamma\) on graphs and equality on the left at \(E\). Adjunction, followed if necessary by a small factorialization, gives the data of TT1 for \(k(E),Q|_E\) over the same base. The new constants \(L_2/L_1\) are finite separable of bounded degree and the minimum in \hyperref[formula:TT1]{(TT1)} is attained on each prescribed branch.
\end{proposition}
\begin{proof}
For a specified horizontal \(E\), take the bounded smooth resolution \(R\to C\) carrying \(\gamma\) and \(E\). Write the signed trace as \(\Psi^+-N\). Repeat \hyperref[BG-chap-horizontal-base-ha4.-generic-restriction-and-a-finite-change-of-constants]{HA4} and \hyperref[BG-chap-saturation-ra2.-proof-by-perturbing-on-the-smooth-display]{RA2} with \(Q\) replaced on graphs by \(Q-\gamma\), using \[
       U=P_R-c_E E,\qquad c_E=P(E)+\gamma(E)-Q(E)\ge0 .
\] Thus \(Q_R-\gamma\le U\le P_R\). As in \hyperref[BG-chap-saturation-ra2.-proof-by-perturbing-on-the-smooth-display]{RA2} represent \(P_R\) by general generated members on the split diagrams, without including \(\gamma\) in the supports. The same lc box gives \(N+\lambda(U+sH)\) with \(H\) general very ample, \(0\le s\le1\), and \(\lambda>0\) individually small. For \(s>0\) the sections now come from \(Q\) and \(sH-\gamma\), ample in the second case by numerical triviality of \(\gamma\). On a common graph write \(D_s=N+\lambda(U+sH)=\lambda M_s+F_s\) with fixed error \(F_s\) in divisible degrees. Members of \(Q\) and \(sH-\gamma\) avoiding the centres of \(w\) give \(F_s(w)\le D_s(w)-\lambda(Q+sH-\gamma)(w)\), since the residual divisor \(N+\lambda(U-Q_R+\gamma)\) on \(R\) is effective. It has order zero at \(E\), so a very ample multiple of the second summand separates near its generic point.

Thus the product image at small positive parameters retains \(E\), and the limiting degree \(P'\) satisfies \[
         Q-\gamma\le P'\le P,\qquad P'(E)=Q(E)-\gamma(E).
\] Indeed in \hyperref[formula:RA4]{(RA4)}--\hyperref[formula:RA5]{(RA5)} choose both sections avoiding each given centre and pass to the limit for the lower bound. For the upper bound test on \(C\), where \(N\) is exceptional. Along \(N\) we have \(U=P_R\), so the limiting fixed error is at least \(N\) by the upper bound. Thus the positive image contracts \(N\), retains effective marking and the bounded generated list, and descends as in \hyperref[BG-chap-horizontal-base-ha4.-generic-restriction-and-a-finite-change-of-constants]{HA4} since the original adjoint path is defined over \(L_1\).

Restrict \(P'+\gamma\ge Q\) in frames of order zero at \(E\). Fix the desired order-zero frame for \(Q\), then choose one for \(\gamma\). Their quotient gives an order-zero frame for \(P'\) by equality at \(E\). The twist restricts from the strict transform on a bounded smooth resolution carrying the maps to both \(R\) and the new model. It remains geometrically algebraically trivial there and on a bounded smooth resolution of the normalized image prime. For the unmarked equalities use the open of \hyperref[BG-chap-horizontal-base-ha2.-the-open-where-comparison-is-required]{HA2} off the trace of \(A\). The trace is bounded above on \(Y\) by an individual multiple of \(\Sigma-E\), since every unmarked prime and \(E\) have order zero on \(A\). Thus the open contains every unmarked prime of the adjunction. All of them have order zero on \(A\), even vertical ones. Over the generic base point the trace of \(P'+\gamma-Q\) on this open vanishes near each unmarked prime of \(E\). Indeed all other marked components miss its generic point by \hyperref[formula:D2]{(D2)}, and the coefficient at \(E\) is zero. The difference is nef over the open, since \(\gamma\) is numerically trivial. Negativity gives zero on the graph there. This proves \hyperref[formula:TT2]{(TT2)} after restriction. Lowering the other floors of \(Y\) gives a plt adjunction with klt different. Use it for a small factorialization of \(E\), preserving all prime tests. Generic SNC at the lc strata is preserved, since a small projective map is an isomorphism over the smooth locus of the target.

\hyperref[BG-chap-horizontal-base-ha4.-generic-restriction-and-a-finite-change-of-constants]{HA4} gives a bounded effective geometrically lc presentation. Global functions on the normalized image of \(E\) split as one copy of the splitting field per component. Thus the new constants \(L_2/L_1\) are finite separable of bounded degree and \(k(E)/L_2\) is regular. Thus \([L_2:L]\) is bounded by the product of the two bounds. For \(v_2|_{L_1}=e_2v_1\), apply \hyperref[formula:J9]{(J9)}, \hyperref[formula:J16]{(J16)} to \(Y^\circ\to V_1\), a contraction by normality of \(V_1\) and regularity of \(\mathcal F/L_1\). Use \(C\) for \hyperref[formula:B10]{(B10)}--\hyperref[formula:B12]{(B12)} in the same marked generic field. As in \hyperref[formula:J16]{(J16)}, after adjoining a normal closure of \(L_2/L_1\) repeat \hyperref[formula:B11]{(B11)} over the new DVRs, keeping the total splitting degree below \(p\). Choose the factor for the prescribed embedding and a base order extending \(v_2\). The attaining order in the stable test descends to that branch in \(k(E)\). The base scalar shifts both tensor ratios equally, a common tensor power leaves normalized discrepancies unchanged, and the tame DVR rule multiplies the ratio by \(e_2\). Thus the new minimum is \(e_2 e_1\tau(v)\), proving \hyperref[formula:TT1]{(TT1)}.

For the next auxiliary absolute model take a dlt modification over \(Y^\circ\) displaying \(E\). One can add this order by the stratum extractions in Positive adjoint tests \hyperref[BG-chap-vanishing-alt-displaying-zero-orders]{§I.6.21} (\hyperref[res:i6-zero-orders]{Lemma~\ref*{res:i6-zero-orders}}). The new effective trace still dominates some positive multiple of the pulled-back \(A\). At any newly extracted prime the coefficient is one, so a finite decrease of the constant suffices, with \textbf{no} requirement that the new orders be horizontal. Restrict to \(E\) and use the bare local residue calculation of \hyperref[BG-chap-saturation-ra3.-restricting-the-comparison]{RA3} after subtracting this multiple. The ample pullback is absent from the generic point of \(E\). This gives the asserted effective domination on the dlt adjunction, which is of klt type by lowering the other floors on the rationally factorial ambient model and applying plt adjunction. Its morphism factors through the next finite normalization by normality. This completes the first operation.
\end{proof}

\subsection{TT3. The branch calculation on changing the base}\label{BG-chap-dfield-tower-comparison-tt3.-the-branch-calculation-on-changing-the-base}

\begin{lemma}[Attainment on each branch after base reduction]\label{res:i8-branch}
Under \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1} suppose that the marking over \(L_1\) is klt and \(\tau\) has a zero. Write \(h:W\to T,\ F,\ D,\ \tau'\) as in \hyperref[BG-chap-dfield-base-tower-bt2.-selecting-one-order]{BT2--4} and \(K=k(T)\), so \(L=k(W)\). Put \(K_0\) equal to the algebraic closure of \(K\) in \(\mathcal F\). Then \(K_0/K\) is finite separable with \([K_0:K]\le[L_1:L]\), and \(L_1,\mathcal F\) are regular over \(K_0\). The branch minimum \hyperref[formula:TT3]{(TT3)} holds for every divisorial order of \(K_0\). The new base \(T,D\) admits the auxiliary model of TT1 and the unmarked tests for \(D\) hold on \(Y\).
\end{lemma}
\begin{proof}
The field \(K_0\) is contained in \(L_1\). The extension \(L/K\) is regular, so \(L\) is linearly disjoint from algebraic extensions of \(K\), giving \([K_0:K]\le[L_1:L]\). This extension is separable since its total degree is below \(p\). Also \(L_1/LK_0\) is finite separable of degree \([L_1:L]/[K_0:K]\), and \(L_1/K_0\) is regular by separable generation and the constants condition. The extension \(\mathcal F/K_0\) is regular by the separable generation in the tower and the definition of \(K_0\).

For any order \(t_0\) on \(K_0\) restricting to \(e_0t\) on \(K\) we have \[\min_{w|_{K_0}=j t_0} A_{\mathcal F}(w)/j=e_0\tau'(t).\tag{TT3}\label{formula:TT3}\] In fact for \(w\) in this test write \(w|_{L_1}=l v_1,\ v_1|_L=e_1v,\ v|_K=e t\). The nontrivial restrictions are divisorial by the residue transcendence inequality, and \(j e_0=l e_1 e\). Formula \hyperref[formula:TT1]{(TT1)} gives the lower bound by \hyperref[formula:BT5]{(BT5)}.

For attainment choose a minimizing \(v\) in \hyperref[formula:BT5]{(BT5)}. \hyperref[BG-chap-dfield-base-tower-bt4.-passing-the-assumptions-to-the-new-base]{BT4} gives attainment at every threshold. One can extend \(v\) to \(L_1\) compatibly with the prescribed \(t_0\). To see this, choose a finite Galois closure \(K'/K\) of \(K_0\) and extend \(v\) to \(LK'\). Its branch on \(K'\) can be carried to any chosen extension of \(t_0\) by a \(K\)-automorphism. Indeed the primes in the finite normalization of the DVR of \(t\) are conjugate. Two distinct orbits would give an integral element with residue zero on one orbit and one on the other by the Chinese remainder theorem, and its norm would have both residues. Each automorphism extends fixing \(L\) by linear disjointness. Restrict the resulting order to \(LK_0\) and prolong to \(L_1\) by finite normalization. The attaining order of \hyperref[formula:TT1]{(TT1)} over this branch restricts on \(K_0\) to a positive multiple of \(t_0\), and \(l e_1\tau(v)/j=e_0\tau(v)/e\). This proves \hyperref[formula:TT3]{(TT3)}. In particular no replacement property for arbitrary divisors on a finite cover of \(V\) or \(T\) is needed.

Take \(T_0,W^\dagger\) to be the finite normalizations of \(T,W\) in \(K_0,L_1\) respectively. Write \(\rho:W^\dagger\to W\). The induced map \(W^\dagger\to T_0\) is a contraction by normality and the field condition. Every prime of \(W^\dagger\) exceptional over \(V_1\) lies over \(F\): an old prime on \(V\) gives the same DVR on \(W\), with exactly the same finite normalization tests. Thus each new prime has a zero prolongation by \hyperref[formula:TT1]{(TT1)}. Apply \hyperref[formula:J13]{(J13)} to \(Y^\circ\to V_1\) and \(W^\dagger\). The result has effective lc trace and is of klt type. It has a morphism to \(T_0\) and its trace dominates some positive multiple of the pullback of \(D\). Indeed \(h^*D\le A\) on graphs by \hyperref[formula:BT2]{(BT2)}, and any new prime of this model has coefficient one. This also proves the unmarked tests on the unchanged \(Y\) for \(D\).
\end{proof}

\subsection{TT4. Height over a finite normalization}\label{BG-chap-dfield-tower-comparison-tt4.-height-over-a-finite-normalization}

\begin{lemma}[The finite normalization and its cohomology]\label{res:i8-cover}
With \(\rho:W^\dagger\to W\) as in \hyperref[res:i8-branch]{Lemma~\ref*{res:i8-branch}}, consider the arithmetic generic fibre \(B=W^\dagger_{K_0}\) with function field \(L_1\). Its diagram over \(K_0\), with its finite map to \(W_{K_0}\), is bounded. The divisor \(F_*=\rho^*F|_B\) has a bounded free birational multiple. Every bounded smooth projective resolution of \(B\) has vanishing higher cohomology of the structure sheaf.
\end{lemma}
\begin{proof}
At any prime \(v_1\) of \(W^\dagger\), by \hyperref[formula:TT1]{(TT1)} and the effective model of \hyperref[BG-chap-dfield-tower-comparison-tt3.-the-branch-calculation-on-changing-the-base]{TT3} over it, \[
                         e_1\tau(v)\le1 .
\] Indeed a prime above \(v_1\) on that model has discrepancy at most one and positive integral multiplicity. Outside \({\rm Supp}\,\mathbf D_{W_K}\) we have \(\tau(v)=1\), hence \(e_1=1\). Residue degrees are below \(p\), so the residue extensions there are separable. Since \(K_0/K\) is étale, the divisorial branch over \(W_{K_0}\) lies on the bounded pullback of this support. Use the bounded finite normalization argument of \hyperref[res:i7-intermediate]{Proposition~\ref*{res:i7-intermediate}} in \hyperref[BG-chap-height-sb6]{SB6}, retaining the prescribed components over \(K_0\). The normalization over \(W_{K_0}\) is indeed the indicated generic fibre since it is finite, integral, normal by localization and has field \(L_1\). Its geometric integrality follows from regularity of \(L_1/K_0\), and the geometric normality tests spread as in \hyperref[BG-chap-height-sb6]{SB6}.

Write \(F_*=\rho^*F|_B\). It is effective, big and semiample with a bounded generated multiple by \hyperref[BG-chap-dfield-base-tower-bt3.-bare-gap-on-the-arithmetic-generic-fibre]{BT3}. Its normal Stein image is birational, with an ample rational Cartier divisor pulling back to \(F_*\). On the fixed diagrams of \hyperref[BG-chap-dfield-base-tower-bt3.-bare-gap-on-the-arithmetic-generic-fibre]{BT3} retain the composition with the finite map and spread its normal Stein image as in \hyperref[BG-chap-restricted-l3.-the-bounded-polarization-over-the-actual-field]{L3}. The ample class is the finite pullback of that on the original Stein image. Thus it has bounded presentation, including its effective divisor. A common very ample multiple on these Stein images pulls back to a free birational multiple on \(B\).

On every bounded smooth projective resolution of \(B\) we have \[H^i(\mathcal O)=0\quad(i>0).\tag{TT4}\label{formula:TT4}\] For the proof work over an open of \(T_0\). Take the ordinary completion \(\Delta_W\) of \hyperref[BG-chap-dfield-base-tower-bt2.-selecting-one-order]{BT2} and write \(K_{W^\dagger}+\Delta^\dagger=\rho^*(K_W+\Delta_W)\) in compatible frames. At every order \(v_1\) its discrepancy is \(e_1 A_{W,\Delta_W}(v)\), by the tame DVR formula of Complements \hyperref[BG-chap-complements-matching-the-marked-divisor-and-descent]{§I.5.8.3}, also on higher normalizations. Thus \(\Delta^\dagger\) is lc and effective on the actual \(W^\dagger\), by the preceding inequality and \(A_{W,\Delta_W}(v)\le\tau(v)\). Every zero order trivial on \(K_0\) has positive value on \(\rho^* F\) by \hyperref[formula:BT3]{(BT3)}, and each prime in this pullback has coefficient one in \(\Delta^\dagger\) since \(A_{W,\Delta_W}(F)=0\). Its coefficient in \(\rho^*F\) is its ramification index. Hence \[
                         \Delta^\dagger-\epsilon\rho^* F
\] is effective and klt over a nonempty open about the generic point, for individually small positive rational \(\epsilon\). Use a fixed log resolution to remove the images of any vertical failures. Its negative adjoint is relatively big and semiample up to rational equivalence. A relative Kodaira perturbation gives relative Fano type there. On a small rational factorialization the negative of the pulled klt adjoint remains nef and big, so Kodaira perturbation again gives relative Fano type. Apply \hyperref[formula:V4]{(V4)} at zero there for positive-dimensional \(T_0\), or lower absolute D for a point since \(\dim W<d\). Apply \hyperref[formula:V1]{(V1)} at zero to a marked resolution of this model. A common smooth refinement, spreading the chosen resolution over an open and localizing, gives \hyperref[formula:TT4]{(TT4)} by the smooth birational comparison in Vanishing \hyperref[BG-chap-vanishing-rounded-comparison-before-relative-vanishing]{§I.3.2}. The cohomology statement is unchanged by extending the field.
\end{proof}

\textbf{Twist descent.} This calculation uses only the geometrically klt generic data of \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1} and \hyperref[formula:AG2]{(AG2)}, including over a point. Descend the twist \(\gamma\) of \hyperref[formula:TT2]{(TT2)} as a rational Cartier class to \(C\). By \hyperref[BG-chap-translation-ag2.-a-group-acting-on-each-bounded-diagram]{AG2} for the bounded effective geometrically klt presentation, the isogeny onto the reduced identity Picard variety of the resolution factors through pullback from \(C\). After clearing the twist, choose a geometric preimage in the acting group. The difference of the translated polarization and the original is an actual line on \(C\) over a finite extension, and the norm divided by its degree gives the line in rational classes even in the inseparable case. Norms commute with pullback here by finite flat base change, and over an algebraic closure they sum the conjugates with lengths, preserving algebraic triviality. Make the identity in the actual frames by a rational principal adjustment. The resulting rational degree \(M=P+\gamma\) on \(C\) is effective up to rational equivalence by \hyperref[formula:TT2]{(TT2)} and generation of \(Q\). This verifies the class hypothesis of the variant of \hyperref[BG-chap-translation-ag5.-reduction-to-a-bounded-cube]{AG5}.

\begin{lemma}[Bounded display away from the selected divisor]\label{res:i8-display}
In the base reduction of TT3, with \(B,F_*\) as in \hyperref[res:i8-cover]{Lemma~\ref*{res:i8-cover}}, there is a bounded smooth signed presentation \(r:R\to B\) over \(K_0\) with \(J=r^*F_*\) and the signed trace jointly SNC. Every zero trivial on \(K_0\) has positive order on \(J\). A bounded refinement displays all orders trivial on \(K_0\) of discrepancy at most one off \(J\), including all unmarked primes of \(Y\) trivial on \(K_0\). For any fixed \(b_0\) it can also display every zero \(w\) trivial on \(K_0\) with \(w(J)\le b_0\).
\end{lemma}
\begin{proof}
If \(\mathcal F/L_1\) has positive transcendence degree, the bounded effective geometrically klt \(n\)-principal diagrams of \(C\) give the two trace tests of Vanishing \hyperref[BG-chap-vanishing-two-uniform-local-and-global-trace-tests]{§I.6.9.1}. Indeed a non-klt coefficient on a characteristic-zero generic resolution would persist on the selected geometric diagrams as in Vanishing \hyperref[BG-chap-vanishing-vanishing-on-bounded-targets]{§I.6.11}. Apply \hyperref[BG-chap-height-sb6]{SB6} with base \(B/K_0\), this bounded effective klt generic presentation \(C/L_1\), and the model of \hyperref[BG-chap-dfield-tower-comparison-tt3.-the-branch-calculation-on-changing-the-base]{TT3} supplying the vertical prime tests at every prime of \(B\). This yields a bounded smooth signed presentation \(r:R\to B\) over \(K_0\), retaining the generic morphism to \(C\) and the polarization after the indicated bounded multiples by the invariant sections of Vanishing \hyperref[BG-chap-vanishing-descending-the-marked-field]{§I.6.10.4}. The base form used in \hyperref[BG-chap-height-sb6]{SB6} removes only the \(K_0/k\) factor of the absolute tensor, preserving the discrepancies at all orders trivial on \(K_0\). Mark the pullback \(J=r^*F_*\), resolving its support together with the signed trace \(\Psi=\Psi^+-N\) to SNC. If \(\mathcal F=L_1\), take a bounded resolution of \(B\) directly. In this case the trace on \(B\) is effective by pushforward from the \hyperref[BG-chap-dfield-tower-comparison-tt3.-the-branch-calculation-on-changing-the-base]{TT3} model, and bounded by its canonical degree and the fixed principal identity, with no horizontal degree to normalize.

Every zero \(w\) trivial on \(K_0\) satisfies \[w(J)>0 .\tag{TT5}\label{formula:TT5}\] Indeed its restriction to \(L_1\) cannot be trivial by klt of the original generic marking. Its restriction to \(L\) is therefore a positive multiple of an order \(v\) with \(\tau(v)=0\) by \hyperref[formula:TT1]{(TT1)}, and \hyperref[formula:BT3]{(BT3)} applies. Conversely a prime of \(Y\) unmarked and trivial on \(K_0\) has zero order on \(J\) by the upper comparison \(a F+h^*D\le c_1 A\) in \hyperref[formula:BT2]{(BT2)}. In particular every such prime occurs on a bounded refinement of \(R\). Display all the orders of discrepancy at most one off \(J\) as follows. A prime already on \(R\) needs no extraction. For an exceptional order the signed SNC inequality of \hyperref[BG-chap-poles-p5.-which-original-primes-can-escape-the-bare-test]{P5} forces a stratum centre since, off \(J\), all boundary discrepancies are at least \(1/n\). Indeed an extra parameter adds at least one, and a centre off the boundary has codimension at least two. Subtracting the smallest stratum weight as in \hyperref[BG-chap-poles-p5.-which-original-primes-can-escape-the-bare-test]{P5} shows the order is monomial with each entry at most \(n\). For any fixed bound \(b_0\) one may also display all zero orders with \(w(J)\le b_0\). These are monomial in the floor parameters, each of which has strictly positive \(J\)-weight with bounded denominator. Use the successive stratum blowups of \hyperref[BG-chap-height-sb6]{SB6} over the actual field.
\end{proof}

\subsection{TT5. Displaying all primes of one effective model}\label{BG-chap-dfield-tower-comparison-tt5.-displaying-all-primes-of-one-effective-model}

\begin{lemma}[An effective model with all generic primes displayed]\label{res:i8-effective-model}
In the setting of \hyperref[res:i8-display]{Lemma~\ref*{res:i8-display}}, take \(R\) with the indicated orders off \(J\) displayed. There is a projective model \(Z^\circ\to W^\dagger\) with effective trace such that every prime of \(Z^\circ_{K_0}\) occurs on \(R\), and the only primes of that generic model in the pullback of \(F_*\) have coefficient one in its marking. This requires a choice of prolongations, since the full zero set may be infinite.
\end{lemma}
\begin{proof}

For each prime component \(F'\) of \(\rho^* F\), which is horizontal over \(T_0\), choose a zero prolongation by \hyperref[formula:TT1]{(TT1)}. It is trivial on \(K_0\). Its centre on \(R\) is a stratum of floors by the signed SNC test. Any floor containing that centre maps onto \(F'|_B\). Indeed its image contains that divisor, and it cannot dominate \(B\) by generic klt. Select one such displayed zero prime for each \(F'\). The case \(\mathcal F=L_1\) uses simply \(Z^\circ=W^\dagger\), with effective marking by \hyperref[BG-chap-dfield-tower-comparison-tt3.-the-branch-calculation-on-changing-the-base]{TT3}. Hence assume positive relative dimension.

Starting from the \hyperref[BG-chap-dfield-tower-comparison-tt3.-the-branch-calculation-on-changing-the-base]{TT3} model over \(W^\dagger\), take a rationally factorial dlt modification carrying all the selected orders \(E_i\), as in \hyperref[BG-chap-dfield-tower-comparison-tt2.-restriction-with-an-algebraically-trivial-twist]{TT2}. Write \(g\) for the resulting contraction. Decompose \[
                      g^*\rho^* F=\sum_i m_i E_i+R_0 ,
\] where \(R_0\ge0\) contains none of the \(E_i\) and \(m_i>0\). Write \(I\) for the sum of all \textbf{other} floor components of this dlt marking. Fix an ample \(H\) with \(H+I\) ample. Decrease the selected coefficients by \(\epsilon m_i\), the remaining floors by \(\delta\), and add a diluted member of \(\delta(H+I)\) in klt position. Use first individually small \(\epsilon>0\), then sufficiently small \(\delta>0\). The lowered pair is klt by dlt and the addition is available by \hyperref[formula:D4]{(D4)}. The resulting klt adjoint is rationally equivalent over \(W^\dagger\) to \[
                              \epsilon R_0+\delta H .
\] At its relative ample image every prime of \(R_0\) disappears by the vertical estimate in the proof of \hyperref[res:i6-fixed-divisor]{Lemma~\ref*{res:i6-fixed-divisor}}. All are vertical, and the selected components give one prime outside \(R_0\) above each prime in the base support. The other base primes have such a component automatically. On a smooth resolution the pullback of \(R_0\) is still vertical, the strict components chosen outside it still cover the base primes and the fibres are connected. Thus the vertical argument there gives the lower bound \(\epsilon\operatorname{coeff}_P R_0-O_P(\delta)\) at each strict component \(P\), without any further exceptionality. Each \(E_i\) survives since, locally on the base, a divisible system contains a very ample system plus a fixed divisor supported on \(R_0\), away from the generic point of \(E_i\). There are no extractions. This gives the claimed \(Z^\circ\), since the primes off \(J\) of discrepancy at most one were already displayed in \hyperref[BG-chap-dfield-tower-comparison-tt4.-height-over-a-finite-normalization]{TT4}. This construction still gives a model of klt type dominating a positive multiple of \(D\) in its effective marking. For the comparisons below we only need its prime properties.
\end{proof}

\subsection{TT6. Relative Picard restriction when floors intersect}\label{BG-chap-dfield-tower-comparison-tt6.-relative-picard-restriction-when-floors-intersect}

\begin{lemma}[The restriction kernel for intersecting floors]\label{res:i8-picard-kernel}
For \(R\) of \hyperref[res:i8-display]{Lemma~\ref*{res:i8-display}} over the ample Stein image of \(F_*\), with the effective model of \hyperref[res:i8-effective-model]{Lemma~\ref*{res:i8-effective-model}}, the kernel \hyperref[formula:RP2]{(RP2)} of restriction to the geometric generic fibre is generated over \(\mathbb Q\) by a bounded list of Cartier divisors after geometric extension of \(K_0\). The floors may intersect and \(K_0\) need not be perfect.
\end{lemma}
\begin{proof}
Apply \hyperref[BG-chap-dfield-relative-picard-rp2.-removing-the-vertical-primes-with-nonpositive-trace]{RP2--5} to the morphism from \(R\) to the ample Stein image of \(F_*\), with \(J\) the pullback of the marked ample divisor there. Its generic fibre is unchanged up to the canonical field identification. It is geometrically integral by regularity over \(L_1\), and smooth by spreading generic smoothness on the bounded morphisms as in \hyperref[BG-chap-dfield-relative-picard-rp1.-the-target]{RP1}. Use \(Z^\circ_{K_0}\) in place of \(Y\) of \hyperref[BG-chap-dfield-relative-picard-rp1.-the-target]{RP1}. The display property follows from \hyperref[BG-chap-dfield-tower-comparison-tt5.-displaying-all-primes-of-one-effective-model]{TT5}, and \hyperref[formula:RP1]{(RP1)} holds since the finitely many primes over the marked support have coefficient one. Here is the required extension of \hyperref[res:i7-picard-floors]{Proposition~\ref*{res:i7-picard-floors}} in \hyperref[BG-chap-dfield-relative-picard-rp6.-the-case-where-the-only-zero-orders-lie-over-the-marked-divisor]{RP6} to intersecting floors.

Let \(B_0\) be the reduced sum of primes of \(J\) having coefficient zero in the signed trace on \(R\), and \(I_0\) the sum of the floors. Neither \(N\) nor \(B_0\) contains a generic stratum of \(I_0\), by simultaneous SNC. Thus the path \[
               \Psi^++\tau_0 B_0+sH-s^2 I_0,\qquad 0<s\ll1 ,
\] with general very ample \(H\) and fixed small \(\tau_0>0\), lies in a fixed small lc box as in \hyperref[BG-chap-dfield-relative-picard-rp6.-the-case-where-the-only-zero-orders-lie-over-the-marked-divisor]{RP6}, and is klt on the path. The fixed-divisor calculation over the actual field contracts \(N+B_0\) on the positive product image for all sufficiently small rational \(s>0\). This uses \hyperref[BG-chap-dfield-tower-comparison-tt5.-displaying-all-primes-of-one-effective-model]{TT5} for exceptionality of the entire pullback. The proof of \hyperref[BG-chap-dfield-relative-picard-rp6.-the-case-where-the-only-zero-orders-lie-over-the-marked-divisor]{RP6} via one selected fibre and the retained image dimensions applies with all finite separable splittings. Hence these contractions also occur in characteristic zero.

The characteristic-zero product image is isomorphic to \(R\) on an open containing \textbf{all} generic floor strata. In fact the system of \(N+\tau_0 B_0+s(H-sI_0)\) contains the subsystem with fixed divisor \(N+\tau_0 B_0\) and a very ample moving multiple, in a sufficiently divisible grade. Away from that fixed support this gives the map and a regular inverse by projection to the subsystem. All zero orders have generic centres in this open, by the monomial test. A small factorialization is unchanged there. Thus in \hyperref[BG-chap-dfield-relative-picard-rp6.-the-case-where-the-only-zero-orders-lie-over-the-marked-divisor]{RP6} the trace \(G\) of \(J\) still has positive order at \textbf{every} zero place. The trace \(G_1\) of a general member of the base system has order zero at all those places, by avoiding the finitely many generic strata. Both are computed in the indicated isomorphism open. The pushed effective principal marking \(\Theta\) dominates \(aG\) for some \(a>0\) by contraction of \(N+B_0\). Consequently the same klt perturbation \(\Theta-aG+2aG_1\) is available. Use a fixed resolution of the support, taking \(a\) small after choosing \(G_1\).

On its good model there are again no extractions or contractions of source primes as in \hyperref[BG-chap-dfield-relative-picard-rp3.-restriction-in-characteristic-zero]{RP3}. The new trace \(G'\) also has positive order at every zero. Indeed generated members of the original base system of \(J\) transfer, so at any order \(w\) choosing one avoiding its original centre gives \(w(G')\ge w(J)\). Its coefficients on the good model are still dominated by a multiple of the principal marking. Therefore subtracting a sufficiently small multiple of \(G'\) produces an effective klt pair there, as needed for \hyperref[BG-chap-dfield-relative-picard-rp3.-restriction-in-characteristic-zero]{RP3}. The proof of \hyperref[BG-chap-dfield-relative-picard-rp3.-restriction-in-characteristic-zero]{RP3--5} now gives the bounded kernel \hyperref[formula:RP2]{(RP2)} for \(R\) over a geometric extension of \(K_0\). In particular this argument does not require the field of definition \(K_0\) to be perfect.
\end{proof}

\subsection{TT7. Translation over an intermediate field}\label{BG-chap-dfield-tower-comparison-tt7.-translation-over-an-intermediate-field}

\begin{lemma}[Translation and descent of the residual twist]\label{res:i8-translation}
Under TT3--6, let \(M=P+\gamma\) be the rational class descended to \(C\) in TT4. Write \(j:R_\eta\to C\) for the generic morphism over \(L_1=K_0(B)\). There exists a geometrically algebraically trivial rational line \(\beta\) on \(R\), defined over \(K_0\), such that after an actual tensor-preserving automorphism of the generic fibre over \(L_1\), the class \[j^*M-\beta|_{R_\eta}\tag{TT6}\label{formula:TT6}\] has a nonnegative representative on bounded horizontal supports. The line \(\beta\) itself can have arbitrary height. When \(\mathcal F=L_1\) take \(\beta=0\).
\end{lemma}
\begin{proof}

Use the action in \hyperref[BG-chap-translation-ag2.-a-group-acting-on-each-bounded-diagram]{AG2} on the effective geometrically klt \(C\). The characteristic-zero group input is J. Xu, \href{https://arxiv.org/pdf/1611.01804v2\#page=7}{\emph{Homogeneous fibrations on log Calabi--Yau varieties}, arXiv:1611.01804v2, Theorem 4.5}. Denote the acting abelian variety over \(L_1\) by \(G\), its isogeny in \hyperref[formula:AG2]{(AG2)} by \(\alpha:G\to\mathcal P={\rm Pic}^0(R_\eta)\), and an inverse up to a positive integer \(a\) by \(\zeta:\mathcal P\to G\). The argument of \hyperref[BG-chap-translation-ag2.-a-group-acting-on-each-bounded-diagram]{AG2--4} and its effective variant gives \[
                M=M^0+\phi_{M^0}(g),\qquad
                 g\in G(L_1)\otimes\mathbb Q
\] in rational line classes, with \(M^0\) a nonnegative combination of bounded reference lines \(D_i\). We recall the arithmetic interpretation of the bounds here. The representatives in \hyperref[BG-chap-translation-ag4.-reference-lines-and-arithmetic-descent]{AG4} are spread over a finite étale cover of an open of \(B\) in the bounded family. Over the function field of an actual \(B/K_0\), choose the finite Galois splitting field and take the sum of conjugates as there. The horizontal closures on \(R\) of the divisors of the chosen norm sections are bounded by the finite-map presentations over \(B\). This assertion allows coefficients in \(K_0\) of arbitrary height. If a splitting of the parameter diagram over \(K_0\) is needed, take a bounded normal separable extension for it, include it in the generic splitting field and take all conjugates. Conjugating the equations in the original bounded coordinates and taking the product keeps the bound. This is also the arithmetic form of the norm argument used below.

The kernel in \hyperref[res:i8-picard-kernel]{Lemma~\ref*{res:i8-picard-kernel}} in \hyperref[BG-chap-dfield-tower-comparison-tt6.-relative-picard-restriction-when-floors-intersect]{TT6} has geometric generators over a finite separable extension of bounded degree by \hyperref[BG-chap-dfield-relative-picard-rp5.-simultaneous-lifting]{RP5}. Averaging and taking norms yields a bounded list of actual \(K_0\)-lines spanning its actual classes over the rationals. Indeed for generators \(T_j\) split by a finite Galois extension of degree \(h\), an invariant class \(x=\sum t_j[T_j]\) satisfies \(x=\sum (t_j/h)[{\rm Nm}(T_j)]\) geometrically, by summing the conjugate equalities. The residual actual rational line is therefore geometrically algebraically trivial. Clear the bounded multiples in \hyperref[BG-chap-dfield-relative-picard-rp5.-simultaneous-lifting]{RP5} for the restrictions. Apply the preimage and conjugate sum construction of \hyperref[BG-chap-translation-ag5.-reduction-to-a-bounded-cube]{AG5} to the restricted list. It gives finitely many \(g_i\in G(L_1)\) with bounded presentations over \(B\), whose images by \(\alpha\) are nonzero integer multiples of the indicated restrictions, allowing the zero class as well. As there one spreads the finite preimage equations for the bounded lines before specializing and uses the conjugate sum over \(L_1\). No preimage bound is required for an arbitrary line of \({\rm Pic}^0(R)\).

For an integral group point its image by \(\alpha\) is an actual line on \(R_\eta\), extending by closure to \(R\) by regularity. Apply this to a multiple of \(g\). \hyperref[BG-chap-dfield-tower-comparison-tt6.-relative-picard-restriction-when-floors-intersect]{TT6} and the preceding paragraph give \[g=\sum r_i g_i+\frac1a\zeta(\delta|_{R_\eta}),
             \qquad r_i\in\mathbb Q,\tag{TT7}\label{formula:TT7}\] where \(\delta\) is an actual rational line on \(R\) geometrically algebraically trivial. Translate by \(-\sum\lfloor r_i\rfloor g_i\) over \(L_1\). This preserves the tensor as in \hyperref[BG-chap-translation-ag2.-a-group-acting-on-each-bounded-diagram]{AG2} and \hyperref[BG-chap-translation-ag5.-reduction-to-a-bounded-cube]{AG5}. The remaining sum with fractional coefficients gives the bounded nonnegative list of cube vertices in \hyperref[BG-chap-translation-ag5.-reduction-to-a-bounded-cube]{AG5}. It remains to realize \[
       \frac1a j^*\phi_{M^0}\bigl(\zeta(\delta|_{R_\eta})\bigr)
\] as the restriction of a geometrically algebraically trivial rational line on \(R\).

For this last assertion work over \(\overline K_0\), with generic field \(\overline K_0(B)\), and clear denominators to use integral lines. Put \(A_0={\rm Pic}^0(R_{\overline K_0})_{\rm red}\). The restriction \(A_0\to\mathcal P\) over \(\overline K_0(B)\) is a morphism induced by restriction of the Picard functor. Equivalently, take the universal line on \(R_{\overline K_0}\times A_0\), available since the smooth projective geometrically integral \(R_{\overline K_0}\) has a rational point. See S. L. Kleiman, \href{https://arxiv.org/pdf/math/0504020v1\#page=18}{\emph{The Picard scheme}, arXiv:math/0504020v1, Theorem 2.5} and \href{https://arxiv.org/pdf/math/0504020v1\#page=34}{Corollary 4.18.3}. Restrict this family to the generic fibre and compose its class morphism with \(\zeta\). Pulling \(M^0\) back along the resulting action on the \(C\) coordinate, using \(j\), and subtracting \(j^*M^0\) gives an actual family of lines on \[
                   R_{\overline K_0(B)}\times A_{0,\overline K_0(B)},
\] where \(R_{\overline K_0(B)}\) here means the generic fibre over the base \(B_{\overline K_0}\). Extend a divisor of this line by closure to \(R_{\overline K_0}\times A_0\), which is regular. Subtract the fibre line at the identity from the family by pullback. Its generic restriction is unchanged in relative classes since the original value there was trivial. The fibre at the point of \(A_0\) for \(\delta\) is now algebraically trivial on \(R_{\overline K_0}\) by connectedness of the parameter. It has exactly the desired generic restriction, up to the clearing factors.

The obtained line and its generic line identity descend to a finite extension of \(K_0\). Norm and divide by the degree to recover the desired rational \(\beta\) over \(K_0\), using regularity of \(L_1/K_0\) and the norm calculation of \hyperref[BG-chap-dfield-tower-comparison-tt4.-height-over-a-finite-normalization]{TT4}. This includes purely inseparable extensions. The construction proves \hyperref[formula:TT6]{(TT6)} without any divisibility assertion for the group of \(K_0\)-points of a Picard variety.
\end{proof}

The automorphism used in this proof changes the identification of the testing model. It fixes \(L_1\), hence every order on all base classes and the cutoff condition \(w(J)\le b_0\) of \hyperref[BG-chap-dfield-tower-comparison-tt4.-height-over-a-finite-normalization]{TT4}. In particular it permutes the finite set of zero orders satisfying that condition. Throughout, the originally specified orders are carried along under the new identification.

\subsection{TT8. Signed supports and simultaneous comparison}\label{BG-chap-dfield-tower-comparison-tt8.-signed-supports-and-simultaneous-comparison}

\begin{proposition}[Comparison over the smaller base]\label{res:i8-change-base}
Under \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1} suppose the generic marking is klt and \(\tau\) has a zero. Replacing \(V,A,\tau\) by \(T,D,\tau'\) of \hyperref[res:i8-descend-base]{Proposition~\ref*{res:i8-descend-base}} gives data satisfying TT1 with \(Y,Q\) unchanged. We allow the change of identification in \hyperref[res:i8-translation]{Lemma~\ref*{res:i8-translation}}, which fixes \(L_1\) and the tensor. Over the new constants \(K_0\) of \hyperref[res:i8-branch]{Lemma~\ref*{res:i8-branch}}, the comparison \hyperref[formula:TT2]{(TT2)} with twist \(\beta\) also gives equality at every floor displayed on \(R\) of \hyperref[res:i8-display]{Lemma~\ref*{res:i8-display}}.
\end{proposition}
\begin{proof}
Put \(\widetilde Q=Q-\beta\) on common graphs over \(K_0\). By \hyperref[formula:TT6]{(TT6)} and \hyperref[formula:TT2]{(TT2)}, after the field identification and a common rational principal change we have an effective horizontal majorant for the trace \(\widetilde Q_R\), with equality at unmarked primes of \(Y\) trivial on \(L_1\). At any displayed horizontal marked primes of \(Y\) we may also insert the exact values, since these primes belong to \(\Psi^+\). In this paragraph horizontal and vertical are relative to \(R\to B\).

Use the vertical calculation of \hyperref[BG-chap-support-u4.-moving-all-vertical-coefficients-into-bounded-supports]{U4}. Here \(F_*\) has a bounded free birational multiple, which suffices in place of ampleness. On a smooth modification of \(B\) display the restrictions of the vertical primes of the fixed \(R\) before resolving its map to that modification. Only finitely many exceptional images require changes. Over a characteristic-zero generic diagram blow up the product of the conjugates of a base ideal defining the modification over a splitting field. The product descends, and its invertibility makes each factor invertible on the integral blowup, so this dominates every conjugate map. Resolve over the original field and spread the image dimensions. By \hyperref[formula:TT4]{(TT4)} and \hyperref[BG-chap-support-u3.-bounded-generators-on-a-smooth-model-with-vanishing-obstruction-group]{U3}, averaging the bounded lines by Galois norms spans the actual rational Picard group. The norms are bounded by taking differences of effective representatives in common coordinates after a bounded very ample twist.

Subtract the minimum of \(\widetilde Q_R(P)/e_P\) at each represented order, with the actual multiplicities. Geometric integrality on the flat open leaves a nonnegative part on bounded supports. For both signs of every generator add a sufficiently large multiple of the pullback of \(F_*\) to get effective representatives by bigness on the generic diagrams. Spread and, if necessary, take norms divided by the degree. A principal change then writes the base divisor as a nonnegative combination on bounded supports minus a nonnegative multiple of \(F_*\). These adjustments preserve the exact vertical values in the new frame. The resulting majorant \(U_0\) has negative coefficients outside \(\Psi^+\) only on \(J\).

Choose a bounded effective rational member \(J_1\sim_{\mathbb Q}J\) in the generated system avoiding all generic floor strata. Use a further common principal change adding \(b(J_1-J)\), for an individually large positive rational \(b\). Increase negative coefficients off \(\Psi^+\) to zero. This last adjustment is on nonfloor components of \(J\) only. Thus it does not affect an unmarked prime of \(Y\) trivial on \(K_0\) by \hyperref[BG-chap-dfield-tower-comparison-tt4.-height-over-a-finite-normalization]{TT4}. It has zero order also at every zero place, by the simultaneous SNC for \(J,\Psi\). We obtain a divisor \(U_R\) in the final frames with \[\begin{gathered}
   U_R\ge\widetilde Q_R,\qquad {\rm Supp}\,U_R^-\subseteq{\rm Supp}\,\Psi^+,\qquad
   U_R(w)=\widetilde Q_R(w)\\
   \text{for every displayed floor and every unmarked prime of }
                    Y\text{ trivial on }K_0 .
 \end{gathered}\tag{TT8}\label{formula:TT8}\] Every displayed floor is vertical over \(B\) by the generic klt hypothesis. The term ``displayed'' in this equality is essential.

Here is why an lc coefficient polytope still works for these supports. Retain the finitely many indicated divisors, a general very ample \(H\), and a fixed log resolution of their union on each horizontal geometric generic diagram as in \hyperref[BG-chap-lc-geography-lc5.-spreading-the-absolute-calculations]{LC5}. The resolution and all the discrepancy functions at its primes spread. At each such prime of discrepancy zero for \(\Psi^+\), the centre on \(R\) is a generic floor stratum. Its valuation on \(J\) is strictly positive, its valuations on \(H,J_1\) and the final increases are zero. Hence \(U_R+sH\) has \textbf{negative} order there for \(0\le s\le1\) once \(b\) is large enough. This checks a finite set of inequalities even when other positive supports pass through floor intersections. Choose a compact rational coefficient box in \([0,1]\) containing \(\Psi^+\), intersected with the finitely many lc half-spaces on this resolution. For individually small \(\lambda>0\) the entire path \[\Psi^++\lambda(U_R+sH),\qquad
            N+\lambda(U_R+sH),\qquad 0\le s\le1\tag{TT9}\label{formula:TT9}\] gives boundaries in that polytope and their adjoints up to rational equivalence. Indeed all the remaining strict inequalities persist by smallness and the negative support condition gives effectivity. The polytope and the retained resolution are from bounded supports, independently of \(b,\lambda\). The selection of \(b\) only changes coefficients within the fixed list.

Take \(\lambda\) small enough that every component of \(N\) is fixed for \(0<s\le1\) rational. On the normal graph with \(Z^\circ_{K_0}\) the whole pullback of \(N\) is exceptional over this model by \hyperref[BG-chap-dfield-tower-comparison-tt5.-displaying-all-primes-of-one-effective-model]{TT5}. In the estimate of \hyperref[BG-chap-dfield-relative-picard-rp2.-removing-the-vertical-primes-with-nonpositive-trace]{RP2} take a single effective Cartier divisor there dominating the traces of both \(U_R\) and \(U_R+H\). This gives a lower bound \(N-O(\lambda)\) at its components uniformly in \(s\), over the actual field. Fixedness persists by flat base change of sections. For \(s>0\) the effective error \(N+\lambda(U_R-\widetilde Q_R)\) omits all displayed floors by \hyperref[formula:TT8]{(TT8)}. Combining sections of \(Q\) with a very ample multiple of \(sH-\beta\) as in \hyperref[BG-chap-dfield-tower-comparison-tt2.-restriction-with-an-algebraically-trivial-twist]{TT2} gives bigness and separation at their generic points. Apply the finite cells and positive product argument of \hyperref[BG-chap-lc-geography-lc5.-spreading-the-absolute-calculations]{LC5} as \(s\downarrow0\). The resulting bounded birational product image retains the displayed floors, contracts \(N\) and carries the limiting semiample degree \(P_{\rm new}\) after division by \(\lambda\). It has effective lc marking and the bounded generated list. As in \hyperref[BG-chap-horizontal-base-ha4.-generic-restriction-and-a-finite-change-of-constants]{HA4}, the two positive rational parameters on a common interval give the same model by Proj and flat base change. Affine interpolation in the given frames descends the limit, and the conjugate graphs of \hyperref[BG-chap-restricted-l3.-the-bounded-polarization-over-the-actual-field]{L3} bound its polarization. On graphs, \[
           P_{\rm new}+\beta\ \ge Q
\] by choosing sections of the two summands avoiding any prescribed centre and passing to the limit. The upper bound by \(U_R+N/\lambda\) on \(R\) gives equality at all orders in \hyperref[formula:TT8]{(TT8)}, since \(N\) vanishes at each of them. Take a bounded common smooth resolution for the new image and \(R\) to carry \(\beta\), which is geometrically algebraically trivial there. Undo the common principal changes on both sides, keeping \(Q\) in its original frame. This proves \hyperref[formula:TT2]{(TT2)} over \(K_0\). Together with \hyperref[formula:TT3]{(TT3)}, the model of \hyperref[BG-chap-dfield-tower-comparison-tt3.-the-branch-calculation-on-changing-the-base]{TT3} and its unmarked tests, it completes the second operation.
\end{proof}

For the final case of \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1} the generic klt condition and \hyperref[formula:TT1]{(TT1)} with strictly positive \(\tau\) imply klt of the entire field. The base \(V,A\) is bounded by \hyperref[BG-chap-dfield-base-tower-bt2.-selecting-one-order]{BT2} with no zero. Descend the twist to \(C\) and use effectivity of the total upper class as in \hyperref[BG-chap-dfield-tower-comparison-tt4.-height-over-a-finite-normalization]{TT4}. Apply \hyperref[res:i7-absolute]{Proposition~\ref*{res:i7-absolute}} in \hyperref[BG-chap-horizontal-base-ha5.-from-a-horizontal-comparison-on-a-klt-residue-to-an-absolute-one]{HA5}, using \hyperref[res:i7-normalization]{Lemma~\ref*{res:i7-normalization}} in \hyperref[BG-chap-horizontal-base-ha6.-bounding-the-base-of-constants]{HA6} only for a positive-dimensional base, with the effective variant of \hyperref[BG-chap-translation-ag5.-reduction-to-a-bounded-cube]{AG5}. The assumptions there are precisely \hyperref[formula:TT2]{(TT2)}, the unmarked tests, the effective model with a positive multiple of \(A\), and the bounded constants. This yields an exact absolute comparison on a bounded model, allowing non-big \(Q\).

\subsection{TT9. Equalities at tight fractional primes}\label{BG-chap-dfield-tower-comparison-tt9.-equalities-at-tight-fractional-primes}

We record the following strengthened forms of \hyperref[BG-chap-dfield-tower-comparison-tt2.-restriction-with-an-algebraically-trivial-twist]{TT2} and \hyperref[BG-chap-dfield-tower-comparison-tt8.-signed-supports-and-simultaneous-comparison]{TT8} for use in \hyperref[BG-chap-weighted-wa1.-the-assertion-and-the-induction]{Weighted tests WA1--3}. A \textbf{zero of the marking} always means a place of log discrepancy zero. Equality of the marking and a rounding correction at a prime is a different condition.

\begin{proposition}[Preservation of equality at fractional primes]\label{res:i8-tight-primes}
On the testing model \(Y\) of TT1 fix a divisor \(0\le B\le\Sigma\) which contains every floor in its support. Require on \(Y\) that \[\begin{array}{ll}
     w(A)=0 & (B(w)=0),\\
     (P+\gamma)(w)=Q(w)& (B(w)=0,\ w\text{ trivial on }L_1).
 \end{array}\tag{TT10}\label{formula:TT10}\] These tests are at actual primes \(w\) of \(Y\). The first line applies also to vertical primes. It may hold even for a marked prime, for instance when \(B=\Sigma-(\lceil Q\rceil-Q)\) and the marking equals the positive rounding correction there. Both tests persist under \hyperref[res:i8-change-base]{Proposition~\ref*{res:i8-change-base}} with the same \(B\). For a specified horizontal floor \(E\), the tests persist under \hyperref[res:i8-adjunction]{Proposition~\ref*{res:i8-adjunction}} for \(Q|_E\) if \(0\le B_E\le\Theta_E\) contains every floor in its support and \(B_E\ge c(B-B(E)E)|_E\) for some \(c>0\).
\end{proposition}
\begin{proof}

\textbf{Base change of \hyperref[BG-chap-dfield-tower-comparison-tt3.-the-branch-calculation-on-changing-the-base]{TT3--8}.} Both requirements persist with the same \(B\). The first follows by \hyperref[formula:BT2]{(BT2)}. For the second take any such prime \(w\) trivial on \(K_0\). Its order on \(J\) is zero by \(aF\le c_1 A\) on graphs, and its discrepancy is at most one. Thus \hyperref[BG-chap-dfield-tower-comparison-tt4.-height-over-a-finite-normalization]{TT4} displays it even when its marked coefficient is positive. The translation of \hyperref[BG-chap-dfield-tower-comparison-tt7.-translation-over-an-intermediate-field]{TT7} preserves the conditions on its base orders. If \(w\) is horizontal over the old base, equality at it is retained in the horizontal majorant of \hyperref[BG-chap-dfield-tower-comparison-tt8.-signed-supports-and-simultaneous-comparison]{TT8} by \hyperref[formula:TT10]{(TT10)}, or by inserting the exact coefficient when marked. For a prime vertical over that base the exact coefficient is used throughout the vertical calculation. The only final increases in \hyperref[BG-chap-dfield-tower-comparison-tt8.-signed-supports-and-simultaneous-comparison]{TT8} are along components of \(J\), thus do not affect \(w\). The signed negative part \(N\) is zero there. Consequently the upper and lower comparisons for the limiting degree give equality at \(w\), which proves the second line of \hyperref[formula:TT10]{(TT10)} for the new field of constants.

\textbf{Adjunction of \hyperref[BG-chap-dfield-tower-comparison-tt2.-restriction-with-an-algebraically-trivial-twist]{TT2}.} Let \(E\) be a specified horizontal floor. Write \(B_{\rm off}=B-B(E)E\). Suppose on the dlt adjunction \((E,\Theta_E)\) the corresponding \(0\le B_E\le\Theta_E\) contains its floors and satisfies \[B_E\ge c\, B_{\rm off}|_E
                              \quad\text{for some }c>0 .\tag{TT11}\label{formula:TT11}\] Then \hyperref[formula:TT10]{(TT10)} holds on \(E\) and on any small factorialization, for the degree restricted from \(Q\). Indeed the trace of the pullback of \(A\) on \(Y\) is bounded above by an individual multiple of \(B_{\rm off}\), by \hyperref[formula:TT10]{(TT10)} and horizontality of \(E\). Every prime \(u\) of \(E\) with \(B_E(u)=0\) therefore meets the open of \hyperref[BG-chap-horizontal-base-ha2.-the-open-where-comparison-is-required]{HA2}. More precisely its generic point is disjoint from \({\rm Supp}\,B_{\rm off}\), by effectiveness and rational factoriality. On this open the map to \(V\) is a morphism missing the support of \(A\), and \(u(A)=0\). For the second line, on the generic fibre of this open the difference \(P'+\gamma-Q\) after saturation at \(E\) has zero trace away from \(B_{\rm off}\). Its coefficients at the other primes stay zero by the two bounds of \hyperref[BG-chap-dfield-tower-comparison-tt2.-restriction-with-an-algebraically-trivial-twist]{TT2}. It is effective and nef over this open by numerical triviality of the twist, hence zero on the graph there by negativity. Restrict at \(E\) to get the second equality at all the indicated horizontal primes \(u\). There is no further prime test in passing to a small model. In a subsequent dlt modification extracting only zero orders of the marking, the new primes impose no test in \hyperref[formula:TT10]{(TT10)} provided \(B\) again contains all floors.

Here is the rounding check for \hyperref[formula:TT11]{(TT11)}. Suppose the restriction uses an integral \(I\) and a plt pair with \[
       I=K_Y+E+C+Q,\qquad 0\le C\le \Sigma-E,\qquad
                          \Sigma-E-C\ge c B_{\rm off}
\] in the tested frames. The coefficient \(Q(E)\) is integral. With canonical order \(-1\) at \(E\), use an integral principal change to give \(Q\) order zero there, preserving the rounding. By \hyperref[BG-chap-depth-exact-plt-restriction-including-nonclosed-centres]{§I.1.13}, \hyperref[formula:D2]{(D2)}, in compatible frames at \(E\) the quotient has integral degree \(K_E+D_E+Q|_E\), where \[
  D_E={\rm Diff}_E(0)+C|_E-\epsilon_E,\qquad
                         0\le\epsilon_E\le {\rm Diff}_E(0).
\] Thus \(0\le D_E<1\) coefficientwise by plt adjunction, and integrality gives \(D_E=\lceil Q|_E\rceil-Q|_E\). The difference \[
       B_E=\Theta_E-D_E=(\Sigma-E-C)|_E+\epsilon_E
\] has the required lower bound, including along the bare different. In the situation of \hyperref[formula:V22]{(V22)} use \(C=C^+\) and \(Q=H_i-P_i+\eta Q_i(x_i)\). The hypothesis on \(B_{\rm off}\) is then exactly a support inclusion in \(\Sigma_i-E_i-C^+\). The constants used in this inclusion and in \hyperref[formula:TT11]{(TT11)} do not enter any uniform bound. For applications it suffices to take \(B_{\rm off}=\Sigma_i-E_i-C^+\) and to check the two equalities of \hyperref[formula:TT10]{(TT10)} off its support and \(E_i\).
\end{proof}

\subsection{TT10. Locating a horizontal zero or obtaining the terminal comparison}\label{BG-chap-dfield-tower-comparison-tt10.-locating-a-horizontal-zero-or-obtaining-the-terminal-comparison}

\begin{proposition}[A horizontal zero or an exact absolute comparison]\label{res:i8-stopping}
Assume the comparison data of \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1}, allowing the extra tests \hyperref[formula:TT10]{(TT10)}. If the marking has a zero, one can select a horizontal zero on a bounded smooth signed generic resolution after at most one application of \hyperref[res:i8-change-base]{Proposition~\ref*{res:i8-change-base}}. Otherwise the marking is klt and \(Q\) admits an exact absolute comparison on a bounded effective model up to the allowed field identification and common rational principal changes, even when \(Q\) is not big.
\end{proposition}
\begin{proof}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If there is a zero trivial on \(L_1\), an order can be chosen on a bounded smooth signed generic resolution. Indeed by localization and the top-form calculation of \hyperref[BG-chap-horizontal-base-ha4.-generic-restriction-and-a-finite-change-of-constants]{HA4} it is a zero for the generic mark. In the signed SNC test at least one displayed prime has coefficient one. Choose such a prime over the \textbf{actual} field, using the nonsplit construction of \hyperref[BG-chap-horizontal-base-ha3.-the-bounded-comparison-on-the-actual-generic-field]{HA3}. As an absolute order it is divisorial by the residue dimension formula. If necessary first display it on a zero-order-only dlt modification of \(Y\), pulling back the tested degree. Keep \(B\) on strict transforms and give new primes coefficient one, or use the marking minus the rounding correction in the rounded case. Each new prime has marking one and correction strictly below one by definition. The inequalities of \hyperref[formula:TT2]{(TT2)} and tests \hyperref[formula:TT10]{(TT10)} persist. This argument selects an order. It does not assert bounded display of an arbitrary preassigned monomial order.
\item
  If there is no such zero, the generic marking is geometrically klt. For clarity, the signed display is smooth with geometric SNC over \(L_1\) by \hyperref[BG-chap-horizontal-base-ha3.-the-bounded-comparison-on-the-actual-generic-field]{HA3}. All its coefficients are strictly below one since a coefficient one would give a horizontal zero. The geometric log smooth test proves the assertion. If \(\tau\) has a zero, \textbf{one} operation \hyperref[BG-chap-dfield-tower-comparison-tt3.-the-branch-calculation-on-changing-the-base]{TT3--8} gives a horizontal zero in the new state. Take the minimizing order \(F\) of \hyperref[BG-chap-dfield-base-tower-bt2.-selecting-one-order]{BT2}. It is horizontal over \(T\). Each branch of \(F\) on \(L_1\) has a zero prolongation \(w\) by \hyperref[formula:TT1]{(TT1)} and attainment. This order is trivial on \(k(T)\), and therefore also on \(K_0\), since this last extension is algebraic. The data of the new state include the bounded effective generic model from \hyperref[BG-chap-dfield-tower-comparison-tt8.-signed-supports-and-simultaneous-comparison]{TT8}. Apply item 1 there. This construction can be repeated after adjunction. Each use of \hyperref[BG-chap-dfield-tower-comparison-tt3.-the-branch-calculation-on-changing-the-base]{TT3--8} strictly lowers the base dimension and does not change \(Y,Q\).
\item
  If the generic marking is klt and \(\tau\) has no zero, there is no zero in the entire field. Every nontrivial restriction of a divisorial order to \(L_1\) is a positive multiple of a divisorial order, and \hyperref[formula:TT1]{(TT1)} gives strict positivity there. Conversely any zero of \(\tau\) would have a zero prolongation. In this terminal case there is a bounded absolute effective presentation with semiample degree \textbf{equal to} \(Q\) on graphs, up to the allowed common field identification and rational principal changes. In particular the resulting degree is a nonnegative combination of a bounded generated list, even if \(Q\) is not big.
\end{enumerate}

Indeed for positive-dimensional \(V\), \hyperref[formula:BT1]{(BT1)} bounds the denominators of \(A\) at every prime. \hyperref[BG-chap-dfield-base-tower-bt2.-selecting-one-order]{BT2} with lower C and the \hyperref[BG-chap-crossing-n4.-bounding-the-fractional-map]{N4} Cartier test bounds \(V,A\) with a very ample multiple. Apply \hyperref[BG-chap-horizontal-base-ha6.-bounding-the-base-of-constants]{HA6} to \(Y^\circ\to V_1\), \(C\) and the positive multiple of \(A\) in \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1}. Each branch threshold is positive by \hyperref[formula:TT1]{(TT1)}, giving the bounded Fano type normalization with its polarization. Over a point \(L_1=k\) and \hyperref[BG-chap-horizontal-base-ha5.-from-a-horizontal-comparison-on-a-klt-residue-to-an-absolute-one]{HA5} uses the zero kernel in \hyperref[formula:AG1]{(AG1)}, the effective variant of \hyperref[BG-chap-translation-ag5.-reduction-to-a-bounded-cube]{AG5} for the twist and then \hyperref[BG-chap-saturation-ra4.-the-klt-case-including-degrees-of-smaller-numerical-dimension]{RA4}. For positive base and generic dimensions descend \(\gamma\) rationally to \(C\) by the twist calculation of \hyperref[BG-chap-dfield-tower-comparison-tt4.-height-over-a-finite-normalization]{TT4}. The comparison with semiample \(Q\) on a proper graph gives effectivity of \(P+\gamma\) up to rational equivalence. Thus the effective-total-class form of \hyperref[BG-chap-translation-ag5.-reduction-to-a-bounded-cube]{AG5} in \hyperref[BG-chap-horizontal-base-ha5.-from-a-horizontal-comparison-on-a-klt-residue-to-an-absolute-one]{HA5} and \hyperref[BG-chap-support-u4.-moving-all-vertical-coefficients-into-bounded-supports]{U4} give exact coefficients at all primes of \(Y\) on the bounded signed resolution, hence the graph equality of \hyperref[BG-chap-horizontal-base-ha5.-from-a-horizontal-comparison-on-a-klt-residue-to-an-absolute-one]{HA5}. For positive base dimension and generic dimension zero use the identity field case of \hyperref[BG-chap-horizontal-base-ha5.-from-a-horizontal-comparison-on-a-klt-residue-to-an-absolute-one]{HA5} with the bounded normalization and effective trace from \(Y^\circ\).
\end{proof}

\topic{23}{Verification of the entry hypotheses}
\subsection{HC18. The full weighted hypotheses at the entry to the induction}\label{BG-chap-horizontal-hc18.-the-full-weighted-hypotheses-at-the-entry-to-the-induction}

\begin{proposition}[Branch and rounding tests at entry]\label{res:i8-weighted-entry}
Use the inputs of \hyperref[BG-chap-horizontal-hc16.-the-perturbed-comparison-and-the-original-base]{HC16} (with \hyperref[res:i8-entry-dimension]{Proposition~\ref*{res:i8-entry-dimension}} over a point), \hyperref[BG-chap-poles-p1.-an-order-of-smallest-bare-discrepancy]{P1--3} and \hyperref[BG-chap-poles-p5.-which-original-primes-can-escape-the-bare-test]{P5}, \hyperref[BG-chap-dfield-base-tower-bt1.-hypotheses]{BT1}, \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1--2, TT9} and the bounded generic comparison for \hyperref[formula:B8]{(B8)}, \hyperref[formula:J9]{(J9)} and \hyperref[formula:J16]{(J16)} as there. For each remaining ordinary test \hyperref[formula:V22]{(V22)} these give the strengthened data of \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1}, including \hyperref[formula:TT10]{(TT10)} with \[
         Y=E_i,\quad \Sigma=\Theta_i,\quad Q=L_i,\quad
                  B=\Theta_i-D_i,\quad \gamma=0 .
\] One may take a small rational factorialization of the dlt adjunction in this formula. The data of \hyperref[formula:WA1]{(WA1)} on the test, including the klt bound on the rounding correction, are exactly \hyperref[formula:V22]{(V22)}.
\end{proposition}
\begin{proof}
A small factorialization preserves this bound by pulling back the klt adjoint, and the tests and rounding on all actual primes remain the same. Smallness gives an isomorphism over the smooth locus, hence at the generic points of all zero centres, preserving dlt. Compare ceilings on a common resolution by \hyperref[formula:V1]{(V1)}, using Vanishing \hyperref[BG-chap-vanishing-changing-a-big-test-on-a-klt-calabiyau-boundary]{§I.3.8} downstairs with the klt bound of \hyperref[formula:V22]{(V22)}.

Here is the strict inequality needed for equality with the rounding correction at a fractional prime. Use the notation of Vanishing \hyperref[BG-chap-vanishing-the-actual-maps-and-the-remaining-test]{§I.6.7.4}. On \(U_i\) \[\Sigma_i-E_i-C^+\ge a_i(\Sigma_i-E_i)\tag{HC18}\label{formula:HC18}\] for an individual \(a_i>0\). Indeed a strictly marked prime other than \(E_i\) is one of the following.

\begin{itemize}
\tightlist
\item
  At a strict component of \(B_C\) or an exceptional floor of positive order on \(B_C\), the large multiple of \(B_C\) gives \(Q_i(x_i)>0\) in that coefficient.
\item
  At an exceptional floor of zero order on \(B_C\) with fractional \(H_i\), the fractional part is positive and dominates any negative contribution of \(\eta Q_i(x_i)\) for sufficiently small \(\eta\).
\item
  The other floors are active. Earlier ones contribute one in \(F_{\le i}\), exceeding the loss from the negative perturbation for small \(\eta\). Later ones have positive coefficient in \(Q_i(x_i)\) by the strict ordering, including \(S\) when it is later.
\end{itemize}

These checks prove positivity at the finite set of primes and give \hyperref[formula:HC18]{(HC18)}. The selected prime has \(C^+\)-coefficient zero. Adjunction and \hyperref[formula:V22]{(V22)} yield \[\Theta_i-D_i
          =(\Sigma_i-E_i-C^+)|_{E_i}+\epsilon_i
                 \ \ge\ a_i(\Sigma_i-E_i)|_{E_i}.\tag{HC19}\label{formula:HC19}\]

In particular a prime \(w\) with \(B(w)=0\) misses the support of \(\Sigma_i-E_i\) at its generic point, even if the bare different there is positive. The two estimates of \hyperref[BG-chap-horizontal-hc16.-the-perturbed-comparison-and-the-original-base]{HC16} by multiples of \(\Sigma_i-E_i\) now give \[
                   w(A)=0,\qquad P(w)=L_i(w)
                                      \quad(w\text{ trivial on }K_E)
\] in the same generic frames, with the first equality also at vertical primes. Equivalently these are \hyperref[formula:TT11]{(TT11)} and its consequence in \hyperref[BG-chap-dfield-tower-comparison-tt9.-equalities-at-tight-fractional-primes]{TT9}. This verifies \hyperref[formula:TT10]{(TT10)} with the entire required equality set.

The base \(V,A,\tau\) is supplied by \hyperref[BG-chap-poles-p1.-an-order-of-smallest-bare-discrepancy]{P1--3} and \hyperref[BG-chap-dfield-base-tower-bt1.-hypotheses]{BT1} with \(\tau(v)=1-\mathbf D(v)\). For the ambient field \(k(U)\) the minimum in \hyperref[formula:TT1]{(TT1)} is \hyperref[formula:B8]{(B8)}, attained on a resolution at the DVR. The extension over \(K=k(V)\) is regular and the arithmetic generic presentation of \(U_K\) is bounded by \hyperref[BG-chap-poles-p3.-actual-field-consequences]{P3}. The specified order \(E_i\) is horizontal and displayed in the bounded comparisons by \hyperref[BG-chap-horizontal-hc12.-a-bounded-open-in-the-actual-generic-field]{HC12--16}. The specified-branch form of \hyperref[formula:J9]{(J9)} in \hyperref[formula:J16]{(J16)} therefore gives, separately at every normalized order \(v_E\) of \(K_E\) extending \(e v\) from \(K\), \[
               \min_{w|_{K_E}=l v_E}\frac{A_{E_i,\Theta_i}(w)}l
                                      =e\tau(v),\quad l>0 .
\] Indeed \(w\) restricts to \(le v\) on \(K\), giving the lower bound by \hyperref[formula:J9]{(J9)}. For attainment use the factor of the bounded tame splitting for the prescribed embedding of \(K_E\) and an extension of \(v_E\) there as in \hyperref[formula:J16]{(J16)}. The residue uses the same absolute tensor after restoring the base frame. Finally the auxiliary model \(T_0\to V_E\) of \hyperref[BG-chap-horizontal-hc16.-the-perturbed-comparison-and-the-original-base]{HC16} is of klt type by the dlt adjunction used there. These are all the additional absolute hypotheses of \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1}. If the base is a point the branch calculation is vacuous, and the comparison is already the absolute one of \hyperref[formula:WA2]{(WA2)}.
\end{proof}

\topic{24--29}{Small ample models on varying opens}
\subsection{SP1. Statement}\label{BG-chap-small-spread-sp1.-statement}\label{BG-chap-small-spread}

Use bounded arithmetic diagrams in the sense of \hyperref[BG-chap-lc-geography-lc1.-statement-and-scope]{LC1--5}, with their characteristic-zero inputs including (GM0). Work at selected algebraically closed field points of the parameter schemes in sufficiently large positive characteristic. Take a bounded projective morphism \(f:V\to B\) between normal projective integral varieties. On \(V\) mark an effective lc boundary \(\Sigma\) with \(n(K_V+\Sigma)\sim0\) for fixed positive \(n\). Take a marked floor component \(S\), or more generally a marked rational subdivisor \(0\le S\le\Sigma\) with coefficients in a fixed finite set. As at the end of \hyperref[BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor]{Z4}, in positive dimension a general complete intersection curve \(C\) in the smooth locus gives the bounded degree \(n\Sigma\cdot C=-nK_V\cdot C\). Thus the integral cycles \(n\Sigma\) and the finite choices of \(S\) on their components are bounded. Retain the principal identity by the two reflexive section tests of \hyperref[BG-chap-complements-a-finite-collection-of-compact-families]{§I.5.8.1}.

\begin{proposition}[Uniform small ample models on varying opens]\label{res:i8-small-open}
Assume the bounded arithmetic and characteristic-zero hypotheses of SP1 for \(f:V\to B\), the principal lc marking \(\Sigma\) and its chosen subdivisor \(S\). Suppose on some nonempty open \(O\subseteq B\) \[\begin{gathered}
        f_*\mathcal O_V=\mathcal O_B,\qquad
        S\text{ is rational Cartier and relatively ample},\\
                 (V,\Sigma-S)\text{ is klt}.
 \end{gathered}\tag{SP1}\label{formula:SP1}\] For the last two tests we mean the inverse image of \(O\). The open need not be bounded or specified as part of the diagram. The morphism can be birational. No Cartier period of \(S\) on this open is supplied.

Let \(D\) be any rational Weil divisor on \(B\) with bounded marked support and coefficients in a fixed finite set, allowing either sign. It suffices that the divisor on \(O\) extend in this way. In particular if a bounded divisor \(\Gamma_B\) is given and \(\{A\}\) on \(O\) has support in \(\Gamma_B\) and bounded denominator, use \(D=\Gamma_B-\{A\}\), taking closures of the components on \(O\) with their coefficients, and zero on omitted components. The support list is bounded since one may mark all subsets of the bounded prime list. A bound just on the absolute values of rational coefficients without a bound on their denominators would be insufficient.

Under these hypotheses there exist a bounded open \(B^0\) of the diagram containing \(O\), a bounded small projective birational morphism \[
                b:B^+\longrightarrow B^0,\qquad D^+=D^{\rm str}
\] with normal source, and a uniform positive integer \(l\) such that \(lD^+\) is Cartier and relatively very ample, generated over \(B^0\). In the given divisorial frames \[\begin{aligned}
          b_*\mathcal O_{B^+}(\lfloor mD^+\rfloor)
                &=\mathcal O_{B^0}(\lfloor mD\rfloor),\\
       \operatorname{Sym}^a\mathcal O_{B^0}(lD)
                &\longrightarrow \mathcal O_{B^0}(alD)
                               \quad\text{is onto}\quad(a\ge1).
 \end{aligned}\tag{SP2}\label{formula:SP2}\] The full nonnegative rounded algebra is locally generated in bounded degrees. In particular \(B^+\) is the relative Proj in the divisible grades, and restricts to the unique small ample model on \(O\). If \(D\) is rational Cartier on any smaller open, \(b\) is an isomorphism over it and \(lD\) is Cartier there. One may use a bounded projective compactification over \(B\) and bounded rational maps and supports for this assertion. No smallness assertion on the complement of \(B^0\) is made.

All bounds and the prime cutoff use only the bounded input diagrams and the indicated fixed indices and coefficient sets. In particular the variation of \(O\) does not affect the bounds. When \(n\) and the diagrams are determined by the dimension, the final cutoff has this same dependence.
\end{proposition}
\begin{proof}
Use \hyperref[res:i8-cartier-locus]{Lemma~\ref*{res:i8-cartier-locus}} to test the Cartier condition. \hyperref[BG-chap-small-spread-sp3.-the-bounded-open-and-its-characteristic-zero-test]{SP3} (\hyperref[res:i8-spread-open]{Lemma~\ref*{res:i8-spread-open}} and \hyperref[res:i8-witness]{Lemma~\ref*{res:i8-witness}}) constructs \(B^0\) and verifies the klt hypothesis on the characteristic-zero diagram. \hyperref[BG-chap-small-spread-sp4.-small-ample-models]{SP4} (\hyperref[res:i8-spread-model]{Lemma~\ref*{res:i8-spread-model}}) constructs and spreads the small model, and \hyperref[BG-chap-small-spread-sp5.-uniform-generation]{SP5} (\hyperref[res:i8-generation]{Lemma~\ref*{res:i8-generation}}) gives a common \(l\) and bounded generation in all residue classes.
\end{proof}

\subsection{SP2. Detecting a Cartier multiple on the total space}\label{BG-chap-small-spread-sp2.-detecting-a-cartier-multiple-on-the-total-space}

\begin{lemma}[Detecting rational Cartierness in bounded families]\label{res:i8-cartier-locus}
Under the hypotheses of SP1, on the retained open where the marking is effective, the rational Cartier locus of \(S\) is a bounded open and one fixed multiple of \(S\) is Cartier there. For the birational calculation on a resolution of dimension at most \(m+1\), (GM0) through \(m\) suffices.
\end{lemma}
\begin{proof}
As in \hyperref[BG-chap-lc-geography-lc5.-spreading-the-absolute-calculations]{LC5} pass from the horizontal closure of selected parameters to the geometric generic diagram, use finite extensions and shrink, then repeat on the closed complements. Here we need a single fixed rational parameter over a birational base.

Take a bounded smooth marked resolution \(h:R\to V\) with signed trace \(\Psi=\Psi^+-N\). Record the full exceptional support, the strict transforms and the principal identity. These data spread as in \hyperref[BG-chap-lc-geography-lc5.-spreading-the-absolute-calculations]{LC5}. On the characteristic-zero geometric generic diagram lc follows by the same resolution test, since a violation would persist on the selected dense subset. Let \(S_R\) be the strict transform. The rational lc adjoint \[K_R+\Psi^+-S_R\ \sim_{\mathbb Q}\ N-S_R\tag{SP3}\label{formula:SP3}\] is big over \(V\) by birationality. In the effective case \(N\) is exceptional over \(V\). In the signed case \hyperref[BG-chap-small-spread-sp6.-generic-fields-and-a-signed-compactification]{SP6} only needs this over the retained open.

\textbf{Dimension in the birational case.} Suppose \(\dim R\le m+1\). The effective SNC boundary \(\Psi^+-S_R\) is big over \(V\) because the generic fibre is a point. Every lc centre \(Z\) is proper in \(R\), so \(\dim Z-\dim h(Z)\le m\). Apply \href{https://arxiv.org/pdf/1906.00769v4\#page=2}{HH, Theorem 1.2} with parameter \(m\). Its absolute klt hypothesis in that dimension follows from (GM0) and, for the non-pseudo-effective branch, BCHM as in \hyperref[BG-chap-lc-geography-lc2.-the-central-program]{LC2}. A Mori fibre space over the birational base is impossible by dimension.

Use the good model \(M\) directly, with the conventions of HH, pp.~6--7. Write \(D_R,D_M\) for the adjoints and \(p,q_M\) for the projections of a smooth graph. As in \hyperref[BG-chap-lc-geography-lc2.-the-central-program]{LC2}, \(E=p^*D_R-q_M^*D_M\) is anti-nef over \(R\) with nonnegative pushforward by the discrepancy inequalities at contracted primes. Hence \(E\ge0\) by negativity. At any extracted prime its coefficient is minus the old log discrepancy, hence zero. Thus \(E\) is exceptional over \(M\). For the rational \(D_M\), solve the linear equations for its semiample presentation rationally in the same Cartier and principal lists, retaining relative ampleness on the image.

Take the relative semiample contraction. This gives a normal projective birational model \(u:V'\to V\), a relatively ample rational Cartier \(L'\) there and on a common smooth graph with projections \(p,q\) to \(R,V'\) \[p^*(N-S_R)=q^* L'+E,\qquad E\ge0
                        \text{ exceptional over }V' .\tag{SP4}\label{formula:SP4}\] Indeed the semiample image dominates \(V\) and has the same field, so the contraction is birational and \(E\) remains exceptional. Absorb the rational principal changes into \(L'\). Globally \(u_*L'=h_*N-S\), giving \(-S\) on the retained open where the marking is effective.

Spread these finite data exactly as in \hyperref[BG-chap-lc-geography-lc5.-spreading-the-absolute-calculations]{LC5}. Include normality, the birational opens, relative ampleness and the Cartier identity for one divisible multiple, and the image dimensions of the exceptional terms. If the Cartier identity is written using a principal function include that function and its orders. In particular the graph comparison \hyperref[formula:SP4]{(SP4)} holds in the actual frames on the surviving fibres, where no factoriality property of the specialized minimal model is required.

Where \(h_*N=0\), for all \(m\) divisible by this one fixed multiple the identity of sheaves of rational functions \[u_*\mathcal O_{V'}(mL')
              =h_*\mathcal O_R(m(N-S_R))
              =\mathcal O_V(-mS)\tag{SP5}\label{formula:SP5}\] holds on each such fibre. The first equality uses the effective exceptional error and normality. For the second the strict primes impose precisely the conditions on the right. Each section on the right is a \textbf{regular function} since \(S\ge0\), hence has nonnegative orders on the exceptional primes as well. This is the point of the negative sign in \hyperref[formula:SP3]{(SP3)}. These identifications respect multiplication for all the indicated grades.

Let \(V^0\) be the retained open in \(V\) minus the image of the positive-dimensional fibres of \(u\). This is an open in the family by properness and the fibre dimension test. On each fibre it is exactly the locus therein of rational Cartierness of \(S\). In fact \(u\) is an isomorphism there by finite birationality to a normal target. Thus the fixed Cartier multiple of \(L'\) makes the corresponding multiple of \(S\) Cartier. Conversely on any open where an individual multiple makes \(S\) Cartier, the relative Proj of the sufficiently divisible grades in \hyperref[formula:SP5]{(SP5)} is the identity. By relative ampleness this is \(u\) on that open. We used relative generation at the ample model in divisible grades, with no assertion that \(u\) is small over the complement.
\end{proof}

\subsection{SP3. The bounded open and its characteristic-zero test}\label{BG-chap-small-spread-sp3.-the-bounded-open-and-its-characteristic-zero-test}

\begin{lemma}[A bounded open containing every admissible open]\label{res:i8-spread-open}
Under the hypotheses of SP1, after the stratification used in \hyperref[res:i8-cartier-locus]{Lemma~\ref*{res:i8-cartier-locus}}, a single bounded open \(B^0\) on each selected diagram contains every \(O\) satisfying \hyperref[formula:SP1]{(SP1)}. On both the selected and the horizontal geometric generic diagrams, \(f_*\mathcal O_V=\mathcal O_B\) on \(B^0\). On \(f^{-1}B^0\), \(S\) is rational Cartier and relatively ample and \((V,\Sigma-S)\) is klt.
\end{lemma}
\begin{proof}
The structural map \(\mathcal O_B\to f_*\mathcal O_V\) is an isomorphism on every selected fibre. Indeed it is so on a dense open by \hyperref[formula:SP1]{(SP1)}, and the finite Stein factor is birational to the normal \(B\). This test also holds on the geometric generic diagram. For example after shrinking the parameter scheme make the total varieties and all finitely many higher direct image sheaves of \(\mathcal O_V\) flat over the parameters by generic flatness. Formation of these images then commutes with parameter base change. One may use over each affine of \(B\) the bounded Čech complex of a finite affine cover of its inverse image, with affine intersections. Its terms and cohomology are flat over the parameter ring, so tensoring computes the corresponding cohomology on the new fibre by the successive kernel sequences. Apply the same flatness and support test to the kernel and cokernel of the structural map. Any failure generically would therefore persist on a dense open. Retain this contraction test in the diagrams.

Over \(V^0\) use the fixed multiple of \(-L'\) for \(S\). It is a family line with its marked divisor, since the finite birational morphism is an isomorphism on the indicated total open too. One can take integral normal total spaces by shrinking to a regular parameter open, using flatness and geometric normality of the fibres. The divisor identity can also be recorded directly from the characteristic-zero open and spread. Use the bounded resolution of \hyperref[BG-chap-small-spread-sp2.-detecting-a-cartier-multiple-on-the-total-space]{SP2} there to test klt of \((V,\Sigma-S)\). Its signed trace is \[
                          \Psi-h^*S .
\] Take the complement of the proper images of the components with coefficient at least one. On this complement the test is precisely klt, since the entire support is SNC on the resolution. All pullback coefficients and tests on the open can be kept after shrinking. Indeed they are identities of Cartier divisors in fixed multiples on the indicated resolution open, with support in the recorded components, and the residual open and closed sets are of finite presentation. The SNC and dimension tests of \hyperref[BG-chap-lc-geography-lc5.-spreading-the-absolute-calculations]{LC5} apply on these opens as well, by eliminating constructible failures over the parameter scheme.

Remove from \(B\) the image under the proper \(f\) of the complement of this open in \(V\). On the resulting open take the locus where the fixed Cartier multiple of \(S\) is ample on the fibres of \(f\). This is open and gives relative ampleness, by Stacks Project, Lemma~37.50.3 (\href{https://stacks.math.columbia.edu/tag/0D2S}{Tag~0D2S}). Ampleness on fibres is unchanged by field extension. This constructs \(B^0\), which contains every \(O\) in \hyperref[formula:SP1]{(SP1)} on the selected diagrams. It is nonempty on the horizontal geometric generic diagram by constructibility and density. This procedure uses only fixed open conditions on bounded data. There is no need to specialize a klt boundary on \(B\) chosen separately at each selected point.
\end{proof}

\begin{lemma}[A klt witness on the generic base]\label{res:i8-witness}
On the characteristic-zero geometric generic diagram of \hyperref[res:i8-spread-open]{Lemma~\ref*{res:i8-spread-open}}, viewed over \(\mathbb C\), the open base \(B^0\) admits an effective klt boundary. This includes the case where \(V\to B\) is birational.
\end{lemma}
\begin{proof}
On the geometric characteristic-zero generic member pass to \(\mathbb C\) as in \hyperref[BG-chap-lc-geography-lc5.-spreading-the-absolute-calculations]{LC5}. Put \(V^*=f^{-1}B^0\). On this quasi-projective variety choose an effective rational \(G\sim_{\mathbb Q,B^0} S\) such that \[(V^*,\Sigma-S+G)\quad\text{is klt},
             \qquad K_{V^*}+\Sigma-S+G\sim_{\mathbb Q,B^0}0 .\tag{SP6}\label{formula:SP6}\] In fact a sufficiently divisible positive multiple of \(S\) is generated relatively. After a twist from the base it is generated by a finite-dimensional system. This follows also on the open by extending the coherent direct image to \(B\) and using a sufficiently positive base twist. Take a general member and divide by the multiple, which can exceed one. Bertini on the fixed resolution including every stratum gives the klt assertion.

Use B. Bakker, S. Filipazzi, M. Mauri and J. Tsimerman, \href{https://arxiv.org/pdf/2508.19215v2\#page=52}{\emph{Baily--Borel compactifications of period images and the b-semiampleness conjecture}, arXiv:2508.19215v2, 18 December 2025, Theorem 7.6, p.~52}, with the \href{https://arxiv.org/pdf/2508.19215v2\#page=9}{fibration convention on p.~9}. Here \(V^*\to B^0\) is projective between normal varieties with direct image of the structure sheaf equal to the structure sheaf, and the klt rational pair satisfies the required relative triviality. See also \href{https://arxiv.org/pdf/2611.12744v1\#page=43}{Hu--Liu--Shen, Corollary~5.11}, with the rank-one verification of \hyperref[BG-chap-complements-a-finite-collection-of-compact-families]{§I.5.8.1}. The result gives an effective klt witness on \(B^0\). In relative dimension zero the contraction is birational and this conclusion also follows directly. Push \hyperref[formula:SP6]{(SP6)} in its pulled-back and rational principal frame to \(B^0\). The pushed boundary is effective, its adjoint is rational Cartier by the same frame, and pulling it back recovers \hyperref[formula:SP6]{(SP6)}, hence the pair is klt. In particular this argument does not require a positive-dimensional general fibre or an index bound for the characteristic-zero witness.
\end{proof}

\subsection{SP4. Small ample models}\label{BG-chap-small-spread-sp4.-small-ample-models}

\begin{lemma}[Spreading the small ample model]\label{res:i8-spread-model}
For \(D\) as in SP1, the base of \hyperref[res:i8-witness]{Lemma~\ref*{res:i8-witness}} admits a small projective birational model \(b:B^+\to B^0\) with \(D^+\) rational Cartier and relatively ample. This model spreads with a fixed Cartier multiple \(rD^+\), a relative embedding up to a base twist and the first equality of \hyperref[formula:SP2]{(SP2)}. The model on each surviving fibre is uniquely determined over \(B^0\) by the divisible systems.
\end{lemma}
\begin{proof}
On this characteristic-zero \(B^0\) take a small projective rational factorialization for the klt witness \(\Lambda\), and let \(g:T\to B^0\) be the map. Its strict transform \(\Lambda_T\) is crepant. The existence input is C. Birkar, P. Cascini, C. D. Hacon and J. McKernan, \href{https://arxiv.org/pdf/math/0610203v2\#page=10}{\emph{Existence of minimal models for varieties of log general type}, arXiv:math/0610203v2, 14 August 2008, Corollary 1.4.3}, with empty extraction set. Its proof on p.~77 takes a log terminal model projective over the base. One may take a rational klt witness. If necessary solve the rational affine equations for the Cartier and principal presentation of the adjoint on its fixed finite support, keeping effectivity and the finitely many strict inequalities of a log resolution.

Choose an effective rational representative \(D_1\) of \(D\) up to rational linear equivalence and a base twist. Indeed take a sufficiently positive twist of the sheaf of an integral multiple on \(B\) and a nonzero section. Its strict transform on \(T\) is rational Cartier. For small rational \(a>0\) the pair with boundary \(\Lambda_T+a(D_1)_T\) is klt. Its adjoint is big over the birational base \(B^0\) and relatively rationally equivalent to \(aD_T\). Use \href{https://arxiv.org/pdf/math/0610203v2\#page=5}{BCHM, Theorem 1.2(2), p.~5} for the log canonical model. This is a projective birational morphism \(b:B^+\to B^0\) without exceptional divisors. By BCHM, Definition 3.6.6, p.~35, the model map is a birational contraction. Hence all its primes come from \(T\), and every prime of \(T\) maps onto a prime downstairs by smallness. The relatively ample adjoint on \(B^+\) differs from \(aD^+\) only by a base pullback and a rational principal divisor, as checked at the primes. This proves relative ampleness and rational Cartierness of \(D^+\). The conclusion includes \(D=0\), in which case the map is the identity.

Take a fixed sufficiently divisible \(r>0\) clearing all coefficients of \(D\) on \(B\), with \(rD^+\) Cartier relatively very ample. Embed \(B^+\) in \(\mathbb P^M_{B^0}\) by this line with a base twist, increasing \(r\) if necessary. Over the open use the direct image and base twist argument of \hyperref[BG-chap-small-spread-sp3.-the-bounded-open-and-its-characteristic-zero-test]{SP3}. Take the normalization of its projective closure over \(B\). It restricts to \(B^+\), and the hyperplane identity there is a finite Cartier identity. Include the marked strict transforms and a common birational open with complement of codimension at least two \textbf{over \(B^0\) on both sides}. Such an open exists by smallness and normality.

Spread all these data as in \hyperref[BG-chap-small-spread-sp2.-detecting-a-cartier-multiple-on-the-total-space]{SP2}, retaining the codimension tests inside the two opens and the relative embedding and divisor identity. These suffice on the selected fibres. In particular no specialization assertion about the rational factoriality of \(T\) or the minimal model of an arbitrary divisor on \(T\) enters. One may also retain a bounded klt witness on \(B^0\), by spreading the one from \hyperref[BG-chap-small-spread-sp3.-the-bounded-open-and-its-characteristic-zero-test]{SP3} with its marked resolution and Cartier comparison. The spread small morphism has the first assertion of \hyperref[formula:SP2]{(SP2)} simply by the prime tests, now also for the rounded divisors. Its uniqueness and the last isomorphism test in \hyperref[BG-chap-small-spread-sp1.-statement]{SP1} follow by relative Proj, as in \hyperref[BG-chap-small-spread-sp2.-detecting-a-cartier-multiple-on-the-total-space]{SP2}. A projective model over the open with an ample rational Cartier strict transform and small structural map gives exactly these same divisible systems. This proves uniqueness without comparing choices of the small factorialization.
\end{proof}

\subsection{SP5. Uniform generation}\label{BG-chap-small-spread-sp5.-uniform-generation}

\begin{lemma}[Uniform generation in all residue classes]\label{res:i8-generation}
On the diagrams of \hyperref[res:i8-spread-model]{Lemma~\ref*{res:i8-spread-model}}, a common positive multiple \(l\) of \(r\) gives the multiplication surjections of sheaves in \hyperref[formula:SP2]{(SP2)} for every \(a\ge1\). The full nonnegative rounded algebra is locally generated in uniformly bounded degrees.
\end{lemma}
\begin{proof}
Work locally on a finite affine cover of \(B^0\) trivializing the twist of the projective embedding in \hyperref[BG-chap-small-spread-sp4.-small-ample-models]{SP4}. On the projective space of that embedding take the ideal of \(B^+\) and the direct images under the closed immersion of \[
             \mathcal O_{B^+}(\lfloor j D^+\rfloor),\qquad 0\le j<r .
\] This uses only finitely many coherent sheaves on each diagram. They can be retained with the asserted meanings on all selected fibres. Indeed a divisorial sheaf can be extended from the characteristic-zero generic diagram, along with its prescribed line identity on the open smooth in codimension one. Its restriction to each surviving normal fibre is reflexive after shrinking. For this assertion one may embed locally in smooth ambient spaces over the parameters. If the codimension is \(c\), spread a finite free resolution over the ambient and its dual cohomology sheaves. Keep ambient codimension at least \(j+2\) for the support of \(\mathcal E xt^j\) into the ambient structure sheaf, for each \(j>c\). This is the depth-at-least-\(\min(2,\dim)\) test by the regular local projective dimension formula, since the largest nonvanishing local Ext index is the projective dimension. The finite resolution and dual cohomology specialize after shrinking by generic flatness on the finitely many terms, images and cohomology sheaves. Rank one on the smooth open and the depth test give torsion freeness and reflexivity.

For each of the finitely many sheaves \(\mathcal G\) on the projective space take a partial resolution \[
       E_M\longrightarrow\cdots\longrightarrow E_0
                    \longrightarrow\mathcal G\longrightarrow0
\] by finite sums of hyperplane twists over the affine base, exact from \(E_{M-1}\) onwards. Use generation in a sufficiently high twist successively for the kernels. The finite data spread and remain exact after shrinking as above. Thus for all twists \(q\) at least a common \(q_0>0\), the first cohomology of \(\mathcal G(q)\) vanishes and the sections of \(E_0(q)\) map onto those of \(\mathcal G(q)\). Indeed the positive cohomology of the twisted \(E_j\) vanishes and dimension shifting for \(\mathcal G\) and for the kernel of \(E_0\to\mathcal G\) takes their first cohomology beyond the relative cohomological dimension \(M\). For \(M=0\) the projection is affine.

Applying this to the ideal shows surjectivity of restriction from the projective space for \(q\ge q_0\). Take \(l=r q_0\). Polynomial multiplication in the ambient projective space proves the second assertion in \hyperref[formula:SP2]{(SP2)}. Taking a further positive multiple preserves this assertion. For the remaining residue classes \(j\bmod r\), the displayed \(E_0\)-surjections give generation of all sufficiently high grades by the lower grades and the \(l\)-th degree. Indeed multiplication of ambient polynomials of degree \(q_0\) with sections of each summand of \(E_0(q-q_0)\) is onto that summand at \(q\) once \(q-q_0\ge q_0\), enlarging \(q_0\) past the finitely many twists. This proves the asserted full rounded bound. Taking a common multiple and the maximum degree bound over all the diagrams finishes \hyperref[BG-chap-small-spread-sp1.-statement]{SP1}.
\end{proof}

Only the marked supports, bounded rational coefficient lists and the existence of the relatively ample subtraction in \hyperref[formula:SP1]{(SP1)} were used to obtain the large open. The argument gives no criterion here for an arbitrary unmarked klt-type open of an lc variety without this subtraction or other bounded witness data.

\subsection{SP6. Generic fields and a signed compactification}\label{BG-chap-small-spread-sp6.-generic-fields-and-a-signed-compactification}

\begin{proposition}[Small ample models over the actual generic field]\label{res:i8-signed-open}
The conclusions of \hyperref[res:i8-small-open]{Proposition~\ref*{res:i8-small-open}} hold over the actual fields of \hyperref[BG-chap-horizontal-base-ha3.-the-bounded-comparison-on-the-actual-generic-field]{HA3--4}. Use bounded projective diagrams over such a field \(K\), geometrically normal and integral, with the marked morphisms and with the signed principal tensor and bounded strict SNC comparison as there. Allow \(\Sigma\) to be signed sub-lc on \(V\) and effective over \(O\). Take \(S\) supported on the positive part, with \(0\le S\le\Sigma^+\), and retain \hyperref[formula:SP1]{(SP1)} on \(O\). Include the given \(D\) as a bounded actual cycle, retaining the fixed finite rational coefficient sets for both \(S\) and \(D\) from \hyperref[BG-chap-small-spread-sp1.-statement]{SP1}. For all these data one can take \(B^0\), its small model, a compactification and the indicated maps over \(K\), with bounded marked presentations there. Use the same inputs and actual-field bounded comparisons.
\end{proposition}
\begin{proof}

First remove the proper images of all negative components from the testing base, leaving an open containing \(O\). On the projective compactification use \hyperref[formula:SP3]{(SP3)} globally with \(N=\Psi^-\). The point of using \(\Psi^+-S_R\) is that it is an effective lc boundary even on the complement. Here \(N\) need only be exceptional over the retained open. The pushforward identity for \(L'\), \hyperref[formula:SP5]{(SP5)} and the Cartier test are used \textbf{only} there. This proves the signed version on the split diagrams by exactly the same argument as \hyperref[BG-chap-small-spread-sp2.-detecting-a-cartier-multiple-on-the-total-space]{SP2--5}.

On the strict SNC resolution over \(K\) of item~3 in the proof of \hyperref[res:i7-generic]{Proposition~\ref*{res:i7-generic}} the lowered trace on \hyperref[formula:SP1]{(SP1)} subtracts the Cartier pullback of \(S\). Its support is in the fixed list regardless of Cartier period. The smooth marked and exceptional primes split with multiplicity one after bounded separable extension, so the same strict inequalities hold geometrically. For an absolute pair localized here, spread the resolution over a smooth base open and divide the tensor by the power of a base top frame to test the same discrepancies. Flat base change preserves the contraction identity and the extended open retains ampleness and the specified Cartier multiple.

As in \hyperref[BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor]{Z4} the finite changes in \hyperref[BG-chap-small-spread-sp2.-detecting-a-cartier-multiple-on-the-total-space]{SP2--5} are étale over shrunken horizontal strata. Take a finite Galois splitting extension of bounded degree using points of these covers. Intersect all conjugate opens and descend to \(B^0\) containing \(O\). Products of equations of the conjugate complements in fixed homogeneous degrees have a finite invariant span, whose descent bounds the defining equations in the given coordinates. If retaining the klt witness of \hyperref[BG-chap-small-spread-sp4.-small-ample-models]{SP4}, average its conjugates on this intersection. The adjoints are rational Cartier and discrepancies average. The invariant boundary descends by the étale prime tests, with bounded support and denominator.

Étale prime tests commute with extension in all grades of \hyperref[formula:SP2]{(SP2)}, including the rounded ones. By faithful flatness the multiplication surjections and bounded generation descend. The Proj of the resulting Veronese becomes the given small model after extension, hence is normal and small. The relatively very ample line in grade \(l\) identifies with \(lD^+\) by the prime tests in its given frame.

Apply the reflexive sheaf test and partial resolution of \hyperref[BG-chap-small-spread-sp5.-uniform-generation]{SP5} to \(\mathcal O_B(lD)\) on the entire projective \(B\), with its actual polarization. A bounded twist is generated, with all sections coming from bounded polynomial spaces. Retain the maps in the divisorial frames. Choose a basis over \(K\), a change of coordinates after splitting by base change for sections. Over \(B^0\) the symmetric algebra on this basis surjects onto the twisted Veronese by \hyperref[formula:SP2]{(SP2)}, giving a relative closed immersion. Its projective closure in the product is the graph closure from the birational open of \(B\). Globally this graph closure is the blowup of the fractional ideal, since its Rees algebra is generated locally by the same functions in degree one. Bound the graph in these coordinates by spreading the generic graph with geometric integrality, identity on the open and dimension of its complement. Spread its finite normalization with geometrically normal source and birational opens by the component test of \hyperref[formula:J16]{(J16)}. It restricts to the descended small model with the indicated line up to the recorded twist. Use items~2--3 in the proof of \hyperref[res:i7-generic]{Proposition~\ref*{res:i7-generic}} for joint graphs and strict SNC resolution. All shrinkings concern bounded parameter schemes, independently of \(O\).
\end{proof}

\topic{30--33}{An absolute comparison on a non-big support}
\subsection{NE1. Hypotheses and conclusion}\label{BG-chap-dfield-endpoint-ne1.-hypotheses-and-conclusion}\label{BG-chap-dfield-endpoint}

Use §§\hyperref[BG-chap-vanishing-alt-ordered-interior-walls]{I.6.14} and \hyperref[BG-chap-vanishing-alt-the-endpoint-over-the-full-support-image]{I.6.16}--\hyperref[BG-chap-vanishing-alt-relative-descent-of-the-prescribed-fraction]{I.6.17}, §§\hyperref[BG-chap-vanishing-inputs-and-claims]{I.3.1}--\hyperref[BG-chap-vanishing-relative-d-and-both-signs]{I.3.5} and \hyperref[BG-chap-vanishing-a-derived-splitting-at-the-canonical-marking]{I.5.10.4}, \hyperref[BG-chap-complements-a-generated-moduli-divisor-from-bounded-arithmetic-generic-pairs]{§I.5.8} and \hyperref[BG-chap-saturation-ra1.-data-for-one-restriction]{Saturation RA1--4} with the inputs indicated there. In particular \hyperref[formula:B8]{(B8)} is used with its actual-field, all-orders conclusion. From \hyperref[BG-chap-saturation-ra4.-the-klt-case-including-degrees-of-smaller-numerical-dimension]{RA4} we need only the finite product construction of \hyperref[BG-chap-vertical-z4.-bounded-recovery-from-a-displayed-divisor]{Z4}. Neither \hyperref[formula:RA9]{(RA9)} nor absolute D in the ambient dimension is used.

\begin{proposition}[Absolute comparison on the base of a contraction]\label{res:i8-endpoint}
With the inputs of NE1 fix a contraction \(h:W\to T\) of projective varieties over \(k\), with \(0<\dim T<\dim W\), \(W\) rationally factorial, and a principal effective lc marking \(\Sigma\) of fixed index \(n\). Write \[
         Q=h^*A,\qquad G=\{Q\}\le\Sigma,\qquad U=\{A\},
\] where \(A\) is ample rational Cartier. Suppose \(W/T\) has a klt log Fano witness dominating \(G\). Suppose an absolute bounded effective comparison in the marked field has a normal model \(C\) with a semiample rational Cartier degree \(P\) in a nonnegative rational span of bounded generated classes as in \hyperref[BG-chap-saturation-ra1.-data-for-one-restriction]{RA1}, such that on graphs \[P\ge Q,\qquad
       P(w)=Q(w)\quad
        (w\text{ a prime of }W,\ G(w)=0).\tag{NE1}\label{formula:NE1}\] The equality is needed at all horizontal primes and over integral primes of \(A\). At a single specified horizontal floor in the sense of \hyperref[BG-chap-saturation-ra1.-data-for-one-restriction]{RA1}, item 3, one can impose a missing equality by \hyperref[BG-chap-saturation-ra2.-proof-by-perturbing-on-the-smooth-display]{RA2} applied to \(Q\). Common rational principal changes used in comparisons do not change which equalities are imposed, with \(G\) always read in the original frame above.

There is a \textbf{bounded} effective principal lc model \((B,\Gamma_B)\) of \(k(T)\) with bounded principal index, and a semiample upper degree \(P_B\) given by a nonnegative rational combination of bounded generated classes, with \[\begin{gathered}
    P_B\ge A\quad\text{on graphs},\qquad P_B(v)=A(v)
                       \quad(v\text{ a prime of }T,\ U(v)=0),\\
                \Gamma_T\ge U .
 \end{gathered}\tag{NE2}\label{formula:NE2}\] Here \(\Gamma_T\) is the trace in the \textbf{same} principal lc marking, including on primes exceptional over \(B\). The model \(T\) has a klt boundary dominating \(U\), even if \(K_T+U\) is not rational Cartier. There is a projective small model \(\mu:T'\to T\) on which \((T',U')\) is klt and \(-(K_{T'}+U')\) is relatively ample, where \(U'=\{\mu^*A\}\). In particular no base prime with a new rounding test is needed. All these conclusions allow lc generic fibre and arbitrary periods in \(P,A\). The bounds and characteristic cutoffs depend only on the dimensions, \(n\), and the bounded diagrams in the input to \hyperref[formula:NE1]{(NE1)}.
\end{proposition}
\begin{proof}
For the specified horizontal floor, \(G\le\Sigma\) gives the unmarked equalities, and \hyperref[formula:RA2]{(RA2)} preserves all existing equalities by comparison on graphs. \hyperref[res:i8-stein]{Lemma~\ref*{res:i8-stein}} gives the degree comparison and \hyperref[res:i8-marking]{Lemma~\ref*{res:i8-marking}} gives the principal marking on the same base. Apply \hyperref[res:i8-rounded-base]{Proposition~\ref*{res:i8-rounded-base}} to \(h\) and its relative witness for the klt boundary and small model.
\end{proof}

\subsection{NE2. The bounded Stein base}\label{BG-chap-dfield-endpoint-ne2.-the-bounded-stein-base}

\begin{lemma}[The Stein field and the degree in its given frame]\label{res:i8-stein}
Under the hypotheses of NE1 the bounded Stein contraction \(f:C\to B\) of \(P\) satisfies \(k(B)=k(T)\). In the given frame \(P=f^*P_B\) for an ample degree \(P_B\) on \(B\) satisfying the comparison and equalities in the first line of \hyperref[formula:NE2]{(NE2)}.
\end{lemma}
\begin{proof}
Over the generic point of \(T\), the effective difference \(P-Q\) on a common graph has zero pushforward to \(W\) by \hyperref[formula:NE1]{(NE1)}, since \(G\) is vertical. It is nef over \(W\). Negativity thus gives equality over that generic point. All such statements on generic fibres can be computed over a dense base open by first removing the images of the finitely many vertical terms.

Let \(f:C\to B\) be the Stein contraction of \(P\). It is bounded with the indicated morphism by the finite subproduct calculation in \hyperref[BG-chap-saturation-ra4.-the-klt-case-including-degrees-of-smaller-numerical-dimension]{RA4}. Indeed each positive generated summand defines a morphism to projective space, and the rational positive product polarization is ample on the normal Stein image. With the actual frames, after shifting \(P,Q\) simultaneously by a rational principal divisor, one could arrange \(P=f^*P_B\). We show that this already holds in the given frame for a suitable \(P_B\).

All functions of \(k(T)\) occur as section ratios of sufficiently divisible multiples of \(Q\), by ampleness and the contraction property. They occur also for \(P\) by the lower comparison, so \(k(T)\subseteq k(B)\). Conversely every section function \(g\) of a divisible multiple of \(P\) satisfies the horizontal prime tests on \(W\) for the corresponding multiple of \(Q\) by \hyperref[formula:NE1]{(NE1)}. Thus \(g\) is regular on the normal projective generic fibre of \(h\), hence belongs to \(k(T)\). This gives \(k(B)=k(T)\). In any cleared expression of \(P\) as a pullback plus a principal term, the rational function of the adjustment has divisor zero over the generic point by the preceding graph equality. It belongs to the common base field. Absorb it in the ample degree \(P_B\) without changing its rational class.

Now \(P_B\ge A\) on common graphs, by testing each base prime on a higher model with a prolongation to the total field, or by pulling a graph inequality back to a model over that graph. For a prime \(v\) of \(T\), take a prime \(w\) of \(W\) above it, with multiplicity \(e\). Such a prime exists over the base DVR by properness and the principal ideal theorem. If \(U(v)=0\), then \(G(w)=0\). Divide \hyperref[formula:NE1]{(NE1)} by \(e\) to obtain the equality in \hyperref[formula:NE2]{(NE2)}.
\end{proof}

\subsection{NE3. Keeping all orders of the discriminant}\label{BG-chap-dfield-endpoint-ne3.-keeping-all-orders-of-the-discriminant}

\begin{lemma}[An ordinary marking preserving the zero places]\label{res:i8-marking}
Under the hypotheses of NE1, let \(f:C\to B\) be the contraction of \hyperref[res:i8-stein]{Lemma~\ref*{res:i8-stein}}. Its discriminant \(\mathbf D\) admits a bounded effective lc marking \(\Gamma_B\) of bounded principal index with \(\Gamma(v)\ge\mathbf D(v)\) at every order and \(\Gamma(v)=1\) exactly when \(\mathbf D(v)=1\). In particular \(\Gamma_T\ge U\), including at primes exceptional over \(B\).
\end{lemma}
\begin{proof}
We give an all-orders version of the construction on the bounded base in \hyperref[BG-chap-saturation-ra5.-the-base-of-a-bounded-klt-diagram]{RA5}. Apply the bounded generic lemma for \hyperref[formula:B8]{(B8)} to \(f:C\to B\), taking \(L_0=0\) in the principal frame of the marking on \(C\). The field extension is regular by Vanishing \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7} for \(h\) with \(p>\dim W+1\), or by the bounded contraction tests of \hyperref[BG-chap-saturation-ra4.-the-klt-case-including-degrees-of-smaller-numerical-dimension]{RA4}. The whole morphism with its effective trace is bounded, so its actual generic fibre satisfies the bounded presentation hypothesis. In particular after restricting to an open the equations, component presentations and polarization of that fibre are those of the retained morphism. The marking is specified by the principal relation in the common field.

The rank calculation in \hyperref[BG-chap-complements-a-finite-collection-of-compact-families]{§I.5.8.1} works over the characteristic-zero compact parameter base with effective lc generic boundary. After deleting discrepancies \(-1\), rounding up gives an effective exceptional divisor on the generic resolution. Normality and generic constants give rank one. Apply Bakker--Filipazzi--Mauri--Tsimerman, \href{https://arxiv.org/pdf/2508.19215v2\#page=42}{Definition 6.18}, \href{https://arxiv.org/pdf/2508.19215v2\#page=4}{Theorem 1.5} and \href{https://arxiv.org/pdf/2508.19215v2\#page=44}{Theorem 6.28 and Remark 6.30} for the two moduli descriptions. Use Hu--Liu--Shen, \href{https://arxiv.org/pdf/2611.12744v1\#page=34}{Lemmas 5.1--5.2} and \href{https://arxiv.org/pdf/2611.12744v1\#page=42}{Corollary 5.10}, for the stable family, line identification and semiampleness, then \hyperref[formula:B11]{(B11)}--\hyperref[formula:B14]{(B14)} for all positive-characteristic orders.

In the common canonical frames we obtain \[\begin{gathered}
     K+\mathbf D+\mathbf M=0,\qquad
      1-\mathbf D(v)=\inf_{w|_{k(T)}=e v} A_\Sigma(w)/e ,\\
       q\mathbf M\text{ Cartier and generated on a higher model},
 \end{gathered}\tag{NE3}\label{formula:NE3}\] with \(q\) bounded and the first line valid on \textbf{every} model. Log canonicity gives \(\mathbf D(v)\le1\) for every order. Above each prime of \(B\), a prime of \(C\) has log discrepancy at most one and positive integral multiplicity, so \(\mathbf D_B\ge0\). At a prime \(v\) of the unrelated \(T\), the prime \(w\) of \hyperref[BG-chap-dfield-endpoint-ne2.-the-bounded-stein-base]{NE2} gives \[U(v)\le\frac{e-1+G(w)}{e}
       \le\frac{e-1+\Sigma(w)}{e}
       \le\mathbf D(v).\tag{NE4}\label{formula:NE4}\] The first inequality uses \(G(w)=\{eU(v)\}\) and \(\lfloor eU(v)\rfloor\le e-1\).

We require a bounded ordinary marking, including a bounded principal index, preserving these lower bounds simultaneously. The following observation bypasses any bound for the higher model initially supplying generation. Let \(V\) be a generating space of \(q\mathbf M\) on that model, written as rational functions in the given frame. Then \[V\subseteq H^0(B,\mathcal O_B(-q K_B)),\qquad
       -q\mathbf M(v)=\min_{0\ne a\in V}v(a)\quad\text{for every }v.\tag{NE5}\label{formula:NE5}\] The first assertion follows by testing the prime inequalities on \(B\), since \(qM_B=-q K_B-qD_B\le -q K_B\). The second follows by generation at the centre of each order on the higher model. One may always take a finite-dimensional generating subspace.

On the bounded normal \(B\)'s the ambient spaces in \hyperref[formula:NE5]{(NE5)} belong to bounded diagrams. Choose a canonical rational frame on a smooth dense chart of each characteristic-zero parameter component, retaining a dense chart and nonzero frame after shrinking. Changing that frame adjusts the functions simultaneously by the corresponding principal power and leaves \hyperref[formula:NE3]{(NE3)} unchanged in the new frames. The reflexive sheaf extending the inverse \(q\)-th canonical power on the big smooth open spreads with base change as in Complements \hyperref[BG-chap-complements-a-finite-collection-of-compact-families]{§I.5.8.1}, by kernels of maps between finite sums of vector bundles with flat images and cokernels after shrinking. The fibre kernels are reflexive and agree on that big open. After stratification its sections commute with base change and give vector bundles of bounded ranks on the parameter strata. Therefore the \textbf{actual} linear subspaces \(V\) are recorded by finitely many Grassmannians, with the rational functions in the chosen frames of bounded presentation.

Resolve their rational maps and the supports of a basis of functions on the characteristic-zero geometric generic diagrams, also marking the canonical frame and its divisor on the smooth model. Spread as in \hyperref[BG-chap-lc-geography-lc5.-spreading-the-absolute-calculations]{LC5}. Denote the resulting bounded smooth projective model by \(\widetilde B\), with its morphism to \(\mathbb P(V^\vee)\). For clarity, the rational map is given by the functions of the basis on a common open. Its resolved graph comes with a generated Cartier divisor \(L\) whose sections in the function field are those very functions. On a coordinate chart where \(a_i\) serves as denominator, all \(a_j/a_i\) are regular and a local equation for \(L\) is \(1/a_i\). Thus on all orders \(L=q\mathbf M\) by \hyperref[formula:NE5]{(NE5)}, including on higher models. This also treats a one-dimensional generating space. The divisor \[
                      \mathbf D_{\widetilde B}=-K_{\widetilde B}-L/q
\] is now a bounded signed divisor with coefficients at most one and bounded denominator. Use a bounded log resolution to have SNC support and keep the same notation there. This step uses the resolution of bounded diagrams with the rational functions and the line marked. The coefficients are determined by finitely many recorded divisor orders. Nonpositivity of any excess over one on the selected inputs therefore holds also on their horizontal geometric generic diagrams.

Take a general member \(H\) of the linear system spanned by pairwise products of generating sections of \(L\), on the characteristic-zero geometric generic diagrams. It is reduced and transverse to the marked strata by Bertini, allowing the empty divisor for the constant system. Retain these tests and the identity in the chosen rational frame by spreading. Then \[
             \Gamma_{\widetilde B}
                    =\mathbf D_{\widetilde B}+\frac{H}{2q}
\] is a bounded signed sub-lc marking and \(2q(K_{\widetilde B}+\Gamma_{\widetilde B})\) is principal. At every order \(v\) the signed coefficient of this marking equals \[
                         \Gamma(v)=\mathbf D(v)+v(H)/(2q).
\] Indeed \(2q(K_{\widetilde B}+\Gamma_{\widetilde B})=H-2L\), and \(L\) pulls back as \(q\mathbf M\) at every order by \hyperref[formula:NE5]{(NE5)}. The same function therefore gives the principal relation on every model. Since \((\widetilde B,\mathbf D_{\widetilde B}+H)\) is sub-lc by SNC, \(1-\mathbf D(v)\ge v(H)\). Hence \(1-\Gamma(v)\ge(1-1/(2q))v(H)\), with the original discrepancy unchanged when \(v(H)=0\). This preserves precisely the zero places. The trace on \(B\) is effective lc and bounded by the recorded maps, and \hyperref[formula:NE4]{(NE4)} gives \(\Gamma_T\ge U\) even at primes exceptional over \(B\).
\end{proof}

\subsection{NE4. A small model for the rounded base}\label{BG-chap-dfield-endpoint-ne4.-a-small-model-for-the-rounded-base}

\begin{proposition}[The rounded base without a bounded comparison]\label{res:i8-rounded-base}
With the program and vanishing inputs of NE1, assume only the hypotheses on \(h:W\to T,\Sigma,A\) and the relative witness of \hyperref[BG-chap-dfield-endpoint-ne1.-hypotheses-and-conclusion]{NE1}. Then \(T\) admits a klt boundary dominating \(U=\{A\}\) and a projective small model \(\mu:T'\to T\) with \(U'=\{\mu^*A\}\), \((T',U')\) klt and \(-(K_{T'}+U')\) ample over \(T\). Moreover \(R\mu_*\mathcal O_{T'}(\lfloor\mu^*A\rfloor)=\mathcal O_T(\lfloor A\rfloor)\).
\end{proposition}
\begin{proof}
Run over \(T\) the program of the reduced sum of primes of \(W\) mapping into codimension at least two. There are finitely many by generic flatness and Vanishing \hyperref[BG-chap-vanishing-the-ample-model-and-vertical-primes]{§I.5.10.3}. Use \hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{§I.2.26}. The sum stays effective, excluding a negative fibre-type end by testing general fibre curves. Every birational stage remains a contraction over \(T\) by normality and unchanged generic constants. On the semiample end the remaining sum is zero. Indeed every local section of a divisible multiple is a base function by the generic test and has no poles at any prime of \(T\) by testing a dominating prime. Thus \(1\) must generate, excluding positive coefficients. Every prime of the output \(h_0:W_0\to T\) dominates \(T\) or a divisor. The relative klt log Fano witness dominating the new fractional part persists throughout by the relative principal completion and big increment argument at the start of Positive adjoint tests \hyperref[BG-chap-vanishing-alt-relative-descent-of-the-prescribed-fraction]{§I.6.17}. The marked lc relation persists as well.

Set \(D=-(K_T+U)\) as a rational Weil divisor. On \(W_0\) define \(D_0\) by pulling back the actual rational Cartier divisor over the smooth locus of \(T\) and taking closure. This specifies every coefficient, and \(D_0\) is rational Cartier by rational factoriality. For divisible \(l\), ordinary images over \(T\) are \[h_{0*}\mathcal O_{W_0}(lD_0)
                                    =\mathcal O_T(lD).\tag{NE6}\label{formula:NE6}\] Horizontal tests give a base function. Vertical tests are exactly all base tests with positive multiplicities.

Take the relative program and semiample contraction for \(D_0\) over \(T\), writing its result \[
                W_1\xrightarrow{g}T'\xrightarrow{\mu} T.
\] The generic objective is trivial, excluding a negative fibre-type end. Over the smooth locus the objective is a pullback, so all steps are trivial there and the Stein image is birational over \(T\). Every prime of \(T'\) has a prime above it in \(W_1\), and the latter was a prime on \(W_0\). Hence it cannot map into codimension two or more on \(T\), so \(\mu\) is small. The relatively ample image degree is the strict transform \(D'=-(K_{T'}+U')\), with \(U'=\{\mu^*A\}\), and the transformed objective is \(g^*D'\). For the equality in the specified frames one may use \hyperref[formula:NE6]{(NE6)} or absorb the principal adjustment into the degree downstairs by constancy of the adjusting function on the generic fibre. Then use the pullback identities above the smooth open meeting every base prime.

Set \(M'=K_{T'}+U'\). At a prime of \(W_1\) restricting to \(ev\) for a prime \(v\) of \(T'\), the fraction of \(g^*M'\) is \(\{eU'(v)\}\), exactly the transformed \(G\) by smallness. Horizontal coefficients vanish and no prime upstairs maps into higher codimension. The relative witness on \(W_1\) over \(T\) still dominates this fraction and works over \(T'\). Apply exactly the derived splitting of Vanishing \hyperref[BG-chap-vanishing-a-derived-splitting-at-the-canonical-marking]{§I.5.10.4} with this witness as in Positive adjoint tests \hyperref[BG-chap-vanishing-alt-relative-descent-of-the-prescribed-fraction]{§I.6.17} (\hyperref[res:i6-fraction]{Lemma~\ref*{res:i6-fraction}}). In \hyperref[formula:V6]{(V6)} the floor plus this fraction is the relatively trivial \(g^*M'\), so subtracting the witness adjoint gives a relatively ample difference. Together with the ordinary prime test this gives \[
              Rg_*\mathcal O_{W_1}(\lfloor g^*M'\rfloor)=\omega_{T'} .
\] The fraction on \(W_1\) is klt by domination. For a resolution \(v:T''\to T'\) the map \(\omega_{T'}\to Rv_*\mathcal O_{T''}(\lfloor v^*M'\rfloor)\) splits by the common graph with \(W_1\) and \hyperref[formula:V1]{(V1)} there. Duality in the lowest degree gives \(K_{T''}-\lfloor v^*M'\rfloor\ge0\) as in \hyperref[BG-chap-vanishing-a-derived-splitting-at-the-canonical-marking]{§I.5.10.4}, the strict klt test. This proves that \((T',U')\) is klt.

Since \(-M'\) is ample over \(T\), complete this pair by a diluted member after adding an ample twist from \(T\), preserving klt by \hyperref[formula:D4]{(D4)}. The new adjoint is rationally linearly trivial over \(T\), so its pushforward to \(T\) is crepant and gives the claimed klt boundary dominating \(U\). We do not assert that \(K_T+U\) itself is rational Cartier. Moreover \[
                R\mu_*\mathcal O_{T'}(\lfloor\mu^*A\rfloor)
                                      =\mathcal O_T(\lfloor A\rfloor)
\] by \hyperref[formula:V6]{(V6)} with fraction and relative log Fano witness both \(U'\), using the nonfactorial extension, and the ordinary prime tests. In the application, no new codimension-one test is needed on \(T'\), by smallness.
\end{proof}

\par\bigskip

\clearpage
\section{Filtrations and the proof of Theorem D}\label{rev:I9}\markright{I.9\enspace All degrees and Theorem D}
We first treat a positive degree with a single bounded comparison, then
pass through the filtration of a general degree. The final induction is
ordered by test dimension and then by the dimension of the auxiliary base.
It gives both signs required in the next ambient dimension.

\topic{1--4}{Positive tests and their bounded models}
\subsection{WA1. The assertion and the induction}\label{BG-chap-weighted-wa1.-the-assertion-and-the-induction}\label{BG-chap-weighted}\label{group-D.5}

Use §§\hyperref[BG-chap-vanishing-alt-scope]{I.6.12}--\hyperref[BG-chap-vanishing-alt-the-endpoint-over-the-full-support-image]{I.6.16} for \(m<d\), \hyperref[BG-chap-saturation-ra1.-data-for-one-restriction]{RA1--5} including (GM0), and the small-model and endpoint inputs below. Cutoffs may depend on \(m\), the tensor index \(n\), bounded input diagrams and earlier cutoffs. Cartier periods and the number of zero orders are unrestricted.

\begin{proposition}[Vanishing with one bounded comparison]\label{res:i9-absolute}
Under the preceding inputs let \((Y,\Sigma)\) be normal projective lc of dimension \(m<d\) with effective rational marking, \(n(K_Y+\Sigma)\sim0\). Assume that \(Y\) is of klt type. Suppose \[H\ \text{big semiample rational Cartier},\qquad
       D=\lceil H\rceil-H\le\Sigma,\qquad G=\Sigma-D .\tag{WA1}\label{formula:WA1}\] Require that \(D\) be dominated by an effective klt boundary with rational Cartier adjoint. In a common field with this tensor take a bounded normal projective effective presentation \(C\), and a semiample rational Cartier degree \(P\) on it which is a nonnegative rational combination of a bounded list of generated lines up to rational linear equivalence. In compatible frames assume \[P\ge H,\qquad P(v)=H(v)
                    \quad(v\text{ a prime of }Y,\ G(v)=0).\tag{WA2}\label{formula:WA2}\] Inequalities of Cartier pullbacks are on all common graphs. Equalities are only at the indicated actual primes. Then \[H^{i}(Y,K_Y+\lceil H\rceil)=0\quad(i>0).\tag{WA3}\label{formula:WA3}\] We allow common rational principal changes when comparing divisors in \hyperref[formula:WA2]{(WA2)}. The actual \(H\) in \hyperref[formula:WA1]{(WA1)}, and its rounding, are always kept in their given frame.\prooflater{i9-absolute}
\end{proposition}

Induct on \(m=\dim Y\) for all fixed indices and bounded diagrams, the point case being immediate. For klt marking put \(Q=H+K_Y+\Sigma\), with fraction \(G<1\) and floor \(K_Y+\lceil H\rceil\). Make the same rational principal change in \(P\). The contraction of \(Q\) is birational, so its principal adjustment descends in the common field. Apply \hyperref[formula:RA8]{(RA8)}--\hyperref[formula:RA9]{(RA9)} and the birational comparison of \hyperref[BG-chap-saturation-ra5.-the-base-of-a-bounded-klt-diagram]{RA5}. Otherwise the monomial test gives a floor \(S\) on a bounded smooth signed resolution of \(C\). Display it on a rationally factorial dlt modification as in \hyperref[BG-chap-vanishing-alt-preparing-the-marked-model]{§I.6.13}. Cohomology and the klt domination persist. Every new prime has marking one and correction \(<1\), so \hyperref[formula:WA2]{(WA2)} persists as well.

\subsection{WA2. Weights on the entire positive difference}\label{BG-chap-weighted-wa2.-weights-on-the-entire-positive-difference}

\begin{lemma}[Weights allowing only one prime to jump]\label{res:i9-weights}
On the prepared dlt model of \hyperref[BG-chap-weighted-wa1.-the-assertion-and-the-induction]{WA1} with floor component \(S\), one can weight all of \({\rm Supp}\,G\) so that only \(S\) can change a ceiling through the first non-big support. The other moving primes satisfy \hyperref[formula:WA4]{(WA4)} at positive parameters. When \hyperref[formula:WA2]{(WA2)} is given, its graph bound and the original equalities off \(G\) persist at surviving primes.
\end{lemma}
\begin{proof}
In \hyperref[BG-chap-vanishing-alt-ordered-interior-walls]{§I.6.14} use \(F=S+\sum_j c_j R_j\) on \emph{all} of \({\rm Supp}\,G\), including fractional primes. For ample Cartier \(L\) choose the positive \(c_j\) independent with one over \(\mathbb Q\) and
\[
 b c_j<G(R_j),\qquad b=\frac{H\cdot L^{m-1}}{S\cdot L^{m-1}} .
\]
Run the ordered program there for \(H_x=H-xF\) through the zero wall, stopping before ties at the first non-big support. Surviving coefficients are unchanged and no prime is extracted.

Through the stopping value, \(H-xF\) was pseudo-effective initially. Each preceding step is nonpositive for this degree since it is \(F\)-positive and trivial for its own support. Pull the current nef support back along the step graphs, adding the effective differences by negativity. Intersecting initially with \(L^{m-1}\) gives \(x\le b\). On each surviving \(R_j\) at \(x>0\) the ceiling stays fixed and \[0<\Sigma(R_j)-(\lceil H_x\rceil-H_x)(R_j)
                                   =G(R_j)-xc_j<1 .\tag{WA4}\label{formula:WA4}\]
Indeed \(D(R_j)+xc_j<\Sigma(R_j)\le1\), so even an initially integral coefficient keeps its ceiling. At \(S\) the correction is always \(<1\). Thus all corrections are dominated by a sufficiently small klt lowering \(\Sigma-\epsilon' F\) as in \hyperref[BG-chap-vanishing-alt-ordered-interior-walls]{§I.6.14}. Only \(S\) can jump, at the finitely many \(0<x\le b\) with \(H_S-x\) integral while \(S\) survives.

The supports decrease on common graphs by effectivity on nef intervals and equality of pullbacks at ties. They retain \hyperref[formula:WA2]{(WA2)} at surviving primes outside the original positive difference. For \hyperref[formula:V1]{(V1)} rationalize only the comparison at a wall. In the finite Cartier and principal presentation of the common descent, fix integral coefficients, coefficients off \(F\) and the strict rounding intervals on all tied models. Include the upper inequalities on one graph, imposing equality at the tight coefficients. The conditions are rational linear with finite support, so rational solutions approximate the given one and preserve ampleness downstairs. Returning from larger \(x\), transport the right-hand ceiling across ties first. At zero this is the original ceiling. At a positive jump add \(S\) on the model preceding the ties. The first non-big wall uses the preceding degree directly.
\end{proof}

\subsection{WA3. A single open at a jump}\label{BG-chap-weighted-wa3.-a-single-open-at-a-jump}

\begin{lemma}[Two semiample degrees at a positive jump]\label{res:i9-jump}
At a positive jump of \hyperref[res:i9-weights]{Lemma~\ref*{res:i9-weights}} before ties, \(h:W\to Z\) is of Fano type, \(S\) is relatively nef and big, and the surviving \(R_j\) descend as in \hyperref[formula:WA5]{(WA5)}. With \hyperref[formula:WA2]{(WA2)}, \(S\) displayed on the bounded signed resolution of \(C\) as in WA1, and the pullback frame below, the two semiample degrees of \hyperref[formula:WA7]{(WA7)} admit bounded effective comparisons satisfying \hyperref[formula:WA8]{(WA8)}.
\end{lemma}
\begin{proof}
At any positive jump, including an endpoint jump, write \(W\) for the model and \(h:W\to Z\) for the support contraction. Since \(H_S-x\) is integral, \(x\) is rational. As in Positive adjoint tests \hyperref[BG-chap-vanishing-alt-ordered-interior-walls]{§I.6.14}, weight independence forces \(R_j\cdot C_1=(H-xS)\cdot C_1=0\) on every contracted curve. The preceding big nef interval makes \(F\) relatively nef and big, so the lowered klt marking gives relative Fano type by Kodaira perturbation. By Geography \hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{§I.2.26}, the relatively trivial \(H-xS\) and surviving \(R_j\) descend up to rational linear equivalence. Indeed generated multiples have finite Stein images over \(Z\), hence \(Z\) itself by contraction. For each \(R_j\) its section descends too, giving an effective rational Cartier pullback in the actual frame. Write
\[B_W=\sum_j R_j=h^*B_Z,\qquad O=Z\setminus{\rm Supp}\,B_Z .\tag{WA5}\label{formula:WA5}\]
The sum may be empty. Thus \(S\) too is relatively nef and big, surviving on a birational \(Z\) by negativity and horizontal in the fibre case.

Approximate the \(c_j\) by positive rationals. Since the \(R_j\) descend, the resulting \(A\) still descends with ample base class. Retain \hyperref[formula:WA4]{(WA4)}, strict positivity of each surviving \(R_j\)-correction (it increased by \(xc_j\)) and every other coefficient, including the integral one at \(S\). For small rational \(t>0\),
\[P\ \ge\ A+t(S+B_W) .\tag{WA6}\label{formula:WA6}\]
Indeed \(P\ge H_{x-\delta}\) on the preceding nef interval. Change each \(xc_j\) by less than \(\delta c_j/2\) and take \(t<\delta\) also smaller than every \(\delta c_j/2\). The approximation leaves every order meeting \(h^{-1}O\) unchanged and preserves the integral endpoint degree of \hyperref[BG-chap-vanishing-alt-the-endpoint-over-the-full-support-image]{§I.6.16} there.

For the rest of this construction write \(A_0=h^*A_Z\) in either of two frames. In the birational case take \(A_0=A\), with \(A_Z\) its ample pushforward. In the fibre case we will take \(A_0=A+K_W+\Sigma\) up to an integral principal change, after the generic section argument in \hyperref[BG-chap-weighted-wa8.-the-endpoint-with-g-vertical]{WA8}. Add the same rational principal change to \(P\) in \hyperref[formula:WA6]{(WA6)}. Both \[Q_0=A_0+tB_W,\qquad Q_1=A_0+t(B_W+S)\tag{WA7}\label{formula:WA7}\] are semiample for \(t\) sufficiently small. Indeed \(S\) is relatively nef and semiample, and a large pullback of the ample degree makes it semiample absolutely. \(Q_1\) is big. Their comparisons with the original upper degree are equalities at all primes off \(S+B_W\). For the absolute comparison apply \hyperref[BG-chap-saturation-ra2.-proof-by-perturbing-on-the-smooth-display]{RA2} separately to the two degrees just at the displayed prime \(S\). There result degrees \(P_i\ge Q_i\) with equality at \(S\) and off \(S+B_W\), on bounded effective models with bounded generated lists. In particular \[0\le P_i-Q_i\le c B_W\tag{WA8}\label{formula:WA8}\] on common graphs, with an individual \(c\). Indeed the trace is supported on \(B_W\), and \(P_i-Q_i-cB_W\) is nef over \(W\) with nonpositive pushforward for large \(c\). The argument uses only \hyperref[formula:WA2]{(WA2)}, including equality at primes where \(D=\Sigma\) is positive.
\end{proof}

\subsection{WA4. Two bounded images}\label{BG-chap-weighted-wa4.-two-bounded-images}

\begin{lemma}[Two Stein images over the support open]\label{res:i9-images}
In \hyperref[res:i9-jump]{Lemma~\ref*{res:i9-jump}}, with the pullback frame attained in the fibre case, the Stein images \(B,V\) of \(P_0,P_1\) are bounded. The normalized graph of \(V\dashrightarrow B\) restricts over \(O\hookrightarrow B\) to the relative ample model \(W^-|_O\to O\) of \(S\), with effective trace and klt subtraction of \(S^-\) there.
\end{lemma}
\begin{proof}
In the fibre case assume \(S\) horizontal and the pullback frame of \hyperref[BG-chap-weighted-wa3.-a-single-open-at-a-jump]{WA3} attained. Write \(B,V\) for the Stein images of \(P_0,P_1\), with \(D_B\) the ample degree on \(B\). The subproduct calculation of \hyperref[BG-chap-saturation-ra4.-the-klt-case-including-degrees-of-smaller-numerical-dimension]{RA4} bounds the images and joint maps using only the active generated lists. Their sums give bounded polarizations, whereas the positive weights of \(D_B\) are arbitrary.

The \(Q_1\)-contraction is the relative ample model \(W^-\to Z\) of \(S\), with a base twist. It is birational from \(W\) and retains \(S\), by survival on birational \(Z\) or positivity of the top self-intersection of the nef big prime on the arithmetic generic fibre. The section descends in a generated multiple, so \(S\) is the marked pullback of the relatively ample rational Cartier \(S^-\).

In the fibre case \hyperref[formula:WA8]{(WA8)} gives equality of \(P_0,Q_0\) on the generic fibre over \(Z\). The section-ratio argument of \hyperref[BG-chap-dfield-endpoint-ne2.-the-bounded-stein-base]{NE2} gives \(k(B)=k(Z)\) and absorbs the principal adjustment in \(D_B\), since the adjusting function has zero generic divisor. For birational \(h\) both degrees are big and the field is unchanged. Prolong each base order and divide \hyperref[formula:WA8]{(WA8)} by its multiplicity to get
\[t B_Z\ \le\ D_B-A_Z\ \le\ (t+c)B_Z .\tag{WA9}\label{formula:WA9}\]

We obtain open immersions
\[O\hookrightarrow B,\qquad W^-|_O\hookrightarrow V .\tag{WA10}\label{formula:WA10}\]
On a common graph the upper minus lower ample pullback is effective, zero above the indicated open by \hyperref[formula:WA9]{(WA9)} or \hyperref[formula:WA8]{(WA8)}, and anti-nef over the upper target. Apply the connected-fibre descent of \hyperref[formula:HC15]{(HC15)}.

The normalized graph \(V'\to B\) of \(V\dashrightarrow B\) restricts to \(W^-|_O\to O\). Indeed this open already maps regularly and properly to \(O\), making its graph open and closed in the irreducible restricted graph, unchanged by normalization. Both maps from the same bounded display in \hyperref[BG-chap-saturation-ra2.-proof-by-perturbing-on-the-smooth-display]{RA2} are bounded, as are the signed trace on \(V'\) and the closure of the displayed \(S^-\). Over \(O\) the trace is effective and subtracting \(S^-\) gives klt. Indeed the klt lowering by \(\epsilon F\) removes only \(\epsilon S\) there and descends crepantly by pullback of \(S^-\). Thus the signed variant of \hyperref[BG-chap-small-spread-sp1.-statement]{SP1--6} applies, also in relative dimension zero.
\end{proof}

\topic{5--9}{Generic comparison and extension of the small model}
\subsection{WG1. Scope and the first comparison}\label{BG-chap-weighted-generic-wg1.-scope-and-the-first-comparison}\label{BG-chap-weighted-generic}

Use \hyperref[BG-chap-weighted-wa1.-the-assertion-and-the-induction]{WA1--3} with \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1--2, TT9}, \hyperref[BG-chap-small-spread-sp1.-statement]{SP1--6}, \hyperref[BG-chap-lc-geography-lc1.-statement-and-scope]{LC1--5} including (GM0), \hyperref[BG-chap-horizontal-base-ha1.-statement]{HA1--4} and their inputs. Write \(A_{\mathrm b}\) for the base marking of \hyperref[BG-chap-dfield-base-tower-bt1.-hypotheses]{BT1}, \(K=L_1\) for the algebraic constants over \(k(V)\) in \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1}, \(V_1\to V\) for the finite normalization. Retain its absolute witness and attained thresholds. Use \hyperref[formula:TT10]{(TT10)} with \(B=G\) of \hyperref[formula:WA1]{(WA1)}. Every actual prime with \(G=0\) has order zero on \(A_{\mathrm b}\), and if trivial on \(K\) gives equality in
\[P+\gamma\ge H .\tag{WG1}\label{formula:WG1}\]
Generic pullbacks use the generic fibre of the normalized graph over \(V_1\). The rational Cartier twist \(\gamma\) on a bounded smooth resolution is geometrically algebraically trivial, with unrestricted support. If the generated expression for \(P\) is given only geometrically, use \hyperref[BG-chap-horizontal-base-ha3.-the-bounded-comparison-on-the-actual-generic-field]{HA3} once to obtain bounded separable splitting, adding the geometrically algebraically trivial difference to \(\gamma\). Keep this same twist in both comparisons.

At a positive jump use the specified horizontal \(S\) and \hyperref[formula:WA7]{(WA7)}, assuming the second frame attained in the fibre case. New dlt primes are zero orders with \(G>0\). The absolute program, \hyperref[formula:WA4]{(WA4)} and relative Fano type in \hyperref[BG-chap-weighted-wa1.-the-assertion-and-the-induction]{WA1--3} are independent of the upper comparison. Pull the decreasing supports to generic graphs with the same twist. Preserve finite rational linear comparisons in rationalization, absorbing the weight changes as in \hyperref[formula:WA6]{(WA6)} with \(P+\gamma\). Both tests of \hyperref[formula:TT10]{(TT10)} persist off \(S+B_W\) since these primes survive from the original zero difference and frame changes are common.

\subsection{WG2. The generic open on both support images}\label{BG-chap-weighted-generic-wg2.-the-generic-open-on-both-support-images}

\begin{lemma}[Horizontal zero orders on the common open]\label{res:i9-generic-open}
Under \hyperref[BG-chap-weighted-generic-wg1.-scope-and-the-first-comparison]{WG1}, the map to \(V_1\) is regular on \(O\), \(K\subseteq k(Z)\), and every zero order meeting \(h^{-1}O\) is horizontal. Both degrees of \hyperref[formula:WA7]{(WA7)} admit the generic comparisons \hyperref[formula:WG3]{(WG3)}--\hyperref[formula:WG4]{(WG4)} with the same twist.
\end{lemma}
\begin{proof}
Let \(W\to Z\) be the morphism of \hyperref[BG-chap-weighted-wa3.-a-single-open-at-a-jump]{WA3}. Use \(O,B_Z,B_W\) of \hyperref[formula:WA5]{(WA5)}. On any graph \[0\le\overline A_{\mathrm b}\le c\,\overline B_W
                                          =c\,\overline B_Z\tag{WG2}\label{formula:WG2}\] for an individual \(c\). Indeed the trace on \(W\) has the required support by \hyperref[BG-chap-weighted-generic-wg1.-scope-and-the-first-comparison]{WG1} and horizontality of \(S\). The difference from the upper bound is nef over \(W\), so negativity proves \hyperref[formula:WG2]{(WG2)}. By the affine argument of \hyperref[BG-chap-horizontal-base-ha2.-the-open-where-comparison-is-required]{HA2} the rational map on \(W\) is a morphism over \(O\) with image in \(V\setminus{\rm Supp}\,A_{\mathrm b}\). Since \(h_*\mathcal O_W=\mathcal O_Z\), it factors there through \(O\), using the coordinate ring of this affine. Hence \(k(V)\subset k(Z)\) and \(K\subset k(Z)\) by algebraic closedness in \(k(W)\). The map factors through \(V_1\) by normality. Every zero order with centre meeting this open is horizontal. Indeed a nontrivial restriction is divisorial up to scaling, by the residue transcendence inequality, and \hyperref[formula:TT1]{(TT1)} would force threshold zero, hence positive order on \(A_{\mathrm b}\) by \hyperref[formula:BT1]{(BT1)}. In particular this applies also to exceptional zero orders.

Write \(W\to W'\to Z\) for the relative ample model of \(S\) denoted \(W^-\) in \hyperref[BG-chap-weighted-wa4.-two-bounded-images]{WA4}. Its birationality from \(W\), survival and pullback of \(S'\) and klt subtraction over \(O\) there use only \hyperref[BG-chap-weighted-wa3.-a-single-open-at-a-jump]{WA3}. For small \(t\), \(Q_0,Q_1\) come from ample degrees on \(Z,W'\).

Let \(T_0,T_1\) be the generic fibres of the normalized graphs of \(Z,W'\) over \(V_1\), with actual generic opens \(O_0,O_1\) over \(O\). Normality gives maps from the generic graph of \(W\) to both and \(T_1\to T_0\), contractions by relative algebraic closedness in the total field. The degrees inducing \(Q_i\) remain ample on \(T_i\) by finiteness of normalization and the graph embedding after scalar extension. Regularity over \(O\) gives \(O_1\) as full inverse image of \(O_0\).

Apply \hyperref[BG-chap-dfield-tower-comparison-tt2.-restriction-with-an-algebraically-trivial-twist]{TT2} separately with the prime \(S\) and \(Q_i\), obtaining \[Q_i\le P_i+\gamma\le P+\gamma,\qquad
              (P_i+\gamma)(S)=Q_i(S),\qquad i=0,1.\tag{WG3}\label{formula:WG3}\] This part of \hyperref[BG-chap-dfield-tower-comparison-tt2.-restriction-with-an-algebraically-trivial-twist]{TT2} uses only the graph inequality, semiampleness and the displayed order. No effectivity is required at new primes of the unbounded generic graph. The \(P_i\) have bounded generated lists on bounded effective models with joint graphs. Put \(\Delta_i=P_i+\gamma-Q_i\).

Over \(O_0\) every prime of the generic graph of \(W\) localizes an actual prime. Thus \(\Delta_i\) has zero trace there by \hyperref[formula:WG3]{(WG3)} at \(S\) and \hyperref[BG-chap-weighted-generic-wg1.-scope-and-the-first-comparison]{WG1} elsewhere. It is relatively nef by numerical triviality of \(\gamma\), hence zero there by negativity. Consequently \[0\le\Delta_i\le c'\,\overline B_Z .\tag{WG4}\label{formula:WG4}\] Indeed on one proper common graph the finitely many positive components all have positive order on \(B_Z\). Pull the resulting bound back.
\end{proof}

\subsection{WG3. A bounded morphism and the two open identifications}\label{BG-chap-weighted-generic-wg3.-a-bounded-morphism-and-the-two-open-identifications}

Let \(X_i\) be the normal Stein image of \(P_i\). After bounded separable splitting the product of its active systems gives the same contraction by ampleness of the positive product polarization. The subproduct argument of \hyperref[BG-chap-saturation-ra4.-the-klt-case-including-degrees-of-smaller-numerical-dimension]{RA4} and \hyperref[BG-chap-horizontal-base-ha3.-the-bounded-comparison-on-the-actual-generic-field]{HA3--4} thus bound the images and maps over \(K\). When \(T_i\) has full generic dimension, \(Q_i\) is big, hence so is \(P_i\) by \hyperref[formula:WG3]{(WG3)} and numerical triviality of \(\gamma\). In particular \(X_1\) is birational in that field.

\begin{lemma}[Identification of the generic Stein images]\label{res:i9-generic-images}
For the generic opens of \hyperref[res:i9-generic-open]{Lemma~\ref*{res:i9-generic-open}} there are open immersions
\[O_i\ \longrightarrow\ X_i\tag{WG5}\label{formula:WG5}\]
with equal full preimages on a common graph. The bounded normalized graph of \(X_1\dashrightarrow X_0\) restricts to \(O_1\to O_0\), with effective trace and klt subtraction of \(S^\prime\) over \(O_0\).
\end{lemma}
\begin{proof}
Use \hyperref[formula:HC15]{(HC15)} for the contractions \(p,q\) from a proper normal graph to \(T_i,X_i\). Their geometric fibres are connected by \href{https://stacks.math.columbia.edu/tag/03H2}{Stacks, Theorem 37.53.5, Tag 03H2}. By \hyperref[formula:WG4]{(WG4)}, \(\Delta_i\) vanishes above \(O_i\), so \(q\) contracts those \(p\)-fibres. Conversely \(\Delta_i\) remains anti-nef over \(X_i\) by numerical triviality of \(\gamma\). Hence a geometric \(q\)-fibre meeting \(p^{-1}O_i\) misses its support by \hyperref[formula:HC15]{(HC15)}, and \(p\) contracts it by numerical triviality of \(Q_i\) there. Thus \(p^{-1}O_i\) consists of full \(q\)-fibres with open image by properness. Affine coordinates descend both ways by the structure sheaf identities, giving inverse maps by surjectivity and reducedness.

Put \(B=X_0\). Normalize the common graph image in \(X_1\times B\), obtaining a bounded morphism \(f:M\to B\). Indeed \hyperref[BG-chap-dfield-tower-comparison-tt2.-restriction-with-an-algebraically-trivial-twist]{TT2} and \hyperref[BG-chap-horizontal-base-ha3.-the-bounded-comparison-on-the-actual-generic-field]{HA3--4} bound the joint graphs. Spread their product images, finite normalizations, birational opens, dimensions, geometric normality, integrality and surjectivity as in \hyperref[BG-chap-lc-geography-lc5.-spreading-the-absolute-calculations]{LC5}. By \hyperref[formula:WG5]{(WG5)} and \(O_1\to O_0\), the two opens have identical preimages on the graph. Thus over \(O_0\) the image is the graph of \(O_1\to O_0\), already normal.

The bounded signed sub-lc trace on \(M\) is effective over \(O_0\). The strict \(S'\) there has bounded closure by the recorded order, and is rational Cartier relatively ample with klt subtraction by \hyperref[BG-chap-weighted-generic-wg2.-the-generic-open-on-both-support-images]{WG2}. Indeed over the generic open one localizes the absolute trace after dividing the tensor by the appropriate power of a base top frame. The bounded strict SNC test of \hyperref[BG-chap-small-spread-sp6.-generic-fields-and-a-signed-compactification]{SP6} preserves the lowered inequalities geometrically. Thus \hyperref[res:i8-signed-open]{Proposition~\ref*{res:i8-signed-open}} in \hyperref[BG-chap-small-spread-sp6.-generic-fields-and-a-signed-compactification]{SP6} gives a bounded open containing \(O_0\) and the small ample model there for any \(J\) on \(B\) of bounded support and finite coefficient list. For birational \(h\) use the closure of \(S_Z\), which survives and meets \(O\). Here \(B\) is a birational contraction of the effective model of \(P_0\), hence its principal trace is globally effective. In the fibre case we require this last property separately for the base marking.
\end{proof}

\subsection{WG4. A bounded extension across the omitted set}\label{BG-chap-weighted-generic-wg4.-a-bounded-extension-across-the-omitted-set}

The next two constructions use only the following data, allowing also the base degree after a fibre contraction. On bounded \(B/K\) assume an effective geometrically lc principal marking of bounded index and ample rational Cartier \(P_B\) given after bounded separable splitting by a positive combination of bounded generated classes. Let \(\beta\) be rational Cartier on a bounded smooth resolution, geometrically algebraically trivial. Use the identification of the generic open \(O_0\) of \(O=Z\setminus{\rm Supp}\,B_Z\) with an open of \(B\) and the small model and sheaf conclusions of \hyperref[BG-chap-small-spread-sp6.-generic-fields-and-a-signed-compactification]{SP6} for \(J\) as in \hyperref[BG-chap-weighted-generic-wg3.-a-bounded-morphism-and-the-two-open-identifications]{WG3}. Allow \(K=k\). Assume on generic graphs
\[0\le P_B+\beta-(A_Z+tB_Z)\le c\,\overline B_Z,\qquad t>0,\tag{WG6}\label{formula:WG6}\]
with \(A_Z\) ample. We suppress pullback signs. For birational \(h\) take \(P_B=P_0,\ \beta=\gamma\) by \hyperref[formula:WG4]{(WG4)}. Adjust \(A_Z\) and the upper side by the same rational principal divisor. A change in \(P_B\) alone can be offset in \(\beta\).

\begin{lemma}[A bounded extension of the small ample model]\label{res:i9-extension}
With the data of \hyperref[BG-chap-weighted-generic-wg4.-a-bounded-extension-across-the-omitted-set]{WG4}, a bounded normalized blowup \(\widehat B\to B\) realizes the small ample model of \(J\) over \(O_0\). Its tautological rational degree \(L\) gives the bounded generated list in \hyperref[formula:WG7]{(WG7)} after bounded separable splitting, for fixed rational \(y\ge0\) and individually small rational \(\eta\ge0\).
\end{lemma}
\begin{proof}
For the bounded rational Weil divisor \(J\) with finite coefficient list take grade \(l\) of \hyperref[BG-chap-small-spread-sp6.-generic-fields-and-a-signed-compactification]{SP6}, clearing all coefficients by a further fixed multiple if needed. Normalize the blowup of \(\mathcal O_B(lJ)\), obtaining \(\widehat B\to B\). Clearing local denominators or twisting by a line leaves the graph closure of the generators unchanged, by the Rees embedding in a polynomial ring. The invertible image of the pulled fractional ideal is \(\mathcal O_{\widehat B}(lL)\) in the function field. Over \(O_0\) this gives the small ample model by \hyperref[formula:SP2]{(SP2)}, with \(L=J^+\) by the prime test. \hyperref[BG-chap-small-spread-sp6.-generic-fields-and-a-signed-compactification]{SP6} bounds the graph over \(K\). Spread local denominators, generators, orders and surjections onto that invertible image to retain these divisor identities.

After splitting, the sum \(H_B\) of the active generated classes of \(P_B\) is ample by the product map. Choose the bounded twist \(A_{\rm tw}\) of \hyperref[BG-chap-small-spread-sp6.-generic-fields-and-a-signed-compactification]{SP6} generating \(\mathcal O_B(lJ+A_{\rm tw})\). On the split diagrams stratify by the active subset and retain the ample locus of \(H_B\). Relative Serre generation gives a common sufficiently large \(M\) with \(MH_B-A_{\rm tw}\) generated. Thus \(\mathcal O_B(lJ+MH_B)\) is generated and pulls back onto the line \(lL+MH_B\), with bounded graph by the same finite diagrams. For fixed rational \(y\ge0\) and sufficiently small rational \(\eta>0\), \[P_\eta=P_B+\eta yL
           =\left(P_B-\frac{\eta y M}{l}H_B\right)
                       +\frac{\eta y}{l}(lL+MH_B)\tag{WG7}\label{formula:WG7}\] is up to rational equivalence a nonnegative combination of bounded generated classes on \(\widehat B\). The same classes work down to \(\eta=0\). The permissible size of \(\eta\) is individual. The point case needs no construction since its Weil divisors vanish.

Take a bounded smooth projective \(R_0\to B\) over \(K\) through \(\widehat B\) and the bounded model carrying \(\beta\), with strict SNC union of the signed marking, relevant supports and all exceptional primes. Include an effective exceptional \(G_*\) with \(-G_*\) ample over \(B\) by \hyperref[BG-chap-horizontal-hc13.-the-relative-ample-model-of-the-chosen-prime]{HC13}. On the characteristic-zero generic diagrams use E. Bierstone and P. D. Milman, \href{https://arxiv.org/pdf/math/0702375v1\#page=2}{\emph{Functoriality in resolution of singularities}, arXiv:math/0702375v1, Theorem 1.1 with (2\(\prime\))} over the singular locus, then \href{https://arxiv.org/pdf/math/0702375v1\#page=5}{Theorem 1.3} with exponent one for residual base ideals and markings on the smooth model. Keep the transforms but omit tautological contributions of disjoint Cartier centre components, whose blowups are identities. All remaining centres map into codimension at least two on \(B\). Add large pullbacks of earlier exceptional divisors to the effective tautological divisors to retain the ample negative. Spread the relative ample sign, exceptional images and separated SNC branches as in item~3 in the proof of \hyperref[res:i7-generic]{Proposition~\ref*{res:i7-generic}}. Only the model carrying \(\beta\) is marked, independently of its line or support.
\end{proof}

\subsection{WG5. Signed saturation with the twist}\label{BG-chap-weighted-generic-wg5.-signed-saturation-with-the-twist}

Let \(Z^\dagger\to Z\) be a small ample model of \(J_Z\) whose restriction to \(O\) gives \(J\) on \(O_0\). Localization preserves the codimension bounds and divisible prime tests, so the models agree over \(O_0\). Given rational Cartier \(U\) on a model over \(Z\), assume \(Q_\eta=A_Z+\eta U\) semiample for small rational \(\eta>0\), with
\[U\le yJ^\dagger\quad\text{over }O\tag{WG8}\label{formula:WG8}\]
on graphs. Then on generic graphs
\[Q_\eta\le P_\eta+\beta\tag{WG9}\label{formula:WG9}\]
for sufficiently small \(\eta\). Indeed the positive components of \(U-yL\) on one common graph all have positive order on \(B_Z\), so \(tB_Z\) in \hyperref[formula:WG6]{(WG6)} absorbs them. Pull back the inequality. Equality holds at each actual prime of \(O_0\) attaining \hyperref[formula:WG8]{(WG8)}, hence at the corresponding prime of \(B\).

\begin{proposition}[Saturation with an algebraically trivial twist]\label{res:i9-saturation}
In \hyperref[res:i9-extension]{Lemma~\ref*{res:i9-extension}} assume the small model, semiampleness of \(Q_\eta\) and \hyperref[formula:WG8]{(WG8)} as above. Fix sufficiently small rational \(\eta>0\) as in \hyperref[formula:WG9]{(WG9)}. For any subset of the positively marked primes displayed on \(R_0\), possibly empty, there is a bounded effective geometrically lc model \(C'\) with bounded graph to \(R_0\), retaining these primes. It carries a semiample \(P'\) in the nonnegative rational span of bounded generated classes up to rational equivalence, with \(Q_\eta\le P'+\beta\) on all generic graphs, exact at those primes and at the actual primes of \(O_0\) attaining \hyperref[formula:WG8]{(WG8)}.
\end{proposition}
\begin{proof}

Write the signed trace on \(R_0\) as \(\Psi^+-N\). The divisor \(N\) is exceptional over \(B\). It can have components surviving on \(\widehat B\). Denote the specified positive primes by \(E_j\). Put \[
       c_j=(P_\eta+\beta-Q_\eta)(E_j),\qquad
       T=P_\eta|_{R_0}-\textstyle\sum_j c_j E_j ,
\] where the first term denotes pullback from \(\widehat B\). Thus \(T\ge (Q_\eta)_{R_0}-\beta\) with equality at the specified primes and at each stated actual prime, using their strict transforms. Use the lc perturbation of \hyperref[BG-chap-saturation-ra2.-proof-by-perturbing-on-the-smooth-display]{RA2} on \(R_0\) for \[
                  D_s=N+\lambda(T+sH),\qquad 0<s\le1,
\] with bounded very ample \(H\) over \(K\) and sufficiently small rational \(\lambda>0\). On the split diagrams use general bounded members for \hyperref[formula:WG7]{(WG7)}, making the same rational principal change of \(P_\eta,Q_\eta\) and undoing it in the comparison. In the fixed lc box of \hyperref[BG-chap-saturation-ra2.-proof-by-perturbing-on-the-smooth-display]{RA2}, allow small decreases at every positive coordinate of the bounded SNC marking. This preserves lc independently of \(\beta\). For a prime not displayed on the model of \(Q_\eta\), take the trace of a generated member avoiding its centre.

At any order \(w\) choose divisible sections of \(Q_\eta\) and \(sH-\beta\) avoiding its centres, the latter degree ample by numerical triviality. They give a section of \(D_s\) in cleared grade on \(R_0\) by the effective residual
\[
 N+\lambda\big(T+\beta-(Q_\eta)_{R_0}\big).
\]
Its coefficient at each specified \(E_j\) is zero. The ample factor gives bigness at rational \(s>0\) and separation near each generic \(E_j\).

To fix the negative part, choose \(a\) making \(-T-sH-aG_*\) nef over \(B\) at \(s=0,1\), hence throughout. For \(D'\sim_{\mathbb Q}D_s,\ D'\ge0\),
\[
 N-D'-a\lambda G_*\equiv_B\lambda(-T-sH-aG_*)
\]
is nef over \(B\) with nonpositive pushforward. Negativity gives \(D'\ge N-a\lambda G_*\). Shrink \(\lambda\) for strict positivity on every component of \(N\), even those surviving on \(\widehat B\).

By \hyperref[BG-chap-lc-geography-lc5.-spreading-the-absolute-calculations]{LC5} and \hyperref[formula:RA5]{(RA5)} choose rational \(s\downarrow0\) in the relative interior of a single simplex of a triangulated weak cell and write \(D_s=\lambda M_s+F_s\) on the graph to the fixed product image \(C'\). The vertex weights vary affinely, with constant positive subset along this sequence. Each vertex line in that subset still pulls back from \(C'\) at the limit, giving the required nonnegative generated expression. The birational image extracts nothing, contracts every component of \(N\) by fixedness, and retains each \(E_j\) by separation. Its trace is therefore effective. At each \(w\) the chosen section gives
\[
 F_s(w)\le D_s(w)-\lambda(Q_\eta+sH-\beta)(w),
\]
since both chosen members have order zero there. Thus \(M_s\ge Q_\eta+sH-\beta\) on graphs. Passing to \(s=0\) gives the lower comparison for \(P'=M_0\). On \(R_0\), \((M_0)_{R_0}\le T+N/\lambda\). At \(E_j\) the decrease gives equality with \(Q_\eta-\beta\), and at the stated primes of \(O_0\) use \hyperref[formula:WG9]{(WG9)}. In both tests \(N=0\) since the first primes are positive and the others already occur on \(B\).

Use all split components of each \(E_j\) with the same decrease. The original path is defined over \(K\), and sections commute with the bounded separable extension. Thus the positive image descends by its divisible algebra as in \hyperref[BG-chap-horizontal-base-ha4.-generic-restriction-and-a-finite-change-of-constants]{HA4}, and its limiting degree by affine interpolation from two parameters in that cell. Conjugate products in common coordinates bound the descended polarization and graph. One may also norm the split generated lines over a bounded Galois splitting field and divide their weights by its degree. Generation descends by flat base change of sections and the conjugate products bound the graphs. The pushed tensor is geometrically lc by the signed SNC resolution. The twist pulls to a common bounded smooth resolution, independently of its height.
\end{proof}

\topic{10--14}{Vanishing with one bounded comparison}
\subsection{WA5. Extending a small ample direction}\label{BG-chap-weighted-wa5.-extending-a-small-ample-direction}

\begin{corollary}[Extension of a small ample direction]\label{res:i9-direction}
In \hyperref[res:i9-images]{Lemma~\ref*{res:i9-images}} assume the principal lc marking on \(B\) is bounded and effective. Let \(J_Z\) have the small ample model and bounded extension with finite coefficient list below. Fix rational \(y\ge0\) and a rational Cartier divisor \(R\) on a model over \(Z\) satisfying \hyperref[formula:WA12]{(WA12)}. For sufficiently small positive rational \(\eta\), a semiample test \(A_Z+\eta R\) admits a bounded effective upper comparison. Equality holds at actual primes of \(O\) attaining \hyperref[formula:WA12]{(WA12)} and at a specified displayed floor if required.
\end{corollary}
\begin{proof}
Suppose \(J_Z\) rational Weil has a small projective model \(Z^\dagger\to Z\) with relatively ample rational Cartier transform \(J^\dagger\), and \(J_Z|_O\) extends to bounded \(J_B\) on \(B\) with coefficients in a fixed finite set. Assume the principal lc marking on \(B\) bounded effective, as in both applications. Use the independent construction of \hyperref[BG-chap-weighted-generic-wg4.-a-bounded-extension-across-the-omitted-set]{WG4} and \hyperref[BG-chap-weighted-generic-wg5.-signed-saturation-with-the-twist]{WG5} with \(K=k,\ O_0=O,\ J=J_B,\ \beta=0\). \hyperref[BG-chap-weighted-wa4.-two-bounded-images]{WA4} supplies the signed diagram for \hyperref[BG-chap-small-spread-sp6.-generic-fields-and-a-signed-compactification]{SP6} and \hyperref[formula:WA10]{(WA10)} identifies the open. With \(P_B=D_B\), subtract \(tB_Z\) in \hyperref[formula:WA9]{(WA9)} to obtain \hyperref[formula:WG6]{(WG6)}. These data suffice without \hyperref[BG-chap-weighted-generic-wg1.-scope-and-the-first-comparison]{WG1--3}.

The bounded normalized blowup \(\pi:B^*\to B\) of \(\mathcal O_B(lJ_B)\) has tautological degree \(lJ_*\) in the fractional ideal frame, with \(J_*=J^\dagger\) over \(O\). For fixed rational \(y\ge0\), \hyperref[formula:WG7]{(WG7)} gives a bounded generated list for
\[M=\pi^*D_B+\eta yJ_*\tag{WA11}\label{formula:WA11}\]
for sufficiently small rational \(\eta>0\), up to rational equivalence with nonnegative rational weights. For a semiample test \(A_Z+\eta R\) on a model over \(Z\) with
\[R\le yJ^\dagger\quad\text{over }O ,\tag{WA12}\label{formula:WA12}\]
\hyperref[formula:WG9]{(WG9)} gives \(M\ge A_Z+\eta R\) on graphs by the margin \(tB_Z\). Apply \hyperref[BG-chap-weighted-generic-wg5.-signed-saturation-with-the-twist]{WG5} with \(P_B=D_B,\ U=R\), specifying a floor \(E\) displayed on the bounded smooth \(R_0\to B^*\) if required, otherwise the empty list. This gives a bounded effective upper model with equality at every actual prime of \(O\) attaining \hyperref[formula:WA12]{(WA12)} and at \(E\) when specified, retaining that prime.
\end{proof}

\subsection{WA6. Ascending over a birational support}\label{BG-chap-weighted-wa6.-ascending-over-a-birational-support}

\begin{lemma}[Ascending filtration at a birational jump]\label{res:i9-filtration}
At a birational jump of \hyperref[res:i9-jump]{Lemma~\ref*{res:i9-jump}} with the absolute comparison, the two sheaves at the jump have zero higher images and ordinary images \hyperref[formula:WA13]{(WA13)}. The quotient of the ordinary images admits an ascending filtration in which every order giving a nonzero successive quotient is displayed on a bounded smooth resolution.
\end{lemma}
\begin{proof}
For birational \(h\) take \(A_0=A=h^*A_Z\) as in \hyperref[BG-chap-weighted-wa3.-a-single-open-at-a-jump]{WA3}. The target \(Z\) is of klt type by pushing down a relative klt witness completed by a diluted member after base twist. Push the principal marking to \(\Sigma_Z\), effective lc. Our modifications of \(Z\) will extract only zero orders, possibly omitting exceptional primes of \(W\). Put \[
             M_Z=K_Z+\Sigma_Z+A_Z,\qquad D_A=\lceil A\rceil-A .
\] On \(W\), \(h^*M_Z=K_W+\Sigma+A\) has fractional support precisely \(B_W\), by \hyperref[formula:WA4]{(WA4)} and the sole integral floor \(S\). Moreover \[
     \lfloor h^*M_Z\rfloor=K_W+\lceil A\rceil+S .
\] Thus the pushforwards of the two sheaves at this jump are, in descending order, \[\mathcal O_Z(\lfloor M_Z\rfloor),\qquad
        \{f\in\mathcal O_Z(\lfloor M_Z\rfloor):
                            S_Z(M_Z+\operatorname{div}f)\ge1\}.\tag{WA13}\label{formula:WA13}\]
Indeed effective rational Cartier divisors pull back effectively and \(S\) survives. Impose each test on opens meeting its centre. Both higher images vanish by \hyperref[res:i6-big-jump]{Lemma~\ref*{res:i6-big-jump}} in \hyperref[BG-chap-vanishing-alt-ordered-interior-walls]{§I.6.14}. It remains to kill positive cohomology of the quotient.

Take a small projective model \(Z^\dagger\to Z\) with \(S^\dagger\) relatively ample rational Cartier. Start with a small factorialization of a klt witness, of Fano type over the birational base, run the program of the strict \(S_Z\), and take its relative ample model. The steps are small since there is no exceptional prime over \(Z\). In \hyperref[BG-chap-weighted-wa5.-extending-a-small-ample-direction]{WA5} (\hyperref[res:i9-direction]{Corollary~\ref*{res:i9-direction}}) take \(J_Z=S_Z\), with bounded extension on \(B\) by \hyperref[formula:WA10]{(WA10)} and the specified order \(S\). For any zero order \(w\) centred over \(O\), in the sense of meeting this open, one has \[s_w=w(S^\dagger)>0.\tag{WA14}\label{formula:WA14}\] The lowered pair on \(W\) gives \(w(S)>0\) there and \(S^\dagger\ge S\) on graphs. For the latter inequality the difference is exceptional and anti-nef over \(Z^\dagger\) by relative nefness of \(S\) over \(Z\) and smallness over \(Z\).

Take a marked resolution \(R\to Z\) through \(Z^\dagger\) as specified below, with effective exceptional \(G_R\) positive on all exceptional primes and \(-G_R\) relatively ample. After fixing \(R\), shift \(A_Z\) by \(\lambda B_Z\) with \(0<\lambda<t\) rational sufficiently small to make its pullback nonintegral at every exceptional zero order there positive on \(B_Z\). Avoid finitely many equalities while keeping \(0<D_A(R_j)<\Sigma(R_j)\), all ceilings on \(W\) and ampleness downstairs. Thus \hyperref[formula:WA13]{(WA13)} is unchanged. Over \(O\) the shift vanishes and in \hyperref[formula:WA9]{(WA9)} \(t\) becomes \(t-\lambda\).

The active primes are \(S\) and every exceptional zero order on \(R\) with integral coefficient of \(A\). All meet \(O\) and satisfy \hyperref[formula:WA14]{(WA14)}. Put \(g_w=G_R(w)\), \(g_S=0\), and take the ascending order and perturbation of Positive adjoint tests \hyperref[BG-chap-vanishing-alt-a-filtration-relative-to-the-support-image]{§I.6.15},
\[y_w=g_w/(g_w+s_w),\qquad Q(y)=yS^\dagger-(1-y)G_R\quad(0\le y<1).\tag{WA15}\label{formula:WA15}\]
Separate the ratios by small coefficient changes. At \(y_w\) the coefficient is zero at \(w\), positive at earlier tests and negative at later ones. Filter the larger sheaf in \hyperref[formula:WA13]{(WA13)} by requiring \(w(M_Z+\operatorname{div}f)\ge1\) at every active order, then dropping these conditions one at a time in this order. The initial sheaf is the smaller one. Indeed the effective divisor containing \(S_Z\) has positive order at every active centre by \hyperref[formula:WA14]{(WA14)} and a Cartier multiple, hence order at least one by integrality.

We arrange that every active test with nonzero ordinary quotient is displayed on the bounded smooth resolution \(R_0\to B\) through \(B^*\) of \hyperref[BG-chap-weighted-wa5.-extending-a-small-ample-direction]{WA5}. Use \hyperref[res:i8-extend-resolution]{Lemma~\ref*{res:i8-extend-resolution}} in \hyperref[BG-chap-horizontal-hc14.-extending-the-controlled-resolution]{HC14} with \(C=Z,\ C^\dagger=Z^\dagger,\ K=k\), starting with the exceptional ample negative of \hyperref[BG-chap-weighted-generic-wg4.-a-bounded-extension-across-the-omitted-set]{WG4}. This extends \(R_0|_O\) to a smooth \(R_*\to Z\) with exceptional \(G_0\), \(-G_0\) relatively ample, and gives the final marked resolution \(r:R\to R_*\) through \(Z^\dagger\), with \(-G_1\) ample over \(R_*\) for an effective exceptional \(G_1\).

Over \(O\) the only strict floor is \(S\). Separate \(g_w^0/s_w\), \(g_w^0=w(G_0)\), for all floors on \(R_*\) meeting this open, even before testing integrality. By the signed SNC calculation of \hyperref[res:i8-active-orders]{Proposition~\ref*{res:i8-active-orders}} in \hyperref[BG-chap-horizontal-hc15.-additional-orders-with-zero-quotient]{HC15}, each extra active \(v\) on \(R\) is centred at a crossing of at least two such floors \(w_j\). The pullback of \(S^\dagger\) there is supported on strict \(S\) and exceptional primes in the SNC charts. Thus \(v(G_0)/s_v\) is a strict weighted mean of their ratios with weights \(v(w_j)s_{w_j}\). Take \(G_R=r^*G_0+\delta G_1\) for small rational \(\delta>0\), then separate coefficients, preserving \hyperref[formula:HC17]{(HC17)} for the finitely many \(v\).

Here the maximizing generator comes \emph{later} by \hyperref[formula:WA15]{(WA15)}. A new local section upon dropping the test at \(v\) gives \(M_Z+{\rm div}f\ge0\) locally of order zero at \(v\) by integrality, hence at each \(w_j\) by a Cartier multiple. Thus every \(w_j(M_Z)\) is integral, as is \(w_j(A)\) since the crepant coefficient of \(\Sigma_Z\) there is one. Every \(w_j\) is active, but the maximizing one still requires order at least one. Thus the extra tests have zero ordinary quotient.
\end{proof}

\subsection{WA7. The two ambient degrees and the next comparison}\label{BG-chap-weighted-wa7.-the-two-ambient-degrees-and-the-next-comparison}

\begin{proposition}[Restriction of the successive quotients]\label{res:i9-restriction}
For each nonzero successive quotient of \hyperref[res:i9-filtration]{Lemma~\ref*{res:i9-filtration}}, the restriction in \hyperref[formula:WA17]{(WA17)} has zero higher direct images and satisfies the hypotheses of \hyperref[res:i9-absolute]{Proposition~\ref*{res:i9-absolute}} in dimension \(m-1\). Assuming that lower-dimensional assertion, vanishing propagates back across the jump, including birational ties.
\end{proposition}
\begin{proof}
At each active \(E_i\) use \hyperref[res:i6-ascending]{Lemma~\ref*{res:i6-ascending}} in \hyperref[BG-chap-vanishing-alt-a-filtration-relative-to-the-support-image]{§I.6.15} with \hyperref[formula:WA15]{(WA15)}. The rationally factorial dlt modification \(U_i\to Z\) extracts precisely the exceptional zero orders on \(R\). Its transforms \(Q_i(y_i),Q_i(y_i^+)\) are relatively nef for some \(y_i^+>y_i\) before the next test, with every output lc stratum generically in the unchanged SNC open.

Set \(A_i\) equal to the actual pullback of \(A_Z\), \(D_i^0=\lceil A_i\rceil-A_i\), and \(J_i=K_{U_i}+\lceil A_i\rceil\). Let \(F_{<i},F_{\le i}\) be the partial sums of active primes. Use \[\begin{aligned}
       C_i^-&=D_i^0+F_{<i}-\eta Q_i(y_i),\\
       C_i^+&=D_i^0+F_{\le i}-\eta Q_i(y_i^+).
 \end{aligned}\tag{WA16}\label{formula:WA16}\] For sufficiently small positive rational \(\eta\), both are effective klt, \(C_i^-+E_i\) is plt, and \[
             C_i^-+E_i\le\Sigma_i,\quad C_i^+\le\Sigma_i .
\] Indeed strict primes other than \(S\) have zero perturbation. Use fractional corrections in \((0,1)\) at inactive exceptional primes by \hyperref[BG-chap-weighted-wa6.-ascending-over-a-birational-support]{WA6} and the signs of \hyperref[formula:WA15]{(WA15)} at active primes. Every floor except the chosen one in the plt assertion is strictly lowered. Subtracting the respective klt adjoints from \(J_i+F_{<i},J_i+F_{\le i}\) gives \(A_i+\eta Q_i(y_i),A_i+\eta Q_i(y_i^+)\), nef semiample and big on all strata by \hyperref[BG-chap-vanishing-alt-a-filtration-relative-to-the-support-image]{§I.6.15} there. Relative D kills both higher images. In these frames \[
             J_i=\lfloor M_i\rfloor-\sum_{w\ {\rm active}}w,
             \qquad M_i\text{ the pullback of }M_Z ,
\] where the sum denotes displayed primes. Every \(U_i\) has the same prime tests. The floor part at strict primes imposes \(M_Z+\operatorname{div}f\ge0\), which pulls back effectively. The remaining unit conditions are precisely those at active primes still to be added. Thus the ordinary images realize the filtration of \hyperref[BG-chap-weighted-wa6.-ascending-over-a-birational-support]{WA6}, including its shared terms.

By the long exact sequence the quotient on \(E_i\) has zero higher images and ordinary image the corresponding successive quotient. If this image is nonzero, \hyperref[BG-chap-weighted-wa6.-ascending-over-a-birational-support]{WA6} displays \(E_i\) on the bounded resolution. For \hyperref[formula:D2]{(D2)} write
\[
 J_i+F_{\le i}=K_{U_i}+E_i+C_i^-+A_i+\eta Q_i(y_i).
\]
Choose canonical order \(-1\) along \(E_i\) and move the integral coefficient of \(A_i\) there to zero by an integral principal change. Since \(Q_i(y_i)(E_i)=0\), restriction in this frame gives degree \[\begin{aligned}
        K_{E_i}+L_i+D_i,\qquad
        L_i&=(A_i+\eta Q_i(y_i))|_{E_i},\\
        D_i&={\rm Diff}_{E_i}(C_i^-)-\epsilon_i,\qquad
                    0\le\epsilon_i\le{\rm Diff}_{E_i}(0).
 \end{aligned}\tag{WA17}\label{formula:WA17}\] The effective bare different bounds \(\epsilon_i\), so \(0\le D_i\le{\rm Diff}_{E_i}(C_i^-)\le\Theta_i\), the principal adjunction marking. The middle different is klt by plt adjunction. Thus integrality gives \(D_i=\lceil L_i\rceil-L_i\). The function for \(n(K_{U_i}+\Sigma_i)\) has order zero at \(E_i\) and restricts to give \(n(K_{E_i}+\Theta_i)\sim0\) as in \hyperref[formula:V22]{(V22)}.

Apply \hyperref[BG-chap-weighted-wa5.-extending-a-small-ample-direction]{WA5} with \(R=Q_i(y_i)\) and \(y=y_i\). Indeed \(Q_i(y_i)-y_i S^\dagger\) on graphs is nef over \(Z^\dagger\) with zero pushforward since \(Q_i(y_i)\) pushes to \(y_i S_Z\) and \(Z^\dagger\to Z\) is small, hence nonpositive, with equality on strict primes of \(Z\). Shrinking \(\eta\) leaves both integral degrees fixed. Use the same integral frame change on both sides for restriction. We obtain a bounded effective upper comparison for \(A_i+\eta Q_i(y_i)\), exact at \(E_i\) and every other prime where \(\Sigma_i-E_i-C_i^-=0\). All such other primes are strict from \(O\) by strict floor inequalities and \hyperref[formula:WA4]{(WA4)}.

On a graph the effective difference of this upper degree and the tested degree is bounded by the pullback of an individual multiple of \(\Sigma_i-E_i-C_i^-\), by rational factoriality and negativity as in \hyperref[BG-chap-saturation-ra3.-restricting-the-comparison]{RA3}. Restrict at \(E_i\), using the common frame and the bounded normalization with effective marked trace there. The difference on the residue is bounded by a multiple of \[
      (\Sigma_i-E_i-C_i^-)|_{E_i}
          =\Theta_i-{\rm Diff}_{E_i}(C_i^-)\le\Theta_i-D_i .
\] This proves precisely \hyperref[formula:WA2]{(WA2)} for \hyperref[formula:WA17]{(WA17)}, including where the difference vanishes at a positive fractional marking. Apply induction in dimension \(m-1\). Thus every quotient in \hyperref[formula:WA13]{(WA13)} has zero higher cohomology. This proves the required implication from the degree after the jump to the degree before the jump, including simultaneous birational ties.
\end{proof}

\subsection{\texorpdfstring{WA8. The endpoint with \(G\) vertical}{WA8. The endpoint with G vertical}}\label{BG-chap-weighted-wa8.-the-endpoint-with-g-vertical}

\begin{lemma}[The surviving floor at the first non-big support]\label{res:i9-endpoint}
At the endpoint of \hyperref[res:i9-weights]{Lemma~\ref*{res:i9-weights}} use the preceding degree \(J\) of \hyperref[formula:WA18]{(WA18)}. If \(\dim Z>0\) and \(h_*\mathcal O_W(J)\ne0\), then \(S\) survives, jumps and dominates \(Z\). The new fraction is vertical, and an integral principal change gives \hyperref[formula:WA19]{(WA19)}.
\end{lemma}
\begin{proof}
At the first non-big support \(h:W\to Z\), before ties, rationalize \(A\) as in \hyperref[BG-chap-vanishing-alt-the-endpoint-over-the-full-support-image]{§I.6.16}, in a common descending presentation, keeping the contraction, all ceilings, the strict bounds of \hyperref[formula:WA4]{(WA4)}, all coefficients off \(F\) and the jump or strict nonintegrality at a surviving \(S\). This needs no rationality of the stopping parameter. Here \(G\) denotes the new fraction. By \hyperref[formula:J4]{(J4)} the preceding degree uses \[\begin{aligned}
     J&=\lfloor K_W+\Sigma+A\rfloor=K_W+\lceil A\rceil+S_* ,\\
     G&=\{K_W+\Sigma+A\}
                 =\Sigma-(\lceil A\rceil-A)-S_* ,
 \end{aligned}\tag{WA18}\label{formula:WA18}\]
Here \(S_*=S\) at a jump and zero otherwise. By \hyperref[formula:J4]{(J4)}--\hyperref[formula:J5]{(J5)} a relative klt log Fano witness dominates \(G\), and \hyperref[formula:V6]{(V6)} or lower D leaves only \(\dim Z>0\) with nonzero ordinary image and vertical \(G\). Every surviving \(R_j\) and any nonjumping surviving \(S\) occur in \(G\). Relative bigness of \(F\) thus forces \(S\) to survive, be horizontal and jump. Now the parameter is rational. Use the weight approximation of \hyperref[BG-chap-weighted-wa3.-a-single-open-at-a-jump]{WA3} to preserve \(J\) and the generic section test. When \hyperref[formula:WA2]{(WA2)} holds, impose also \hyperref[formula:WA6]{(WA6)}. Apply \hyperref[formula:J4]{(J4)}--\hyperref[formula:J5]{(J5)} with this choice to obtain the witness for its fraction.

After the integral principal change of \hyperref[formula:J5]{(J5)} in \hyperref[res:i6-pullback]{Lemma~\ref*{res:i6-pullback}}, also changing both sides of \hyperref[formula:WA6]{(WA6)} when present, we have \[A_0=K_W+\Sigma+A=h^*A_Z,\qquad
             Rh_*\mathcal O_W(J)=\mathcal O_Z(\lfloor A_Z\rfloor).\tag{WA19}\label{formula:WA19}\] Here the integral principal adjustment may be included in \(K_W\), and \(G\) has support exactly \(B_W\). Put \(U=\{A_Z\}\). Every prime of \(B_Z\) has \(U>0\), since an integral coefficient would give integral pullback over that prime. Conversely multiplicity can clear a fractional coefficient.
\end{proof}

\begin{lemma}[A lower-dimensional test at the absolute endpoint]\label{res:i9-absolute-descent}
In \hyperref[res:i9-endpoint]{Lemma~\ref*{res:i9-endpoint}} assume \(0<\dim Z<m\), \(h_*\mathcal O_W(J)\ne0\) and \hyperref[formula:WA2]{(WA2)}. Then the cohomology of \(\lfloor A_Z\rfloor\) equals that of the adjoint in \hyperref[formula:WA20]{(WA20)} on a small model. This adjoint satisfies the hypotheses of \hyperref[res:i9-absolute]{Proposition~\ref*{res:i9-absolute}} in dimension \(\dim Z<m\).
\end{lemma}
\begin{proof}
Apply \hyperref[BG-chap-weighted-wa4.-two-bounded-images]{WA4} with \(0<\dim Z<m\), then use the proof of \hyperref[res:i8-endpoint]{Proposition~\ref*{res:i8-endpoint}} in \hyperref[BG-chap-dfield-endpoint-ne2.-the-bounded-stein-base]{NE2--4}. Use \hyperref[formula:WA8]{(WA8)}--\hyperref[formula:WA9]{(WA9)} for the shifted \(A_Z+tB_Z\) to identify the field and the bounded marked contraction to \(B\). Here \hyperref[formula:WA8]{(WA8)} gives the generic equality needed by \hyperref[BG-chap-dfield-endpoint-ne2.-the-bounded-stein-base]{NE2}. Apply \hyperref[formula:B8]{(B8)} to the bounded effective contraction of \(P_0\), with regular extension by Vanishing \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7} for \(h\). The discriminant concerns only this marked extension. For \hyperref[formula:NE4]{(NE4)} use the \emph{unshifted} \(A_Z,G\) and the relative witness of \hyperref[formula:WA18]{(WA18)}--\hyperref[formula:WA19]{(WA19)}. Indeed at a prime \(z\) of \(Z\) and prime \(w\) above it with multiplicity \(e\),
\[
 U(z)\le(e-1+G(w))/e\le(e-1+\Sigma(w))/e\le\mathbf D(z)\le\Gamma(z).
\]
The last inequality uses the all-order construction of \hyperref[BG-chap-dfield-endpoint-ne3.-keeping-all-orders-of-the-discriminant]{NE3}, including primes exceptional over \(B\). Thus the fixed-index principal marking \(\Gamma\) is effective lc on both \(Z\) and \(B\), with bounded presentation on \(B\).

Use the small model \(\mu:Z^\dagger\to Z\) of \hyperref[BG-chap-dfield-endpoint-ne4.-a-small-model-for-the-rounded-base]{NE4}, again with the unshifted fractional part \(U\). Put \(U^\dagger=\{\mu^*A_Z\}\). It is the strict transform of \(U\). The boundary \(U^\dagger\) is klt, its negative adjoint is relatively ample rational Cartier and \[
           R\mu_*\mathcal O_{Z^\dagger}(\lfloor \mu^*A_Z\rfloor)
                                    =\mathcal O_Z(\lfloor A_Z\rfloor) .
\] Hence \(J^\dagger=\Gamma^\dagger-U^\dagger\) is effective, rational Cartier and relatively ample. This uses smallness and the crepant principal marking. No rational Cartier assertion for \(U\) by itself is made.

On \(O\), take a prime of \(W^-\) dominating a given divisor by the DVR test. It has a strict transform on \(W\) where \(h^*A_Z\) has integral coefficient. Its multiplicity thus clears the denominator of \(U\). These multiplicities are bounded on the morphism of \hyperref[BG-chap-weighted-wa4.-two-bounded-images]{WA4}. Resolve it on horizontal characteristic-zero diagrams. Generic smoothness gives multiplicity one over a dense smooth base open. At the remaining divisorial components retain local equations, their pullbacks with multiplicities and image dimensions on the resolution. Spread these and the smooth morphism as in \hyperref[BG-chap-saturation-ra5.-the-base-of-a-bounded-klt-diagram]{RA5}, repeating on closed remainders. Every required prime survives by strict transform.

Since also \(U\le\Gamma_Z\), the class \(J_Z=\Gamma_Z-U\) on \(O\) has bounded support and a fixed finite set of possible coefficients. Indeed its closure lies in the bounded \(\Gamma_B\) by the common marking. Apply \hyperref[BG-chap-weighted-wa5.-extending-a-small-ample-direction]{WA5} with \(R=J^\dagger\), \(y=1\). For sufficiently small positive rational \(\eta\) we obtain a bounded effective comparison for the ample degree \[
                    \mu^*A_Z+\eta J^\dagger .
\] It has equality at every prime with \(\Gamma^\dagger=0\), because such primes are strict primes from \(Z\) with \(U=0\), hence meet \(O\). Make the common rational principal change subtracting \(K_{Z^\dagger}+\Gamma^\dagger\), to get the test \[\begin{aligned}
 H'&=\mu^*A_Z-(K_{Z^\dagger}+\Gamma^\dagger)+\eta J^\dagger,\\
 K_{Z^\dagger}+\lceil H'\rceil&=\lfloor\mu^*A_Z\rfloor,\\
 \lceil H'\rceil-H'&=(1-\eta)(\Gamma^\dagger-U^\dagger).
 \end{aligned}\tag{WA20}\label{formula:WA20}\] The last correction is bounded by the klt interpolation \((1-\eta)\Gamma^\dagger+\eta U^\dagger\). Its difference from the full marking is positive precisely at primes with positive marking. Thus \hyperref[formula:WA2]{(WA2)} in the new dimension needs exactly the equalities just proved. Induction in dimension \(\dim Z<m\) therefore gives vanishing of the higher cohomology of the sheaf on the right of \hyperref[formula:WA19]{(WA19)}.
\end{proof}

\subsection{WA9. Conclusion and dependence}\label{BG-chap-weighted-wa9.-conclusion-and-dependence}

\begin{proof}[Proof of {\hyperref[res:i9-absolute]{Proposition~\ref*{res:i9-absolute}}}]\phantomsection\label{prf:i9-absolute}
After the klt case and dlt reduction in \hyperref[BG-chap-weighted-wa1.-the-assertion-and-the-induction]{WA1}, use \hyperref[res:i9-endpoint]{Lemma~\ref*{res:i9-endpoint}} and \hyperref[res:i9-absolute-descent]{Lemma~\ref*{res:i9-absolute-descent}} at the last support. The interior quotients of \hyperref[res:i9-restriction]{Proposition~\ref*{res:i9-restriction}} then propagate \hyperref[formula:WA3]{(WA3)} back through all jumps and ties. \hyperref[BG-chap-weighted-wa7.-the-two-ambient-degrees-and-the-next-comparison]{WA7} calls dimension \(m-1\) on the bounded residues. \hyperref[BG-chap-weighted-wa8.-the-endpoint-with-g-vertical]{WA8} calls \(m-r\) for \(r=\dim W-\dim Z>0\), with the index from \hyperref[BG-chap-dfield-endpoint-ne3.-keeping-all-orders-of-the-discriminant]{NE3}. In both cases the finite diagrams come from the bounded displays, generated lists and marked subsets. Maximize the cutoffs over these types, independently of the weights, periods, perturbations, size of the moving support and number of tests.
\end{proof}

\topic{15--18}{The generic interior filtration}
\subsection{GI1. Scope and the open over the original field}\label{BG-chap-dfield-interior-gi1.-scope-and-the-open-over-the-original-field}\label{BG-chap-dfield-interior}

Use \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1--2 and TT9} with \hyperref[formula:TT10]{(TT10)} for \(B=\Sigma-(\lceil H\rceil-H)\), \hyperref[BG-chap-weighted-wa1.-the-assertion-and-the-induction]{WA1--3}, \hyperref[BG-chap-weighted-generic-wg1.-scope-and-the-first-comparison]{WG1--5} and \hyperref[BG-chap-horizontal-hc12.-a-bounded-open-in-the-actual-generic-field]{HC12--15} with their inputs. Treat a birational positive jump before ties, with the specified horizontal \(S\). We retain the same dependence on dimensions, index, bounded diagrams and earlier cutoffs.

Write \(A_V=A_{\mathrm b},\ K=L_1\) as in \hyperref[BG-chap-weighted-generic-wg1.-scope-and-the-first-comparison]{WG1}. For \(h:W\to Z\) use \(A=h^*A_Z,\ B_W=h^*B_Z,\ O=Z\setminus{\rm Supp}\,B_Z\) of \hyperref[BG-chap-weighted-wa3.-a-single-open-at-a-jump]{WA3}. As in \hyperref[formula:WA13]{(WA13)}, \(M_Z=K_Z+\Sigma_Z+A_Z\) is rational Cartier. On \(W\) its pullback has fraction \(\Sigma-(\lceil A\rceil-A)-S\), positive precisely on \(B_W\) by \hyperref[formula:WA4]{(WA4)}. Thus its fractional support downstairs is \({\rm Supp}\,B_Z\). At any zero order \(w\) the crepant boundary coefficient is one, so \(w(K_Z+\Sigma_Z)\) is integral and \(w(M_Z)\) is integral exactly when \(w(A)\) is. By \hyperref[formula:WG2]{(WG2)}
\[0\le\overline{A_V}\le c\overline{B_Z}\tag{GI1}\label{formula:GI1}\]
and the map to \(V_1\) is regular on \(O\). Every zero order meeting \(O\) is horizontal over \(K\) and satisfies
\[s_w=w(S^\dagger)>0 .\tag{GI2}\label{formula:GI2}\]
Indeed \hyperref[BG-chap-weighted-generic-wg2.-the-generic-open-on-both-support-images]{WG2} gives horizontality and \hyperref[formula:WA14]{(WA14)} uses only the lowered klt marking and negativity for the small ample model \(Z^\dagger\to Z\) of \(S_Z\).

By \hyperref[res:i9-generic-images]{Lemma~\ref*{res:i9-generic-images}} and \hyperref[res:i9-extension]{Lemma~\ref*{res:i9-extension}} in \hyperref[BG-chap-weighted-generic-wg3.-a-bounded-morphism-and-the-two-open-identifications]{WG3--4} the generic open \(O_K\) embeds in a bounded normal projective \(B_0/K\) with effective lc trace, bounded closure of \(S\) and bounded graph to the initial diagram. Over \(O_K\) the small model with its strict prime is the restriction of the bounded normalized blowup there.

\subsection{GI2. Extending the resolution}\label{BG-chap-dfield-interior-gi2.-extending-the-resolution}

In \hyperref[BG-chap-horizontal-hc14.-extending-the-controlled-resolution]{HC14} substitute \(Z,Z^\dagger,V_1,B_0\) for \(C,C^\dagger,V,Z_0\). The smooth \(R_0\to B_0\) of \hyperref[BG-chap-weighted-generic-wg4.-a-bounded-extension-across-the-omitted-set]{WG4} carries the blowup, signed marking and all exceptional primes in strict SNC charts, and effective exceptional \(G_*\) with \(-G_*\) relatively ample. Spread over the inverse image \(O'\subset O\) of a dense smooth open of \(V_1\), avoiding the divisor of the base frame and vertical exceptional and marked components. Relative SNC then gives absolute SNC with unchanged coefficients. Every zero order meeting \(O\) retains its generic centre over \(O'\) by \hyperref[BG-chap-dfield-interior-gi1.-scope-and-the-open-over-the-original-field]{GI1}.

Thus the blowup and regular-open resolution of \hyperref[BG-chap-horizontal-hc14.-extending-the-controlled-resolution]{HC14} extend this display to a smooth \(R_*\to Z\) mapping to \(Z^\dagger\) over \(O'\), with an effective exceptional \(G_0\) positive on every exceptional prime, \(-G_0\) ample over \(Z\). Take a further marked resolution \(r:R\to R_*\) through \(Z^\dagger\) including the klt witness, with effective exceptional \(G_1\) and \(-G_1\) ample over \(R_*\) by Depth \hyperref[BG-chap-depth-a-single-plt-divisor-on-a-small-modification]{§I.1.14}. This last resolution need preserve no prescribed open.

\subsection{GI3. Eliminating the extra orders in ascending order}\label{BG-chap-dfield-interior-gi3.-eliminating-the-extra-orders-in-ascending-order}

\begin{lemma}[Horizontal display before localization]\label{res:i9-interior-display}
In the birational jump of \hyperref[BG-chap-dfield-interior-gi1.-scope-and-the-open-over-the-original-field]{GI1--2} with specified horizontal \(S\), every nonzero quotient of the ascending ordinary images comes from a horizontal order displayed on \(R_0/K\). The extra orders already give zero quotient over \(Z\).
\end{lemma}
\begin{proof}
After fixing \(R\) make the \hyperref[BG-chap-weighted-wa6.-ascending-over-a-birational-support]{WA6} shift of \(A_Z\) by \(\lambda B_Z\), replacing \(t\) in \hyperref[formula:WG6]{(WG6)} by \(t-\lambda>0\). For small rational \(\lambda>0\) the contraction, all ceilings on \(W\), \hyperref[formula:WA13]{(WA13)} and the strict bounds \(0<D_A(R_j)<\Sigma(R_j)\) persist by \hyperref[formula:WA4]{(WA4)} and \(h^*B_Z=B_W\). Over \(O\) nothing changes. At exceptional zeros on \(R\) positive on \(B_Z\), avoid the finitely many \(\lambda\) in this interval giving integral pullback. The active orders are \(S\) and the exceptional zeros on \(R\) with \(w(B_Z)=0\) and \(w(M_Z)\) integral. Order by increasing \(y_w=g_w/(g_w+s_w)\) as in \hyperref[formula:WA15]{(WA15)}, \(S\) first.

Separate the ratios on \(R_*\) for \emph{all} floors meeting \(O\), irrespective of integrality. By \hyperref[BG-chap-dfield-interior-gi1.-scope-and-the-open-over-the-original-field]{GI1--2} every extra active \(v\) is centred over \(O'\). The signed SNC test of \hyperref[BG-chap-horizontal-hc15.-additional-orders-with-zero-quotient]{HC15} gives a generic crossing of at least two distinct floors \(w_j\) and no further SNC component, including exceptional primes of coefficient zero or negative. With \(a_j>0\) the orders of their local equations,
\[
 s_v=\sum a_js_{w_j},\qquad v(G_0)=\sum a_j w_j(G_0).
\]
Indeed \(S^\dagger\) pulls back there with support in strict \(S\) and the exceptional locus, and the two maps on \(R\) agree by separatedness. Thus \(v(G_0)/s_v\) is a strict mean with weights \(a_js_{w_j}\). Take \(G=r^*G_0+\delta G_1\) for small rational \(\delta>0\). Perturb only \(r\)-exceptional coefficients as in \hyperref[BG-chap-horizontal-hc15.-additional-orders-with-zero-quotient]{HC15}, preserving ampleness of \(-G\) over \(Z\) and the strict bound of \hyperref[BG-chap-weighted-wa6.-ascending-over-a-birational-support]{WA6}
\[g_v/s_v<\max_j g_{w_j}/s_{w_j}.\tag{GI3}\label{formula:GI3}\]

Use the direct images over \(Z\) in \hyperref[formula:WA13]{(WA13)}--\hyperref[formula:WA16]{(WA16)}, before localization to the generic field. On opens meeting the centre of \(v\), \(D_f=M_Z+\operatorname{div}f\) must satisfy \(v(D_f)\ge1\) before adding \(v\) and \(v(D_f)\ge0\) afterwards. A new local section thus gives \(D_f\ge0\) with \(v(D_f)=0\) by integrality. Every \(w_j\) contains the generic centre on \(R_*\), so a Cartier multiple gives \(w_j(D_f)=0\). Thus all \(w_j(M_Z)\) are integral and the \(w_j\) active. The maximizing one in \hyperref[formula:GI3]{(GI3)} comes later and still requires order at least one. This contradiction kills the quotient of ordinary images. By \hyperref[BG-chap-weighted-wa7.-the-two-ambient-degrees-and-the-next-comparison]{WA7} both ambient higher images vanish, so the long exact sequence identifies this quotient with the ordinary image of the restriction sheaf and kills all its higher images. Thus
\[\text{every required test is horizontal and displayed on }R_0/K .\tag{GI4}\label{formula:GI4}\]
\end{proof}

\subsection{GI4. The restrictions required in the next state}\label{BG-chap-dfield-interior-gi4.-the-restrictions-required-in-the-next-state}

\begin{proposition}[Restriction over the same auxiliary base]\label{res:i9-interior}
For each surviving test in \hyperref[res:i9-interior-display]{Lemma~\ref*{res:i9-interior-display}}, the quotient degree on \(E_i\) satisfies \hyperref[formula:WA1]{(WA1)} with klt domination in dimension \(m-1\). The strengthened comparison of \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1} persists over the same auxiliary base, including attainment on each branch and both tests of \hyperref[formula:TT10]{(TT10)}.
\end{proposition}
\begin{proof}
For a surviving test \(E_i\) of \hyperref[formula:GI4]{(GI4)} on \(U_i\to Z\) the larger sheaf in \hyperref[BG-chap-weighted-wa7.-the-two-ambient-degrees-and-the-next-comparison]{WA7} has degree \[\begin{gathered}
      I_i=K_{U_i}+E_i+C_i+Q_i',\qquad
      Q_i'=A_i+\eta Q_i(y_i),\\
      0\le C_i\le\Sigma_i-E_i,\qquad (U_i,E_i+C_i)\ {\rm plt}.
 \end{gathered}\tag{GI5}\label{formula:GI5}\] Here \(I_i=J_i+F_{\le i}\), \(C_i=C_i^-\) in \hyperref[formula:WA16]{(WA16)}, and \(Q_i'\) is big semiample also on \(E_i\). The perturbation pushes to \(y_iS_Z\). All strict primes of \(B_Z\) and all floors except \(E_i\) have positive coefficient in \[
                         B_i'=\Sigma_i-E_i-C_i .
\] Indeed use \hyperref[formula:WA4]{(WA4)} and plt, respectively. Since \(U_i\) extracts only zero orders, every prime off \(E_i+B_i'\) is strict from \(O\), even when positively marked.

Apply \hyperref[BG-chap-weighted-generic-wg4.-a-bounded-extension-across-the-omitted-set]{WG4--5} with \(J^\dagger=S^\dagger,\ y=y_i,\ U=Q_i(y_i)\). As in \hyperref[BG-chap-weighted-wa7.-the-two-ambient-degrees-and-the-next-comparison]{WA7}, \(Q_i(y_i)-y_i S^\dagger\) is nef over \(Z^\dagger\) with zero pushforward by smallness and the trace formula, proving \hyperref[formula:WG8]{(WG8)} by negativity also for \(y_i=0\). Equality holds at actual primes of \(O\), hence at their horizontal localizations on \(B_0\). Specify \(E_i\) by \hyperref[formula:GI4]{(GI4)}. Take \(\eta>0\) rational small enough for both \hyperref[BG-chap-weighted-wa7.-the-two-ambient-degrees-and-the-next-comparison]{WA7} and \hyperref[BG-chap-weighted-generic-wg4.-a-bounded-extension-across-the-omitted-set]{WG4--5}. Neither ambient integral degree depends on it. The resulting generic comparison for \(Q_i'\), with the twist of \hyperref[formula:TT2]{(TT2)}, is exact at \(E_i\) and all horizontal primes off \(E_i+B_i'\).

By \hyperref[formula:GI1]{(GI1)} all primes off \(E_i+B_i'\) also have zero order on \(A_V\), including those vertical over \(K\). Hence the two tests of \hyperref[formula:TT10]{(TT10)} hold for \(B=E_i+B_i'\). The comparison state has the same thresholds and absolute witness as before, since the ambient field, marking and base are unchanged. The generic presentation after \hyperref[BG-chap-weighted-generic-wg5.-signed-saturation-with-the-twist]{WG5} retains the specified order with a bounded graph. Restrict at \(E_i\) by \hyperref[BG-chap-dfield-tower-comparison-tt2.-restriction-with-an-algebraically-trivial-twist]{TT2} and \hyperref[res:i8-tight-primes]{Proposition~\ref*{res:i8-tight-primes}} in \hyperref[BG-chap-dfield-tower-comparison-tt9.-equalities-at-tight-fractional-primes]{TT9}. For the quotient degree \(K_{E_i}+D_i+L_i\) one has \[
 \begin{gathered}
     L_i=Q_i'|_{E_i},\qquad D_i=\lceil L_i\rceil-L_i,\\
     \Theta_i-D_i=B_i'|_{E_i}+\epsilon_i,\qquad
                     0\le\epsilon_i\le{\rm Diff}_{E_i}(0).
 \end{gathered}
\] Use the compatible order-zero frames of \hyperref[formula:D2]{(D2)}. By \hyperref[formula:WA17]{(WA17)}, \(D_i\) is dominated by the klt different of \(C_i\) and is strictly below one. Thus \(\Theta_i-D_i\) contains every floor in its support and satisfies \hyperref[formula:TT11]{(TT11)} with \(c=1\), so both tests of \hyperref[formula:TT10]{(TT10)} persist even at tight fractional primes. \hyperref[BG-chap-dfield-tower-comparison-tt2.-restriction-with-an-algebraically-trivial-twist]{TT2} gives bounded separable constants \(L_2/K\) with \(k(E_i)/L_2\) regular, the bounded comparison and a klt type auxiliary model whose marking dominates a positive multiple of the pulled-back \(A_V\). For \(v_2|_K=e_2v_1,\ v_1|_{k(V)}=e_1v\), \hyperref[formula:J16]{(J16)} in \hyperref[BG-chap-dfield-tower-comparison-tt2.-restriction-with-an-algebraically-trivial-twist]{TT2} gives the attained minimum \(e_2e_1\tau(v)\) on that branch. A small factorialization preserves the tests and cohomology by Vanishing \hyperref[BG-chap-vanishing-changing-a-big-test-on-a-klt-calabiyau-boundary]{§I.3.8}. Thus \hyperref[formula:WA1]{(WA1)} and the strengthened \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1} data hold in dimension one less.
\end{proof}

\topic{19--26}{Descent at the endpoint}
\subsection{GE1. The input data}\label{BG-chap-generic-endpoint-ge1.-input-data}\label{BG-chap-generic-endpoint}

Keep \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1--2} and \hyperref[BG-chap-dfield-tower-comparison-tt9.-equalities-at-tight-fractional-primes]{TT9} with \(V,A_V,\tau\) of \hyperref[BG-chap-dfield-base-tower-bt1.-hypotheses]{BT1}, \(L=k(V)\), total field \(\mathcal F\), finite separable constants \(L_1/L\) and normalization \(V_1\to V\). Thus \(\mathcal F/L_1\) is regular, \hyperref[formula:TT1]{(TT1)} holds with attainment on each branch and \(Y^\circ\to V_1\) is of klt type with effective trace dominating a positive multiple of the pullback of \(A_V\). Divide tensors by base frames in the indicated powers. Use full multiplicities, with order zero for trivial restriction.

Use \hyperref[BG-chap-weighted-wa1.-the-assertion-and-the-induction]{Weighted WA1--3} at the non-big support before the ties, with the stronger generic comparisons of TT in place of absolute ones. Write \(m=\dim W<d\), \(h:W\to T\) for the contraction and \(S\) for the specified floor. Assume the case left after \hyperref[formula:J4]{(J4)}--\hyperref[formula:J5]{(J5)}, with nonzero ordinary image and \(0<\dim T<m\). We have \[\begin{gathered}
  \mathcal F=k(W),\quad n(K_W+\Sigma)\sim0,\quad
  Q=h^*A,\qquad G=\{Q\}\le\Sigma,\qquad U=\{A\},\\
  B_W=h^*B_T,\qquad {\rm Supp}\,B_W={\rm Supp}\,G,\qquad
                      S\ \text{horizontal over }T\text{ and }V .
 \end{gathered}\tag{GE1}\label{formula:GE1}\]
Here \(W\) is rationally factorial, \(A\) ample rational Cartier and \(B_T\) effective rational Cartier. By \hyperref[formula:WA18]{(WA18)}--\hyperref[formula:WA19]{(WA19)} a relative log Fano witness dominates \(G\), and \(G\) is vertical. By \hyperref[formula:WA4]{(WA4)} every surviving \(R_j\) occurs in \(G\), as would a nonjumping \(S\). Relative bigness of \(F\) thus forces \(S\) to survive, jump and dominate \(T\). Its specified display is over \(L_1\). It has order zero on \(A_V\) by horizontality over \(V\). All other primes off \(B_W\) survive from the initial zero difference, so satisfy \hyperref[formula:TT10]{(TT10)}.

Apply \hyperref[BG-chap-weighted-generic-wg1.-scope-and-the-first-comparison]{WG1--3} with auxiliary constant field \(L_1\), second frame \(A_0=Q\) in \hyperref[formula:WA7]{(WA7)} and \(Z=T\). For \(Q_0=Q+tB_W,\ Q_1=Q+t(B_W+S)\), \(0<t\ll1\) rational, \hyperref[formula:WG3]{(WG3)}--\hyperref[formula:WG4]{(WG4)} give
\[0\le P_i+\gamma-Q_i\le c B_W\tag{GE2}\label{formula:GE2}\]
on generic graphs, with \(P_i\) semiample on bounded effective \(C_i/L_1\) with bounded generated lists and joint graphs, \(\gamma\) the common geometrically algebraically trivial twist.

Use the inputs of TT, WA, WG and \hyperref[BG-chap-dfield-endpoint-ne1.-hypotheses-and-conclusion]{NE1--4}, including \hyperref[formula:B8]{(B8)}, \hyperref[formula:J9]{(J9)}, lower D and \hyperref[BG-chap-lc-geography-lc1.-statement-and-scope]{LC1--5} with (GM0). We reduce \(H^i(T,\lfloor A\rfloor)\) to a smaller adjoint test with the same auxiliary base and full branch rule \hyperref[formula:TT1]{(TT1)}. Cutoffs depend only on dimensions, original tensor index, bounded diagrams and earlier cutoffs.

\subsection{GE2. Two subfields and the Stein contraction}\label{BG-chap-generic-endpoint-ge2.-two-subfields-and-the-stein-contraction}

One has \[L\subseteq L_1\subseteq K=k(T)\subset\mathcal F,
                  \qquad 0\le \overline A_V\le c_1\overline B_T\tag{GE3}\label{formula:GE3}\]
by \hyperref[formula:WG2]{(WG2)}, prolonging each base order and dividing by its multiplicity. The extension \(K/L_1\) is regular as a subextension of \(\mathcal F/L_1\), and \(\mathcal F/K\) by \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7} for \(h\).

On \(O=T\setminus{\rm Supp}\,B_T\) and \(h^{-1}O\) the maps to \(V_1\) are regular by \hyperref[BG-chap-weighted-generic-wg2.-the-generic-open-on-both-support-images]{WG2}. Use subscript \(g\) for generic fibres of normalized graphs over \(V_1\), actual generic fibres on these opens. \hyperref[BG-chap-weighted-generic-wg3.-a-bounded-morphism-and-the-two-open-identifications]{WG3} bounds the Stein contraction \(f:C_0\to B\) of \(P_0\) and the joint graphs. With \(T_0=T_g,\ X_0=B\), \hyperref[formula:WG5]{(WG5)} gives \(O_g\hookrightarrow B\), hence \(L_1(B)=K\) inside \(\mathcal F\) by the common graph, including \(K=L_1\).

\subsection{GE3. Descent of the line of degree zero}\label{BG-chap-generic-endpoint-ge3.-descent-of-the-line-of-degree-zero}

\begin{lemma}[Descent of the algebraically trivial twist]\label{res:i9-twist}
In \hyperref[BG-chap-generic-endpoint-ge1.-input-data]{GE1--2}, after the principal adjustment making \(P_0=f^*P_B\), the common twist is pulled back from a geometrically algebraically trivial rational class \(\beta\) on a bounded smooth model of \(B\). In the resulting frames \hyperref[formula:GE4]{(GE4)} holds on generic graphs.
\end{lemma}
\begin{proof}
Absorb the rational principal adjustment in \(P_0=f^*P_B\) into \(\gamma\), offsetting that change in \(P_1\) to preserve both sums in \hyperref[formula:GE2]{(GE2)}. The ample \(P_B\) retains its positive combination. Since \(P_0,Q_0\) now come from \(K\), \hyperref[formula:GE2]{(GE2)} forces \(\gamma\) vertical over \(B\).

By item~3 in the proof of \hyperref[res:i7-generic]{Proposition~\ref*{res:i7-generic}} take bounded smooth projective resolutions \(B'\to B\) and \(R\) of the generic presentation carrying \(\gamma\) and the map \(u:R\to B'\). Only the model carrying the twist must be bounded. Normality and the field condition give a contraction. For each prime \(b\) of \(B'\) set \[
             \beta_b=\min_{D\mapsto b}
                       \frac{{\rm coeff}_D(\gamma)}{{\rm mult}_D u^*b},
\] using primes dominating \(b\). They exist by the DVR test. This gives a finite rational divisor \(\beta\), Cartier in a multiple on the smooth \(B'\).

We have \(\gamma=u^*\beta\). Indeed \(M=\gamma-u^*\beta\) is vertical, relatively numerically trivial, with a zero coefficient above each base prime. Take an effective Cartier \(J\) containing the images of its components. If \(M\) has a positive coefficient, let \(a>0\) be its maximum coefficient ratio to \(u^*J\). Then \(N=a u^*J-M\) is effective, relatively numerically trivial and omits a maximizing component. A fibre meeting that component off \(N\) misses \(N\) entirely by the connected anti-nef test of \hyperref[formula:WG5]{(WG5)}. But a prime of \(J\) containing the image has a dominating component with zero \(M\)-coefficient. It lies in \(N\) and meets that fibre by properness, a contradiction. Apply the same argument to \(-M\).

Lifting a curve gives geometric numerical triviality of \(\beta\). Thus it is geometrically algebraically trivial in rational line classes by S. L. Kleiman, \href{https://arxiv.org/pdf/math/0504020v1\#page=52}{\emph{The Picard scheme}, arXiv:math/0504020v1, Definition 6.1 and Theorem 6.3(a)--(b), pp.~52--53}, applied on the projective variety after algebraic closure and clearing the divisor. This argument needs no divisibility of the rational points of a Picard variety. Prolongation of orders from \(K\) gives on generic graphs \[0\le P_B+\beta-(A+tB_T)\le c B_T .\tag{GE4}\label{formula:GE4}\] For \(K=L_1\) the generic degrees vanish on a point.
\end{proof}

\subsection{GE4. Multiplicities on the bounded open}\label{BG-chap-generic-endpoint-ge4.-multiplicities-on-the-bounded-open}

\begin{lemma}[Denominators of the unshifted fraction]\label{res:i9-multiplicity}
In \hyperref[BG-chap-generic-endpoint-ge1.-input-data]{GE1--3}, \(U=\{A\}\) has bounded denominators at primes of \(T\) meeting \(O\) and trivial on \(L_1\). Every actual prime with \(U=0\) has zero order on \(A_V\), and if trivial on \(L_1\) gives equality in the unshifted comparison.
\end{lemma}
\begin{proof}
Write \(W^+=W'\) in \hyperref[BG-chap-weighted-generic-wg2.-the-generic-open-on-both-support-images]{WG2} and \(B_1=X_1\). By \hyperref[formula:WG5]{(WG5)} the bounded normalized graph of \(B_1\dashrightarrow B\) restricts over \(O_g\) to \(W^+|_{O,g}\to O_g\). For each prime \(b\) of \(T\) meeting \(O\) and trivial on \(L_1\), choose a dominating prime on \(W^+\) and its strict transform on \(W\). Its multiplicity \(e\) is bounded by the \hyperref[BG-chap-weighted-wa8.-the-endpoint-with-g-vertical]{WA8} calculation on this morphism. Separable splitting preserves the orders by étale pullback. Here \(G=0\), giving \(eU(b)\in\mathbb Z\).

Conversely, at any prime of \(B_T\) the pulled degree has positive fraction at every dominating prime of \(W\), so
\[{\rm Supp}\,B_T\subseteq{\rm Supp}\,U.\tag{GE5}\label{formula:GE5}\]
Thus \(U=0\) at an actual prime of \(T\) implies zero order on \(A_V\) and, if trivial on \(L_1\), equality of \(P_B+\beta\) with \(A\) by \hyperref[formula:GE4]{(GE4)} of \hyperref[res:i9-twist]{Lemma~\ref*{res:i9-twist}}. A multiplicity can clear a nonzero fraction.
\end{proof}

\subsection{GE5. The marking in the smaller dimension}\label{BG-chap-generic-endpoint-ge5.-the-marking-in-the-smaller-dimension}

\begin{lemma}[The traces of the discriminant at the endpoint]\label{res:i9-discriminant}
For the marked extension \(\mathcal F/K\) of GE1--4, the discriminant and moduli part satisfy \hyperref[formula:GE6]{\textup{(GE6)}} with \(\mathbf D_T\ge U\) and \(\mathbf D_B\ge0\).
\end{lemma}
\begin{proof}
Apply \hyperref[formula:B8]{(B8)} to the extension \(\mathcal F/K\), writing \[\begin{gathered}
  K_{\rm can}+\mathbf D+\mathbf M=0,\qquad
  1-\mathbf D(v)=\min_{w|_K=a v}\frac{A_{\mathcal F}(w)}{a},\quad a>0,\\
  q\mathbf M\ \text{Cartier and generated on a higher model}.
 \end{gathered}\tag{GE6}\label{formula:GE6}\]
Here \(K_{\rm can}\) denotes compatible canonical frames. Use the proof of the bounded generic lemma of Complements \hyperref[BG-chap-complements-a-generated-moduli-divisor-from-bounded-arithmetic-generic-pairs]{§I.5.8} with \(L_0=0\). Localizing the bounded marked morphism \(f:C_0\to B\) at \(\eta_B\) gives bounded equations and ordered horizontal components over exactly \(K\) by \hyperref[BG-chap-generic-endpoint-ge2.-two-subfields-and-the-stein-contraction]{GE2}. The trace is effective lc. Dividing the absolute tensor first by a frame of \(L_1/k\), then by one of \(K/L_1\), in power \(n\), gives the same relative generator as division by their determinant frame of \(K/k\). Thus this presentation supplies \hyperref[formula:B10]{(B10)}--\hyperref[formula:B11]{(B11)}, and \hyperref[formula:B12]{(B12)} uses only the marked extension with this scalar, as in \hyperref[BG-chap-horizontal-base-ha6.-bounding-the-base-of-constants]{HA6}. The original generic fibre of \(h\) need only be birational to it. Resolution over each DVR gives attainment.

Testing a prime of \(W\) over each base prime with full multiplicity gives \(\mathbf D_T\ge U\) by \hyperref[formula:NE4]{(NE4)}. Likewise above each prime of \(B\) a dominating prime of \(C_0\) has discrepancy at most one and positive integral multiplicity, giving \(\mathbf D_B\ge0\). The latter orders are trivial on \(L_1\), divisorial also over \(k\) by the transcendence degree formula. Compute them by spreading over a smooth base open with its top frame and localizing, also on the product below.
\end{proof}

We construct a new marked field \(\mathcal F_*\), with a test variety \(X\), bounded effective generic presentation \(B_*\) over \(L_1\), ample degree \(A_*\), fraction \(U_*=\{A_*\}\), and marking \(\Gamma\). Write \(r=\dim W-\dim T\).

\begin{lemma}[The residue norm in relative dimension one]\label{res:i9-norm}
For \(r=1\) in \hyperref[BG-chap-generic-endpoint-ge1.-input-data]{GE1}, \(M=k(S)\) is separable of degree \(l\le2\) over \(K\). The residue norm realizes \(\mathbf D\) at every order with principal index \(nl\). Thus take \[
       \mathcal F_*=K,\quad X=T,\quad B_*=B,\qquad
                 A_*=A,\quad U_*=U,\quad \Gamma=\mathbf D .
\]
\end{lemma}
\begin{proof}
The regular arithmetic generic curve of \(h\) has constants \(K\) and dualizing degree \(2g-2\). Its effective anticanonical marking contains the point of \(S\), so \(M=k(S)\) has degree \(1\le l=[M:K]\le2\), hence is separable over \(K\). Apply \hyperref[formula:J9]{(J9)} and \hyperref[formula:J16]{(J16)} with constants \(M\), using \hyperref[formula:GE6]{(GE6)} and taking the cutoff above the enlarged splitting degree. For each normalized order \(v'\) of \(M\) above \(v\) of multiplicity \(e\),
\[
                       A_S(v')=e(1-\mathbf D(v)).
\] Indeed the extension is finite, so the specified branch itself is the sole normalized order in its residue test. Write the residue tensor as \(z\,\sigma^{\otimes n}\) for a top form \(\sigma\) of \(K/k\). The tame DVR formula of Complements \hyperref[BG-chap-complements-matching-the-marked-divisor-and-descent]{§I.5.8.3} gives \[
                  v'(z)=-ne\bigl(\mathbf D(v)+v(\sigma)\bigr).
\] Thus \({\rm Norm}_{M/K}(z)\,\sigma^{\otimes nl}\) realizes \(\mathbf D\) at every order. Indeed summing with residue degrees counts total multiplicity \(l\) by length in the finite free normalization of each DVR. This gives an ordinary principal marking of index \(nl\) also for \(l=1\) with further fractional horizontal marking.
\end{proof}

\begin{proposition}[A principal marking in smaller dimension]\label{res:i9-marking}
With the data of \hyperref[BG-chap-generic-endpoint-ge1.-input-data]{GE1} and \hyperref[formula:GE6]{(GE6)}, the smaller test can be chosen with effective lc marking \(\Gamma_X\ge U_*\) and bounded marked generic presentation over \(L_1\). Use \(X=T\) for \(r=1\) and \(X=T\times\mathbb P^1\) with bounded index \(4q\) for \(r\ge2\). In both cases \(\dim X<m\) and \(\lfloor A_*\rfloor\) preserves the cohomology of \(\lfloor A\rfloor\).
\end{proposition}
\begin{proof}
For \(r=1\) use \hyperref[res:i9-norm]{Lemma~\ref*{res:i9-norm}}. For \(r\ge2\) use \[
     \mathcal F_*=K(z),\qquad X=T\times\mathbb P^1,\qquad
                       B_*=B\times_{L_1}\mathbb P^1_{L_1}.
\] Let \(\pi\) drop the line. Apply \hyperref[formula:J7]{(J7)} to \hyperref[formula:GE6]{(GE6)} of \hyperref[res:i9-discriminant]{Lemma~\ref*{res:i9-discriminant}} with \(s=\dim T\) and bounded multiple \(q\ge2s\), so \(s/q+\lambda<1\) for \(\lambda=(2-s/q)/4\). Use the same binary divisor, four constant sections and rational expression on all models. Put \[\begin{aligned}
        \Gamma&=\pi^*\mathbf D+J_b/q+\lambda\sum_{j=1}^4 H_j,\\
        A_*&=\pi^*A+c_0 H_1,\qquad
        U_*=\pi^*U+c_0 H_1 ,
 \end{aligned}\tag{GE7}\label{formula:GE7}\]
Fix rational \(0<c_0<\lambda\) once for each \(s,q\). By \hyperref[formula:J7]{(J7)} the product traces give an lc marking of principal index \(4q\) with \(\Gamma_X\ge U_*\). Above a prime of \(B\) its product order reads exactly \(\mathbf D_B\), since the generating sections have no common zero on the descent model. At primes dominating \(B\) only the effective line terms contribute. Hence the trace on \(B_*\) is effective. As in Positive adjoint tests \hyperref[BG-chap-vanishing-alt-adding-a-line-while-decreasing-the-induction-parameter]{§I.6.18} (\hyperref[res:i6-product-orders]{Lemma~\ref*{res:i6-product-orders}}), in both cases
\[
 H^i(X,\lfloor A_*\rfloor)=H^i(T,\lfloor A\rfloor).
\]

\textbf{Common properties.} In either case \(\dim V\le\dim T\le\dim X<m\), and \(\mathcal F_*/L_1\) is regular with constants \(L_1\) over \(L\). Put \(\nu=nl\) or \(4q\), respectively. Divide the tensor by the \(\nu\)-th power of a top frame of \(L_1/k\) and localize on the big smooth open of \(B_*\), geometrically normal by \hyperref[BG-chap-weighted-generic-wg3.-a-bounded-morphism-and-the-two-open-identifications]{WG3} and product. Its inverse extends to a section of \(\omega_{B_*}^{[-\nu]}\) cutting the integral cycle \(\nu\Gamma_{B_*}\) in codimension one. As in \hyperref[BG-chap-dfield-endpoint-ne3.-keeping-all-orders-of-the-discriminant]{NE3}, the reflexive sheaf and its spaces of sections spread on bounded strata. Projectivizing these spaces bounds the tensor up to scalar and the marked cycles, with the \(1/\nu\)-grid. The component and resolution tests of Complements \hyperref[BG-chap-complements-a-finite-collection-of-compact-families]{§I.5.8.1} give bounded separable splitting and geometric lc from the horizontal discrepancies. On a point the cycle is empty.
\end{proof}

\subsection{GE6. The branch identity and effective model over the auxiliary base}\label{BG-chap-generic-endpoint-ge6.-the-branch-identity-and-effective-model-over-the-auxiliary-base}

\begin{lemma}[Attainment on every prescribed branch]\label{res:i9-branches}
For the marking of \hyperref[res:i9-marking]{Proposition~\ref*{res:i9-marking}}, at every normalized divisorial order \(v\) of \(K\),
\[\min_{u|_K=a v}A_\Gamma(u)/a=1-\mathbf D(v),\qquad a>0.\tag{GE8}\label{formula:GE8}\] The minima on each prescribed branch over \(L_1\) are attained with the original values \hyperref[formula:GE9]{(GE9)}.
\end{lemma}
\begin{proof}
Use the norm for \(\mathcal F_*=K\). For the product display \(v\) above moduli descent. If \(b_u\) is the discrepancy of the reduced product fibre at this DVR, the discrepancy before the binary and constant additions is \(b_u+a(1-\mathbf D(v))\). By Complements \S\ref{rev:binary} the additions subtract at most \((s/q+\lambda)b_u\), since the same sections still generate there. The product order gives equality.

For every normalized \(v_1\) on \(L_1\) restricting to \(e_1v_0\) on \(L\),
\[\min_{u|_{L_1}=jv_1}A_\Gamma(u)/j=e_1\tau(v_0),\qquad j>0.\tag{GE9}\label{formula:GE9}\]
Indeed nontrivial restrictions are divisorial up to scaling by residue transcendence degree. For \(v\) on \(K\) restricting to \(b v_1\), the minimum through \(v\) in \hyperref[formula:TT1]{(TT1)} is \((1-\mathbf D(v))/b\) by \hyperref[formula:GE6]{(GE6)}, since the multiplicities multiply. The attaining order of \hyperref[formula:TT1]{(TT1)} selects a minimizing \(v\). By \hyperref[formula:GE8]{(GE8)} the same value through each \(v\) is attained in the new field. This proves \hyperref[formula:GE9]{(GE9)} on the specified branch. The tests are empty for \(L_1=k\).
\end{proof}

\begin{lemma}[An effective model over the auxiliary base]\label{res:i9-aux-model}
The principal marking of \hyperref[res:i9-marking]{Proposition~\ref*{res:i9-marking}} admits an actual projective model over \(V_1\) of klt type with effective trace dominating a positive multiple of \(A_V\).
\end{lemma}
\begin{proof}
In this argument \(A_V\) is pulled back as a rational Cartier divisor wherever the map to \(V\) is regular. On \(X\) use its trace. By \hyperref[formula:GE3]{(GE3)}, \hyperref[formula:GE5]{(GE5)} and \(\Gamma_X\ge U_*\), that trace is dominated by a multiple of \(\Gamma_X\). The assertion for a product follows by testing its actual primes over \(T\) and those dominating \(T\).

For every prime \(v_1\) of \(V_1\) choose a prime \(w\) on the old \(Y^\circ\) dominating it. Write \(w|_K=a v\). The old domination with constant \(c'>0\) gives \[
            \mathbf D(v)\ \ge\ 1-\frac{A_{\mathcal F}(w)}{a}
              \ \ge\ 1-\frac1a+c'v(A_V)
              \ \ge\ c'v(A_V).
\] Thus \(v\), or its product with the line, prolongs \(v_1\) to \(u\) with \(\Gamma(u)\ge c'u(A_V)\). Take a smooth projective graph \(p:R\to X,\ g:R\to V_1\) displaying such an order whenever no strict prime of \(X\) dominates \(v_1\). Only finitely many choices are needed since every such \(v_1\) is dominated by an exceptional prime on a first graph by the DVR test. Resolve the signed trace \(\Psi\), exceptional locus and \(J=g^*A_V\) to SNC, including in \(J\) the finite pullback to \(V_1\).

Resolve also the graph to a projective spread of \(B_*\) above a dense base open, obtained from its projective equations and normalization. Thus \(R\) maps on the generic fibre to \(B_*\). For individually small rational \(c_2>0\) with \(c_2J<1\) coefficientwise put \[
                   \Lambda=\max(\Psi,c_2J),\qquad N=\Lambda-\Psi .
\] Then \(\Lambda\) is effective log smooth lc and \(N\ge0\), vanishing on old primes of \(X\) and on at least one component above every prime of \(V_1\) by the chosen bounds. On the generic fibre \(N\) is exceptional over \(B_*\), since \(J=0\) there and the trace is effective at all strict primes of \(B_*\). This supplies the horizontal test even where \(X\dashrightarrow V_1\) is indeterminate.

Use the two estimates in the proof of \hyperref[res:i6-fixed-divisor]{Lemma~\ref*{res:i6-fixed-divisor}} for \(N+\epsilon H\) over \(V_1\), \(H\) ample Cartier. The horizontal estimate \(N-O(\epsilon)\) follows over the spread of \(B_*\) on a dense open. The vertical estimate uses the components outside \(N\) and connectedness, since \(g\) is a contraction by the field condition. For a point use just the birational estimate over \(B_*\).

Put \(I=\lfloor\Lambda\rfloor\) and choose \(H\) with \(H+I\) ample. Lower \(\Lambda\) by \(\epsilon I\) and add a diluted member of \(\epsilon(H+I)\) preserving klt. Since \(K_R+\Psi\sim_{\mathbb Q}0\), the resulting adjoint represents \(N+\epsilon H\). For small rational \(\epsilon>0\) apply the big-adjoint case of A over \(V_1\). The birational ample model extracts nothing and contracts every component of \(N\), since a surviving prime admits a relative member avoiding it by generation and the exceptional graph error, contrary to the fixed lower bound. The semiample contraction from the klt model is crepant for its pushed adjoint. Thus the image is of klt type. Every surviving prime has \(\Psi=\Lambda\ge c_2J\), giving the required effective trace of the original principal marking.
\end{proof}

\subsection{GE7. Converting the rounded degree and checking the bounded open}\label{BG-chap-generic-endpoint-ge7.-converting-the-rounded-degree-and-checking-the-bounded-open}

We use unified notation in the two cases. In relative dimension one set \(B_X=B_T\), \(P_*=P_B\) and \(\beta_*=\beta\). In the product case set \[
       B_X=\pi^*B_T,\qquad P_*=\pi^*P_B+c_0H_1,\qquad \beta_*=\pi^*\beta .
\] Put \(O_X=X\setminus{\rm Supp}\,B_X\). On generic graphs over \(L_1\), \hyperref[formula:GE4]{(GE4)} gives
\[0\le P_*+\beta_*-(A_*+tB_X)\le cB_X .\tag{GE10}\label{formula:GE10}\]
The open \(O_{X,g}\) embeds in \(B_*\) by \hyperref[BG-chap-generic-endpoint-ge2.-two-subfields-and-the-stein-contraction]{GE2} and product. We have \(0\le\overline A_V\le c_1\overline B_X\) on graphs and \({\rm Supp}\,B_X\subseteq{\rm Supp}\,U_*\) by \hyperref[formula:GE5]{(GE5)}. On \(O_{X,g}\) the fractions \(U_*\) have bounded denominators by \hyperref[res:i9-multiplicity]{Lemma~\ref*{res:i9-multiplicity}} in \hyperref[BG-chap-generic-endpoint-ge4.-multiplicities-on-the-bounded-open]{GE4}, including the fixed \(c_0\) in the product case. Their support closes inside the bounded support of \(\Gamma_{B_*}\) by \(U_*\le\Gamma_X\) on the common open.

\begin{lemma}[Rounded adjoints on the smaller model]\label{res:i9-rounding}
For \(X,A_*,\Gamma\) of \hyperref[res:i9-marking]{Proposition~\ref*{res:i9-marking}} there is a small model \(\mu:X^\prime\to X\) and, for individually small rational \(\delta>0\), an ample \(H_\delta\) with \hyperref[formula:GE12]{(GE12)} and klt domination of its correction. The rounded adjoint has derived image \(\mathcal O_X(\lfloor A_*\rfloor)\). The first equality of \hyperref[formula:GE13]{(GE13)} holds at every unmarked prime \(w\) of \(X^\prime\), whether horizontal or vertical. At such a prime the second holds if \(w\) is trivial on \(L_1\).
\end{lemma}
\begin{proof}
Use \hyperref[BG-chap-dfield-endpoint-ne4.-a-small-model-for-the-rounded-base]{NE4}. Its hypotheses for the smaller-base small model need only \(h,W,\Sigma,G\) and the witness in \hyperref[formula:GE1]{(GE1)}. In the product case take the product of that small model with the line. Write \(\mu:X'\to X\) for the result, \(U'=\{\mu^*A_*\}\), \(\Gamma'\) for the strict principal marking. Then \((X',U')\) is klt, \(-(K_{X'}+U')\) is rational Cartier ample over \(X\), and \[
             R\mu_*\mathcal O_{X'}(\lfloor\mu^*A_*\rfloor)
                           =\mathcal O_X(\lfloor A_*\rfloor) .
\] For the product use a log resolution times the line with one extra constant section of coefficient \(c_0<1\), and relative ampleness under base change. The product direct image follows by flat base change, since the added section disappears on taking floors and polynomial extension preserves the divisorial sheaf. Set \[\begin{aligned}
           M&=\Gamma'-U'\ge0,\qquad M\sim_{\mathbb Q}-(K_{X'}+U'),\\
           A_\delta&=\mu^*A_*+\delta M,\qquad
                    H_\delta=A_\delta-(K_{X'}+\Gamma')
 \end{aligned}\tag{GE11}\label{formula:GE11}\] for individually small rational \(0<\delta<1\). These degrees are rational Cartier, and \(A_\delta,H_\delta\) are ample by relative ampleness. The marking \(\Gamma'\) is effective lc in the same principal frame by smallness. On every prime \[\begin{gathered}
       \{A_\delta\}=U'+\delta M<1,\qquad
            D_\delta=\lceil H_\delta\rceil-H_\delta=(1-\delta)M,\\
       \Gamma'-D_\delta=U'+\delta M,\qquad
        K_{X'}+\lceil H_\delta\rceil=\lfloor\mu^*A_*\rfloor .
 \end{gathered}\tag{GE12}\label{formula:GE12}\]

Indeed \(M\le\Gamma'\le1\) coefficientwise. The klt interpolation \((1-\delta)\Gamma'+\delta U'\) dominates \(D_\delta\). The difference \(\Gamma'-D_\delta\) vanishes exactly at unmarked primes \(w\) of \(X'\). Each is an actual prime of \(X\) with \(U_*(w)=0\), hence meets \(O_X\) by \hyperref[formula:GE5]{(GE5)}. Therefore by \hyperref[formula:GE3]{(GE3)} and \hyperref[formula:GE10]{(GE10)},
\[w(A_V)=0,\qquad
 (P_*+\beta_*)(w)=A_*(w)\quad(w\text{ trivial on }L_1).\tag{GE13}\label{formula:GE13}\]
The first equality includes vertical primes. In the second \(w\) is also an actual prime of \(B_*\).
\end{proof}

\subsection{GE8. A bounded comparison for the smaller test}\label{BG-chap-generic-endpoint-ge8.-a-bounded-comparison-for-the-smaller-test}

\begin{proposition}[Descent of the generic endpoint test]\label{res:i9-generic-endpoint}
Under \hyperref[BG-chap-generic-endpoint-ge1.-input-data]{GE1}, vanishing for \(\lfloor A\rfloor\) on \(T\) reduces to the rounded test of \hyperref[res:i9-rounding]{Lemma~\ref*{res:i9-rounding}} with the full branch and comparison data over the same auxiliary base. The test dimension is \(m-1\) for \(r=1\) and \(m-r+1<m\) for \(r\ge2\).
\end{proposition}
\begin{proof}
For \hyperref[BG-chap-small-spread-sp1.-statement]{SP1--6} take \(D\to B\) the bounded normalized graph in \hyperref[BG-chap-generic-endpoint-ge4.-multiplicities-on-the-bounded-open]{GE4}. By \hyperref[BG-chap-weighted-generic-wg3.-a-bounded-morphism-and-the-two-open-identifications]{WG3} over \(O_g\) its trace is effective with \(S^+\) rational Cartier relatively ample and klt subtraction.

In the product case apply the same test to \(D\times\mathbb P^1\to B_*\), using the pulled \(S^+\) and adding four distinct constant sections with coefficient \(1/2\) to the pulled signed marking of \(D\). This gives a bounded signed principal marking with exponent \({\rm lcm}(n,2)\), with klt subtraction over \(O_{X,g}=O_g\times\mathbb P^1\) by the product resolution. This marking witnesses \hyperref[formula:SP1]{(SP1)} only. The product has dimension \(m-\dim V+1\le m+1\). On its resolution the fixed boundary in \hyperref[formula:SP3]{(SP3)} is big over the birational base and every lc centre has dimension at most \(m\), so \hyperref[BG-chap-small-spread-sp2.-detecting-a-cartier-multiple-on-the-total-space]{SP2} uses (GM0) only through \(m\). The marking of the test in \hyperref[formula:GE7]{(GE7)} remains \(\Gamma\). The contraction test in \hyperref[formula:SP1]{(SP1)} follows from normality of \(B\) and regularity of \(\mathcal F/K\), and persists by flat base change to the product.

Use for \(J\) in \hyperref[BG-chap-weighted-generic-wg4.-a-bounded-extension-across-the-omitted-set]{WG4} the closure in \(B_*\) of \[
                (\Gamma_X-U_*)|_{O_{X,g}}
\] using zero coefficients at omitted primes. \hyperref[BG-chap-generic-endpoint-ge5.-the-marking-in-the-smaller-dimension]{GE5--7} give bounded support, bounded separable splitting and a finite coefficient set. Over the open, \(\mu\) localizes to the small ample model by relative ampleness of \(M\) and the divisible prime tests. \hyperref[BG-chap-small-spread-sp6.-generic-fields-and-a-signed-compactification]{SP6} gives the bounded grade \(l\) of \hyperref[formula:SP2]{(SP2)} over the actual field.

In \hyperref[BG-chap-weighted-generic-wg4.-a-bounded-extension-across-the-omitted-set]{WG4--5} substitute \(B_*,P_*,\beta_*,A_*,B_X\) with \hyperref[formula:GE10]{(GE10)}, \(y=1,\ U=M,\ \eta=\delta\). Indeed \(M\) is the relatively ample strict transform of \(\Gamma_X-U_*\), giving equality in \hyperref[formula:WG8]{(WG8)}. The rational tautological degree \(L_*\) from grade \(l\) agrees with \(M\) over \(O_{X,g}\). Thus \hyperref[formula:WG9]{(WG9)} gives
\[A_\delta\le P_*+\delta L_*+\beta_*\tag{GE14}\label{formula:GE14}\]
on the full generic graph with equality over \(O_{X,g}\). Take \(\delta\) sufficiently small for \hyperref[formula:WG7]{(WG7)}, \hyperref[formula:WG9]{(WG9)} and \hyperref[BG-chap-generic-endpoint-ge7.-converting-the-rounded-degree-and-checking-the-bounded-open]{GE7} simultaneously.

Apply \hyperref[BG-chap-weighted-generic-wg5.-signed-saturation-with-the-twist]{WG5} with no specified decreases. Since \(\Gamma_{B_*}\ge0\), the signed negative part is exceptional over \(B_*\), hence zero at the horizontal primes of \hyperref[formula:GE13]{(GE13)}. We obtain a bounded effective generic presentation with semiample \(P'\) in the required span and
\[P'+\beta_*\ge A_\delta,\qquad
 (P'+\beta_*)(w)=A_\delta(w)
 \quad(\Gamma'(w)=0,\ w\text{ trivial on }L_1).\tag{GE15}\label{formula:GE15}\]
The twist remains geometrically algebraically trivial on a bounded smooth resolution. If \(B_*\) is a point take \(P'=0\) there without blowup or saturation. For \(K=L_1\) in the product case \(B_*\) is still a line.

Change both sides of \hyperref[formula:GE15]{(GE15)} by \(-(K_{X'}+\Gamma')\) on the generic field. The lower degree becomes \(H_\delta\) and the upper generated classes are unchanged. Thus \hyperref[formula:GE9]{(GE9)}, the model of \hyperref[BG-chap-generic-endpoint-ge6.-the-branch-identity-and-effective-model-over-the-auxiliary-base]{GE6}, \hyperref[formula:GE12]{(GE12)}--\hyperref[formula:GE13]{(GE13)} and \hyperref[formula:GE15]{(GE15)} give \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1} and \hyperref[formula:TT10]{(TT10)} with \(B=\Gamma'-D_\delta\). On a dlt modification as in \hyperref[BG-chap-weighted-wa1.-the-assertion-and-the-induction]{WA1} every new prime has marking one and correction strictly below one. A small floor lowering gives klt domination, and \hyperref[formula:V1]{(V1)} with Vanishing \hyperref[BG-chap-vanishing-changing-a-big-test-on-a-klt-calabiyau-boundary]{§I.3.8} preserves ceiling cohomology without adding equality tests.

The smaller-dimensional assertion therefore gives \(H^i(T,\lfloor A\rfloor)=0\) for \(i>0\). The norm for \(r=1\) ensures strict dimension decrease. All cutoffs concern the bounded diagrams, principal indices and earlier uniform inputs, independently of tested periods, heights and comparison constants.
\end{proof}

\topic{27--34}{The induction on test dimension}
\subsection{WD1. Statement of the implication}\label{BG-chap-induction-wd1.-statement-of-the-implication}\label{BG-chap-induction}

\begin{proposition}[The implication for absolute vanishing]\label{res:i9-vanishing}
Let \(d\ge3\). Use \hyperref[BG-chap-vanishing-inputs-and-claims]{§I.3.1} with its resolution, program, depth and restriction inputs, \hyperref[formula:V1]{(V1)}, relative D of Vanishing §§\hyperref[BG-chap-vanishing-rounded-comparison-before-relative-vanishing]{I.3.2}--\hyperref[BG-chap-vanishing-relative-d-and-both-signs]{I.3.5} over positive-dimensional bases including the nef case \hyperref[formula:V4]{(V4)}, and all degrees of absolute D in smaller dimensions. Use lower B and C including the local complement in \hyperref[BG-chap-fibre-g6.-an-lc-marking-on-the-bare-ample-model]{G6}. In dimension \(d\) use the \hyperref[BG-transfer-complement]{transferred completion} of index \(n=n(d,\{1\})\), the arithmetic estimates in \hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{§I.6.1} and \hyperref[BG-chap-poles-p3.-actual-field-consequences]{P3}, and the bounded generic formula \hyperref[formula:B8]{(B8)} with the stated effective models. The diagram arguments use \hyperref[BG-chap-guide-external-results-and-their-scope]{the indicated characteristic-zero, height and lifting inputs}, including (GM0) in the range of \hyperref[BG-chap-entry-ec3.-application-and-field-range]{EC3}.
Under these inputs there is a finite cutoff depending only on \(d\) and the preceding dimension-only cutoffs such that for every algebraically closed \(k\) of characteristic \(p\) above that cutoff, every normal integral projective Fano type \(d\)-fold \(X/k\), every effective rational klt boundary \(\Delta\), and every integral rational Cartier Weil divisor \(D_X\) with \[
                    D_X-(K_X+\Delta)\quad\text{nef and big},
\] one has \[H^i(X,\mathcal O_X(D_X))=0\qquad(i>0).\tag{WD1}\label{formula:WD1}\]\prooflater{i9-vanishing}
\end{proposition}

\subsection{WD2. An auxiliary induction statement}\label{BG-chap-induction-wd2.-an-auxiliary-induction-statement}

\begin{proposition}[Vanishing with an auxiliary base]\label{res:i9-auxiliary}
In dimension \(m<d\) take \hyperref[formula:WA1]{(WA1)} of \hyperref[BG-chap-weighted]{Weighted tests} with its klt domination and a fixed index \(n_0\) for the effective lc marking \(\Sigma\). We state the alternative to the absolute comparison \hyperref[formula:WA2]{(WA2)}. The notation below is for one application only.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Use \(V,A_V,\tau,q,b\) with all hypotheses of \hyperref[BG-chap-dfield-base-tower-bt1.-hypotheses]{BT1}, \(\dim V\le m\), and set \(L=k(V)\). In particular \(A_V\) is effective ample rational Cartier, zero on a point. Keep both the positive order and replacement test at zeros of \(\tau\), requiring \(bA_V\) integral only at actual base primes of positive threshold.
\item
  The field \(k(Y)\) contains \(L\), with finite separable algebraic constants \(L_1/L\) of bounded degree and \(k(Y)/L_1\) regular. For every normalized divisorial order \(v_1\) of \(L_1\) over \(ev\) on \(L\) require the \textbf{attained} equality \[\min_{w|_{L_1}=a v_1}\frac{A_{Y,\Sigma}(w)}{a}
                                 = e\tau(v),\qquad a>0 .\tag{WD2}\label{formula:WD2}\] Use an actual projective model \(Y^\circ\) over the normalization \(V_1\) of \(V\) in \(L_1\), of klt type, with effective trace of the same marking dominating a positive multiple of the pullback of \(A_V\). The multiple can be arbitrarily small. No morphism to \(V_1\) is required from the testing variety \(Y\).
\item
  Use the bounded actual effective generic presentation of \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1} over \(L_1\), with the same geometric, principal and generated-class hypotheses. On common generic graphs require \(P+\gamma\ge H\) as in \hyperref[formula:TT2]{(TT2)}, allowing a geometrically algebraically trivial rational twist on a bounded smooth resolution. For every actual prime \(w\) of \(Y\) with \(G=\Sigma-(\lceil H\rceil-H)\) zero require
\[w(A_V)=0,\qquad (P+\gamma)(w)=H(w)\quad\text{if }w|_{L_1}=0.\tag{WD3}\label{formula:WD3}\]
These are \hyperref[formula:TT10]{(TT10)}, including the first equality at vertical primes and both tests at positively marked primes whenever applicable.
\end{enumerate}
Then \hyperref[formula:WA3]{(WA3)} holds under these assumptions or the absolute comparison \hyperref[formula:WA2]{(WA2)}, for sufficiently large \(p\) in terms of the prescribed bounds.\prooflater{i9-auxiliary}
\end{proposition}

First use \hyperref[res:i9-absolute]{Proposition~\ref*{res:i9-absolute}} of \hyperref[BG-chap-weighted-wa1.-the-assertion-and-the-induction]{WA1--9} for \hyperref[formula:WA2]{(WA2)} in all \(m<d\), by its own induction on \(m\). For the alternative induct lexicographically on \((m,\dim V)\), simultaneously for all prescribed bounds. The assertion at \(m=0\) is immediate. A point auxiliary base still allows \(\gamma\), with empty branch tests. As in \hyperref[BG-chap-weighted-wa1.-the-assertion-and-the-induction]{WA1} pass to a rationally factorial dlt model by \hyperref[formula:V1]{(V1)} and Vanishing \hyperref[BG-chap-vanishing-changing-a-big-test-on-a-klt-calabiyau-boundary]{§I.3.8}. Generic pullback comparisons persist and every new prime has \(G>0\). Retain \(Y^\circ\).

\subsection{WD3. Obtaining the starting prime}\label{BG-chap-induction-wd3.-obtaining-the-starting-prime}

\begin{lemma}[Choice of a horizontal floor or absolute comparison]\label{res:i9-start}
Under the generic hypotheses of \hyperref[res:i9-auxiliary]{Proposition~\ref*{res:i9-auxiliary}}, one obtains a specified horizontal floor after at most one strict decrease of the base dimension, or an exact absolute comparison in the klt case. The point base allows a twist.
\end{lemma}
\begin{proof}
Apply \hyperref[BG-chap-dfield-tower-comparison-tt9.-equalities-at-tight-fractional-primes]{TT9--10} with \(Q=H,\ B=G\). Indeed \(0\le G\le\Sigma\) contains every floor since \(\lceil H\rceil-H<1\). If a horizontal zero exists, select a horizontal floor \(S\) on the bounded signed generic resolution and display it by \hyperref[BG-chap-induction-wd2.-an-auxiliary-induction-statement]{WD2}. Otherwise the generic marking is geometrically klt. If \(\tau\) has a zero, \hyperref[BG-chap-dfield-tower-comparison-tt3.-the-branch-calculation-on-changing-the-base]{TT3--9} preserves the test and \hyperref[formula:WD2]{(WD2)}--\hyperref[formula:WD3]{(WD3)}, including fractional primes, while decreasing \(\dim V\). Attainment gives a zero prolongation of the \hyperref[BG-chap-dfield-base-tower-bt2.-selecting-one-order]{BT2} minimizer horizontal over the new base. If neither zero exists, \hyperref[formula:WD2]{(WD2)} gives klt everywhere. Use \hyperref[BG-chap-dfield-tower-comparison-tt10.-locating-a-horizontal-zero-or-obtaining-the-terminal-comparison]{TT10} for the exact bounded absolute comparison and apply \hyperref[BG-chap-weighted-wa1.-the-assertion-and-the-induction]{WA1}. This uses translation and vertical adjustment for a twist, even over a point.
\end{proof}

\subsection{WD4. Positive jumps and ties in the generic comparison}\label{BG-chap-induction-wd4.-positive-jumps-and-ties-in-the-generic-comparison}

\begin{lemma}[Vanishing across generic birational jumps]\label{res:i9-propagation}
With the specified horizontal floor of \hyperref[res:i9-start]{Lemma~\ref*{res:i9-start}}, assume \hyperref[res:i9-auxiliary]{Proposition~\ref*{res:i9-auxiliary}} in dimension \(m-1\). Then vanishing propagates back through each birational jump and its ties, with the common twist in the generic comparisons.
\end{lemma}
\begin{proof}
Use just the weight choice and program of \hyperref[BG-chap-weighted-wa2.-weights-on-the-entire-positive-difference]{WA2}, without assuming the absolute inequality \hyperref[formula:WA2]{(WA2)}. Run it with \(S\) and weights on all remaining components of \(G\). \hyperref[BG-chap-weighted-generic-wg1.-scope-and-the-first-comparison]{WG1} verifies the use of \hyperref[BG-chap-weighted-wa1.-the-assertion-and-the-induction]{WA1--3} with \hyperref[formula:WD3]{(WD3)}, including the bound on \(x\) and \hyperref[formula:WA4]{(WA4)}. Before ties at a jump, \hyperref[formula:WG2]{(WG2)} gives
\[0\le\overline{A_V}\le c\overline{B_W}\tag{WD4}\label{formula:WD4}\]
on graphs, with all zero orders meeting the inverse image of \(O\) horizontal. In fact a vertical zero restricts to a branch over some \(v\) with \(\tau(v)=0\) by \hyperref[formula:WD2]{(WD2)}. It has positive order on \(A_V\) by \hyperref[formula:BT1]{(BT1)}, contradicting \hyperref[formula:WD4]{(WD4)} at a centre meeting the open.

At a birational jump use \hyperref[BG-chap-weighted-generic-wg1.-scope-and-the-first-comparison]{WG1--5} and \hyperref[BG-chap-dfield-interior-gi1.-scope-and-the-open-over-the-original-field]{GI1--4} in \hyperref[BG-chap-weighted-wa3.-a-single-open-at-a-jump]{WA3--7}. The comparisons of \hyperref[formula:WA7]{(WA7)} now hold on generic graphs with the common twist. By \hyperref[formula:GI4]{(GI4)} the ascending filtration of \hyperref[formula:WA13]{(WA13)} has nonzero ordinary quotients only at specified horizontal orders on the bounded generic resolution. The two ambient higher images vanish, so these are the only cohomological tests. For each, \hyperref[BG-chap-dfield-interior-gi4.-the-restrictions-required-in-the-next-state]{GI4} applies \hyperref[formula:TT11]{(TT11)} with \(c=1\) to \hyperref[formula:GI5]{(GI5)}, giving all three items of \hyperref[BG-chap-induction-wd2.-an-auxiliary-induction-statement]{WD2} for \hyperref[formula:WA17]{(WA17)}, including the prescribed branches in \hyperref[formula:WD2]{(WD2)} and both equalities in \hyperref[formula:WD3]{(WD3)}.

Apply induction in dimension \(m-1\). Thus \hyperref[BG-chap-weighted-wa7.-the-two-ambient-degrees-and-the-next-comparison]{WA7} propagates vanishing across the jump. Returning from larger \(x\), use \hyperref[formula:V1]{(V1)} through the ties for the right-hand ceiling of the common descending support on each model. At a positive jump add \(S\) only on the model preceding the ties, as in \hyperref[BG-chap-weighted-wa2.-weights-on-the-entire-positive-difference]{WA2}.
\end{proof}

\subsection{WD5. A strictly smaller endpoint}\label{BG-chap-induction-wd5.-a-strictly-smaller-endpoint}

\begin{proof}[Proof of {\hyperref[res:i9-auxiliary]{Proposition~\ref*{res:i9-auxiliary}}}]\phantomsection\label{prf:i9-auxiliary}
After \hyperref[res:i9-start]{Lemma~\ref*{res:i9-start}} and \hyperref[res:i9-propagation]{Lemma~\ref*{res:i9-propagation}}, use \hyperref[BG-chap-weighted-wa8.-the-endpoint-with-g-vertical]{WA8} through \hyperref[formula:WA19]{(WA19)}. This part uses the preceding nef interval, \hyperref[formula:J4]{(J4)}--\hyperref[formula:J5]{(J5)} and relative or lower vanishing only. In particular the nonzero ordinary image forces the fraction in \hyperref[formula:WA18]{(WA18)} to be vertical before the shifted comparison is used. A point or zero ordinary image is already settled. Otherwise write \(T\) for the support image, \(A\) for its unshifted degree and \(r=m-\dim T\). The surviving \(S\) jumps and is horizontal over both \(T\) and the auxiliary base, so \hyperref[formula:GE1]{(GE1)} applies by \hyperref[BG-chap-induction-wd4.-positive-jumps-and-ties-in-the-generic-comparison]{WD4}.

In \hyperref[BG-chap-generic-endpoint-ge1.-input-data]{GE1--8}, \hyperref[BG-chap-generic-endpoint-ge2.-two-subfields-and-the-stein-contraction]{GE2--4} descend the twist using the shifted comparison of \hyperref[formula:WA7]{(WA7)}, retaining the unshifted fraction for \hyperref[BG-chap-dfield-endpoint-ne4.-a-small-model-for-the-rounded-base]{NE4}. For \(r=1\) the norm in \hyperref[BG-chap-generic-endpoint-ge5.-the-marking-in-the-smaller-dimension]{GE5} realizes the discriminant at every order on \(k(T)\), with index \(ln_0,\ l\le2\), giving dimension \(m-1\). For \(r\ge2\) the binary construction \hyperref[formula:GE7]{(GE7)} preserves floor cohomology and realizes the normalized thresholds by \hyperref[formula:GE8]{(GE8)}, giving dimension \(m-r+1<m\).

In either case \hyperref[formula:GE9]{(GE9)} gives \hyperref[formula:WD2]{(WD2)} with attainment on each branch by \hyperref[res:i9-branches]{Lemma~\ref*{res:i9-branches}}. \hyperref[res:i9-aux-model]{Lemma~\ref*{res:i9-aux-model}} in \hyperref[BG-chap-generic-endpoint-ge6.-the-branch-identity-and-effective-model-over-the-auxiliary-base]{GE6} supplies the effective auxiliary model, and \hyperref[BG-chap-generic-endpoint-ge7.-converting-the-rounded-degree-and-checking-the-bounded-open]{GE7--8} give \hyperref[formula:WA1]{(WA1)} and \hyperref[formula:WD3]{(WD3)}, with the required cohomology by \hyperref[formula:GE12]{(GE12)} and the small-model identity. Apply induction in the smaller dimension supplied by \hyperref[res:i9-generic-endpoint]{Proposition~\ref*{res:i9-generic-endpoint}}. Together with \hyperref[BG-chap-induction-wd4.-positive-jumps-and-ties-in-the-generic-comparison]{WD4} and the finite ordered comparisons this proves the auxiliary claim.
\end{proof}

\subsection{WD6. Entering the auxiliary statement from a Fano type variety}\label{BG-chap-induction-wd6.-entering-the-auxiliary-statement-from-a-fano-type-variety}

\begin{proof}[Proof of {\hyperref[res:i9-vanishing]{Proposition~\ref*{res:i9-vanishing}}}]\phantomsection\label{prf:i9-vanishing}
Return to dimension \(d\). Vanishing §§\hyperref[BG-chap-vanishing-rounded-comparison-before-relative-vanishing]{I.3.2}--\hyperref[BG-chap-vanishing-absolute-endpoints-and-the-strict-threshold-branch]{I.3.6} transport the actual Weil degree, settle negative Mori ends over positive-dimensional bases by \hyperref[formula:V5]{(V5)} with zero ordinary image, and handle non-lc rational completions. With the fixed-index completion, §§\hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{I.3.7}, \hyperref[BG-chap-vanishing-a-relative-projection-inequality]{I.5.9}--\hyperref[BG-chap-vanishing-descent-to-a-mori-base-with-a-prescribed-fractional-correction]{I.5.10}, and \hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{I.6.1}--\hyperref[BG-chap-vanishing-closing-the-strictly-negative-and-non-big-endpoints]{I.6.3} settle the remaining negative and non-big ends. Pass to the ample target by \hyperref[formula:V4]{(V4)} and the prime tests, checking again for a non-lc completion there.

There remains ample integral rational Cartier \(D\) on a Fano type \(X\) with every effective rational anticanonical completion lc. Use the \hyperref[BG-transfer-complement]{zero-boundary lc completion} \(\Sigma_X\) of index \(n\). If klt it has gap \(1/n\). Mixing towards a klt log Fano witness with weight \(<1/2\) gives gap \(1/(2n)\) and ample negative adjoint. Use \hyperref[formula:C1]{(C1)} with that gap and \textbf{H} of Arithmetic boundedness \hyperref[BG-chap-grade-the-horizontal-input-h-for-absolute-vanishing]{§I.4.12.1} on the bare ample model. Its discrepancy is at most one at every \(X\)-prime, so \hyperref[res:i6-splitting-signs]{Lemma~\ref*{res:i6-splitting-signs}} in \hyperref[BG-chap-vanishing-the-fixed-gap-input-actually-needed]{§I.6.1} applies to \(D\) on \(X\).

Otherwise take the same bare ample model \(Z\) and principal marking as in the transfer. Every effective completion on \(Z\) lifts to one on \(X\) by the same prime inequality \(1-A_Z(v)+v(\Pi)\ge0\), so it too is lc. The chosen marking has the identical zero orders on both models. On \(Z\) choose \(S\) minimizing bare discrepancy among zero orders as in \hyperref[BG-chap-poles-p1.-an-order-of-smallest-bare-discrepancy]{P1--3}, giving \hyperref[formula:P1]{(P1)}. By \hyperref[formula:P2]{(P2)} and \hyperref[BG-chap-fibre-g6.-an-lc-marking-on-the-bare-ample-model]{G6} the actual generic diagram is bounded. Formula \hyperref[formula:B8]{(B8)} gives the attained minima of \hyperref[formula:WD2]{(WD2)}. Apply \hyperref[BG-chap-dfield-base-tower-bt1.-hypotheses]{BT1} using the replacement test \hyperref[formula:P7]{(P7)} and the prime calculation there with \(b=nq!\).

On the test variety \(X\) apply Vanishing §§\hyperref[BG-chap-vanishing-extraction-and-wall-order]{I.6.4}--\hyperref[BG-chap-vanishing-several-places-and-a-marked-quotient-on-a-dlt-model]{I.6.6} with this \(S\). The terminal offset is covered by \hyperref[BG-chap-vanishing-closing-the-strictly-negative-and-non-big-endpoints]{§I.6.3} or the strict negative comparison. At every earlier offset \(a+j\) take \hyperref[formula:V2]{(V2)} through all ties before using \hyperref[BG-chap-vanishing-perturbing-at-tied-supports-and-at-the-exceptional-initial-test]{§I.6.7}, including the exceptional initial test of \hyperref[BG-chap-vanishing-the-exceptional-initial-test]{§I.6.5}.

For the support image \(Z\) of \hyperref[BG-chap-vanishing-perturbing-at-tied-supports-and-at-the-exceptional-initial-test]{§I.6.7} and the intermediate \(C\to Z\), every prime of \(C\) comes from \(X\) or is \(S\), and the dlt models add only zero orders. Thus \hyperref[formula:P8]{(P8)}--\hyperref[formula:P9]{(P9)} apply. Use \hyperref[BG-chap-horizontal-hc12.-a-bounded-open-in-the-actual-generic-field]{HC12--15} over this same \(V\). All active orders are horizontal. At an extra order the generator maximizing \(g/s\) imposed its test earlier, since \(x=s/(s+g)\). By \hyperref[formula:HC17]{(HC17)} its ordinary quotient vanishes, and the two ambient higher images vanish by relative D. This is the reverse order from \hyperref[BG-chap-weighted-wa6.-ascending-over-a-birational-support]{WA6}.

For a remaining quotient take its actual perturbed \(L_i\) in \hyperref[formula:V22]{(V22)}, which satisfies \hyperref[formula:WA1]{(WA1)}. \hyperref[BG-chap-horizontal-hc16.-the-perturbed-comparison-and-the-original-base]{HC16} gives the effective model and the generic comparison. For a point base use \hyperref[BG-chap-entry-ec1.-an-extra-displayed-order-on-the-fano-presentation]{EC1--3} for this step. By \hyperref[BG-chap-horizontal-hc18.-the-full-weighted-hypotheses-at-the-entry-to-the-induction]{HC18} the minimum in \hyperref[formula:WD2]{(WD2)} holds on each prescribed branch, and \hyperref[formula:HC19]{(HC19)} gives both equalities of \hyperref[formula:WD3]{(WD3)}, including the fractional primes where \(\Theta_i=D_i\). Small factorializations and extractions of zero orders preserve the tests as in \hyperref[BG-chap-induction-wd2.-an-auxiliary-induction-statement]{WD2}.
\hyperref[res:i9-auxiliary]{Proposition~\ref*{res:i9-auxiliary}} applies in dimension \(d-1\). Thus all these quotient sheaves have zero higher cohomology. Through the ordinary-image filtration of \hyperref[BG-chap-vanishing-perturbing-at-tied-supports-and-at-the-exceptional-initial-test]{§I.6.7} and the exact sequences \hyperref[formula:V2]{(V2)}--\hyperref[formula:V3]{(V3)} we obtain \hyperref[formula:WD1]{(WD1)} for every \(i>0\). The uniform choice of cutoff is verified in \hyperref[BG-chap-induction-wd8.-quantifiers-and-dependence]{WD8}.
\end{proof}

\subsection{WD7. Relative vanishing and the two signs}\label{BG-chap-induction-wd7.-relative-vanishing-and-the-two-signs}

\begin{corollary}[The two absolute vanishing ranges]\label{res:i9-signs}
In the range of Theorem~\ref{BG-assertion-D}, let \(X\) be a normal projective \(d\)-fold with rational klt log Fano witness \(\Xi\). For \(0\le\delta\le\Xi\), \(L\) integral Weil and \(L+\delta\) rational Cartier, we obtain \[\begin{array}{ll}
 L+\delta\ {\rm nef} &\Longrightarrow H^i(X,L)=0\quad(i>0),\\
 -(L+\delta)\ {\rm nef\ and\ big}&\Longrightarrow
                                H^i(X,L)=0\quad(0<i<d).
 \end{array}\tag{WD5}\label{formula:WD5}\]
\end{corollary}
\begin{proof}
Vanishing \hyperref[BG-chap-vanishing-relative-d-and-both-signs]{§I.3.5} proves relative D in all positive degrees over positive-dimensional bases, including its nonfactorial extension. By \hyperref[formula:WD1]{(WD1)} its absolute argument now applies. Use \hyperref[res:i9-vanishing]{Proposition~\ref*{res:i9-vanishing}} for \(d\ge3\) and the seeds of \hyperref[BG-chap-assembly-i.-what-is-being-inducted-upon]{Step I} otherwise. For the nonfactorial passage apply \hyperref[res:i3-signs]{Corollary~\ref*{res:i3-signs}} with the two tests and duality there. The relative positive sign is \hyperref[formula:V6]{(V6)}. The negative Mori endpoint requires both strict signs of \hyperref[formula:V5]{(V5)}.
\end{proof}

\subsection{WD8. Quantifiers and dependence}\label{BG-chap-induction-wd8.-quantifiers-and-dependence}

\begin{lemma}[A cutoff depending only on total dimension]\label{res:i9-uniform}
With the inputs of \hyperref[BG-chap-induction-wd1.-statement-of-the-implication]{WD1}, the entry data for \hyperref[res:i9-auxiliary]{Proposition~\ref*{res:i9-auxiliary}} and all recursive calls needed for \hyperref[formula:WD1]{(WD1)} admit one characteristic cutoff depending only on \(d\) and the preceding dimension-only bounds.
\end{lemma}
\begin{proof}
Start with lower cutoffs in all degrees and the current model and relative results. The weak lift precedes C. Fix the zero-boundary index, horizontal gaps and finite arithmetic diagrams before \hyperref[formula:WD1]{(WD1)}. For each bounded type in \hyperref[BG-chap-induction-wd2.-an-auxiliary-induction-statement]{WD2} include the bounds for the \hyperref[BG-chap-induction-wd3.-obtaining-the-starting-prime]{WD3} switch, resolutions, coefficient supports, generated multiples and splittings of \hyperref[BG-chap-induction-wd4.-positive-jumps-and-ties-in-the-generic-comparison]{WD4--5}. Over \(k(V_1)\) bound equations, allowing arbitrary heights. TT supplies the separate height estimate for changing base and the klt end. The curve norm uses degree at most two. Use bounded degrees below the chosen cutoff for the splitting fields in the branch tests and the traces divided by their degrees in the ground field. In contrast the norm in HA5 may use an extension of arbitrary degree, as in AG4. There the division is in rational divisor classes and entails no prime exclusion.

For precision, at each rank fix the dimensions, the integer bounds in \hyperref[BG-chap-dfield-base-tower-bt1.-hypotheses]{BT1} and \hyperref[BG-chap-dfield-tower-comparison-tt1.-hypotheses-and-operations]{TT1}, and the finite families of diagrams with their marked lists. Treat coefficients in the generated cones, individual twists and comparisons as variables. For \hyperref[formula:WA2]{(WA2)} use the smaller-dimensional families of \hyperref[BG-chap-weighted-wa4.-two-bounded-images]{WA4--9}. For \hyperref[BG-chap-induction-wd2.-an-auxiliary-induction-statement]{WD2} the change in \hyperref[BG-chap-dfield-tower-comparison-tt3.-the-branch-calculation-on-changing-the-base]{TT3--9} uses the finite families of BT and TT, with the same \(m\) and strictly smaller base. \hyperref[BG-chap-dfield-interior-gi4.-the-restrictions-required-in-the-next-state]{GI4} uses the specified floors on the bounded resolution and has dimension \(m-1\). GE uses the bounded models of \hyperref[BG-chap-generic-endpoint-ge3.-descent-of-the-line-of-degree-zero]{GE3--8}, with dimensions \(m-1\) or \(m-r+1<m\). A terminal use of the absolute assertion takes its already fixed bound. Thus, for each of the finitely many output families in these constructions, take the bound at its smaller rank and maximize, including the local exclusions for the construction itself. At entry use the families of \hyperref[BG-chap-poles-p3.-actual-field-consequences]{P3} and HC or EC with the fixed completion index. This gives one maximum depending only on \(d\), regardless of how many times a family occurs. No cutoff depends on weights, perturbations or Cartier periods. Grades and clearing multiples may be divisible by \(p\) since the proof never divides by them in the field.
\end{proof}

\topic{35--36}{Proof of Theorem D and conclusion of Part I}
\subsection{Step VI. The all-degree step}\label{BG-chap-assembly-vi.-the-all-degree-step}

\begin{proof}[Proof of Theorem~\ref{BG-assertion-D}]
Apply \hyperref[res:i9-vanishing]{Proposition~\ref*{res:i9-vanishing}} and \hyperref[res:i9-uniform]{Lemma~\ref*{res:i9-uniform}} in \hyperref[BG-chap-induction-wd1.-statement-of-the-implication]{WD1--8}. \hyperref[BG-chap-assembly-ii.-the-model-step]{Steps II}--\hyperref[BG-chap-assembly-iii.-the-relative-and-strict-parts-of-vanishing]{III} give the programs, depth, rounding, restriction and relative vanishing. \hyperref[BG-chap-assembly-iv.-the-weak-lift-and-arithmetic-boundedness]{Steps IV}--\hyperref[BG-chap-assembly-v.-complements-after-boundedness]{V} give the arithmetic and generic estimates, \hyperref[formula:B8]{(B8)} and the fixed-index completion by \hyperref[BG-transfer-complement]{transfer from the bare model}. To use Vanishing \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7} in \hyperref[formula:P1]{(P1)}, take \(W\) over \(V\) in the same field as \(U\). For a positive-dimensional base \hyperref[formula:V1]{(V1)} and \hyperref[formula:V4]{(V4)} at zero give Euler characteristic one on the resolved arithmetic generic fibre. The stronger geometric tests of \hyperref[formula:B8]{(B8)} are used on the bounded presentations.

By \hyperref[BG-chap-induction-wd6.-entering-the-auxiliary-statement-from-a-fano-type-variety]{WD6} every surviving quotient in \hyperref[formula:V22]{(V22)} satisfies the hypotheses of \hyperref[BG-chap-induction-wd2.-an-auxiliary-induction-statement]{WD2} (\hyperref[res:i9-auxiliary]{Proposition~\ref*{res:i9-auxiliary}}) in dimension \(d-1\). \hyperref[BG-chap-induction-wd3.-obtaining-the-starting-prime]{WD3} (\hyperref[res:i9-start]{Lemma~\ref*{res:i9-start}}) decreases the dimension of the auxiliary base whenever it repeats at fixed test dimension \(m\). \hyperref[BG-chap-induction-wd4.-positive-jumps-and-ties-in-the-generic-comparison]{WD4} and \hyperref[BG-chap-induction-wd5.-a-strictly-smaller-endpoint]{WD5} (\hyperref[res:i9-propagation]{Lemma~\ref*{res:i9-propagation}} and \hyperref[res:i9-generic-endpoint]{Proposition~\ref*{res:i9-generic-endpoint}}) return tests of dimension \(m-1\) or \(m-r+1<m\) for \(r\ge2\). Thus the lexicographic induction terminates, with WA covering the untwisted point-base entry of \hyperref[BG-chap-entry-ec3.-application-and-field-range]{EC3}. For an auxiliary point base carrying a twist, \hyperref[BG-chap-induction-wd3.-obtaining-the-starting-prime]{WD3} uses \hyperref[BG-chap-dfield-tower-comparison-tt10.-locating-a-horizontal-zero-or-obtaining-the-terminal-comparison]{TT10} (\hyperref[res:i8-stopping]{Proposition~\ref*{res:i8-stopping}}) in the klt case and \hyperref[BG-chap-induction-wd4.-positive-jumps-and-ties-in-the-generic-comparison]{WD4--5} treat horizontal zeros. Descent through the ordered exact sequences gives D in all positive degrees. \hyperref[BG-chap-induction-wd7.-relative-vanishing-and-the-two-signs]{WD7} (\hyperref[res:i9-signs]{Corollary~\ref*{res:i9-signs}}) gives both signs in their stated ranges.
\end{proof}

\subsection{Step VII. Quantifiers and logical conclusion}\label{BG-chap-assembly-vii.-quantifiers-and-logical-conclusion}

With the successive maxima and base changes of Statements \hyperref[BG-chap-guide-order-of-the-constants]{§2.3}, strong induction on \(d\) gives A, B, C and D at the same \(P(d)\), under the inputs of Statements \hyperref[BG-chap-guide-external-results-and-their-scope]{§2.2}. By \hyperref[BG-chap-entry-ec3.-application-and-field-range]{EC3} (\hyperref[res:i8-entry-dimension]{Proposition~\ref*{res:i8-entry-dimension}}) the vanishing comparison needs (GM0) only through \(d-1\) for \(d\ge3\), with no such call in dimensions one and two. Characteristic-zero moduli theorems retain their own dimension ranges.

This closes the joint induction. \hyperref[part:II]{Part II} first proves \hyperref[BG-assertion-E]{E} using the place retained by \hyperref[res:i5-local]{Theorem~\ref*{res:i5-local}} in \hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4}, then gives the applications \hyperref[BG-assertion-F]{F}--\hyperref[BG-assertion-H]{H}.

\nextcontentspage
\part{Applications of Theorems A--D}
\fontsize{9}{10.85}\selectfont
\setcounter{equation}{0}
\renewcommand{\theequation}{E\arabic{equation}}
\renewcommand{\theHequation}{E.\arabic{equation}}
\newcommand{\minorhead}[1]{\par\smallskip\phantomsection\noindent\textit{#1.}\enspace}
\setlength{\parskip}{1.55pt plus .5pt minus .4pt}
\setlength{\parindent}{1.1em}
\setlength{\abovedisplayskip}{3.9pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{3.9pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{1.5pt plus 1pt}
\setlength{\belowdisplayshortskip}{3.2pt plus 1pt minus 1pt}
\let\originalenumerate\enumerate
\renewcommand{\enumerate}{\originalenumerate\tightlist}
\let\originalitemize\itemize
\renewcommand{\itemize}{\originalitemize\tightlist}

\section{Arithmetic linear systems and generation on the generic fibre}\label{BG-chap-klt}\label{rev:II1}\markright{II.1\enspace Arithmetic linear systems}
The next six chapters prove Theorem~\ref{BG-assertion-E}.
We first establish the generic generation bound, including the case of a
function field that is not perfect. For the local and global conclusions
and the choice of \(n\mid m\), see \S\ref{rev:statement2}.

\subsection{From lc to klt complements}\label{main:inputs}

We follow the finite rational form of Shokurov's conjecture in
\cite[Conjecture~1.1]{Chen}. In characteristic zero see
\cite[Theorem~1.1 and Corollary~1.2]{BK} for the bare ample case and the finite-coefficient result over \(\mathbb C\), respectively, and \cite[Theorem~1]{UC} for the Cartier section estimate.
We adapt their methods for the projective estimates, minimization and
character count, giving the arguments over the actual fields and allowing
wild indices. In large characteristic \cite[Theorem~1.1]{J3} treats
absolute threefold lc complements, with klt output in the exceptional
case and a characteristic bound depending on the seed.

\phantomsection\label{main:register}
\textbf{Inputs from Part I.} We use \hyperref[BG-assertion-A]{A} for models,
extractions, rings and geography, and the programs of \hyperref[res:i2-scaling]{Proposition~\ref*{res:i2-scaling}} and \hyperref[res:i2-program]{Proposition~\ref*{res:i2-program}} in
§§\hyperref[BG-chap-geography-a-terminating-choice-of-steps]{I.2.25}--\hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{I.2.26}. We use
\hyperref[BG-assertion-B]{B} over a point and
\hyperref[res:i5-local]{Theorem~\ref*{res:i5-local}} in \hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4}
over a positive-dimensional base. In \hyperref[formula:B4]{(B4)} a complement can retain a
place computing the threshold of the ideal of any proper integral
base stratum. It has positive ideal order and discrepancy zero for
the complement. This extra assertion supplies a regular function in
Lemma~\ref{main:principal-gap}. We use the actual generic fibre
arguments of §§\hyperref[BG-chap-grade-target-and-reduction-to-the-bare-ample-model]{I.4.1}--\hyperref[BG-chap-grade-canonical-recovery-of-bare-and-marked-fano-models]{I.4.12} for C, the depth and
dilution statements \hyperref[formula:D1]{(D1)} of \hyperref[res:i1-depth]{Proposition~\ref*{res:i1-depth}}, \hyperref[formula:D4]{(D4)} of \hyperref[res:i1-semiample]{Lemma~\ref*{res:i1-semiample}} in §§\hyperref[BG-chap-depth-scope-and-induction-order]{I.1.11}--\hyperref[BG-chap-depth-filling-a-high-codimension-locus-on-the-candidate]{I.1.16}
and the relative vanishing and projection results of \hyperref[res:i3-relative]{Proposition~\ref*{res:i3-relative}} and \hyperref[res:i5-projection]{Proposition~\ref*{res:i5-projection}} in
§§\hyperref[BG-chap-vanishing-a-strictly-negative-relative-endpoint]{I.3.4}--\hyperref[BG-chap-vanishing-relative-d-and-both-signs]{I.3.5} and §§\hyperref[BG-chap-vanishing-a-relative-projection-inequality]{I.5.9}--\hyperref[BG-chap-vanishing-descent-to-a-mori-base-with-a-prescribed-fractional-correction]{I.5.10}. Their individual uses are
specified below.

We keep the hypotheses of \hyperref[BG-chap-guide-external-results-and-their-scope]{§2.2}.
In particular, distinguish principalization \cite[Theorems A and B]{Res}
from preservation of the regular strict normal crossings locus
\cite[Theorem~2.5]{LB} over perfect or \(F\)-finite fields. For lists of
ideals and maps use \cite[Corollary~4.12]{LB}, for connectedness
and local inversion \cite[Proposition~6.1 and Lemma~6.3]{LB}.
Toroidalization \cite[Theorem~1.1]{ADK} is applied to parameter families
in characteristic zero. For (GM0) we use \cite[Theorem~1.1]{HJL}
as explained in \S\ref{BG-chap-support-u1.-the-additional-characteristic-zero-premise}.
For the dimension required by E alone see \S\ref{main:conclusion}.

\phantomsection\label{main:map}
\textbf{Proof of E in outline.} Chapter~\chref{II6} combines two bounds.
Theorem~\ref{loc:generic} gives generation in bounded degree over a dense open.
Theorem~\ref{main:threshold} bounds the threshold of each proper stratum
ideal at its generic point. Proposition~\ref{main:linear} uses relative
vanishing and connectedness to select one equation there.
Proposition~\ref{loc:ideal} averages once to eliminate all zero places of
an lc complement. Proposition~\ref{main:global} gives the global boundary.

For the reduction to the birational case and the method of
minimization, see the proof outline in \S\ref{rev:apps}.
The order of constants is given in \S\ref{main:conclusion}.

\subsection{Fields, markings and systems}\label{main:conventions}

In Part II \(d\) denotes the total dimension under discussion, equal to
\(D=\dim X\) in Theorem~\ref{main:theorem}. Other uses of \(D\) are local.
We may decrease \(\epsilon\) to a positive rational below one.
An actual ground field \(K\) is finitely generated over \(k=\bar k\).
Total dimension over \(K\) includes \(\operatorname{trdeg}_k K\).
Localize a finite type spread over a smooth open at its generic point,
or at the generic point of a prime on a smooth model for a trait.
Over the possibly imperfect field \(K\), regularity need not imply smoothness.
Unless specified, take orders, sections, primality, residue fields
and dimensions of section spaces over the actual field.

Prime orders are primitive divisorial valuations. Those trivial on \(K\)
spread to horizontal primes, and localization recovers the same order.
Use compatible rational frames for absolute top forms over \(k\),
removing the base frame in the dualizing line on a generic fibre.
We check separability when using a separating basis.
Write \(\nu_{\log,v}(\omega)=1+\ord_v(\omega)\) at a prime order
and extend homogeneously. A nonzero restriction to \(k(Y)\subset k(X)\)
is \(eP\), with \(e\in\Z_{>0}\) and \(P\) a prime order. Indeed the value
group is discrete, and the residue transcendence degree of the extension
is at most \(\operatorname{trdeg}_{k(Y)} k(X)\). The dimension formula
upstairs forces equality in the Abhyankar bound downstairs.
Properness supplies centres on proper models.

A rational b-divisor \(\mathbf M\) is determined by a \(\Q\)-Cartier divisor
on some \(R\to X\), pulled back higher and traced elsewhere by pushforward.
Denote the b-pullback by \(D^*\), suppressing the star when clear.
A generalized marking with trace \(\Delta_X\) and b-part \(\mathbf M\)
has \(\Q\)-Cartier adjoint \(L_X=K_X+\Delta_X+\mathbf M_X\) and discrepancy
\[
             A(v)=\nu_{\log,v}(\omega_X)+\mathbf M(v)-L_X^*(v).
\]
Ordinary pairs have zero b-part. Effectivity refers to \(\Delta_X\)
on the specified model. Higher traces may be signed. Calabi--Yau
over a base means that the adjoint is relatively \(\Q\)-linearly trivial,
giving a principal identity locally after multiplication. A b-nef or
b-semiample part has that property on a determination over the base.
For \(\Q\)-factorial \(X\) and b-nef \(\mathbf M\), negativity gives
\(\mathbf M_X^*-\mathbf M\ge0\), so effective data have discrepancy at most
\(A_X\). On a resolution determining the data, every further discrepancy
is the sum of the component discrepancies times their orders and the
nonnegative discrepancy for the reduced simple normal crossings support.

For a contraction \(g:X\to Y\) and a prime order \(P\) over \(Y\), put
\[
                  b_A^g(P)=\inf_{v|_{k(Y)}=e_vP} A(v)/e_v .
\]
For data sub-lc on the generic fibre this is a minimum. Resolve the graph
over a model displaying \(P\), marking the fibre and determining the b-part.
Above \(\eta_P\) the horizontal discrepancies are nonnegative. Apply the
preceding sum and its analogue for the base parameter to see that a
vertical component realizes the minimum. It is positive for klt data.
Minima in a tower compose whenever defined, by restriction of prime
orders and multiplicativity of \(e_v\).

Set \(S(D)=\{0\}\cup\{g\in k(X)^\times:\divisor(g)+D\ge0\}\).
For \(\Q\)-Cartier \(D\) one can test the inequality on every higher
model. For integral Weil divisors use \(\cO_X(D)\). Test relative
systems on affine opens. A \(\Q\)-Cartier divisor on a \(\Q\)-factorial
Fano type variety admits a terminating program with semiample output
in the pseudo-effective case. On a graph the initial pullback equals
the final pullback plus an effective exceptional divisor, positive
at contracted primes. Testing rational functions on both sides
identifies section spaces even in non-Cartier degrees.
By §§\hyperref[BG-chap-geography-a-terminating-choice-of-steps]{I.2.25}--\hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{I.2.26} relative numerical triviality on a
Fano type variety implies relative \(\Q\)-linear triviality for these
divisors. Programs over intermediate bases follow faces over the
original base, preserving relative Fano type. A relatively trivial
klt adjoint with big effective ordinary boundary gives a log Fano
witness by a Kodaira decomposition and a small perturbation.

For programs over \(K\), spread the log Fano witness and take a small
\(\Q\)-factorialization. On a \(\Q\)-factorial generic fibre this
is an isomorphism. Indeed the restriction is small, and pulling back
the pushforward of a relatively ample divisor rules out contracted
curves. The isomorphism spreads after shrinking by properness.
For nef \(\Q\)-Cartier data on the actual fibre apply
\cite[Theorem~1.1 and Definition~2.1]{LB} there to a Cartier multiple
with the log Fano witness. The required difference is ample. Spread
a generated multiple after shrinking. Neither argument requires an
openness theorem for the original property.

In uniformity arguments take subsequences, allowing a fixed prime.
A bounded list of successful degrees gives one degree by common
multiplication. Failure gives a sequence failing through all degrees
up to its term number. The same convention applies to positive lower
bounds and uniform limits over orders, by choosing a violating test
on each term of a subsequence.

\subsection{Orders on regular marked models}\label{main:orders-sec}

For Theorem~\ref{main:scale} over an actual field and
Lemma~\ref{main:mixing} over a geometric field we combine the initial
exponent bound of \hyperref[BG-chap-grade-signed-marking-and-logarithmic-order]{§I.4.7.1} with Cartier extraction.
This controls the excess over monomial order even in degrees far above \(p\).

\subsubsection{A local calculation}

For \(q=p^e\) the Cartier operator \(\mathcal C^e\) on absolute top
forms retains, in completed étale coordinates over the perfect
constant field, exponents congruent to \(q-1\) in every coordinate,
subtracts \(q-1\), divides by \(q\) and takes \(q\)-th roots of
coefficients. The function field operator gives this rule on every
smooth model \cite[Definition--Lemma~4.6]{LB}. At a prime order \(v\),
\begin{equation}\label{main:cartier-dvr}
 \ord_v(\mathcal C^e\alpha)\ge\left\lfloor\ord_v(\alpha)/q\right\rfloor .
\end{equation}
Indeed factor off a \(q\)-th power of a uniformizer on a model
displaying the prime. Cartier extracts its root and preserves
regularity of the remaining form. Zero has order \(+\infty\).

\begin{lemma}[Jet order and excess over a monomial order]\label{main:jets}
Let \(z=(z_1,\ldots,z_c),y=(y_1,\ldots,y_l)\) be étale parameters on
a smooth variety \(R\) over the algebraically closed constant field at
a closed point on the centre of a prime order \(v\), with
\(a_i=v(z_i)>0\). Let \(w_a\) be monomial order in \(z\) with
weights \(a_i\), trivial on the stratum, or zero for the empty list.
For \(g\ne0\) regular there let \(J\) be the least total degree of
a term \(z^\alpha y^\gamma\) with \(a\cdot\alpha=w_a(g)\). Then
\[
 0\le v(g)-w_a(g)\le J\left(A_R(v)-\sum_i a_i\right).
\]
\end{lemma}

\begin{proof}
The least completed \(z\)-weight equals \(w_a(g)\). Monomial ideal
membership descends by faithful flatness, and the graded piece is
free on the corresponding monomials over the local stratum, so a
nonzero coefficient survives generically. The same ideals give the
lower inequality.

Take the lexicographically first term defining \(J\). Weight, total
degree and this tie rule give an additive order, so its \(h\)-th
power has in \(g^h\) the \(h\)-th power of its coefficient. For
\(J=0\), \(g\) is a unit. Otherwise put \(h=\lfloor(q-1)/J\rfloor\).
Apply \(\mathcal C^e\) to
\(g^h z^{(q-1)\mathbf1-h\alpha}y^{(q-1)\mathbf1-h\gamma}\,dz\wedge dy\)
with full wedges. The constant term gives a unit times the regular
volume, of order \(A_R(v)-1\). Dropping the nonnegative \(y\)-terms
in \eqref{main:cartier-dvr} gives
\[
 h(v(g)-a\cdot\alpha)\le(q-1)\left(A_R(v)-\sum_i a_i\right).
\]
Let \(e\) grow on this input.
\end{proof}

\subsubsection{Uniformity over the actual field}

Let \(W/K\) be regular integral projective of dimension \(u>0\),
with \(H\) very ample, \(\deg_H D=H^{u-1}D\) and
\(\Sigma=\sum_i\Sigma_i\) reduced strict normal crossings, possibly
empty. Use an actual field (discrepancies and smooth coordinates on
absolute spreads) or an algebraically closed field of positive
characteristic. A bounded presentation places the embedding, marks
and charts in finitely presented families over finitely many finite
type integer bases. We include local equations for marks as ratios
of bounded-degree forms, equivalently bounded projective ideal
generators from which to choose local generators on invertibility opens.

\begin{lemma}[Degree bounds for marked and monomial orders]\label{main:excess}
For any effective rational divisor \(D\) on \(W\) and prime order \(v\)
over \(W\),
\begin{equation}\label{main:ordinary-mult}
 v(D)\le(\deg_H D) A_W(v).
\end{equation}
For a bounded marked presentation put \(a_i=v(\Sigma_i)\) and take
monomial order \(w_a\) on the stratum containing the centre
generically, using the positive coordinates. For \(C\) depending
only on the presentation bounds,
\begin{align}
 0 &\le v(D)-w_a(D)
       \le C(\deg_H D)\big(A_W(v)-v(\Sigma)\big),\label{main:excess-bound}\\
 |w_a(D)-w_{a'}(D)|&\le C(\deg_H D)\|a-a'\|_\infty
                              \label{main:weight-bound}
\end{align}
where the latter holds for all nonnegative weights on one closed
stratum cone.
\end{lemma}

\begin{proof}
On any regular integral projective scheme over \(K\), an effective
Cartier divisor has local order at most its degree in a very ample
embedding. Indeed order \(b\) at a point gives membership in the
\(b\)-th power of its closure ideal on a nonempty open along it,
hence in the \(b\)-th maximal ideal power at a geometric closed
specialization there. Cut to a curve by general hyperplanes through
that point. Freeness elsewhere gives proper intersections. The
scheme is locally a complete intersection over the field by embedding
in a smooth scheme, so the geometric extension is Cohen--Macaulay
even when nonreduced. Thus the intersection degree is length, at
least \(b\) by the first \(b\) maximal ideal quotients on the local
curve. This applies also on positive-dimensional regular strata.
On a zero-dimensional regular stratum a nonzero section has order zero.

The generic centre order over an actual field is unchanged on a
smooth absolute spread and attained at a general closed specialization
of the centre. Indeed on a smooth variety over a perfect field the
diagonal ideal tests order \(\ge l\) by vanishing of Taylor coefficients
below \(l\) in étale coordinates. Equivalently specialize a nonzero
leading coefficient in parameters normal to the smooth centre locus.
Apply Lemma~\ref{main:jets} with \(z\) empty to each prime equation
and add. This proves \eqref{main:ordinary-mult} without boundedness.

For a hypersurface section of degree \(m\ge1\) trivialized using a
linear coordinate at the generic point of a regular stratum component
\(S\), write \(g\) for its equation. Use bounded equations \(z_i\)
for the \(c\) incident marks and \(u-c\) affine coordinates \(t_j\)
whose residues form a possibly nonseparating transcendence basis of
\(K(S)/K\). Initial monomials in \(z\) and residue independence give
algebraic independence of \(z,t\). There is a nontrivial relation
\(\sum_{i=0}^b p_i(z,t)g^i=0\) with \(\deg p_i\le bm\) and bounded
\(b\). After common clearing the \((b+1)\binom{bm+u}{u}\) monomials
are represented by forms of degree \(\le C_0bm\), spanning dimension
\(\le C_1(bm)^u\) by bounded Hilbert functions. Choose \(b\) large
in terms of the presentation.

For positive rationally independent weights on \(z\) let \(\alpha\)
be the unique first exponent of \(g\) in the completion at the
generic point of \(S\). Each nonzero \(p_i\) takes the least
\(z\)-weight among terms with nonzero polynomial coefficient in
\(t\), by residue independence. Two summands of the relation attain
the minimum, so a nonzero integral multiple of \(\alpha\) is a
difference of exponent vectors of lengths \(\le bm\). Thus
\(|\alpha|\le2bm\). Only finitely many componentwise minimal
exponents matter. Approximation by independent weights therefore
gives a minimizing exponent of this length bound at all nonnegative
weights. This minimum of linear functions proves
\eqref{main:weight-bound} with slope \(O(m)\). On faces one collects
coefficients in the zero variables and localizes, computing the
order at the larger stratum.

For \(v\) omit zero weights. At minimum weight a chosen monomial of
length \(\le2bm\) has coefficient a nonzero section of
\(\cO_S(mH-\sum_i\alpha_i\Sigma_i)\). Indeed monomial ideal quotients
give direct sums of these twisted conormal products. Lower pieces
vanish along \(S\) by local freeness and generic vanishing, so no
coefficient field is needed. The coefficient divisor has degree
\(O(m)\). Choose \(B\) uniformly with all \(BH\pm\Sigma_i\) generated,
stratifying by flatness of schemes and marks, using fibrewise ideal
invertibility and properness to obtain relative Cartier marks, then
relative Serre generation. Cutting by the incident marks gives
\(\deg_H S\le B^c\deg_H W\). For \(\dim S>0\),
\(|\Sigma_i H^{\dim S-1}S|\le B\deg_H S\), even for individual
actual components. This and \(|\alpha|\le2bm\) give the degree
bound, hence order \(O(m)\) at the centre on \(S\) by the first
test. At a general closed specialization on the absolute spread
complete the normal parameters to étale coordinates. Some minimum
weight term thus has total degree \(O(m)\). Lemma~\ref{main:jets}
gives \eqref{main:excess-bound} with linear dependence on \(m\),
using \eqref{main:ordinary-mult} if all weights vanish.

Every integral prime \(P\) lies in a hypersurface section of degree
\(\le\deg_H P\). Project finitely and linearly to \(\PP^u\) over
the infinite field and use the image equation and projection formula.
Retraction excess and increments between comparable weights are
additive and nonnegative on effective divisors. Comparing two
weights first with their coordinatewise minimum gives both bounds
for \(P\), hence for \(D\) by linearity.
\end{proof}

\subsubsection{Bounded presentations in imperfect fields}
\label{main:presentations}

We specify the use of \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1} over actual fields,
whose \(p\)-ranks at fixed prime are bounded by total dimension.

\begin{lemma}[Bounded regular models over the actual field]\label{main:bounded-presentation}
Let \(I\) be an integral projective image in its span, of bounded
dimension and degree over an actual field \(K\) of bounded
transcendence degree over \(k\). Allow boundedly many proper integral
closed marks of bounded degree. Ambient dimension and ground
equations are bounded. Also allow boundedly many nonzero coherent
ideals with bounded chart presentations, possibly nonradical.

In the dimension-only resolution range one can choose a regular
projective resolution principalizing these marks and ideals, with
their inverse images and the exceptional locus supported in a
strict normal crossings boundary, in bounded presentation including
maps, affine charts and inverse opens. The same holds for a fixed
finite number of successive choices with new bounded marks. At fixed
prime use absolute regularity without geometric normality.
\end{lemma}

\begin{proof}
Write \(u=\dim I,\ h=\deg I\). Successive generic hyperplane cuts
down to dimension zero are integral over successive rational function
fields by localization of the incidence projective bundles. Each
constant field has degree \(\le h\) by restriction to the last cut
after pure transcendental extensions. Hyperplane sequences give
\(h^0(I,\cO_I(1))\le(u+1)h\), bounding the span. Boundedly many
extra dependent coordinates cost only linear equations.

Each integral image or mark in bounded projective space has
set-theoretic equations of at most its degree. To separate a geometric
exterior point, project to projective space of dimension one higher
than the mark. Choose a centre giving finite projection on the mark
and with fibre at the point missing it, possible over the infinite
field by density. The image hypersurface equation has the required
degree bound by projection. Use a basis of the equations in these degrees.

On affine charts bounded ideal presentations bound degrees of
geometric radical generators and a nilpotence exponent \(M\) modulo
the ideal. Take these data at the geometric generic point of each
integral parameter space, descend over a generically finite cover and
spread the inclusions and geometrically reduced quotient by generic
flatness and constructibility. Induct on the closed complement.
Likewise bounded-degree membership, kernels and elimination for
bounded polynomial matrices admit bounded computations by spreading
a Gröbner basis and its reductions over the generic field and
repeating on closed complements.

At fixed \(p\) choose \(q=p^e\ge M\). Faithful flatness tests
\(f\in\sqrt{\mathfrak a}\) in \(K[x]\) by \(f^q\in\mathfrak a\).
Over \(K^q[x^q]\) multiply the generators by the basis of monomials
of exponents below \(q\) times a basis of \(K/K^q\) including one.
Take the kernel on all but the unit row, project to that row and
take \(q\)-th roots of its generators. This bounds the ground radical.
For growing primes bounded integral schemes are eventually
geometrically reduced. A nonreduced geometric generic component
would have length divisible by \(p\), exceeding the degree bound,
as seen by passing to a separable closure then adjoining roots one
at a time. Injection into the scalar extension of the fraction field
gives reducedness everywhere. Geometric radical generators thus descend
by linear spaces of equations in each degree. The fixed or growing
prime subsequence test gives uniformity.

Take an ultraproduct of a sequence requiring unbounded resolution
presentations. Integrality transfers. Reducedness uses the radical
tests and Bézout bounds for component degrees. On a reduced reducible
affine chart the set-theoretic equations separating ground components
give two bounded-degree functions outside the ideal with product
inside it. Test nonempty overlaps separately. At fixed prime the
finite \(p\)-basis condition transfers. Use
\cite[Theorems~A and~B]{Res} over the limit field to take a regular
projective resolution principalizing the product of the nonzero
marking ideals, hence each factor by invertibility on a domain.
The inverse image of the complement of the preserved open lies in
the strict normal crossings boundary. In characteristic zero preserve
the smooth open off the marking ideals. Retain the isomorphism open
and closed support inclusion, without requiring this open to exhaust
the regular unmarked locus on the terms. The finite equations, chart
and cover identities, maps by projective graphs, inverse opens,
boundary parameters and regularity tests transfer back by the bounded
calculations and the test below, a contradiction. One may mark the
complement of a chosen birational isomorphism open at the next step.

In fixed characteristic put \(s=\log_p[K:K^p]\). Append to the
Jacobian in \(l\) affine variables the \(s\) columns differentiating
coefficients in a \(p\)-basis. Regularity in dimension \(u\) is
equivalent to rank \(l-u\). Indeed for residue field \(F\),
\(\log_p[F:F^p]=s+\operatorname{trdeg}_K F\). The residue map modulo
the maximal ideal square splits over \(\mathbb F_p\) by lifting a
\(p\)-basis of \(F\) and lifting \(p\)-th powers by powers. The
specified powers are the only basis relations over \(F^p\). Thus
absolute cotangent dimension is embedding dimension plus
\(\log_p[F:F^p]\), giving the test by the dimension formula. Add
rows for independence of marking equations. In characteristic zero
smoothness minors suffice on the limit. On actual fields regular
charts and strata spread to smooth absolute charts over \(k\) by
localization and shrinking.
\end{proof}

Flattening and Hilbert polynomials put intersection numbers of retained
Cartier classes in finite lists. For birational maps between regular
models the relative canonical divisor itself has bounded equations.
On a bounded affine graph of \(\pi:V\to W\) in \(W\times\A^l\),
both source and ambient local rings are regular, hence the immersion
is regular. Choose \(l\) defining equations \(f_i\) locally from the
bounded list by Nakayama. Each generation open is the complement of
the quotient ideal module support, bounded by the kernel calculation.
In the added coordinates \(x_j\) adjunction gives in local frames
\[
 K_V-\pi^*K_W=\divisor\det(\partial f_i/\partial x_j).
\]
Wedging the absolute base-model form with the \(df_i\) leaves just
the added directions. Birationality gives generic nonvanishing and
the formulas agree up to units, testing signed crepant identities
even over imperfect fields.

\subsection{Birational systems with a principal lc marking}\label{main:scale-sec}

We adapt §§\hyperref[BG-chap-grade-target-and-reduction-to-the-bare-ample-model]{I.4.1}--\hyperref[BG-chap-grade-canonical-recovery-of-bare-and-marked-fano-models]{I.4.12} to bound birational grades of integral
polarizations and anticanonical volumes, including at a fixed prime.
A graph estimate controls exceptional support and a component of a
big principal marking controls the grade.

\subsubsection{Two estimates on the graph}

Let \(T/k\) be normal quasi-projective of dimension \(d_1\),
\((T,\Theta)\) rational klt with \(\Theta\ge0\). Take a finite
system of an integral \(\Q\)-Cartier Weil divisor with image closure
\(Z\subset\PP^N\) of positive dimension and normalized graph
\(T\xleftarrow{\pi}G\xrightarrow{g}Z\). By ratios, each section
divisor pulls back to its hyperplane pullback plus a common rational
divisor \(F_0\), effective by varying the hyperplane.

\begin{lemma}[Orders of the fixed divisor on the graph]\label{main:graph}
For a \(\pi\)-exceptional prime \(R\) on \(G\) put
\(A=A_{T,\Theta}(R)\). Then
\begin{equation}\label{main:graph-basic}
 R(F_0)\ge\frac{A}{2(d_1-1+A)} .
\end{equation}
If \(R\) dominates \(Z\), of dimension \(e>0\), and hyperplanes
generate jets through order \(l\ge1\) on a dense smooth open of \(Z\),
then also
\begin{equation}\label{main:graph-jets}
 R(F_0)\ge\frac{lA}{2e}.
\end{equation}
\end{lemma}

\begin{proof}
Following \hyperref[BG-chap-grade-the-graph-estimate]{§I.4.5.1} put \(K_G+B^0=\pi^*(K_T+\Theta)\),
\(c=d_1-1+A\) or \(e/l\), respectively. Failure gives sub-klt
\(B^0+2cF_0\) on a smooth open meeting \(R\), with \(R\) smooth
and no other component of \(\Supp B^0\cup\Supp F_0\). In the second
case require fibre dimensions \(d_1-e,d_1-1-e\) for \(g,g|_R\)
and image in the jet open.

Over general closed \(x\in\pi(R)\) a positive-dimensional fibre
component in \(R\) meets this open and retains its dimension under
\(g\) by finiteness of \((\pi,g)\) onto the graph. Take good
points \(y,y'\) on it of distinct images \(s,t\). Let
\(\mathfrak b_s,\mathfrak b_t\) on \(Z\) be the ideals of hyperplanes
through the respective points, requiring order \(\ge l\) in the
second case. Each point is isolated in its zero set, by pure initial
powers in regular parameters for jets. Choose \(t\notin V(\mathfrak b_s)\)
and \(s\notin V(\mathfrak b_t)\). After shrinking the jet kernels
form bundles, so each excluded condition is closed on the product
of good opens and proper by isolation.

For \(m>0\) clearing the Cartier period, take the base ideal on
\(T\) of products of \(m\) columns from each subsystem in the
invertible \(2m\)-multiple. On \(G\) this is
\(\cO_G(-2mF_0)(\mathfrak b_s\mathfrak b_t\cO_G)^m\).
Give it exponent \(c/m\). On a projective log resolution dominating
\(G\) take the union of divisors of crepant coefficient \(\ge1\),
including the ideal contribution. Its image \(N\) on \(G\) meets
\(\pi^{-1}(x)\) in a connected or empty set, the image of the
resolution fibre in this union by \cite[Proposition~6.1]{LB}.

In the first case blowing up \(y\) gives discrepancy \(d_1-1+A\)
for \((G,B^0)\), with unweighted ideal order \(\ge m\) from the
\(s\)-columns alone. Hence \(y\in N\) by the normal crossings test.
In the second, a component of \(g^{-1}(s)\) through \(y\) has
codimension \(e\) and extends off \(R\) by the fibre dimensions.
At its generic point the blowup order (the prime if \(e=1\)) has
discrepancy \(e\) and ideal order \(\ge ml\). Closedness again
gives \(y\in N\). Likewise \(y'\in N\). Near \(y\) the pair is
sub-klt off \(g^{-1}(s)\), so finiteness over \((x,s)\) isolates
\(y\) in a connected set containing \(y'\), a contradiction.
\end{proof}

\subsubsection{A common arithmetic estimate}

\begin{theorem}[Birational grades from a principal lc marking]\label{main:scale}
Let \(K_0/k\) be an actual field of transcendence degree \(s\).
Let \(Y^\circ/K_0\) be projective normal of Fano type with constants
\(K_0\), dimension \(r>0\), \(r+s\le d\), \(\Q\)-Cartier canonical
divisor and bare log discrepancies \(\ge\epsilon>0\). Let \(L^\circ\)
be nef and big, integral Weil and \(\Q\)-Cartier. Suppose for positive
integers \(n,\ell\) there are effective rational divisors
\(\Omega^\circ,G^\circ\) with
\[
 (Y^\circ,\Omega^\circ)\ \text{lc},\qquad
 n(K_{Y^\circ}+\Omega^\circ)\sim0,\qquad
 G^\circ\sim_\Q K_{Y^\circ}+\ell L^\circ .
\]
In the dimension-only prime range a system of grade
\(b=b(d,\epsilon,n,\ell)\) of \(L^\circ\) is birational.
If \(L^\circ=-K_{Y^\circ}\) is ample, \((L^\circ)^r\) is bounded
in terms of the same data.
\end{theorem}

\begin{proof}
Unqualified numbered paragraphs and equations prefixed C refer
to §§\hyperref[BG-chap-grade-target-and-reduction-to-the-bare-ample-model]{I.4.1}--\hyperref[BG-chap-grade-canonical-recovery-of-bare-and-marked-fano-models]{I.4.12}. We adapt §§\hyperref[BG-chap-grade-an-actual-birational-grade-and-a-moving-subvariety]{I.4.2}--\hyperref[BG-chap-grade-bounded-regular-models-and-fractional-discrepancies]{I.4.4} and \hyperref[BG-chap-grade-an-actual-field-consequence-for-the-last-vertical-case-of-d]{§I.4.11} to actual fields
at fixed or varying primes. For the graph and mixed intersection
we use the method of \hyperref[BG-chap-fibre-g2.-locating-the-estimate-that-needs-a-new-argument]{G2--G4}, especially \hyperref[formula:G4]{(G4)}--\hyperref[formula:G5]{(G5)}, whose prime bound
for prescribed index and gap has different quantifiers.

Take the birational ample model \(Y\) of \(L^\circ\), semiample
by \S\ref{main:conventions}, with pushforwards \(L,\Omega,G\).
Fano type descends by \hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{§I.2.26}, first taking a small
\(\Q\)-factorialization on the spread if needed, as the composite
remains a birational contraction. On a spread \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7}
gives regularity of \(E=K_0(Y)\) over \(K_0\). Pushing down and
pulling back the principal identity for an ample multiple shows
\(L^\circ\) is pulled back from integral \(\Q\)-Cartier \(L\),
so all grades pull back. In compatible canonical frames,
\[
 n(K_Y+\Omega)=\divisor\phi,\qquad
 G+\Omega\sim_\Q\ell L,\qquad
 G^\circ+\Omega^\circ=(G+\Omega)^* .
\]
The first identity pulls back crepantly. The last uses the
\(\Q\)-Cartier sum on \(Y\), where \(K_Y\) may be merely Weil.

\proofstep{main:scale}{a}
\begin{sublemma}[Cartier trace after scalar extension]\label{res:s1-trace}
On the ample model \(Y\) above, for \(m\ge0\) integral and \(q=p^a\), top Cartier on the smooth absolute spread and the
projection formula in codimension one give in rational frames
\begin{equation}\label{ca:pol-trace}
 H^0(Y,qmL+(1-q)K_Y)\longrightarrow H^0(Y,mL).
\end{equation}
After extension to algebraically closed \(\mathcal K/K_0\), relative
trace on the smooth locus maps the extended actual input space into
the extended actual output space. For fixed \(Y,L\), the residual twists \(\cO_Y(lL-uK_Y)\), \(0\le u<n\), supply fixed jets as \(l\to\infty\) and growing jets at any fixed slope below the one- or two-point ample threshold at smooth points off the fixed supports.
\end{sublemma}
\begin{proof}
Take separating tuples
\(t=(t_1,\dots,t_s)\) of \(K_0/k\), \(y=(y_1,\dots,y_r)\) of
\(E/K_0\), frames \(dt\wedge dy,dy\) and an independent rational
frame for \(L\). For an actual input
\(f=\sum_{0\le\alpha,\beta<q} c_{\alpha\beta}^q y^\alpha t^\beta\)
with \(c_{\alpha\beta}\in E\) and coordinatewise bounds, the
relative output is
\begin{equation}\label{loc:relative-Cartier}
 \sum_\beta c_{(q-1)\mathbf1,\beta}\,t^{\beta/q}.
\end{equation}
Indeed \(y\) remains separating and \(\mathcal K\) is perfect.
Each coefficient before scalar multiplication is the absolute output
for \(t^{(q-1)\mathbf1-\beta}f\), base functions being units at
horizontal primes. Apply inverse Frobenius linearity. Geometric
integrality embeds the extended systems in rational sections, and
flat base change gives all geometric sections in Cartier grades.

Remaining \(L\)-grade tending to infinity supplies a unit or fixed
jet in the shifted input. Write \(q-1=jn+u,\ 0\le u<n\), represent
\(-jnK_Y\) by \(jn\Omega\), and use \(\cO_Y(lL-uK_Y)\),
\(l\to\infty\). Apply Serre generation and jet separation at smooth
points off fixed supports for the finite residue sheaves modulo
the individual Cartier period. For growing jets below the one- or
two-point ample slope pull the extended residue sheaves to the
blowup and apply Serre vanishing as in \hyperref[BG-chap-grade-diagonal-exponents-and-trace]{§I.4.2.1}. They are invertible
at the chosen points and the blowup is an isomorphism elsewhere.
\end{proof}

\proofstep{main:scale}{b}
\begin{sublemma}[Diagonal pivots and a birational grade]\label{res:s1-pivots}
Use the systems of \(L\) on \(Y\) in \hyperref[res:s1-trace]{Lemma~\ref*{res:s1-trace}}. As in \hyperref[BG-chap-grade-diagonal-exponents-and-trace]{§I.4.2.1} at the diagonal \(x\) over \(\overline E\), take Taylor
pivots of the actual grade systems extended as vector spaces, ordered
by total degree then lexicographically. Let \(\mathcal B\) be the
closed convex hull of pivot exponents divided by grade. Denote its coordinate suprema in decreasing order by \(\lambda_1,\ldots,\lambda_r\). If \((\alpha+\mathbf1)/m\in\operatorname{int}\mathcal B\) for \(\alpha\in\mathbb Z_{\ge0}^r\) and \(m>0\) integral, then \(\alpha\) is a pivot in grade \(m\). The grade \(b=\lceil(4r+1)/\lambda_r\rceil\) is birational and supplies first jets on a dense smooth open. For \(L=-K_Y\) one has \(\lambda_r\le r+1\).
\end{sublemma}
\begin{proof}
In relative
étale coordinates the expansion columns are over \(E\) and centre
motion is over \(K_0\). A pivot \(\alpha\) gives \(\alpha-\beta\)
if \(0\le\beta\le\alpha\) and \(\binom{\alpha}{\beta}\ne0\) in the
field. Indeed in a constant basis choose a witness over \(E\) with
first monomial \(z^\alpha\). Move the centre by \(h\) at fixed
argument and take the coefficient of \(h^\beta\). In the expansion
in \((z-h)^\gamma\) nothing below \(z\)-degree
\(|\alpha|-|\beta|\) contributes, and there only constant terms
of moving coefficients with \(|\gamma|=|\alpha|\) contribute.
Subtraction preserves the tie order with first multiplier
\((-1)^{|\beta|}\binom{\alpha}{\beta}\). Thus whole coordinates
can be deleted and exponents in total degree \(<p\) decreased
arbitrarily.

Order the coordinate suprema \(\lambda_i\) of the divided exponents
decreasingly after fixing the tie rule. They are positive by a very
ample multiple and finite by intersecting a Cartier power with
general hyperplanes through the smooth point. Deletion puts the axis
simplex in \(\mathcal B\). Counting in the box of widths \(m\lambda_i\)
in large divisible grades gives \(L^r\le r!\prod_i\lambda_i\)
by the Hilbert polynomial. Compression gives
\[
 (\alpha+\mathbf1)/m\in\operatorname{int}\mathcal B
 \quad\Longrightarrow\quad \alpha\text{ occurs in grade }m,\qquad m>0 .
\]
Realize the slightly larger rational point with denominator
\(m-\delta\) by clearing a rational convex combination and multiplying.
Repeat its witness as often as fits below
\(q(\alpha+\mathbf1)-\mathbf1\) coordinatewise. The residual exponents
are bounded and the strict grade slack supplies the missing monomial
and unit as above. In a volume frame at \(x\), the trace \eqref{ca:pol-trace} of \hyperref[res:s1-trace]{Lemma~\ref*{res:s1-trace}}
retains the desired exponent first. For \(L=-K_Y\) the input has
grade \((m+1)q-1\), giving the same test with denominator \(m+1\)
for \(m\ge0\). Testing a unit vector at grade zero gives
\(\lambda_r\le r+1\).

Put \(b=\lceil(4r+1)/\lambda_r\rceil\). Pure powers of slopes
\(>\lambda_r/2\) on every axis give nef slopes
\(\lambda_r/2,\lambda_r/4\) at one and two points on a dense
smooth open as in \hyperref[BG-chap-grade-diagonal-exponents-and-trace]{§I.4.2.1}. Their initial monomials isolate the point.
For any curve a Cartier power of a witness missing it bounds its
degree below by slope times multiplicity. Combine both inequalities
for curves through two points. As \(b\lambda_r/4>r\) and
\(b\lambda_r/2>r+1\), slightly smaller ample slopes supply trace
input jets of lengths \(r(q-1)\) at two points or \(r(q-1)+q\)
at one. Thus grade \(b\) separates geometric points on an open
and gives first jets, proving birationality.
\end{proof}

Suppose \(b\to\infty\), or for the volume assertion take ample
\(L=-K_Y\) with \(L^r\to\infty\). In either case \(b\lambda_r\)
is bounded. Fix dimensions and \(n,\ell\) on a subsequence, with
fixed admissible prime or primes tending to infinity. If \(b^rL^r\)
stays bounded use \(j=0,\ K=K_0,\ U=Y,\ P=L\) in the degree
estimates below.

\proofstep{main:scale}{c}
\begin{sublemma}[The moving component of bounded degree]\label{res:s1-moving}
With \(x,b\) as in \hyperref[res:s1-pivots]{Lemma~\ref*{res:s1-pivots}} and \(b\lambda_r\) bounded, suppose \(b^rL^r\to\infty\). Let \(Z_t(x)\) be the common
zero locus of all extended grade-\(m\) sections of order \(>tm/b\)
at \(x\) for all \(m>0\), and put
\(T_i=\sup\{t:\operatorname{codim}_x Z_t(x)\ge i\}\). After passage to a subsequence there is an index \(1\le j<r\) with \(T_j,b\lambda_j\to\infty\) and \(T_{j+1}=O(1)\). For \(t_0=2T_{j+1}\), eventually \(Z_{t_0}(x)\) has a unique component of dimension \(r-j\) through \(x\). Its reduction \(S\) is smooth at \(x\) and satisfies \(1\le\deg\overline{\phi_b(S)}\le (bL)^{r-j}S=O(1)\).
\end{sublemma}
\begin{proof}
As in \hyperref[BG-chap-grade-thresholds-and-the-small-component]{§I.4.2.2},
\[
 b\lambda_i\le T_i\le r!b\lambda_i,\qquad
 \prod_iT_i\le b^rL^r\le r!\prod_i b\lambda_i .
\]
For the lower bounds use \(i\) pure powers with complementary
parameters. Choose decreasing thresholds strictly below the \(T_i\).
At step \(i\), by codimension finitely many witnesses raised to a
common grade avoid collectively the generic points of the remaining
components through \(x\). Cut by a general combination and take
Cartier powers. Discard components missing \(x\) by nonnegative
degree against the remaining ample factors. In a regular local ring
the length of a parameter ideal dominates the product of the orders.
Raise parameters to powers giving common order, compare Hilbert--Samuel
multiplicities with that power of the maximal ideal and divide out
the powers by regularity of the sequence. Increasing the thresholds
to their suprema gives the product bound, hence the remaining upper
bounds.

After a subsequence let \(j\) be the last divergent index,
\(1\le j<r\), and put \(t_0=2T_{j+1}\). Take a reduced integral
component \(S\) of \(Z_{t_0}(x)\) through \(x\) of dimension \(r-j\).
For a grade-\(m\) section of orders \(R,u\) at \(x,\eta_S\) and
\(v>0\) with \(vu<1\), insert \(\lfloor vq\rfloor\) copies into
\eqref{ca:pol-trace} with output grade \(a=\lceil vm+rb+1\rceil\).
At a smooth general point of \(S\) the product has order \(<q\).
Up to \(r(q-1)\) first-jet factors of grade \(b\) and the growing
remainder supply a complementary monomial to a lowest term through
precision \(r(q-1)\). The trace has nonzero constant there and order
\(\ge vR-r-o(1)\) at \(x\), over one algebraically closed field by
\eqref{loc:relative-Cartier}. Thus \(vR-r\le t_0a/b\). Taking
\(v\to1/u\), or \(v\to\infty\) for \(u=0\), gives
\[
 R\le t_0m/b+cu,\qquad c=r+(r+2)t_0.
\]
Choose the first \(j\) proper cuts above with orders
\(>3m_iT_i/(4b)\) in grades \(m_i\). Eventually they contain \(S\)
with orders \(\ge m_iT_i/(4bc)\) at \(\eta_S\) by this estimate.
The length calculation there gives the analogue of \hyperref[formula:C4]{(C4)},
\[
 1\le\deg\overline{\phi_b(S)}\le(bL)^{r-j}S
 \le(4c)^j b^rL^r/\textstyle\prod_{i\le j}T_i=O(1).
\]
On the graph replace each free hyperplane by \(bL\) in turn, using
effectivity of the difference and nefness of the other factors.

Take a geometric generic point \(y\) of \(S\) over \(\overline E\)
in a larger algebraically closed field. It is generic on \(Y\)
over \(K_0\) since \(x\in S\). The order bound implies
\(Z_{t_0}(y)\subset Z_{(1+c)t_0}(x)\) after extension. Indeed order
\(>(1+c)t_0m/b\) at \(x\) forces order \(>t_0m/b\) at \(\eta_S\),
and the old order kernels commute with extension by finite jets.
Every component on the right through \(y\) contains \(S\), hence
equals \(S\) by codimension at \(x\) since \(T_j\to\infty\).
Transport \(x\) to \(y\) over \(K_0\), extending the field
isomorphism to algebraic closures and working in a common overfield.
Each dimension-\((r-j)\) component goes to \(S\), proving uniqueness
at \(x\). Transport back from the smooth generic point gives smoothness.
\end{proof}

\smallskip\noindent\emph{The field of the moving component.}
Follow §§\hyperref[BG-chap-grade-contraction-and-fields]{I.4.3.1}--\hyperref[BG-chap-grade-intrinsic-jets-of-unbounded-order]{I.4.3.4} with \(j>0,\ u=r-j\). We seek
\(K_0\subset K\subset E\) relatively algebraically closed in \(E\),
of transcendence degree \(j\) over \(K_0\). Its graph must have actual
generic fibre of bounded \(bL\)-degree, and ratios generating this
same \(K\) in relative grade \(O(b)\) must supply jets of growing
order on a dense smooth open of the absolute image of dimension
\(s+j\). Passing to \(p\)-th powers could lose the degree bound
through the constants of the generic fibre.

\proofstep{main:scale}{d}
\begin{sublemma}[The scalar field and geometric generic length]\label{res:s1-field}
For \(S\) of \hyperref[res:s1-moving]{Lemma~\ref*{res:s1-moving}} put \(u=r-j\). In fixed projective coordinates over \(K_0\) let \(K'\) be generated
over \(K_0\) by the reduced echelon rows in all degrees of the
homogeneous ideal of the reduced geometric image
\(\overline{\phi_b(S)}\). Along this subsequence \(E'=EK'\) is regular over \(K'\) of transcendence degree \(u\), and \(K=K'\cap E\) is relatively algebraically closed in \(E\) with \(\operatorname{trdeg}_{K_0}K=j\). A bounded \(p\)-power \(Q\), eventually one for growing primes, satisfies \((K')^Q\subset K\). For the actual generic fibre \(U\) of the normalized graph of generators of \(K/K_0\) and the pullback \(P\) of \(L\), \eqref{ca:pol-scale} holds with geometric generic length \(\mu=[K':K]/[E':E]\).
\end{sublemma}
\begin{proof}
Fix an integer \(R_0>t_0\) on the
subsequence. Compression and \(b\lambda_j\to\infty\) eventually
give pivots \(R_0e_i\), \(1\le i\le j\), in grade \(b\).
Choose witnesses over \(E\). Together with the last \(u\) parameters
they cut length \(\le N=R_0^j\) at \(x\) by monomial reduction.
They vanish on \(S\), hence define a local complete intersection
with component \(S\) before the last \(u\) cuts.

Contract the prime of \(S\) to \(Y_E\) and extend to \(\overline E\).
All conjugate components contain the \(E\)-rational diagonal \(x\)
and lie in \(Z_{t_0}(x)\) by the order kernels over \(E\).
Uniqueness leaves one geometric component of generic length \(\le N\).
Indeed the complete intersection ring surjects locally onto the
extended ring, and multiplicity associativity for the last \(u\)
parameters bounds the generic length of the complete intersection
by the local length. The birational chart gives the same bound on
the image. The geometric generic length is a \(p\)-power. After
separable extension, each adjunction of a \(p\)-th root on the
residue field preserves a field or gives length \(p\). Filtering
the old generic ring gives multiplicativity, and the geometric
multiplicities occur at a finite stage. At fixed prime take a fixed
\(p\)-power \(Q\ge N\), at growing primes eventually \(Q=1\).

A form vanishes on the reduction precisely when its \(Q\)-th power
vanishes on the extended scheme. The generic test suffices by
injection on affines into the scalar extension of the fraction
field. Testing powers is linear over \(E\) in the powered coefficients
at powered monomials. Perfection of \(\overline E\) and commutation
of echelon reduction with powering give \((K')^Q\subset E\).

Rows through the bounded degree \(h_0\) of the reduced image suffice.
Over the algebraic closure, project generally to \(\PP^{u+1}\)
to separate any exterior point by an image equation of degree
\(\le h_0\), choosing by dimension a fibre there missing the variety.
For generic reducedness project finitely and generically étale to
\(\PP^u\) by the cotangent test at a smooth point. Adjoining each
remaining linear coordinate separately gives equations of degree
\(\le h_0\) with nonzero derivative in that coordinate by separability,
hence independent conormals. Linear spaces need only linear equations.
Over the field of rows through \(h_0\) reduce their common zero
scheme. It is geometrically irreducible and geometrically generically
reduced by these tests. After extending to the algebraic closure of
the row field, injection into the extended fraction field, a reduced
zero-dimensional localization, gives reducedness everywhere. The
image and its entire ideal descend by flat base change.

Transport from \(x\) to a geometric generic \(y\) of \(S\) fixes
the rows by uniqueness. Thus a relation on the projective coordinates
at \(x\) over \(K'\) holds at \(y\), hence on the image, and conversely
by evaluation. Its field is \(E'=EK'\) since ratios at \(x\)
generate \(E/K_0\). Thus \(E'/K'\) is regular of transcendence
degree \(u\). Set \(A=(K')^Q,\ K=K'\cap E\). Then \(A\subset K\),
\(E'^Q\subset E\) and regularity makes \(K\) relatively algebraically
closed in \(E\). By finite \(p\)-rank over the perfect constant field,
\[
 \operatorname{trdeg}_{K_0}K=j,\qquad
 [K':K]\le Q^{s+j},\qquad [E':E]\le Q^{s+r}.
\]

Let \(U\) be the actual generic fibre of the normalized graph of
any generating system of \(K/K_0\), and \(P\) the pullback of \(L\).
The geometric generic length \(\mu\) satisfies
\(\mu[E':E]=[K':K]\) by a composition series of the local Artinian
ring \(E\otimes_K K'\) with residue \(E'\), regular over \(K'\)
so further geometric extension preserves the generic length.
Evaluation identifies the reduced geometric image in
\(Y_{\overline E}\) with \(S\), of degree one on reduced fields.
Thus even without separable generation of \(E/K\),
\begin{equation}\label{ca:pol-scale}
 b^uP^u=\mu(bL)^uS=O(1).
\end{equation}
Changing generators preserves \(U\) and this formula, as scalar
images of the same field, graphs and normalizations agree over
dense opens.
\end{proof}

For instance, with independent \(a,v,y,z\), take \(K_0=k(a,v)\),
\(E=K_0(y,z)\), \(\alpha^p=a,\ \beta=y+\alpha z\),
\(K'=k(\alpha,v,\beta)\), \(Q=p\). Then
\[
 A=k(a,v^p,y^p+az^p),\qquad K=K_0(y^p+az^p),\qquad E'=E(\alpha).
\]
Differentiation in \(\alpha\) fixing \(y,z,v\) has kernel \(E\)
in \(E'\). On \(K'\) it acts as \(\partial_\alpha+z\partial_\beta\),
so both partial derivatives must vanish in the kernel since \(z\)
is transcendental over \(K'\). Thus \([K:A]=p,\ [K':K]=p^2\),
\([E':E]=p,\ \mu=p\), illustrating both the intersection and the
generic length.

\smallskip\noindent\emph{Simultaneous restriction.}
For all \(j\) use an actual nonzero grade-\(b\) denominator of
section divisor \(D_0\). Take separating relative grade-\(b\)
ratios \(y_1,\ldots,y_r\) on this chart and adjust \(\phi\) to
the frame \(\omega=dt\wedge dy\). Only one denominator differential
survives, so \(J=(r+1)D_0+K_\omega\ge0\). Thus \(n(J+\Omega)\)
is an effective actual section divisor of grade \(n(r+1)b\)
even for merely Weil \(K_Y\). If \(j=0\), put \(u=r\) and proceed
to the signed model with the given \(b^rL^r=O(1)\) in place of
\eqref{ca:pol-scale}.

Assume \(j>0\). A common multiplier of a list in \(E\) is an actual
nonzero section of grade \(a=O(b)\) remaining a section in that grade
after multiplication by each entry. Equivalently one section divisor
bounds all poles. This property survives \(K_0\)-linear combinations,
bounded-length products, division by one common nonzero entry and
roots lying in \(E\). List length is unrestricted, so simultaneous
linear systems require a common pivot minor.

\proofstep{main:scale}{e}
\begin{sublemma}[Simultaneous restriction and generators of the field]\label{res:s1-multiplier}
Use \(K',E',K,Q\) of \hyperref[res:s1-field]{Lemma~\ref*{res:s1-field}} and put \(A=(K')^Q\). For a list in \(E\) with a common multiplier, a maximal \(K'\)-independent sublist in \(E'\) has bounded size. The \(Q\)-th powers of all expansion coefficients admit one multiplier of grade \(O(b)\), independently of the list length. Both \(A\) and \(K\) have generating lists over \(k\) with a common multiplier of grade \(O(b)\).
\end{sublemma}
\begin{proof}
All Taylor coefficients through fixed order in \((t,y)\) of such
a list admit one multiplier. At a horizontal prime use adapted
absolute smooth parameters on the spread. Expanding a negative
uniformizer power increases a pole by at most the Taylor order,
and regular entries stay regular. The linear coordinate change has
determinant of order \(J(R)-(r+1)D_0(R)\). Base coordinates are
units and \(y_i\) have poles bounded by \(D_0\). The adjugate for
the inverse and formal recursion through fixed order bound all
losses by a constant times the sum of the multiplier divisor,
\(D_0\) and \(n(J+\Omega)\) at \(R\). Where zero all expansions
and inverses are integral, elsewhere the sum is at least one,
absorbing bounded additive losses. Thus a bounded power of the
product of these sections works. Setting base increments to zero
gives relative Taylor columns without factorial denominators.

For such a list express all entries on a maximal \(K'\)-independent
sublist in \(E'\). We claim the sublist has bounded size and the
\(Q\)-th powers of all matrix entries admit one multiplier in \(E\).
We account for possibly nonreduced intersections.
\begin{enumerate}
\item On \(S\) every nonzero combination with scalars frozen at
\(x\) has order at \(x\) bounded by a constant \(B\ge1\).
Multiply by the common grade-\(a\) section, a unit in its local
frame at \(x\), and take a Cartier power. On the graph of \(S\)
cut by \(u-1\) general image hyperplanes through \(x\), none for
a curve. Their base locus is just this point by the birational
chart, so they meet the divisor properly and cut a smooth local
curve there. Dividing out the power, the intersection degree is
\(\le a b^{u-1}L^u S=O(1)\) by replacing the free hyperplane by
\(bL\) successively against nef factors. Geometric integrality
over \(K'\) preserves independence, hence jets through \(B\) detect
rank and bound the sublist size.

\item Choose the ratios \(y_i\) above so the last \(u\) are
parameters on \(S\) and their increments together with the \(j\)
witness equations cut length \(\le N\) at \(x\). Both are nonempty
open conditions on linear choices. Ratio differentials span, and
matching the original complementary linear terms retains the
initial monomial bound. Nakayama tests length \(\le N\) modulo
the \((N+1)\)-st maximal ideal power. Use density for simultaneous
choices over \(K_0\). In these coordinates recompute the whole
order-\(\ge R_0\) kernel of grade-\(b\) ratios. A common minor for
the bounded jet rows gives one multiplier for a basis. Choose \(j\)
\(K_0\)-linear combinations retaining the length test. They vanish
on \(S\) and their expansions through \(NB\) with kernel coefficients
frozen admit one multiplier.

\item In the completed quotient by these equations the first \(j\)
increments satisfy monic equations of degrees \(\le N\) over
the series ring in the last \(u\). Lift a basis modulo the last
variables, use completeness for finite generation and apply the
determinant trick. Any series graph through the origin solving
the equations through degree \(NB\) solves the monic equations
to that precision. Extend total order from the fraction field of
the last series ring to a splitting field. Each first coordinate
differs from some root by order \(>B\), else the product of the
differences has order \(\le NB\). Thus graph jets through \(B\)
give at most \(N^j\) points.

\item Fix an invertible jet minor of the independent columns on the
true graph, adjoining its inverse by a product equation. Using only
these columns and the \(j\) equations gives boundedly many coefficients
and equations of bounded degree. Projecting geometric solutions
to jets through \(B\) and the inverse minor still gives a finite
set. In the universal family over \(\mathbb Z\), finiteness of the
projected set is constructible by constructibility of images and
fibre dimensions. On each reduced irreducible parameter piece
there, projected coordinates satisfy monic equations over its generic
field. Clear coefficient denominators and shrink off the constructible
locus where any solution fails. Noetherian induction gives finitely
many descriptions.

\item The true graph coefficients lie in \(E'\) by smoothness at
the \(E'\)-valued diagonal of the image over \(K'\) and formal lifting
in the last increments. Extend a prime order of \(Y\) to \(E'\)
keeping its normalization on \(E\). In a monic equation with
coefficients of orders \(\ge-D,\ D\ge0\), roots have order
\(\ge-D\) by the unique least term test. Thus the finite descriptions
bound poles of the true graph jets and inverse minor by one section
divisor of grade \(O(b)\). Cramer's rule inserts every further column
linearly. Powering by \(Q\) returns the answers to \(E\) with
multiplier grade \(O(b)\), proving the claim.
\end{enumerate}

Apply this to all monomials in the grade-\(b\) ratios through
degree \(h_0\), grouping by degree with the same denominator.
Choosing independent columns from the right expresses dependent
columns on later ones, giving the echelon kernel rows up to signs.
Thus generators of \(A\), including the powered rows for all linear
relations, admit one multiplier. Include generators of \(K_0^Q\)
at no relative cost.

It remains to recover \(K\) inside \(K'\).
For a \(p\)-power \(q\), Taylor expansion in
\(Y_0=(t_1,\ldots,t_s,y_1,\ldots,y_r)\) modulo \(q\)-th powers
of all increments detects \(E^q\)-linear ranks. The \(Y_0^\nu\),
\(0\le\nu_i<q\), form an \(E^q\)-basis of \(E\). In this box
powered coefficients are constant and basis translation invertibly
triangular. Solving on independent columns recovers the true
\(E^q\)-coefficients of any element of their span by uniqueness.
For bounded \(q\) all entries and solutions on one common minor
still admit one multiplier.

For \(Q=1\) we have \(A=K\). Otherwise choose an absolute separating
tuple \(u_1,\ldots,u_{s+j}\) for \(K'/k\) among unpowered row and
base generators, possibly omitting some \(t\). Put \(T_i=u_i^Q\).
The \(u^I,\ 0\le I_i<Q\), form an \(A\)-basis of \(K'\).
Expand in the ambient \(Q\)-box
\(T^I=\sum_\nu e_{I\nu}^QY_0^\nu\) with \(e_{I\nu}\in E\)
admitting one multiplier. For \(d_I\in A\), powering and testing
membership in \(E^Q\) gives
\[
 \sum_I d_Iu^I\in E
 \quad\Longleftrightarrow\quad
 \sum_I d_I e_{I\nu}=0\quad(\nu\ne0).
\]
Express \(e_{I\nu}\) on a maximal \(K'\)-independent sublist by
simultaneous restriction. The resulting equations over \(K'\)
have coefficients \(\beta\) whose powers \(\beta^Q\) admit one multiplier.

To expand \(\beta\) over \(A\), put
\(D'=E^{Q^2},\ L'=(E')^{Q^2}=D'A^Q=D'(T^Q)\), using
\(A=A^Q(T)\) and \(A^{Q^2}\subset D'\). Choose a \(D'\)-basis
\(d'_l\) of \(L'\) among \((T^Q)^J,\ 0\le J_i<Q\), using the
\(Q^2\)-box. These span since \(T_i^{Q^2}\in D'\). Regularity
of \(E'/K'\) extends the \(u_i\) to a separating tuple of \(E'/k\),
so \(T^I\) are independent over \(L'\) and \(d'_lT^I\) over \(D'\).
For \(\beta=\sum b_Iu^I\), expanding \(\beta^Q=\sum b_I^QT^I\)
in these products recovers \(b_I^Q\in L'\). The ambient \(Q^2\)-box
and roots in \(E\) give \(b_I\in A\) with one multiplier.
Solve the bounded system over \(A\). A solution basis gives a
basis of \(K/A\) by taking roots in \(E\) of \(\sum d_I^QT^I\).
Together with the generators of \(A\) this generates \(K\) with
a common multiplier.
\end{proof}

\proofstep{main:scale}{f}
\begin{sublemma}[Jets on the absolute scalar image]\label{res:s1-jets}
Along the subsequence of \hyperref[res:s1-field]{Lemma~\ref*{res:s1-field}} one can realize generators of \(K/K_0\) by ratios in a single actual system of relative grade \(a_1=O(b)\). After adjoining base coordinates and twisting on compactification, its absolute image has dimension \(s+j\) and its hyperplanes generate jets through orders \(l\to\infty\) on a dense smooth open. This holds both at a fixed prime and for growing primes.
\end{sublemma}
\begin{proof}
Write the grade-\(b\) ratios as \(f_i=\sum_{\nu=1}^h z_\nu c_{\nu i}\)
on a maximal \(K'\)-independent sublist \(z_\nu\). By \hyperref[res:s1-multiplier]{Lemma~\ref*{res:s1-multiplier}} the restriction
rank \(h\) is bounded even for unbounded list length, and
\(c_{\nu i}^Q\) admit one multiplier.

At fixed prime fix \(q=p^a\). Eventually every pivot on the first
\(j\) axes with coordinates \(<q\) occurs in grade \(b\) by compression
and \(b\lambda_j\to\infty\). The relative box rank over \(K_0E^q\)
is \(\ge q^j\), since common unit division preserves initial exponents
and the box ideal is the coordinate-independent Frobenius power of
the maximal ideal. Include \(t^If_i,\ 0\le I_l<q\), at no relative
cost. Their rank over \(E^q\) is \(\ge q^{s+j}\) since \(t^I\) are
independent over \(E^q\) by absolute separation. Extension to
\((E')^q\) loses at most a factor \([E':E]\). Multiplication by
the \(h\) basis elements bounds the new rank by \(h\) times that of
\(t^Ic_{\nu i}\) over \((K')^q\). Power by \(Q\) and extend from
\(A^q\) to \(K^q\), losing at most \([K:A]\le Q^{s+j}\). Thus
\[
 \{t^{QI}c_{\nu i}^{\,Q}\}_{I,\nu,i}
 \ \cup\ \{1,\ \text{the chosen generators of }K\}
\]
has linear rank \(\ge q^{s+j}/C\) over \(K^q\) and generates
\(K/K^q\) as a field, including \(t\) so \(K_0=K_0^q(t)\) is
present. The multiplier is independent of \(q\) since \(t^{QI}\)
comes from the base.

Recall the product argument of \hyperref[BG-chap-grade-intrinsic-jets-of-unbounded-order]{§I.4.3.4}. In a field extension of
degree \(n_1\) let \(V\) be a generating linear space of dimension
\(r_1\) containing \(1\), taking spans of products. For \(V\)
proper minimize \(\alpha=\dim HV-\dim H\) over nonzero \(H\)
with \(HV\) proper, then minimize \(h_1=\dim H\), scaling to
\(1\in H\). The product pairing for any nonzero linear functional
is nondegenerate. Since \((HV)^\perp V\subset H^\perp\), minimality
gives \(h_1\le n_1-h_1-\alpha\). For \(0\ne a\in H\) the growths
of \(H+aH,H\cap aH\) sum to \(\le2\alpha\) by the dimension
formula. The intersection contains \(a\), so grows by at least
\(\alpha\). If the sum filled the field after multiplication it
would grow by \(\ge n_1-2h_1+1>\alpha\), impossible. Thus the
intersection minimizes growth, so \(aH=H\) by minimal dimension.
Hence \(H\) is a subfield and \(\dim HV\ge\max(2h_1,r_1)\)
by generation. Therefore \(\alpha\ge r_1/2\) and products of
length \(1+\lceil2n_1/r_1\rceil\) suffice. For \(K/K^q\) a bounded
product length gives the entire box in grade \(O(b)\) independently
of \(q\). Taylor translation yields all absolute scalar jets through
\(q-1\) eventually for each fixed \(q\).

For growing primes \(Q=1,\ K=K',\ E=E'\). Fix \(l>0,\ a_0=s+j\)
and choose \(B_l\) using a common bound on \(h\) so
\[
 \binom{B_l+a_0}{a_0}>h\,a_0 l(B_l+1)^{a_0-1}.
\]
Eventually \(p>B_l\). Absolute jets of \(t^If_i,\ |I|\le B_l\),
have rank through \(B_l\) at least the left side. Indeed adjoin \(t\)
to the relative pivot coordinates. For \(|J|=k\le B_l\), take any
relative pivot on the first \(j\) axes of degree \(\le B_l-k\)
by compression. Lift \(\sum_i a_i\operatorname{jet}_{\rm rel}(f_i)\)
to \(\sum_i a_i\operatorname{jet}_{\rm abs}(f_i)\) keeping
\(a_i\in E\) constant, and multiply by \((\Delta t)^J\). Expanding
\(((t+\Delta t)-t)^J\) puts this in the \(E\)-span of absolute
jets of \(t^If_i,\ |I|\le k\). In base degree \(k\) it equals
\((\Delta t)^J\) times the chosen relative jet through \(B_l-k\).
Comparing least base degree then relative jets gives independence
and counting gives the bound. Total jet rank is independent of
separating tuple.

Substituting scalar parameters into ambient increments and multiplying
by the series of each \(z_\nu\) is linear on truncated jets.
Thus intrinsic jet rank of \(t^Ic_{\nu i}\) on \(K/k\) exceeds
\(a_0 l(B_l+1)^{a_0-1}\). The pivots through \(B_l\) are downward
closed by centre motion since \(p>B_l\). Their rank exceeds the
size of the union of the \(a_0\) strips where a coordinate is
\(<l\). Some exponent has every coordinate \(\ge l\), giving all
jets through \(l\) with relative multiplier grade independent of \(l\).

In either case choose a slowly growing jet order on the sequence.
Adjoin \(1\), generators of \(K\) and products with affine base
coordinates to make the graph relative at no relative grade cost.
One actual multiplier of grade \(a_1=O(b)\) works, with a base
twist on compactifying. The coordinate for \(1\) gives a frame, so
diagonal rank yields absolute jets through \(l\to\infty\) on a
dense smooth open of the scalar image of dimension \(s+j\).
\end{proof}

\proofstep{main:scale}{g}
\begin{sublemma}[A signed model and bounds for horizontal orders]\label{res:s1-signed}
For the ample model in the proof of Theorem~\ref{main:scale}, use \hyperref[res:s1-field]{Lemma~\ref*{res:s1-field}} or take \(j=0,\ K=K_0,\ U=Y,\ P=L\) with an actual birational grade \(b\) satisfying \(b^rL^r=O(1)\). The \(K\)-image of \(U\) by the original grade-\(b\) columns admits a regular projective resolution \(W\) of bounded presentation with signed SNC trace \(\Omega_W\) of bounded support and coefficients. For a bounded very ample \(H\) on \(W\), the degree estimates \eqref{ca:pol-degree} and order estimates \eqref{main:order-degree} hold for \(0\le D\sim_\Q a^\prime L\) and prime orders trivial on \(K\).
\end{sublemma}
\begin{proof}
Put \(u=r-j\). The actual \(K\)-image of the grade-\(b\) columns
is integral of field \(E\) by birationality on \(Y\). On a common
graph the free hyperplane satisfies \(bP\ge H_0\) in matching frames
by minima of column orders. Both are nef, so \(H_0^u\le b^uP^u=O(1)\).
Use Lemma~\ref{main:bounded-presentation} as in \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1} for a regular
projective resolution \(W\) and bounded marked refinements. At fixed
prime include Jacobian columns from a \(p\)-basis of \(K\) of length
\(s+j\), giving regular models and strata smooth on absolute spreads.
At growing primes use the characteristic-zero limit. Retain the
ratio columns for \(\omega\) alongside a \(K\)-basis of the image system.

Use a bounded very ample \(H\) on \(W\), and write \(\widehat D\)
for the trace of a \(\Q\)-Cartier divisor on \(Y\) at the horizontal
orders in the common field. Intersecting pullbacks on a common graph,
\hyperref[formula:C7]{(C7)} gives
\begin{equation}\label{ca:pol-degree}
 H^{u-1}\widehat L=O(1/b),\qquad
 H^{u-1}\widehat D=O(a'/b)\quad(0\le D\sim_\Q a'L).
\end{equation}
Indeed \(a_0H_0-H\) is effective up to linear equivalence for bounded
\(a_0\) by finite linear projection of the image and pushforward of
a general \(H\)-member as in \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1}. Telescoping against nef factors
bounds the first degree by \(a_0^{u-1}b^{u-1}P^u\). For every prime
order \(v\) trivial on \(K\),
\begin{equation}\label{main:order-degree}
 v_Y(D)\le v_W(\widehat D)\le(H^{u-1}\widehat D)A_W(v)
 \le C(a'/b)A_W(v).
\end{equation}
For the first step take an effective rational representative missing
the centre on \(Y\) and the same principal difference on \(W\).
The second is \eqref{main:ordinary-mult} on regular \(W\) by
absolute Cartier on a spread.

For the signed crepant trace \(\Omega_W\),
\[
 \divisor_W\phi=\widehat{n(J+\Omega)}-n(r+1)\widehat D_0,\qquad
 \Omega_W=\tfrac1n\divisor_W\phi-K_{\omega,W}.
\]
Both effective terms in the first identity have bounded degree by
\eqref{ca:pol-degree}. The polar degree of \(K_{\omega,W}\) is
bounded since \(\widehat D_0\) bounds the poles of \(y_i\) and base
differentials have no poles here. Duality and the Hilbert polynomial
of the bounded regular model in \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1} bound the signed canonical
degree. Thus \(n\Omega_W\) is integral with bounded supporting degree
and coefficients. Resolve its support to SNC by a further bounded
regular resolution, marking the exceptional locus too. Repeating
the bounds on this model retains the conclusions.
\end{proof}

\smallskip\noindent\emph{One component bounds the grade.}
If \(b\to\infty\), every prime \(R\) on \(W\) of \hyperref[res:s1-signed]{Lemma~\ref*{res:s1-signed}} eventually
satisfies, by \eqref{main:order-degree} and \(A_W(R)=1\),
\[
 A_{W,\Omega_W}(R)=A_{Y^\circ}(R)-R_{Y^\circ}(\Omega^\circ)
 \ge\epsilon-R_Y(G+\Omega)\ge\epsilon-C\ell/b\ge\epsilon/2 .
\]
The signed SNC test on this single marking gives
\begin{equation}\label{ca:pol-gap}
 A_{Y,\Omega}(v)=A_{W,\Omega_W}(v)\ge(\epsilon/2)A_W(v)
 \qquad(v\text{ trivial on }K).
\end{equation}

For \(j>0\) apply \eqref{main:graph-jets} of Lemma~\ref{main:graph} to the scalar system of \hyperref[res:s1-jets]{Lemma~\ref*{res:s1-jets}}
on the absolute spread of \(Y\) of dimension \(r+s\) with image
dimension \(s+j\). The half mixture of \(\Omega\) with a log Fano
witness is klt after shrinking, with discrepancy
\(\ge(\epsilon/4)A_W(v)\) on these orders. Products with affine
base generators make the scalar image relative on an open.
An exceptional prime \(v\) on the normalized graph dominating that
image has fixed order at least \(l\epsilon A_W(v)/(8(s+j))\).
A column of relative grade \(a_1=O(b)\) bounds it by \(O(A_W(v))\)
by \eqref{main:order-degree}, base twists being units. This excludes
such primes for \(l\to\infty\).

Thus every prime of \(U\) gives a prime of \(Y\) with identical DVR,
also clear for \(j=0\). Reading \(\Omega\) there gives effective
\(\Omega_U\ne0\) even for Weil \(\Omega\). Indeed for a log Fano
witness \(\Theta\), write \(\Omega\sim_\Q J_1+\Theta\) with
\(J_1=-(K_Y+\Theta)\) ample. Restrict by prime correspondence using
the pullback of \(J_1\) and nonnegative trace of \(\Theta\), without
pulling back individual Weil terms. The map \(U\to Y_K\) is finite
onto its image by finite normalization of the graph and passage to
the generic fibre. Thus the pullback is ample and \(u>0\).

For a prime \(v\) of \(\Omega_U\), \(v_Y(\Omega)\ge1/n\) as a
coefficient and \(A_{Y,\Omega}(v)\le1\). By \eqref{ca:pol-gap}
and \eqref{main:order-degree},
\[
 \frac1n\le v_Y(G+\Omega)\le\frac{C\ell}{b}A_W(v)
 \le\frac{2C\ell}{b\epsilon},
\]
a contradiction. Hence \(b\) is bounded. A common multiple works
by powers and products with a fixed section.

\smallskip\noindent\emph{Anticanonical volume.}
\proofstep{main:scale}{h}
\begin{sublemma}[Comparison of bare discrepancies]\label{res:s1-comparison}
Assume \(Y^\circ=Y,\ L=-K_Y\) with \(A_Y\ge\epsilon>0\), \(L\) ample and \(b\) bounded. On the bounded
signed model of \hyperref[res:s1-signed]{Lemma~\ref*{res:s1-signed}}, including \(K=K_0\) at bounded full scale in the
next section, there is some \(\eta>0\) on the subsequence such that
\begin{equation}\label{main:scale-gap}
 A_Y(v)\ge\eta A_W(v)\qquad(v\text{ trivial on }K).
\end{equation}
\end{sublemma}
\begin{proof}
Adapt §§\hyperref[BG-chap-grade-signed-marking-and-logarithmic-order]{I.4.7.1}--\hyperref[BG-chap-grade-the-uniform-comparison]{I.4.7.2} and \hyperref[BG-chap-grade-uniform-comparison-before-bounding-the-grade]{§I.4.11.4} to the actual fields. For two orders
choose a single rational member \(J'\sim_\Q L\) missing both centres
on \(Y\). Since \(\Omega-J'\) is rationally principal, at both orders
\[
 A_Y(v)=A_{W,\Omega_W}(v)+v_W(\widehat\Omega)-v_W(\widehat{J'}).
\]
By \eqref{ca:pol-degree} the last divisors have bounded degree.
Thus Lemma~\ref{main:excess}, \eqref{main:weight-bound} with this
common \(J'\), gives a uniform Lipschitz bound on monomial cones.
By the box principle any rational direction of maximum coordinate
one has a bounded positive integral multiple within fixed small
tolerance of a nonzero integral vector of discrepancy \(\ge\epsilon\).
Choosing tolerance below \(\epsilon\) divided by twice a positive
Lipschitz bound gives \(A_Y\) at least a uniform positive multiple
of the weight sum.

For arbitrary \(v\) let \(w\) be its monomial retraction, possibly
zero, and put \(R_v=A_W(v)-A_W(w)\ge0\). The signed SNC term
increases by \(R_v\), the first effective order cannot decrease
and the last increases by at most \(C_1R_v\) by
\eqref{main:excess-bound}. Also \(A_Y(v)\ge A_{Y,\Omega}(v)\ge R_v\).
Mixing a small fixed positive proportion of the previous comparison
into this bound proves \eqref{main:scale-gap}.
\end{proof}

\proofstep{main:scale}{i}
\begin{sublemma}[Mixed degree on the scalar tower]\label{res:s1-tower}
In \hyperref[res:s1-comparison]{Lemma~\ref*{res:s1-comparison}} suppose \(L^r\to\infty\). For the scalar image of \hyperref[res:s1-jets]{Lemma~\ref*{res:s1-jets}} there is a smooth projective model \(T\) of \(K\) with pulled hyperplane \(M\) and mixed degree \(\beta\) as in \eqref{loc:mixed-degree}. One has \(\beta(M)>0\) and, for a fixed rational \(\tau>0\) along the subsequence, the tower \(T\xrightarrow{\alpha_i}T_i\xrightarrow{\rho_i}T^{(q)}\), \(q=p^i\), satisfies \(\limsup_i\beta(\alpha_i^*K_{T_i})/q\le-\tau\beta(M)\) on each sufficiently late term.
\end{sublemma}
\begin{proof}
If \(L^r\to\infty\), then \(j>0\). Take a small \(\Q\)-factorialization
of the spread of \(Y\), preserving bare discrepancies and section
systems. On its normalized scalar graph \eqref{main:graph-jets},
\eqref{main:order-degree} and \eqref{main:scale-gap} again exclude
horizontal exceptional primes, now for the bare pair. We detail
\hyperref[BG-chap-grade-projection-to-the-scalar-base]{§I.4.7.3} keeping the arithmetic base. Compactify the small model to a
projective \(\Q\)-factorial klt \(f_S:S\to\bar Z\) over a normal
projective closure of the smooth base of field \(K_0\). Indeed first
shrink for bare gap \(\epsilon\) by horizontal tests on a marked
resolution and properness. Close the projective morphism, resolve
the normalized closure and give the reduced exceptional divisor
coefficient \(1-\delta\), \(0<\delta<\min(1,\epsilon)\).
On the initial open the difference from canonical pullback is
exceptional and strictly positive at each exceptional prime.
Apply the big-adjoint case of \hyperref[BG-assertion-A]{A}
over the normalized closure, using bigness over a birational base.
Negativity makes the strict model small over the original open,
hence isomorphic there by \(\Q\)-factoriality.

A high multiple of a very ample divisor containing the complement
of the good open on \(\bar Z\) pulls back to clear remaining poles
of the finitely many \(-a_1K_S\) columns. Take all products with
very ample coordinates of \(\bar Z\). The image \(T_0\) in the
Segre product maps to \(\bar Z\) and still has field \(K\), since
the ratios already include base generators. Where one base coordinate
is nonzero the old ratios persist, retaining the jet bound.
On the normalized graph \(\pi_0:G_0\to S\) both maps to \(\bar Z\)
agree by separatedness. Every prime dominating \(T_0\) therefore
lies generically over the original open, where adding base coordinates
preserved the graph since they define a morphism. Thus all exceptional
primes have proper image on \(T_0\).

For relatively ample Cartier \(L_0\) on \(G_0\),
\(\pi_0^*\pi_{0*}L_0-L_0\) is exceptional effective by
\(\Q\)-factoriality and negativity. Negative intersection puts every
contracted curve in its support. Fibres are connected by normality
of \(S\), so positive-dimensional closed fibres have no isolated
points and lie entirely in that support. Delete the images of the
exceptional primes on \(T_0\). Each point of \(S\) reached by the
remaining graph has singleton fibre. This image is open as the
complement of the image of the discarded graph, and properness and
the finite birational criterion give an isomorphism there.

Over a smaller open of \(T_0\) the closed graph in \(S\times T_0\)
is flat, defining a rational map to the Hilbert scheme of \(S\).
Resolve its graph closure to obtain smooth projective \(T\),
\(\lambda:T\to\bar Z\) and a flat family in \(S\times T\).
This is the schematic graph closure since flatness gives injection
on affines into the generic localization. Fibres have dimension
\(r-j\) by the Hilbert polynomial. Finite normalization preserves
the upper bound and the dimension inequality over smooth \(T\)
gives the lower bound on every component. The normalized graph
\(\pi:G\to S,\ g:G\to T\) thus satisfies \cite[Set-up~4.2]{LB}
with \(g\) equidimensional. Let \(M\) be the pullback of the
hyperplane on \(T_0\).

For very ample \(H\) on \(S\) and \(A\) on \(\bar Z\) define
\begin{equation}\label{loc:mixed-degree}
 \beta(Q)=(\pi^*H)^{r-1}\big((f_S\pi)^*A\big)^s\cdot g^*Q.
\end{equation}
This degree is nonnegative on effective Weil divisors and kills
principal divisors and base twists. The positive-dimensional scalar
image of the arithmetic \(f_S\)-generic fibre gives \(\beta(M)>0\).
For every prime \(Q\) of positive degree some lift is nonexceptional
over \(S\) by projection and dominates \(Q\) by equidimensionality.
This checks \cite[Set-ups 3.1 and 4.3]{LB}, with relative algebraic
closedness by construction of \(K\).

As in \hyperref[BG-chap-grade-projection-to-the-scalar-base]{§I.4.7.3} take an effective scalar column divisor \(D'_0\) and
corresponding \(M_0\in|M|\). Put \(B'=\pi_*g^*M_0\) and
\(F'=D'_0-B'\ge0\), \(\Q\)-Cartier by \(\Q\)-factoriality.
By \eqref{main:order-degree} and \eqref{main:scale-gap} a fixed
small rational \(\tau>0,\ \tau a_1<1\), makes \((S,\tau F')\)
klt along the arithmetic generic fibre over \(T\). For
\(N_T=-\tau M+\lambda^*A'\), a sufficiently positive base twist
\(A'\) gives generation of a multiple of \(g^*N_T-\pi^*(K_S+\tau F')\)
there. Indeed on the good open this class modulo base twists equals
\[
 (1-\tau a_1)\pi^*(-K_S)+\tau(\pi^*B'-g^*M_0).
\]
The first term is relatively semiample. The correction is effective
by negativity and misses the scalar generic fibre. For global
sections as in \cite[Set-up~4.2]{LB} clear denominators before
twisting, push to \(\bar Z\), twist by a high multiple of \(A\)
and apply Serre generation followed by evaluation on the good open.
This supplies \(A'\). By \cite[Construction--Proposition~3.2(1) and Proposition~4.4 in Set-up~4.1(2)]{LB}
its tower \(T\xrightarrow{\alpha_i}T_i\xrightarrow{\rho_i}T^{(q)}\),
\(q=p^i\), satisfies
\[
 \limsup_i \beta(\alpha_i^*K_{T_i})/q\le-\tau\beta(M)
\]
since the base twist vanishes in \eqref{loc:mixed-degree}. No tower
sign condition is needed.
\end{proof}

In the tower of \hyperref[res:s1-tower]{Lemma~\ref*{res:s1-tower}}, for each large \(i\) cut \(S\) by \(s\) general base hyperplanes and
\(r-1\) general \(H\)-members. The effective curve cycle avoids the
nonisomorphism locus of \(\pi\) on \(S\) and the image of
\(g^{-1}(\alpha_i^{-1}\operatorname{Sing}T_i)\), of codimension
at least two by normality, equidimensionality and finiteness. Every
component meets the inverse jet open generically. Indeed shrink
for expected fibre dimensions of the dominant bad subsets and to
miss the others. The top base cut consists of general points there.
Now use general \(H\)-cuts. Push to
\(T_i\) in its smooth locus. The cycle has degree \(q\beta(M)\)
for \(\rho_i^*M^{(q)}\) and canonical degree
\(\kappa_i=\beta(\alpha_i^*K_{T_i})<0\). Discard contracted
components. The others have positive degree for this nef class
since they meet the open where \(M\) gives the scalar model.
By averaging some component of negative canonical degree has ratio
of nef to negative canonical degree \(\le q\beta(M)/(-\kappa_i)\).

Apply \cite[Theorem~1.1]{JLR} to this irreducible component through
a point of the good open. The rational curve maps finitely to its image in \(T^{(q)}\)
and nontrivially under the scalar system since the modification
is an isomorphism on that open. Its image has
\(M^{(q)}\)-degree at least \(l\) by the jet test of \hyperref[BG-chap-grade-projection-to-the-scalar-base]{§I.4.7.3} and at
most \((s+j+1)q\beta(M)/(-\kappa_i)\). The tower limit on this
input gives \(l\le(s+j+1)/\tau\), contradicting \(l\to\infty\).
Thus \(b^rL^r\) is bounded for ample \(L=-K_Y\), without a rank restriction. For \(s=0\)
one can also use §§\hyperref[BG-chap-grade-an-actual-birational-grade-and-a-moving-subvariety]{I.4.2}--\hyperref[BG-chap-grade-volume-by-comparison-and-projection]{I.4.7} directly. In relative dimension one
bounded \(T_r\) rules out a last divergent index.
\end{proof}

\subsection{Cartier generation at the actual generic point}\label{loc:gen-sec}

Let \(k\) be algebraically closed of characteristic \(p\), \(K_0/k\)
finitely generated of transcendence degree \(s\), \(r+s=d\). Take
the dimension-only lower bound on \(p\) for \hyperref[rev:pre]{Chapter~2} and Part~I through \hyperref[BG-chap-assembly-v.-complements-after-boundedness]{Step~V}
in total dimension \(d\), including the lower-dimensional induction and resolution as in the proof of E. Compute canonical
divisors over \(K_0\) on absolute spreads over \(k\), localizing at
the generic point of a smooth base model and trivializing the base
canonical line. Arithmetic discrepancies concern divisorial orders
trivial on \(K_0\).

\begin{theorem}[Uniform generation on the generic fibre]\label{loc:generic}
Let \(f:X\to Z\) be a projective contraction of normal varieties
over \(k\), \(\dim X=d,\ k(Z)=K_0\), with \(X\) of Fano type over
\(Z\), \((X,B)\) rational \(\epsilon\)-lc with coefficients in
finite \(I\subset\Q\cap[0,1]\), and \(N=-(K_X+B)\) \(\Q\)-Cartier
and nef over \(Z\). For some \(a=a(d,\epsilon,I)>0\), \(aN\) is
Cartier and relatively generated over a dense base open.\prooflater[conclusion]{loc:generic}
\end{theorem}

\begin{proposition}[Volume, birationality and anticanonical generation]\label{loc:volume}
Let \(Y/K_0\) be normal projective of dimension \(r>0\), with
\(H^0(Y,\cO_Y)=K_0,\ A_Y\ge\epsilon>0\), and \(L=-K_Y\)
\(\Q\)-Cartier ample. Then \(L^r\) is bounded above, a system of
bounded integral grade \(b\) in \(L\) is birational, and a fixed
multiple of \(L\) is Cartier and generated, all in terms of \(d,\epsilon\).\prooflater[conclusion]{loc:volume}
\end{proposition}

For Proposition~\ref{loc:volume} spread \(Y\) over a smooth base
open with the projective model, canonical comparison on a resolution
and a very ample Cartier multiple. Shrinking gives the gap by horizontal
SNC tests and the direct image condition by constants. Thus the grade
and volume bounds below and Theorem~\ref{loc:generic} for \(B=0\)
suffice.
For \(r=0\) shrink the birational map to an isomorphism and clear
coefficients. We use Theorem~\ref{main:scale} for the bounds and
the signed model and actual fibre arguments of §§\hyperref[BG-chap-grade-target-and-reduction-to-the-bare-ample-model]{I.4.1}--\hyperref[BG-chap-grade-canonical-recovery-of-bare-and-marked-fano-models]{I.4.12}
for generation. Unqualified numbered paragraphs and formulas such
as \hyperref[formula:C1]{(C1)} refer to §§\hyperref[BG-chap-grade-target-and-reduction-to-the-bare-ample-model]{I.4.1}--\hyperref[BG-chap-grade-canonical-recovery-of-bare-and-marked-fano-models]{I.4.12}.

\subsubsection{The bare model and two markings}

\proofstep{loc:generic}{a}
\begin{sublemma}[The bare ample model and the two markings]\label{res:s1-bare}
Under the hypotheses of Theorem~\ref{loc:generic} with \(r>0\), after shrinking there is an lc completion \(C\ge B\) of bounded index \(n\). The divisor \(D_X=C-B\) is relatively semiample and \(n(D_X-N)\sim0\) over \(K_0\). On the actual generic fibre the bare ample model \(Y\) has \(A_Y\ge\epsilon\), with \(A_Y\le1\) at every \(X\)-prime, and carries the induced lc completion \(\Delta_Y\) of index dividing \(n\). Every prime of \(Y\) occurs on \(X\). The volume and a birational grade \(b\) of \(L=-K_Y\) are bounded in terms of \(d,\epsilon,I\).
\end{sublemma}
\begin{proof}
Shrink for an lc completion \(C\ge B\) of bounded index \(n\),
by \hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4} over any closed point if \(s>0\) and
\hyperref[BG-assertion-B]{Theorem~B} if \(s=0\). Include the complementary fractions
in the hyperstandard seed and clear \(I\) in \(n\). Then \(D_X=C-B\)
is effective and semiample over the base by rational equivalence to
\(N\) and \cite[Theorem~1.1]{LB} with a relative log Fano witness.
Over \(K_0\), \(nD_X-nN\) is principal.

On a small \(\Q\)-factorialization write \(-K=N+B\) with \(N\)
pulled back. Fano type gives relative bigness of \(-K\). Run its
program to the ample model \(Y/Z\) as in \hyperref[formula:C1]{(C1)}, using only these
facts, nefness of \(N\) and effectivity of \(B\). Indeed on a graph
with projections \(u,v\) and \(L=-K_Y\),
\[
 u^*(-K)=v^*L+F,\qquad F\ge0,\qquad v_*F=0 .
\]
Since \(F-u^*B=u^*N-v^*L\) is nef over \(Y\) with nonpositive
pushforward, negativity gives \(F\le u^*B\). Thus \(A_Y\ge\epsilon\)
and \(A_Y\le1\) at original \(X\)-primes. Every \(Y\)-prime is an
\(X\)-prime. Pushing \(C\) to \(\Delta_Y\) gives an effective lc
completion with the same principal relation and index \(n\).
These relative assertions apply to all horizontal orders.

Write \(X,Y\) also for the arithmetic generic fibres. The total
field \(E=k(X)\) is regular over \(K_0\) by \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7}
on the original Fano type contraction. Hence both models are
geometrically integral. Use the same localization and canonical frame
convention over further scalar subfields of \(E\).

Apply Theorem~\ref{main:scale} to the Fano type bare model \(Y\)
with \(\Omega=\Delta_Y,\ G=0,\ \ell=1\). This gives the volume and
birational grade bounds. On a hypothetical sequence its proof at
bounded full scale \(K=K_0\) gives \eqref{main:scale-gap} by \hyperref[res:s1-comparison]{Lemma~\ref*{res:s1-comparison}} on a
bounded signed model \(W\) of the grade-\(b\) image \(I_b\).
Any bounded birational grade works after fixing it on a subsequence,
as birationality supplies generic first jets.
\end{proof}

\subsubsection{Exceptional support}

\proofstep{loc:generic}{b}
\begin{sublemma}[Exceptional support on the signed model]\label{res:s1-exceptional}
In \hyperref[res:s1-bare]{Lemma~\ref*{res:s1-bare}} take the regular model \(W\) of \hyperref[res:s1-signed]{Lemma~\ref*{res:s1-signed}} at full scale \(K=K_0\). The primes of \(W\) absent from \(Y\) have bounded total supporting degree. The divisor \(B_W=-K_W-\widehat L\) is supported there with bounded coefficients. A bounded refinement puts these primes and the signed trace \(\Delta_W\) in a reduced SNC divisor \(\Sigma\), retaining \eqref{main:scale-gap}.
\end{sublemma}
\begin{proof}
In full scale write \(P_W=\widehat L\), with free hyperplane \(H_0\)
from \(I_b\). For nonzero grade-\(b\) column \(f\) and corresponding
hyperplane \(H_f\) on \(W\),
\[
 F_W=bP_W+\divisor_W(f)-H_f
\]
is independent of \(f\), effective by minima and of bounded degree
by \eqref{ca:pol-degree}. Primes contracted to \(I_b\) lie in the
bounded complement of a birational isomorphism open of \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1}.

Every other prime \(R\) occurs on the normalized graph of the system
on \(Y\), as both models dominate the normalization of \(I_b\)
and are isomorphic above its codimension-one points. If \(R\)
is absent from \(Y\), apply \eqref{main:graph-basic} of Lemma~\ref{main:graph} on an absolute
spread including products with affine base coordinates to make the
graph relative. Base factors are units at this horizontal order, so
the fixed order satisfies
\[
 R(F_W)\ge\frac{\epsilon}{2(d-1+\epsilon)}
 \qquad(R\text{ absent from }Y,\ 
       \operatorname{codim}_{I_b}\operatorname{im}(R)=1).
\]
This first graph estimate requires no dominance over the image.
Thus primes of \(W\) absent from \(Y\) have bounded total supporting
degree, also after further bounded refinements adding exceptional primes.

Thus \(B_W=-K_W-P_W=\Delta_W-\widehat{\Delta_Y}\), zero at common
primes, has bounded support and, by signed degree bounds on the
right, bounded coefficients. Mark its support, signed \(\Delta_W\)
and exceptional support by \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1}. Write
\(\Sigma\) for the reduced SNC divisor after bounded refinement.
The proof of \eqref{main:scale-gap} applies on this refinement,
supplying the input to \hyperref[BG-chap-grade-display-and-recovery-of-the-original-weak-prime-orders]{§I.4.9} without counting fractional coefficients
on nonreduced geometric curves.
\end{proof}

\subsubsection{Displaying the prime orders}

\proofstep{loc:generic}{c}
\begin{sublemma}[A klt completion displaying the original primes]\label{res:s1-display}
With \(W,\Sigma\) as in \hyperref[res:s1-exceptional]{Lemma~\ref*{res:s1-exceptional}}, \(Y\) admits an effective klt completion \(\Omega_Y\) of bounded principal index with bounded signed trace on a regular SNC refinement. Further bounded stratum blowups display every prime of the actual generic fibre \(X\).
\end{sublemma}
\begin{proof}
Choose a uniform integer \(c_0\) with \(B_W+c_0\Sigma\ge0\), and put
\(D=-K_W+c_0\Sigma\). On a common graph \(T=D^*-L^*\) satisfies
\(0\le T(v)\le C A_W(v)\) for all orders. Indeed \(D-P_W\) is
effective with bounded coefficients on the marking. Test
\(P_W^*-L^*\) by a rational member of \(L\) missing the centre on
\(Y\) and \eqref{main:order-degree}.

For the transfer of \hyperref[BG-chap-grade-a-bounded-klt-completion-by-an-ideal-on-the-smooth-model]{§I.4.9.1} take the bounded very ample \(H\) on \(W\).
For integral \(t>0,\ q=p^h\), take the first multiple \(m\ge qt\)
of an individual generated Cartier period \(r_Y\) of \(L\).
Transfer the grade-\(m\) sections by their rational functions to
\(|mD|\). Their base ideal \(\mathfrak b\) has order \(mT(v)\)
at every \(v\). Set
\(\mathcal I\omega_W=\operatorname{Tr}^h(F_*^h(\mathfrak b\omega_W))\).
Using all \(r+s\) absolute étale coordinates on the smooth spread,
without prescribing base parameters, gives
\[
 mT(v)/q-(1-1/q)A_W(v)\le v(\mathcal I)\le mT(v)/q .
\]
The DVR bound with frame shift \(A_W(v)-1\) gives the lower bound.
Complementary monomials before Cartier extract all coefficient
projections, giving \(\mathfrak b\subset\mathcal I^{[q]}\) and
the upper bound. Finite \(p\)-rank gives finite Frobenius over the
actual field. For \(q\) large on this term,
\(\mathcal I(K_W+tD+(r+1)H)\) is generated as a quotient of copies
of
\[
 F_*^h\big(\omega_W((qt-m)D+(r+1)qH)\big).
\]
Indeed these sheaves are zero-regular for \(H\) by Serre vanishing
with finitely many residual twists and \((r+1-i)qH,\ 1\le i\le r\),
since finite Frobenius pushforward preserves additive cohomology.

As in \hyperref[BG-chap-grade-a-bounded-klt-completion-by-an-ideal-on-the-smooth-model]{§I.4.9.1}, \(R_f=\divisor_W f+bD-H_f\) is effective of bounded
degree, with \(R_f^*\ge bT\) by taking a hyperplane missing each
prescribed centre. Choose a bounded integer \(l_0\) and set
\[
 J_0\in|l_0H_0-(K_W+(r+1)H)-2\Sigma|,\qquad
 J'=l_0R_f+2\Sigma+J_0 .
\]
In the frame following \eqref{main:order-degree}, \(K_W^+\) has
bounded \(H\)-degree. The hypersurface test in Lemma~\ref{main:excess}
gives a member of \(|cH|\), for fixed \(c\), dominating
\(K_W^++(r+1)H+2\Sigma\) with \(H\) effective. Add \(c\) times a
member of \(|a_0H_0-H|\) as in \eqref{ca:pol-degree}, so \(l_0=ca_0\)
works uniformly. Then \(J'^*\ge bl_0T+2\Sigma^*\). Adding \(J'\) to the
divisor of a section of the generated twist gives a section of
\(m_0D,\ m_0=t+bl_0\).

These functions are actual grade-\(m_0\) sections on \(Y\). At each
prime \(v\) of \(Y\), \(A_W(v)-v(\Sigma)\le A_{Y,\Delta_Y}(v)\le1\).
For \(v(\Sigma)>0\), \(2v(\Sigma)\) covers the trace loss. Otherwise
regularity makes \(v\) a prime of \(W\) and \(T(v)=0\), so effectivity
suffices. At any order \(v\) a generator attaining the ideal minimum
gives a section divisor on \(Y\) of order at most
\[
 v(J')+(r_Y/q)T(v)\le C_0 A_W(v)\qquad(q\ge r_Y)
\]
with \(C_0\) independent of \(t\) by bounded degree on \(W\).

Take \(t>C_0/\eta\) in \eqref{main:scale-gap}. The entire transferred
system of this bounded grade has bounded presentation as a subspace
of \(H^0(W,m_0D)\) by the Grassmannian argument of \hyperref[BG-chap-grade-a-bounded-klt-completion-by-an-ideal-on-the-smooth-model]{§I.4.9.1}.
Resolve its base ideal with the signed marking. A general member
avoids containing the finitely many coefficient-one strata in its
moving part, attaining the minima at all old zero orders. The fixed
adjustment \(m_0T(v)\) is common to all members. Thus its section
divisor on \(Y\) divided by \(m_0\) gives positive discrepancy at
all zero orders of \((Y,\Delta_Y)\). Its signed trace on \(W\) is
the effective transferred member divided by \(m_0\) minus
\(c_0\Sigma\). By bounded marked resolutions and the finite coefficient
comparisons of \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1} and \hyperref[BG-chap-grade-a-bounded-klt-completion-by-an-ideal-on-the-smooth-model]{§I.4.9.1}, mixing a uniformly small positive
rational proportion into \(\Delta_Y\) gives a klt principal completion
\(\Omega_Y\) of bounded index. Indeed degrees on the bounded
resolution bound multiplicities of additional resolved Cartier marks.
These are absolute SNC tests on spreads without geometric klt assumptions.

For the display argument of \hyperref[BG-chap-grade-display-and-the-rigid-negative-support]{§I.4.9.2} resolve the signed trace of
\(\Omega_Y\) on a bounded SNC model. Its positive log weights are
\(\ge\zeta>0\) uniformly by the principal index. Every original
\(X\)-prime \(P\) satisfies
\(0<A_{Y,\Omega_Y}(P)\le A_Y(P)\le1\).
For \(P\) exceptional over this model, regularity gives bare
discrepancy \(\ge2\) outside the marking. On the marking a positive
excess for reduced support contributes at least one besides a
positive weight. Hence remaining exceptional orders are monomial
with sum of integral weights \(\le1/\zeta\). Blow up intersections
of two components of positive weight. This preserves SNC, replaces
the larger weight by the difference and puts the common weight
on the exceptional component, strictly decreasing the sum.
There are boundedly many strata and vectors, and no such blowup
increases another sum. Thus a bounded refinement of \(W\) displays
every \(X\)-prime without requiring a morphism to \(X\).
\end{proof}

\proofstep{loc:generic}{d}
\begin{sublemma}[A big klt boundary and the allowed poles]\label{res:s1-marking}
On a bounded refinement of \(W\) in \hyperref[res:s1-display]{Lemma~\ref*{res:s1-display}} there is a signed marking with positive and negative parts
\(\Gamma,N_0\) satisfying
\begin{equation}\label{loc:signed-marking}
 (W,\Gamma)\text{ klt},\qquad \Gamma\text{ big},\qquad
 K_W+\Gamma\sim_{\mathbb Q} N_0,\qquad
 \operatorname{Supp}N_0\text{ contains no }X\text{-prime}.
\end{equation}
Let \(E_0\) be the reduced sum of primes of \(W\) absent from \(X\) and let \(D_W\) agree with \(D_X\) at displayed \(X\)-primes and vanish elsewhere. Adding a uniformly small positive rational multiple of \(E_0\) to both parts gives a big klt boundary \(\Gamma_1\) with \(K_W+\Gamma_1\sim_\Q N_1\), \(\Supp N_1=E_0\) and \(h^0(W,mN_1)=1\) for every sufficiently divisible \(m>0\). These data have bounded presentations and the section inclusion \eqref{loc:allowed-poles} holds in all indicated degrees.
\end{sublemma}
\begin{proof}
Use actual SNC tests on smooth spreads after resolution. We bound
index, supports, ample embeddings and the free birational subsystem
witnessing bigness. Retain the signed trace of \(C\) by \hyperref[BG-chap-grade-signed-marking-and-logarithmic-order]{§I.4.7.1} at
full scale.

Primes of \(W\) absent from \(X\) are absent also from \(Y\).
Thus their reduced sum \(E_0\) has bounded presentation by
\eqref{main:graph-basic}. On further bounded refinements take
strict transforms and include new exceptional primes. Resolve
\(E_0\) and the fixed marks before mixing the final general member
of \hyperref[BG-chap-grade-display-and-the-rigid-negative-support]{§I.4.9.2}. Still write \(W\) for this refinement and \(\Omega_W\)
for the signed crepant trace of \(\Omega_Y\). A general grade-\(b\)
column \(f\) gives the signed trace
\[
 \tfrac1b\divisor_W f-K_W=\tfrac1b(H_f+F_W)+B_W .
\]
Use the same formulas for \(F_W,B_W\) with the pulled free system,
changing \(L=-K_Y\) and the section functions together if the frame
changes. At common primes of \(W,Y\), \(F_W\) is integral and \(B_W=0\).
Elsewhere the first graph estimate and the bounded exceptional loci
of the refinements bound the supporting degrees. The degree bounds
control the coefficients, and \(F_W/b+B_W=(\divisor_W f-H_f)/b-K_W\)
has denominator dividing \(b\) even for unbounded separate denominators.

Mix a small fixed positive rational proportion of this trace into
\(\Omega_W\) to obtain \(\Gamma-N_0\). The positive part of
\(\Omega_W\) is klt on this SNC model. Resolve the marking together with a general \(H_f\)
on a separate bounded model for the mixed SNC tests. The positive part of the mixture is
bounded above by the mixture of positive parts. Signed coefficients
and pullback multiplicities are bounded, and the principal index
gives a fixed klt gap on this test model for the old positive part.
Thus a uniform proportion retains klt. Both completions on \(Y\)
are effective, so \(A_Y(P)\le1\) gives nonnegative traces at displayed
\(X\)-primes. Since \(H_f\) avoids fixed prime components and is
big by birationality, \(\Gamma\) contains a positive multiple of
it. This proves \eqref{loc:signed-marking} on \(W\) itself.

Let \(D_W\) equal \(D_X=C-B\) at displayed \(X\)-primes and zero
elsewhere. Its support lies in the bounded signed support of \(C\)
and its coefficients belong to a finite list. With uniformly small
rational \(\delta>0\) take \(\Gamma_1=\Gamma+\delta E_0\),
\(N_1=N_0+\delta E_0\), retaining klt, bigness and the relation
in \eqref{loc:signed-marking}, now with \(\Supp N_1=E_0\).
For every divisible \(m>0\), \(h^0(W,mN_1)=1\), since allowed
functions are regular at all primes of proper normal \(X\) with
constants \(K_0\). The same test gives as rational functions
\begin{equation}\label{loc:allowed-poles}
 H^0(W,aD_W+ME_0)\subset H^0(X,aD_X)
\end{equation}
for all integral degrees here and \(M\ge0\).
\end{proof}

\subsubsection{A finite model calculation at the limit}

Suppose the least multiple making \(D_X\) Cartier and generated is
unbounded. Choose a divergent sequence clearing \(n\) with fixed or
growing primes and bounded diagrams
\((W_i,\Gamma_{1i},N_{1i},D_{W_i},E_{0i})\) over actual fields
\(K_i\). Take a nonprincipal ultraproduct \(K_*\) and algebraically
closed extension \(\Omega_*=\prod_{\mathscr U}\overline{K_i}\).
\proofstep{loc:generic}{e}
\begin{sublemma}[Regularity and dimension at the limit]\label{res:s1-limit}
For the sequence of diagrams of \hyperref[res:s1-marking]{Lemma~\ref*{res:s1-marking}} above, the limit retains the signed identities, marked resolutions and free birational system. At fixed prime the finite data can be realized inside \(\Omega_*\) over \(L^\prime/k^\prime\) of transcendence degree \(s\) with \(k^\prime\) algebraically closed, retaining absolute regularity and SNC. At growing primes one obtains a smooth SNC limit in characteristic zero. In both cases \(h^0(mN_1)=1\) holds separately for every fixed sufficiently divisible \(m>0\).
\end{sublemma}
\begin{proof}
By \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1} the diagrams transfer with \(W_*\) geometrically integral.
Retain free birational member comparisons, Cartier identities,
denominators, marked resolution, signed crepant equality and regular
SNC tests on the respective resolutions, with relative canonical divisors by graph determinants
as in \S\ref{main:presentations}. For the cleared linear equivalence
test the difference line and its inverse for nonzero sections. Their
product is a nonzero constant by properness. These lines are bounded
on the marked flat Gorenstein strata using the relative dualizing lines.

At fixed prime use all absolute differential columns of a \(p\)-basis.
A closed singular or nontransverse locus on the smooth absolute
spread persisting over the field would violate regular SNC.
At growing primes \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1} gives a smooth SNC limit in characteristic
zero. Indeed a nonempty geometric relative singular locus has a
point of bounded residue degree by bounded affine equations for
Jacobian minors, finite generic projection and a general closed
fibre. That extension is eventually separable, where regularity of
the scheme or stratum implies smoothness by the cotangent criterion.
This excludes such loci. For each fixed divisible \(m\) separately,
\(h^0(mN_1)=1\) transfers by cohomology and base change on a finite
stratification, requiring no common open for all degrees.

At fixed prime keep total dimension \(d\). Write \(k_*\subset K_*\)
for the ultraproduct of constants and take a \(p\)-basis \(t\) of
\(K_*\) of length \(s\) from separating tuples. Take \(k_*\subset L
\subset K_*\) finitely generated over \(k_*\), containing \(t\),
the finite diagram equations and certificates, and the \(b_\nu\) in
\(c=\sum_{0\le\nu<p} b_\nu^pt^\nu\) for each coefficient \(c\)
of the original finite regular SNC chart and local marking equations.
Since \(t\) remains \(p\)-independent and \(k_*\) is perfect, extend
it to a separating transcendence basis \((t,u)\) of \(L/k_*\).
Inside \(\Omega_*\) put \(k'=\overline{k_*(u)},\ L'=Lk'\).
Then \(L'/k'(t)\) is finite separable, so \(L'/k'\) has transcendence
degree exactly \(s\).

The chart tests of \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1} give absolute regularity and SNC over \(L'\).
The expansions prescribe every \(t\)-derivative, so full-rank minors
on every chart are checked over the common overfield with the same
equations as for \(K_*\). Regular marks may split into disjoint
components retaining their coefficients. Canonical line identities
use the dualizing bundle over the field, compatible with extension
on these Gorenstein schemes and equal to the localized total canonical
bundle up to the base frame. Geometric integrality, the free birational
system and each fixed \(h^0(mN_1)=1\) hold over \(L'\), the last by
extension from both fields to \(\Omega_*\).
\end{proof}

The coefficient expansions matter. For \(K_i=k_i(t_i)\) at fixed
prime take \(t=[t_i],\ \rho=[t_i^{p^i}]\in K_*^p,\ c=t+\rho\).
Then \(t,\rho\) are algebraically independent over \(k_*\) since
any fixed list of distinct monomials stays distinct under substitution
for large \(i\). The point \(x^p-c=0\) on the affine line over
\(K_*\) is regular since \(dc=dt\ne0\). Taking just \(k_*(t,c)\)
and making \(c\) constant over an algebraic closure yields a
nonreduced point. Retaining \(\rho^{1/p}\) forces \(dc=dt\) in descent.

\proofstep{loc:generic}{f}
\begin{sublemma}[Transfer of the generated divisor and pole bounds]\label{res:s1-graph}
In \hyperref[res:s1-limit]{Lemma~\ref*{res:s1-limit}} one can fix integers \(a>0\) clearing the preceding denominators and \(M\ge0\) with the following properties for \(\mathscr U\)-almost all \(i\). Over \(\overline{K_i}\), suppressing the index, there are projective birational morphisms \(W\xleftarrow{u}U\xrightarrow{h}T'\) and a Cartier divisor \(aA_U\) pulled back from a Cartier divisor on \(T'\) generated by functions \(g_j\in H^0(W,aD_W+ME_0)\). On an open \(U^0\) mapping into \(W\setminus E_0\) one has \(aA_U=u^*(aD_W)\), with \(h(U\setminus U^0)\) of codimension at least two in \(T'\).
\end{sublemma}
\begin{proof}
At fixed prime spread over a smooth \(s\)-dimensional base open over \(k'\).
By absolute regularity tests and properness shrink for smooth
total space, SNC on the marked resolutions, relative adjoint relation and
klt pair with big boundary. Apply \hyperref[BG-assertion-A]{the big-boundary case of A} over this base in
dimension \(r+s=d\) and keep the arithmetic generic fibre. At growing
primes use the characteristic-zero calculation over an algebraically
closed field as in \hyperref[BG-chap-grade-display-and-the-rigid-negative-support]{§I.4.9.2} by \cite[Theorem~1.2 and Lemma~3.9.3]{BCHM}.
If needed take finite data over the algebraic closure of a finitely
generated characteristic-zero field and embed in \(\mathbb C\).
Choose the output over that algebraic closure by constructibility of
equations and open conditions, or extend to a common algebraically
closed overfield and descend by the finite tests below.

Take the strict semiample model \(T_0\) of \(K_W+\Gamma_1\).
The effective transform of \(N_1\) vanishes. Indeed divisible section
spaces have dimension one by model comparison, whereas a nonzero
effective semiample divisor on a proper integral variety with these
constants has positive Iitaka dimension. Cancelling principal markings
on a common graph identifies the effective exceptional difference
with the pullback of \(N_1\). Strictness therefore contracts exactly
\(E_0\) among \(W\)-primes. The output \(T_0\) is \(\Q\)-factorial
and its big klt boundary has rationally trivial adjoint, giving Fano
type by Kodaira perturbation. At fixed prime shrink the base if
needed. If \(E_0=0\) take \(T_0=W\).

Push \(D_W\) to \(D_0\) on \(T_0\). Run its program in relative
Fano type, using \cite[Corollary~1.3.1]{BCHM} in characteristic
zero. Effectivity gives a semiample end \(D'\) on \(T'\).
On a common regular projective graph
\(W\xleftarrow{u}U\xrightarrow{h}T'\) put \(A_U=h^*D'\).
Choose a multiple \(a\) clearing all earlier denominators and
rational functions \(g_j\) generating \(aD'\). Retain these finite data.
\begin{itemize}
\item All models are geometrically integral by their common field
with \(W\). Maps \(u,h\) are projective birational with inverse
dense opens, and \(aA_U\) is pulled back from a Cartier divisor on
\(T'\) generated by the indicated functions.
\item On an open \(U^0\), \(u\) maps to \(W\setminus E_0\)
and \(aA_U=u^*(aD_W)\) as Cartier divisors, with
\(h(U\setminus U^0)\) of codimension \(\ge2\) in \(T'\).
Indeed each \(T'\)-prime comes from \(T_0\), hence from
\(W\setminus E_0\), with equality at its strict transform.
Remove closed exceptional sets and the failure locus. Normality
and proper birationality exclude additional primes over codimension-one
points of \(T'\).
\item For one integer \(M\ge0\) all \(g_j\in H^0(W,aD_W+ME_0)\).
Off \(E_0\) use the effective graph difference of the \(D_0\)-program
on \(T_0\), including contracted primes, then prime correspondence
on \(W\). Bound the remaining finitely many poles together, using
normality over the field of calculation.
\end{itemize}

These data persist over algebraic closures. The last inclusions
on regular \(W\) extend as sections of invertible sheaves even on
nonnormal geometric fibres. The open and codimension tests and Cartier
identities persist too. They transfer to diagrams over \(\overline{K_i}\)
for almost all \(i\). Indeed equations for schemes, maps and sections,
localized charts for pullbacks and regularity, generation by unit
ideals and dimensions of closed sets or constructible images are all
constructible tests on finite type spaces by \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1}. This avoids
transferring geometric normality or infinitely many systems.
\end{proof}

\subsubsection{Recovery of generation}
\begin{proof}[Conclusion of the proofs of Theorem~\ref{loc:generic} and Proposition~\ref{loc:volume}]\phantomsection\label{prf:loc:generic}\phantomsection\label{prf:loc:volume}
Fix a term supplied by \hyperref[res:s1-graph]{Lemma~\ref*{res:s1-graph}}. Put \(\Omega=\overline{K_i}\), keeping \(i\)
on original objects over \(K_i\) and writing \(U,h,T',A_U,g_j\)
for the transferred data over \(\Omega\). Compare orders in the
common field of \(W_{i,\Omega}\) and \(X_{i,\Omega}\).
For all sufficiently divisible \(m\) and actual sections
\(s\in H^0(X_i,mD_{X_i})\),
\begin{equation}\label{loc:normalized-effective}
 \operatorname{div}s+mA_U\ge0\quad\text{on the normalization of }U.
\end{equation}
Indeed \(\operatorname{div}s+mD_{W_i}\) is effective Cartier on
\(W_i\setminus E_{0i}\) by the original prime tests and normality,
hence after extension. Pulling back gives the assertion on \(U^0\).
Between the normalizations of \(U,T'\) the induced proper birational
map is isomorphic over all generic points of target divisors.
None lies under the discarded locus since finite normalization
preserves codimension. Thus adding \(\operatorname{div}s\) to the
corresponding multiple of the transferred divisor on the normalized
target gives an effective Cartier divisor by the prime test.
Pulling back proves \eqref{loc:normalized-effective} simultaneously
in arbitrary divisible degrees without prior uniform generation.

Extend a divisorial order \(v\) over \(X_i\) to \(\bar v\) on the
geometric field with the normalization fixed on the actual field.
It remains discrete but need not be primitive. Indeed a uniformizer
and units lifting a residue transcendence basis still give a rational
subfield over \(\Omega\) of value group \(\Z\), since constants
extend algebraically. The geometric field is finite over it.
Properness gives centres on all models. By individual semiampleness
of \(D_{X_i}\) take a section as in \eqref{loc:normalized-effective}
missing the centre of \(v\). Thus \(\bar v(A_U)\ge v(D_{X_i})\).
Choose \(g_j\) generating at the centre of \(\bar v\) on \(U\).
By the last transferred test and flat base change it is an
\(\Omega\)-linear combination of actual sections
\(s_\nu\in H^0(W_i,aD_{W_i}+ME_{0i})\), hence of \(aD_{X_i}\)
by \eqref{loc:allowed-poles} of \hyperref[res:s1-marking]{Lemma~\ref*{res:s1-marking}}. Since \(\bar v\) is trivial on
\(\Omega^*\),
\[
 -a\bar v(A_U)=\bar v(g_j)\ge\min_\nu v(s_\nu)\ge-a v(D_{X_i}).
\]
Equality throughout gives an actual bounded-degree section of zero
effective order at \(v\).

For any closed point of \(X_i\) take such an order centred there
by normalized blowup, or the point on a curve. Any effective
\(\Q\)-Cartier divisor containing the point has positive order by
an individual Cartier multiple. Thus the avoiding section locally
trivializes \(aD_{X_i}\), proving Cartier generation and contradicting
divergence. A common multiple of bounded indices clearing \(n\)
gives one \(a(d,\epsilon,I)\) also for \(N\), and Cartier generation
spreads to an open of the original base.
\end{proof}

\subsubsection{Very ample multiples over actual fields}

\begin{corollary}[A bounded anticanonical embedding]\label{loc:embedding}
In Proposition~\ref{loc:volume} a subsystem of a Cartier multiple
of \(-K_Y\) embeds \(Y\) over \(K_0\), with multiple, degree and
ambient dimension bounded in terms of \(d,\epsilon\).
\end{corollary}

\begin{proof}
Take a common multiple \(m\) of the generated Cartier grade and
birational grade \(b\) of Proposition~\ref{loc:volume}. Then
\(H=-mK_Y\) gives a birational map since \(f_i f_0^{m/b-1}\)
retain the ratios of grade-\(b\) sections with \(f_0\ne0\) even
if \(p\mid m/b\). By ampleness and properness the map to its
image \(I\) is finite, hence the normalization \(\nu:Y\to I\),
with \(\deg I=H^r\) bounded.

By Lemma~\ref{main:bounded-presentation} take a bounded regular
projective birational model \(h:R\to I\subset\PP^l\) over the
actual field with bounded \(l\). It factors through \(Y\), so
\(h_*\cO_R=\nu_*\cO_Y\) by proper birationality and normality.
A bounded twist \((h_*\cO_R)(c),\ c\ge1\), has boundedly many
generators. Indeed stratify the finitely many projective diagram
families with target \(\PP^l\) into finitely many reduced affine
strata with source structure sheaf and all its direct images,
including degree zero, flat over the stratum. Use
\href{https://stacks.math.columbia.edu/tag/02O3}{proper coherence},
\href{https://stacks.math.columbia.edu/tag/0529}{generic flatness}
and Noetherian induction, recomputing images on each closed complement.
A finite affine cover over each standard target chart bounds cohomology
degrees. Its \v{C}ech complex has flat terms and cohomology. Descending
from the top gives flat cycles and boundaries, so tensoring to field
points computes the direct images there. Take a finite generating
twist on each stratum. This avoids any base change assertion for
normalization over imperfect fields.

View these sections in \(cH\) and adjoin all \(X_iX_j^{c-1}\)
from image coordinates. On \(X_j^c\ne0\) ratios give affine base
coordinates and module generators of the finite algebra, hence a
closed immersion. These charts cover the image, so properness gives
a global closed immersion of degree \(c^rH^r\).
\end{proof}

\subsection{Birationality for integral polarizations}\label{ca:polarized-section}

\begin{theorem}[Birationality of nef and big polarizations]\label{ca:polarized}
Let \(k\) be algebraically closed of characteristic \(p>P_{\rm pol}(d)\),
\(K_0/k\) finitely generated of transcendence degree \(s\) and
\(Y^\circ/K_0\) normal projective of Fano type with
\(H^0(\cO_{Y^\circ})=K_0\), dimension \(h>0,\ s+h\le d\),
\(K_{Y^\circ}\) \(\Q\)-Cartier and actual log discrepancies
\(\ge\epsilon>0\). For any nef and big integral \(\Q\)-Cartier Weil
divisor \(L^\circ\), \(|aL^\circ|\) is birational for one positive
integer \(a=a(d,\epsilon)\).\prooflater[proof]{ca:polarized}
\end{theorem}

Localize absolute canonical forms at the generic point of a smooth
base model. Spread the contraction and log Fano witness after
shrinking, testing discrepancies on resolutions. Geometric integrality
follows by \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7}. Choose \(P_{\rm pol}(d)\) to cover the
programs, resolutions and connectedness in \hyperref[part:I]{Part I} and the
anticanonical case of Proposition~\ref{loc:volume} through total
dimension \(d\), independently of \(\epsilon\) and Cartier periods.

\subsubsection{A bounded adjoint threshold}

\begin{proof}[Proof of Theorem~\ref{ca:polarized}]\phantomsection\label{prf:ca:polarized}
We prove \(K_{Y^\circ}+\ell L^\circ\) big for an integer
\(\ell=\ell(d,\epsilon)>0\) by Birkar's argument
\cite[Lemma~4.11, pp.~33--34]{BP} with Proposition~\ref{loc:volume},
which uses only anticanonical arithmetic boundedness.

Write \(X=Y^\circ,\ D=L^\circ\). Spread a generated Cartier multiple
of \(D\) using the log Fano witness as in \S\ref{main:conventions}.
Take a small \(\Q\)-factorialization on this open and localize the
program generically. This preserves
\(K_X\) crepantly and keeps \(D\) integral, nef and big. Set
\(t=\inf\{a\ge0\mid K_X+aD\text{ is pseudo-effective}\}\).
For \(t=0\) bigness follows immediately. Otherwise place \(t\) inside
a positive rational segment with upper endpoint \(b_1\). On the open
spread take a big klt representative \(\Delta\sim_\Q b_1D\).
Indeed for \(D\sim_\Q A+E_0\), \(A\) ample and \(E_0\ge0\), write
\[
 b_1D\sim_\Q b_1((1-\eta)D+\eta A)+b_1\eta E_0 .
\]
Take rational \(\eta>0\) small for the last term and use relative
ampleness of the first with \hyperref[BG-chap-depth-a-single-plt-divisor-on-a-small-modification]{§I.1.14}, \hyperref[formula:D4]{(D4)}. Use boundaries
\(a\Delta/b_1\). Relative bigness is tested on the actual generic
fibre by spreading a Kodaira decomposition and covering vertical
errors by base pullbacks. Restriction respects numerical equivalence
by spreading any generic curve flatly and comparing degrees on closed
fibres. Adding arbitrarily small relatively ample rational classes
gives the pseudo-effective test. Thus
\hyperref[BG-assertion-A]{the geography and model assertions of A} give rational \(t\) and a strict model \(X'\)
with \(K_{X'}+tD'\) semiample generically, nonbig by minimality
and the strict graph inequality. Its contraction \(X'\to V\)
has positive relative dimension.

On the graph with projections \(u,v\) over the actual field,
\[
 u^*(K_X+tD)\ge v^*(K_{X'}+tD'),\qquad v^*D'-u^*D\ge0 .
\]
The principal adjustment cancels in the first. In the second the
difference is exceptional over \(X'\) and its negative relatively nef.
Hence \(A_{X'}\ge A_X\). The transformed big klt boundary has
rationally trivial adjoint over \(V\), giving Fano type there.
Since \(D'\) is big, \(K_{X'}\) is not pseudo-effective over \(V\).
A canonical program over \(V\) gives a Mori contraction
\(X''\to U\), preserving the gap and the principal relation
\(K_{X''}+tD''\sim_{\Q,V}0\).

Take these steps on spreads over the respective base opens.
The actual Mori generic fibre \(F\) has dimension \(r_1>0\), bare
gap \(\epsilon\) since horizontal orders are trivial on \(K_0\),
and integral Weil \(D''_F\) with \(tD''_F\sim_\Q-K_F\).
Proposition~\ref{loc:volume} bounds \((-K_F)^{r_1}\) and a positive
\(m\) with \(H=-mK_F\) ample Cartier. Cartier intersection with an
integral cycle and positive proportionality give
\(D''_F H^{r_1-1}\in\mathbb Z_{>0}\). Hence
\[
 t\le tD''_F H^{r_1-1}=m^{r_1-1}(-K_F)^{r_1}.
\]
Take \(\ell\) strictly above this bound.

\subsubsection{An lc marking on the ample model}

Choose effective lc \(\Omega^\circ\) with
\(n(K_{Y^\circ}+\Omega^\circ)\) principal for bounded \(n>0\).
Run the negative canonical program on a small model. On its nef
end use the complement of zero from \hyperref[BG-assertion-B]{Theorem~B} and \hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4}
at a closed point of the spread, then localize generically.
The graph difference for \(-K\) is effective on the source side,
so pulling back the principal relation and tracing to \(Y^\circ\)
gives an effective crepant marking. Take
\(G^\circ\ge0,\ G^\circ\sim_\Q K_{Y^\circ}+\ell L^\circ\).
Now Theorem~\ref{main:scale} applies to
\((Y^\circ,L^\circ,\Omega^\circ,G^\circ)\) with bounded \(n,\ell\),
proving birationality.
\end{proof}

\clearpage
\section{Discrepancies over a base}\label{BG-chap-klt-orders}\label{rev:II2}\markright{II.2\enspace Discrepancies over a base}

\subsection{Dilution and geometric klt mixtures}\label{main:jet-section}

We use \S\ref{main:orders-sec} for individual systems and for
mixtures uniform in boundary denominators.

\begin{lemma}[Dilution]\label{main:dilution}
On a smooth absolute model \(R\) with reduced SNC divisor \(F\),
let \(L\) be \(\Q\)-Cartier semiample over an affine base. For each
\(\eta>0\) some divided member \(G\ge0\) of \(L\) satisfies
\[
                 v(G)\le\eta\big(A_R(v)-v(F)\big)
\]
at every prime order and avoids any prescribed finite list of generic
centres. This includes the moving system of products of ideal
generators on a principalization.
\end{lemma}

\begin{proof}
Choose finite generators of \(rL\) as in \hyperref[BG-chap-depth-a-single-plt-divisor-on-a-small-modification]{§I.1.14}, \hyperref[formula:D4]{(D4)}.
On each stratum, including the ambient space, with nonconstant map,
opens of jet rank at least two exhaust the stratum. Thus at each
closed point some combination divided by a nonvanishing generator
has positive order at most a common \(J_0\). For \(l\ge n=\dim R\),
products of length \(l\) span the powers through \(n\) of this ratio
in that frame. Distinct orders give rank at least \(n+1\) in jets
of order \(J=\max(1,nJ_0)\). By incidence a general member has order
at most \(J\) on these strata and misses the constant strata.

Specialize the centre of \(v\) to a closed point on no further
components of \(F\), taking the components through it as \(z_i=0\)
in Lemma~\ref{main:jets}. Restriction gives a term of weight
zero and degree at most \(J\) in the local equation, bounding its
order by \(J(A_R(v)-v(F))\). Divide by \(lr\) for large \(l\).
Avoidance is open. Only a generating list was used.
\end{proof}

On a sub-lc determination with discrepancy \(a\) and reduced zero
part \(F\), the SNC formula gives \(a(v)\ge c(A_R(v)-v(F))\) for
\(c\) the minimum of one and the positive marked discrepancies.
Thus for \(0<\zeta<1\) an ordinary representative of a b-semiample
part can give discrepancies between \((1-\zeta)a\) and \(a\).
This preserves trace effectivity and all zero orders, also any
finite list of discrepancies by avoidance on a higher determination.
For weighted ideals dilute only the moving parts after principalization.

\begin{lemma}[Uniform mixture]\label{main:mixing}
Let \(F/K\) be geometrically normal and integral, projective of
positive dimension over an actual field, with \(K_F\) \(\Q\)-Cartier
and a bounded very ample embedding. Let \(\Omega\ge0\) be lc also
geometrically, with a projective marked log resolution after finite
separable extension, geometrically smooth with geometrically smooth
strata. Mark the exceptional locus and supports of the canonical
comparison and boundary. Assume bounded presentations of the charts,
maps and embeddings of geometric pair and resolution.
Let \(\Gamma\ge0\) be any rational boundary of bounded degree with
\(K_F+\Gamma\) \(\Q\)-Cartier and \((F,\Gamma)\) klt over the actual
field in the sense of the spread. For a fixed rational
\(0<\lambda<1\) depending only on these bounds,
\((F,(1-\lambda)\Omega+\lambda\Gamma)\) is geometrically klt.
\end{lemma}

\begin{proof}
We make the perturbation in \hyperref[BG-chap-vanishing-a-generic-perturbation]{§I.5.10.1} uniform by adapting
\cite[Lemma~E.1]{UC} via \S\ref{main:orders-sec}. On the geometric resolution
\(\pi:R\to F_{\bar K}\), retract \(v\) to all marks through its
centre, including those with nonpositive crepant coefficient.
Write \(r(v)\) for the retraction and
\(\Delta(v)=A_R(v)-\sum_{Q\ \mathrm{marked}}v(Q)\).
For the very ample embedding divisors \(L,H_R\) downstairs and
upstairs, any effective \(\Q\)-Cartier \(H\) of \(L\)-degree
at most \(B\) satisfies
\[
       \deg_{H_R}(\pi^*H)\le B\,(H_R^{\dim R-1}\cdot\pi^*L).
\]
Indeed finite linear projection as in Lemma~\ref{main:excess}
covers each prime by a hypersurface of at most its degree missing
the generic point of \(F_{\bar K}\). With the given coefficients
the sum dominates \(H\), and the effective \(\Q\)-Cartier difference
pulls back effectively even when individual primes fail to be
\(\Q\)-Cartier. The mixed intersection is bounded by the presentation,
so \eqref{main:excess-bound} gives
\(0\le v(H)-r(v)(H)\le C'B\Delta(v)\).

The bare and \(\Omega\)-discrepancies exceed their retracted values
by exactly \(\Delta(v)\). For \(\Gamma\) the difference is at least
\((1-C'B)\Delta(v)\), counting geometric multiplicities in \(B\).
The \(\Gamma\)-discrepancy at any nonzero retraction is positive.
Indeed by homogeneity take the primitive toroidal order. The smooth
stratum components split after finite separable extension, as the
remaining purely inseparable extension is a universal homeomorphism.
Display the order by stratum blowups there. Spread these blowups
after étale base change on an open. Actual klt persists by étale
pullback, and a Cartier multiple computes the same order at the
geometrically reduced prime, without separability assumptions on
\(\Supp\Gamma\). Choose \(\lambda C'B<1\). The mixture has positive
discrepancy everywhere, since \(\Delta(v)>0\) at zero retraction.
\end{proof}

On canonical generic Mori fibres Lemma~\ref{ca:arithmetic} supplies
these presentations for principal lc markings of dimensionally bounded
index, with bounded Cartier multiples for both comparisons. Effective
ordinary Calabi--Yau markings have the bounded anticanonical degree,
so \(\lambda\) depends only on total dimension.

\subsection{An upper bound for fibre thresholds}\label{main:upper-section}

We compare with ordinary base discrepancy \(A_{Y,D}\), allowing
signed vertical traces and wild multiplicities.

\begin{proposition}[Upper discrepancy bounds on the base]\label{main:upper}
Let \(g:X\to Y\) be a contraction with \(X\) \(\Q\)-factorial
of Fano type over \(Y\), \(K_Y\) \(\Q\)-Cartier and no prime on
\(X\) mapping into codimension at least two in \(Y\).
\begin{enumerate}
\item For a klt discrepancy \(A\) with effective trace and b-nef
part over \(Y\), including the bare case, \(b_A^g(P)\le A_Y(P)\)
at every prime order over \(Y\).
\item Suppose \(Y\) is \(\Q\)-factorial and every prime \(Q\)
on it has a unique covering prime \(T_Q\) on \(X\) of multiplicity
\(m_Q\), equal to one outside a finite list. Let \(A\) be a
generalized marking with b-nef part over \(Y\), effective horizontal
trace and arbitrary vertical trace, klt over the generic point.
For \(D_A=\sum_Q(1-A(T_Q)/m_Q)Q\) we have
\begin{equation}\label{main:U}
            b_A^g(P)\le A_{Y,D_A}(P)
              \qquad\text{at every prime order over }Y .
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Assume \(\dim Y>0\). Following \hyperref[BG-chap-vanishing-a-derived-splitting-at-the-canonical-marking]{§I.5.10.4}, take
rational \(0\le D<1\) with \(M=K_Y+D\) \(\Q\)-Cartier and \(J=g^*M\)
integral Weil. Use \(D=0\) in (1) and \(D=D_*=\sum(1-1/m_Q)Q\)
in (2). Both work since every vertical prime covers a divisor. Then
\begin{equation}\label{main:derived}
                  Rg_*\cO_X(J)=\omega_Y .
\end{equation}
Relative triviality and a klt log Fano witness give vanishing by
\hyperref[formula:V4]{(V4)} and \hyperref[formula:V6]{(V6)}. Sections are generic-fibre constants
by properness, hence base functions \(g_0\) by contraction. Above
\(Q\) the tests give \(\ord_Q(g_0)+M(Q)\ge0\), precisely the test
for \(\cO_Y(K_Y)\) since \(0\le D<1\). Conversely pull back the
effective \(\Q\)-Cartier divisor.

Take \(A=A_X\), or any \(A\le A_X\) klt over the generic point of
\(Y\), and display a prime order \(P\) with \(b=b_A^g(P)>0\) on a smooth projective
birational model \(Y_0\to Y\). Resolve \(X\dashrightarrow Y_0\)
determining the marking and marking the pullback of \(P\).
On \(Y_0\) let \(\mathcal I\) cut out the images of all components
of this pullback failing to dominate \(P\) and all crepant components
with nonpositive discrepancy. Their union, possibly empty, misses
\(\eta_P\) by generic klt and \(b>0\). For some finite \(H\ge0\)
and every prime order over \(X\),
\begin{equation}\label{main:cost}
                 A(v)\ge b\,v(P)-H\,v(\mathcal I).
\end{equation}
Indeed SNC adds the component discrepancies times orders to the
nonnegative discrepancy of the reduced support. Over \(\eta_P\)
use the definition of \(b\). The ideal vanishes along all components
needing correction, so its order dominates their summed orders.
This proves \eqref{main:cost} also for signed markings.

Choose rational \(0<t<b\) and \(N\) with \(tN\ge H\). Principalize
\(\cO_{Y_0}(-P)+\mathcal I^N\) on \(h:Y_1\to Y\) through \(Y_0\),
with ideal divisor \(E\). The effective \(U=t(P^*-E)\) has
coefficient \(t\) at the strict transform of \(P\) and satisfies
\begin{equation}\label{main:U-cost}
     v(U)=t\max\{0,v(P)-Nv(\mathcal I)\}<A_X(v).
\end{equation}
For positive left side use \eqref{main:cost}, \(b>t\) and \(A\le A_X\).
At zero use bare klt. The correction removes possible excess of
\(tP^*\) above special points.

On a smooth common model \(u:R\to X,\ l:R\to Y_1\), put
\(D_1=\lfloor h^*M+U\rfloor\), \(G=\lfloor u^*J+l^*U\rfloor\).
There are natural maps
\[
 \omega_Y\longrightarrow Rh_*\cO_{Y_1}(D_1)
   \longrightarrow Rg_*Ru_*\cO_R(G).
\]
First pull back \(\divisor(g_0)+M\ge0\) and add \(U\).
Then pull back the section inequality from \(Y_1\), using
\(u^*J=l^*h^*M\). Both constructions use the natural map from
ordinary to derived direct image. By \eqref{main:U-cost}, including
strict rounding at integral values,
\(G\le K_R-\lfloor u^*(K_X-J)\rfloor\).
Dualize the natural map
\(\cO_X(K_X-J)\to Ru_*\cO_R(\lfloor u^*(K_X-J)\rfloor)\).
Its source is maximal Cohen--Macaulay by
\hyperref[BG-chap-depth-scope-and-induction-order]{§I.1.11}, \hyperref[formula:D1]{(D1)} and \hyperref[BG-chap-vanishing-inputs-and-claims]{§I.3.1} on the \(\Q\)-factorial
klt \(X\). Proper duality with the common dimension shift and the
inclusion give \(Ru_*\cO_R(G)\to\cO_X(J)\), generically the identity.
By \eqref{main:derived} the composite fixes \(\omega_Y\) generically
in the section frames, hence everywhere by torsion freeness.

Dualize on \(Y\) and take cohomology in degree \(-\dim Y\) for the
normalized dualizing complex. Proper duality gives a split surjection
\[
 h_*\cO_{Y_1}(K_{Y_1}-D_1)
       \longrightarrow \mathcal Hom_Y(\omega_Y,\omega_Y)=\cO_Y .
\]
Normality gives the equality. Identifying this lowest cohomology
requires no Cohen--Macaulay hypothesis on \(Y\). The map is generically
the identity, so \(1\) satisfies the divisor inequality upstairs,
in particular at \(P\). Hence \(A_{Y,D}(P)>t\). Let \(t\) tend to \(b\).

In (1) use the bare calculation and \(A\le A_X\) by nef negativity.
In (2) the bare calculation first gives klt of \((Y,D_*)\).
The vertical trace is \(g^*(D_A-D_*)\) by the prime correspondence.
Removing it adds the same order of \(D_A-D_*\) to both sides of
\eqref{main:U}. The remaining discrepancy is generically klt and
bounded above by \(A_X\) by nef negativity and horizontal effectivity.
Apply the estimate at positive minima and klt of \((Y,D_*)\)
elsewhere, then restore the vertical trace.
\end{proof}

\subsection{Orders above a canonical Mori fibre}\label{ca:mori}

Over algebraically closed \(k\) use finite type spreads localized
at generic points for other fields, counting transcendence degree
over \(k\) in the total dimension bound \(d\). Absolute top forms
give canonical frames. Actual generic fibre orders are horizontal
prime orders on spreads without field extension. Both the prime
cutoff and reduced complement index depend only on \(d\).
We adapt \cite[Appendix~A, especially Lemmas~A.4, A.6, A.7 and~A.9]{UC}
using arithmetic presentations, unaltered traits and logarithmic
calculations also for multiplicities divisible by \(p\).

\subsubsection{Retaining prescribed orders}

Use rational boundaries and \(\Q\)-Cartier b-parts nef on a
determination over the base. Effectivity concerns the given boundary.
Higher traces may be signed. Calabi--Yau means relative
\(\Q\)-linear triviality of the total adjoint.

\begin{lemma}[Extraction and retention of a prescribed zero place]\label{ca:retain}
Let \(Y\to S\) be a projective contraction, \(Y\) \(\Q\)-factorial
of Fano type over \(S\), with an effective generalized lc Calabi--Yau
marking over \(S\). Any finite set of exceptional prime orders of
discrepancy below one admits extraction without other exceptional
primes on a \(\Q\)-factorial model of Fano type over \(S\).
Near any point of \(S\) there is an effective ordinary lc Calabi--Yau
marking \(\Omega\) of dimensionally bounded principal index.
For a given zero place \(T\) of the original marking whose centre
image contains that point, one may impose \(A_\Omega(T)=0\).
\end{lemma}

\begin{proof}
Work over affine opens. For global extraction twist by sufficiently
ample base divisors as in \hyperref[BG-chap-depth-a-single-plt-divisor-on-a-small-modification]{§I.1.14}, \hyperref[formula:D4]{(D4)}, preserving relative
identities. Display the orders on a high determination \(u:R\to Y\).
To avoid bounding the b-part index add a small ample b-part
\(\epsilon H_R\) on \(R/S\) to a klt log Fano witness \((Y,\Theta)\),
with \(H_R\) Cartier. The crepant boundary on \(R\) increases by
\(\epsilon(u^*u_*H_R-H_R)\). On a common resolution this preserves
generalized klt for small \(\epsilon\), and the negative adjoint stays ample. Complete by a diluted ample member
on \(Y\) preserving klt and avoiding the prescribed generic centres
by \hyperref[BG-chap-depth-a-single-plt-divisor-on-a-small-modification]{§I.1.14}, \hyperref[formula:D4]{(D4)} on a marked resolution. This gives
effective trace with a separate ample summand.

Mix these data into the original marking with small positive rational
weight, obtaining klt with chosen discrepancies in \((0,1)\).
Replace the ample b-part on \(R\) by a divided member of a sufficiently
divisible free system avoiding the chosen generic centres there.
Again \hyperref[formula:D4]{(D4)} on a common resolution gives an ordinary klt Calabi--Yau
with big boundary and unchanged selected discrepancies.
Apply §§\hyperref[BG-chap-geography-a-terminating-choice-of-steps]{I.2.25}--\hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{I.2.26} and \hyperref[BG-chap-complements-marked-adjunction-and-transport]{§I.3.11}.
The crepant klt boundary on the extraction is effective and big
since the separate ample summand pulls back. Kodaira decomposition
gives Fano type.

For a zero place display \(T\) alone if needed and run the program
of \(-(K+T)\), pseudo-effective by the remaining effective boundary
and pseudo-effective b-part trace. The generalized marking remains
crepant and effective on surviving primes, so the ordinary marking
by the strict \(T\) stays lc by nef negativity. Contracting \(T\)
would strictly decrease its discrepancy below zero. Take the local
lc complement at the nef end for coefficient one by
\hyperref[BG-assertion-B]{Theorem~B} and \hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4}. The effective graph error
gives an effective pullback containing \(T\). Push through the
extraction by the principal identity. For a generic point apply
the result at a closed specialization on the spread and shrink.
Without a designated zero place only Fano type is needed.
Start with the anticanonical program, which preserves Fano type.
\end{proof}

For a base field \(K\) with prime order \(P\), work over its DVR
from a smooth neighbourhood of \(\eta_P\). Let \(F/K\) be projective
normal of Fano type with \(H^0(F,\cO_F)=K\), \(K_F\) \(\Q\)-Cartier.
On the total field take horizontally klt generalized data of
discrepancy \(A\), with relatively trivial adjoint, b-part nef over
the trait and effective horizontal trace on \(F\). The vertical trace
may be signed. Over primitive prime orders put
\[
                  b(P)=\min_{v|_K=e_vP,\ e_v>0} A(v)/e_v .
\]
The minimum is finite and attained even for signed data. On a
resolution displaying the b-part and marked fibre, normal orders
weight the component discrepancies and vertical multiplicities,
with nonnegative reduced SNC excess added to the discrepancy.

\begin{lemma}[A model for minimizing primes over a trait]\label{ca:trait-model}
Any nonempty finite set of minimizing primes occurs as the entire
special fibre support of a \(\Q\)-factorial Fano type model over
the trait, unchanged in codimension one on the generic fibre.
The adjusted discrepancy \(A-b(P)e_v\) is effective lc there.
For a selected minimizer \(T\) there is an ordinary lc marking of
dimensionally bounded principal index over the trait, effective
horizontally on \(F\) and retaining \(T\) as a zero place.

If two minimizers give different \(A'/e_v\) for another rational
generalized discrepancy \(A'\) with common determination, each
intermediate rational value occurs at a minimizing prime.
\end{lemma}

\begin{proof}
Take a projective marked resolution \(R\) of the graph displaying
the selected primes and b-part. For a uniformizer \(t\) the adjusted
data \(A-b(P)v(t)\) are sub-lc with coefficient one at the selected
primes and sub-klt horizontally. Subtract a small positive rational
multiple of the fibre from the boundary, making every coefficient
below one and the selected ones positive.

For \(\pi:R_K\to F\), reserve from the big \(\pi^*(-K_F)\) a small
ample b-part on \(R\) over the trait. Write the remainder on \(R_K\)
up to \(\Q\)-linear equivalence as ample plus effective, choosing
the ample summand effective avoiding generic exceptional points.
Add \(\pi^*K_F-K_{R_K}\). This auxiliary marking is effective off
horizontal exceptional divisors with rationally trivial adjoint.
Extend by the principal identity over the trait. A small positive
mixture preserves sub-klt by common resolution and selected coefficients
in \((0,1)\). Resolve all fixed data retaining the selected strict
transforms. The new b-part, ample by mixing nef and ample on the first
model, pulls back with a generated multiple.

On this SNC model strictly increase every horizontal exceptional
and unselected special coefficient into \((0,1)\). Replace the
b-part by a general divided member avoiding the marked generic
centres and preserving klt by \hyperref[formula:D4]{(D4)}. This gives effective klt
\(\Lambda\) with \(K_R+\Lambda\sim_{\Q,\mathrm{trait}} N\),
where \(N\ge0\) has support exactly the increased components.
The boundary is big. On the generic fibre it dominates a small
fraction of the pullback of the effective ample summand since each
exceptional horizontal coefficient is now positive.

For divisible \(m\), the sections of \(mN\) form the base ring. The allowed
poles give regularity at every prime of the proper normal \(F\),
hence a constant in \(K\) of nonnegative order by a retained special
component. Conversely \(N\ge0\). By \hyperref[BG-assertion-A]{Theorem~A} and \hyperref[BG-chap-geography-a-terminating-choice-of-steps]{§I.2.25} take a strict
good model for the big klt boundary. Semiampleness and this section
calculation force the transform of \(N\) to vanish. The effective
graph difference is therefore the pullback of \(N\) in these frames.
Strict positivity at contracted source primes shows exactly
\(\Supp N\) was contracted. The big klt boundary with relatively
trivial adjoint gives Fano type. Restore the adjusted marking,
effective generalized lc by the remaining prime tests and crepancy.
Lemma~\ref{ca:retain} gives the ordinary marking, effective on
\(F\) by the prime correspondence.

For interpolation retain both primes. On a common projective marked
resolution \(u:R'\to Y'\) of the trait model include the exceptional
locus in the SNC marking. For effective adjusted boundary \(\Delta\)
downstairs and b-part \(\mathbf M\),
\(N'=u^*\mathbf M_{Y'}-\mathbf M_{R'}\) is effective exceptional
and anti-nef over \(Y'\). Subtract a relatively very ample divisor
from the pullback of its pushforward to the \(\Q\)-factorial target
to get effective exceptional \(E\) with \(-E\) relatively ample.
For small rational \(\zeta>0\), a divisible multiple of
\(-(N'+\zeta E)\) is generated over \(Y'\) and pushes to an ideal
principalized on \(R'\). Spread this ideal with its generators
from the trait, avoiding openness of nefness. At reciprocal weight
its crepant boundary for \((Y',\Delta)\) equals the adjusted trace
plus \(\zeta E\). Exactly the old coefficient-one components have
coefficient at least one.

By \cite[Proposition~6.1, p.~48]{LB} on the spread, their union
has connected or empty geometric fibres over the klt-type target
\(Y'\). It maps onto the connected special fibre with no horizontal
component, hence is connected by properness. Along each edge of its
incidence graph take monomial orders of the adjacent components
normalized by positive \(t\)-order. They minimize and \(A'/e_v\)
varies linearly on this normalized segment. Follow a path between
the strict transforms. Every intermediate rational value occurs
at rational weights, and clearing weights and taking the primitive
prime preserves the ratio.
\end{proof}

\subsubsection{Arithmetic presentations}

\begin{lemma}[Arithmetic bounds on a canonical generic fibre]\label{ca:arithmetic}
Let \(g:Y\to U\) be a projective contraction of positive relative
dimension with \(Y\) \(\Q\)-factorial, klt and of Fano type over
\(U\), \(\rho(Y/U)=1\), and \(-K_Y\) ample over \(U\). Assume
\(A_Y(v)\ge1\) at all prime orders dominating \(U\). The extension
over \(K=k(U)\) is regular. The actual generic fibre \(F/K\) has
a very ample Cartier anticanonical multiple of bounded degree, with
both bounds depending only on \(d\). An effective ordinary lc marking
on \(F\) of bounded principal index \(n\) gives bounded marked
presentations over \(K\). Raising the prime cutoff in terms of
\(d,n\), we have geometric normality and a smooth marked resolution
with geometrically smooth strata after finite separable extension.
For our charts \(n\) depends only on \(d\).
\end{lemma}

\begin{proof}
Regularity follows from \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7}. The actual fibre
has constants \(K\), ample negative canonical divisor and bare gap
one by localization of the horizontal tests. Apply
Corollary~\ref{loc:embedding} at this gap. For the marking
\(\Omega_F\), integrality of \(n\Omega_F\) bounds the sum of its
prime support degrees by \(n(-K_F)\cdot H^{\dim F-1}\) in the
bounded embedding \(H=-mK_F\). Thus \hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1} bounds
the marked presentations over \(K\) without geometric normality.
Moreover \(mn\Omega_F\sim nH\) as Cartier divisors, recording the
comparison by a section of the bounded bundle \(\cO_F(nH)\).

Use the finite stratification of \hyperref[BG-chap-complements-a-finite-collection-of-compact-families]{§I.5.8.1}.
In characteristic zero split geometric components over finite
separable extensions and choose marked resolutions. Fibre normality,
the smooth resolution and smooth strata, the marking and canonical
comparison spread on the resulting strata. After finitely many prime
exclusions for these bounded families, the normalization and separable
comparison there exclude nonnormal geometric fibres for normal
actual ones. Finite separable base change is étale, preserving
horizontal lc discrepancies, so the resolved geometric marking is lc.
\end{proof}

\subsubsection{Toroidal charts and their integral lattice}

\begin{proposition}[Cones of orders with uniform Lipschitz bounds]\label{ca:one-step}
Under Lemma~\ref{ca:arithmetic} let \(P\) be a prime order of \(K\)
and \(T\) a minimizer for the data of Lemma~\ref{ca:trait-model}
on the field of \(F\). There is a cone of orders containing \(T\),
\begin{equation}\label{ca:cone}
      \mathcal C=\{(x,e)\in\R_{\ge0}^{m+1}:Mx=re\},
\end{equation}
with \(M\) from a finite list depending only on \(d\) and \(r\)
an arbitrary integral contact vector. Rational points with \(e>0\)
give orders restricting to \(eP\), positive rational multiples of
prime orders, integral multiples at integral points. Rational functions
have continuous homogeneous piecewise linear values.

Let \(A'\) be the discrepancy of any rational generalized marking over
the trait with relatively trivial adjoint, effective horizontal trace
on \(F\), possibly signed vertical trace and nef b-part on a
determination. On each slice \(e>0\) its values are Lipschitz in
\(x\) with constant depending only on \(d\), independent of the
indices of \(A'\) and of \(r,e\). Horizontally on \(F\), at a
zero place of an effective generalized lc Calabi--Yau one can take
an orthant with the same conclusions for horizontal discrepancies
at \(e=0\).
\end{proposition}

\begin{proof}
Choose ordinary lc \(\Omega\) retaining \(T\) by
Lemma~\ref{ca:trait-model}. Lemma~\ref{ca:arithmetic} bounds the
presentation of its effective actual generic marking \(\Omega_F\).

\smallskip\noindent\emph{Parameter spaces.}
Stratify the bounded families finitely. Over each characteristic-zero
generic parameter field take a projective resolution marking preimages
of marks and exceptional divisors. Spread over an open and compactify
the stratum and resolved family projectively. Apply Abramovich, Denef
and Karu \cite[Theorem~1.1, pp.~1--2 and \S2.2]{ADK} to this dominant
map, prescribing horizontal marks and the complement of the initial
open. Proper birational modifications give nonsingular source and
base, strict normal crossings boundaries and a toroidal morphism.
Use the union of marked supports over the stratum's characteristic-zero
field of definition, requiring neither lifting the parameter point
to a splitting cover nor ramifying the trait. Shrink into the interior
of the modified base so the generic birational comparison, reduced
marked boundary and projective models hold on every remaining fibre.
Off the horizontal boundary the resolution and comparison give
nonpositive crepant trace of \(\Omega_F\).

Spread proper models, inverse opens, smooth charts and strata over
the constant field, boundary monomials up to units and everywhere
full logarithmic differential rank. The rank condition is open by
minors and follows in characteristic zero on completed toric charts
from dominance and injectivity of the full character map over \(\Q\),
including unit characters. Only this rank test uses the completed charts. Use finitely many charts with étale
coordinates in smooth directions. Strict boundaries allow rational
local equations, unit quotients and ordinary parameters completing a nonzero minor. Extract roots only étale locally. The source
functions below can be chosen on opens of the fixed families.
They become bounded-degree fractions in embedded fibre coordinates
after shrinking, by spreading generic expressions and their domains.
Drop charts missing the generic fibre over a smaller open. Treat
the rest by Noetherian induction, discarding closed strata in finitely
many characteristics. Equivalently shrink on a minimal horizontal
closed stratum for failures with \(p\to\infty\). Only \(d\) affects
the prime bound.

By properness of the modified parameter base the classifying \(K\)-point
extends to the DVR. Spread around \(\eta_P\), pull back the toroidal
family and normalize the main component. It is proper over the trait
with unchanged generic function field. At the image of the centre of
\(T\) let \(x_1,\ldots,x_m\) be the vanishing source boundary
equations and \(y_1,\ldots,y_a\) those on the parameter base. For a
parameter \(t\) at \(P\),
\[
                     y_i=u_i x^{M_i}=\mu_i t^{r_i}
\]
with units \(u_i,\mu_i\), \(M\) from a finite list and unbounded
integer contacts \(r_i\). All \(x_j,t\) have positive order at \(T\).
We also write \(x\) for the order vector in \eqref{ca:cone}.

\smallskip\noindent\emph{Local coordinates and lattice.}
Put \(l=\operatorname{rank}M\). Unimodular row operations give
\(l\) independent rows \(\beta\) and \(a-l\) zero rows. Apply the
same operations to the units and \(r\) in Laurent equations on the
main torus. The last \(a-l\) transformed contacts vanish by the
selected solution of \eqref{ca:cone} with \(e>0\), leaving ordinary
unit equations. Full logarithmic rank makes these source units and
the pulled-back transverse parameters of the parameter base
differentially independent on the source stratum. Complete them to
coordinates there with \(h=r_F-m+l\) further units, \(r_F=\dim F\),
using finitely many choices by the minor test on the fixed families.

Choose \(l\) pivot columns of \(\beta\) of nonzero determinant,
invertible after our cutoff. Rescale just these parameters by units
to absorb the first \(l\) transformed unit quotients. The roots exist
étale locally by the determinant. Independence on the stratum persists,
giving with the trait spread coordinates an étale product chart
before imposing equations. Equality of target coordinates gives the
fibre product on the diagonal branch of the two target charts over
affine space, open and closed by étaleness and separatedness. There
at the chosen point eliminate the transverse and unit equations by
these coordinates. The main component is locally the normalized
closure of \(x^{\beta_j}=t^{s_j}\) on the torus with smooth extra
coordinates.

The character group is \(\Z^{m+1}\) modulo the rows \((\beta,-s)\).
Its torsion splits étale locally since its order divides the pivot
determinant. On one component take the torsion-free quotient \(L\).
Restriction to the torus gives the closure as the algebra of the
coordinate monoid in \(L\). Saturation normalizes it since multiples
of added exponents lie in the monoid and the saturated algebra equals the
intersection of the facet half-space rings inside the Laurent ring.
Torus closure and normalization commute with the étale chart by
flatness and preservation of normality, giving toric and smooth
coordinates. Integral orders are exactly the integral solutions of
\eqref{ca:cone} since integer functionals killing the rows kill
torsion. After étale localization they restrict integrally to the
original field.

\smallskip\noindent\emph{Logarithmic coordinates.}
Let \(z_1,\ldots,z_{r_F}\) be the nonpivot \(x_j\) and the \(h\)
extra units, actual bounded-degree functions on the embedded \(F\).
For \(\alpha\) the wedge of differentials of lifts of a separating
basis of \(k(P)/k\), giving transverse parameters along the trait,
\[
               \psi=d\log t\wedge\alpha\wedge\bigwedge_j d\log z_j
\]
generates logarithmic volume up to a unit. Indeed \(t\) and the
nonpivot coordinates span a sublattice of \(L\) of index dividing
the pivot determinant, prime to \(p\), and the remaining coordinates
are smooth. The same holds on toric subdivisions.

All vertical components lie in the toric boundary. Off it the
horizontal crepant trace of \(\Omega_F\) is nonpositive, and on it
the trace has coefficients at most one by lc over the trait.
Thus the reduced log boundary dominates the signed marking, also
on a smooth toric subdivision since \(\psi\) remains a log generator.
Lifting \(T\) étale locally at its centre preserves normalization
and discrepancy. It is therefore a zero order of the reduced pair,
monomial on \eqref{ca:cone} by the SNC order inequality and successive
stratum blowups. The subdivision displays the order. For approximation
use all of \eqref{ca:cone} including faces, since positivity on
all \(x_j,t\) at the chosen centre gives its closed toroidal stratum.

Each nonzero rational weight gives a monomial order by inserting
its ray and taking the corresponding divisor over the local stratum.
These orders form one compatible family. At the generic point of
the stratum complete in the sharp toric monoid over the residue field.
Regular series have order the minimum monomial weight, using finitely
many minimal exponents by the ascending chain condition on monomial
ideals. This includes faces. For rational weights positive threshold
ideals are primary to the face prime by additivity of the minimum.
Test membership after completion and localization there, or on a
toric subdivision. Fractions thus have continuous homogeneous finite
piecewise linear values, also on restriction to the original field.

Rational monomial orders with \(e>0\) restrict to Gauss orders
on \(K(z_1,\ldots,z_{r_F})\), even for integral \(e\) with \(p\mid e\).
Display the primitive ray on a subdivision. The volume identity gives
independence of \(d\log t,d\log z_j\) and base transverse differentials
in the logarithmic cotangent fibre at the DVR. Take a unimodular
basis of the exponent lattice of \(t,z_1,\ldots,z_{r_F}\) attaining
the positive generator of the values on its first vector, with the
others spanning the weight kernel. The latter monomials are units.
Their residual logarithmic differentials are independent with the
transverse ones since only the first vector contributes the logarithmic
normal and the determinant stays a unit. Over the perfect constant
field this test with the transcendence basis of \(k(P)\) gives
algebraic independence of kernel residues over \(k(P)\). After removing
initial \(t\)-powers of coefficients, tied polynomial terms in \(z\)
cannot cancel. We never multiply a basis by \(e\) in the field.

\smallskip\noindent\emph{The slope estimate.}
First take ordinary \(A'\) with boundary \(\Gamma\) on a trait model.
Choose \(\ell>0\) making the adjoint principal there. The associated
rational \(\ell\)-pluriform \(\omega_\Gamma\) has divisor
\(-\ell\Gamma\). At rational chart points with \(e>0\),
\[
       A'(v)=v(g_0)/\ell,\qquad g_0=\omega_\Gamma/\psi^{\otimes\ell},
\]
since the absolute frame \(\psi\) has log order zero there. Étale
localization at a centre preserves this identity.

The pole degree of \(g_0\) on \(F\) is \(O_d(\ell)\). Indeed the
effective horizontal trace of \(\Gamma\) has bounded degree by
equivalence to \(-K_F\). After dividing by the base frame, the
relative volume of the \(z_j\) has at worst logarithmic poles on
their bounded zeros and poles. Its zero degree is then bounded by
the canonical degree. Geometric normality permits these tests in
the smooth codimension-one locus. Consequently
\[
        \sum_{i=0}^q c_i(z)g_0^i=0,\qquad
                q\le C_d,\qquad \deg_z c_i\le C_d\ell
\]
for a nonzero equation. Take the hypersurface image in the product
of projective lines. The \(z_j\) map is generically finite by
Gauss independence. Intersections of pulled hyperplane classes
on the normalized graph bound the multidegrees, counting the generic
degree including inseparability. Each nef \(z_j\)-class is bounded
above by the pullback of a fixed multiple of the embedding class
by its bounded-degree ratio. In products with a \(g_0\)-class replace
the other classes by those bounds and push that class to its pole
divisor. Constant \(g_0\) is immediate.

For fixed \(e>0\), Gauss evaluation of each nonzero \(c_i(z)\)
is a minimum of affine functions of \(x\) with slopes \(O_d(\ell)\).
At least two terms have least value, so \(v(g_0)\) continuously
selects among differences of these evaluations divided by nonzero
integer index differences. Subdivide any segment at switches.
Dividing the slope bound by \(\ell\) gives a Lipschitz constant
\(L_d\) independent of \(\ell\), contacts and discrepancy gap.

For generalized \(A'\) display two rational chart orders on a
determination and perturb by an arbitrarily small fraction of the
auxiliary marking in Lemma~\ref{ca:trait-model}. The b-part becomes
ample over the trait and the trace stays effective horizontally on
\(F\). A divided member avoiding both centres gives precisely the
mixed discrepancies there. The ordinary bound is independent of
denominators, so let the fraction tend to zero. Continuity follows
also by expressing a Cartier divisor on a determination as a
difference of relatively generated divisors over an affine open and
taking finite minima of orders of generating sections.

\smallskip\noindent\emph{The horizontal case.}
Choose the bounded principal marking on \(F\) by Lemma~\ref{ca:retain}.
On the bounded smooth marked resolution of Lemma~\ref{ca:arithmetic}
the zero place is monomial on an SNC orthant. A finite separable
extension splitting the strata is étale on base change of actual
models, and integral orders restrict integrally. Complete the boundary
coordinates by units on the stratum to a separating coordinate system.
By the same stratification and inverse open argument these functions
are bounded-degree ratios on the embedded fibre. Their logarithmic
differentials wedged with a separating base volume give a log
generator. Algebraic independence of the residual units and the
monomial basis in normal parameters give Gauss evaluation on the
coordinate subfield. The polynomial argument and two-point
perturbation give the homogeneous Lipschitz estimate, including
faces by continuity.
\end{proof}

\subsubsection{Integral approximation}

We use the integral lattice of \eqref{ca:cone}. The shrinking
approximations follow the character argument of \cite[Lemma~A.9]{UC}.

\begin{lemma}[Integral approximation in a rational cone]\label{ca:integer}
Let \(M\) in \eqref{ca:cone} range over a fixed finite list.
\begin{enumerate}
\item For \(0<\xi<1\) and \((x,1)\in\mathcal C\) there exists
\((n,E)\in\mathcal C\cap\Z^{m+1}\) with \(1\le E\le J(d,\xi)\)
and \(|n-Ex|\le\xi\). For each \(M\) one can impose
\(E\le C_d\xi^{-\dim\ker M}\).
\item For \(u_i\ge0\) in a fixed orthant with \(\|u_i\|\to\infty\),
after a subsequence there exist \(s_i\to0^+\) with
\(s_i\|u_i\|\to\infty\) and nonzero integral \(n_i\ge0\)
satisfying \(|n_i-s_iu_i|\le C_*s_i\).
\item For \((x_i,1)\in\mathcal C_i\) and any \(\alpha_i\to0^+\),
after a subsequence there are integral \((n_i,E_i)\in\mathcal C_i\)
with
\[
         E_i>0,\qquad s_i=E_i\alpha_i\longrightarrow0,\qquad
                     |n_i-E_ix_i|\le C_*s_i .
\]
The constant \(C_*\) may depend on the subsequence.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1) a fixed nonzero maximal minor gives a particular solution
\(x_*\) with bounded common denominator \(l_0\) independent of
\(r\). At rank zero take \(x_*=0\). Approximate \(l_0(x-x_*)\)
modulo the integral kernel lattice by Dirichlet's argument. Partition a fundamental parallelotope in a fixed
basis into \(N\le C'_d\xi^{-\dim\ker M}\) boxes of diameter at most
\(\xi\), one for the zero lattice. Two multiples with indices among
\(0,\ldots,N\) occupy one box. Multiply the positive index difference
by \(l_0\) to get \(E\). Then \(Mn=rE\) for the integer approximant
\(n\), nonnegative by the distance bound.

For (2) pass diagonally so each integral character on \(u_i\)
converges in \(\R\) or diverges in absolute value. Limits on the
subgroup of convergent characters extend linearly to evaluation
at some \(u_*\). For \(s\) uniform on \([a,2a]\), \(a>0\) fixed,
the classes of \(s(u_i-u_*)\) modulo the lattice converge in law to
Haar measure on the annihilator of this subgroup. Integration gives
Fourier coefficients tending to one on the subgroup and zero
elsewhere, and trigonometric approximation gives weak convergence.
Every neighbourhood of zero has positive limiting measure. Let
\(a\downarrow0\) slowly enough that \(a\|u_i\|\to\infty\) and we can
approximate zero to \(o(a)\). Adding back \(su_*\) gives the claimed
bound. Distance ensures nonnegativity and nonvanishing.

For (3) fix \(M\) along a subsequence, take such particular solutions
\(x_{*,i}\) with common denominator \(l_0\), and set
\(U_i=x_i-x_{*,i}\). For each kernel lattice character take its
signed residual on \(l_0U_i\) modulo one divided by \(l_0\alpha_i\).
Pass diagonally to convergence or divergence in absolute value.
Limits on the subgroup with finite limits extend to evaluation at
\(u_*\in\ker M\). For \(j\) uniform among positive integers with
\(jl_0\alpha_i\in[a,2a]\), the classes of \(jl_0(U_i-\alpha_i u_*)\)
converge to Haar measure on the annihilator. On the subgroup the
reduced frequency per step is \(o(\alpha_i)\). Elsewhere the
normalized geometric sum is bounded by \(O_a(\alpha_i)\) divided
by the frequency's distance to an integer. Use the same slow
diagonal choice of intervals, put \(E_i=j_il_0\) and add
\(E_ix_{*,i}\) to the integral kernel approximation. Distance
again gives nonnegativity.
\end{proof}

\begin{corollary}[A uniform gap over one base order]\label{ca:one-step-gap}
In Proposition~\ref{ca:one-step}, if \(A\ge\gamma>0\) on all
primitive orders restricting to positive multiples of \(P\), then
\(b(P)\ge\beta(d,\gamma)>0\) uniformly in \(P\).
\end{corollary}

\begin{proof}
Normalize \(T\) to \((x,1)\) of discrepancy \(b(P)\). Choose
\(0<\xi<1\) with \(L_d\xi<\gamma/2\). Lemma~\ref{ca:integer}(1)
gives an integral multiple of a primitive order, hence
\(\gamma\le E b(P)+L_d\xi\). Take
\(\beta(d,\gamma)=\gamma/(2J(d,\xi))\).
\end{proof}

\subsection{Projection with a moving divisor on the base}
\label{main:projection-section}

For unbounded indices our one-sided comparison can give a b-part
different from the moduli b-divisor of the actual discriminant.

\begin{proposition}[Projection through a rank-one Mori step]\label{main:projection}
Let \(X\to S\to B\) be contractions with \(X\) of Fano type over
\(B\). Work locally on \(B\), allowing actual fields and traits.
All dimension bounds concern total dimension.
\begin{enumerate}
\item \(S\) is of Fano type over \(B\). For \(\dim X>\dim S\),
a small \(\Q\)-factorialization, the horizontal extraction below
and a canonical program over \(S\) give a rank-one Mori step
\(g:Y\to W\) over \(S\) with canonical actual generic fibre.
Both \(Y,W\) are \(\Q\)-factorial of Fano type over \(B\).
Each prime \(Q\) of \(W\) has a unique covering prime \(T_Q\)
on \(Y\), of multiplicity \(m_Q\), equal to one outside a finite
list. No prime lies over higher codimension.\prooflater[proof]{main:projection-1}
\item On such a step take a generalized marking of discrepancy \(A\),
klt over the generic point of \(W\), with rational b-part semiample
over \(B\), effective horizontal and possibly signed vertical trace,
and total adjoint \(\Q\)-linearly equivalent to \(g^*L\) for
\(L\) \(\Q\)-Cartier on \(W\). Take an effective ordinary lc
Calabi--Yau marking \(\Omega\) over \(B\) of dimensionally bounded
principal index. Trivialize the corresponding base multiple locally on \(B\) and fix that principal frame. For a fixed rational \(0<\lambda<1\) depending only
on total dimension and this index bound, put
\[
 \bar A=\lambda A+(1-\lambda)A_\Omega,\qquad
 D(Q)=1-\bar A(T_Q)/m_Q,\qquad M=\lambda L-K_W-D .
\]
Then \(M\) is pseudo-effective over \(B\). Write \(\mathbf P(M)\)
for the b-pullback of the semiample transform under its program over
\(B\). The marking on \(W\) with b-part \(\mathbf P(M)\) and total
adjoint \(\lambda L\) has discrepancy \(\widehat A\) satisfying
\begin{align}
 \widehat A(P)&\ge b_{\bar A}^g(P)\ge\lambda b_A^g(P)
                    &&\text{at every prime order }P, \label{main:lower}\\
 \widehat A(Q)&\le\bar A(T_Q)/m_Q
                    &&\text{at primes on }W. \label{main:upper-trace}
\end{align}
The projected trace is effective if \(D\ge0\). In particular an
effective klt input gives an effective klt output.\prooflater[proof]{main:projection-2}
\end{enumerate}
\end{proposition}

\subsubsection{Preparing the Mori step}

\proofstep{main:projection}{a}
\begin{sublemma}[The generic fibre and the vertical primes]\label{res:s2-mori}
Under the hypotheses of Proposition~\ref{main:projection}\textup{(1)}, suppose \(\dim X>\dim S\). The indicated extraction and program give a rank-one step \(g:Y\to W\) with \(Y\) of Fano type over \(B\), canonical actual generic fibre and the stated prime correspondence and multiplicities. Both models are \(\Q\)-factorial.
\end{sublemma}
\begin{proof}
For \(\dim X>\dim S\), after small \(\Q\)-factorialization extract
exactly the horizontal exceptional bare orders over \(S\) of
discrepancy below one on a \(\Q\)-factorial model by
\hyperref[BG-assertion-A]{Theorem~A} and \hyperref[res:i2-extraction]{Proposition~\ref*{res:i2-extraction}}. Finiteness follows on a marked resolution.
Off the displayed components such orders are monomial since reduced
SNC excess is a nonnegative integer. The reciprocal klt gap bounds
their weights. The crepant log Fano witness has effective exceptional
trace, so Kodaira perturbation gives Fano type over \(B\), also on
the small model. For generalized markings with b-part nef and adjoint
trivial over \(S\), bare discrepancy comparison at its generic point
preserves horizontal effectivity even with signed vertical traces.

The positive-dimensional Fano type generic fibre excludes relative
pseudo-effectivity of \(K\). Its program of \hyperref[res:i2-program]{Proposition~\ref*{res:i2-program}} over \(S\) gives
\(g:Y\to W\to S\), preserving Fano type over \(B\) and crepancy
of these markings by relative identities. Horizontal orders
exceptional over the extraction have bare discrepancy at least one.
They were exceptional originally, all smaller orders were displayed,
and the bare crepant boundary is effective. Bare discrepancies
increase in the program, giving the actual generic fibre of \(g\)
the canonical gap in Lemma~\ref{ca:arithmetic}.

A vertical prime on \(Y\) has degree zero on the relative ray by
testing general fibre curves. A divisible multiple descends with
its section by numerical descent and \(g_*\cO_Y=\cO_W\), so its
image is a divisor. Conversely the principal ideal theorem over
each base DVR gives a covering prime. Descent gives
uniqueness and makes the base prime \(\Q\)-Cartier. Geometric
integrality of the generic fibre and spreading give \(m_Q=1\) on
a dense open. The argument also applies to a rank-one contraction
changing one vertical prime with unchanged actual generic fibre.
\end{proof}

\subsubsection{A relative projection inequality}

We give the relative form of \hyperref[formula:V18]{(V18)} and \hyperref[formula:V20]{(V20)}.
\proofstep{main:projection}{b}
\begin{sublemma}[Projection with the multiplicity correction]\label{res:s2-psef}
On the step of \hyperref[res:s2-mori]{Lemma~\ref*{res:s2-mori}}, let \(C\ge0\) on \(Y\) induce an lc pair on the normal integral
geometric generic fibre, with \(K_Y+C\sim_\Q g^*N\) over a big
regular open. For \(D_*=\sum_Q(1-1/m_Q)Q\) we have
\begin{equation}\label{main:relative-psef}
                      \deg(N-K_W-D_*)\ge0
\end{equation}
for every real linear functional on Weil divisors of \(W\) vanishing
on principal divisors and nonnegative on effective divisors. Any
sub-sum of \(D_*\), including zero, also works. The assertion is
vacuous in dimension zero.
\end{sublemma}
\begin{proof}

For zero correction compactify \(W\) normally and take a normalized
projective closure of \(g\) unchanged over \(W\), still a contraction
by normality and generic constants. Extend \(N-K_W\) by closure and
the marking by the relative canonical identity in the given frame
over the regular base. Remove images of negative components over
codimension at least two. Correct remaining negative coefficients
at infinity by large additions at the affected boundary primes.
These leave the original open unchanged and have degree zero,
extending degree by restriction of Weil divisors. This supplies
projectivity and effectivity over a big regular open for \hyperref[formula:V18]{(V18)}.
On spreads work on total spaces restricting degree to the open
or localization. Primes lost by shrinking at a trait have degree zero.

For \hyperref[formula:V20]{(V20)} adjoin an \(m_Q\)-th root of a parameter at each listed
\(Q\), take the compositum and normalize base and product. This
preserves the geometric generic fibre. In relative frames the new
canonical divisor is the pullback of the old one minus the effective
conductor. Indeed over each base DVR the map is flat and generically
along the relevant divisors a complete intersection by its graph
in smooth absolute charts. The relative dualizing line commutes with
flat base change there. Finite duality identifies the change under
normalization with the conductor of the original Gorenstein ring.
This suffices since the finite map upstairs takes primes to primes.

For a single root at \(Q\) put \(m=m_Q\). In the total DVR \(A_0\)
write the base parameter \(t=cx^m\) with \(x\) a parameter and
\(c\) a unit. The ring \(A_0[s]/(s^m-t)\) is a domain by geometric
generic integrality and flatness, and \(s/x\) is integral over it.
For a conductor element \(\sum_{i<m}a_i s^i\), multiplying by
\((s/x)^{m-1-i}\) and taking the \(s^{m-1}\) coefficient gives
\(a_i/x^{m-1-i}\in A_0\). Thus its order on every normalized branch
is at least \((m-1)v(x)\). Further base change preserves this
contribution by the same codimension-one comparison. Taking each
root first in turn bounds the conductor below by the pullback of
\(g^*D_*\), even for \(p\mid m\).

On the normalized product take the pullback of \(C\) plus the
conductor minus the pullback of \(g^*D_*\), effective over the
required open. The relative adjoint class pulls back from
\(N-K_W-D_*\). Apply the zero-correction case with degree given by
finite pushforward divided by the base field degree. Prime pull-push
gives \eqref{main:relative-psef}. Compactifying after this finite
construction imposes no multiplicity condition at infinity.
\end{proof}

\begin{example}[A sharp wild correction]\label{ex:wild-correction}
For \(t=x^p z\) at \(x=0\) with \(z\) a unit, base change \(t=s^p\)
has normalization \(s=xu,\ z=u^p\). The relative form \(dx\) has
order \(p\) in the old relative dualizing frame by
\(dt\wedge dx=-x^p dx\wedge dz\), and order one on the normalization
by \(ds\wedge dx=-x\,dx\wedge du\). The difference \(p-1\) occurs
with purely inseparable residue extension and unchanged parameter
\(x\).
\end{example}

\subsubsection{Changing bases by systems of sections}\label{main:change}

\proofstep{main:projection}{c}
\begin{sublemma}[Lifting a change of base by sections]\label{res:s2-birational}
Let \(g:Y\to W\) be a contraction over \(B\) with the prime correspondence of \hyperref[res:s2-mori]{Lemma~\ref*{res:s2-mori}} and \(Y\)
be \(\Q\)-factorial of Fano type over \(B\). For \(\Q\)-Cartier
\(D'\) on \(W\), big with effective representative over \(B\),
the \(g^*D'\)-program followed by removal of primes over higher codimension produces \(g^+:Y^+\to W^+\) with the same generic fibre and no new base primes. Multiplicities at surviving primes agree. The transform \(D^{\prime+}\) is \(\Q\)-Cartier and ample over \(B\), and satisfies \eqref{main:sign}. If \(W\) is \(\Q\)-factorial this procedure lifts any projective \(\Q\)-factorial birational contraction of \(W\) over \(B\) extracting no prime.
\end{sublemma}
\begin{proof}
The semiample base \(W^+\) is birational
to \(W\) by contraction and equality of divisible sections.
Run over \(W^+\) the program of the reduced sum of primes over
codimension at least two, finite by generic flatness and dimension.
Divisible multiples push to the structure sheaf by generic fibre and
base prime tests. Thus the semiample transform vanishes, its own
section locally spanning a generated multiple. No negative step
contracts an outside prime since its covering contracted curves would
have nonnegative intersection. All steps preserve Fano type over \(B\).

Only original vertical orders are available on \(g^+:Y^+\to W^+\).
Every new base prime would require a covering prime, so
\(W\dashrightarrow W^+\) extracts none. Each surviving base prime
keeps its original lift and multiplicity. The transformed \(g^*D'\)
is the actual pullback of an ample \(\Q\)-Cartier divisor on \(W^+\)
in relative frames. Indeed the function in the equivalence has no
horizontal divisor, hence comes from the base field and can be
absorbed there. Coefficients identify the divisor as the strict
transform \(D'^+\). On a graph,
\begin{equation}\label{main:sign}
                         (D')^*\ge (D'^+)^* .
\end{equation}
At each prime order take a divisible section of \(D'^+\) avoiding
its centre and test it on the initial model. Vertical objectives
leave the generic fibre over \(W\) unchanged.

For \(\Q\)-factorial \(W\) this lifts any prescribed projective
\(\Q\)-factorial birational contraction \(W\dashrightarrow W^+\)
over \(B\) extracting no prime, with the same prime correspondence.
Pull a relatively very ample divisor on \(W^+\) to the graph and
push onto \(W\). Its divisible sections coincide with the original
ones by graph pullback in one direction and prime testing on \(W^+\)
in the other. The prescribed ample base follows. To lift a small
\(\Q\)-factorialization even for non-\(\Q\)-factorial \(W\), define
the objective directly on \(Y\) at the vertical primes by multiplying
the downstairs coefficients by \(m_Q\).
\end{proof}

\subsubsection{Fano type on the base}

\begin{proof}[Proof of Proposition~\ref{main:projection}\textup{(1)}]\phantomsection\label{prf:main:projection-1}
On the prepared step take effective ordinary lc Calabi--Yau
\(\Omega\) on \(Y/B\) locally of dimensionally bounded principal
index by Lemma~\ref{ca:retain} without a designated prime. For small
ample rational \(H\) on \(W/B\) take effective klt \(\Pi\) with
\(K_Y+\Pi\sim_{\Q,B}-g^*H\), subtracting \(g^*H\) from the ample
negative adjoint of a klt witness before completing by
Lemma~\ref{main:dilution}. Lemmas~\ref{ca:arithmetic}
and~\ref{main:mixing} give geometric generic klt for
\((1-u)\Omega+u\Pi\) at small rational \(u>0\). After local
trivialization \eqref{main:relative-psef} of \hyperref[res:s2-psef]{Lemma~\ref*{res:s2-psef}} with zero correction gives
\(\deg(-uH-K_W)\ge0\).
Use \(\deg(D')=\ell([g^*D'])\) for each real functional \(\ell\)
on \(N^1(Y/B)\) nonnegative on effective classes. Separation gives
pseudo-effectivity of \(g^*(-uH-K_W)\) over \(B\). The Fano type
program gives relative \(\Q\)-linear effectivity. Descend a divisible
section by contraction to obtain bigness of \(-K_W\) over \(B\).

Apply \hyperref[res:s2-birational]{Lemma~\ref*{res:s2-birational}} of \S\ref{main:change} to \(D'=-K_W\), giving \(W^+\) with
\(-K_{W^+}\) \(\Q\)-Cartier and ample over \(B\). This base is klt
by Proposition~\ref{main:upper}(1) on \(g^+\), since the bare minimum
upstairs is positive at every order. Complete \(-K_{W^+}\) to an
effective klt Calabi--Yau marking by Lemma~\ref{main:dilution}.
Its crepant trace on \(W\) is effective by \eqref{main:sign}.
Indeed add the effective graph difference for \(-K_W\) to the
pullback of the new boundary and push to \(W\). The boundary is
big by relative equivalence to \(-K_W\), giving a log Fano witness.
Induct in dimension on \(W\to S\to B\). The birational case follows
by descent of Fano type \hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{§I.2.26}. This proves
Proposition~\ref{main:projection}(1) on affine neighbourhoods of
the required points of \(B\), including on spreads before passing
to traits or actual fields.
\end{proof}

\subsubsection{Proof of the comparison}

\begin{proof}[Proof of Proposition~\ref{main:projection}\textup{(2)}]\phantomsection\label{prf:main:projection-2}
Use \(\lambda\) of Lemma~\ref{main:mixing} for the generic
presentation of Lemma~\ref{ca:arithmetic}. To test pseudo-effectivity
replace the b-part of \(A\) by an ordinary representative using
Lemma~\ref{main:dilution}. On an absolute resolution take a member
generated over \(B\), controlling orders over a dense open of \(W\)
to preserve actual generic klt. The effective horizontal trace then
has bounded anticanonical degree on the generic fibre. Added vertical
coefficients can only increase \(D\), so pseudo-effectivity after
replacement suffices. The ordinary mixture has vertical part
\(g^*(D-D_*)\). Removing it leaves an effective boundary with lc
geometric generic pair and adjoint equivalent to
\(g^*(\lambda L-D+D_*)\). The full correction in
\eqref{main:relative-psef} gives \(\deg(\lambda L-K_W-D)\ge0\).
Numerical functionals over \(B\) now give pseudo-effectivity, also
for the original data.

Return to the original \(A,D\). The projected boundary trace is
\(D+M-\mathbf P(M)_W\ge D\) by the program sign, giving
\eqref{main:upper-trace}. Lift the \(\Q\)-factorial nef output \(W^+\)
of the \(M\)-program to \(g^+:Y^+\to W^+\) by \hyperref[res:s2-birational]{Lemma~\ref*{res:s2-birational}} of \S\ref{main:change}.
For strict transforms \(L^+,D^+\) set
\(\mathcal E=(L^+)^*-L^*\) on the common base field.
Keep the mixed b-part on the total field and strictly transform
the trace on \(Y^+\). In the same principal frame the new adjoint is
\(\lambda(g^+)^*L^+\) by preservation of all prime multiplicities.
Thus over \(eP\) the new discrepancy is
\(\bar A(v)-\lambda e\mathcal E(P)\). It remains generically klt
with effective horizontal trace. Its covering divisor in
Proposition~\ref{main:upper}(2) is \(D^+\). Since
\(K_{W^+}+D^+=\lambda L^+-M^+\) and
\((M^+)^*=\mathbf P(M)\), \eqref{main:U} reads
\[
 \widehat A(P)-\lambda\mathcal E(P)
          \ge b_{\bar A}^g(P)-\lambda\mathcal E(P).
\]
Cancel and use \(A_\Omega\ge0\) to obtain \eqref{main:lower},
completing Proposition~\ref{main:projection}.
\end{proof}

\subsubsection{Order and denominators in a family}

For rational \(H\) write \(R(H)=\sum(1-1/r_Q)Q\), with \(r_Q\)
the reduced coefficient denominator, one at zero. On pseudo-effective
\(\Q\)-Cartier divisors of a Fano type variety \(\mathbf P\) is
homogeneous with
\begin{align*}
 \mathbf P(M_1+M_2)&\ge\mathbf P(M_1)+\mathbf P(M_2),\\
 \mathbf P(M+E)&\ge\mathbf P(M)\quad(E\ge0),\\
 \mathbf P(M+H)&\ge\mathbf P(M)+H^*\quad(H\text{ semiample}).
\end{align*}
Indeed at a prime order its value is minus the least order of a
section function in a sufficiently divisible system divided by
the degree, by the program sign, semiampleness on the output and
equality of sections. Multiply sections or include systems for the
inequalities. Rational principal terms translate it by the same
terms. On finite rational polytopes of pseudo-effective divisors
it is piecewise rational linear on a common determination by finite
geography \hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{§I.2.26}.

\begin{corollary}[Projection of a monotone family]\label{main:family}
In (1) let \(H_X\) be the actual pullback of a \(\Q\)-Cartier \(H_S\)
semiample over \(B\). For rational \(0\le t\le T\)
take markings of discrepancy \(A_t\) on \(X\), b-parts semiample
over \(B\), total adjoints equivalent to \(tH_X\) over \(B\), traces
dominating \(R(H_X)\). Assume \(A_0\) klt and each \(A_t(v)\)
nondecreasing. Write \(H_W\) for the pullback of \(H_S\) on the
rank-one step. For a dimensionally bounded integer \(q>0\) and common
\(\lambda>0\) bounded below in terms of dimension, the projected
family on \(W\) has the same properties with polarization \(qH_W\)
and parameter \(s=\lambda t/q\). Each member satisfies
\eqref{main:lower} relative to the crepant marking on the total field.
\end{corollary}

\begin{proof}
Extracted primes horizontal over \(S\) have zero pullback coefficient
of \(H_X\). Surviving coefficients are unchanged. At \(t=0\) the
effective klt data give klt of the ordinary pair with boundary
\(R(H_Y)\) and pseudo-effectivity of \(-(K_Y+R(H_Y))\) over \(B\).
Run its program. The zero data stay effective and crepant, so the
ordinary transformed pair is lc at the nef end by nef negativity.
Take a bounded principal lc complement for standard coefficients
by \hyperref[BG-assertion-B]{Theorem~B} and §§\hyperref[BG-chap-complements-families-rounding-and-the-nonexceptional-reduction]{I.5.3}--\hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{I.5.4}, the former over
a point. Pull back by the graph sign. Its boundary \(\Omega\)
dominates \(R(H_Y)\). At complement index \(n\), any denominator
larger than \(n\) forces coefficient one in \(\Omega\). Thus for
\(q=\operatorname{lcm}(1,\ldots,n)\) this marking has coefficient
one wherever \(qH_Y\) is nonintegral. Here \(n\) depends only on
total dimension, giving the bounded clearing of \cite[Lemma~B.3]{UC}.

Use this one marking and \(\lambda\) throughout. If \(qH_W\) has
denominator \(r\) at \(Q\), its pullback has denominator
\(r/\gcd(r,m_Q)\). Thus
\(\bar A_t(T_Q)/m_Q\le\gcd(r,m_Q)/(rm_Q)\le1/r\).
Hence \(D_t\ge R(qH_W)\) and \(D_t\) is nonincreasing. For \(t\ge t'\),
\[
 M_t-M_{t'}=\lambda(t-t')H_W+D_{t'}-D_t,\qquad
 \mathbf P(M_t)-\mathbf P(M_{t'})\ge\lambda(t-t')H_W^* .
\]
Projected discrepancies are therefore nondecreasing, with klt zero
member by \eqref{main:lower}. Rescale the parameter as stated.
\end{proof}

Iterate, decreasing total dimension each time. At a final birational
contraction keep the b-part and push traces to \(S\) by the adjoint
identities. Discrepancies are unchanged and each prime of \(S\)
is tested by its strict transform. The same identities and primes
allow a small \(\Q\)-factorialization of \(S\), retaining the
denominator condition up to bounded scaling.

\subsection{Lifting small discriminant values and phases}
\label{main:trait-section}

Write \([z]\in(-1/2,1/2]\) for the signed residue of \(z\in\R\)
modulo one. Signed estimates concern residues tending to zero.

\begin{theorem}[Lifting prime orders with controlled excess]\label{main:trait}
Let \(X\to S\) be a Fano type contraction of relative dimension
\(r\), total dimension at most \(d\), and \(A\) an effective
generalized klt Calabi--Yau marking over \(S\) with rational b-part
semiample over \(S\). For a prime order \(P\) over \(S\) write
\(b(P)=b_A^{X/S}(P)\) and \(v|=e_vP\) for a divisorial lift.
For every \(0<\xi\le1\) there is a prime lift with
\begin{equation}\label{main:trait-excess}
  0\le A(v)-e_v b(P)\le\xi,\qquad
  1\le e_v\le C_d\,\xi^{1-2^r}.
\end{equation}
In particular, for \(0<\eta\le1\),
\begin{equation}\label{main:power-trait}
   A(v)\ge\eta\ \text{for every prime lift}
       \quad\Longrightarrow\quad b(P)\ge\kappa_d\,\eta^{2^r}
\end{equation}
with \(\kappa_d>0\). These two estimates extend to effective generalized
lc Calabi--Yau markings with rational b-nef part. See \hyperref[res:s2-sharp]{Lemma~\ref*{res:s2-sharp}} for sharpness of the exponents.

For the sequential assertions return to generalized klt data with rational b-part semiample over \(S\). Here \(X,S,A,P\) may vary and
\(b_i=b(P_i)\to0\). The prime bound depends only on \(d\).
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item For \(h_i\ge0\) tending to zero there are prime lifts \(v_i\)
with \(A_i(v_i)\to0\) and \(e_{v_i}h_i\to0\). Thus for every
\(\eta>0\) some \(\delta(d,\eta)>0\) ensures a prime lift with
\(A(v)<\eta\) whenever \(b(P)<\delta\).
\item On a subsequence there are prime lifts with
\(e_{v_i}b_i\to0\) and \(A_i(v_i)\le C e_{v_i}b_i\) for one
constant on the subsequence.
\item For real \(h_i\) assume every sequence of prime lifts with
\(A_i(v_i)\to0\) satisfies
\[
             -o(A_i(v_i))\le[e_{v_i}h_i]\le O(A_i(v_i)).
\]
Then \(-o(b_i)\le[qh_i]\le O(b_i)\) for some fixed integer \(q>0\).
One multiplier works for all tests in a prescribed family \(P,h(P)\)
on each term whenever the hypothesis holds for every sequence of
tests with \(b_i\to0\).
\end{enumerate}
All tests include subsequences. In (iii) the hypothesis extends to
integral multiples of prime orders of total discrepancy tending to
zero by multiplying the small residue lifts. In (i), (ii) one may
divide an integral lift by its common multiplicity.\prooflater[proof]{main:trait}
\end{theorem}

\subsubsection{One canonical Mori step}

\proofstep{main:trait}{a}
\begin{sublemma}[One-step excess and comparable lifts]\label{res:s2-excess}
For a step as in Proposition~\ref{ca:one-step} of relative dimension \(a\), take the generalized data of Lemma~\ref{ca:trait-model} with relatively trivial adjoint, nef b-part over the trait, generic klt, effective horizontal trace and \(\alpha=b(P)>0\). The vertical trace may be signed. Then \eqref{main:single-excess} holds for \(0<\xi\le1\), and assertion \textup{(ii)} of Theorem~\ref{main:trait} holds along sequences with \(\alpha\to0\).
\end{sublemma}
\begin{proof}
In this argument we use only generic klt,
effective horizontal trace and \(\alpha=b(P)>0\). Normalize a
minimizer to \((x,1)\) with \(Mx=r\), using \(r\) locally for
the contact vector. Each integral
point \((n,E)\) with \(E>0\) gives an integral lift \(w\) over
\(EP\) with
\begin{equation}\label{main:trait-lip}
                 0<A(w)\le E\alpha+L_d|n-Ex|.
\end{equation}
For relative dimension \(a\) the coordinate count in
Proposition~\ref{ca:one-step} gives
\(\dim\ker M=m-\operatorname{rank}M\le a\). Use
Lemma~\ref{ca:integer}(1) with tolerance \(\xi/(2+2L_d)\)
and divide by the multiplicity to get a prime lift with
\begin{equation}\label{main:single-excess}
   0\le A(v)-e_v\alpha\le\xi/2,\qquad e_v\le J_d\,\xi^{-a},
\end{equation}
where \(J_d\ge1\) is independent of \(\alpha\). This gives
\eqref{main:trait-excess} since \(a+1\le2^a\).
For (ii) apply part (3) of the same lemma with this \(\alpha\).
The bounds are independent of the contact vector \(r\).
\end{proof}

\proofstep{main:trait}{b}
\begin{sublemma}[A uniform multiplier for the signed residue]\label{res:s2-phase}
Under the one-step hypotheses of \hyperref[res:s2-excess]{Lemma~\ref*{res:s2-excess}}, let \(\alpha_i\to0^+\) and impose the sign hypothesis of Theorem~\ref{main:trait}\textup{(iii)} on every sequence of prime lifts of discrepancy tending to zero, including subsequences. A fixed positive integer multiplier gives both signed estimates in \textup{(iii)}, uniformly for the indicated families of tests.
\end{sublemma}
\begin{proof}
Add a phase as in \cite[Appendix~A]{UC}. Fix \(M\)
along a subsequence, \(V=\ker M\), \(\Lambda=V\cap\Z^m\).
A maximal minor gives particular solutions \(x_{*,i}\) of common
denominator \(l\). For \(u_i=l(x_i-x_{*,i},h_i)\) in
\((V\times\R)/(\Lambda\times\Z)\), pass diagonally so each character
ratio \([\chi(u_i)]/(l\alpha_i)\) converges or diverges in absolute
value. Finite limits on the corresponding subgroup \(G\) are additive,
hence evaluations at \(u_*=(v_*,z_*)\in V\times\R\).

Sample positive integers \(j\) uniformly with \(s=jl\alpha_i\) in
fixed \([a,b]\subset(0,\infty)\), \(a<b\). The classes of
\(j(u_i-l\alpha_i u_*)\) converge in law to Haar measure on \(G^\perp\).
Residual frequency \(o(\alpha_i)\) on \(G\) gives Fourier limit one.
Elsewhere frequency distance divided by \(\alpha_i\) diverges, giving
limit zero by geometric sums. Apply trigonometric approximation.

If the Lie algebra of \(G^\perp\) has a vector with nonzero last
coordinate, take its sign to make that coordinate \(-c<0\).
Approximate its class times \(\xi>0\) to \(o(\xi)\) with
\(s\in[a,2a]\), \(a=o(\xi)\). Use convergence first for fixed
targets, intervals and accuracies, then diagonalize as \(\xi\to0^+\).
Put \(E=jl\). Adding \(Ex_{*,i}\) to the kernel lattice approximant
gives integral \(n\) with \(Mn=Er_i\) and \(|n-Ex_i|=O(\xi)\).
Since \(Ex_i\ge0\), eventually \(n\ge0\). The last coordinate gives
\([Eh_i]=-c\xi+o(\xi)\), yet \(A(w)=O(\xi)\) by
\eqref{main:trait-lip}, contradicting the lower sign. Thus the
projection of \(G^\perp\) to the last circle is finite, equivalently
\((0,q_0)\in G\) for some integer \(q_0>0\), also by Smith normal form.

Next approximate zero in \(G^\perp\) to \(o(a)\) on intervals
\([a,2a]\) decreasing slowly to zero. Now \(A(w)=O(s)\) and
\([Eh_i]=s z_*+o(s)\), forcing \(z_*\ge0\). The limit for
\((0,q_0)\) gives
\([q_0l h_i]=q_0 l\alpha_i z_*+o(\alpha_i)\), proving both signed
estimates on a further subsequence of every subsequence.

For uniformity, if no multiplier gave a uniform size bound at small
\(b\), choose successively late tests with \(b_i<1/i\) and
\(\operatorname{dist}(i!h_i,\Z)>i!\,i\,b_i\). Any fixed multiplier
on a further subsequence contradicts this by divisibility. For a
multiplier giving the size bound, a negative ratio bounded away
from zero along a subsequence contradicts the signed subsequence
conclusion at a common multiple. Both lifts there agree since
both sizes tend to zero.
\end{proof}

\subsubsection{Reduction over a trait}

\begin{proof}[Proof of Theorem~\ref{main:trait}]\phantomsection\label{prf:main:trait}
Localize on a model displaying \(P\). Allow vertically signed
markings in the induction, requiring horizontal klt and effectivity,
\(b(P)>0\) and b-part semiample over the trait. The actual generic
fibre has Fano type. Take a small \(\Q\)-factorialization if needed.
Put \(e_P(v)=v(t)\) for uniformizer \(t\). Lemma~\ref{ca:trait-model}
retains one minimizer \(T\) as sole special component, with adjusted
\(A^\circ=A-b(P)e_P\) effective lc and horizontally klt. Generic
prime data and total principal identity persist. On a common
determination semiampleness persists over the trait, initially
by pulling back a system generated over an affine open of \(S\).

In relative dimension zero the fields coincide and the claims
follow immediately. Otherwise use the Mori step of
Proposition~\ref{main:projection} over the trait, extracting only
horizontal bare orders. The adjusted marking stays effective and
crepant. Since only \(T\) can cover the closed point, it survives.
Write \(g:Y\to W\) for this step. By prime correspondence \(W\)
has a unique special prime \(Q\), covered by \(T\).
Choose a bounded effective ordinary lc marking \(\Omega\) over the
trait retaining \(T\) by Lemma~\ref{ca:retain}. Apply
Proposition~\ref{main:projection}(2) to \(A^\circ\) with \(L=0\).
Then \(\widehat A^\circ\) is effective lc and horizontally klt over
the trait by \eqref{main:lower}, with zero discrepancy at \(Q\)
by \eqref{main:upper-trace}. Hence
\(A_W'=\widehat A^\circ+\lambda b(P)e_P\) has minimum exactly
\(\lambda b(P)\). This marking is admissible for induction, possibly
signed at \(Q\). For every order \(V\) over \(W\) vertical over
the trait,
\begin{equation}\label{main:trait-transfer}
           e_P(V)b(P)\le b_A^g(V)\le A_W'(V)/\lambda .
\end{equation}
Use the definition of \(b(P)\) on the left and restore the base term
in \eqref{main:lower} on the right. All fields are unchanged.
Return now to \(r=\dim X-\dim S\).

For \eqref{main:trait-excess}, take the prime itself when \(r=0\).
For a Mori step of relative dimension \(a>0\) apply induction to
\(A_W'\) in relative dimension \(r-a\) with tolerance
\(\zeta=\lambda\xi^{a+1}/(2J_d)\). This gives \(V\) with
\[
 b_A^g(V)-e_P(V)b(P)
 \le\frac{A_W'(V)-e_P(V)\lambda b(P)}{\lambda}\le\zeta/\lambda,
 \qquad e_P(V)\le C\zeta^{1-2^{r-a}} .
\]
Use \eqref{main:single-excess} of \hyperref[res:s2-excess]{Lemma~\ref*{res:s2-excess}} over \(V\) with \(\alpha=b_A^g(V)\).
For \(v|=jV\) we have \(j\le J_d\xi^{-a}\), so
\[
 A(v)-j e_P(V)b(P)\le\xi/2+j\zeta/\lambda\le\xi,\qquad
 j e_P(V)\le C'\xi^{1-(a+1)2^{r-a}}\le C'\xi^{1-2^r}.
\]
The dimensional lower bound for \(\lambda\) and at most \(d\)
steps give dimensional constants in \eqref{main:trait-excess}.
Taking \(\xi=\eta/2\) gives \eqref{main:power-trait} with
\(\kappa_d=2^{-2^d}/C_d\). Taking \(\xi_i\to0\) so slowly that
\((b_i+h_i)\xi_i^{1-2^d}\to0\) gives (i).

For (ii) take inductive lifts with
\(A_{W_i}'(V_i)\le C e_P(V_i)\lambda b(P_i)\) and
\(e_P(V_i)b(P_i)\to0\). The bounds in \eqref{main:trait-transfer}
are now comparable up to a fixed factor. Apply \hyperref[res:s2-excess]{Lemma~\ref*{res:s2-excess}}
and multiply multiplicities. For (iii) apply the signed
result of \hyperref[res:s2-phase]{Lemma~\ref*{res:s2-phase}} with phase \(e_P(V_i)h_i\) over all \(V_i\) with
\(A_{W_i}'(V_i)\to0\). Uniformity of the multiplier and
\eqref{main:trait-transfer} give the signed hypothesis for
\(A_{W_i}'\). Induction gives a further fixed multiplier at the
original trait.

For \eqref{main:trait-excess} with lc and b-nef data take a small
\(\Q\)-factorialization near the image of \(P\). Mix in effective
generalized klt Calabi--Yau data as in Lemma~\ref{ca:retain}
with small positive rational weight \(s\) and b-part ample on a
determination of the original part. The mixed \(A_s\) has ample
b-part there. On a common marked resolution over the trait,
\(b_s(P)\to b(P)\) by taking minima over finitely many vertical
components. For each \(s\) one satisfies \eqref{main:trait-excess}.
Indeed lift excess is the nonnegative reduced SNC discrepancy plus
component excesses with nonnegative integral weights. A contributing
vertical component has no greater excess or multiplicity. Fix it on
a subsequence and let \(s\to0\), proving Theorem~\ref{main:trait}.
\end{proof}

\subsubsection{Sharpness of the powers}\label{main:sharp}

\proofstep{main:trait}{c}
\begin{sublemma}[Sharpness on a toric contraction]\label{res:s2-sharp}
Both powers in \eqref{main:trait-excess} and \eqref{main:power-trait}
are sharp even for toric contractions over the affine line.
\end{sublemma}
\begin{proof}
Use the fan of \cite[Example~1.4]{CT}, writing \(e_i\)
in the \(i\)-th horizontal ray. Over an algebraically closed field
of any characteristic fix \(r\ge1\) and an integer \(q\ge2\).
Telescoping gives
\[
 u_1=q,\qquad u_{i+1}=u_i(u_i+1),\qquad U=u_{r+1},\qquad
 \sum_{i=1}^r\frac1{1+u_i}=\frac1q-\frac1U .
\]
In \(\Z^{r+1}\) put \(h=e_1+\cdots+e_r\) and take the primitive rays
\[
 v_0=-h,\qquad v_i=(1+u_i)e_i-qh\quad(1\le i\le r),\qquad
 w=(U-1)e_{r+1}-qh .
\]
Indeed \(q\mid u_i\) and \(v_1=e_1\) if \(r=1\). The sum gives
independence of \(v_1,\ldots,v_r\) and
\(\sum_{i=1}^r Uv_i/(1+u_i)+qv_0=0\).
The simplicial fan with maximal cones spanned by \(w\) and any
\(r\) horizontal rays has support \(\R^r\times\R_{\ge0}\).
The last coordinate gives a proper contraction \(f:X\to\A^1\)
by toric properness and the regular characters on this support.
On each maximal cone the rational character taking value \(-1\)
on its rays is positive on the omitted ray by the relation.
After clearing denominators, the corresponding anticanonical
sections have the affine charts as nonvanishing loci. Thus
\(-K_X\) is relatively ample and \(f\) projective.

A prime order centred on \(X\) evaluates characters by an integral
vector \((x,y)=\sum_{i=0}^r\lambda_i v_i+\mu w\) in a chart cone
at the centre. Take nonnegative coefficients, zero at the omitted
ray. Bare discrepancy is at least \(\sum_{i=0}^r\lambda_i+\mu\)
since torus log volume has at worst a simple pole and the support
function of \(-K_X\) takes value one on the rays. For discrepancy
below \(1/q\) we have \(x_i>-1\), hence \(x_i\ge0\). With
\(L=\sum_{i=1}^r\lambda_i+\mu\),
\[
 0\le\sum_i\frac{x_i}{1+u_i}
      =\frac{qL}{U}-\mu-\lambda_0\left(\frac1q-\frac1U\right)
      <\frac1U-\mu .
\]
Thus \(y=(U-1)\mu=0\), and \(x_i=0\) since \(1/(1+u_i)\ge1/U\).
The centre lies in the smooth torus, a contradiction. Hence \(X\)
is \(1/q\)-lc.

Take zero trace and b-part \((-K_X)^*\), giving \(A=A_X\).
Over the origin \(P\) the multiplicity is \(y\) and \(A\ge\mu\)
with equality on \(w\). Thus
\(b(P)=1/(U-1)\asymp_r q^{-2^r}\). For \(\xi=1/(2q)\) in
\eqref{main:trait-excess} every lift attaining this tolerance has
\(e_v\ge(U-1)/(2q)\), proving both assertions.
\end{proof}

\subsection{Displaying selected orders on the base}\label{main:display-sec}

\begin{lemma}[Displaying chosen covering primes]\label{main:display}
Let \(X\to W\to B\) be contractions with \(X\) \(\Q\)-factorial
of Fano type over \(B\). Choose a covering prime on \(X\) for
each prime of \(W\). Prescribe also finitely many distinct exceptional
prime orders \(P_j\) over \(W\) and prime orders \(T_j\) over \(X\)
restricting to positive multiples of \(P_j\). Assume the exceptional
\(T_j\) over \(X\) admit a simultaneous extraction with no other
exceptional primes on a \(\Q\)-factorial model of Fano type over \(B\).

Locally on \(B\) there are \(\Q\)-factorial models \(W',X'\) of
Fano type over \(B\), with \(W'\to W\) extracting exactly the
\(P_j\), \(X'\) obtained from the given extraction by birational
contractions over \(W\), and \(X'\to W'\) a contraction. Each prime
of \(W'\) has its chosen unique covering prime, and no prime on
\(X'\) maps into codimension at least two.
\end{lemma}

\begin{proof}
The point case is immediate. Work over \(W\) after extraction.
Geometric generic integrality \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7} gives a dense
flat open with geometrically integral fibres. By dimension and
the fibre at each prime, all unwanted primes are among the finitely
many divisorial components of the complement upstairs. Run the
program of their sum. Divisible multiples push to \(\cO_W\)
by generic-fibre constancy and regularity at each base prime
tested on its chosen lift. Thus the sum disappears at the semiample
end with no other prime contracted, as in \S\ref{main:change}.

Display \(P_j\) on a smooth high model \(W_0\to W\) with relatively
very ample \(H\). On the remaining total space give the chosen lift
of each original or selected prime \(R\) coefficient \(m_RH(R)\),
using its multiplicity and the coefficient on \(W_0\). The resulting
vertical \(J\) has finite support. Generic-fibre and vertical tests
identify sections of multiples over \(W\) with base functions
satisfying the corresponding inequalities at \(R\). These include
sections of the same multiples of \(H\), giving pseudo-effectivity.
Run the \(J\)-program over \(W\), retaining Fano type over \(B\).

The semiample base \(W_1\) is birational to \(W\) by these inclusions.
In a common divisible degree giving both relative embeddings, locally
choose an old section of the multiple of \(H\) nonvanishing at
\(\eta_{P_j}\) in the divisor frame. Dividing new sections by it
gives nonnegative order at \(P_j\) by construction. Thus its chart
on \(W_1\) contains the centre by the valuative criterion. This
centre is divisorial, since by the old embedding the old ratios
and functions at the base centre give residues of transcendence
degree \(\dim W-1\) over the ground field.

Conversely every prime of \(W_1\) has a covering prime upstairs.
Only the prescribed vertical orders are available, so precisely the
required primes occur, each with its unique lift. None remains over
higher codimension. Proposition~\ref{main:projection}(1) gives Fano
type of \(W_1\) over \(B\). Lift a small \(\Q\)-factorialization
if needed by the last procedure of \S\ref{main:change}, preserving
all prime correspondences.
\end{proof}

For an effective generalized Calabi--Yau over \(W\) with selected
new discrepancies below one and b-part semiample over \(B\), check
extraction of Fano type over \(B\). Here either \(W=B\) or a second
effective Calabi--Yau over \(B\) has the selected orders as zero
places, so Lemma~\ref{ca:retain} applies.

\begin{corollary}[Changing one vertical prime]\label{main:vertical-change}
Let \(g:Y\to Z\) be a prepared rank-one step over \(B\) as in
Proposition~\ref{main:projection}. Suppose a prime order \(T\)
restricts to \(m_QQ\), \(m_Q>0\), and if exceptional admits
extraction alone on a \(\Q\)-factorial Fano type model over \(B\).
Birational contractions from that extraction give another such
step \(g':Y'\to Z'\) with the same generic fibre, \(Z'\to Z\)
displaying \(Q\), and \(T\) the unique prime over \(Q\). All
original covering primes away from \(Q\) persist. If \(Q\) is on
\(Z\), then \(Z'=Z\). Otherwise \(Q\) is the sole exceptional prime
on \(Z'\).
\end{corollary}

\begin{proof}
Extract \(T\) if necessary and apply Lemma~\ref{main:display}
over \(Z\) to that model, prescribing \(Q\) if exceptional and
choosing \(T\) above it. For \(Q\) on \(Z\) put \(T\) in the
ordinary list. Then \(Z'\to Z\) is small, hence an isomorphism by
\(\Q\)-factoriality of \(Z\).

The extraction is small on the generic fibre \(F\), which is
\(\Q\)-factorial by localization. A projective small morphism to
a \(\Q\)-factorial target is an isomorphism by pushing forward a
relatively ample divisor and pulling back. All subsequent objectives
over \(Z\) are vertical. Thus the canonical actual generic fibre
is unchanged. To check rank, extend the generic restriction of
a \(\Q\)-Cartier \(D'\) on \(Y'\) by closure to a \(\Q\)-Cartier
\(D\) on \(Y\). Rank one gives \(D\equiv_Z cK_Y\) for rational
\(c\), hence \(D\sim_{\Q,Z}cK_Y\) by Fano type numerical descent.
So \(D'-cK_{Y'}\) is vertical up to a rational principal divisor.
Every vertical divisor pulls back by uniqueness of covering primes
and \(\Q\)-factoriality of \(Z'\). This proves rank one. Relatively
ample \(D'\) gives \(c<0\) on \(F\), hence relative ampleness of
\(-K_{Y'}\).
\end{proof}

\subsection{Descending selected zero orders}\label{main:zero-section}

For first variation with arbitrary rational indices allow separate
markings bounded uniformly on unselected orders. Take contractions
\(Y\to S\to B\) with \(Y\) \(\Q\)-factorial of Fano type over \(B\).
Use an actual field with \(B\) a point, or a germ of \(B\) containing
the centres. Neighbourhoods may depend on finite lists of markings.
A program's semiample b-part commutes with restriction by local
equality of divisible systems with the generated output.

Let \(\mathcal S_Y\) be a set of primitive prime orders over \(Y\),
testing membership of multiples by the primitive order. For a
subfield given by a contraction let \(\mathcal S_Z\) consist of the
nontrivial restrictions made primitive. This is well defined by
\S\ref{main:conventions} and transitive.

Fix \(\gamma>0\). Suppose each \(T\in\mathcal S_Y\) admits an
effective generalized lc Calabi--Yau marking over \(B\) of
discrepancy \(c_T\) with rational b-part semiample over \(B\) and
\begin{equation}\label{main:chosen-zero}
 c_T(T)=0,\qquad c_T(v)\ge\gamma
    \quad\text{for every primitive }v\notin\mathcal S_Y .
\end{equation}
For instance the zero places of one such marking with discrepancies
in \(\frac1n\Z\) satisfy this with \(\gamma=1/n\). The individual
rational markings in \eqref{main:chosen-zero} need no common
determination.

\begin{lemma}[Descent of selected zero orders in one step]\label{main:zero-step}
For a prepared rank-one step \(g:Y\to Z\) over \(B\) as in
Proposition~\ref{main:projection}, condition \eqref{main:chosen-zero}
passes to \(\mathcal S_Z\) on \(Z\) with positive bound depending
only on \(\gamma\) and total dimension. The prime cutoff depends
only on total dimension.
\end{lemma}

\begin{proof}
Fix \(Q\in\mathcal S_Z\) and \(T\in\mathcal S_Y\) over \(m_QQ\),
\(m_Q>0\). Extract \(T\) alone if exceptional by Lemma~\ref{ca:retain}
for \(c_T\). Corollary~\ref{main:vertical-change} gives
\(g':Y'\to Z'\) with \(T\) the unique prime over \(Q\).
The only possible new prime has discrepancy zero, so \(c_T\)
remains effective, with semiample b-part and crepancy by the
relative principal identity.

On \(Y'\) choose an effective ordinary lc Calabi--Yau \(\Omega\)
over \(B\) of dimensionally bounded principal index retaining \(T\)
by Lemma~\ref{ca:retain}. Complete a log Fano witness to an effective
klt Calabi--Yau \(\Pi\) by Lemma~\ref{main:dilution}. For rational
\(0<s\le1\) put \(c_s=(1-s)c_T+sA_\Pi\). Apply
Proposition~\ref{main:projection}(2) to \(g',c_s,\Omega\) with
\(L=0\) in relative principal frames and \(\lambda\) independent
of \(s\). Fix an affine
neighbourhood carrying the step, all three markings, their principal
identities and generation on their determinations. This works for
every \(s\) since ordinary replacement in \S\ref{main:projection-section}
uses a generated multiple there and tests klt only on the generic
fibre. The covering divisor \(D_s\) varies linearly on finite
support, so \(M_s=-K_{Z'}-D_s\) is pseudo-effective over \(B\)
also at zero by closedness.

For the endpoint use only the \(M_0\)-program. Denote strict
transforms on its \(\Q\)-factorial semiample model \(Z^+\) by
\(M_s^+\). Since it extracts no primes, the program sign on \(Z'\)
gives \(\mathbf P(M_s)_{Z^+}\le M_s^+\). By negativity for a b-nef
part on \(Z^+\), order by order,
\[
 \mathbf P(M_s)\le(\mathbf P(M_s)_{Z^+})^*
            \le(M_s^+)^*\longrightarrow\mathbf P(M_0),
\]
the last term before the limit being affine in \(s\). The marking
with zero total adjoint and b-part \(\mathbf P(M_0)\) has effective
trace at least \(D_0\) and discrepancy \(c_Q\) at least the limsup
of projected discrepancies. These are at least
\(\lambda(1-s)b_{c_T}^{g'}(R)\) by \eqref{main:lower} at every
prime order \(R\). Since \(D_0(Q)=1\),
\begin{equation}\label{main:zero-limit}
         c_Q(R)\ge\lambda b_{c_T}^{g'}(R)\ge0,\qquad c_Q(Q)=0 .
\end{equation}
Push the trace to \(Z\) with unchanged b-part. The total adjoint
remains zero in the same frame, preserving discrepancies and
effectivity.

For \(R\notin\mathcal S_Z\) all prime lifts lie outside
\(\mathcal S_Y\), so \(c_s(v)\ge\gamma/2\) for \(0<s\le1/2\).
Corollary~\ref{ca:one-step-gap} uses only such orders by positivity
of the last coordinate. For \(L_d\xi<\gamma/4\) it gives
\(b_{c_s}^{g'}(R)\ge\gamma/(4J(d,\xi))\). Thus \eqref{main:lower}
and the limsup give \(c_Q(R)\ge\lambda\gamma/(4J(d,\xi))\)
uniformly in \(Q\).
\end{proof}

\begin{proposition}[Descent of zero orders under a contraction]\label{main:zero-descent}
Let \(X\to S\to B\) be contractions with \(X\) of Fano type over
\(B\). For an effective generalized lc Calabi--Yau over \(B\) with
rational b-part semiample over \(B\) and positive primitive
discrepancies at least \(\gamma>0\), give \(S\) the restrictions
of its zero orders. Then \eqref{main:chosen-zero} holds on \(S\)
for this set with gap depending only on total dimension and
\(\gamma\). Each nontrivial restriction is thus a zero order of an
effective generalized lc Calabi--Yau over \(B\) on \(S\) with
semiample rational b-part.
\end{proposition}

\begin{proof}
Start with a small \(\Q\)-factorialization. In positive relative
dimension over \(S\), prepare one canonical generic Mori step for
all \(c_T\) by Proposition~\ref{main:projection}(1). Each additional
extracted prime has bare discrepancy below one, giving effectivity
by nef negativity as in \S\ref{main:conventions}. The program
extracts no primes and the relative Calabi--Yau identity preserves
discrepancies on the field. Apply Lemma~\ref{main:zero-step}
and continue in smaller total dimension. At the final birational
contraction to \(S\) push each trace, keeping its b-part, total
adjoint identity and orders. The initial relative dimension bounds
the number of rank-one steps.
\end{proof}

\subsection{First variation at a zero discriminant}\label{ca:variation-section}

For field saturation we bound the error from separate markings
in \eqref{main:chosen-zero} and control each step by one klt marking,
following \cite[Lemma~A.3, p.~10 and pp.~23--25]{UC}.

\begin{proposition}[First variation at a zero of the discriminant]\label{ca:variation}
Let \(f:X\to W\) be a Fano type contraction with \(\Q\)-factorial
klt base. Use actual fields and total dimension bound \(d\). Let
\(a,A\) be discrepancies of effective generalized Calabi--Yau
markings over \(W\) with rational b-parts semiample over \(W\).
Assume \(a\) lc with all positive primitive discrepancies at least
\(\gamma>0\), and \(A\) klt. At a prime order \(P\) over \(W\)
with \(b_a^f(P)=0\), put
\[
 m_{a,A}(P)=\min_{\substack{v|_{k(W)}=eP,\ e>0\\a(v)=0}} A(v)/e .
\]
For a constant \(C(d,\gamma)\),
\begin{equation}\label{ca:variation-bound}
                    m_{a,A}(P)\le C(d,\gamma)A_W(P).
\end{equation}
The prime cutoff depends only on \(d\).\prooflater[proof]{ca:variation}
\end{proposition}

On a common resolution with the special fibre over the trait of
\(P\), a zero lift has zero reduced SNC excess and uses only
\(a=0\) components, some vertical. Weighting discrepancies and
multiplicities gives attainment on a vertical component.
At intermediate fields we use infima.

\subsubsection{Variation on one Mori step}

Let \(g:Y\to Z\) be a prepared step over the germ on \(W\) as in
Lemma~\ref{main:zero-step}. Assume \eqref{main:chosen-zero} for
\(\mathcal S_Y\) with gap \(\gamma\), and take \(A\) klt as in
the proposition on \(Y\). For \(Q\in\mathcal S_Z\) set
\[
           m(Q)=\inf_{\substack{v\in\mathcal S_Y\\v|=eQ,\ e>0}}
                               A(v)/e .
\]
This is finite and at least \(b_A^g(Q)>0\). Choose a lift \(T\)
in this set with \(A(T)/e_T<m(Q)+\tfrac14\min\{1,m(Q)\}\)
and take \(c_T\) from \eqref{main:chosen-zero}.

\begin{lemma}[A lower bound in a small chamber]\label{ca:chamber}
For all sufficiently small rational \(\theta>0\) depending only
on \(d,\gamma\),
\[
           b_{(1-\theta)c_T+\theta A}^g(Q)\ge\theta m(Q)/2 .
\]
\end{lemma}

\begin{proof}
Failure gives a sequence with \(\theta_i\to0^+\). Put
\(m_i=m(Q_i)\), \(h_i=\min(1,m_i)\), and for \(v|=eQ_i\) write
\(x=c_{T_i}(v)/e,\ y=A(v)/e\). We find \(0<t_i\le\theta_i\)
and primes minimizing \((1-t_i)x+t_i y\) with
\begin{equation}\label{ca:tilt-deficit}
             0<x_i\to0,\qquad (m_i-y_i)/x_i\to+\infty .
\end{equation}
Choose rational \(u_i\in[h_i\sqrt{\theta_i}/2,h_i\sqrt{\theta_i}]\).
Finitely many vertical components of a common resolution over the
trait compute the entire lower envelope. At \(\theta_i\) a minimizer
has \(y<m_i/2\), so \(x>0\) since \(x=0\) forces membership in
\(\mathcal S_Y\). For \(x\le u_i\) this gives \eqref{ca:tilt-deficit}.

Otherwise take the first parameter \(t_i\) with a minimizing
component of \(x\ge u_i\). It is rational and positive by finiteness
and minimum zero at zero. Closedness of the intervals of minimality
gives a simultaneous minimizer with \(x\le u_i\).
Interpolate if necessary by Lemma~\ref{ca:trait-model} for the klt
mixture with second discrepancy \(c_{T_i}\) to obtain \(x_i=u_i\).
Comparison with \(T_i\) gives
\[
                  y_i\le m_i+h_i/4-\frac{1-t_i}{t_i}x_i .
\]
Since \(h_i/x_i\le2/\sqrt{\theta_i}\) this gives
\eqref{ca:tilt-deficit} again.

At this minimizer normalized to \((z_i,1)\),
Proposition~\ref{ca:one-step} gives a common Lipschitz bound \(L\)
on slices independent of indices. Fix the cone matrix along a
subsequence. Lemma~\ref{ca:integer}(3) with \(x_i\) gives integral
\((n_i,E_i)\), \(E_i>0\), \(E_i x_i\to0\),
\(|n_i-E_i z_i|\le C_* E_i x_i\) on a further subsequence.
The corresponding integral multiple \(w_i\) of a prime satisfies
\[
 c_{T_i}(w_i)\le(1+LC_*)E_i x_i\to0,\qquad
 A(w_i)/E_i\le y_i+LC_*x_i<m_i .
\]
The first forces its primitive order into \(\mathcal S_Y\) by
\eqref{main:chosen-zero}, even if it is positive for \(c_{T_i}\).
The second contradicts the definition of \(m_i\).
\end{proof}

\subsubsection{One klt marking for all selected orders}

\begin{lemma}[One marking for all selected orders]\label{main:one-direction}
In this setting a single effective generalized klt Calabi--Yau
marking \(A'\) on \(Z\) over \(W\) with semiample rational b-part
satisfies \(A'(Q)\ge c\,m(Q)\) for every \(Q\in\mathcal S_Z\)
and some \(c=c(d,\gamma)>0\).
\end{lemma}

\begin{proof}
On the original \(Y\to Z\) fix \(\theta\) as in
Lemma~\ref{ca:chamber} and an effective ordinary lc Calabi--Yau
\(\Omega\) on \(Y\) over \(W\) of dimensionally bounded principal
index by Lemma~\ref{ca:retain} without prescribed place.
Write \(T_R\) for the unique prime over a prime \(R\) of \(Z\),
of multiplicity \(m_R\). For each \(Q\) project
\(B_T=(1-\theta)c_T+\theta A\) by
Proposition~\ref{main:projection}(2) with this \(\Omega\), hence
fixed \(\lambda>0\), and \(L=0\). For its covering divisor \(D_T\)
put \(M_T=-K_Z-D_T\). In a fixed canonical frame at every prime
order \(R'\),
\[
      \widehat B_T(R')=\nu_{\log,R'}(\omega_Z)+\mathbf P(M_T)(R')
                     \ge\lambda b_{B_T}^g(R').
\]
Thus \(\widehat B_T\) is klt with
\(\widehat B_T(Q)\ge\lambda\theta m(Q)/2\).

To remove dependence on \(T\) define on the actual primes of \(Z\)
\[
 D_{\min}(R)=1-
   \frac{\lambda((1-\theta)+\theta A(T_R))
                         +(1-\lambda)A_\Omega(T_R)}{m_R}.
\]
Support is finite by finite traces and almost all \(m_R=1\).
Effective traces give \(0\le D_{\min}\le D_T\) since
\(c_T(T_R)\le1\), likewise for projecting \(A\) alone with \(\Omega\)
since \(A(T_R)\le1\). Thus \(M_{\max}=-K_Z-D_{\min}\) is
pseudo-effective over \(W\), with
\(\mathbf P(M_{\max})\ge\mathbf P(M_T)\) by monotonicity.
Use zero adjoint and b-part \(\mathbf P(M_{\max})\) for \(A'\).
Its trace dominates \(D_{\min}\) by the program sign and its
discrepancy dominates both the projection of \(A\) and every
\(\widehat B_T\), giving klt and \(c=\lambda\theta/2\).
On a germ projecting \(A\) alone gives pseudo-effectivity on one
open. Restrict for each \(T\) without changing orders on the germ.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ca:variation}]\phantomsection\label{prf:ca:variation}
Work at the germ of the centre of \(P\) on \(W\), starting with
\(\mathcal S_X=\{a=0\}\). By attainment of the threshold \(P\) is
a restriction from this set. As in Proposition~\ref{main:zero-descent}
take a small \(\Q\)-factorialization and in positive relative
dimension prepare a Mori step over \(W\). Bare discrepancy comparison
gives effectivity and crepancy also for \(A\). The selected orders
on the total field are unchanged.

At each step \(g:Y\to Z\), Lemma~\ref{main:zero-step} gives
\eqref{main:chosen-zero} on the next set. Take \(A'\) from
Lemma~\ref{main:one-direction}. Positive restriction multiplicities
multiply, so
\[
 \inf_{\substack{v\in\mathcal S_Y\\v|=eP}} A(v)/e
    =\inf_{\substack{Q\in\mathcal S_Z\\Q|=lP}} m(Q)/l
    \le c^{-1}\inf_{\substack{Q\in\mathcal S_Z\\Q|=lP}} A'(Q)/l .
\]
The gap and comparison factor depend only on dimension and the old
gap. At the final birational contraction push the klt marking to
\(W\), keeping its b-part and total adjoint identity. Its trace is
effective and nef negativity on the \(\Q\)-factorial base bounds
its discrepancy at \(P\) by \(A_W(P)\). Multiply losses over at most
\(d\) steps to obtain \eqref{ca:variation-bound}.
\end{proof}

\clearpage
\section{Fields of sections and orders of rational functions}\label{BG-chap-klt-fields}\label{rev:II3}\markright{II.3\enspace Fields of sections}

\subsection{Comparison of moving discrepancies}\label{ca:comparison}

For compactified cones and fibres of divisor systems we follow
the parameter calculations of \cite[Lemma~A.1 and Appendix~B.1]{UC},
using Proposition~\ref{main:projection} with a prescribed prime
and two possible models over it. For principalization we use
Theorem~\ref{main:trait}(ii) directly.

\subsubsection{The comparison theorem}

Under the actual-field convention of Section~\ref{ca:mori}, fix
a total dimension bound \(d\). Take a sequence of projective
Fano type varieties with constant field equal to the actual ground
field. Let \(A_t\) be discrepancies of effective generalized
Calabi--Yau markings with semiample rational b-parts, allowing
trace coefficients above one. The rational parameter ranges over
\([0,L_i]\) or \([-L_i,L_i]\), \(L_i\to\infty\).
For each member the markings are continuous rational piecewise
affine on a finite subdivision with common determination.
Assume \(A_t(v)\) concave in \(t\) at every prime order and
\(A_0\) klt. All sequential hypotheses hold on every subsequence,
and prime orders are actual and primitive.

\begin{theorem}[Persistence of klt on bounded parameter intervals]\label{ca:two-sided}
Assume either condition below.
\begin{enumerate}
\item On one-sided intervals \(A_t(v)\) is nonincreasing and
\(A_t(v_i)/A_0(v_i)\to1\) for each fixed \(t\ge0\) whenever
\(A_0(v_i)\to0\).
\item On two-sided intervals, for some fixed \(\delta>0\) the
same convergence holds for every fixed signed \(t\) whenever
\(A_0(v_i)<\delta\).
\end{enumerate}
On each fixed bounded parameter range the markings are eventually
klt. The lower bound on \(p\) depends only on \(d\).
\end{theorem}

\begin{proof}
Homogeneity extends the ratio tests to integral multiples meeting
the same discrepancy bounds. We may shorten to more slowly growing
intervals by diagonal choice. By concavity klt at rational endpoints
suffices on bounded intervals.

Induct on dimension over the actual field. The point case is empty.
Otherwise take the rank-one Mori step of
Proposition~\ref{main:projection}. After small \(\Q\)-factorialization
extract exceptional bare orders of discrepancy below one and run a
canonical program. Nef negativity bounds all discrepancies at the
extractions by the bare ones, preserving effective traces. The
total log identities preserve discrepancies. The resulting
\(g:Y\to W\) satisfies Lemma~\ref{ca:arithmetic}. Once generically
klt over \(W\), write \(b_t^g(P)=\min_{v|_{k(W)}=eP,\ e>0}A_t(v)/e\)
for the threshold above a prime order \(P\) over \(W\).

\smallskip\noindent\emph{Horizontal orders.}
If generic klt fails in bounded range, reflect if needed and take
a first threshold \(0<t_*\le t_0\), rational by resolution and the
finite subdivision. Take a horizontal zero place with vector \(w\)
on the orthant of Proposition~\ref{ca:one-step}. For
\(u=w/A_0(w)\) and arbitrarily large fixed rational \(L\),
concavity gives \(A_L(u)\le1-L/t_0\). The common Lipschitz
constant \(C\) there implies \(\|u\|\to\infty\).
Lemma~\ref{ca:integer}(2) gives nonzero integral \(n_i\) with
\[
 A_0(n_i)\le (1+CC_*)s_i,\qquad
 A_L(n_i)\le(1-L/t_0+CC_*)s_i ,
 \qquad s_i\to0^+ .
\]
For \(L\) large after fixing \(C_*\), the second value is negative,
contradicting either ratio test. Trim the growing interval to retain
generic klt throughout.

\proofstep{ca:two-sided}{a}
\begin{sublemma}[Positivity of small vertical thresholds]\label{res:s3-vertical}
Under the hypotheses of Theorem~\ref{ca:two-sided}, take the rank-one step \(g:Y\to W\) above with the intervals trimmed for klt over the generic point of \(W\). For prime orders \(P_i\) over \(W\), \(b_t^g(P_i)\) is eventually positive throughout each bounded parameter range
if \(b_0^g(P_i)\to0\) in (1), or \(b_0^g(P_i)<\delta_1\) in (2)
for sufficiently small fixed rational \(\delta_1(d,\delta)>0\).
\end{sublemma}
\begin{proof}
Suppress \(g,P_i\). The minima are concave as infima of concave
functions and finite piecewise affine by resolution on the generic
trait. If nonpositive within \(|t|\le t_0\), follow one sign to the
first \(b_t=b_0/2\), keeping \(b_s\le2b_0\) along the segment.
This follows from monotonicity in (1). In (2), if some intermediate
\(b_s>2b_0\), concavity gives \(b_{-s}<0\) with all values on
the opposite segment at most \(b_0\), so switch signs.

Choose rational \(c\) between \(\sqrt{b_0}\) and \(2\sqrt{b_0}\)
in (1), and \(c=8\delta_1\) in (2). At some parameter \(p_*\)
on the segment a minimizer \(v\) satisfies
\begin{equation}\label{ca:drop}
 0<\alpha=A_0(v)/e\le c,\qquad
 A_{p_*}(v)\le A_0(v)/2 .
\end{equation}
At \(b_t=b_0/2\) use a minimizer with \(A_0/e\le c\) if possible.
Otherwise the finitely many computing primes pass from initial
ratios \(A_0/e=b_0\) to ratios above \(c\). At a tie across \(c\)
interpolate to \(A_0/e=c\) by Lemma~\ref{ca:trait-model}.
The minimizing ratio is at most \(2b_0\le c/2\).

Use Proposition~\ref{ca:one-step} for this minimizer of \(A_{p_*}\),
normalized at \((x,1)\). On its sign concavity gives
\(A_{\pm L}(x,1)\le(1-L/(2t_0))\alpha\) for \(L\ge t_0\).
If \(\alpha\to0\), Lemma~\ref{ca:integer}(3) with
\(s_i=E_i\alpha_i\) gives
\[
 A_0(n_i,E_i)\le(1+CC_*)s_i,\qquad
 A_{\pm L}(n_i,E_i)\le(1-L/(2t_0)+CC_*)s_i .
\]
This contradicts the ratio test for fixed large \(L\).
Otherwise pass to \(\alpha\) bounded below, possible only in (2).
Fix \(0<\xi<1\) with \(C\xi<\delta/4\), then \(\delta_1\)
with \(8\delta_1 J(d,\xi)<\delta/2\).
Lemma~\ref{ca:integer}(1) gives an integral approximation with
\[
 A_0(n,E)<\delta,\qquad
 A_{\pm L}(n,E)\le(1-L/(2t_0))E\alpha+C\xi<0
\]
for fixed large \(L\), again impossible. This proves positivity.
\end{proof}

\smallskip\noindent\emph{Projection.}
For Proposition~\ref{main:projection} on a concave family,
each prime \(Q\) of \(W\) has one covering prime \(T_Q\) of
multiplicity \(m_Q\). No prime maps into higher codimension.
The generic fibre satisfies Lemma~\ref{ca:arithmetic}.
Fix a bounded ordinary principal lc marking \(\Omega\) over the
ground field, effective on \(Y\). With the dimensionally fixed
rational \(\lambda>0\) of Lemma~\ref{main:mixing}, put
\[
 A_t^\lambda=\lambda A_t+(1-\lambda)A_\Omega,\qquad
 D_t(Q)=1-A_t^\lambda(T_Q)/m_Q,\qquad M_t=-K_W-D_t .
\]
The traces have common finite support and geometric normality and
spreading leave finitely many multiple primes. Thus \(D_t\) has
fixed finite supporting set, is convex coefficientwise and is
effective wherever the trace at \(T_Q\) is effective.

Proposition~\ref{main:projection} gives pseudo-effectivity of \(M_t\),
even with one signed vertical coefficient below. Indeed the effective
horizontal marking, represented on a determination and mixed,
is klt on the geometric generic fibre by Lemma~\ref{main:mixing}.
Remove vertical coefficients by base pullback and use
\(\sum_Q(1-1/m_Q)Q\) in \hyperref[BG-chap-vanishing-the-cost-of-a-multiple-fibre]{§I.5.10.2}, \hyperref[formula:V20]{(V20)}.
The moving b-part \(\mathbf P_t=P_\sigma(M_t)\) is semiample
on a determination with trace at most \(M_t\). On a model
displaying \(P\) use \(a_t(P)=1+\operatorname{coeff}_P(K+\mathbf P_t)\).
The boundary on \(W\) adds the fixed part of \(M_t\) to \(D_t\).
Then
\begin{equation}\label{ca:projection-comparison}
 \begin{aligned}
 a_t(P)&\ge\lambda b^g_t(P)
 &&\text{for every prime order }P,\\
 a_t(Q)&\le A_t^\lambda(T_Q)/m_Q
 &&\text{for every prime }Q\text{ on }W .
 \end{aligned}
\end{equation}
The first bound uses the signed comparison
Proposition~\ref{main:upper} on the nef model in
Proposition~\ref{main:projection} and \(A_\Omega\ge0\), requiring
only generic klt of the horizontal marking. Concavity of \(M_t\)
and superadditivity of moving parts by section multiplication give
concavity of \(a_t\), with monotonicity in (1) by section inclusion.
Finite Fano type geography gives finite rational piecewise affineness
by pulling back moving divisors chamberwise, agreeing on faces by
the section description.

Thus \(a_0\) is klt. In (2), \(a_0(P_i)<\lambda\delta_1\) implies
\(b^g_0(P_i)<\delta_1\), so \hyperref[res:s3-vertical]{Lemma~\ref*{res:s3-vertical}} and \eqref{ca:projection-comparison} give \(a_{\pm L}(P_i)>0\) eventually
for each fixed rational \(L>0\). Concavity from both endpoints
gives \(1-|t|/L<a_t(P_i)/a_0(P_i)<1+|t|/L\) for \(0<|t|<L\),
proving the ratio test with cutoff \(\lambda\delta_1\).
For \(a_0(P_i)\to0\) one endpoint and monotonicity give (1).
Both arguments use only the lower bound in
\eqref{ca:projection-comparison} and variation.

\smallskip\noindent\emph{Generic klt by induction.}
If the theorem fails, take a bounded first threshold \(t_*\)
with \(A_{t_*}\) lc and zero place \(T\). By the horizontal argument
\(T\) is vertical with restriction \(e_*P_*\). If \(T\) appears
on \(Y\), choose \(\Omega\) retaining \(T\) by Lemma~\ref{ca:retain}
and project directly.

Otherwise extract \(T\) alone and use the same lemma for \(A_{t_*}\)
to choose \(\Omega\) retaining \(T\) there. It stays effective
and crepant on the original and modified models.
Corollary~\ref{main:vertical-change} for \(T\) over \(P_*\)
gives a rank-one contraction over \(W'\to W\) with unchanged
generic fibre and \(T\) the unique covering prime of \(P_*\).
Only at \(T\) can the new trace of \(A_t\) fail effectivity.

If \(P_*\) is exceptional over \(W\), project on \(W'\) and push
to \(W\), retaining b-parts. No other exceptional prime occurs
since each would require a covering prime on the modified model.
The trace on \(W\) is therefore effective, and the adjoint identities
preserve all discrepancies including the upper test at \(P_*\).

If \(P_*\) is on \(W\), the same covering argument excludes
exceptional primes, so \(W'=W\) by \(\Q\)-factoriality. For the
old prime \(T_{\rm old}\) of multiplicity \(m_{\rm old}\) put
\[
 1-D_t(P_*)=
 \min\{A_t^\lambda(T_{\rm old})/m_{\rm old},
 A_t^\lambda(T)/e_*\}.
\]
All other original lifts are the only available covering primes.
Thus for each parameter the full \(D_t\) comes from one of the two
models, with common \(\lambda\). Pseudo-effectivity and
\eqref{ca:projection-comparison} follow with unchanged field
thresholds, using both upper tests at \(P_*\). The maximum
boundary coefficient is effective by the old choice, convex,
piecewise affine and monotone when applicable.

Hence the effective family on \(W\) satisfies the smaller-cutoff
ratio test. At \(t_*\) it is lc by \eqref{ca:projection-comparison}
and \(a_{t_*}(P_*)\le\lambda A_{t_*}(T)/e_*=0\), contradicting
induction over the field in lower dimension.
\end{proof}

\subsubsection{Compactified Seifert bundles}\label{ca:seifert}

We check \cite[Lemma~B.2]{UC} over actual fields, including
inseparable multiplicities. Here and in the next subsection
the cutoff allows one extra bundle dimension.

\proofstep{ca:high-index}{a}
\begin{sublemma}[Prime orders on the compactified Seifert bundle]\label{res:s3-seifert}
Let \(F/K_0\) be normal projective geometrically integral and
\(G\) \(\Q\)-Cartier. Set \(R(G)=\sum_P(1-1/r_P)P\), with
\(r_P\) the denominator of \(\operatorname{coeff}_P G\).
For \(\pi:Y\to F\) glue the charts of the sheaf algebras of
\(gz^j\), \(\divisor g+jG\ge0\), for \(j\ge0\) and \(j\le0\)
along the common Laurent part. Then \(Y\) is normal and finite over the ordinary projective bundle for any Cartier multiple \(mG\), \(m\in\Z_{>0}\). It has disjoint \(\Q\)-Cartier sections \(E_0,D\) at zero and infinity and a unique prime of multiplicity \(r_P\) over each prime \(P\) of \(F\). The identities \eqref{ca:seifert-canonical} hold, and \(D\) is semiample if \(G\) is. For effective generalized data on \(F\) with trace \(B\ge R(G)\), b-part \(\mathbf M\) and discrepancy \(a\), let \(A\) be the discrepancy on \(Y\) for trace \(\pi^*(B-R(G))\) without sections and b-part \(\pi^*\mathbf M\). At prime orders \(v\) with \(w=v|_{K_0(F)}\ne0\), \eqref{ca:defect} holds with nonnegative integral defect, zero exactly for Gauss orders. At trivial restrictions the discrepancy is one.
\end{sublemma}
\begin{proof}
For \(mG\) Cartier each chart is
finite over its \(m\)-Veronese by the \(m\) residue sheaves.
Normality follows by intersecting the generic polynomial algebra
with the base-prime Gauss rings of weights
\(v(x)=r_P,\ v(z)=r_P\operatorname{coeff}_P G\) for a parameter
\(x\) at \(P\). Thus \(Y\) is finite over the ordinary projective
bundle for \(mG\), pulling its sections back to the disjoint
\(\Q\)-Cartier sections \(E_0,D\) with multiplicity \(m\),
\(D\) at infinity. Over a base DVR the saturated monomial
inequalities have one vertical facet, the indicated primitive Gauss
order of multiplicity \(r_P\). Finiteness excludes primes over
higher codimension. With these multiplicities for Weil pullback,
\begin{equation}\label{ca:seifert-canonical}
 \divisor z=\pi^*G+E_0-D,\qquad
 K_Y+E_0+D=\pi^*(K_F+R(G)).
\end{equation}
The second formula uses a base canonical frame wedged with
\(d\log z\), as verified below. For semiample \(G\), \(D\)
is semiample by the ordinary bundle. If \(G\) is also nef and big,
\(D+\pi^*G\) is nef and big by relative ampleness of \(D\)
and bigness of \(G\).

For effective generalized data on \(F\) with trace \(B\ge R(G)\),
b-part \(\mathbf M\) and discrepancy \(a\), take on \(Y\)
trace \(\pi^*(B-R(G))\) without sections and b-part
\(\pi^*\mathbf M\). At a prime \(v\) restricting on \(K_0(F)\) to
\(w=e\ord_P\ne0\), possibly on a higher model,
\begin{equation}\label{ca:defect}
 A(v)=a(w)+|h(v)|+\operatorname{def}(v),\qquad
 h(v)=v(E_0)-v(D)\equiv-w(G)\pmod{\Z}.
\end{equation}
The defect is a nonnegative integer vanishing precisely at Gauss
orders in \(z\). Indeed at a regular model of \(P\) on a spread
write the base form as a multiple of \(d\log x\wedge\beta\),
where \(\beta\) lifts a separating residue volume over \(k\).
The log order of \(d\log x\wedge\beta\wedge d\log z\) is
nonnegative since only one uniformizer logarithm contributes.
Evaluating the base adjoint on a determination and deleting the
disjoint sections identifies this order with the defect in
\eqref{ca:defect}. Make a unimodular monomial change in \(x,z\)
to a monomial of value \(\gcd(e,v(z))\) and a unit \(u\) of
primitive exponent vector. Algebraic residue over \(\kappa(P)\)
would give deficient rank of its residue differential together
with \(\beta\), by transcendence degree over \(k\). Thus zero log
order requires transcendence. Then equal-weight terms cannot cancel,
giving a Gauss order with value group generated by \(e,v(z)\),
hence gcd one, and residue field \(\kappa(P)(\bar u)\) by the
same initial term test. The wedge has log order zero even if
\(p\mid e\). At the vertical prime on \(Y\) this gives
\eqref{ca:seifert-canonical} by \(r_P(1-(1-1/r_P))=1\).
Trivial restrictions give generic projective-line places of
discrepancy one without sections. These computations persist on
the bundle for a base determination with pulled-back \(G\), since
the principal and canonical frames agree.
\end{proof}

\proofstep{ca:torsion}{a}
\begin{sublemma}[A log Fano witness after scaling the divisor]\label{res:s3-witness}
In the setting of \hyperref[res:s3-seifert]{Lemma~\ref*{res:s3-seifert}}, suppose \(G\) is semiample and \(F\) of Fano type with effective
generalized klt Calabi--Yau data, \(B\ge R(G)\) and semiample
b-part. After bounded positive integral scaling of \(G\), a small
\(\Q\)-factorialization admits an ordinary log Fano witness
\(\Theta\ge R(G)\) for the scaled divisor, and the corresponding bundle has Fano type.
\end{sublemma}
\begin{proof}
Indeed the small change preserves the divisorial tests and
principal orders of \(G\). Run the negative adjoint program for
\(R(G)\) and use a bounded lc complement on the nef end as in
Corollary~\ref{main:family}, by standard coefficients and
\hyperref[BG-assertion-B]{Theorem~B} and \hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4}. Its pullback has
coefficient one at every denominator above its index \(n\).
Multiply \(G\) by \(\operatorname{lcm}(1,\ldots,n)\) and mix the
complement with a fraction of a log Fano witness sufficiently small
for each remaining coefficient. This gives \(\Theta\). For small
rational \(\rho>0\), \(\pi^*(\Theta-R(G))+(1-\rho)(E_0+D)\)
is klt by \eqref{ca:defect}, with negative adjoint
\(\pi^*(-(K_F+\Theta)-\rho G)+2\rho D\).
This is ample since the ample base class and nef relatively ample
\(D\) give strict positivity on the closed cone away from zero.
\end{proof}

\subsubsection{The index and principalization obstructions}

For the actual-field versions of \cite[Lemmas~B.4--B.5]{UC}
take sequences of normal projective geometrically integral
\(F/K_0\) in bounded total dimension, \(K_0/k\) finitely generated.
Principalization uses both sections even for orders divisible by \(p\).

\begin{proposition}[The divisor at infinity at unbounded index]\label{ca:high-index}
Let \(\dim F>0\), \(G\) ample \(\Q\)-Cartier, \((F,R(G))\) klt and
\(-(K_F+R(G))\sim_\Q I G\) with \(0<I\to\infty\).
On the compactified cone \(C\) contracting the zero section, with
infinity divisor \(D\), it is impossible that \(v(D)=o(A_C(v))\)
on every sequence of prime orders with \(A_C(v)\to0\), including
all subsequences.
\end{proposition}

\begin{proof}
The Stein contraction of \(D\) to \(C\) contracts \(E_0\)
to a point and is an isomorphism elsewhere. Indeed compose
the finite map of \hyperref[res:s3-seifert]{Lemma~\ref*{res:s3-seifert}} in \S\ref{ca:seifert} for a very ample multiple
of \(G\) with the ordinary projective cone map, finite off the zero
section. Generic finiteness and normality of the source give
birationality of the Stein contraction. Its infinity prime \(D\)
is ample \(\Q\)-Cartier by pullback of a hyperplane multiple
disjoint from the vertex. By \eqref{ca:seifert-canonical},
\[
 K_Y+(1-I)E_0+(1+I)D\sim_{\mathbb Q}0,\qquad
 -K_C\sim_{\mathbb Q}(1+I)D .
\]
For nontrivial angular restriction, \eqref{ca:defect} gives
\(A_C(v)=a(w)+I v(E_0)+v(D)+\operatorname{def}(v)\)
with \(a=A_{F,R(G)}\). Among generic line places only \(E_0\)
changes, to discrepancy \(I\). Thus \(C\) is klt Fano and
\((C,D)\) lc. For \(u=v(D)>0\), \(w\ne0\), we have
\(A_C(v)\ge a(w)+u\) and \(u\equiv w(G)\pmod{\Z}\).

Apply Theorem~\ref{ca:two-sided} over the field \(K_0\) with
\(A_t=A_C-t\,v(D)\), trace \(tD\) and b-part \((I+1-t)D\)
for \(0\le t\le I+1\). The assumed estimate would give the
one-sided hypothesis, whereas \(A_1(D)=0\).
\end{proof}

\begin{proposition}[A torsion bound from signed residues]\label{ca:torsion}
Suppose \(F\) has Fano type, \(P\sim_\Q0\) is \(\Q\)-Cartier,
and \(F\) carries effective generalized klt Calabi--Yau data \(a\)
with semiample b-part and boundary at least \(R(P)\). Suppose for
fixed \(b\in\Z_{>0}\) the residues of \(bP(w)\) modulo one admit
signed representatives on every subsequence satisfying
\[
 -o(a(w))\le \theta(w)\le O(a(w))
 \quad\text{whenever } a(w)\to0 .
\]
Then the least \(q\in\Z_{>0}\) with \(qP\) principal stays bounded.
\end{proposition}

\begin{proof}
Small \(\Q\)-factorialization preserves discrepancies by crepancy,
denominators by prime correspondence and principalization order by
the same functions. Absorb \(b\), then scale \(P\) as in
\S\ref{ca:seifert}. Fixed scaling preserves the phase bounds and
bounding the new order suffices. Suppose \(q\to\infty\).
For \(\divisor\phi=qP\), the bundle function \(t_{\rm base}=z^q/\phi\)
has divisor \(qE_0-qD\). Disjoint supports give a morphism
\(f:Y\to\PP^1_{K_0}\). It is a contraction even without
separability or Kummer hypotheses. Indeed
\[
 H^0(Y,mqD)=\bigoplus_{j=0}^{mq} H^0(F,\lfloor jP\rfloor)z^j .
\]
The generic line gives polynomials, the vertical Gauss tests the
coefficient bounds. A coefficient space is nonzero exactly for
integral principal \(jP\), since effective rationally trivial
divisors on a projective variety vanish. Then it has dimension one
by the actual constant field. Hence the sum has dimension \(m+1\)
for every \(m\), forcing \(f_*\cO_Y/\cO_{\PP^1}=0\) by projection
formula and Serre generation.

The data in \eqref{ca:defect} without sections are effective,
klt and Calabi--Yau over the curve by \eqref{ca:seifert-canonical},
since the sections are rational pullbacks. The source has Fano
type by \hyperref[res:s3-witness]{Lemma~\ref*{res:s3-witness}} in \S\ref{ca:seifert}. Over zero with \(A(v)\to0\) put
\(u=v(E_0)=v(t_{\rm base})/q>0\). Angular restriction is
nontrivial, so \eqref{ca:defect} gives \(u,a(w)\le A(v)\) and
\(u\equiv-w(P)\pmod{\Z}\). The phase bounds extend to integral
multiples with total \(a\to0\), since scaling the small lift and
its bounds leaves no wrap. Thus \(u=o(A(v))\).

Yet \(b_A([0])=1/q\), since \(A(v)\ge u=v(t_{\rm base})/q\)
at every prime over zero with equality at \(E_0\).
Theorem~\ref{main:trait}(ii) gives prime lifts with \(u\to0\)
and \(A(v)\le C u\) on a subsequence, a contradiction.
\end{proof}

\begin{example}[Why the lower sign is strict]\label{ca:strict-sign}
An unsigned \(O(a)\) bound is insufficient in
Proposition~\ref{ca:torsion} even for integral Weil divisors. Fix a large odd prime \(p\),
let \(q=p^r\) grow and take the complete toric surface with
lattice \(\Z^2+\Z(1,-1)/q\) and rays \(e_1,e_2,-e_1-e_2\),
primitive since \(q\) is odd. The corresponding \(D_1,D_2,D_3\)
are \(\Q\)-Cartier. Multiplication by \(q\) into \(\Z^2\)
gives a finite toric map to \(\PP^2\) pulling the coordinate lines
back to \(qD_j\), so \(-K_F=\sum D_j\) is ample.
The torus log volume in a character basis has at most one
uniformizer logarithm in the wedge, hence at worst a simple pole.
Thus \(a(v)=A_F(v)\ge v(D_1+D_2+D_3)\), positive over the
boundary, and the torus is smooth. Use zero boundary with b-part
\(-K_F\). For \(P=D_1-D_3\) the least principal multiple is \(q\).
Indeed a function with divisor supported there restricts to a
Laurent unit, and \((j,0)\) is a character exactly for \(q\mid j\).
Although \(|v(P)|\le a(v)\) everywhere, the primitive vector
\((-1,1)/q\) has orders \(0,2/q,1/q\) by its coordinates in
the cone of \(e_2,-e_1-e_2\). The volume has log order zero
there, so \(a=3/q\), \(v(P)=-1/q\). For every fixed positive
multiplier the negative residue divided by \(a\) stays away from zero.
\end{example}

\subsection{Nonvanishing from signed phases}\label{ca:nv-section}

We adapt \cite[Lemma~B.1, p.~26 and §B.2, p.~30]{UC}
using shrinking on the actual threshold fibre, the obstructions
of \S\ref{ca:comparison} and one-sided projection for semiample b-parts. The prime bound is independent of all polarization and
b-part indices.

\begin{theorem}[Sections in bounded degree from signed residues]\label{ca:nonvanishing}
Adopt the conventions of \S\ref{ca:mori} on spreads, discrepancies
and actual fields, bounding total dimension including
\(\operatorname{trdeg}_k K_0\) by \(d\). Here \(K_0/k\) is finitely
generated over an algebraically closed field of characteristic
\(p>P_{\rm nv}(d)\), where the dimension-only cutoff includes the
extra bundle dimension.
Take geometrically integral projective Fano type varieties
\(V_i/K_{0,i}\) with nef big \(\Q\)-Cartier rational Weil divisors
\(H_i\). Suppress sequence indices. For rational \(0\le t\le L_i\),
\(L_i\to\infty\), assume generalized data with semiample
\(\Q\)-Cartier b-parts \(\mathbf M_t\) satisfying
\[
 B_t\ge R(H),\qquad K_V+B_t+(\mathbf M_t)_V\sim_{\mathbb Q} tH ,
\]
where \(R(H)\) has coefficient \(1-1/r\) at denominator \(r\).
Suppose the log discrepancies \(a_t(v)\) are nondecreasing at
every divisorial order and \(a_0\) is klt. For every subsequence
and every in-range rational \(t_i\to\infty\), assume a further
subsequence admits one fixed integer \(q>0\) such that for all
tests with \(a_{t_i}(v_i)\to0\), the lifts near zero of
\(qH(v_i)\) modulo integers satisfy
\begin{equation}\label{ca:nv-signed}
 -o(a_{t_i}(v_i))\le \theta_i(v_i)
 \le O(a_{t_i}(v_i)).
\end{equation}
After \(q\) is fixed, tests use actual primitive prime orders on
all further subsequences. These bounds extend
to positive integral multiples of total discrepancy tending to
zero, since multiplying the small lifts preserves the bounds
without wrap. No continuity in \(t\) is required.

Then \(|\lfloor mH_i\rfloor|\ne\varnothing\) throughout for some
fixed integer \(m>0\). Bounded grades suffice by a common multiple.\prooflater[proof]{ca:nonvanishing}
\end{theorem}

\subsubsection{Shrinking on an actual generic fibre}
\begin{lemma}[Shrinking on an actual generic fibre]\label{ca:shrinking}
Let \(F/K\) be a \(\Q\)-factorial actual generic fibre of a Fano
type contraction, of dimension \(r>0\) and total dimension at most
\(d+1\), counting the bundle dimension allowed by \(P_{\rm nv}(d)\).
Assume effective generalized Calabi--Yau data with discrepancy
\(A^\#\ge e>0\) uniformly along the sequence and semiample rational
b-part. Let \(v_0\) be a zero place of another effective generalized
lc Calabi--Yau marking on \(F\) with semiample b-part. On a subsequence
there is a homogeneous monomial chart containing \(v_0\), with
nonzero integral nonnegative weights giving integral multiples
of actual prime orders, satisfying uniformly
\begin{enumerate}
\item \(A^\#\) is Lipschitz.
\item If \(\mathbf N=\mathbf N_1-\mathbf N_2+\tfrac1l\divisor(g)\)
has effective trace on \(F\), \(l>0\), with equality in the given
frames and semiample \(\Q\)-Cartier b-parts \(\mathbf N_j\) of
trace degrees \(O(\xi)\) on the anticanonical ample model below,
then its Lipschitz constant is \(O(\xi)\), even for \(\xi\to0\).
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{ca:retain} take a bounded-index ordinary principal
lc marking \(\Omega\) retaining \(v_0\). Fano type geography on
a spread gives the \(-K\)-program over the ground field to its
ample model \(Z\). The birational map extracts no primes, so
strict pushforward preserves effective traces. Both \(A^\#\)
and \(\Omega\) remain effective and crepant. The bare gap on
\(Z\) is at least \(e\). Indeed on a determination \(u:R\to Z\)
the bare discrepancy minus the generalized one is the order of
\(u^*(B_Z^\#+\mathbf M_Z^\#)-\mathbf M_R^\#\).
The pulled sum is \(\Q\)-Cartier since \(K_Z\) and the total are.
The difference is anti-nef over \(Z\) with effective pushforward,
hence effective by negativity.

Since \(Z\) is normal projective with constants \(K\), ample
\(-K_Z\) and this bare gap, Corollary~\ref{loc:embedding} gives
very ample \(H_Z=-mK_Z\) of bounded degree in bounded projective
space over \(K\), with \(m\) bounded. The effective
\(\Omega_Z\sim_\Q-K_Z\) has bounded supporting degree by its
bounded index. The bounded marked presentation of
\hyperref[BG-chap-grade-bounded-presentations-over-the-actual-fields]{§I.4.4.1} gives a regular projective resolution
\(\pi:W\to Z\) with bounded very ample \(H_W\) and a strict
normal crossings marking containing all exceptional primes and the
signed crepant trace support of \(\Omega_Z\). This uses the actual
\(p\)-basis columns for fixed primes and the characteristic-zero
limit for growing primes. By the SNC test on the absolute spread,
\(v_0\) is monomial on coefficient-one components. Their orthant
consists of zero orders of \(\Omega\), with nonzero integral weights
giving integral multiples of prime orders.

For \(f\in K(F)^*\) of pole degree \(D_f\) on \(Z\), project
\(Z\) linearly and finitely to \(\PP^r\). Pulling back equations
of the pole images repeated with multiplicities gives
\(J\sim aH_Z\) dominating the poles with \(a\le D_f\).
Then \(J,J+\divisor f\) are effective Cartier by normality and
their pullbacks have \(H_W\)-degree
\(aH_W^{r-1}\pi^*H_Z=O(D_f)\) by bounded presentation.
Subtracting in \eqref{main:weight-bound} gives Lipschitz
constant \(O(D_f)\) for the order of \(f\), zero for constants.

At two rational monomial points replace the b-part of \(A^\#\)
on a determination by an effective rational representative avoiding
both centres. Ordinary discrepancies agree there. Its effective
boundary on \(Z\) and \(\Omega_Z\) have bounded degree since both
are equivalent to \(-K_Z\). Their discrepancy difference is a
rational principal order in the common frame. Its pole degree
divided by the clearing integer is bounded by their total degree.
As \(A_\Omega=0\) on the cone, this proves (1). Likewise replace
both \(\mathbf N_j\) by effective representatives missing the
centres. The remaining rational principal term computes the values
of \(\mathbf N\) there. On \(Z\) its trace is the effective
trace of \(\mathbf N\) minus the first representative plus the
second, giving pole degree divided by denominator \(O(\xi)\).
This proves (2) on rational points. Continuity gives both bounds
throughout, with the latter tending to zero for shrinking degrees.
No bounded model isomorphic to \(F\) in codimension one is needed.
\end{proof}

\subsubsection{Extracting the positive phases}
\begin{proof}[Proof of Theorem~\ref{ca:nonvanishing}]\phantomsection\label{prf:ca:nonvanishing}

Induct on dimension over the actual field. The actual generic
fibres of the Fano type contractions below are geometrically
integral by \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7} on a spread, also for the high
index and torsion tests. The point case is immediate. On a failing
sequence choose integers \(N_i\to\infty\) with
\begin{equation}\label{ca:nv-missing}
 |\lfloor mH_i\rfloor|=\varnothing
 \qquad(1\le m\le N_i).
\end{equation}
Take rational \(\kappa_i\to\infty\), \(\kappa_i=o(N_i)\),
\(\kappa_i\le L_i\). Apply \eqref{ca:nv-signed} at \(\kappa_i\)
and clear bounded small denominators as in \hyperref[res:s3-witness]{Lemma~\ref*{res:s3-witness}} of \S\ref{ca:seifert}
using \(a_0,R(H)\). Make a small \(\Q\)-factorialization if needed.
Pass to a fixed bounded scaling \(b\) of \(H\), replacing \(t\)
by \(t/b\) and reducing \(N_i\) accordingly. This preserves prime
tests and \eqref{ca:nv-missing} in the reduced range. Fixed integral
multiplication of the phase lifts in \eqref{ca:nv-signed} preserves
the bounds. Thus \eqref{ca:nv-signed} holds at \(\kappa_i\) with
multiplier one and the compactified bundle for \(H\) has Fano
type. Use this convention for subsequent scaling. Some fixed rational
\(C\) eventually gives \(|\theta(v)|\le C a_\kappa(v)\) below a fixed
small discrepancy cutoff. Otherwise choose on a subsequence tests
with \(a_\kappa(v)<1/i\) and \(|\theta(v)|>i a_\kappa(v)\),
contrary to \eqref{ca:nv-signed}.

Fix arbitrarily small rational \(\eta>0\) below that cutoff.
Display on a Fano type extraction \(U\to V\) precisely the
exceptional primes with \(a_\kappa(Q)<\eta\) and positive small
phase \(f_Q=\theta(Q)\), listing also original such primes.
Finiteness follows from \(a_0\le a_\kappa\) and SNC for the klt
\(a_0\), which gives the extraction as in Lemma~\ref{ca:retain}.
With \(H_U\) the pullback, put
\begin{equation}\label{ca:nv-positive}
 C_U=\sum_Q f_Q Q,\qquad P_U=H_U-C_U,\qquad
 0<f_Q\le C a_\kappa(Q)<C\eta .
\end{equation}
We claim \(P_U\) is eventually nonbig.

Suppose it is big on a subsequence. Use the compactified bundle
\(\pi:Y\to V\) with zero section \(E_0\), infinity \(D\) and
coordinate \(z\). In Cartier b-pullbacks put \(\mathbf H=\pi^*H\),
\(\mathbf J=\mathbf D+\mathbf H\). The latter is semiample and
big with integral trace on \(Y\) by the vertical multiplicities
of \hyperref[res:s3-seifert]{Lemma~\ref*{res:s3-seifert}} in \S\ref{ca:seifert}. At \(\kappa_i\), omitting both sections
gives klt discrepancy \(A\) as in \eqref{ca:defect} with
\(a=a_\kappa\). Thus
\begin{equation}\label{ca:nv-adjoint}
 K_Y+B_Y+(\mathbf M)_Y
 \sim_{\mathbb Q}(\kappa+1)\pi^*H-2D,
\end{equation}
with \(\mathbf M\) pulled back from \(\mathbf M_\kappa\).
At zero, including both sections gives effective generalized lc
Calabi--Yau data by \eqref{ca:seifert-canonical} and
\eqref{ca:defect}, with discrepancies at most \(A\). Fix
\(0<\delta<\min(1/4,\eta)\), \((C+1)\delta<1/2\).
After small \(\Q\)-factorialization if necessary, extract precisely
the exceptional primes with \(A<\delta\) on a \(\Q\)-factorial
Fano type \(Y_1\to Y\). They are finite by klt of \(A\).
For the extraction, mix this Calabi--Yau slightly with a klt log Fano completion
and dilute the semiample b-part, keeping extraction discrepancies
below one. Let \(S\) sum all primes there with \(A<\delta\),
including original ones, with coefficient one. They are Gauss
orders by the integral defect in \eqref{ca:defect}. The trace of
\(A\) on \(Y_1\) is effective.

\proofstep{ca:nonvanishing}{a}
\begin{sublemma}[Decay of the pseudo-effective threshold]\label{res:s3-nv-scale}
In the proof of Theorem~\ref{ca:nonvanishing}, take the failing sequence \eqref{ca:nv-missing} with in-range rational \(\kappa_i\to\infty\), \(\kappa_i=o(N_i)\), after the scaling above giving multiplier one in \eqref{ca:nv-signed} at \(\kappa_i\). Fix \(\eta,\delta\) as above and suppose \(P_U\) of \eqref{ca:nv-positive} is big. Use the extraction \(Y_1\), \(\mathbf J=\mathbf D+\mathbf H\) and the reduced sum \(S\) of primes with \(A<\delta\). If \(S\ne0\), then
\(\tau=\sup\{s:\mathbf J_{Y_1}-sS\text{ pseudo-effective}\}\)
is rational, positive and finite by bigness and Fano type geography.
After discarding finitely many terms one has
\begin{equation}\label{ca:nv-scale}
 S\ne0,\qquad \kappa_i\tau_i\to0 .
\end{equation}
\end{sublemma}
\begin{proof}
Otherwise pass to integers \(m_i=o(N_i)\) on a subsequence
with \(\kappa_i=o(m_i)\), \(\tau_i^{-1}=o(m_i)\), omitting
the last condition for \(S=0\). Round along \(S\) to get big
integral Weil \(N=m\mathbf J_{Y_1}-Q\), \(S\le Q\le2S\).
Only extracted primes can have fractional coefficients.
Run the \(N\)-program to a nef big model, denoting output
traces by primes and Cartier b-pullbacks by stars, so \(H'\)
is the trace of \(\mathbf H\). Nef negativity and the program
sign give on a common graph
\[
 e_H=(H')^*-\mathbf H\ge0,\quad e_D=(D')^*-\mathbf D\ge0,\quad
 e_J=e_H+e_D,\qquad m e_J\le (Q')^*-Q^* .
\]
Consequently
\[
 A_{\rm bare}'\ge A+(1-\delta)(S')^*-(\kappa+1)e_H
 \ge A+\tfrac12(S')^* .
\]
Indeed the pullback of \eqref{ca:nv-adjoint} changes by
\((\kappa+1)e_H-2e_D\), the trace boundary dominates
\((1-\delta)S'\) and the nef-part error is favourable.
At every order with \(A<\delta\), \(Q^*\ge1\) gives
\((S')^*\ge1/2\) even after contraction, yielding a uniform
bare gap. Pull back a section of bounded positive degree for
\(N'\) from Theorem~\ref{ca:polarized} by the program sign.
Adding the corresponding multiple of \(Q\) gives a section of
\(l\mathbf J_Y\), \(l=O(m_i)\). On the generic projective line
it is a polynomial \(\sum_{j=0}^l g_jz^j\). Vertical Gauss tests
at original primes give \(\divisor g_j+(j+l)H\ge0\) for every
\(g_j\ne0\), contradicting \eqref{ca:nv-missing} and proving
\eqref{ca:nv-scale}.
\end{proof}

\proofstep{ca:nonvanishing}{b}
\begin{sublemma}[The discrepancy gap and the horizontal zero section]\label{res:s3-nv-horizontal}
In \hyperref[res:s3-nv-scale]{Lemma~\ref*{res:s3-nv-scale}}, let \(Y'\to Z_\tau\) be the semiample nonbig output for \(\mathbf J_{Y_1}-\tau S\). For fixed rational \(0<c<1-\delta\) the marking \(A^\#\) below eventually has semiample b-part, trace at least \((1-\delta-c)S'\) and gap at least \(\min(c,\delta)\) by \eqref{ca:nv-gap}. Moreover \(k(Z_\tau)\subset K_0(V)\), so \(\ord_{E_0}\) is horizontal over \(Z_\tau\).
\end{sublemma}
\begin{proof}
Run the \(\mathbf J_{Y_1}-\tau S\)-program to a semiample nonbig
model \(Y'\to Z_\tau\). The graph errors now satisfy
\(0\le e_J\le\tau((S')^*-S^*)\).
For fixed rational \(0<c<1-\delta\), subtract \(cS'\) from the
output trace boundary of \(A\) and use b-part
\[
 \mathbf M^\#=\mathbf M+
 (2+c/\tau)\mathbf D+(c/\tau-\kappa-1)\mathbf H .
\]
The coefficients are eventually nonnegative by
\eqref{ca:nv-scale}, hence the b-part is semiample.
The total log divisor is equivalent to \((c/\tau)(J'-\tau S')\).
Evaluating \eqref{ca:nv-adjoint} in a common frame gives
\begin{equation}\label{ca:nv-gap}
 A^\#=A+c\big((S')^*-e_J/\tau\big)
 =A+\frac c\tau\big(\mathbf J-(J'-\tau S')^*\big)
 \ge A+c S^*.
\end{equation}
Each order with \(A<\delta\) has \(S^*\)-value one, so \(A^\#\)
has gap at least \(\min(c,\delta)\). Its effective trace dominates
\((1-\delta-c)S'\).

By bigness in \eqref{ca:nv-positive}, choose effective
\(\Sigma\sim_\Q H\) on \(V\) such that for every \(v\) in
\(S\) with restriction \(w\ne0\),
\begin{equation}\label{ca:nv-strict}
 w(\Sigma)>v(D)-v(E_0).
\end{equation}
Indeed trivial restriction gives \(A=1\). If \(v(D)>0\),
write \(w=e\ord_Q\). Then \(ea_\kappa(Q),v(D)<\delta\), so
\eqref{ca:defect} and the phase bound give \(v(D)=ef_Q\) without
wrap. Hence \(Q\) occurs in \eqref{ca:nv-positive}. Represent
the big \(P_U\) effectively with positive vanishing at the finitely
many projected centres, reserving a small ample summand and
imposing their ideals on a high multiple. Adding \(C_U\) gives
a representative of \(H_U\) equal to the pullback of its effective
pushforward by the rational principal identity. This proves
\eqref{ca:nv-strict}, also when \(v(D)=0\).

Every divisible section of \(\mathbf J_{Y_1}-\tau S\) gives a
polynomial as above. Its monomials individually satisfy the
constraints at \(S\) by the Gauss rule. Normalizing a homogeneous
section by degree gives an effective representative of \(\mathbf J\)
on \(Y\) of the form
\[
 (1-b)D+bE_0+\pi^*\Xi,\quad
 0\le b\le1,\qquad 0\le\Xi\sim_{\mathbb Q}(1+b)H .
\]
If \(b<1\), replace \(b,\Xi\) by \(b+\alpha,\Xi+\alpha\Sigma\)
for small rational \(\alpha>0\). This preserves the class by
\eqref{ca:seifert-canonical} and strictly increases each constraint
by \eqref{ca:nv-strict}, contradicting maximality of \(\tau\)
by finiteness. Thus \(b=1\) throughout. Equal-degree ratios lie
in \(K_0(V)\), hence \(k(Z_\tau)\subset K_0(V)\) by semiampleness
and section-ring comparison. Thus \(v_0=\ord_{E_0}\) is horizontal
over \(Z_\tau\).
\end{proof}

On the actual generic fibre \(F/k(Z_\tau)\), \eqref{ca:nv-gap} of \hyperref[res:s3-nv-horizontal]{Lemma~\ref*{res:s3-nv-horizontal}}
gives effective generalized Calabi--Yau data with fixed gap.
The original parameter-zero lc Calabi--Yau with both sections
remains effective and crepant, retaining the zero place \(v_0\)
by the extraction choice on \(Y_1\) and the principal identity.
Apply Lemma~\ref{ca:shrinking}. On its anticanonical ample model
\(Z\), denoting traces by subscripts, the Calabi--Yau relation
and the boundary lower bound for \(A^\#\) give \(\deg S_Z=O(1)\).
Moreover
\[
 \deg J_Z=O(\tau),\qquad
 0\le\deg H_Z,\ \deg D_Z\le O(\tau) .
\]
Here only, \(H_Z\) denotes the trace of \(\mathbf H\).
Indeed \(J_Z\sim_\Q\tau S_Z\) and both summands have
pseudo-effective traces. Since \(J'-\tau S'\) defines the
contraction, its b-pullback restricts to a rational principal order.
Thus the parentheses in \eqref{ca:nv-gap} have effective trace
\(\tau S'\) and are equivalent to \(\mathbf J\) on the fibre.
Lemma~\ref{ca:shrinking} bounds the Lipschitz constants of
\(A^\#-A\), hence \(A\), by \(O(1)\). The order \(h_0=v(E_0)\)
has effective trace and is b-linearly equivalent to
\(\mathbf D-\mathbf H\) by the bundle formula, giving Lipschitz
constant \(O(\tau)\).

At the chart vector \(w_0\) of \(v_0\),
\(h_0(w_0)=A(w_0)=1\), so \(\|w_0\|\to\infty\).
Lemma~\ref{ca:integer}(2) gives nonzero integral \(n_i\) with
\(\|n_i-s_i w_0\|\le C_*s_i,\ s_i\to0^+\). Hence
\(A(n_i)=O(s_i)\), \(h_0(n_i)\ge s_i/2\).
These are integral multiples of actual horizontal orders.
Positive \(h_0\) forces \(v(D)=0\). As \(A\to0\) the angular
restriction is nontrivial and \(h_0,a_\kappa(w)\le A\).
The congruence \(h_0\equiv-w(H)\) and \eqref{ca:nv-signed}
give \(h_0=o(A)\) without wrap, a contradiction.
Thus \(P_U\) is eventually nonbig.

\smallskip\noindent\emph{The program for the corrected divisor.}
By diagonal choice over decreasing fixed cutoffs take
\(\eta=\eta_i\to0^+\) slowly enough for \(P_U\) in
\eqref{ca:nv-positive} to be nonbig. Run its program.
On the output \(U'\) write \(T'\) for the reduced surviving
correction support and \(C'\) for the weighted transform.
Again \(\mathbf H\) denotes the original angular b-pullback.
For each allowed \(r\), let \(B'_r\) transform the crepant trace
on \(U\), with coefficient \(1-a_r(Q)\) at \(Q\) on \(U'\).
Nef negativity for \(\mathbf H\) and the program sign give
\begin{equation}\label{ca:nv-error}
 e_H=(H')^*-\mathbf H,\quad
 E=\mathbf H-(P')^*=(C')^*-e_H,\qquad
 0\le C_U^*\le E\le(C')^*,\qquad C'\le O(\eta_i)T'.
\end{equation}

\proofstep{ca:nonvanishing}{c}
\begin{sublemma}[Exclusion of a Mori output by the index obstruction]\label{res:s3-nv-mori}
On the scaled sequence \eqref{ca:nv-missing} in the proof of Theorem~\ref{ca:nonvanishing}, take \(\eta_i\to0^+\) as above so that \(P_U\) of \eqref{ca:nv-positive} is nonbig. With \eqref{ca:nv-error}, the \(P_U\)-program cannot have Mori output on a subsequence.
\end{sublemma}
\begin{proof}
Suppose we obtain a Mori contraction \(U'\to Z'\).
On its actual generic fibre \(F/k(Z')\) put \(G=-P'|_F\),
ample \(\Q\)-Cartier. Take rational \(s_i\to\infty\),
\(s_i\le\kappa_i,\ s_i\eta_i\to0\). Apply \eqref{ca:nv-signed},
scaling \(H,P,C,G\) together by the resulting fixed integer and
dividing the parameter accordingly. Thus \eqref{ca:nv-signed}
holds at \(a_s\) with multiplier one and corrections remain
\(O(\eta_i)\). At correction primes \(P_U\) is integral by choice
of \(f_Q\), also after scaling. Thus \(R(G)\) misses this support,
with other denominators dividing those of \(H\). On \(F\),
\begin{equation}\label{ca:nv-mori}
 B_s'\ge R(G)+(1-o(1))T',\qquad
 A_{F,R(G)}\ge a_s+\tfrac12(T')^*.
\end{equation}
Indeed at surviving corrections \(a_s\le a_\kappa<\eta_i\),
and all other output primes are original. For the second bound,
the adjoint pullback error is \(s e_H\le s(C')^*\) by
\eqref{ca:nv-error}, with favourable moduli error. Actual generic
prime orders compute as horizontal orders on the original field.

Since \(G+H'=C'\), \(H'\) is pseudo-effective and the same
boundary comparison holds in the Calabi--Yau identity at \(s=0\),
we have in pseudo-effective order
\[
 G\preceq O(\eta_i)T',\qquad
 -(K_F+R(G))\succeq(1-o(1))T' .
\]
Restrictions of \(\Q\)-Cartier classes from \(U'\) span one
dimension by relative Picard rank. Relative numerical triviality
gives rational linear triviality over the base by Fano type descent,
\hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{§I.2.26}. Hence \(-(K_F+R(G))\sim_\Q I_iG\)
with \(I_i\to\infty\). Closure gives \(\Q\)-factoriality over
the actual generic field, and \eqref{ca:nv-mori} gives klt.

Apply Proposition~\ref{ca:high-index}. For cone discrepancy
\(A_C\to0\) and infinity height \(u>0\), the angular restriction
\(w\ne0\) has \(a_s(w)\le A_{F,R(G)}(w)\le A_C\).
By \eqref{ca:nv-error}--\eqref{ca:nv-mori},
\(0\le E(w)\le O(\eta_i) A_C\). We have
\(u\equiv w(G)\equiv-w(H)+E(w)\pmod{\Z}\).
All terms have small representatives by \eqref{ca:nv-signed},
also for integral multiples. As \(0<u\le A_C\), the lower sign
in \eqref{ca:nv-signed} gives \(u=o(A_C)\), also true at zero
height, contradicting the obstruction.
\end{proof}

\proofstep{ca:nonvanishing}{d}
\begin{sublemma}[Principalization and descent of the signed tests]\label{res:s3-nv-descent}
For the nonbig semiample output remaining after \hyperref[res:s3-nv-mori]{Lemma~\ref*{res:s3-nv-mori}}, let \(g:U'\to W\) be the contraction of \(P'\). After passage to a subsequence a fixed \(q>0\) gives \eqref{ca:nv-descent} with \(H_W\) ample \(\Q\)-Cartier. If \(\dim W>0\), the pullback of \(H_W\) on a small \(\Q\)-factorialization of \(W\) satisfies the hypotheses of Theorem~\ref{ca:nonvanishing} after bounded scaling and parameter adjustment.
\end{sublemma}
\begin{proof}
Let \(g:U'\to W\) contract the nonbig semiample \(P'\).
Trim to \(t\ge0\) with endpoint tending to infinity,
\(t/2\le\kappa_i,\ t\eta_i\to0\) uniformly. On \(U'\) set
\[
 \widetilde B_t=B_{t/2}'-t C',\qquad
 \widetilde{\mathbf M}_t=\mathbf M_{t/2}+(t/2)\mathbf H .
\]
The boundary dominates \(R(P')\) as in \eqref{ca:nv-mori},
the b-part is semiample and the adjoint class is \(tP'\).
Exactly \(\widetilde a_t=a_{t/2}+t E\), since transforming
the old adjoint costs \((t/2)e_H\) in discrepancy and the new
terms contribute \(t(C')^*-(t/2)e_H\). Thus the family is klt
and nondecreasing. For any growing parameter \eqref{ca:nv-signed}
for \(a_{t/2}\) implies \eqref{ca:nv-signed} for \(P'\) and
\(\widetilde a_t\), since \(a_{t/2}\le\widetilde a_t\),
\(E\le\widetilde a_t/t\) and scaling is fixed on the subsequence.

On the actual generic fibre \(F\) of \(g\), \(P'\sim_\Q0\).
At any chosen growing parameter the restrictions are effective
generalized klt Calabi--Yau data with boundary at least
\(R(P'|_F)\), satisfying the signed condition at all prime orders
after subsequence and fixed scaling. Proposition~\ref{ca:torsion}
bounds the least principalizing integer \(q>0\), by applying it
to any subsequence with unbounded order. Pass to constant \(q\).
For a function \(\phi\) giving this principalization we have on \(U'\)
\begin{equation}\label{ca:nv-descent}
 qP'-\operatorname{div}\phi=g^*H_W
\end{equation}
with \(H_W\) ample \(\Q\)-Cartier. Indeed semiampleness gives
rational linear equivalence to such a pullback. Absorb the vertical
rational principal difference into \(H_W\), since its function
is constant on the normal proper generic fibre.

For \(W\) a point this already gives bounded-degree sections.
Otherwise \(W\) has Fano type by Proposition~\ref{main:projection}.
Normalize by \(s=t/q\) for total class \(s\,g^*H_W\).
The pure pullback has protected denominators by
\eqref{ca:nv-descent}, since they divide those of \(P'\).
Phases change only by fixed scaling and integral orders.
Apply Proposition~\ref{main:projection} and
Corollary~\ref{main:family} over \(W\) with ground base
\(\Spec K_0\). Each rank-one step gives nondecreasing generalized
klt data with semiample b-part, total a parameter multiple of the
pure pullback, and trace protecting denominators after bounded scaling.
At each prime order the new discrepancy is at least a fixed
positive multiple of the actual minimum of the previous discrepancy
divided by restriction multiplicity, uniformly in the parameter. For positive parameters the two adjoint pullback
errors cancel in this projection. Dimension bounds the step count.
A final birational pushforward preserves discrepancies and denominator
tests since no base prime is lost. Small \(\Q\)-factorialization of
\(W\) keeps the pulled polarization nef and big.

At each step and growing parameter, pass to the subsequence with
one fixed multiplier in \eqref{ca:nv-signed} upstairs.
As projected discrepancy tends to zero the actual minimum does too.
A lift of multiplicity \(m\) has pure pullback phase \(m\) times
the base phase. Apply Theorem~\ref{main:trait}(iii) to the generalized
Calabi--Yau data over the intermediate base. This gives
\eqref{ca:nv-signed} downstairs with bounds in the actual minima
after another fixed multiplication, uniform by the factorial argument
there. Replacing minima by projected discrepancies up to a fixed
factor preserves both bounds. All parameter rescalings are by
bounded fixed factors on subsequences. This gives the hypotheses
in lower dimension.
\end{proof}

For \(\dim W>0\) induction yields sections of bounded degree for the possibly
scaled \(H_W\). For a point take constants. By \eqref{ca:nv-descent} of \hyperref[res:s3-nv-descent]{Lemma~\ref*{res:s3-nv-descent}}, send
\(0\ne s\in S(lH_W)\) to \(g^*s/\phi^l\in S(lqP')\),
absorbing fixed scaling into \(l\). Since \(\mathbf H\ge(P')^*\)
by \eqref{ca:nv-error}, these give bounded-degree sections on
\(V\), contradicting \eqref{ca:nv-missing}.
\end{proof}

\subsection{Cutoffs and the field of sections}\label{main:cutoff-section}

For \cite[Appendix~C]{UC} we retain one zero order and use first
variation. Cartier expansion allows order errors tending to zero
and unbounded marking index.

\subsubsection{The fields}

Let \(V\) be projective of Fano type over an actual ground field
\(K\), with \(H^0(V,\cO_V)=K\) and bounded total dimension.
Let \(a\) be the discrepancy of an effective generalized lc
Calabi--Yau marking with rational semiample b-part. Call its
zero orders floor orders. Let \(D\ge0\) be nef, big and
\(\Q\)-Cartier, also denoting its b-pullback by \(D\).
Assume \(a+D\) is klt with effective trace, obtained by adding
\(D\) to the b-part at fixed total adjoint.
For rational \(0<\gamma\le1\) assume
\begin{equation}\label{main:two-gaps}
\begin{aligned}
 &a(P)=0\ \text{or}\ a(P)\ge\gamma
 &&\text{at every prime order},\\
 &D(Q)=0\ \text{or}\ D(Q)\ge\gamma
 &&\text{at every nonfloor prime on }V .
\end{aligned}
\end{equation}
In the angular application these follow from a fixed index and
a covering prime calculation. The second test is only on \(V\).

Take a \(\Q\)-factorial \(U\to V\) extracting precisely the
exceptional floor orders with \(D\le1\). They have discrepancy
\(\le1/2\) for the klt marking \(a+D/2\), hence are finite.
Indeed on a log resolution orders of discrepancy below one are
monomial on the reduced marking with integral weights bounded
for each input. The extraction has Fano type by
Lemma~\ref{ca:retain} for \(a\) after small \(\Q\)-factorialization.
Thus \(D_U\) has coefficients at most one, positive on all floor
primes. The second bound of \eqref{main:two-gaps} persists since
only floor primes were extracted.

For rational \(0<\beta\le1\) put
\[
 I_\beta=\{Q\text{ prime order}:a(Q)=0,\ D(Q)\le\beta\},
 \qquad P_\beta=D_U-\sum_{Q\in I_\beta}D(Q)Q.
\]
All these primes occur on \(U\). Run a \(P_\beta\)-program to
a semiample model \(X=U_\beta\to W=W_\beta\). The effective transform
is trivial up to \(\Q\)-linear equivalence on the generic fibre,
hence vertical. Thus the principal adjustment to a pullback comes
from \(W\), giving the exact pullback of an effective ample
\(\Q\)-Cartier \(D_W\). For its b-pullback \(P\) the program gives
\begin{equation}\label{main:cutoff-sign}
 0\le P\le P_\beta^*\le D,\qquad
 D_X=P_X+\sum_{Q\in I_\beta}D(Q)Q_X.
\end{equation}
No prime in \(I_\beta\) is contracted. Its coefficient is zero,
whereas contraction gives positive graph error and nonnegative
pulled-back transform. Thus \(P(Q)=0\) on \(I_\beta\).
By section equality through the program and ampleness,
the field \(K_\beta\subset K(V)\) generated by all \(S(jP_\beta)\),
\(j\ge1\), equals \(K(W)\). Properness, normality and the contraction
condition make it relatively algebraically closed in \(K(V)\).
These fields decrease with \(\beta\), each strict decrease lowering
transcendence degree.

\begin{proposition}[A cutoff for the field generated by sections]\label{main:cutoff}
The constants below depend only on total dimension and \(\gamma\).
\begin{enumerate}
\item Put \(H_0=D_W/\beta\). On some extraction \(W'\to W\)
the positive coefficients of the pullback \(H\) admit a uniform
positive lower bound. Here \(W'\) is \(\Q\)-factorial of Fano type
with a uniform positive bare discrepancy gap. For some fixed \(C>0\),
\(S(C H_0)\) generates \(K_\beta\) over \(K\).\prooflater[conclusion]{main:cutoff-1}
\item In any sequence of inputs, allowing varying \(\beta\),
suppose for all \(T\in I_\beta\) and rational \(m>0\)
\begin{equation}\label{main:approx}
 T(f)\le\eta_i m D(T)
 \quad (0\ne f\in S(mD)),\qquad \eta_i\longrightarrow0^+ .
\end{equation}
Eventually every \(T\in I_\beta\) is horizontal over \(W\),
equivalently trivial on \(K_\beta\).\prooflater[conclusion]{main:cutoff-2}
\end{enumerate}
\end{proposition}

Equivalently \eqref{main:approx} requires \(T(G)\le(1+\eta_i)D(T)\)
for every effective \(G\sim_\Q D\). Powers reduce to integral \(m\).

\subsubsection{An ordinary gap after rounding}

\proofstep{main:cutoff}{a}
\begin{sublemma}[Displaying the small thresholds on the base]\label{res:s3-cutoff-display}
In Proposition~\ref{main:cutoff} assume \(\dim W>0\). Put \(t=\gamma/4\), \(A=a+t((D-P)/\beta+P)\) and \(b=b_A^{X/W}\). There are uniform \(c,\delta_0>0\) giving \eqref{main:sum-gap} and a \(\Q\)-factorial Fano type extraction \(W'\to W\) displaying all \(P_0\) with \(b(P_0)<\delta_0\). It has a uniform bare gap. The positive coefficients of the pullback \(H\) of \(H_0=D_W/\beta\) are at least \(c\gamma/2\), and the effective \(D_0\) defined by the chosen covering primes has coefficients at least \(3\gamma/4\) on \(\Supp H\).
\end{sublemma}
\begin{proof}
Assume \(\dim W>0\), the point case being immediate. On \(X\) put
\(t=\gamma/4\) and \(A=a+t((D-P)/\beta+P)\).
This adds \(tD/\beta\) to the b-part and the pullback of
\(t(1-\beta)H_0\) to the adjoint. It is klt by
\eqref{main:cutoff-sign} and \(D>0\) at floors. The trace is
effective. At surviving floors the increment, \(tD(Q)/\beta\)
on \(I_\beta\) and \(tD(Q)\) elsewhere, is at most \(t\).
At other primes \(A(Q)=a(Q)+tD(Q)\le1\).

For prime orders over \(W\) write \(b(P_0)=b_A^{X/W}(P_0)\).
If \(H_0(P_0)>0\), every prime lift \(v|=eP_0\) satisfies
\begin{equation}\label{main:cheap}
 A(v)+t(1-\beta)e H_0(P_0)=a(v)+tD(v)/\beta\ge t .
\end{equation}
Indeed \(P(v)>0\) excludes \(I_\beta\), and positive \(a(v)\)
is at least \(\gamma\). Hence for some uniform \(c>0\)
\begin{equation}\label{main:sum-gap}
 b(P_0)+H_0(P_0)\ge c\qquad\text{if } H_0(P_0)>0 .
\end{equation}
Otherwise Theorem~\ref{main:trait}(i) with \(h_i=H_0(P_{0,i})\)
contradicts \eqref{main:cheap}. For a prime \(Q\) on \(W\)
with \(H_0(Q)>0\), any covering prime \(T|=m_Q Q\) on \(X\)
has \(D(T)=P(T)\). On a floor this gives \(b(Q)\le tD_W(Q)\),
so \(H_0(Q)\ge c/(1+t)\). Otherwise \(D(T)\ge\gamma\).
For \(m_Q\ge2/c\), \(b(Q)\le1/m_Q\) and \eqref{main:sum-gap}
give \(H_0(Q)\ge c/2\). For \(m_Q<2/c\),
\(H_0(Q)=D(T)/(m_Q\beta)\ge c\gamma/2\).
Thus \(H_0(Q)\ge c\gamma/2\) throughout, and
\(1-A(T)\ge(1-t)\gamma\) by the floor bound or \(a(T)+D(T)\le1\).

By Theorem~\ref{main:trait}(i) fix
\(0<\delta_0<\min(1,c/2)\) so \(b(P_0)<\delta_0\) gives
a prime lift with \(A<t\). Such exceptional \(P_0\) are finite
by the discrepancy bound below one for this klt marking.
The lifts are floors by \eqref{main:two-gaps} and nonnegativity
of the increment. Lemma~\ref{ca:retain} for \(a\) extracts them
simultaneously. Apply Lemma~\ref{main:display}, taking arbitrary
covering primes over original primes of \(W\), to get
\(X'\to W'\) with these vertical primes. Both markings are crepant
since their adjoints come from \(W\), and effective on \(X'\)
by choice of lifts. By \eqref{main:sum-gap} and the preceding
bounds, positive coefficients of \(H\) on \(W'\) are at least
\(c\gamma/2\). Using the unique covering primes \(T_Q\), put
\(D_0(Q)=1-A(T_Q)/m_Q\). Then \(D_0\ge0\) and
\(D_0\ge3\gamma/4\) on \(\Supp H\), also at new primes by
\(A(T_Q)<t\). Proposition~\ref{main:upper} gives
\(A_{W',D_0}(P_0)\ge b(P_0)\). All orders with \(b<\delta_0\)
appear on \(W'\), with bare discrepancy one. This proves the gap.
\end{proof}

\proofstep{main:cutoff}{b}
\begin{sublemma}[Preserving a bare gap after rounding]\label{res:s3-cutoff-round}
On \(W'\) of \hyperref[res:s3-cutoff-display]{Lemma~\ref*{res:s3-cutoff-display}}, for a sufficiently large fixed integer \(m\), the integral \(N\) obtained by subtracting the reduced support of \(H\) from \(\lfloor mH\rfloor\) satisfies \(mH/2\le N\le mH\). The \(N\)-program gives a model \(W^+\) with \(N^+\) nef and big, satisfying \eqref{main:round-gap} with a uniform positive bare discrepancy gap.
\end{sublemma}
\begin{proof}
For large fixed \(m\in\Z\), subtract one from each positive
coefficient of \(\lfloor mH\rfloor\) to get integral
\(N=mH-Q_0\ge mH/2\), with \(\Supp Q_0=\Supp H\) and coefficients
of \(Q_0\) in \([1,2]\) there. Run an \(N\)-program to a nef big
model \(W^+\), lifting to \(X'\) as in \S\ref{main:change}. On a graph,
\begin{equation}\label{main:round-sign}
 e_H=(H^+)^*-H^*\ge0,\qquad
 m e_H\le (Q_0^+)^*-Q_0^* .
\end{equation}
The first sign follows by negativity and nefness of \(H\), the
second by the \(N\)-program. As in \eqref{main:lower}, the adjoint
changes by the pullback of \(t(1-\beta)e_H\). The horizontal
marking stays effective and generically klt. Apply the signed
comparison \eqref{main:U} on the changed total model with the
same covering primes at surviving divisors. Since
\(D_0^+\ge\gamma Q_0^+/4\),
\begin{align}
 A_{W^+}(P_0)
 &\ge b(P_0)-t(1-\beta)e_H(P_0)+(D_0^+)^*(P_0) \notag\\
 &\ge b(P_0)+(\gamma/4-t/m)(Q_0^+)^*(P_0). \label{main:round-gap}
\end{align}
If \(b(P_0)<\delta_0\), then \(P_0\) is displayed on \(W'\).
For \(H(P_0)>0\) the final factor is at least one by
\eqref{main:round-sign}. For \(H(P_0)=0\) its zero \(N\)-coefficient
and effective transform preclude contraction. All other orders have
\(b(P_0)\ge\delta_0\), giving a uniform bare gap on \(W^+\).
\end{proof}
\begin{proof}[Conclusion of the proof of Proposition~\ref{main:cutoff}\textup{(1)}]\phantomsection\label{prf:main:cutoff-1}
For \(\dim W>0\), use \hyperref[res:s3-cutoff-round]{Lemma~\ref*{res:s3-cutoff-round}}. By Theorem~\ref{ca:polarized} a bounded multiple of \(N^+\)
gives a birational system. Pulling its sections through the program
with \(N\le mH\) gives generators of \(K_\beta\) in \(S(C H_0)\),
proving (1).
\end{proof}

\subsubsection{A section for one prescribed order}

\proofstep{main:cutoff}{c}
\begin{sublemma}[A lift and a section for a prescribed zero order]\label{res:s3-prescribed}
In Proposition~\ref{main:cutoff} with \(\dim W>0\), use the small \(\Q\)-factorialization of \(W\) below and write \(A_W\) for its bare discrepancy. With \(C\) from part \textup{(1)}, one can choose an absolute \(p\)-basis \(z_j\in S(C H_0)\) of \(K_\beta\) with volume form \(\omega=\bigwedge_j dz_j\), independent of \(P_0\). For every prime order \(P_0\) with \(a_W(P_0)=b_a^{X/W}(P_0)=0\), there is a prime lift \(v|=eP_0\) with \(a(v)=0\) satisfying \eqref{main:cheap-lift}, and a nonzero section \(b_*\) satisfying \eqref{main:b-section}. The constants are uniform, while \(m_*>0\) and \(b_*\) may depend on the input and \(P_0\).
\end{sublemma}
\begin{proof}
Use a small \(\Q\)-factorialization of \(W\) via
Lemma~\ref{main:display} with empty exceptional list and the
original covering primes on \(X\). This preserves effectivity
on the total space, both discrepancy functions, the prime
coefficients on \(W\) and the systems of \(H_0\).
Keep the original base for the extraction \(W'\to W\) in (1).

Let \(a_W(P_0)=b_a^{X/W}(P_0)\) be the actual minimum.
If \(a_W(P_0)=0\), apply Proposition~\ref{ca:variation} to
\(a,A\) over the \(\Q\)-factorial base, with gap \(\gamma\)
off the zeros of \(a\). This gives a prime \(v|=eP_0\) with
\(a(v)=0\), \(A(v)/e\le C'A_W(P_0)\) for the bare discrepancy
\(A_W\). Hence
\begin{equation}\label{main:cheap-lift}
 \frac{D(v)}{e\beta}
 =\frac{A(v)}{te}+(1-\beta)H_0(P_0)
 \le C'' A_W(P_0)+H_0(P_0).
\end{equation}

Adjoin a separating tuple of \(K/k\) to generators of
\(K_\beta/K\) in \(S(C H_0)\). Their absolute differentials span
\(\Omega^1_{K_\beta/k}\) by finite separability of \(K\) over
the tuple field. Select \(z_1,\ldots,z_r\) giving a differential
basis, hence a \(p\)-basis over the perfect constants, where
\(r=\operatorname{trdeg}_k K_\beta\). For
\(\omega=dz_1\wedge\cdots\wedge dz_r\) and any primitive \(P_0\),
\(\nu_{\log,P_0}(\omega)\ge-rC H_0(P_0)\). Indeed
\(dz_j=z_j\,d\log z_j\) and the log wedge has at most one simple
pole. If all \(z_j\) are regular the log order is at least one.
The lower bound on positive coefficients of \(H_0\) on \(W\)
thus gives \((-\divisor_W\omega)_+\le C_2H_0\) for fixed \(C_2>0\).

For each \(P_0\) with \(a_W(P_0)=0\) take the effective generalized
lc marking on \(W\) retaining \(P_0\) from
Proposition~\ref{main:zero-descent}. Its base \(B\) is a point
over \(K\), over which \(X\) has Fano type and \(a\) is Calabi--Yau.
Adjust the projected b-part \(\mathbf H\) by a rational principal
term for zero adjoint in frame \(\omega\). The discrepancy
\(\nu_{\log,R}(\omega)+\mathbf H(R)\) vanishes at \(P_0\)
and is at most one on primes of \(W\). A nonzero rational section
\(b_*\) of a generated Cartier multiple \(m_*\mathbf H\) on a
determination therefore satisfies
\begin{align}
 P_0(b_*)&\ge m_*\,\nu_{\log,P_0}(\omega),\notag\\
 Q(b_*)&\ge m_*\ord_Q\omega
 \quad\text{for all primes on }W,\qquad
 b_*\in S(m_* C_2 H_0).\label{main:b-section}
\end{align}
Both \(b_*,m_*\) may depend on the example and \(P_0\), with no
index bound. By \eqref{main:cutoff-sign},
\(b_*\in S(m_*C_2D/\beta)\) on the original field.
\end{proof}

\begin{proof}[Conclusion of the proof of Proposition~\ref{main:cutoff}\textup{(2)}]\phantomsection\label{prf:main:cutoff-2}
Suppose \(T\in I_\beta\)
restricts to \(eP_0\). Then \(a_W(P_0)=0\) and \(H_0(P_0)=0\)
since \(P(T)=0\). All \(z_j\) are regular there, so
\eqref{main:b-section} of \hyperref[res:s3-prescribed]{Lemma~\ref*{res:s3-prescribed}} and \eqref{main:approx} give
\(e\le T(b_*)/m_*\le\eta_i C_2 D(T)/\beta\le\eta_i C_2\),
eventually impossible.
\end{proof}

\subsubsection{Cartier expansion with a varying index}

For orders of \(D\)-value far above \(\beta\) we insert the
correcting section before Cartier with a model-dependent exponent.

\begin{lemma}[Expansion at a zero order on the base]\label{main:expansion}
For sufficiently large fixed \(C_4\), assume \(a_W(P_0)=0\)
and \(P_0\ge0\) on \(S(C_4 H_0)\setminus\{0\}\). With
\(u_*=P_0(b_*)/m_*\) from \eqref{main:b-section},
\[
 u_*\ge1,\qquad H_0(P_0)\le u_*,
 \qquad A_W(P_0)\le (1+C_2)u_* .
\]
All constants are independent of \(\beta,m_*\) and the Cartier period of \(H_0\).
\end{lemma}

\begin{proof}
Take \(C_4\ge C\), making all \(z_j\) regular at \(P_0\).
Then \eqref{main:b-section} of \hyperref[res:s3-prescribed]{Lemma~\ref*{res:s3-prescribed}} gives \(u_*\ge1\).
For \(q=p^e>m_*\) set \(h=\lceil(q-1)/m_*\rceil\), so
\(0\le hm_*+1-q<m_*\). For \(0\ne g\in S(qH_0)\), the absolute
\(p\)-basis and top Cartier give, with entrywise bounds,
\[
 b_*^h g=\sum_{0\le I<q} c_I^q z^I,\qquad
 c_I\omega=\mathcal C^e\!\left(b_*^h g z^{(q-1)\mathbf1-I}\omega\right).
\]
We claim one uniform enlargement of \(C_4\) gives
\begin{equation}\label{main:uniform-coefficients}
 c_I\in S(C_4 H_0)
 \quad\text{for all }q>m_*, I,g .
\end{equation}
For \(c_I\ne0\), at a prime \(Q\) of \(W\) put \(r_Q=\ord_Q\omega\).
The DVR estimate and \eqref{main:b-section} give
\[
 Q(c_I)+r_Q\ \ge\
 \left\lfloor
 \frac{(hm_*+1)r_Q-(1+rC)qH_0(Q)}q
 \right\rfloor .
\]
If \(H_0(Q)=0\), the right side is at least \(r_Q\ge0\).
Otherwise
\[
 Q(c_I)\ \ge\ -(1+rC)H_0(Q)
 +\frac{hm_*+1-q}{q}r_Q-1.
\]
The factor of \(r_Q\) lies in \([0,1)\) and \(r_Q\ge-C_2H_0(Q)\).
The positive coefficient bound on \(H_0\) absorbs the unit loss,
proving \eqref{main:uniform-coefficients}.

Thus \(P_0(c_I)\ge0\) for \(c_I\ne0\), so
\(hP_0(b_*)+P_0(g)\ge0\). On this model choose \(l>0\)
with \(lH_0\) Cartier and generated. A section \(g\) of
\(l\lfloor q/l\rfloor H_0\) avoiding the centre of \(P_0\)
lies in \(S(qH_0)\) by effectivity. Hence
\(l\lfloor q/l\rfloor H_0(P_0)\le hP_0(b_*)\).
Divide by \(q\) and pass to the limit on this model to get
\(H_0(P_0)\le u_*\), even for \(p\mid l\) or \(p\mid m_*\).
Finally on the \(\Q\)-factorial model,
\[
 A_W(P_0)=\nu_{\log,P_0}(\omega)
 -(\divisor_W\omega)^*(P_0)
 \le u_*+C_2 H_0(P_0).
\]
\end{proof}

\subsubsection{Exact triviality on a field}

\begin{proposition}[Stabilization of the fields of sections]\label{main:saturation}
In a sequence as above take varying \(L\ge1\), fixed \(C_0\)
and finite lists \(0\ne f_j\in S(C_0LD)\) of arbitrary length.
Assume \eqref{main:approx} uniformly with \(\eta_i\to0\) at
all floor orders nonnegative on the \(f_j\). After a subsequence
there are fields \(K_*\subset K(V)\) of fixed transcendence degree
over their respective \(K\) and a fixed \(B_*\) such that
\begin{enumerate}
\item for each fixed \(C'>0\), eventually \(S(C'LD)\subset K_*\),
and \(S(B_*LD)\) generates \(K_*\) over \(K\),
\item any floor order nonnegative on all \(f_j\) and all nonzero
elements of \(S(B_*LD)\) is trivial on \(K_*\), for all large terms,
\item if \(K_*\ne K\), some projective \(\Q\)-factorial Fano type
model \(W''\) of \(K_*\) carries an integral nef big Weil divisor
\(N''\ge0\) giving a birational system. For some fixed \(m'>0\)
and each fixed integer \(n>0\), eventually
\(S(nLD)\subset S(nN'')\subset S(nm'LD)\).
The right inclusion holds simultaneously for all \(n\).
If \(K_*=K\), eventually \(S(nLD)=K\) for each fixed \(n\).
\end{enumerate}
\end{proposition}

\begin{proof}
Replacing \(L\) by \(\lceil L\rceil\) costs at most a factor two
in the constants. After a subsequence choose rational
\(0<c_1\le1\), \(C_0c_1<1\), and rational cutoffs with
\[
 \beta_1=c_1/L,\qquad 0<\beta_0\le\beta_1,\qquad
 L\beta_0\to0,\qquad K_{\beta_0}=K_{\beta_1}=:K_* .
\]
Indeed pass to limits in \([0,\infty]\) of the scaled locations
of the at most \(\dim V\) strict field changes. Take \(c_1\)
below all positive limits and let \(L\beta_0\to0\) more slowly
than all locations tending to zero. Fix the transcendence degree
by a further subsequence.

For \(T\in I_{\beta_1}\), \(T(f_j)\ge-C_0LD(T)>-1\), hence
\(T(f_j)\ge0\). Proposition~\ref{main:cutoff}(2) makes these
\(T\) eventually trivial on \(K_*\). For each fixed \(C'>0\),
integrality likewise precludes poles of elements of \(S(C'LD)\)
along \(I_{\beta_0}\) eventually. Thus they lie in
\(S(C'LP_{\beta_0})\subset K_*\), so nonzero ones have order zero
on \(I_{\beta_1}\). On the base at \(\beta_1\), eventually
\begin{equation}\label{main:cutoff-spaces}
 S(C'LD)=S(C'LP_{\beta_1})=S(C'LD_W)
\end{equation}
for each fixed \(C'\). The program sign and contraction give the
second equality, using surviving primes for the converse.
Intersect along decreasing rational degrees for real degrees.
Hence all \(f_j\in K_*\), and Proposition~\ref{main:cutoff}(1)
gives (1) for \(B_*\) large relative to \(C/c_1\).

If \(T\) in (2) restricts to \(e_0P_0\ne0\) on \(K_*\), then
\(a_W(P_0)=0\). With \(B_*\ge C_4/c_1\), \eqref{main:cutoff-sign}
gives \(P_0\ge0\) on \(S(C_4H_0)\setminus\{0\}\) at \(\beta=\beta_1\).
The possibly different lift \(v|=eP_0\) of \eqref{main:cheap-lift} in \hyperref[res:s3-prescribed]{Lemma~\ref*{res:s3-prescribed}}
has \(a(v)=0\) and is nonnegative on the \(f_j\) since they lie
in \(K_*\). By \eqref{main:approx}, \eqref{main:b-section} and
Lemma~\ref{main:expansion},
\[
 0<\frac{P_0(b_*)}{m_*}=\frac{v(b_*)}{em_*}
 \le \eta_i C_2\frac{D(v)}{e\beta}
 \le \eta_i C_2(C''A_W(P_0)+H_0(P_0))
 \le \eta_i C_6\frac{P_0(b_*)}{m_*}.
\]
This contradiction for large \(i\) proves exact triviality.

For (3) return to \(W'\) of \hyperref[res:s3-cutoff-display]{Lemma~\ref*{res:s3-cutoff-display}} over the original \(W\).
At positive transcendence degree, the lower coefficient bound
for \(H\) and \(L\beta_1=c_1\) give a fixed large integer \(m'\)
such that \(N'=\lfloor m'LD_W^*\rfloor\) on \(W'\) dominates
both \(LD_W^*\) and \(C D_W^*/\beta_1\). Thus \(S(N')\) is
birational. Run an \(N'\)-program to a nef big integral trace
\(N''\) on a \(\Q\)-factorial Fano type model. For each fixed \(n\),
\eqref{main:cutoff-spaces} and the program sign give, eventually,
\[
 S(nLD)\subset S(nN')=S(nN'')\subset S(nm'LD).
\]
The last inclusion uses just \(N'\le m'L D_W^*\) and
\eqref{main:cutoff-sign}, hence is simultaneous. The point case
follows from part~(1).
\end{proof}

\subsection{A phase bound at a varying scale}\label{ca:phase-section}

Following \cite[Lemma~C.2, pp.~40--45]{UC}, use approximate
essentiality throughout, including every positive component of
\(D\) at the first threshold. All generic fibres are actual.
We use Propositions~\ref{ca:high-index} and~\ref{ca:torsion}.

As in Proposition~\ref{main:cutoff}, \(V\) is projective of Fano
type over the actual ground field, \(a\) the discrepancy
of an effective generalized lc Calabi--Yau with rational semiample
b-part, and \(D\ge0\) nef big \(\Q\)-Cartier, also denoting its
b-pullback. Assume \(a+D\) klt with effective trace and
\eqref{main:two-gaps} for fixed \(\gamma>0\).
On \(U\) extract exceptional floor primes (\(a=0\)) with
\(D\le1\) as in Proposition~\ref{main:cutoff}. For \(0<\beta\le1\)
write \(I_\beta=\{Q:a(Q)=0,\ D(Q)\le\beta\}\) and \(K_\beta\)
for the function field of \(W_\beta\) in \(U_\beta\to W_\beta\).

\begin{proposition}[A uniform bound for phases at floor orders]\label{ca:phase}
In bounded total dimension consider a sequence with varying \(L\ge1\).
On every subsequence with \(a(T)=0,\ LD(T)\to0\) suppose
\begin{equation}\label{ca:approximate}
 T(\Gamma)\le(1+\eta_i)D(T)
 \qquad\text{for all effective }\Gamma\sim_{\Q}D ,
 \qquad \eta_i\to0^+ .
\end{equation}
The error is uniform in \(\Gamma\) at each order. Let \(\ell\)
be a rational principal order (pullbacks of a rational multiple of a
function divisor) and \(G\ge0\) rational with \(G\sim_\Q c_g LD\),
\(c_g L\in\Q,\ 0\le c_g=O(1)\). Suppose each nonfloor prime \(Q\)
on \(V\) admits \(p_Q\in\Z\) with \(|p_Q-\ell(Q)|\le G(Q)\).
Then for some fixed integer \(q>0\), uniformly on such sequences,
\begin{equation}\label{ca:phase-bound}
 \operatorname{dist}(q\ell(T),\Z)=O(LD(T))
 \qquad(a(T)=0,\ LD(T)\to0).
\end{equation}
\end{proposition}

\begin{proof}
Replace \(L\) by its ceiling, rescaling \(c_g\). The nonfloor
test persists on \(U\), since only floors were extracted.
At small floor tests,
\begin{equation}\label{ca:G-bound}
 0\le G(T)\le c_g L(1+\eta_i)D(T) .
\end{equation}
Apply \eqref{ca:approximate} to \(G/(c_g L)\) if \(c_g>0\).
Otherwise \(G=0\) by projectivity.

\smallskip\noindent\emph{The first failing field.}
Failure gives a subsequence of primitive tests with
\begin{equation}\label{ca:failure}
 a(T)=0,\quad \beta=D(T),\quad L\beta\to0,\quad
 \frac{\operatorname{dist}(q\ell(T),\Z)}{L\beta}\to\infty
 \quad\text{for every fixed }q\ge1 .
\end{equation}
Indeed choose failure at \(i!\) with ratio above \(i\cdot i!\)
and \(L\beta<1/i\), then use the triangle inequality for each
fixed divisor of \(i!\). Maximize the eventually constant
transcendence degree of \(K_\beta\) among such sequences.
On \(I_\beta\), \eqref{ca:approximate} holds with common vanishing
error, else choose a violating sequence. Thus all its orders,
including \(T\), are eventually horizontal over \(K_\beta\)
by Proposition~\ref{main:cutoff}.

Take the first coefficient cutoff \(\tau\) giving \(K_\tau=K_\beta\).
Before any coefficient the field is full by bigness, so
\(0<\tau\le\beta,\ L\tau\to0\). Strictly larger cutoff fields
have higher transcendence degree by relative algebraic closedness.
Thus after fixed positive integral multiplication of \(\ell,G\),
\begin{equation}\label{ca:smaller}
 \operatorname{dist}(\ell(Q),\Z)\le C LD(Q)
 \qquad (a(Q)=0,\ D(Q)<\tau).
\end{equation}
Otherwise the factorial choice at smaller coefficients violates
maximality. Fixed multiplications preserve \eqref{ca:failure}.

\proofstep{ca:phase}{a}
\begin{sublemma}[The threshold at a failing endpoint]\label{res:s3-endpoint}
In the proof of Proposition~\ref{ca:phase}, take the sequence of \eqref{ca:failure} maximizing the transcendence degree of \(K_\beta\). Let \(\tau\) be the first coefficient cutoff with \(K_\tau=K_\beta\). Suppose no fixed multiplication extends \eqref{ca:smaller} through \(D(Q)=\tau\). For failing endpoint primes \(S\) on a subsequence, the divisor \(\Sigma\) below gives a threshold \(\tau\le t\le(1+\eta_i)\tau\). On the semiample nonbig output \(X\to W\), \(S_X\) is horizontal and big on the actual generic fibre, where \eqref{ca:threshold-est} holds. Subsequent program models over \(W\) satisfy \eqref{ca:error}.
\end{sublemma}
\begin{proof}
If no further fixed multiplication extends \eqref{ca:smaller}
to \(D(Q)=\tau\), take failing primes \(S\) as in
\eqref{ca:failure} at this scale. They occur on \(U\).
Set \(\gamma'=\gamma/4\) and
\[
 \Sigma=S+\sum_{\substack{Q\ne S\text{ on }U\\D(Q)>0}}
 \gamma'\min(1,D(Q)/\tau)\,Q .
\]
The trace boundary of \(a\) dominates \(\Sigma\), since on its
nonfloor support \(1-a(Q)\ge D(Q)\ge\gamma\) by
\eqref{main:two-gaps}. The pseudo-effective threshold \(t\)
of \(D_U-t\Sigma\) is rational with effective rational
representative at threshold by Fano type geography. Since
\(D_U-\tau\Sigma\ge0\), \(\tau\le t\le(1+\eta_i)\tau\).
Indeed adding \(t\Sigma\) to the threshold representative
gives an effective representative of \(D_U\) of order at least
\(t\) at \(S\), itself the pullback of its effective pushforward
by the principal identity. Enlarge \(\eta_i\) rationally if needed.

Run the threshold program to a semiample nonbig model \(X\to W\).
On its actual generic fibre let \(A\preceq B\) mean \(B-A\)
is rationally linearly equivalent to an effective divisor.
With subscripts for traces,
\begin{equation}\label{ca:threshold-est}
 D_X\sim_{\Q}t\Sigma_X,\qquad
 \sum_{Q\ne S}D(Q)Q_X\preceq 2\eta_i\tau S_X .
\end{equation}
Indeed \(D_X-t\Sigma_X\) has coefficient at least \(-\eta_i\tau\)
at \(S_X\) and at least \(D(Q)/2\) elsewhere for large \(i\).
Bigness of \(D_X\) on the fibre forces \(S_X\) to survive,
horizontal and big there. For any subsequent program model \(Y\)
over \(W\), on a common graph with stars for Cartier pullbacks,
\begin{equation}\label{ca:error}
 0\le e_D=D_Y^*-D\le t(\Sigma_Y^*-\Sigma_U^*) .
\end{equation}
This follows by nef negativity for \(D\), the threshold program
sign and subsequent crepancy of the semiample class over \(W\).
\end{proof}

\proofstep{ca:phase}{b}
\begin{sublemma}[Rounding a signed residue to obtain a large index]\label{res:s3-residual}
In \hyperref[res:s3-endpoint]{Lemma~\ref*{res:s3-endpoint}}, after passage to a subsequence there are signed integers \(m_i\ne0\) satisfying \eqref{ca:residual}. One can round \(m\ell_X\) to an integral \(N=m\ell_X+n\) as below, with \(N\) not pseudo-effective over \(W\). The resulting Mori contraction \(Y\to B\) has actual generic fibre \(F\) with ample integral \(H=-N_Y|_F\) and \(-K_F\sim_\Q I H\), \(I\to\infty\).
\end{sublemma}
\begin{proof}
On a subsequence take signed integers \(m=m_i\ne0\) with
\begin{equation}\label{ca:residual}
 \sigma=\{m\ell(S)\}\longrightarrow0^+,\qquad
 \eta_i+|m|L\tau=o(\sigma).
\end{equation}
Pass to a limit modulo one. At an irrational limit take fixed
signed multiples with limiting positive residues tending to zero
and diagonalize slowly. At a rational limit clear it by a fixed
multiple and sign the small residual \(\zeta_i\) positively.
Then \(\zeta_i/(L\tau)\to\infty\). For \(s_i\to0^+\) with
\(\eta_i+\zeta_i=o(s_i)\), multiply by \(\lfloor s_i/\zeta_i\rfloor\)
to get \eqref{ca:residual} without wrap.

Round to integral \(N=m\ell_X+n\) on \(X\), requiring at
surviving horizontal primes
\begin{align*}
 n(S_X)&=-\sigma,\\
 |n(Q_X)|&\le C|m|LD(Q)
 &&(Q\ne S,\ a(Q)=0,\ D(Q)<\tau),\\
 0\le n(Q_X)&<1         &&(Q\ne S,\ a(Q)=0,\ D(Q)\ge\tau),\\
 |n(Q_X)|&\le |m|G_X(Q_X)
 &&(a(Q)>0).
\end{align*}
Use \eqref{ca:smaller}, upward rounding and \(mp_Q\), respectively.
Choose zero off the finite supports and round arbitrarily vertically.
On the generic fibre positive errors are bounded by
\[
 C|m|LD_X+|m|G_X+\tau^{-1}\sum_{Q\ne S}D(Q)Q_X
 \preceq O(|m|L\tau+\eta_i) S_X .
\]
Here \(O\)-bounds in \(\preceq\) may always be rational nonnegative.
By \eqref{ca:threshold-est} and \eqref{ca:residual},
\(N\preceq-(\sigma-o(\sigma))S_X\), excluding relative
pseudo-effectivity. Run its program over \(W\) to a Mori
contraction \(Y\to B\). On its actual generic fibre \(F\),
\(H=-N_Y|_F\) is ample integral and the lower correction bounds give
\[
 H\preceq(\sigma+o(\sigma)) S_Y|_F,\qquad
 -K_F\succeq S_Y|_F .
\]
Indeed class comparisons push forward and restrict. The effective
crepant marking of \(a\) has coefficient one at surviving \(S_Y\)
and pseudo-effective b-part trace. The first bound forces \(S_Y\)
to survive with positive fibre degree. Relative rank one and
numerical descent on Fano type contractions \hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{§I.2.26}
give \(-K_F\sim_\Q I H\), \(I\to\infty\).
The fibre is \(\Q\)-factorial by closure of primes and klt by
Fano type.
\end{proof}

\smallskip\noindent\emph{The sign at infinity.}
For integral divisorial \(w\) on \(F\) of \hyperref[res:s3-residual]{Lemma~\ref*{res:s3-residual}} with \(A_F(w)\to0\),
ordinary comparison on the \(\Q\)-factorial model and nef
negativity give \(A_F(w)\ge a(w)+w(\Sigma_Y^*)\).
Thus \(a(w)=0\) eventually by \eqref{main:two-gaps}, and
\(w(\Sigma_U^*)\le w(\Sigma_Y^*)\to0\) by \eqref{ca:error}.
As \(D\le(\gamma')^{-1}\Sigma_U^*\), the underlying prime
appears on \(U\). Its \(\Sigma_U\)-coefficient excludes \(S\)
and all floors with \(D\ge\tau\), whose coefficients are at
least \(\gamma'\). On remaining floors this coefficient is
\(\gamma'D(Q)/\tau\), so \(D(w)\le(\gamma')^{-1}\tau A_F(w)\).
By \eqref{ca:smaller} and \eqref{ca:residual} the signed residue
of \(m\ell(w)\) is \(o(A_F(w))\), also on integral multiples
by homogeneity. By \eqref{ca:G-bound}, \eqref{ca:error} and
the principal difference of \(G\) and \(c_g LD\),
\[
 |m|w(G_Y^*)=|m|\bigl(G(w)+c_g L e_D(w)\bigr)=o(A_F(w)).
\]
The negative correction is bounded by
\(\sigma S_Y+C|m|LD_Y+|m|G_Y\), of pullback value \(o(A_F(w))\).
The additional positive corrections are below one on floor
primes whose reduced sum has order at most \(A_F(w)\). Hence
\(-o(A_F(w))\le w(n_Y^*)\le O(A_F(w))\).

On the compactified cone of integral \(H\), take bare
\(A_C\to0\) with infinity height \(u>0\). Trivial angular
restriction would make \(u\) a positive integer, impossible.
For nontrivial restriction \(w\), \eqref{ca:defect} and the
proof of Proposition~\ref{ca:high-index} give
\[
 A_C\ge A_F(w)+u,\qquad u\equiv-m\ell(w)-w(n_Y^*)\pmod{\Z}.
\]
Taking the small residue of \(m\ell(w)\) makes every term tend
to zero, hence the congruence an equality. The signs give
\(u=o(A_C)\), automatic away from infinity. This contradicts
Proposition~\ref{ca:high-index}, proving \eqref{ca:smaller}
through \(D(Q)=\tau\) after fixed multiplication.

\proofstep{ca:phase}{c}
\begin{sublemma}[Principalization on the actual cutoff fibre]\label{res:s3-principal}
In the proof of Proposition~\ref{ca:phase}, take the sequence of \eqref{ca:failure} with \(K_\tau=K_\beta\) and \eqref{ca:smaller} now valid through \(D(Q)=\tau\). Return to the cutoff contraction \(X=U_\tau\to W_\tau\). One can choose integral \(N=\ell_X+n\) satisfying \eqref{ca:correction} horizontally. On a subsequence there are a fixed integer \(q>0\) and functions \(\chi\) in the original fields such that \(\divisor(\chi)=qN\) on the actual generic fibres.
\end{sublemma}
\begin{proof}
On \(X=U_\tau\to W_\tau\), let \(R_X\) sum the primes in
\(I_\tau\) with coefficient one. They survive horizontally by
Proposition~\ref{main:cutoff}. On the generic fibre
\(D_X=\sum_{Q\in I_\tau}D(Q)Q_X\le\tau R_X\).
All other positive coefficients come from the effective semiample
pullback from \(W_\tau\), hence are vertical. Thus horizontal
nonfloor primes have coefficient zero. Round to integral
\(N=\ell_X+n\) with
\begin{equation}\label{ca:correction}
 |n|\le CLD_X+G_X
\end{equation}
horizontally by \eqref{ca:smaller} through equality and the
nonfloor hypothesis. If either sign of \(N\) fails relative
pseudo-effectivity, run its program to a Mori contraction over
\(W_\tau\). On its actual generic fibre use the opposite ample
integral \(H\). As above,
\[
 H\preceq O(L\tau)R_Y,\qquad -K_F\succeq R_Y,\qquad
 0\le D\le D_Y^*\le\tau R_Y^* .
\]
Thus \(-K_F\sim_\Q I H\), \(I\to\infty\).
If \(A_F(w)\to0\), then \(a(w)=0\), \(w(R_Y^*)\le A_F(w)\)
and \(D(w)\le\tau A_F(w)\). Apply \eqref{ca:smaller} through
equality and \eqref{ca:G-bound} to the primitive order. The
principal difference and \eqref{ca:correction} give
\[
 w(G_Y^*)=O(L\tau A_F(w)),\qquad
 |w(n_Y^*)|=O(L\tau A_F(w)).
\]
Both corrections are small in absolute value, so the same
congruence for either sign contradicts Proposition~\ref{ca:high-index}.

Both signs are therefore relatively pseudo-effective with effective
rational representatives on the generic fibre by Fano type geography.
Their sum is effective and rationally principal, hence zero.
Thus \(N\) is rationally principal there. Run an \(R_X\)-program
over \(W_\tau\) to a nef model \(Y\). On its generic fibre the
integral transform \(N_Y\) has the same b-pullback as \(N\) by
this identity. The generalized Calabi--Yau discrepancy
\(a_*=a+\tfrac12 R_Y^*\) has effective trace and semiample b-part.
It is klt by \(D\le\tau R_Y^*\) and \(D>0\) on \(a=0\).
For \(a_*(w)\to0\) we have \(a(w)=0,\ D(w)=o(\tau)\).
The primitive prime thus occurs in \(I_\tau\) on \(X\), where
\(N\) is integral, so \(N_Y^*(w)\) has phase zero.
Proposition~\ref{ca:torsion} over the actual field gives, on a
subsequence, fixed \(q\in\Z_{>0}\) and \(\divisor(\chi)=qN\)
on the generic fibre. Birationality puts \(\chi\) in the
original field.
\end{proof}

\smallskip\noindent\emph{The target on the plateau.}
With \(q,\chi\) from \hyperref[res:s3-principal]{Lemma~\ref*{res:s3-principal}}, set \(h=q\ell-\divisor(\chi)\). Then the generic fibre of \(X\to W_\tau\)
satisfies \(|h_X|\le C' LD_X+qG_X\). The original \(T\) is
horizontal since \(K_\tau=K_\beta\). As \(\divisor(\chi)\)
has integral order there, \eqref{ca:failure} gives
\(|h(T)|/(LD(T))\to\infty\). Choose integers \(J_i\to\infty\)
so slowly that \(|h(T)|/(J_i LD(T))\to\infty\).
On this actual generic fibre, for fixed rational \(0<c<1\), put
\[
 a_0=a+cD/\tau,\qquad
 a_s=a_0+\frac{s h-q|s|G}{J_i L\tau}
 \qquad(|s|\le R_i),
\]
with \(R_i\to\infty,\ R_i/J_i\to0\). These concave piecewise
affine generalized Calabi--Yau data have semiample b-part, since
up to rational principal adjustments the coefficient added on
\(D/\tau\) is \(c-q|s|c_g/J_i>0\). On \(X\) the bound on
\(|h_X|\) gives \(a_s\le c+O(R_i/J_i)<1\) at floor primes.
Elsewhere \(D_X=0\) and the increment numerator is nonpositive.
Thus all traces are effective and \(a_0\) is klt.

Each primitive order on the generic fibre with
\(a_0<\min(\gamma,c)/2\) has \(a=0,\ D<\tau/2\), hence appears
in \(I_\tau\) on \(X\). The trace bound and \eqref{ca:G-bound}
give \(|h|+qG=O(LD)\) uniformly there. Hence
\((a_s-a_0)/a_0=O(|s|/J_i)\) for fixed signed \(s\).
Theorem~\ref{ca:two-sided} over this field forces both
\(a_1,a_{-1}\) eventually klt. Yet the sign \(s h(T)=-|h(T)|\)
gives \(a_s(T)<0\). This proves \eqref{ca:phase-bound}.
\end{proof}

\subsection{Cartier trace and simultaneous section counts}
\label{wild:sec-counts}

For a common normalization of the counts in \cite[Lemma C.3(iii)]{UC},
combine the Taylor exponent body of \cite[Lemmas C.5--C.6]{UC}
with top Cartier trace over the actual field in characteristic $p$. This replaces the orbifold vanishing step of \cite[Lemma~C.4]{UC}.

\subsubsection{Interior lattice points}

Let $K/k$ be finitely generated over algebraically closed $k$,
$Y/K$ normal projective of dimension $r>0$ with $K(Y)/K$ regular.
Assume $K_Y+\Delta\sim_\Q0$ with $\Delta\ge0$ rational, and
let $N$ be an integral \(\Q\)-Cartier Weil divisor with $|N|$ birational.
For rational Weil $G$ put
\[
 S_Y(G)=\{0\}\cup\{f\in K(Y)^*:\divisor f+G\ge0\},\qquad
 V_j=S_Y(jN)\otimes_K\overline K.
\]
Regularity gives an integral geometric fibre. Use these extended
spaces in its function field even if that fibre is nonnormal.

Take separating coordinates $z_1,\ldots,z_r$ of $K(Y)/K$ and
a general smooth geometric closed point $x$ where they are étale,
on the isomorphism open of $|N|$ and off $N$ and the fixed
supports below. In parameters $z_j-z_j(x)$ let $\nu$ be the
first Taylor exponent by total degree then lexicographic order,
extended by differences to fractions. It is additive on products
with one-dimensional leaves over $\overline K$. Set
$\mathbf1=(1,\dots,1)$ and
\[
 \mathcal B=\overline{\operatorname{conv}}\left\{
 \frac{\nu(f)}j:0\ne f\in V_j,\ j\ge1\right\}
 \subset\R_{\ge0}^r .
\]
First jets of the free system near $x$ realize $0,e_1,\ldots,e_r$
in degree one, so $\mathcal B$ contains their simplex $\Sigma$.
It is bounded. For $mN$ Cartier, $f\in V_j$, multiplication and
flat base change give $f^m$ in the geometric Cartier class $jmN$.
For $f\ne0$ its divisor has order $O(j)$ at $x$ by intersection
with general hyperplanes through $x$ in a fixed embedding.
Freeness elsewhere and the tangent test at $x$ give a curve smooth
there meeting the divisor properly. Use degree directly for $r=1$.
Dividing by $m$ bounds the total degree of $\nu(f)$ linearly.

\begin{lemma}[Interior exponents in a graded linear series]\label{wild:interior}
For $t\in\Z_{>0}$ and $\alpha\in\Z_{\ge0}^r$,
\[
 \alpha+\mathbf1\in\operatorname{int}(t\mathcal B)
 \quad\Longrightarrow\quad
 \alpha=\nu(f')\quad\text{for some }0\ne f'\in V_t .
\]
\end{lemma}

\begin{proof}
Choose a separating basis $t_1,\ldots,t_b$ of $K/k$.
On the étale coordinate open use the absolute frame
$\omega=dt_1\wedge\cdots\wedge dt_b\wedge dz_1\wedge\cdots\wedge dz_r$
on a spread, $K_Y=\divisor\omega$ on the actual fibre.
Take integral $h>0$ with $\divisor\phi=h(K_Y+\Delta)$ and
$0\ne g_0\in S_Y(MN-hK_Y^+)$ for large fixed $M$, using the
positive part of $K_Y$. Indeed a required nonbase prime has
image closure of smaller dimension than the birational image.
A homogeneous polynomial in the sections vanishes there without
vanishing identically. Every section divisor contains the base
primes, so multiplication suffices. Take $x$ also off
$\divisor\phi,\divisor g_0,K_Y$, making both functions units there.

Put $q=p^l$, $u=\lfloor(q-1)/h\rfloor$, and $g_q=g_0\phi^u$.
For $f\in S_Y((qt-M)N)$ one has
\[
 \divisor(fg_q\omega)
 \ \ge\ q(K_Y-tN)+hK_Y^+-(q-1-hu)K_Y+hu\Delta
 \ \ge\ q(K_Y-tN).
\]
Top Cartier $\mathcal C^l$ preserves regularity at spread DVRs
and satisfies $\mathcal C^l(a^q\xi)=a\,\mathcal C^l(\xi)$ on
absolute volumes. Factoring the uniformizer power gives
\begin{equation}\label{wild:eq-Ct}
 \mathcal C^l(fg_q\omega)/\omega\in S_Y(tN).
\end{equation}
Here $K_Y-tN$ is integral at actual primes, even for indices
divisible by $p$.

To check the geometric Taylor operation, expand any $w\in K(Y)$
in the absolute power basis as
$w=\sum_{0\le i,j<q}c_{ij}^{\,q}t^iz^j$
with base and relative multi-indices $i,j$. In the geometric
relative frame $dz$ the Cartier coefficient is
\[
 \sum_i t^{i/q}c_{i,(q-1)\mathbf1}
 =\sum_i t^{i/q}
 \frac{\mathcal C^l(t^{(q-1)\mathbf1-i}w\,\omega)}{\omega}.
\]
In either basis top Cartier selects exponents all $q-1$ and takes
the coefficient's $q$-th root. The extra base monomial gives no
pole at any actual prime. Thus \eqref{wild:eq-Ct} puts this image
in $V_t$ for $w=fg_q$, first for actual sections, then for
$f\in V_{qt-M}$ by additivity and inverse Frobenius semilinearity
over $\overline K$. The relative rule survives translation at $x$.
Grouping completed series in this basis selects Taylor exponents
$\gamma\equiv(q-1)\mathbf1\bmod q$ and sends them to
$(\gamma-(q-1)\mathbf1)/q$.

The monoid $\Gamma=\{(j,\nu(f)):0\ne f\in V_j,\ j\ge0\}$
generates $\Z^{1+r}$ as a group by the first jets.
The point $y=(t,\alpha+\mathbf1)$ lies inside its closed cone.
A finite subset already generates the lattice and has $y$ interior
to its cone $C$. Indeed approximate the vertices of a small simplex
about $y$ by conic combinations and include their generators and the
first jets. For its monoid $S$ there is $c\in S$ with
$c+(C\cap\Z^{1+r})\subset S$. Subtracting integer parts in
nonnegative real combinations leaves lattice remainders in a
bounded set. Write each as a difference in $S$ and let $c$
be the sum of the subtrahends.

For large $q$, $qy-(M,\mathbf1)\in c+C$, giving $f\in V_{qt-M}$
with $\nu(f)=q\alpha+(q-1)\mathbf1$. The unit $g_q$ preserves
this first exponent. Cartier sends it to $\alpha$ with nonzero
coefficient and all other surviving exponents later in the order,
giving the desired element of $V_t$.
\end{proof}

\subsubsection{The common normalization}

\begin{proposition}[Simultaneous counts]\label{wild:counts}
In Proposition~\ref{main:saturation} let $K_*$ be the cutoff
field, $r=\operatorname{trdeg}_K K_*$ fixed after subsequence,
and $L$ the scale. There are fixed $B,C>0$ and $v_i>0$ such
that for each fixed integer $n>0$, eventually
\[
 \dim_K S(nLD)\le C v_i n^r,\qquad
 \dim_K\operatorname{Span}_K S(BLD)^{(n)}\ge v_i n^r.
\]
Here $U^{(n)}$ denotes the set of products of $n$ elements of $U$.
The field and order bounds in Proposition~\ref{main:saturation}
may use the same enlarged $B$.
\end{proposition}

\begin{proof}
Take $v_i=1$ in the constant-field case. Otherwise the projective
model $Y$ of $K_*$ and integral birational divisor $N$ in
Proposition~\ref{main:saturation} give, for fixed $m'$ and each
fixed $n$, eventually
$S(nLD)\subset S_Y(nN)\subset S(nm'LD)$.
Here $Y$ is \(\Q\)-factorial of Fano type. The extension $K_*/K$
is regular by \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7} on a spread of the log Fano
witness with constants $K$ and $p$ above total dimension plus one,
since regularity passes to intermediate fields. Diluting the ample
negative adjoint of a log Fano witness gives the required rational
Calabi--Yau boundary. The lemma applies. Flat base
change to $\overline K$ preserves dimensions of section spaces
and, applied to multiplication maps, of product spans.

Put $v_i=\operatorname{vol}_{\R^r}\mathcal B$ with unit lattice
cube of volume one. The $\dim V_n$ distinct initial exponents by
one-dimensional leaves give disjoint half-open unit cubes in
$n\mathcal B+[0,1]^r\subset(n+r)\mathcal B$, proving the upper
bound with $C=(1+r)^r$.

Fix integral $t>1+2r$. For $y=nu\in n\mathcal B$ write
$u_i=b_i+f_i$, $b_i$ integral, $0\le f_i<1$. Form $n$ vectors
$\alpha_j$ with coordinate $i$ equal to $b_i$ except for
$\lfloor nf_i\rfloor$ entries $b_i+1$. Their sum is
$\lfloor y\rfloor$ and every coordinate of $\alpha_j+\mathbf1-u$
lies strictly between zero and two. Hence
\[
 \alpha_j+\mathbf1\in
 u+\operatorname{int}((t-1)\Sigma)
 \subset\operatorname{int}(t\mathcal B).
\]
Lemma~\ref{wild:interior} realizes $\lfloor y\rfloor$ as initial
exponent of a product of $n$ sections of $V_t$. Their cubes
cover $n\mathcal B$, so the product span has dimension at least
$n^r v_i$. Take $B\ge tm'$ also at least the old field-generation
constant. The enlarged space still lies in $K_*$ eventually, and
nonnegativity there implies it on the smaller space.
\end{proof}

\clearpage
\section{Local systems, valuation ideals and degenerations}\label{BG-chap-klt-cones}\label{rev:II4}\markright{II.4\enspace Local systems and degenerations}

\subsection{Local systems and zero places}\label{main:systems}

Let \(f:X\to Z\) be a Fano type contraction of total dimension at most
\(d\). We may shrink about \(o\in Z\), possibly nonclosed. A zero place
is a prime order of discrepancy zero. Boundaries here are rational.

\subsubsection{A principal increment}

\begin{lemma}[A principal perturbation or a zero place]\label{main:principal-gap}
For \(j>0\) integral there is a multiple \(\lambda=\lambda(d,j)\) of \(j\)
with the following property. Let \(D\subsetneq Z\) be integral closed.
Suppose \((X,\Gamma)\) is lc, \(\Gamma\ge0\), and \(j(K_X+\Gamma)\)
is principal near \(\eta_D\). Either a zero place has centre mapping
onto \(D\), or some nonzero regular \(g\in\mathcal I_D\) near \(\eta_D\)
makes \((X,\Gamma+\lambda^{-1}\divisor f^*g)\) lc there. In the latter case
\(A_{X,\Gamma}(v)\ge v(\mathcal I_D\cO_X)/\lambda\) whenever the centre
image contains \(\eta_D\).
\end{lemma}
\begin{proof}
The coefficients lie in \(\{i/j:0\le i\le j\}\), contained in a hyperstandard
set by taking complementary fractions as seed. The negative adjoint is
relatively trivial. Take \(\lambda\) clearing \(j\) and the indices in
\hyperref[res:i5-local]{Theorem~\ref*{res:i5-local}} in \hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4}, \hyperref[formula:B4]{(B4)} through dimension \(d\).
There is a monotone lc complement \(\Gamma^+\) with a zero place \(T\)
over the generic point of \(D\), of positive ideal order.
Raise the two principal relations to the common degree and take their quotient after shrinking to get
\(\lambda(\Gamma^+-\Gamma)=\divisor f^*g\).
Indeed the difference is effective, so its function is regular by
normality and descends by \(f_*\cO_X=\cO_Z\). Unless \(T\) was already
a zero place, \(T(f^*g)>0\), giving \(g\in\mathcal I_D\).
The estimate follows by lc.
\end{proof}

\subsubsection{Variation of section divisors}

For a nonzero section \(s\) of an integral \(\Q\)-Cartier Weil divisor
\(L\), put \(A_s=L+\divisor s\). For sections write \(v(s)=v(A_s)\),
distinguishing the order of a function in a specified frame.

\begin{lemma}[Openness of the lc and klt tests in a linear system]\label{loc:pencil}
Let \(V\) be a finite-dimensional \(k\)-space of sections of \(L\)
and \(\alpha>0\) rational. If \(B\ge0\) and \((X,B)\) is lc, the closed points
\((z,[s])\in Z\times\PP(V)\) for which
\((X,B+\alpha A_s)\) is lc near \(f^{-1}(z)\) form the closed points
of an open set. The same holds with both occurrences of lc replaced
by klt. Here \(\PP(V)\) parametrizes lines.
\end{lemma}
\begin{proof}
For \(qL\) Cartier, multiplication of divisorial sheaves defines the
\(q\)-th power of the universal section on \(X\times\PP(V)\).
The sections remain independent after scalar extension. Dividing
the resulting Cartier divisor by \(q\) gives \(\mathcal A\) restricting
to the desired section divisor on every geometric fibre, by the
identity on the smooth locus and extension in codimension one.
This works for \(p\mid q\).

The geometric fibre tests are constructible. Over any integral
parameter subvariety resolve the geometric generic member, then spread
the resolution, components and intersections after a finite dominant
cover of an open. Shrink to retain projectivity, birational charts,
smoothness of the fibres of the model and strata, and the crepant
identity on each fibre. The offending components have closed images
in the product of \(Z\) with the parameter open on the cover, by
properness. Take images downstairs and use Noetherian induction.
Resolution here has dimension at most \(d\), independently of \(\dim V\).

If a good closed point were in the closure of the bad locus, take
an integral curve through it meeting a dense bad open of a component
of the closure, by successive general hyperplanes also cutting the
excluded subset. Normalize, writing the maps as \(z(t),[s(t)]\).
Define the bad geometric generic order and its resolution after a
finite extension of the curve field. Normalize again, take \(o\) over
the original point on the resulting smooth curve \(C\), and pull the
family back to \(X\times C\).

For an lc special member,
\[
 (X\times C,\ \operatorname{pr}_X^*B+\alpha\mathcal A_C+X\times\{o\})
\]
is lc near \(f^{-1}(z(o))\times\{o\}\). Use the reduced fibre and a
uniformizer of \(C\) even for inseparable covers. On a projective
log resolution its strict transform has coefficient one, with
adjunction crepant to the special pair by residue on the smooth locus
in codimension one and pullback of the \(\Q\)-Cartier adjoint.
Thus by SNC all components meeting that transform over a relevant
closed point have coefficient at most one. Apply \cite[Lemma~6.3]{LB}
there with unit ideal and exponent zero.

Spread the bad prime on a dense curve open. Its horizontal discrepancy
equals the generic one by the relative canonical formula. Its centre
closure meets the special fibre above \(z(o)\), since its intersection
with \(X\times_Z C\) is closed, proper and dominant over \(C\).
This contradicts lc. For a klt special member increase \(\alpha\)
slightly while retaining lc near the fibre on a fixed resolution.
Apply the lc result and interpolate with the klt pair \((X,B)\).
\end{proof}

\subsubsection{Averaging two members}

\begin{lemma}[Averaging and the common zero places]\label{main:average}
Let \((X,B)\) be lc with \(B\ge0\), \(M>0\) integral and \(MB\)
integral. Let \(V\) be a finite-dimensional system of
\(L=-M(K_X+B)\), with a nonzero \(a\in V\) giving
\(B_a=B+A_a/M\) lc near \(o\). For general \(b\in V\), after shrinking,
\[
 \Gamma=B+\frac{A_a+A_b}{2M}\quad\text{is lc},\qquad
 2M(K_X+\Gamma)=\divisor(ab).
\]
Its zero places are exactly the prime orders with
\(\min_{0\ne s\in V}v(A_s)=M A_{X,B}(v)\).
\end{lemma}
\begin{proof}
Lemma~\ref{loc:pencil} gives \(B_b=B+A_b/M\) lc near \(o\) for
general \(b\). If \(o\) is nonclosed, use a closed specialization
in the chosen open. Every neighbourhood of it contains \(o\).

On a log resolution of the first pair principalize the fractional
ideal \(\mathfrak b\) generated by the section functions, by principalizing
\(\mathfrak d=(\cO_X:\mathfrak b)\cap\cO_X\) and
\(\mathfrak d\mathfrak b\). The pullbacks have a fixed rational part
and a free moving part. Every zero place of the first pair is centred
at a stratum of the coefficient-one part. A general moving member
contains none of these finitely many strata, so \(b\) realizes the
minimum at every such order simultaneously.
A zero place of the average must be one for both members, hence has
the stated minimum. Conversely equality for the minimum forces equality
for both members by lc. The principal identity follows in the section frame.
\end{proof}

\subsection{Complements preserving all zero places}\label{rel:preserve-sec}

A given Cartier index allows a shorter argument for lc input,
independent of the threshold bound of Theorem~\ref{main:threshold}.

\begin{theorem}[Bounded lc complements preserving all zero places]\label{rel:preserve}
Let \(X\to Z\) be a Fano type contraction of total dimension \(d\)
in the range of \S\ref{main:inputs}. Suppose \((X,B)\) is lc,
\(B\ge0\) and \(L=-m(K_X+B)\) is Cartier and nef over \(Z\) for a
given integer \(m>0\). Near every closed base fibre there is a monotone
lc complement \(B^+=B+A/n\) with \(n(K_X+B^+)\) principal and
\((X,B+(1+\eta)A/n)\) lc for some \(\eta>0\). Equivalently \(B^+\)
has exactly the zero places of \(B\). For an lc complement degree
\(n_0\) for \(\{0,1/m,\ldots,1\}\) one can take
\[
           n=n(d,m)=2\operatorname{lcm}(n_0,m,2m,\ldots,dm).
\]
The prime cutoff is independent of \(m\).
\end{theorem}
\begin{proof}
Shrink to an affine neighbourhood. By \hyperref[BG-assertion-B]{Theorem~B} and \hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4}
take an lc complement \(\Gamma\ge B\) with \(n_0(K_X+\Gamma)\)
principal. Set \(\Xi=\Gamma-B\sim_{\Q}L/m\). By
\cite[Theorem~1.1]{LB} with a log Fano witness, \(L\) is semiample.
Let \(h:X\to T\) be its contraction over \(Z\), with a multiple pulled
back from an ample line bundle. Every section of a positive multiple
has a power descending to \(T\) by projection. In particular \(\Xi\)
is supported over a proper subset of \(T\).

For a zero place \(w\) of \(\Gamma\) with \(A_{X,B}(w)=w(\Xi)>0\),
let \(W\subsetneq T\) be the closed image of its centre. We find a
section of \(jL\), \(1\le j\le d\), missing its generic centre.

\smallskip\noindent\emph{Separating the floor.}
Take a \(\Q\)-factorial dlt modification
\(\pi:(Y,\Delta)\to(X,\Gamma)\) extracting only zero places.
Write \(g=h\pi\), \(H=\pi^*L\) and let \(E\) be the reduced union
of floor components mapping into \(W\). We arrange that every zero
centre mapping into \(W\) is contained in \(E\). Then \(E\) maps
onto \(W\) by the centre of \(w\) and properness.

Indeed start \hyperref[BG-chap-complements-horizontal-coefficients-by-induction-on-total-dimension]{§I.5.1} on a marked resolution
\(u_0:R\to X\) also principalizing \(\mathcal I_W\cO_X\).
Let \(\Lambda\) be the strict boundary plus the reduced exceptional
divisor and \(J=K_R+\Lambda-u_0^*(K_X+\Gamma)\ge0\).
At every zero order \(v\), \(0\le A_{R,\Lambda}(v)=-v(J)\).
For the relatively ample perturbation \(Q\) there and graph
projections \(u,v_Y\) to \(R,Y\), the comparison
\[
              0\le t(v_Y^*Q_Y-u^*Q)\le u^*J
\]
for small \(t>0\) gives \(v(Q_Y)=v(Q)\).
In fact \(v(C_Y)=v(C)\) for every \(\Q\)-Cartier divisor \(C\) on \(R\).
For small \(\lambda>0\), \(Q\pm\lambda C\) are relatively ample.
The corresponding graph differences are exceptional and anti-nef
over \(Y\), hence effective by negativity. Test both signs at \(v\).

For \(C\) take the reduced sum of floor primes on \(R\) of zero
discrepancy over \((X,\Gamma)\) mapping into \(W\).
If \(v\) maps into \(W\), its centre is a floor stratum in the support
of the principalized ideal. By SNC some incident floor prime lies
in that support, and \(v(J)=0\) rules out positive discrepancy there.
Thus \(v(E)\ge v(C_Y)=v(C)>0\).

Mixing \(\Gamma\) with a small proportion of a klt log Fano witness
on \(X/Z\) gives an effective klt crepant trace on \(Y\), since
the extracted coefficients start at one. Its negative adjoint is
nef and big. Perturb by Kodaira decomposition to obtain a relative
log Fano witness \(\Theta\) on \(Y\).

\smallskip\noindent\emph{Vanishing on the union.}
Every zero centre of \((Y,\Delta-E)\) has generic point off
\(g^{-1}W\). A general section of a high power of the descended
ample bundle on \(T\) vanishing on \(W\) pulls back to contain
\(E\) and miss these finitely many generic points, by generation
of the twisted ideal. Subtract \(E\) to get \(G\ge0\),
\(G\sim aH-E\) for some integer \(a>0\). Then
\[
       \Delta_\delta=(1-\delta)(\Delta-E)+\delta(\Theta+G)
\]
is klt for small rational \(\delta>0\). Indeed \(G\) has zero order
at every zero place of \(\Delta-E\), and the remaining tests on a
fixed resolution stay strict. For \(j\ge1\) and \(\delta a<1\),
\[
 jH-E-(K_Y+\Delta_\delta)
      \sim_{\Q}(j-\delta a)H-\delta(K_Y+\Theta)
\]
is ample over \(Z\). Apply \hyperref[BG-assertion-D]{Theorem~D} and its relative form
to the integral \(\Q\)-Cartier Weil divisor \(jH-E\), and to \(jH\)
with \(\Theta\). Since \(\cO_Y(-E)\) is the ideal of the reduced
union, sections of \(jH\) surject onto \(E\) and
\(R^{>0}(E\to Z)_*\cO_E(jH)=0\).

\smallskip\noindent\emph{The actual generic fibre.}
Write \(D\) for the reduced image of \(W\) in \(Z\).
The reduced \(E\) maps through \(D\). Localize at \(\eta_D\)
to retain the vanishing on the nonempty proper fibre \(E_\eta\).
The function \(j\mapsto\chi(E_\eta,\cO_{E_\eta}(jH))\) is polynomial
of degree at most \(d-1\). Indeed tensoring by the Cartier line
bundle minus the identity lowers the support filtration on the coherent
Grothendieck group by one, by generic triviality and localization.
Apply the binomial formula. The polynomial is nonzero by generation
in high divisible degree and higher vanishing for \(j>0\).
Thus some \(1\le j\le d\) gives a nonzero section there. By localization
choose a section on \(E\) nonzero on that fibre, lift to \(Y\) and
descend to \(X\) by \(\pi_*\cO_Y=\cO_X\). A power comes from \(T\).
It cannot vanish identically on \(W\) since its pullback is nonzero
somewhere on \(E\). This proves the required avoidance.

\smallskip\noindent\emph{One average.}
Put \(M=\operatorname{lcm}(n_0,m,2m,\ldots,dm)\). Take a finite
\(k\)-space of sections of \((M/m)L\) containing the section of
\(M\Xi\) and generating the full module over the affine base.
Its minimum equals the module minimum at every order. At every
new zero place \(w\) of \(\Gamma\) the preceding section raised
to a power makes that minimum zero, below \(M A_{X,B}(w)\).
Lemma~\ref{main:average} gives an lc \(2M\)-complement with no new
zero places. Old ones persist by monotonicity and have zero order
on the increment. Increase the increment slightly on a marked
resolution, keeping the finitely many positive component discrepancies
positive. Conversely such an increase rules out new zero places by
effectivity.
\end{proof}

\subsection{A homogeneous germ over a nonclosed centre}\label{loc:cone-sec}

Following \cite[§§3--6]{BK} and \cite[Appendices D--H]{UC}, we pass
to local orders. The ordinary nonnegative anticanonical grading gives
an lc equation of degree \(n\) and a canonical generator of degree one.
Keeping coefficient \(1/n\) allows the characteristic to divide \(n\)
or the local Cartier index.

\subsubsection{Logarithmic forms in a Laurent extension}

For an absolute top form \(\theta\) put \(A_\theta(P)=1+\ord_P\theta\)
at a primitive divisorial order, extending homogeneously and setting
\(A_\theta(0)=0\). For a canonical generator this is bare discrepancy.
A Gaussian extension of \(u\) to \(F(z_1,\ldots,z_r)\) takes the minimum
of \(u(c_\alpha)+\sum_i\alpha_i v(z_i)\) on \(\sum c_\alpha z^\alpha\ne0\).

\begin{lemma}[Log discrepancies of Gaussian extensions]\label{loc:gaussian}
Let \(F/k\) be finitely generated, \(\theta\) an absolute top form and
\(v\) a positive rational multiple of a divisorial order on
\(F(z_1,\ldots,z_r)\) trivial on \(k\). For \(u=v|_F\) and
\(\Theta=\theta\wedge\bigwedge_i d\log z_i\) one has
\(A_\Theta(v)\ge A_\theta(u)\), with equality precisely for Gaussian
orders. A nontrivial Gaussian extension with rational weights of a
trivial or rationally scaled divisorial order is divisorial up to scaling.
\end{lemma}
\begin{proof}
A nontrivial restriction is divisorial up to scaling by the residue
transcendence bound in \S\ref{main:conventions}. At its prime take a
uniformizer \(x_0\) and lifts of a separating transcendence basis of
the residue field over \(k\). In their differentials and \(d\log x_0\)
the coefficient of \(\theta\) has value \(A_\theta(u)\).
For \(u=0\) omit \(x_0\) and take a separating tuple on \(F\).
The remaining wedge has at most a simple pole at \(v\), proving the bound.

Normalize \(v\) to be primitive. A unimodular monomial change among
\(x_0,z_1,\ldots,z_r\), omitting \(x_0\) for \(u=0\), makes all
values except possibly the first zero. Its determinant is a unit
in every characteristic. If all values vanish the wedge is regular
and the inequality strict. Equality requires nonzero logarithmic
residue, hence independent differentials of the unit monomials and
the original residue tuple. The unit residues are algebraically
independent over the base residue field, algebraic over the field
of that tuple. Divide tied terms by one of them and factor powers
of \(x_0\). The resulting distinct kernel monomials with base residue
coefficients cannot cancel, proving the Gaussian rule.
Conversely for Gaussian weights clear denominators and make the row
primitive. The kernel monomials have independent residues by the
minimum rule and generate the residue extension by the same division
of tied sums. Abhyankar equality gives divisoriality. The first
monomial has value one and the remaining residues extend a separating
tuple, giving nonzero logarithmic residue.
\end{proof}

\subsubsection{The anticanonical ring}

Let \(X\to Z\) be a birational Fano type contraction of dimension \(d\),
\(K_X\) \(\Q\)-Cartier, \(A_X\ge\epsilon>0\), \(-K_X\) relatively nef.
For a proper integral centre \(D\subset Z\) put \(\eta=\eta_D\),
\(K=\kappa(\eta)\), \((\cO,\mathfrak m)=(\cO_{Z,\eta},\mathfrak m_\eta)\).
Apply Part I on affine neighbourhoods of \(\eta\).
Suppose along a sequence \(P(\mathfrak m)/A_X(P)\to\infty\) for
prime orders centred over \(\eta\).

\begin{proposition}[A graded Gorenstein germ from failure of the bound]\label{loc:cone}
After passage to a subsequence there is \(n=n(d)>0\) integral and
on each term a normal Gorenstein klt affine germ \((S,x)\) with
nonnegative scalar grading \(D_{\rm sc}\), residue field \(K\)
and nonzero homogeneous equation \(h\) with the following properties.
\begin{enumerate}
\item Total dimension is \(d+1\), local dimension
\(s=\dim\cO_{Z,\eta}+1\). Before localization at the vertex each
degree is finite over the degree-zero algebra \(\cO\).
\item The degrees of \(h\) and a canonical generator \(\Omega\)
are \(n\) and one. The pair \((S,\tfrac1n\divisor h)\) is lc
and all its lc orders are Gaussian for the scalar grading.
\item There is a centred divisorial order \(T\) up to scaling
with \(n A_S(T)=T(h)=1\). For every fixed integer \(m>0\),
eventually \(T(F)\ge m\) for all nonzero scalar-homogeneous \(F\)
of degree \(nm\) regular at \(x\).
\item The scalar-invariant field is \(k(X)\), and every divisorial
order \(v\) centred at \(x\) satisfies \(A_S(v)\ge A_X(v|_{k(X)})\).
\end{enumerate}
\end{proposition}
\begin{proof}
Choose a common bare lc index \(n=n(d)\) by
\hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4} through dimension \(d\), without requiring
\(p>n\). We may pass to the crepant anticanonical ample model
by semiampleness and rational pullback, preserving the prime
tests of the base ideal. For \(K_X=\divisor\eta_X\) put
\[
      A=\bigoplus_{j\ge0} A_j,\qquad
      A_j=\Gamma(X_{\cO},\cO_X(-jK_X))\,t^j,\qquad W=\Spec A .
\]
Take the graded algebra and the complement first on an affine
neighbourhood of \(\eta\) where the principal identity and lc hold,
then localize on the base. Use rational functions in the canonical
frame. Semiampleness and the residue sheaves give finite generation. The Gaussian prime
tests and nonnegative grading give normality. Let \(o\) be the vertex
over the closed base point. Localization at the generic point of
the birational base gives \(k(X)[t]\), so the fraction field is
\(k(X)(t)\) with scalar-invariant field \(k(X)\).
Write \(f_n=g_nt^n\in A_n\) for the lc section.

The form \(\omega=t\eta_X\wedge d\log t\) has divisor zero.
Indeed the relative spectrum over \(X_\cO\) is finite over the total
space of a Cartier Veronese line algebra and proper birational over
\(W\). For properness use the proper total-space map of the generated
multiple, finiteness over the Veronese and separatedness.
In codimension one on \(X_\cO\) the relative spectrum is an ordinary
line bundle, with this form free even on the zero section.
Higher codimension stays so by the finite Veronese comparison,
proving the assertion upstairs and by pushforward downstairs.

For \(v\) centred on \(W\), put \(u=v|_{k(X)}\) and
\(q=v(t)+u(K_X)\ge0\), using generation of a Cartier multiple at the
centre of \(u\). By Lemma~\ref{loc:gaussian},
\[
 A_W(v)\ge A_X(u)+q,\qquad
 v(gt^j)=u(\divisor g-jK_X)+jq.
\]
Equality in the first holds exactly for Gaussian orders, so a zero
bare discrepancy would force \(u=q=0\) and \(v\) trivial. Thus \(W\)
is klt. For the lc marking use
\(u(\divisor g_n-nK_X)\le nA_X(u)\). At every divisorial zero order
\[
 A_X(u)+q\le A_W(v)=v(f_n)/n
   =u(\divisor g_n-nK_X)/n+q\le A_X(u)+q .
\]
Thus these orders are Gaussian, and so are real monomial lc orders
by rational approximation on the lc cones, testing one Laurent
polynomial at a time.

For each fixed multiple \(N\) of \(n\), sufficiently late terms admit
a centred divisorial order \(v_0\) on \(W\) with
\begin{equation}\label{loc:first-cutoff}
 A_0=A_W(v_0)>0,\qquad v_0(f_n)=n A_0,\qquad
 v_0(g)\ge j A_0\quad(0\ne g\in A_j,\ j\mid N).
\end{equation}
Indeed on an affine neighbourhood of \(\eta\) take the \(k\)-span of
\(a=g_n^{N/n}\) and module generators of \(f_*\cO_X(-NK_X)\).
Lemma~\ref{main:average} with \(B=0\) gives an lc boundary \(\Gamma\)
with \(2N(K_X+\Gamma)\) principal. If no zero place maps onto \(D\),
Lemma~\ref{main:principal-gap} gives
\(P(\mathfrak m)\le\lambda(d,2N)A_{X,\Gamma}(P)\le\lambda(d,2N)A_X(P)\),
impossible for late terms. Hence a prime order \(u\) over \(\eta\)
satisfies
\[
       u(\divisor g-NK_X)\ge N A_X(u)\quad(0\ne gt^N\in A_N),
\]
with equality for \(a\). The minimum over the span is the localized
minimum by nonnegative orders of coefficients in \(\cO\).

Take the Gaussian extension \(v_0(t)=1-u(K_X)\). Then \(q=1\),
so positive degrees have positive order and the degree-zero centre
is \(\mathfrak m\). We have \(A_0=A_X(u)+1\) and the required
inequality in degree \(N\). Taking powers gives \eqref{loc:first-cutoff}
including equality at \(f_n\). Diagonalize through factorial multiples
of \(n\) for eventual validity at each fixed \(j>0\).

Set \((S,x)=(W,o)\), \(h=f_n\), \(\Omega=\omega\) and use the \(t\)-degree.
The dimension and finiteness assertions follow from the graded algebra
and \(f_*\cO_X=\cO_Z\). Since \(D\) is proper, some nonzero
degree-zero function vanishes at \(o\). Apply Proposition~\ref{wild:depth}
with no selected primes on a finite type affine spread about \(\eta\).
Indeed the ring is obtained by localizing the finitely generated
relative algebra, and the canonical and klt tests hold after shrinking
by a marked resolution. This gives Cohen--Macaulayness at \(o\),
hence Gorensteinness by the canonical calculation. Put \(T=v_0/(nA_0)\).
Then \(nA_S(T)=T(h)=1\) and for each fixed integer \(m>0\) eventually
\begin{equation}\label{loc:all-small-degrees}
              T(s)\ge m\qquad(0\ne s\text{ regular of degree }nm).
\end{equation}
Indeed use \eqref{loc:first-cutoff} at \(j=nm\). For homogeneous
\(s=a/b\) with \(b\) a unit at \(x\), the degree-zero part \(b_0\)
is a unit of \(\cO\). The degree \(nm\) part of \(a\) equals \(s b_0\)
by projection in the rational graded field, giving the local assertion.
\end{proof}

\subsubsection{Common tests}

A scalar-invariant ratio has cost at most \(m\) if written \(F/h^m\)
with \(F\) regular of original degree \(nm\). Multiplying both terms
by a power of \(h\) allows larger cost. On the lc skeleton normalize
\(q(h)=n A_S(q)=1\). For a finite list \(F_j/h^{m_j}\) required to
have nonnegative value, take an integer \(b\ge\max\{1,m_j\}\) and set
\[
        J=(h^b,h^{b-m_j}F_j:j),\qquad c=1/(bn).
\]
The common slice is precisely the lc slice of \(J^c\) at discrepancy
\(1/n\). Indeed \(q(J)\le bq(h)\le bn A_S(q)\), with equality
throughout exactly for \(q(h)=n A_S(q)\) and
\(q(F_j)\ge m_j q(h)\) for all \(j\).
Use orders whose centre closure contains \(x\), calling them
\emph{centred} if the centre equals \(x\). Tests are \emph{exact}
if the ratios have value zero throughout the common slice.
Only nonnegative inequalities define that slice.

\subsection{Convexity of tests at a local centre}\label{main:convex-section}

Let \(o\) be a possibly nonclosed point of a normal variety \(S\),
with \(B\ge0\) rational and \((S,B)\) klt near \(o\). Put
\(A=A_{S,B}\), \(R=\cO_{S,o}\).
Centres of orders on this germ have closure containing \(o\).
All ideals are nonzero. A rational weight multiplies the order in
the discrepancy test. We adapt \cite[Lemma~E.4]{UC} using connectedness.

\begin{lemma}[Splitting a power of a sum of ideals]\label{main:sum}
Let \(C\) be a product of ideals of \(R\) with nonnegative rational
weights and \((S,B;C)\) klt at \(o\). For ideals \(I_1,\ldots,I_l\)
and rational \(s>0\),
\[
 \left(S,B;C\left(\sum I_j\right)^s\right)\ \text{is klt at }o
 \quad\Longleftrightarrow\quad
 \left(S,B;C\prod I_j^{s t_j}\right)\ \text{is klt at }o
\]
for some rational \(t_j\ge0\) with \(\sum t_j=1\).
\end{lemma}
\begin{proof}
The reverse implication follows by taking minima. For the forward one
start with two nonunit ideals \(I,J\), the unit case being immediate.
Spread and take a projective marked log resolution principalizing all
ideals including \(I+J\). For marked primes \(E\) whose images contain
\(o\), put \(d_E=A(E)-E(C)>0\) and
\[
  1/h=\min_{0\le t\le1}\max_E
            \frac{t E(I)+(1-t)E(J)}{d_E}.
\]
This positive minimum occurs at a rational \(t_0\). For \(s<h\)
use \(t_0\). Otherwise \(C I^{ht_0}J^{h(1-t_0)}\) is lc at \(o\)
and its zero divisors meeting the fibre are the maximizing primes.
If \(t_0=0\), the right derivative gives a maximizer with
\(E(I)\ge E(J)\). If \(t_0=1\) one has the reverse sign for some
maximizer. Either prime obstructs klt of the sum at \(s\ge h\).

At an interior minimum both weak signs occur among maximizers.
Equality obstructs klt of the sum. If all signs are strict, clear
weights to write the product as one ideal to a rational power.
By \cite[Proposition~6.1, p.~48]{LB} on the spread, the union of
zero divisors on a geometric fibre over \(o\) is connected, since
there the coefficients at least one are exactly one. Every listed
prime meets this fibre. Two of opposite strict signs must therefore
meet. Dividing by the invertible transform of \(I+J\) makes the
transforms of \(I,J\) sum to the unit ideal at the intersection.
One ideal attains the minimum on both primes, a contradiction.
Iterate the binary assertion, absorbing the ideals already treated
into \(C\) and ignoring zero weights.
\end{proof}

\begin{proposition}[Simultaneous domination]\label{main:convex}
Given finitely many prime orders rescaled to \(A(v_j)=1\), a convex
combination \(\sum c_jv_j\), finitely many \(0\ne g_i\in R\) and
rational \(0<u_i\le\sum_j c_jv_j(g_i)\), there is a rescaled prime
order \(w\) with \(A(w)=1\) and \(w(g_i)\ge u_i\) for every \(i\).

For a fixed lc product \(\prod J_l^{a_l}\) with rational nonnegative
weights, let \(\mathcal K\) be the complex of monomial zero orders
with \(A=1\) on a marked resolution, using strata whose images
contain \(o\). For every finite convex combination of \(v_j\in\mathcal K\)
some \(w\in\mathcal K\) satisfies
\[
                w(g)\ge\sum_j c_jv_j(g)\qquad(0\ne g\in R).
\]
The same holds on a closed subset defined by further lower bounds
on evaluations of regular functions.
\end{proposition}
\begin{proof}
Choose \(N\) with \(N/u_i\) integral. If \(\sum_i(g_i^{N/u_i})\)
at weight \(1/N\) were klt, Lemma~\ref{main:sum} would give a klt
product with weights \(t_i/N\). Its order is below one at each \(v_j\),
yet the weighted average is
\(\sum_i(t_i/u_i)\sum_j c_jv_j(g_i)\ge1\).
Rescale a prime witnessing failure of klt for the sum to get the first
assertion. Zero targets require no test.

First take rational weights and rational points of the complex, which
are rescaled prime orders. Include generators of the \(J_l\) among
the tests and prescribe the actual averages. Each ideal order at the
output is at least its average by the minimum formula. Their weighted
sum is thus at least one. Log canonicity forces equality, placing
the output in \(\mathcal K\) by the SNC equality criterion for zero
orders. The complex consists of finitely many compact rational
simplices since \(A\) is positive on their rays. Evaluation is continuous
and piecewise rational linear by minimum weights on the finitely many
componentwise minimal exponents in a monomial expansion. On a face
localization along the larger stratum gives the same value.
Approximate rationally and use compactness for each finite list.
The finite intersection property gives one output for all tests
and hence preserves any further lower bounds.
\end{proof}

For a fixed rational normalization \(A=\alpha>0\), divide the input
orders and targets by \(\alpha\) and multiply the output by \(\alpha\).
Both the lc equalities and the prescribed inequalities are homogeneous.

\subsection{Depth of the algebra of valuation ideals}\label{wild:depth-sec}

Each independent weight adds one variable. To limit the dimensions
of the inputs we compute depth on the original scalar quotient,
even before imposing valuations.

\begin{proposition}[Finite generation and depth of the valuation algebra]\label{wild:depth}
Let \(W=\Spec S\) be normal affine klt of dimension \(D\) over \(k\)
with absolute canonical generator \(\Omega\), requiring only
\(\divisor_W\Omega=0\). For distinct exceptional primes
\(E_1,\ldots,E_r\) over \(W\) centred at \(x\), put \(A=\cO_{W,x}\) and
\[
 \mathcal R=\bigoplus_{m\in\Z^r} A_m z^m,\qquad
 A_m=\{g\in A:E_i(g)\ge m_i,\ 1\le i\le r\}.
\]
Give \(S\) a nonnegative scalar grading with positive degrees and
\(\deg\Omega=1\). Suppose \(x\in V(S_+)\) and some nonzero
degree-zero function vanishes at \(x\). For \(r>0\) assume the
\(E_i\) are zero places of an lc pair
\((W,\tfrac1n\divisor h)\) with \(h\) of scalar degree \(n>0\).
Then \(\mathcal R\) is a finitely generated normal Cohen--Macaulay
\(A\)-algebra using the model, geography and vanishing inputs of
\hyperref[part:I]{Part I} only through dimension \(D-1\). This includes
\(r=0,\ \mathcal R=A\).

Without scalar grading the same conclusion holds using those inputs
through \(D\) if \(r>0\) and the \(E_i\) are zero places of an
lc product of rational powers of ideals on the germ.
\end{proposition}

\begin{proof}
\subsubsection{Scalar quotient and prime tests}

In the scalar case \(\dim Z>0\) for \(Z=\Spec S_0\). A homogeneous
fraction generating the degree group generates \(k(W)\) as a rational
field over the invariant field \(F\), by dividing homogeneous elements
by its powers. Its logarithmic differential wedged with an absolute
top form on \(F\) gives an invariant volume. Comparing numerator and
denominator components puts the weight of each rational eigenfunction
in the degree group. Thus \(\Omega\) divided by that volume gives
degree group \(\Z\), so
\[
 k(W)=F(t),\qquad \deg t=1,\qquad
 \Omega=t\theta\wedge d\log t,\qquad h=ft^n
\]
with \(\theta\) an absolute top form on \(F\) and \(f\in F^*\)
when marked.

The normal \(X=\operatorname{Proj}S\) has field \(F\), dimension
\(D-1\) and a projective contraction to \(Z\) by Stein factorization.
Indeed \(S_0\) is normal, and some nonzero base multiple of any element
of \(F\) algebraic over \(\operatorname{Frac}S_0\) is integral over
\(S_0\), hence in \(S\cap F=S_0\).

A generated Cartier Veronese of degree \(l\) gives the relatively
ample rational polarization \(L=-\divisor(f_s)/l\) in the \(t\)-frame
where \(s=f_st^l\ne0\), with unit frame ratios on overlaps.
Taking \(l\)-th powers of homogeneous generators makes \(S_s\)
finite over \((S_s)_0[s^{\pm1}]\). By going down, any vertical prime
divisor lies over the Laurent extension of a prime divisor \(P\) on \(X\).
The connected scalar torus fixes each of the finitely many primes
above it, so interpolation makes its order \(w\) Gaussian. Thus
\(w(s)=0\) and primitivity give
\[
 w|_F=eP,\qquad w(t)=eL(P),\qquad e=\operatorname{den}L(P).
\]
This determines \(w\). Localization gives the remaining chart
tests, the primes of \(F[t^{\pm1}]\). Off the charts only \(S_+\)
can have height one, exactly for birational \(X/Z\), giving
\(\ord_t\) trivial on \(F=\operatorname{Frac}S_0\).

At vertical primes Lemma~\ref{loc:gaussian} and the canonical
generator give \(1=e(1+\ord_P\theta+L(P))\). Thus
\(K_\theta+\Delta=-L\) for \(\Delta(P)=1-1/e\). Every higher
prime \(P\) over \(X\) has a centred Gaussian lift of slope \(P(L)\)
in the frame at its centre, since \(g^l/s^a\) is regular there for
\(g\in S_a\). Hence \((X,\Delta)\) is klt by the same calculation.
When \(h\) is marked put
\[
 \Xi=\tfrac1n\divisor f-K_\theta,\qquad
 D_h=\Xi-\Delta=\tfrac1n\divisor f+L .
\]
Thus \(D_h\ge0\) by regularity of \(h\) and \((X,\Xi)\) is lc by
higher lifts. The degree-zero function makes \(E_i|_F\ne0\), hence
\(E_i|_F=e_iP_i\) by the residue dimension inequality.
Then
\[
 0=A_W(E_i)-E_i(h)/n\ge e_i A_{X,\Xi}(P_i)\ge0 .
\]
Thus \(E_i\) is Gaussian by Lemma~\ref{loc:gaussian} and \(P_i\)
is a zero place. Also \(E_i(t)/e_i\ge P_i(L)\) by \(E_i(s)\ge0\)
for a frame at the centre of \(P_i\).

\subsubsection{The algebra on a Fano type model}

For \(r>0\) and small rational \(\lambda>0\),
\((1-\lambda)\Xi+\lambda\Delta\) is klt log Fano over \(Z\) with
selected exceptional discrepancies \(\le1\). By
\hyperref[BG-assertion-A]{Theorem~A} take projective \(\Q\)-factorial \(U\to X\)
extracting exactly the distinct exceptional \(P_i\), possibly none.
The effective klt crepant mixture has nef big negative adjoint,
giving Fano type over \(Z\) by Kodaira perturbation. The crepant
\(\Xi_U\) is effective with coefficient one at all \(P_i\), including
those on \(X\). For \(r=0\) use a small \(\Q\)-factorialization with
crepant \(\Delta\).

Work over \(S\) and localize at the end since \(E_i\) vanish on
units at \(x\).
For \(\alpha=(a,m)\in\Lambda=\Z\oplus\Z^r,\ a\ge0\), set on \(U\)
\begin{equation}\label{wild:signed-coefficient}
 D_\alpha(P)=\min_{w|_F=e_wP}
 \frac{a w(t)-\sum_i m_i{\bf1}_{w=E_i}}{e_w}.
\end{equation}
Use all selected orders over \(P\), including coincident \(P_i\),
and the ordinary vertical test if \(P\) lies on \(X\), even if
selected. Every prime on \(U\) has a test and the support is in
a fixed finite set. The \(t^a z^m\)-coefficient space is exactly
\(H^0(U,\cO_U(\lfloor D_\alpha\rfloor))\) since Laurent tests
require Laurent polynomials in \(t\), the others are termwise and
the grading is nonnegative.

Without grading take \(Z=W\) affine near \(x\). On a simultaneous
principalization \(M_1\) with reduced coefficient-one part \(F_1\),
the SNC formula bounds old discrepancies below by
\(c(A_{M_1}(w)-w(F_1))\) for \(0<c\le1\) below all positive component
discrepancies. Apply Lemma~\ref{main:dilution} to the moving parts
with total error below this bound off the zero cones, obtaining an
effective rational principal marking \(\Sigma\) with the same zeros.
For small rational \(\lambda>0\) the klt marking
\((1-\lambda)\Sigma\) has selected discrepancies
\(\lambda A_W(E_i)\le1\). Extract exactly these primes on
\(\Q\)-factorial \(U\to W\). The crepant klt trace is effective.
Birationality makes its relatively trivial negative adjoint
relatively big, giving Fano type. Set \(\Lambda=\Z^r,\ \alpha=m\),
\(D_\alpha=-\sum_i m_i E_i\) with unrestricted signs. Prime tests
give the same section formula. Only this version needs models in
dimension \(D\).

\subsubsection{Chambers and rounding}

Let \(\tau\subseteq\Lambda_{\R}\) consist of allowed degrees with
\(D_\alpha\) pseudo-effective over \(Z\). The coefficients of
\(D_\alpha\) are positively homogeneous, superadditive and rational
piecewise linear. Subdivide the domain into pointed cones by signs
and any comparisons in \eqref{wild:signed-coefficient}.
On each compact rational cross-section apply \hyperref[BG-chap-geography-scope-of-the-implication]{§I.2.21}, \hyperref[formula:GA1]{(GA1)}--\hyperref[formula:GA3]{(GA3)}
with common small scale at the vertices, interpolating big klt
boundaries. This subdivides \(\tau\) into closed rational polyhedral cones,
each with a fixed \(\Q\)-factorial birational contraction \(U_j\)
where the transform \(M_\alpha\) is semiample for rational degrees.
The \(U_j\) are of Fano type over \(Z\) by \hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{§I.2.26}, with
structure sheaves pushing to \(\cO_Z\) by the common graph. Take a
common projective marked resolution \(p:R\to U\),
\(q:R\to U_j\), including supports of generating degrees and transforms
of \(\Xi,\Delta,D_h\) when present. Cancelling principal and base
terms in \hyperref[formula:GA3]{(GA3)} gives
\[
 p^*D_\alpha=P_\alpha+E_\alpha,\qquad P_\alpha=q^*M_\alpha,\qquad
 E_\alpha\ge0,\qquad q_*E_\alpha=0 .
\]

Superadditivity gives convexity of \(\tau\), hence rational
polyhedrality. In the scalar case \(D_{(1,0)}\ge(U\to X)^*L\)
by the slope test. Thus this degree is big and \(\tau\) is full
dimensional. Subtracting a small positive multiple of \((1,0)\)
shows every interior degree is big. In the ungraded case all degrees
are big over \(Z\). Bigness persists on \(U_j\) by pushforward or
equality of multiple section spaces on the generic fibre.

For rational \(\alpha\), rounding down \(D_\alpha,M_\alpha,P_\alpha\)
gives identical section spaces. Test effectivity after adding a
principal divisor, absorbing the floor. Pull back from \(U\), then
push by \(q\), dropping exceptional \(E_\alpha\). Conversely pull
back by \(q\), add \(E_\alpha\) and push by \(p\). At a prime \(H\)
of \(R\), \(-P_\alpha(H)\) is the minimum section order in a generated
multiple divided by that multiple since \(Z\) is affine. Thus
\(P_\alpha\) agrees on overlaps, is piecewise linear of finite
support and is superadditive by multiplying minimizing sections.

Integral allowed degrees outside \(\tau\) have no sections by adding
back the fractional part. On each linearity cone of \(D_\alpha\)
apply \hyperref[formula:GA2]{(GA2)} and \hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{§I.2.26} on \(U\) to the rational Weil
divisors of finitely many lattice monoid generators, including
all residue degrees of the common Veronese. Identifying degrees
of equal sum surjects onto the cone algebra. Thus the full algebra
is finitely generated. It is normal by intersection of the Laurent
polynomial ring over \(k(W)\) in \(z_i\) with Gaussian tests for
primes of \(W\) and the \(E_i\), giving \(z_i\) weight \(-1\)
at \(E_i\) and zero elsewhere. Denote its affine spectrum before
localization by \(C\).

\proofstep{wild:depth}{a}
\begin{sublemma}[A log Fano boundary for both rounding errors]\label{res:s4-rounding}
In either case of Proposition~\ref{wild:depth}, fix an integral \(\alpha\in\tau\) and a chamber containing it. There is a relative log Fano witness
on its model \(U_j\) dominating both \(\{M_\alpha\}\) and
\(\lceil M_\alpha\rceil-M_\alpha\).
\end{sublemma}
\begin{proof}
Both vanish in the ungraded
case. For \(r=0\) use the small model throughout. Ordinary
denominators divide \(e\), so crepant \(\Delta\) dominates both
and admits a small effective Kodaira perturbation.

In the remaining scalar case pull \(D_h\) back to \(D_R\).
The traces \(\Xi_R,\Xi_j\) are crepant over \(X\) and the marks
since \(K_X+\Xi\) is rational principal. Thus \(\Xi_j\ge0\) since
\(\Xi_U\ge0\) and the marks extract no primes. At each surviving
unselected prime the denominator in \eqref{wild:signed-coefficient}
divides the ordinary \(e\), bounding
both corrections by \(\Delta(P)\). At a selected prime both are
strictly below \(1=\Xi_U(P)\). Thus both are \(\le\Xi_j\), strictly
on the positive support of \(q_*D_R\). These tests precede pullback
to the resolution.

By bigness write \(D_R\sim_{\Q,Z}q^*H+G\) with \(H\) relatively
ample \(\Q\)-Cartier, \(G\ge0\). Semiampleness gives effective
\(P_0\sim_{\Q,Z}D_R\) missing all generic coefficient-one strata
on \(R\). Use
\[
 K_R+\Xi_R-\delta D_R+\delta((1-\lambda)P_0+\lambda G)
 \sim_{\Q,Z}-\delta\lambda q^*H .
\]
Every old zero \(w\) has \(w(P_0)=0\) and
\(w(D_R)=A_{X,\Delta}(w)-A_{X,\Xi}(w)>0\).
On a fixed marked resolution choose small \(\lambda>0\) with
\(\lambda w(G)<w(D_R)\) on the finitely many zero components,
then small \(\delta>0\) for the remaining tests. This gives a
sub-klt marking whose pushforward dominates both corrections by
the strict margins on \(q_*D_R\). The adjoint pulls back exactly
from its pushforward by the same function and base term in the
displayed equivalence. Thus the witness is effective klt.
\end{proof}

\subsubsection{Depth by proper duality}

Apply \hyperref[BG-chap-vanishing-rounded-comparison-before-relative-vanishing]{§I.3.2}, \hyperref[formula:V1]{(V1)} to \(-M_\alpha,M_\alpha\), respectively,
to get
\[
 \begin{aligned}
 Rq_*\cO_R(\lfloor P_\alpha\rfloor)
    &=\cO_{U_j}(\lfloor M_\alpha\rfloor),\\
 Rq_*\cO_R(K_R+\lceil P_\alpha\rceil)
    &=\cO_{U_j}(K_{U_j}+\lceil M_\alpha\rceil).
 \end{aligned}
\]
The correction pairs are klt by \hyperref[res:s4-rounding]{Lemma~\ref*{res:s4-rounding}} and \(\Q\)-factoriality.
For the first use \hyperref[formula:V6]{(V6)} there, adding \(\{M_\alpha\}\) to regain
nefness. For the second use positive-base relative D at interior
degrees, with boundary \(\lceil M_\alpha\rceil-M_\alpha\) and
nef big difference \(M_\alpha\). Both versions have \(\dim Z>0\).
Thus on \(R\) higher cohomology vanishes for the first sheaf
throughout \(\tau\) and for the second in its interior.

Set
\[
 T=\Spec_R\bigoplus_{\alpha\in\tau\cap\Lambda}
 \cO_R(\lfloor P_\alpha\rfloor)\chi^\alpha
\]
with multiplication by superadditivity. In étale charts adapted to
the finite SNC support with parameters \(x_i\), the monoid of
\(x^b\chi^\alpha\) is cut out by
\[
 \alpha\in\tau,\qquad b_i+P_\alpha((x_i=0))\ge0 .
\]
Each coefficient is a minimum of finitely many rational linear
forms on \(\tau\) by concavity. The \(b_i\) can increase independently,
so the cone is full dimensional. Its lattice monoid is finitely
generated, saturated and spans the lattice by differences of interior
points. Split off the saturated lineality lattice. On the pointed
quotient integral facet forms embed the monoid as its group intersected
with a nonnegative orthant. By \cite[Proposition~1 and Theorem~1, p.~320]{Hoch}
its algebra is normal Cohen--Macaulay, properties preserved by adding
smooth parameters, Laurent variables and passing to étale charts.

By local finite generation \(T\to R\times_Z C\) is finite since
each local homogeneous generator has a sufficiently divisible power
in the image. Indeed \(l\lfloor P_\alpha\rfloor\le P_{l\alpha}=lP_\alpha\),
the latter generated by global sections. Thus \(u:T\to C\) is proper,
and birational since both fields equal \(k(U)(\Lambda)\) by the
full lattice on \(T\) and \(z_i^{-1},k(W)\) on \(C\).

In the logarithmic torus frame the canonical pieces on \(T\) are
\[
 \cO_R(K_R+\lceil P_\alpha\rceil)\chi^\alpha,\qquad
 \alpha\in\operatorname{int}\tau\cap\Lambda .
\]
Indeed the full logarithmic form has order \(-1\) at every facet
by localizing at facet monomials and completing the primitive normal
to a lattice basis. It has no other poles or zeros on the torus.
Regularity thus requires strict interior of the full cone, impossible
at boundary degrees of \(\tau\) for any \(b\). In ordinary base
differentials the inequalities become \(b_i+1+P_\alpha((x_i=0))>0\),
precisely the stated ceilings. Base canonical transitions and fixed
characters give agreement on overlaps.

A finite affine cover of \(R\) shows cohomology commutes with
these direct sums. By both vanishings, affineness of \(C\) and
normality, \(Ru_*\cO_T=\cO_C\) and \(Ru_*\omega_T=u_*\omega_T\).
Proper duality identifies \(\omega_C^\bullet\) with
\((u_*\omega_T)[\dim C]\), proving Cohen--Macaulayness by
\cite[Tags 0AU3 and 0AWS]{Stacks}. Localize to finish.
\end{proof}

\subsection{Exposed faces and the associated graded ring}
\label{wild:sec-exposed}

At a minimizing valuation we isolate a simplex of lc places, realize
its filtrations in a multisection ring and compute the canonical form
by Cartier intersections, using the actual function field lattices.

\subsubsection{A finite supporting condition}

Let $W/k$ be normal Gorenstein klt of dimension $\le d$ near
a possibly nonclosed $x$. Work on an affine neighbourhood and
localize at $x$, with $A=\cO_{W,x}$, $K=\kappa(x)$, $s=\dim A$
and absolute canonical generator $\omega$, $\divisor_W\omega=0$.
Use models and vanishing from \hyperref[part:I]{Part I} through $d$. For Proposition~\ref{loc:cone} and its iterations one may use only the range through
$d-1$ under the scalar hypotheses of Proposition~\ref{wild:depth}, provided every zero place of $\mathfrak a$ centred at $x$ is a zero place of $h^{1/n}$. This holds for the common ideal below and its positive interpolations with $h^{1/n}$. Use
resolution and connectedness through $d$ in both cases. Take nonzero
ideals $I_\nu\subset A$ and positive rational $c_\nu$ with
$\mathfrak a=\prod_\nu I_\nu^{c_\nu}$ lc on the germ. Put
$w(\mathfrak a)=\sum_\nu c_\nu w(I_\nu)$.

The normalized lc skeleton $\mathcal K$ consists of monomial orders
on coefficient-one strata of a marked resolution with
$A_W(w)=w(\mathfrak a)=1$. Centres on $W$ may properly contain $x$.
As $W$ is klt, the slice cuts each cone in a compact rational simplex.
Higher marked resolutions give the same skeleton. The SNC test makes
divisorial zeros monomial on these strata, and real orders follow by
rational approximation and compactness.

For a finite list $0\ne f_j\in A$ put $e(w)=(w(f_j))_j$.
By simultaneous principalization and the monomial formula,
$e(\mathcal K)$ is a finite union of rational polytopes.
Then $e(\mathcal K)-\R_{\ge0}^{\,\#\{j\}}$ is a rational polyhedron.
Indeed Proposition~\ref{main:convex} gives convexity by including
generators of $I_\nu$ in the interpolation to force lc equality by
their lower bounds. One may start with rational divisorial points
and pass to limits by compactness. Thus the difference is the convex
hull of the polytopes plus the common recession cone.

\begin{lemma}[Positive weights exposing a prescribed order]\label{wild:finite-support}
Let $v\in\mathcal K$, $G\subset A\setminus\{0\}$ finite. If
$w\in\mathcal K$ and $w(g)\ge v(g)$ for all $g\in G$ imply $w=v$, each
finite enlargement $(f_j)$ of $G$ admits rational $\lambda_j>0$
such that $\sum_j\lambda_j w(f_j)$ is maximal at $v$ on $\mathcal K$.
\end{lemma}

\begin{proof}
The tangent cone of the downward polyhedron at $e(v)$ meets the
nonnegative orthant only at zero, else a short segment improves
one coordinate without diminishing the others. Strict separation
from $\{u\ge0:\sum u_j=1\}$ gives a strictly positive supporting
functional. Take a rational one in the rational polyhedral normal cone.
\end{proof}

\begin{theorem}[Degeneration at an exposed face]\label{wild:exposed}
Let $v\in\mathcal K$ be centred at $x$. Suppose each finite list in
$A\setminus\{0\}$ extends to a finite list $(f_j)$ with
$\sum_j\lambda_j w(f_j)$ maximal at $v$ on $\mathcal K$ for some
rational $\lambda_j>0$. Then the following hold.
\begin{enumerate}
\item On a marked resolution $v$ is monomial at a stratum of generic
point $P$ with normal equations $x_1,\ldots,x_r$ for $E_1,\ldots,E_r$.
The weights $\beta_i=v(x_i)>0$ are rationally independent and the
stratum closure is proper over $x$ on the localized model.
\item $R=\operatorname{gr}_v A$ is a finitely generated normal
$K$-domain with $R_0=K$ and Gorenstein klt spectrum. For
$X_i=\operatorname{in}_v x_i$, $L_P=\kappa(P)$,
$\operatorname{Frac}R=L_P(X_1,\ldots,X_r)$ with full $\Z^r$
grading. Write $\omega=h_0\,\bigwedge_i d\log x_i\wedge\rho$
with $\rho$ from lifts of a separating residue basis over $k$.
An absolute canonical generator on $\Spec R$ is
\[
 \omega_v=\operatorname{in}_v(h_0)
       \bigwedge_i d\log X_i\wedge\bar\rho,\qquad
 \operatorname{in}_v(h_0)=\psi\prod_i X_i^{a_i},
 \quad a_i=A_W(E_i),\quad \psi\in L_P^* .
\]
\item For $I'_\nu$ generated in $R$ by initials of
$g\in I_\nu$ with $v(g)=v(I_\nu)$,
$(\Spec R,\prod_\nu (I'_\nu)^{c_\nu})$ is lc.\prooflater[conclusion]{wild:exposed}
\end{enumerate}
\end{theorem}

The slice $A_W(w)=w(\mathfrak a)=\alpha$ for fixed rational
$\alpha>0$ scales evaluations and real degree weights by $\alpha$,
preserving the supporting condition, initial algebra, minimum-value
initial ideals, normal exponent vectors and leading canonical
generator. Take $\alpha=1$. For $s=1$ the DVR calculation gives
$K[X_1]$, a nonzero residue
volume wedged with $dX_1$ and total ideal multiplicity one at
$X_1=0$. Assume $s\ge2$.

\subsubsection{Isolating the simplex}

\proofstep{wild:exposed}{a}
\begin{sublemma}[An lc product isolating one simplex]\label{res:s4-simplex}
Under the hypotheses of Theorem~\ref{wild:exposed} with $s\ge2$ and $A_W(v)=1$, one can choose a supporting list $(f_j)$ giving injective evaluation on $\mathcal K$ and containing numerators and denominators for a value group basis and residue field generators at $v$. There is an lc product $\mathfrak b$ retaining each principal ideal $(f_j)$ with positive exponent. On a marked resolution its normalized zeros form one closed simplex in $\mathcal K$ with $v$ in its relative interior. The rays $E_i$ are exceptional zero places of both $\mathfrak a$ and $\mathfrak b$, centred at $x$ and satisfying \eqref{wild:eq-rank}. The normal weights of $v$ are rationally independent and the stratum closure is proper over $x$.
\end{sublemma}
\begin{proof}
Start on a projective marked resolution. Include maximal ideal
generators and functions making $e$ injective on $\mathcal K$.
A relative projective embedding over the affine base and a hyperplane
avoiding the finitely many generic centres give a common affine open.
Separate each pair by a function vanishing at just one, respecting
inclusions for nested closures. On each cone local normal equations
give the weights. Include all nonzero numerators and denominators
in $A$.

Include also numerators and denominators of fractions realizing a
basis of the value group of $v$ and of value-zero fractions whose
residues generate $\kappa(v)/k$ as a field. Finite lists suffice.
Normal weights generate the value group, and dividing tied sums by
one term shows that tied monomial ratios for a kernel lattice basis
generate the residue extension over the stratum field.

Enlarge as in the hypothesis. The maximum $b$ is positive by the
maximal ideal tests and rational by polyhedrality. For small rational
$\epsilon>0$ the lc product
\begin{equation}\label{wild:eq-expose}
 \mathfrak a^{\,1-\epsilon}\prod_j(f_j)^{\epsilon\lambda_j/b}
\end{equation}
has normalized zeros exactly over the maximizing face. On a common
marked resolution positive discrepancies stay positive and on old
zero cones the supporting inequality gives the discrepancy test.
SNC reduces this to finitely many components. Shrink to discard
centre images missing $x$.

By strict positivity the exposed face lies in $e(\mathcal K)$.
Let $H$ be the smallest rational affine subspace containing $e(v)$.
Every rational inequality tight at $e(v)$ is an equality on $H$,
so the face contains an $H$-neighbourhood of $e(v)$. In it take
a small closed rational polytope with $e(v)$ interior in $H$ and
all maximal ideal coordinates positive.

On this face replace one by $\sum\lambda_j e_j/b$ in evaluation
coordinates and clear denominators. Each half-space becomes
$w(g)\ge w(h)$ for products of nonnegative integer powers of $f_j$.
Use both inequalities for equality. To the order of
\eqref{wild:eq-expose} add a small positive rational multiple of
$\min\{w(g),w(h)\}-w(h)$ via the ideal $(g,h)$, subtracting the
corresponding exponents of factors of $h$ while keeping all $f_j$
exponents positive. Each correction is nonpositive, zero exactly on
its chosen side. Thus lc persists and the zeros select the polytope.

Principalize all data, marking each $f_j$. Evaluation is affine
injective on each normalized zero simplex. Any such simplex containing
$v$ has dimension $\dim H$ and contains $v$ in its relative interior,
else a proper rational affine subspace of $H$ contains $e(v)$. Denote
its image by $\Delta_0$, rays by $E_1,\ldots,E_r$ and generic
intersection point by $P$. Maximal ideal coordinates force centre
$x$ on every ray, hence exceptionality. By projectivity the stratum
closure is proper over $x$. The normalized rays map to affinely
independent points on
the hyperplane of functional value $b>0$. Thus
\begin{equation}\label{wild:eq-rank}
 \operatorname{rank}(E_i(f_j))_{i,j}=r,\qquad E_i(f)=\ord_{E_i}f .
\end{equation}
The positive weights of $v$ are rationally independent. Any rational
dependence would cut $\sum_i A_W(E_i)\beta_i=1$ in a proper rational
affine subspace, contradicting minimality of $H$ after injective
affine evaluation.

Repeat the cuts for the closed simplex $\Delta_0$. At generic
stratum points $g,h$ are monomials times units with the inequality
on each incident ray, so $h$ divides $g$ there. Blow up the new
ideals, already principal there. On the blowup take the union of the
singular locus, the reduced marked support and the exceptional locus.
This closed set already has strict normal crossings on the retained
regular charts. Resolve the pair by \cite[Theorem~2.5(3)]{LB},
preserving those charts. This is where preservation of the SNC open,
beyond simultaneous principalization, is used. Injectivity
confines zeros to the chosen cone and its faces. The retained charts
leave only $E_i$ as zero primes on this resolution. The final lc
product $\mathfrak b$ retains each $(f_j)$ with positive exponent,
and $E_i$ are zeros for both $\mathfrak b$ and $\mathfrak a$.
\end{proof}

\subsubsection{The algebra of simultaneous valuation bounds}

\proofstep{wild:exposed}{b}
\begin{sublemma}[The chart primes and the deepest residue field]\label{res:s4-chart}
For the rays of \hyperref[res:s4-simplex]{Lemma~\ref*{res:s4-simplex}} form
\begin{equation}\label{wild:eq-multi}
 \mathcal R=\bigoplus_{m\in\Z^r} A_m z^m,\qquad
 A_m=\{g\in A:E_i(g)\ge m_i\text{ for every }i\},
 \qquad t_i=z_i^{-1}.
\end{equation} This is a finitely generated normal Cohen--Macaulay $A$-algebra. In the smaller dimension range assume the scalar hypotheses of Proposition~\ref{wild:depth}, in particular that the $E_i$ are zero places of $h^{1/n}$. At the generic stratum point $P$, take local equations $x_i$ of $E_i$ and put $L_P=\kappa(P)$. In the Laurent chart $z_i=X_i/x_i$, the contractions $\mathfrak p_{J_0}$ of $(x_i:i\in J_0)$ have height $|J_0|$ for $J_0\subseteq[r]$ and $\kappa(\mathfrak p_{[r]})=L_P(X_1,\ldots,X_r)$.
\end{sublemma}
\begin{proof}
Proposition~\ref{wild:depth} gives finite generation, normality and
Cohen--Macaulayness, in general by its ungraded case. For the smaller
range, Proposition~\ref{loc:cone} supplies the scalar grading, canonical
character one and a nonzero scalar-degree-zero function vanishing at
the vertex. For the common ideal
$J=(h^b,h^{b-m_j}F_j:j)$ of exponent $1/(bn)$, each selected zero
is also a zero of $h^{1/n}$ since $E_i(J)\le bE_i(h)\le bnA_W(E_i)$.
Thus use the scalar version with $h$ regardless of homogeneity of
the added $f_j$. Here the scalar hypotheses are inputs at the current germ. Only after the initial algebra and its character have been determined do we use \hyperref[res:s4-iteration]{Lemma~\ref*{res:s4-iteration}} to pass to the next germ.

Write $C=\Spec\mathcal R$ and $M$ for the marked resolution with
chart at $P$. Substitution $z_i=X_i/x_i$ embeds $\mathcal R$ in
$\cO_{M,P}[X_1^{\pm1},\ldots,X_r^{\pm1}]$ since $g/x^m$ is regular
there for $g\in A_m$. For $J_0\subseteq[r]=\{1,\ldots,r\}$ contract
$(x_i:i\in J_0)$ to a prime $\mathfrak p_{J_0}$. Then
$\mathfrak p_\varnothing=0$ and $t_i\in\mathfrak p_{J_0}$ exactly
for $i\in J_0$.

The deepest prime has residue field $L_P(X_1,\ldots,X_r)$.
Independent weights give $\kappa(v)=L_P$ by normal expansion and
form a lattice basis. For each preliminary fraction $g/g'$ divide
$gz^{E(g)}$ by $g'z^{E(g')}$ with $E(g)=(E_i(g))_i$. Both survive
in the chart since individually marked. For residue generators the
exponents agree by independence, recovering the residues and hence
$L_P$. For value generators their differences form a unimodular
basis, recovering all $X_i$.

For $N=\operatorname{trdeg}_k k(W)$ the field
$\operatorname{Frac}\mathcal R=k(W)(z_1,\ldots,z_r)$ has transcendence
degree $N+r$, the deepest residue field $(N-r)+r=N$. Thus
$\mathfrak p_{[r]}$ has height $r$ by the dimension formula.
The $t_i$ detect strict inclusions for nested subsets, so chains
through each $J_0$ give $\operatorname{ht}\mathfrak p_{J_0}=|J_0|$.
\end{proof}

\subsubsection{Canonical form and zero centres}

\proofstep{wild:exposed}{c}
\begin{sublemma}[Discrepancies and zero centres in the algebra]\label{res:s4-defect}
For $C=\Spec\mathcal R$ of \hyperref[res:s4-chart]{Lemma~\ref*{res:s4-chart}}, the divisors $T_i=\divisor_C t_i$ are prime and $C$ is Gorenstein klt. Every lc ideal product on $\Spec A$ with all $E_i$ as zero places satisfies \eqref{wild:eq-defect} for the lifts below. The pair $(C,\sum_iT_i)$ is lc with zero centres exactly $V(\mathfrak p_{J_0})$ for nonempty $J_0\subseteq[r]$.
\end{sublemma}
\begin{proof}
Intersect the DVRs of height-one Laurent ring primes over $k(W)$,
the Gaussian extensions of prime orders on $\Spec A$ with variable
weights zero, and those of $E_i$ giving $z_j$ weight $-{\bf1}_{i=j}$.
This gives exactly \eqref{wild:eq-multi}. Each rational function has only
finitely many negative tests. Localizing at a height-one prime,
clear each pole at a test centred outside it by a power of a centre
element outside the prime. Thus the local DVR is the intersection of
remaining tests. At least one remains and each agrees with it. The
$E_i$ test has height-one centre $\mathfrak p_{\{i\}}$ by the chart.
It alone is positive on $t_i$, with value one. Thus
\[
 \divisor_C t_i=T_i=V(\mathfrak p_{\{i\}}),\qquad
 \divisor_C\Omega_C=\sum_i(a_i-1)T_i,\qquad
 \Omega_C=\omega\wedge\bigwedge_i d\log z_i,\quad a_i=A_W(E_i).
\]
The form is free on the generic Laurent torus and the Gaussian
coefficients follow by Lemma~\ref{loc:gaussian}. Integrality of
$a_i$ and Cohen--Macaulayness give Gorenstein $C$. The unique simple
order and normality give $(t_i)=\mathfrak p_{\{i\}}$.

For any lc product $\prod_l I_l^{c_l}$ on $W$ with zeros $E_i$ put
$b_{li}=E_i(I_l)$ and let $\mathcal J_l$ be generated by $gz^{b_l}$
for generators $g$ of $I_l$. A divisorial order $w$ over $C$ restricts
to $u$ trivial or a multiple of a prime order on $k(W)$.
Since $\sum_l c_l b_{li}=a_i$,
\begin{equation}\label{wild:eq-defect}
\begin{aligned}
 w(\mathcal J_l)&=u(I_l)-\sum_i b_{li}w(t_i),\\
 A_{C,\sum T_i;\prod_l\mathcal J_l^{c_l}}(w)
        &=A_{W;\prod_l I_l^{c_l}}(u)+A_{\Omega_C}(w)-A_\omega(u).
\end{aligned}
\end{equation}
The last difference of logarithmic orders is nonnegative, with
equality precisely for Gaussian extensions.

Apply this to $\mathfrak b$ of \hyperref[res:s4-simplex]{Lemma~\ref*{res:s4-simplex}}. Then $(C,\sum T_i)$ is lc. At each
zero place all omitted lifted ideals have order zero, $w$ is Gaussian
and $u$ trivial or monomial in the isolated cone. Write $\gamma_i$
for its normal weights, all zero for trivial restriction. Each
lifted singleton satisfies
\[
 0=w(f_jz^{E(f_j)})=\sum_i(\gamma_i-w(t_i))E_i(f_j).
\]
Thus $w(t_i)=\gamma_i$ by \eqref{wild:eq-rank}, excluding trivial
restriction since it would give the trivial order. For
$J_0=\{i:\gamma_i>0\}$ the centre is $\mathfrak p_{J_0}$.
On $gz^m$ the value is the monomial order of $g/x^m$, positive
exactly for vanishing modulo $(x_i:i\in J_0)$. For sums use
Gaussianity and independence of $X_i$ in the chart. Conversely
rational positive weights on any nonempty face with this Gaussian
extension give a zero place there by \eqref{wild:eq-defect} and the
monomial formula. Dropping all $T_i$ gives klt $C$.
\end{proof}

\subsubsection{Successive Cartier adjunction}

As the auxiliary dimension may far exceed $\dim W$, we prove forward adjunction by reducing to a surface.
\proofstep{wild:exposed}{d}
\begin{sublemma}[Lifting prime orders from a Cartier divisor]\label{res:s4-adjunction}
Take a reduced integral Cartier divisor $H$ on normal
Gorenstein $U$ essentially of finite type over $k$, a prime order $Q$
on or over the normalization of $H$, and a local generator $\eta$ of
$\omega_U(H)$ near the centre image, with rational residue $\eta_H$.
For finitely many nonzero ideals $\mathfrak c_l$ restricting
nontrivially to $H$, some ambient prime order $w$ with the same
centre image satisfies
\[
 A_{U,H}(w)=1+\ord_Q\eta_H,\qquad
 w(\mathfrak c_l)=Q(\mathfrak c_l\cO_H).
\] If $(U,H)$ is plt then $H$ is normal. If $H$ is normal and $(U,H;\prod_l\mathfrak c_l^{c_l})$ is lc with $c_l\ge0$, the restriction is lc and each restricted zero centre is an ambient zero centre.
\end{sublemma}
\begin{proof}

Write the DVR of $Q$ as a localization of a finitely generated
$k$-algebra. Lift its generators to the ambient DVR at $H$ and
normalize the graph closure in a product of projective lines over
$U$. At the centre of $Q$ the strict transform of $H$ has the
prescribed DVR. Indeed the finite chart contains the chosen residues,
localization inverts everything outside the centre, and the centre
condition puts the local ring in the DVR. Finite normalization
preserves it by integral closedness in its field. The ambient local
ring has dimension two by residue transcendence degree. Resolve this
excellent normal surface by \cite[Tag 0BGP]{Stacks}. The regular
branch is unchanged since its generic section over the DVR extends
by properness and is closed by separatedness.

Take regular parameters $x,y$ with branch $x=0$ and $\bar y$ a
DVR parameter. Write $\eta=h\,d\log x\wedge dy\wedge\rho$ using
lifts of a separating basis of $\kappa(Q)/k$ for $\rho$. The simple
pole makes $h$ a ratio of elements nonzero modulo $x$. For weights
$(L,1)$ with $L$ large each such element in this finite calculation
has value its residual order $a<L$, being $y^a u+xb$ with $u$ a
unit. Terms divisible by $x$ have order $\ge L$, proving the ideal
equalities. In the blowup chart $x/y^L,y$, replacing $x$ by $x/y^L$
preserves $d\log x\wedge dy$. Its wedge with $\rho$ has order zero
at the new exceptional prime, as does $d\bar y\wedge\bar\rho$ at
$Q$. The form orders thus agree even for $p\mid L$, giving the
discrepancy equality.

If $(U,H)$ is plt the residue is regular on every codimension-one
branch by integrality of its order. Cartier adjunction identifies
it with the rational image of a generator of $\omega_H$. By finite
duality for normalization $\nu$ the regular multiples on the
normalization in codimension one are exactly the conductor times this
generator. Indeed the dual module is
$\mathcal Hom_{\cO_H}(\nu_*\cO_{H^\nu},\omega_H)$ embedded by
generic evaluation \cite[Tag 0AU3]{Stacks}. Hence the conductor
contains a unit. Thus $H$ is regular in codimension one and normal
by Cohen--Macaulayness. Once $H$ is normal the equalities also give
lc on restriction for additional ideal markings and lift every
restricted zero centre to an ambient zero centre.
\end{proof}

\proofstep{wild:exposed}{e}
\begin{sublemma}[Normality of the successive intersections]\label{res:s4-cuts}
In \hyperref[res:s4-defect]{Lemma~\ref*{res:s4-defect}} the $t_i$ form a regular sequence in any order. For any subset $I$ of $[r]$ the scheme-theoretic
intersection of the $T_i$ for $i\in I$ is normal Gorenstein integral with prime $\mathfrak p_I$,
and the remaining equations at coefficient one give an lc marking
with zero centres among $\mathfrak p_J$, $J\supsetneq I$. In particular the deepest intersection is klt.
\end{sublemma}
\begin{proof}
Induct from $I=\varnothing$ using \hyperref[res:s4-defect]{Lemma~\ref*{res:s4-defect}}. For $i\notin I$, the primes for $I,I\cup\{i\}$ make $t_i$ a nonzero
nonunit in this domain. Thus the equations form a regular sequence
in any order by induction. Every divisor component has multiplicity
one by lc and gives a zero centre.
The height formula leaves only $\mathfrak p_{I\cup\{i\}}$.
The Cartier quotient is Gorenstein, hence Cohen--Macaulay and
reduced by generic reducedness. Dropping the other divisors leaves
only this prime as possible zero centre since every deeper centre
lies in a dropped divisor and gains discrepancy. Only its DVR lies
over its generic point, so the single-component pair is plt. Apply
\hyperref[res:s4-adjunction]{Lemma~\ref*{res:s4-adjunction}} for normality, then restrict the remaining
equations as ideal markings. After the last cut no zero centre
remains. Thus $B_0=\mathcal R/(t_1,\ldots,t_r)$ is integral normal
Gorenstein with klt spectrum.
\end{proof}

\subsubsection{Initial ring and ideals}

\begin{proof}[Conclusion of the proof of Theorem~\ref{wild:exposed}]\phantomsection\label{prf:wild:exposed}
By \hyperref[res:s4-cuts]{Lemma~\ref*{res:s4-cuts}} the chart map on $B_0$ is injective since its kernel upstairs is
$\mathfrak p_{[r]}=(t_1,\ldots,t_r)$. In degree $m$ it sends
$gz^m$ to $(g/x^m)|_P X^m$. A nonzero image is the initial of
$g$ and requires $m\ge0$ componentwise. A zero image gives
$g\in\sum_i A_{m+\mathbf e_i}$ for standard basis vectors $\mathbf e_i$.
For $0\ne g\in A$ start at bound $m=0$. Split the least-weight
term whenever its image vanishes, combining terms of equal bounds.
Each split increases the least weight. Only finitely many nonnegative
lattice points have weight $\le v(g)$, and some remaining term has
weight $\le v(g)$. By independent weights the first nonzero
image gives the initial of $g$. Thus $B_0=\operatorname{gr}_v A=R$
with full value grading. Centring gives $R_0=K$ and makes the
coefficient map factor through $K$, giving finite generation over $K$.

At the generic deepest point the $t_i$ generate the maximal ideal
in dimension $r$, hence are regular parameters. Their chart images
$x_i/X_i$ are parameters too, with identical residue field by the
preliminary lists. Thus logarithmic residues can be computed there.
Lifts of a common separating residue basis together with the parameters
give absolute differential bases on both sides. In
$\omega=h_0\bigwedge_i d\log x_i\wedge\rho$ write $h_0=\psi_0 x^a$
for a unit $\psi_0$ at $P$. Successive Cartier adjunction gives
the generator on $R$,
\begin{equation}\label{wild:eq-residue}
 \operatorname{Res}\left(\Omega_C\prod_i t_i^{-a_i}\right)
   =\pm\bar\psi_0 X^a\bigwedge_i d\log X_i\wedge\bar\rho .
\end{equation}
Since $z_i=t_i^{-1}$ and $x_i=t_iX_i$, only $d\log X_i$ from
each $d\log x_i$ contributes, giving the claimed leading generator.

Apply \eqref{wild:eq-defect} of \hyperref[res:s4-defect]{Lemma~\ref*{res:s4-defect}} separately to $\mathfrak a$ and, in
the scalar case, $h^{1/n}$. At a zero order of $(C,\sum T_i)$
with any prescribed nonempty-face centre the lifted ideals have
order zero. Thus they remain nonzero through the cuts and the surface
calculation in \hyperref[res:s4-adjunction]{Lemma~\ref*{res:s4-adjunction}} gives lc on restriction. For $I_l$, principalization at
$P$ gives $v(I_l)=\sum_i\beta_i b_{li}$. A lifted generator survives
exactly when its normal term of vector $b_l$ occurs, equivalently
$v(g)=v(I_l)$. One can use all ideal elements since their normalized
lifts belong to the same lifted ideal. For $h$ use
$v(h)=nA_W(v)$ and $E_i(h)=na_i$. This proves the initial ideal
assertion and separately lc of $\bar h^{1/n}$ in the application.
\end{proof}

\subsubsection{Iteration with the scalar grading}\label{wild:iteration}

\proofstep{wild:exposed}{f}
\begin{sublemma}[The scalar grading and the next germ]\label{res:s4-iteration}
In a scalar step of Theorem~\ref{wild:exposed} in the setting of Proposition~\ref{loc:cone}, take $v$ on the minimizing ray for scalar-invariant data of Theorem~\ref{loc:minimum}. Assume the $E_i$ are zero places of $h^{1/n}$, as for the common ideal $J^{1/(bn)}$ in the proof of \hyperref[res:s4-chart]{Lemma~\ref*{res:s4-chart}}. The full initial algebra retains a nonnegative scalar grading, canonical weight one and a nonzero scalar-degree-zero function vanishing at the positive vertex. The next germ admits a spread of the same total dimension for the scalar case of Proposition~\ref{wild:depth}.
\end{sublemma}
\begin{proof}
For the smaller dimension range, scalar invariance of the order
follows from uniqueness before degeneration in \hyperref[res:s4-minimum]{Lemma~\ref*{res:s4-minimum}}. For the induced action use \hyperref[res:s4-character]{Lemma~\ref*{res:s4-character}} of
\S\ref{loc:torus-sec}. By interpolation scalar components of finite
sums preserve all filtration bounds. Unit denominators contribute
only their nonzero scalar-degree-zero residues, so initial scalar
degrees remain nonnegative. The leading generator has scalar degree
one by the change of basis there. The initial of a nonzero
scalar-degree-zero function vanishing at $x$ has positive value
degree. Its powers have distinct value degrees, hence it is
transcendental over $K$. The scalar base still has positive dimension.
The same holds on combining gradings in Proposition~\ref{loc:compression}.

For the next germ use the full affine algebra over $K$ before
localization at its positive vertex. A rational functional positive
on the finitely many nonconstant value generators gives a contracting
integral grading after scaling. Spread jointly homogeneous generators
and relations over a smooth affine model of $K/k$ inside the generic
algebra. Shrink to remove nonnormality and vertical support of the
absolute generator divisor. On a marked resolution horizontal
discrepancy tests are exactly the generic absolute tests. Discard
the images of the finitely many bad vertical components. For a
homogeneous test known only near the positive vertex any closed bad
locus on the cone would specialize there by contraction. Localizing
at the generic point of the vertex section gives the next spread of
the same total dimension and justifies each use of the scalar case
of Proposition~\ref{wild:depth}.
\end{proof}

\subsection{Sign transfer and composition of gradings}\label{loc:compress-sec}

We adapt \cite[Proposition~F.4 and Lemma~F.6]{UC} and
\cite[Lemma~5.5]{BK} on a Gorenstein klt germ \((S,x)\) of local
dimension \(s\) with nowhere vanishing canonical form \(\Omega\)
as in Proposition~\ref{loc:cone}. Over finitely generated extensions
of \(k\) use absolute forms and resolution and inversion in the
spread dimension. The vertex is \(x\) or the point of the positive
grading on the initial algebra. Throughout mark \(h\) by
\(\tfrac1n\divisor h\) for fixed integral \(n>0\), normalizing
common slices by equation order one.

\subsubsection{A local presentation and the sign test}
\begin{proposition}[Transfer of sign tests to the initial algebra]\label{loc:sign-transfer}
Let \(B=\cO_{S,x}\) have maximal ideal \(\mathfrak n\) and residue
field \(K\). Let \(v\) be a centred quasi-monomial order with
finitely generated normal klt associated graded \(R\) and leading
absolute form \(\Omega_v\) generating its canonical sheaf. These
initial algebra hypotheses suffice even after composition. Suppose \((S,\tfrac1n\divisor h)\) is lc,
\(nA_S(v)=v(h)>0\), and \(F_j/h^{m_j},U/h^a\) have value zero
at \(v\), with regular numerators and positive integer costs.
Define \(Q\) on the actual lc slice by \(q(F_j)\ge m_jq(h)\),
and \(Q'\) analogously on the cone using \(v\)-initials (bars).
Centres need only have closure containing the vertex. Then
\begin{equation}\label{loc:sign}
 q(U)\le a q(h)\quad(q\in Q)
 \quad\Longleftrightarrow\quad
 q'(\bar U)\le a q'(\bar h)\quad(q'\in Q').
\end{equation}
The finite lists have unrestricted lengths and costs.
\end{proposition}
\begin{proof}

\minorhead{A local presentation}\label{loc:pres-sec}

Choose \(x_1,\ldots,x_l\in\mathfrak n\) whose initials generate
\(R\) over \(K\), including generators of \(\mathfrak n\) and all
specified nonunit equations. In \(B[X]\) give \(B\) weight zero
and \(X_i\) weight \(b_i=v(x_i)>0\). For the evaluation kernel
\(J_x=(X_i-x_i)\) and minimum-weight initial ideal we have
\begin{equation}\label{loc:graded-presentation}
 B[X]/\operatorname{in}_b J_x=R .
\end{equation}
In particular coefficients factor through \(K\). Indeed valuation
ideals are generated by monomials in the \(x_i\) of at least the
prescribed weight. Cancel successive initials by polynomials in
the lifts, lifting residue coefficients. Values are locally finite.
High valuation ideals lie in any given power of \(\mathfrak n\)
by cofinality below, and some such power lies in the required
monomial ideal since the list generates \(\mathfrak n\). Thus the
value is the maximum of minimum weights over representatives.
Symbol relations are precisely minima that can be raised, proving
\eqref{loc:graded-presentation}.

Take a closed point over the vertex on the smooth monomial
stratum of \(v\). The domain \(\widehat B\) (by excellence and
normality) embeds in the completion there. Indeed an affine chart ring in the
birational field embeds after flat base change in
\((B\setminus0)^{-1}\widehat B\). Its localization at the point
still contains \(\widehat B\) and embeds in its completion by
Krull intersection. This equals the original chart completion as
base completion preserves quotients by powers of the point ideal.
High value forces high generic stratum order by boundedness of the
normal weights, hence high order at the point. Indeed stratum ideal
powers are primary there since the associated graded is polynomial
over the integral stratum. Thus extended valuation ideals intersect
in zero in \(\widehat B\). Their images in each Artinian quotient
stabilize by finite length. Taking a common late ideal gives
surjections between successive stable images. By completeness
a nonzero stable image would lift to a nonzero element in every
extended ideal since ideals are closed. This proves cofinality.

For arbitrary positive weights the left side of
\eqref{loc:graded-presentation} still gives the graded ring of
the monomial-ideal filtration, before testing multiplicativity. Local finiteness
and containment in increasing maximal ideal powers give the same
maximum and relation arguments. For positive integral weights
collect coefficient ideals by Laurent degree to get the finitely
generated \(B[z]\)-algebra
\begin{equation}\label{loc:one-parameter}
 C=B[z,x_i z^{-b_i}:1\le i\le l]\subset B[z,z^{-1}],
 \qquad C/(z)=B[X]/\operatorname{in}_b J_x .
\end{equation}

\minorhead{Adjunction on a stratum}

The following argument avoids resolving the total space of \eqref{loc:one-parameter}.
\proofstep{loc:sign-transfer}{a}
\begin{sublemma}[Log canonicity for ideals with tied generators]\label{res:s4-transfer}
In the setting of Proposition~\ref{loc:sign-transfer} take \(\Pi=\prod_l\mathfrak b_l^{c_l}\) with rational \(c_l\ge0\),
\(v(\Pi)=A_S(v)\) and listed nonzero generators of equal value
within each ideal. Define \(\bar\Pi\) by their initials. Then
\[
 (S;\Pi)\text{ is lc at }x
 \quad\Longleftrightarrow\quad
 (\Spec R;\bar\Pi)\text{ is lc at the vertex}.
\]
Tests include all centres whose closures contain the point.
\end{sublemma}
\begin{proof}

On a marked projective resolution \(Y\) of the spread principalize
each \(\mathfrak b_l\), marking all listed functions and the lifts
of homogeneous generators of \(R\). Let \(r\) be the rational rank
of \(v\). Mark numerators and denominators of fractions whose values
form a lattice basis, and resolve maps to the projective line of
unit lifts of a separating transcendence basis of \(\kappa(v)/k\).
Monomiality gives these lists. Parameter values generate the group
and kernel monomials give independent residue variables over the
stratum field by dividing tied sums by a leading term. Thus
\(\operatorname{trdeg}_k\kappa(v)=\operatorname{trdeg}_k k(S)-r\).

The centre has codimension at least \(r\) by the marked values,
at most \(r\) by the independent residues. It is the generic point
of an intersection component \(P\) of \(r\) marked divisors \(E_i\).
Their parameters \(z_i\) have independent values generating the
lattice. Expansion modulo successive powers of the ideal of \(P\)
gives each nonzero regular function a unique least normal exponent.
Taking fractions gives
\[
 L=k(P)=\kappa(v),\qquad
 \operatorname{Frac}R=L(Z_1,\ldots,Z_r),\quad
 Z_i=\operatorname{in}_v z_i .
\]
The generic point maps to \(x\), so after localization \(P\) is
regular and proper over \(K\). All frames are absolute over \(k\).
To compare with a previous rank-\(r\) frame include its parameters
and separating lifts in the lists. The old parameters are units
times Laurent monomials in the new ones with unimodular exponent
matrix. In the logarithmic wedge the unit differentials restrict to
tangential terms and residue differentials undergo ordinary change
of basis over \(L\). Thus the leading form on the graded field is
unchanged even in positive characteristic.

Write \(\mathfrak b_l\cO_Y=\cO_Y(-G_l)\),
\(m_{li}=\ord_{E_i}G_l\), \(a_i=A_S(E_i)\). At the generic point
of \(P\) each listed generator \(g\) of \(\mathfrak b_l\) is a
monomial times a unit with exponent \(m_l\) by equality of values.
Independence gives \(\sum_l c_l m_l=a\). Put
\[
 \Psi=\sum_l c_lG_l-\divisor_Y\Omega,\qquad
 \Psi_P=(\Psi-\sum_i E_i)|_P,\qquad
 G'_l=G_l-\sum_i m_{li}E_i
\]
with coefficient one on each \(E_i\) in \(\Psi\). In a local
frame at the point under test take
\(\theta_P=\operatorname{Res}_P(\Omega/z^a)\). Then
\[
 \bar g=Z^{m_l}(g/z^{m_l})|_P,\qquad
 \Omega_v=\pm Z^a\bigwedge_i d\log Z_i\wedge\theta_P,\qquad
 \divisor_P\theta_P+\Psi_P=\sum_l c_lG'_l|_P .
\]
The last identity is simple-pole adjunction. The coefficients
\((g/z^{m_l})|_P\) generate the ideal of \(G'_l|_P\) by restricting
the surjection on \(Y\). Frame changes cancel by \(\sum_l c_lm_l=a\).

For a prime order \(w\) on or over \(\Spec R\), \(u=w|_L\)
is trivial or a multiple of a prime order. Trivial on \(K\),
it has a centre on \(P\). In that frame Lemma~\ref{loc:gaussian} gives
\[
 A_R(w)-w(\bar\Pi)\ \ge\
 A_{\theta_P}(u)-\sum_l c_l u(G'_l|_P)=A_{P,\Psi_P}(u),
\]
with equality for Gaussian extensions and right side zero for
trivial restriction. Indeed ideal \(l\) has order
\(m_l\cdot w(Z)+u(G'_l|_P)\). If \((S;\Pi)\) is lc, \(\Psi_P\)
is SNC with coefficients at most one, giving lc on the cone.

Conversely, at each prime \(H\) on \(P\) use its generic frame
and extend \(\ord_H\) by Gaussian weights one on all \(Z_i\).
Each positive homogeneous algebra generator has regular residual
coefficient and nonnegative nonzero normal exponent vector there,
so the extension is centred at the vertex. By equality above, lc
at the vertex implies \(1-\operatorname{coeff}_H\Psi_P\ge0\).
All other marked primes meeting \(P\) restrict transversely and
distinct restrictions share no component. Thus \(\Psi\) has
coefficients at most one near the whole localized \(P\).

For \(r>1\) blow up this intersection component on the spread.
The resulting prime has coefficient \(r-(r-1)=1\) and over \(x\)
meets no component of coefficient greater than one. For \(r=1\)
use \(E_1\) itself. Apply \cite[Lemma~6.3]{LB} to \((S,0)\)
with ideal \(\prod_l\mathfrak b_l^{M c_l}\) of exponent \(1/M\),
clearing denominators. For nonclosed \(x\) remove the images of
intersections of this prime with components of coefficient greater
than one. They are closed by properness and miss \(x\). A closed
point of the remaining closure of \(x\) belongs to the image of
the prime and of any bad component whose image contained \(x\).
The lemma excludes such a component, proving the converse.
\end{proof}

\minorhead{Testing the sign}

For integral \(b\ge\max\{1,m_j:j\}\) set
\(J=(h^b,h^{b-m_j}F_j:j)\), whose displayed generators have equal
\(v\)-value. First apply \hyperref[res:s4-transfer]{Lemma~\ref*{res:s4-transfer}} to \(h^{1/n}\), obtaining
lc for \(\bar h^{1/n}\) as a weighted ideal. For \eqref{loc:sign} use
\[
 \Pi=h^{(1-\eta_0)/n-a\delta} J^{\eta_0/(bn)} U^\delta ,
 \qquad 0<\eta_0<1,\quad 0<\delta\ll1
\]
with nonnegative rational exponents. For every \(q\),
\[
 q(\Pi)=\tfrac1n q(h)+\tfrac{\eta_0}{bn}\big(q(J)-bq(h)\big)
 +\delta\big(q(U)-a q(h)\big).
\]
At \(\delta=0\) this is lc with precisely the common lc places
as zeros. The same holds on the cone by the initial calculation
and \(\bar h^b\in\bar J\). On either ring a fixed resolution shows
that lc persists for some small \(\delta>0\) precisely under the
weak sign on the common slice. The cost ties give
\(v(\Pi)=v(h)/n=A_S(v)\), proving \eqref{loc:sign} without a
uniform perturbation size.

Thus exact tests stay exact on the cone. A common upper bound zero
on the cone transfers back, also after any finite enlargement by
nonnegative tests with ties at \(v\).
\end{proof}

\subsubsection{Compressing two gradings in the original local field}

\begin{proposition}[Composition of two graded degenerations]\label{loc:compression}
Let \(v\) be as above, scalar-invariant with \(nA_S(v)=v(h)=1\),
associated graded \(R\) and nowhere vanishing leading canonical
generator \(\Omega_v\). Let \(w\) be a nonnegative quasi-monomial
order on \(R\) invariant under the full \(v\)-torus. Form
\(R'=\operatorname{gr}_w R\) on the full affine ring, without
localizing at the centre of \(w\). Assume \(R'\) finitely generated,
normal and klt with leading canonical generator \((\Omega_v)_w\).
Suppose \(nA_R(w)=w(\bar h)=1\) and the common tests are exact
at both stages. Assume either that the induced scalar action on
\(R\) factors through the \(v\)-torus, or that \(w\) is the scalar
grading order divided by \(n\).

There exist centred quasi-monomial orders \(v'\) on the original
germ with \(nA_S(v')=v'(h)=1\), the same test equalities and
associated graded \(R'\) with a real grading injective on the
joint lattice and leading canonical generator \((\Omega_v)_w\).
Their values approach those of \(v\) in ratio uniformly on nonzero
nonunits. Value rank increases if \(w\) is nontrivial on the old
weight-zero field. In the first case the scalar action factors
through the joint value torus. In the second the joint grading
includes the scalar grading.
\end{proposition}
\begin{proof}

\proofstep{loc:compression}{a}
\begin{sublemma}[Real weights preserving a joint initial ideal]\label{res:s4-compression}
Under the hypotheses of Proposition~\ref{loc:compression}, for sufficiently small \(\delta>0\) making \((a,b')\mapsto a+\delta b'\) injective on the joint lattice, there is a centred scalar-invariant Abhyankar valuation \(v_\delta\) with associated graded \(R'\) in this grading. The ratios \(v_\delta(g)/v(g)\) tend uniformly to one on nonzero nonunits. For any fixed finite list of nonzero rational functions the double initials persist for all sufficiently small such \(\delta\).
\end{sublemma}
\begin{proof}
On the original field take the lexicographic valuation
\(V(g)=(v(g),w(\operatorname{in}_v g))\).
Its associated graded is \(R'\) with joint grading since torus
invariance splits the \(w\)-filtration across \(v\)-degrees.
Choose \(x_i\) as in \S~\ref{loc:pres-sec}, including lifts of
joint homogeneous generators of \(R'\), with value pairs
\((b_i,c_i)\). We may take scalar-homogeneous lifts. A unit
denominator contributes a nonzero residue scalar at a centred
order. Split the numerator into scalar components and take the
specified one, since the filtration is invariant and interpolation
on the infinitely many split torus points gives the splitting.
Include \(h\) and all scalar-homogeneous test numerators, keeping
inhomogeneous tests as finite rational tests below. We obtain
\[
 R'=B[X]/\operatorname{in}_{(b,c)}J_x .
\]
Indeed the first coordinate ensures cofinality. Only finitely many
pairs occur below any first-coordinate bound since each first
graded piece is finite-dimensional over \(K\). Thus the cancellation
in \S~\ref{loc:pres-sec} applies.

Take \(\delta>0\) small preserving the leading sets of finitely
many defining relations for this initial ideal and avoiding new
rational ties on the joint lattice. Then
\begin{equation}\label{loc:same-initial}
 \operatorname{in}_{(b,c)}J_x
 =\operatorname{in}_{b+\delta c}J_x .
\end{equation}
The relations give inclusion. If strict, preserve one extra
minimum while approximating by positive rational weights with
rational linear constraints for the finitely many ties. After integral
scaling the right quotient in \eqref{loc:same-initial} has
dimension \(s\). Indeed \eqref{loc:one-parameter} is a domain
essentially of finite type over \(k\) with fraction field
\(k(S)(z)\). Its principal special fibre is nonempty since the
unit survives, and of finite type over \(K\). All its minimal
primes have height one in the algebra, thus residue transcendence
degree \(s\) over \(K\) by the dimension formula. The left ideal
is prime of quotient dimension \(s\) by Abhyankar equality for
\(w\) and the resulting graded field transcendence degree. Strict
inclusion is impossible.

By the domain property and \S~\ref{loc:pres-sec}, maximizing minimum
weights over representatives for \(b+\delta c\) defines a centred
valuation \(v_\delta\) on \(B\). Its associated graded is \(R'\)
with weights \((a,b')\mapsto a+\delta b'\). For any prescribed
finite rational tests take lex-optimal polynomial representatives
of numerators and denominators and preserve their finitely many
minima. The leading polynomials remain nonzero in
\eqref{loc:same-initial}, preserving double initials. Given
\(\eta_0>0\), for small \(\delta\) we have
\[
 (1-\eta_0)v(g)\le v_\delta(g)\le (1+\eta_0)v(g)
 \qquad(0\ne g\in B).
\]
Compare generator weights and maximize over representatives using
the first-coordinate presentation for \(v\). Homogeneity
preserves the scalar action. The graded field has full transcendence
degree, so \(v_\delta\) is Abhyankar. The joint character lattice
has larger rank if \(w\) is nontrivial on the old angular field.
\end{proof}

Write \(F\) for the old angular field. Lift a basis of \(v\)-values
by \(z_i\), with \(Z_i=\operatorname{in}_v z_i\). On \(F(Z_i)\),
\(w\) is Gaussian by invariance under the \emph{full} \(v\)-torus.
Its restriction to \(F\) is Abhyankar by the relative inequality.
The residue field is finitely generated since \(F\) is finite over
the rational field given by independent values and residue
transcendence generators, hence the residue extension is finite.
Choose \(y_j\in F\) with values a lattice basis of \(w|_F\)
and unit lifts \(r_l\in F\) of a separating transcendence basis
of its residue field over \(k\), allowing empty lists. Lift
\(y,r\) to \(v\)-units with these residues and write
\[
 \Omega=H\bigwedge_i d\log z_i
 \wedge\bigwedge_j d\log y_j\wedge\bigwedge_l dr_l .
\]
The \(y,r\) differentials form a basis over \(F\), since independent
value coordinates modulo \(p\) and independent residue \(p\)-basis
monomials give a \(p\)-basis. On the joint lattice the \(z,y\)
values form a basis, as projection to the old lattice has kernel
the group of \(w|_F\). The lex residue field is that of \(w|_F\),
so \(r\) is separating. For \(w\) alone the \(Z,y\) values may
be dependent. Split the kernel of their map to the \(w\)-lattice
by a unimodular monomial change. By the Gaussian rule the zero-weight
monomials have algebraically independent residues over the residue
field of \(w|_F\) and generate the remaining residue variables.
Indeed divide each coefficient in \(F\) by a \(y\)-monomial of
its value. Every tied rational fraction then reduces, after
division by a leading term, to a ratio of residue polynomials.
The new residue coordinates together with \(r\) are separating
and the determinant is a unit in every characteristic.

Include these probes, their lifts and \(H\) among the tests of \hyperref[res:s4-compression]{Lemma~\ref*{res:s4-compression}} for
\eqref{loc:same-initial}. Injectivity preserves the joint
degree-zero field of homogeneous fractions, so \(r\) stays
separating for \(v_\delta\). On a marked resolution of the tests
and their maps to the projective line the probe values force at
least as many marked divisors through the centre as the rational
rank. Regularity of the unit maps and absolute transcendence degree
of the separating residues give the reverse bound. The centre
is generic in the transverse intersection. Monomial expansion and
generation by fractions give a lattice basis of parameter values
and prove quasi-monomiality. The logarithmic wedge changes by a unit of
value zero, with leading Jacobian the product of a unimodular
determinant and a nonzero residue Jacobian. The same computation
at the two earlier stages gives
\[
 A_S(v_\delta)=v_\delta(H)
 =A_S(v)+\delta A_R(w)=\frac{1+\delta}{n},
 \qquad
 \Omega_{v_\delta}=(\Omega_v)_w .
\]
As \(v_\delta(h)=v(h)+\delta w(\bar h)=1+\delta=nA_S(v_\delta)\),
all ties persist. Dividing by \(1+\delta\) retains the arbitrarily
close comparison. These absolute logarithmic differentials impose
no index condition in a presentation lattice.
\end{proof}

\subsection{An exact minimum on the prescribed lc skeleton}\label{loc:min-sec}

For comparison after degeneration as in \cite[\S\S~4--6]{BK}
and \cite[Appendices E--F]{UC}, minimize on an lc skeleton.
Two length comparisons yield a one-sided volume derivative even
as the leading exponents change.

Retain the input ranges of Theorem~\ref{wild:exposed}, including the scalar and zero-place hypotheses in the smaller range. Write \(o\) for the germ point,
\(A=\cO_{W,o}\), \(\mathfrak m\) for its maximal ideal,
\(K=\kappa(o)\), \(s=\dim A\). Let \(\mathcal K\) be the compact
normalized lc skeleton of \(\mathfrak a=\prod I_\nu^{c_\nu}\),
with nonempty subset \(\mathcal K_o\) of orders centred at \(o\).
For nonzero ideals \(J_j\subset A\) and real \(b_0>0,\ c'_j\ge0\)
take a height
\[
 a(v)=b_0A_W(v)-\sum_j c'_j v(J_j),\qquad
 a(v)\ge \rho A_W(v)
\]
on the cone over \(\mathcal K\) for some \(\rho>0\). For a centred
order there put
\[
 V(v)=\lim_{T\to\infty}\frac{s!}{T^s}\,
 \ell_A\big(A/\{g:v(g)>T\}\big).
\]
\begin{theorem}[The unique minimizer and the comparison on its cone]\label{loc:minimum}
The limit exists and is positive. On \(\mathcal K_o\) the minimum
of \(a(v)^sV(v)\) is attained at a unique \(v\), invariant under
every torus preserving the data. This \(v\) satisfies the hypotheses
of Theorem~\ref{wild:exposed}.

Let \(R=\operatorname{gr}_v A\) with real grading \(v_R\), and
take the product \(\mathfrak a'\) of initial ideals from
Theorem~\ref{wild:exposed}, forming \(J'_j\) by the same
minimum-value rule. Every nonzero lc order
\(w\) of \((\Spec R,\mathfrak a')\) satisfies
\begin{equation}\label{loc:comparison}
 a'(w)=b_0 A_R(w)-\sum_j c'_j w(J'_j)>0,\qquad
 w(G)\le s\,\frac{a'(w)}{a(v)}\,v_R(G)\quad(0\ne G\in R).
\end{equation}
This includes centres of positive dimension and real monomial
orders of the lc skeleton.\prooflater[conclusion]{loc:minimum}
\end{theorem}

Work at discrepancy one. Changing cutoff gives
\(V(\alpha v)=\alpha^{-s}V(v)\) for \(\alpha>0\), so the objective
is constant on rays. On \(A_W=\alpha\) the initial data persist
and \(v,v_R(G),a(v)\) scale by \(\alpha\), preserving
\eqref{loc:comparison} and the ratios of Corollary~\ref{loc:gap}.
At discrepancy \(1/n\) the factor in \eqref{loc:comparison} is
still \(s\).

\subsubsection{A directional volume formula allowing zero coordinates}\label{loc:volsec}

On a smooth birational model of \(W\), even locally at a closed
point \(y\) over \(o\), take regular parameters \(x_1,\ldots,x_s\)
with monomial weights \(\lambda\ge0\). Use the generic point of
the stratum cut out by positive-weight parameters. On \(g\in A\)
the order minimizes \(\lambda\cdot e\) over completed exponents
at \(y\). Indeed for any nonnegative cutoff the larger-weight
ideal uses only positive variables. Its completed quotient is
finite free over the series ring in zero-weight variables on the
surviving positive-variable monomials. Outside the stratum prime,
multiplication is injective by triangularity in positive degree.
Thus the ideal is primary after completion and by faithful flatness
before it. Membership agrees at \(y\), in its completion and at
the stratum generic point.

Choose an additive total order on \(\mathbb N^s\) refining weight
and strictly respecting componentwise order. Finiteness of the
componentwise-minimal exponents gives a first exponent \(\nu(g)\).
The monoid \(M=\{\nu(g):0\ne g\in A\}\subset\mathbb Z^s\)
generates the lattice since local parameters are fractions of
\(A\). Put \(C=\overline{\operatorname{cone}}M\) and suppose
\(v_\lambda\) centred at \(o\).

\proofstep{loc:minimum}{a}
\begin{sublemma}[Volume and its one-sided derivative]\label{res:s4-volume}
In the chart above with \(v_\lambda\) centred at \(o\), let \(K_y/K\) be the finite residue extension at \(y\) of degree
\(\delta\). The Cohen coefficient field in the equicharacteristic
complete regular local ring need not respect a copy of \(K\) in
the local ring. The limit defining the volume exists and with coordinate lattice volume one has
\begin{equation}\label{loc:cone-volume}
 V(v_\lambda)=\delta s!\operatorname{Vol} P,\qquad
 P=C\cap\{e:\lambda\cdot e\le1\}.
\end{equation} The body \(P\) is compact and full dimensional. Suppose \(\lambda_t=\lambda+t\beta\ge0\) for small \(t\ge0\). Order exponents by \((\lambda_t,\beta,\text{lexicographic exponents})\) also at zero. For the resulting cones \(C=C_0,C_t\) the comparisons \eqref{loc:two-jets} hold. The right derivative is given by \eqref{loc:volume-derivative} with \(P\) formed from this \(C_0\).
\end{sublemma}
\begin{proof}
Modulo values above \(T\), distinct exponents of weight at most
\(T\) give independent classes by triangularity. Filtering by
leading terms, each exponent contributes a subquotient killed by
\(\mathfrak m\) with coefficient space a \(K\)-subspace of \(K_y\),
since residue lifts act by scalars on leading coefficients.
There are finitely many since \(v_\lambda(\mathfrak m)>0\)
and Hilbert--Samuel bounds length by \(O(T^s)\). This gives the
upper count with factor \(\delta\).

For the lower count clear unit lifts on the model of a \(K\)-basis
of \(K_y\) by one denominator in \(A\). The resulting elements
share an exponent with independent leading coefficients.
Multiplication by any exponent representative gives \(\delta\)
independent coefficients at its fixed translate, shifting the
cutoff by a bounded constant.

Any finitely generated submonoid spanning the group contains a
fixed translate of all lattice points in its cone. Indeed taking
integer parts in conical combinations leaves finitely many lattice
remainders. Write them as monoid differences and add the sum of the
subtrahends. Each finite cone has bounded truncation since nonzero
chosen exponents have positive weight. Lattice asymptotics give
the lower bound in \eqref{loc:cone-volume} on that cone.
Finite cones exhaust the interior of \(C\) by approximating points
around each interior point. The polynomial length bound gives
\(P\) finite volume. This full-dimensional closed convex set is
bounded since an interior ball and distant points would span cones
of unbounded volume. Its boundary has measure zero, so counting
lattice points in \(P\) gives the matching upper bound and proves
\eqref{loc:cone-volume}. In particular \(\lambda>0\) on
\(C\setminus\{0\}\), even with zero coordinates.

For \(\lambda_t=\lambda+t\beta\ge0\), \(0\le t\ll1\), order by
\((\lambda_t,\beta,\text{lexicographic exponents})\), including
at zero. This respects componentwise order since \(\beta_i\ge0\)
where \(\lambda_i=0\). Denote the cones at zero and \(t\) by
\(C,C_t\). For each fixed regular function the finite list of
componentwise-minimal exponents preserves its initial exponent for
sufficiently small \(t\) depending on the function. Thus
\[
 \left.\frac{d}{dt}\right|_{0+}v_{\lambda_t}(g)
 =\beta\cdot\nu(g).
\]
We need both comparisons
\begin{equation}\label{loc:two-jets}
\begin{split}
 V(v_{\lambda_t})&\ge \delta s!\operatorname{Vol}\big(C\cap\{\lambda_t\le1\}\big),\\
 V(v_\lambda)&\ge \delta s!\operatorname{Vol}\big(C_t\cap\{\lambda\le1\}\big).
\end{split}
\end{equation}
For the first take distinct old leading exponents of \emph{new}
weight at most \(T\), with representatives, and translate as above.
For any finite such list let \(d_0\) clear the basis lifts. In the
new quotient at \(T+\lambda_t\cdot\nu_{\rm old}(d_0)\) start from
zero and adjoin the translated tuples in decreasing old order as
\(A\)-generators. Each adds length at least \(\delta\). Indeed a
relation modulo later exponents with a unit coefficient would give
a nonzero residue combination at the incoming old exponent, by
independence. Multipliers in \(A\) cannot lower later exponents
to it. The term survives the new cutoff even if it no longer
leads. Thus the incoming classes are independent modulo
\(\mathfrak m\) times their span and the later terms. A nonzero
old exponent of zero new weight would give unbounded length by
taking powers. The finite-cone count of \eqref{loc:cone-volume}
now gives the first bound. Interchange orders for the second.

Write \(\{\lambda\le1\}=\{e:\lambda\cdot e\le1\}\).
The truncations \(P_t=C_t\cap\{\lambda\le1\}\) converge to \(P\)
in Hausdorff distance. Their volumes are uniformly bounded by
\eqref{loc:two-jets}. Persistence of finitely many old exponents
gives a common full-dimensional simplex for small \(t\), hence a
uniform radius bound by the ball and cone argument. Compactness
of distance functions on a fixed ball gives subsequential limits.
Each contains \(P\) by persistence of every old exponent. Off the
boundary of a full-dimensional convex limit, membership stabilizes
by separation, giving volume convergence. By \eqref{loc:two-jets}
the limit has volume at most that of \(P\), hence equals \(P\).

For any cone \(D\) with
\(Q=D\cap\{\lambda\le1\}\subset\{\|x\|\le R_0\}\), radial
integration gives uniformly for fixed \(R_0\)
\[
 \operatorname{Vol}(D\cap\{\lambda_t\le1\})-\operatorname{Vol}(Q)
 =-(s+1)t\int_Q \beta\cdot x\,dx+O(t^2).
\]
Indeed the radial volume factor on \(\lambda=1\) is
\((1+t\beta\cdot x)^{-s}\), and a linear function averages on
\(Q\) to \(s/(s+1)\) times its mean for the induced probability
on directions. Apply \eqref{loc:two-jets} and
\eqref{loc:cone-volume} with \(D=C\) for the lower difference
and \(D=C_t\) for the upper. This gives
\begin{equation}\label{loc:volume-derivative}
 \left.\frac{d}{dt}\right|_{0+} V(v_{\lambda_t})
 =-\delta s!(s+1)\int_P \beta\cdot x\,dx .
\end{equation}
\end{proof}

\paragraph{An inseparable residue calculation.}
Take \(A=k[c,x,y]_{(x,y)}\), \(K=k(c)\). On the blowup of
\((x,y)\) in the chart \(u=y/x\) take the point \(x=b=0\)
with \(b=u^p-c\), of residue degree \(p\). Weight \((x,b)\)
by \((1,\tau)\), \(\tau\ge0\), breaking ties by \(b\)-exponent.
Triangularity in \(y\) gives a basis in ordinary degree \(j\),
\[
 x^{j-pi-r}y^r(y^p-cx^p)^i=x^ju^rb^i,\qquad
 0\le r<p,\quad pi+r\le j.
\]
For each \((j,i)\) the
occurring powers of the residue of \(u\) are independent over
\(K\). Thus the length through \(T\) is
\[
 \sum_{i\ge0}\sum_{r=0}^{p-1}
 \max\{0,\lfloor T-(p+\tau)i-r\rfloor+1\}.
\]
Localization preserves the count as high maximal ideal powers
vanish in the quotient. Thus \(V=p/(p+\tau)\), \(V'(0+)=-1/p\).
The old cone has rays \((1,0),(p,1)\), so the second coordinate
integrates over \(P\) to \(1/(6p^2)\). With \(\delta=p\),
\eqref{loc:volume-derivative} gives exactly this derivative.

\subsubsection{Attainment and uniqueness}

\proofstep{loc:minimum}{b}
\begin{sublemma}[Boundary divergence and uniqueness of the minimum]\label{res:s4-minimum}
For the data of Theorem~\ref{loc:minimum}, \(V\) is continuous on \(\mathcal K_o\) and tends to infinity on approach to \(\mathcal K\setminus\mathcal K_o\). The objective \(a^sV\) attains its minimum on \(\mathcal K_o\) at a unique order, invariant under every torus preserving the data.
\end{sublemma}
\begin{proof}
For a convergent sequence on the finite \(\mathcal K\) pass to
one incident chart at a closed point over \(o\) on the stratum
closure by properness. At a centred limit \(\lambda\) the first
bound in \eqref{loc:two-jets} of \hyperref[res:s4-volume]{Lemma~\ref*{res:s4-volume}} works for any nearby weights and
fixed tie refinement at \(\lambda\). Boundedness of \(P\) gives
lower semicontinuity. The reverse follows from
\(\lambda'\ge(1-o(1))\lambda\) componentwise, hence on regular
functions. At a noncentred limit choose
\(0\ne f\in\mathfrak m\) with \(v_\lambda(f)=0\). At each centred
term its leading exponent is nonzero. Complete it to an independent
list with numerators and denominators of the \(s\) parameters,
whose exponent differences are the standard basis. These finitely
many functions have bounded weights. The simplex count in
\eqref{loc:cone-volume} bounds volume below by the reciprocal
product of the \(s\) weights, tending to infinity as the value of
\(f\) tends to zero. Thus the minimum is attained since \(a\) is
continuous and at least \(\rho\) on \(\mathcal K\).

For centred orders of finite positive volume as above,
\(u\ge(v+w)/2\) on regular functions implies
\(V(u)\le\tfrac12(V(v)+V(w))\), strictly if \(v\ne w\).
On \(A/\mathfrak m^L\) over any
coefficient field of \(\widehat A\) choose a basis simultaneously
adapted to the induced \(v,w\)-filtrations. On each first graded
piece adapt a basis to the second filtration and lift inside the
intersections. Denote levels by \(v_i,w_i\). For fixed integral
\(m>0\) let \(L\to\infty\), truncating at \(T_L\to\infty\)
below all three values on \(\mathfrak m^L\), say a small fixed
positive multiple of \(L\). Every lift has the indicated truncated
levels, hence \(u\)-level at least \((v_i+w_i)/2\) after the same
truncation. Thus on a \(u\)-adapted basis the sum of exponentials
of minus the truncated levels divided by \(m\) is at most
\begin{equation}\label{loc:strict-volume}
 \sum_i e^{-(v_i+w_i)/(2m)}
 =\frac12\sum_i \big(e^{-v_i/m}+e^{-w_i/m}\big)
 -\frac12\sum_i\big(e^{-v_i/(2m)}-e^{-w_i/(2m)}\big)^2 .
\end{equation}
Indeed by spanning, below any threshold there are at most as many
\(u\)-levels as basis vectors of lower average level.

Each adapted exponential sum divided by \(m^s\) tends to its
volume, first in \(L\) then in \(m\). Below \(T_L\) quotient
dimensions are unchanged and \(O(L^s)e^{-T_L/m}\to0\) for fixed
\(m\). For the remaining limit use
\(m^{-1}\int_0^\infty e^{-t/m}\dim A/\{v>t\}\,dt\),
\eqref{loc:cone-volume} and the polynomial bound. If \(v\ne w\),
say \(w(F)=b>a_1=v(F)>0\), take \(0<\theta<b-a_1\).
Modulo \(v>m(a_1+\theta)\), the image of \(F^m A\) has dimension
\(\dim A/\{v>m\theta\}\) by multiplicativity and comes from
\(w\)-level at least \(mb\).
Hence for large \(L\) at least this many simultaneous basis vectors
have \(v_i\le m(a_1+\theta),\ w_i\ge mb\). The last sum in
\eqref{loc:strict-volume} divided by \(m^s\) stays bounded away
from zero, proving strictness.

Scale two minimizers to \(a=1\). By Proposition~\ref{main:convex}
and compactness some \(u\) in the cone over \(\mathcal K\) has
\(A_W(u)=(A_W(v)+A_W(w))/2\) and dominates their average on
\(A\setminus\{0\}\). Normalize by discrepancies, weight accordingly
and include generators of every \(I_\nu\) to stay on \(\mathcal K\).
For real inputs take limits on a fixed resolution. Then \(u\) is
centred with \(a(u)\le1\), contradicting \eqref{loc:strict-volume}
unless both candidates agree. This proves uniqueness after normalization
and hence torus invariance before any use of degeneration.
\end{proof}

\begin{corollary}[Continuity and stability of the minimizer]\label{loc:gap}
On a fixed skeleton the minimizer varies continuously with the
height coefficients given a common positive lower bound on the
normalized slice. For varying data with fixed \(s\), two centred
orders with objectives within factors \(1+o(1)\) of the minimum
have values within factors \(1+o(1)\) of each other simultaneously
on all regular functions, upon scaling both to height one or both
to discrepancy one.
\end{corollary}
\begin{proof}
Compactness, uniqueness and volume divergence at the noncentred
boundary in \hyperref[res:s4-minimum]{Lemma~\ref*{res:s4-minimum}} give continuity. For uniformity fix \(0<\eta<1\).
At height one suppose \(w(F)>(1+\eta)v(F)>0\). In the proof of
\eqref{loc:strict-volume} use \(F^{\lfloor m/v(F)\rfloor}\) below
the \(v\)-cutoff \((1+\eta/4)m\). For large \(m\) the image of
its multiples has \(w\)-level at least \((1+\eta/2)m\) and
dimension asymptotic to \((\eta/4)^s m^sV(v)/s!\). The subtracted
sum saves a positive fraction of \(V(v)\) depending only on
\(s,\eta\), contradicting near-minimality by the same interpolation.
Interchange orders. Discrepancies are values on \(\mathfrak a\),
so they satisfy the same comparison, giving the rescaled result.
\end{proof}

\subsubsection{A finite exposed face through the exact minimizer}

\proofstep{loc:minimum}{c}
\begin{sublemma}[Finite tests at the exact minimizer]\label{res:s4-support}
For the minimizer \(v\) of \hyperref[res:s4-minimum]{Lemma~\ref*{res:s4-minimum}} on \(A_W=1\), there is a finite \(G\subset A\setminus\{0\}\) such that \(w\in\mathcal K\) and \(w(g)\ge v(g)\) for all \(g\in G\) force \(w=v\). Thus \(v\) satisfies the supporting condition of Theorem~\ref{wild:exposed}.
\end{sublemma}
\begin{proof}
Normalize by \(A_W(v)=1\). Any \(w\in\mathcal K\) dominating
\(v\) on all regular functions is centred with \(a(w)\le a(v)\)
and must equal \(v\). Indeed otherwise \(w(F)>v(F)>0\) for some
\(F\). For \(1/w(F)<h<1/v(F)\) the multiples of
\(F^{\lfloor hT\rfloor}\) lie for large \(T\) in the kernel from
the \(v\)-quotient at \(T\) to the \(w\)-quotient. Their dimension
in the former equals the quotient dimension at
\(T-\lfloor hT\rfloor v(F)\), a positive asymptotic fraction
of the total. This forces strictly smaller volume.

In a common chart as above consider the compact set of outgoing
unit directions at \(v\) on each incident simplex. In every such
direction \(\beta\) some regular \(g\) has strictly negative
right value derivative. Otherwise \(\beta\cdot x\ge0\) throughout
\(C\) of \S~\ref{loc:volsec}, strictly on a nonempty open part
by full dimension and \(\beta\ne0\). Formula~\eqref{loc:volume-derivative} of \hyperref[res:s4-volume]{Lemma~\ref*{res:s4-volume}}
gives strictly negative volume derivative. Every generator of
every \(J_j\) has nonnegative derivative, so \(a\) has nonpositive
derivative. Nearby orders are centred in \(\mathcal K\), contrary
to minimality.

For fixed \(g\) the derivative is continuous piecewise linear in
the direction as a minimum over finitely many tied terms. By
compactness finitely many functions detect all directions per
simplex. Concavity preserves strict decrease on each segment,
excluding simultaneous domination near \(v\). The first paragraph
and compactness give finitely many further tests elsewhere. Thus
Lemma~\ref{wild:finite-support} supplies the hypothesis of
Theorem~\ref{wild:exposed} at \(v\). Thus we may use its stratum, initial
algebra and canonical generator.
\end{proof}

\subsubsection{Lifting a zero order to a direction at the minimum}\label{loc:liftsec}

Fix the minimizer of \hyperref[res:s4-support]{Lemma~\ref*{res:s4-support}}. On the smooth marked resolution isolating the simplex take normal
equations \(x_i\) of \(E_i\), \(1\le i\le r\), with rationally
independent weights \(\lambda_i>0\). The stratum closure \(P\)
has field \(L=k(P)\), the leading field is \(L(X_1,\ldots,X_r)\)
with \(X_i=\operatorname{in}_v x_i\), and the value torus acts on
the \(X_i\). The leading canonical character is
\((a_i)=(A_W(E_i))\). Generators of each \(I'_\nu\) can be taken
homogeneous of one exponent vector by their common value
\(v(I_\nu)\) and independence.

\proofstep{loc:minimum}{d}
\begin{sublemma}[Lifting a prime lc order to a direction]\label{res:s4-direction}
Every prime lc order \(w\) of \((\Spec R,\mathfrak a')\) is
Gaussian over \(L\) in these variables. It gives a path \(v_t\) starting at \(v\), with weights affine in \(t\) in a common smooth chart. For small \(t>0\) one has \eqref{loc:discrepancy-identity} and \(v_t/A_W(v_t)\in\mathcal K_o\). For each \(0\ne g\in k(W)\), \eqref{loc:direction-identity} holds for all sufficiently small \(t>0\) depending on \(g\).
\end{sublemma}
\begin{proof}
The restriction of \(w\) to \(L\) is trivial
or a multiple of a prime order by relative Abhyankar. The Gaussian
order \(w_g\) with this restriction and the same \(X_i\)-weights
has a centre on \(\Spec R\) by homogeneous generation and agrees
on \(\mathfrak a'\), so is nontrivial as
\(w(\mathfrak a')=A_R(w)>0\). Lemma~\ref{loc:gaussian} gives
\[
 A_R(w)\ge A_R(w_g)\ge w_g(\mathfrak a')=A_R(w).
\]
Indeed in \(\omega_v\) the coefficient in \(L\) and Laurent
monomial multiplying the logarithmic torus wedge and base volume
form have equal values at both orders. Equality in the logarithmic
test forces the Gaussian rule.

For trivial restriction vary the weights to \(\lambda_i+t\beta_i\)
with \(\beta_i=w(X_i)\). For restriction \(e\ord_H,\ e>0\),
first display \(H\) on a smooth stratum model still cut out by
\(r\) SNC divisors. Work locally along successive generic centres,
starting with \(P\) proper over \(o\). While the centre on the
smooth stratum has codimension at least two, shrink about its
generic point to make it smooth and blow it up in the smooth
ambient model. On charts with exceptional coordinate tangential
to \(P\) the \(r\) strict transforms meet transversely along the
strict transform of \(P\), its corresponding blowup. Properness
of the blowup retains the generic centre of \(H\) over its previous
generic centre. Its discrepancy over the smooth stratum drops by
at least one at each step by the smooth blowup formula, so it
becomes a prime in finitely many steps. A map to \(W\) is needed
only near the resulting generic point.

Take new local normal equations \(x_i\), a parameter \(y\) cutting
out \(H\) on the stratum and lifts \(z\) of a separating residue
basis of \(H\). These give an absolute logarithmic frame over \(k\)
at its generic point. At a closed point over \(o\) in a suitable
open of \(H\), supplement the \(r+1\) normals by \(s-r-1\) local
parameters of weight zero, possibly different from the absolute
lifts \(z\). Recompute \(X_i=\operatorname{in}_v x_i\), multiplying
each normal variable by an element of \(L^\times\). Assign weights
\[
 (\lambda_i+t\beta_i,\ te,\ 0),\qquad
 \beta_i=w(X_i)
\]
in that order, defining \(v_t\). For each fixed \(0\ne g\in k(W)\)
and sufficiently small \(t>0\) depending on \(g\),
\begin{equation}\label{loc:direction-identity}
 v_t(g)=v(g)+t\,w(\operatorname{in}_v g).
\end{equation}
For regular functions at the point select the least normal exponent,
then the least \(y\)-order of its coefficient at the generic point
of \(H\). Only finitely many componentwise-minimal exponents enter.
Pass to quotients for rational functions and omit \(y\) in the
trivial restriction case. Likewise
\begin{equation}\label{loc:discrepancy-identity}
 A_W(v_t)=1+tA_R(w).
\end{equation}
For nontrivial restriction write
\(\omega=h\bigwedge_i d\log x_i\wedge dy\wedge dz\), with
\(\operatorname{in}_v h=\psi X^a,\ \psi\in L^\times\). In smooth
coordinates the discrepancy is \(v_t(h)+te\), whose slope by
\eqref{loc:direction-identity} is \(w(\psi X^a)+e\), the Gaussian
discrepancy of \(\omega_v\). The smooth formula follows for rational
weights from monomial blowups and extends continuously piecewise
linearly to real weights. We use it on rational polyhedral zero sets.

Apply \eqref{loc:direction-identity} to generators of each \(I_\nu\),
including a finite list attaining the specialized ideal minimum.
Indeed the minimum-value
initials of any finite generating list span the minimal part over
\(K\), since coefficients of positive order cannot contribute and
\(\kappa(o)=K\). Thus \(v_t(\mathfrak a)=v(\mathfrak a)+t
w(\mathfrak a')=A_W(v_t)\) for small \(t\). Normalizing by
\eqref{loc:discrepancy-identity} gives orders in \(\mathcal K\).
Indeed both sides are rational piecewise linear in the new chart
weights. Approximate within the zero set by rational weights
preserving positive coordinates. The resulting divisorial zeros
normalize into the compact original skeleton. Evaluation on each
fixed function and passage to a limit put \(v_t/A_W(v_t)\)
there too, centred at \(o\) by finitely many maximal ideal tests.
The extra blowups need not resolve the whole marking.
\end{proof}

\subsubsection{Uniform comparison on the new ring}

\begin{proof}[Conclusion of the proof of Theorem~\ref{loc:minimum}]\phantomsection\label{prf:loc:minimum}
For a prime lc order \(w\) use the chart of \hyperref[res:s4-direction]{Lemma~\ref*{res:s4-direction}} in \S~\ref{loc:liftsec} and apply
\eqref{loc:volume-derivative}, extending \(\lambda\) by zeros
and using \(\beta\) for the full derivative row, including \(e\)
when present. Formula~\eqref{loc:direction-identity} gives
\[
 \beta\cdot\nu(g)=w(\operatorname{in}_v g)\ge0
 \qquad(0\ne g\in A).
\]
Thus \(\beta\ge0\) on \(C\). By \eqref{loc:direction-identity}
and \eqref{loc:discrepancy-identity},
\(\left.\frac{d}{dt}\right|_{0+}a(v_t)=a'(w)\), since
derivatives on tied generators of \(J_j\) have minimum \(w(J'_j)\).
By homogeneity \(a(v_t)^sV(v_t)\) has nonnegative right
derivative at zero. Cancelling \(\delta\) in
\eqref{loc:volume-derivative} gives
\begin{equation}\label{loc:mean-bound}
 \frac1{\operatorname{Vol}P}\int_P \beta\cdot x\,dx
 \le \frac{s}{s+1}\frac{a'(w)}{a(v)}.
\end{equation}
A nonnegative linear function on a compact full-dimensional convex
body has maximum at most \(s+1\) times its mean. Its superlevel at
\(u\) times the maximum contains the body contracted towards a
maximizer by factor \(1-u\). Integrate \((1-u)^s\) from zero to
one. On \(P\) this yields
\(w(\operatorname{in}_v g)\le s a'(w)v(g)/a(v)\).
Every homogeneous element is an initial, and on sums \(w\) obeys
the Gaussian minimum rule in the exponent grading. This proves
the inequality in \eqref{loc:comparison}. Since
\(w(\mathfrak a')=A_R(w)>0\), some initial factor has a generator
of positive value, giving strict positivity of \(a'(w)\).
Rational approximation on normalized lc cones extends the bound
to real weights, with strict positivity by the same argument.
\end{proof}

\subsubsection{Character and positivity under a prior torus}\label{loc:torus-sec}

\proofstep{loc:minimum}{e}
\begin{sublemma}[The canonical character under a prior torus]\label{res:s4-character}
Use the initial algebra of Theorem~\ref{wild:exposed} at the minimizer of \hyperref[res:s4-minimum]{Lemma~\ref*{res:s4-minimum}}. A prior split torus preserving \(o\) and the objective data and acting trivially on \(K\) commutes on \(R\) with the torus of normal degrees. If \(\omega\) has character \(\chi_0\), the joint character of \(\omega_v\) is \((\chi_0,(A_W(E_i))_i)\), interior to the cone of occurring degrees in the lattice they generate.
\end{sublemma}
\begin{proof}
A prior split torus on \(W\) preserving \(o\) and the objective
data fixes \(v\) by uniqueness. For joint grading assume it fixes
\(\kappa(o)\) pointwise as the scalar action below does. Its action
on finite jets gives a weight decomposition over the residue field
on each homogeneous piece of \(R\), a jet subquotient killed by
\(\mathfrak m\). The torus of \(r\) normal degrees commutes with
the induced prior action without equivariant resolutions or model
operations. If \(\omega\) has character \(\chi_0\), then \(\omega_v\)
has joint character \((\chi_0,a)\). Indeed use functions of lattice
basis values and lifts of a separating basis in \(L\). Changing
such lists in logarithmic normal and ordinary residual frames gives
a block triangular leading Jacobian with unimodular integer and
separating residue Jacobian blocks. Differentiate the unique initial
normal terms. Higher normal weights stay higher under logarithmic
normal and ordinary residual differentiation. Thus taking the
leading form commutes with pullback by every field automorphism
preserving \(v\), in any characteristic.

Let \(M\) be the lattice generated by occurring joint degrees,
of arbitrary index in a presentation lattice. The fraction field
is \(L_0(M)\) with \(L_0\) the field of weight-zero homogeneous
fractions. Choose rational homogeneous monomials for a basis of
\(M\) and divide each homogeneous element by its corresponding
monomial. The grading gives algebraic independence. The canonical
character \(\chi\in M\) lies in the interior of the cone of
occurring degrees. Indeed any nonzero primitive cocharacter
nonnegative there defines a divisorial weight order centred on
the spectrum. In Laurent coordinates its discrepancy is its
pairing with \(\chi\), positive by klt. Finite generation makes
the cone rational polyhedral, giving strict positivity on the
nonzero dual cone. The real grading \(v\) is positive on every
nonconstant homogeneous degree since it was centred at \(o\).
\end{proof}

\subsubsection{Two checks on the hypotheses}\label{loc:minimum-examples}

\begin{example}[A nonnormal initial ring at an lc place]\label{ex:nonnormal-initial}
For \(K=k(c),\ p>2,\ A=K[x,y]_{(x,y)}\) take \(h=y^2-cx^2\).
On blowing up the origin the strict transform meets the exceptional
line \(E\) transversely at the degree-two point \(x=v^2-c=0\)
in the chart \(v=y/x\). Blow it up with exceptional divisor \(D\).
SNC gives \(E(h)=A(E)=2\) and \(D(h)=A(D)=3\).
The initial algebra for \(D\) is
\[
 K[X,Y,H]/(Y^2-cX^2),\qquad
 \deg X=\deg Y=1,\quad\deg H=3 .
\]
Indeed expand in \(x^i y^j h^l,\ j=0,1\). Their symbols are
\(X^{i+j+2l}(\sqrt c)^j U^l\), with \(U\) the symbol of \(v^2-c\)
at the blown-up point. Distinct \(X,U\)-exponents are independent
and the two residue coefficients independent over \(K\). The
integral element \(Y/X\) of degree zero is missing.

At \(E\)-order \(m\) the first homogeneous polynomial of a regular
function has \(v\)-degree at most \(m\), hence order at \(v^2-c\)
at most \(\lfloor m/2\rfloor\). Higher \(x\)-terms cannot cancel
this leading \(x\)-term in the order at the smooth point. Thus
\(D/3\le E/2\) on all regular functions, strictly on \(x\).
The finite supporting condition of Theorem~\ref{wild:exposed}
fails for \(D/3\). Hence lc alone cannot ensure normality of the
central ring.
\end{example}

\begin{example}[The sharp comparison under a change of weights]\label{ex:sharp-comparison}
For \(h=xy\) at the smooth plane origin the centred normalized
lc slice has weights \((t,1-t)\), \(0<t<1\). At height \(A\) the
objective \(1/(t(1-t))\) is minimized at \(t=1/2\). Add \(\delta>0\)
times the first coordinate weight and normalize the sum back to
one. Now \(y\) has value \(1/(2+2\delta)\), whereas the lc order
\(\ord_y\) on the initial plane gives it value one, exceeding
twice the shifted value. Thus the constant \(s\) in
\eqref{loc:comparison} belongs to the exact minimizer. We include
the normalization factor after perturbation in \S\ref{loc:heights}.
\end{example}

\clearpage
\section{The projective quotient and the character lattice}\label{BG-chap-klt-lattice}\label{rev:II5}\markright{II.5\enspace The character lattice}

\subsection{Angular fields and characters of the initial cone}
\label{wild:sec-angular}

We adapt \cite[Appendix D]{UC} to the full value torus, computing
discrepancies and weight counts over the actual field.

\subsubsection{The cone and its valuations}

Let $K/k$ be finitely generated, $R$ a normal finite type $K$-domain
graded by a rank-$r$ lattice $\Lambda$, $R_0=K$. Assume occurring
degrees generate $\Lambda$ as a group, and some linear functional
is positive on the nonzero ones. Let $X=\Spec R$ be klt with
homogeneous absolute canonical generator $\Omega$. Fix integral
$n>0$, homogeneous $0\ne h\in R$ of weight
$u=n\operatorname{wt}(\Omega)$ with $(X,\frac1n\divisor h)$ lc,
and scalar grading $D_{\mathrm{sc}}:\Lambda\to\Z$ with
$D_{\mathrm{sc}}(u)=n$. On the initial cone lc and klt can be
tested at the vertex. Positivity on finite generators gives a
contracting one-parameter subgroup, so every nonempty closed
invariant set contains the vertex.

Write $C\subset\Lambda_\R$ for the occurring cone, $\sigma=C^\vee$
and $M=\ker D_{\mathrm{sc}}$. Use $M$ only for scalar-invariant
ratios and all of $\Lambda$ for Gauss extensions and section rings.
Take rational eigenfunctions $z_i$ with weights a basis of $\Lambda$,
Laurent monomials $z^\mu$ and weight-zero field $F$. Then
\[
      \operatorname{Frac}R=F(z_1,\ldots,z_r),\qquad
      h=f_h z^u,\qquad
      \Omega=z^{u/n}\theta\wedge\bigwedge_i d\log z_i
\]
for a rational absolute volume form $\theta$ on $F$. Comparing
components after clearing denominators writes weight-zero fractions
as equal-weight ratios. Splitting gives algebraic independence of
the $z_i$ over $F$. Coefficients of a finite homogeneous generating
set generate $F/K$. In a separating frame for $F/k$ with the Laurent
variables, division by the integral character $u/n$ leaves an
invariant coefficient without extracting roots of $h$. Any element
of $\operatorname{Frac}R$ algebraic over $K$ lies in $R$ by normality
and in $K$ since a monic equation excludes positive highest weight.
Thus $F=K$ if $\operatorname{trdeg}_K F=0$.

For a primitive prime order $P$ of $F$ trivial on $K$ put
\[
 a(P)=1+\ord_P\theta-\frac1n P(f_h),\quad
 \Delta_P=\{y\in\Lambda_\R^\vee:
                  P(f)+y(\mu)\ge0\text{ whenever }0\ne f z^\mu\in R\}.
\]
It suffices to test $y(m_i)\ge-P(f_i)$ for nonconstant homogeneous
generators $f_i z^{m_i}$. Positivity gives nonemptiness, with
recession cone $\sigma$. Write $(P,y)$ for Gauss extension at
rational $y\in\Delta_P$. A \emph{pure} order extends the trivial
order of $F$ by nonzero rational Gauss weights in $\sigma$.

\begin{proposition}[Angular field and polarization]\label{wild:angular}
Use the full character lattice $\Lambda$ in the following assertions.
\begin{enumerate}
\item $u$ is interior to $C$ and $a(P)\in\frac1n\Z_{\ge0}$ for
primitive $P$. Up to positive scaling the nontrivial divisorial
lc orders of $\frac1n\divisor h$ are precisely the pure orders and
$(P,y)$ with $a(P)=0$. Their centre closures contain the vertex.
\item For rational $\mu$ interior to $C$ and sufficiently divisible
$d_0$ put
\[
 V_\mu=\Proj\bigoplus_{j\ge0} R_{jd_0\mu},\qquad
 L(\mu)(P)=\min_{y\in\Delta_P}y(\mu),\qquad
 D(P)=P(f_h)+L(u)(P).
\]
Then $F/K$ is regular and $V_\mu$ a normal projective Fano type
model of $F$ over $K$. Here $L(\mu)$ is the b-pullback of an ample
rational divisor on $V_\mu$, and $D$ is effective, ample on $V_u$
and b-semiample. Each $V_\mu$ admits an ordinary effective lc
marking of discrepancy $a$ with $n$-principal adjoint and effective
generalized klt data with the same adjoint, discrepancy $a+D/n$
and b-part $D/n$. On $V_u$, $a,D/n$ satisfy \eqref{main:two-gaps}
with $\gamma=1/n^2$.
\item For a rational eigenfunction $\xi=f z^k$, $k\in M$, and
integer $m$ with $k+mu$ interior, put
\[
 J_m(P)=\min_{y\in\Delta_P}(P,y)(\xi h^m)
             =P(f)+mP(f_h)+L(k+mu)(P).
\]
This b-divisor descends to an ample rational divisor on $V_{k+mu}$
of denominator at most $n$ at each prime there with $a>0$.
For a determined rational b-divisor $G$ put
$S(G)=\{0\}\cup\{g\in F^*:\divisor g+G\ge0\}$. For $g\in F$,
\begin{equation}\label{wild:eq-sections}
 \begin{aligned}
 g\in S(qJ_m)&\ \Longleftrightarrow\ g\,\xi^q h^{qm}\in R
                                    &&(q\in\Z_{>0}),\\
 g\in S(bD)&\ \Longleftrightarrow\ g\, h^b\in R
                                    &&(b\in\Z_{\ge0}).
 \end{aligned}
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{loc:gaussian}, normalizing to restriction $P$ gives
\begin{equation}\label{wild:eq-angles}
        A_{X,\frac1n\divisor h}(P,y)=a(P),\qquad
        A_X(P,y)=a(P)+\frac{P(f_h)+y(u)}{n}.
\end{equation}
For the least integer $e>0$ with $ey$ integral, the primitive row in a
base uniformizer and the $z_i$ is $(e,ey)$. A unimodular change
on the full lattice gives a value-one parameter and residue
monomials, with unit determinant even for $p\mid e$. Pure orders
have discrepancies $0,y(u)/n$. Klt on rational generators of
$\sigma$ gives interiority of $u$, and lc gives $a\ge0$ by
\eqref{wild:eq-angles}. Conversely a divisorial lc order restricts
trivially or to a multiple of a prime order. Equality in the
logarithmic inequality of Lemma~\ref{loc:gaussian} forces Gauss
evaluation. The homogeneous centre ideals vanish at the vertex.

Ray monomials have exponents and ray degrees given by lattice
points of a rational polyhedral cone, proving finite generation.
An integral fraction of the ray algebra lies in $R$ by normality.
Clearing its ray denominator and splitting by cosets of $\Z d_0\mu$
forces degrees in this subgroup, nonnegative by positivity. Thus
the ray algebra is normal. Move equal-weight elements onto the ray
by a common monomial. Write $\mu$ as a positive rational combination
of all $m_i$ and clear denominators in a multiple large enough to
subtract a monomial of the common weight. This gives degree-zero
fraction field $F$, as claimed.

Linear programming duality gives
\begin{equation}\label{wild:eq-linear-ray}
 L(\mu)(P)=
 \max\left\{-\sum_i c_i P(f_i): c_i\ge0,\quad\sum_i c_i m_i=\mu\right\}.
\end{equation}
Positivity bounds the polytope. Clear its rational vertex
denominators independently of $P$ and take a further Veronese
generated in degree one. Monomials there attain maximal coefficient
pole order by the sum inequality. Freeness on $\Proj$ makes the
tautological pullback order in frame $z^{d_0\mu}$ minus the least
coefficient order on every model above. Divide by $d_0$ for $L(\mu)$
and adjust by $f_h$ at $u$ for $D$, effective by regularity of $h$.

\proofstep{wild:angular}{a}
\begin{sublemma}[A minimizing Gauss lift of a prime on a ray model]\label{res:s5-prime-lift}
In the setting of Proposition~\ref{wild:angular}, let \(P\) be a prime on \(V_\mu\). There is a Gauss lift \((P,y)\) with \(y(\mu)=L(\mu)(P)\) whose primitive multiple \(e(P,y)\) is a prime order on \(X\). It satisfies \eqref{wild:eq-actual} with \(ey\) integral. If \(a(P)>0\), then \(e\le n\).
\end{sublemma}
\begin{proof}
At a prime $P$ on $V_\mu$ invert a ray section $s$ nonvanishing
at $\eta_P$. Its chart ring is $(R_s)_0$ for the full grading.
Localize over the DVR of $P$. Degree-zero projection keeps the
uniformizer a nonunit upstairs. A minimal prime over it has height
one and dominates $P$. It is invariant since the split torus
preserves the fibre and has irreducible product with each component.
The invariant filtration splits by weights, giving Gauss evaluation
by clearing homogeneous denominators in Laurent polynomials over
$F$ and subtracting for fractions. The primitive order is $e(P,y)$,
$ey$ integral. Since $s$ is invertible the formula for $L(\mu)$
forces $y$ to minimize $y(\mu)$. Bare discrepancy one on $X$ gives
\begin{equation}\label{wild:eq-actual}
                         a(P)+\frac1n(P,y)(h)=1/e
\end{equation}
for this lift. Thus $a(P)+D(P)/n\le1$ at actual primes of every
$V_\mu$. For $a(P)>0$ we have $e\le n$ and
$(P,y)(h)\in\frac1e\Z_{\ge0}$. On $V_u$ the lift in
\eqref{wild:eq-actual} minimizes the height, so $D(P)=(P,y)(h)$
and positive $D(P)/n$ at a nonfloor prime is at least $1/n^2$.
At all prime orders over $V_\mu$, \eqref{wild:eq-angles} at a
minimizer for $u$ gives $a(P)+D(P)/n>0$.
\end{proof}

Hence $\Xi=\frac1n\divisor_{V_\mu}(f_h)-\divisor_{V_\mu}\theta$
is effective and $(V_\mu,\Xi)$ has discrepancy $a$. Call orders
with $a=0$ floor orders. The generalized marking with trace
$\Xi-D_{V_\mu}/n$ and b-part $D/n$ is effective klt of discrepancy
$a+D/n$. Replace $D/n$ on a determination by a divided member
of a high free multiple by Lemma~\ref{main:dilution} on a marked
resolution. Its fixed positive discrepancy margin preserves klt.
The principal identity gives an ordinary effective klt Calabi--Yau
on pushforward, containing the big pushforward of that member.
Indeed subtract a small pullback of an ample class of $V_\mu$
on the common determination before pushing down. Mix the big
contribution with a small fraction of a rationally equivalent
effective divisor containing an ample summand, preserving klt by
resolution. Removing that summand gives a log Fano witness. Work
on spreads near the actual generic point throughout. The constants
are $K$, so \hyperref[BG-chap-vanishing-a-splitting-on-the-actual-generic-fibre]{§I.3.7} on this Fano type spread gives
regularity of $F/K$, taking $p$ above its total dimension plus one.

Finally $J_m$ differs from $L(k+mu)$ by a principal divisor. Its
denominator bound follows from \eqref{wild:eq-actual} by $e\le n$
and integral $ey$ at the nonfloor prime. Regularity gives the
inequalities in \eqref{wild:eq-sections} by Gauss tests. Conversely
each possible prime pole of an eigenfunction is invariant, hence
Gauss by filtration splitting. For nontrivial restriction use the
divisorial inequalities for $J_m$ or $D$. For trivial restriction
the weight lies in $C$, giving nonnegative pure order.
Normality gives regularity, also when $F=K$ and the models are
points with only pure tests.
\end{proof}

\subsubsection{Tests and scales}

A scalar-invariant homogeneous fraction $Y$, of weight in $M$,
has cost at most $m\in\Z_{\ge0}$ if $h^mY\in R$. Call fractions of
full weight zero neutral. For nonzero neutral tests $\varphi_j$
of costs $m_j$ put
\[
 J_{\rm test}(P)=\max\{0,\max_j(-P(\varphi_j))\}
                        \le(\max_j m_j)D(P),\qquad
 \mathcal L=\{P:a(P)=0,\ J_{\rm test}(P)=0\}.
\]
For an empty list take $J_{\rm test}=0$. By
Proposition~\ref{wild:angular}, up to scaling the lc orders
nonnegative on the list are precisely pure orders and Gauss lifts
above $\mathcal L$. Inequalities at rational prime orders extend to
monomial subcones by subdivision for the list and rational density
for each further function separately.

Work now with sequences in bounded total dimension. For varying
$L\ge1$ assertions at
\begin{equation}\label{wild:eq-small-angular}
                        a(P)=0,\qquad LD(P)\longrightarrow0
\end{equation}
apply along every subsequence of primitive orders satisfying these
conditions. For test costs $O(L)$ integrality of function orders
gives eventual membership in $\mathcal L$. Our order hypothesis is
\begin{equation}\label{wild:eq-approx}
        P(G)\le(1+\eta_i)D(P)\quad
        \text{for every }G\ge0,\ G\sim_{\Q}D,\qquad\eta_i\to0 .
\end{equation}
Use $D$ on $V_u$ and $\eta_i$ uniform in the indicated orders.
Equivalently by clearing denominators $P(g)\le\eta_i bD(P)$ for
all $0\ne g\in S(bD)$ and integers $b>0$.

For cutoff, counts and phases on $V_u$ use $D/n$ and scale $nL$,
preserving $LD$ and the small-order hypothesis. The bounds
\eqref{main:two-gaps} suffice even for $p\mid n$.

\subsubsection{A section from an interval of orders}

The two-ray comparison in \cite[Proposition D.4]{UC} needs a phase
estimate only at \eqref{wild:eq-small-angular}.

\begin{proposition}[A nonzero section from an interval of weights]\label{wild:interval}
Let $\xi$ have weight $k\in M$ and $m>m_0$ be integers with
$m-m_0\ge cL$ for fixed $c>0$ and $k+m_0u,k+mu$ interior to $C$.
Assume at \eqref{wild:eq-small-angular} there are integers $j_P$
with
\[
                 j_P\le J_{m_0}(P)\le J_m(P)\le j_P+O(LD(P)).
\]
Then $S(qJ_m)$ contains a nonzero $g$ for some bounded integer $q>0$.
\end{proposition}

\begin{proof}
For $F=K$ take $q=1$. Assume $F\ne K$ for the rest of the proof.
\proofstep{wild:interval}{a}
\begin{sublemma}[A semiample degree between two character divisors]\label{res:s5-interval-comparison}
Under the hypotheses of Proposition~\ref{wild:interval} suppose \(F\ne K\). For fixed sufficiently small rational \(c_1>0\) there are \(\Q\)-factorial Fano type models \(U\dashrightarrow U'\), an effective correction \(R_c\) on \(U\) and a big semiample degree \(P'\) on \(U'\) satisfying \eqref{wild:eq-sandwich}. The correction satisfies \eqref{wild:eq-round} at floor primes with \(\rho_Q=\min\{1,\lceil L\rceil D(Q)\}\), and has bounded denominators elsewhere.
\end{sublemma}
\begin{proof}
On $V_{k+mu}$ fix rational
$0<\delta_0<1/n$ and extract exactly the exceptional orders with
$a+D/n<\delta_0$ on a \(\Q\)-factorial Fano type model $U$.
Finiteness follows by klt of $a+D/n$. On an SNC determination,
orders of discrepancy below one are monomial since reduced SNC
excess is a nonnegative integer. Positive discrepancies bound
integral weights on this model. Integrality of $na$ makes all
selected orders zero places of $(V_{k+mu},\Xi)$. Apply
\hyperref[BG-chap-complements-marked-adjunction-and-transport]{§I.3.11} after mixing in a small fraction of a log
Fano witness to put selected discrepancies in $(0,1)$. The crepant
mixed pullback has nef big negative adjoint, giving Fano type.
The cutoff and Proposition~\ref{wild:angular} give $a+D_U/n\le1$
at primes of $U$, hence $0<D(Q)\le n$ at floor primes.

Replace $L$ by its ceiling, decreasing $c$ by at most a factor two.
Fix rational $c_1>0$ with $2c_1\le c$. At floor primes $Q$ of $U$
put $\rho_Q=\min\{1,LD(Q)\}$ and choose a rational effective $R_c$
with
\begin{equation}\label{wild:eq-round}
 \begin{aligned}
      c_1\rho_Q&\le R_c(Q)\le 2c_1\rho_Q,\\
       \operatorname{den}(J_m(Q)-R_c(Q))&\le C_1/\rho_Q .
 \end{aligned}
\end{equation}
Here $\operatorname{den}$ is the reduced positive denominator.
Use a grid of denominator $\lceil1/(c_1\rho_Q)\rceil$ for the
difference. Each nonfloor prime $Q$ is on $V_{k+mu}$. Take the
lift $(Q,y)$ of \hyperref[res:s5-prime-lift]{Lemma~\ref*{res:s5-prime-lift}} minimizing $y(k+mu)$ as in \eqref{wild:eq-actual} and set
\[
       R_c(Q)=\frac{c_1}{n}(Q,y)(h)=c_1(1/e-a(Q)).
\]
Its denominator divides $n!\operatorname{den}(c_1)$ by $e\le n$
and integrality of $na(Q)$. Support is finite since positivity
requires $a(Q)<1$. Without assuming minimality of $y(u)$ we have
\[
 \begin{split}
       J_m-J_{m_0}&\ge(m-m_0)D \quad\text{at all orders},\\
       J_m(Q)-J_{m_0}(Q)&\ge(m-m_0)(Q,y)(h)
                                \quad\text{at those nonfloor primes}.
 \end{split}
\]
Take minima of sums for the first and evaluate the earlier character
at this lift for the second. Thus $P_U=(J_m)_U-R_c$ dominates
$(J_{m_0})_U$ and is big. Run its program to a big semiample trace
$P'$ on a \(\Q\)-factorial Fano type model $U'$. Write $R_c'$ for
the transform of $R_c$ and stars for common pullback. Then
\begin{equation}\label{wild:eq-sandwich}
 \begin{aligned}
           J_m&\ge(P')^*\ge J_{m_0},\\
           R_c^*&\le E:=J_m-(P')^*\le(R_c')^*,&
           E&\ge (c_1/n)D .
 \end{aligned}
\end{equation}
Indeed $J_m$ descends to $U$, so the effective graph difference
gives $E\ge R_c^*$. Divisible sections of $J_{m_0}$ are sections
of $P_U$, hence of $P'$. Negative minima of orders in generated
multiples give $(P')^*\ge J_{m_0}$ even on different models.
Nef negativity bounds $J_m$ above by the pullback of its trace
on $U'$, giving the upper bound on $E$. Finally $\rho_Q\ge D(Q)/n$
at floor primes and $(Q,y)(h)\ge D(Q)$ elsewhere. Thus
$R_c^*\ge(c_1/n)(D_U)^*\ge(c_1/n)D$.
\end{proof}

Apply Theorem~\ref{ca:nonvanishing} after fixed multiplication.
Choose rational $\delta_2>0$ with $\delta_2c_1\le1$ and
$2\delta_2 c_1 C_1\le1$, and rational $0<\delta_1\le\delta_2c_1/n$.
For rational $0\le t\le\delta_2$ take
\[
 \begin{aligned}
           a_t&=a+(1-t/\delta_2)\delta_1 D+tE,\\
           \mathbf M_t&=(1-t/\delta_2)\delta_1D+tJ_m .
 \end{aligned}
\]
On $U'$ boundary coefficients $1-a_t(Q)$ give total adjoint
$tP'+\frac1n\divisor(f_h)$ in the frame $\theta$, computing these
discrepancies on higher models by \eqref{wild:eq-sandwich} of \hyperref[res:s5-interval-comparison]{Lemma~\ref*{res:s5-interval-comparison}}.
For $t\ge\delta_2$ keep $a_t=a+\delta_2 E$ and add
$(t-\delta_2)(P')^*$ to $\mathbf M_{\delta_2}$. All b-parts are
semiample on a common determination. Discrepancies are positive
and nondecreasing throughout by $E\ge(c_1/n)D$.

At surviving nonfloor primes $Q$,
\[
 a_t(Q)\le a(Q)+\delta_2 R_c(Q)
          = a(Q)+\delta_2 c_1(1/e-a(Q))\le1 .
\]
The bounded denominators of $J_m,R_c$ there make $lP'$ integral
at all such primes for a fixed integer $l>0$. At surviving floor
primes,
\[
         0<a_t(Q)\le\delta_2 E(Q)=\delta_2 R_c(Q)
               \le 2\delta_2 c_1\rho_Q
               \le 1/\operatorname{den}(P'(Q)).
\]
As multiplication divides denominators, we get effective trace and
the denominator inequality for $lP'$ at parameter $t/l$. At any
growing parameters, $a_t(P)\to0$ forces $a(P)=0$ eventually and
$E(P)\to0$. By $E\ge(c_1/n)D$ the extraction displays these orders
on $U$ eventually, giving $E(P)\ge c_1\min(1,LD(P))$. Thus
$LD(P)\to0$ and $LD(P)=O(E(P))$. The hypothesis and
\eqref{wild:eq-sandwich} yield
\[
                  0\le (P')^*(P)-j_P\le O(E(P))=O(a_t(P)).
\]
Multiply by $l$ to obtain the signed phase condition for $lP'$
with nonnegative lift and multiplier one. Nonvanishing gives
$S(qP')\ne0$ for bounded positive $q$, hence $S(qJ_m)\ne0$ by
\eqref{wild:eq-sandwich}.
\end{proof}

\subsubsection{Characters of bounded width}

Since $u$ is interior to $C$ and $\sigma$ full-dimensional,
\[
                   \|k\|=\max_{y\in\sigma,\ y(u)=1}|y(k)|
\]
is a norm on $M_\R$. Use the full cocharacter cone, restricting
only the characters by scalar grading to keep ratios scalar-invariant.

\begin{corollary}[Regularizing both signs of a character]\label{wild:regularization}
Assume \eqref{wild:eq-approx} along \eqref{wild:eq-small-angular}.
For $k\in M$ with $\|k\|\le C_0L$ there are nonzero rational
homogeneous fractions $Y^\pm$ of weights $\pm qk$ and costs at
most $C'L$ for a bounded integer $q>0$. The constants remain
uniform on replacing $L$ in the conclusion by any $L'\ge L$
with the original hypothesis. In particular \eqref{wild:eq-approx}
on $\mathcal L$ for test costs $O(L)$ suffices.
\end{corollary}

\begin{proof}
Follow \cite[Corollary D.5]{UC} using Proposition~\ref{ca:phase}
over the actual field. Choose integral $m_1>C_0L$ of size $O(L)$.
On each interior ray $\pm k+m_1u$ take a nonzero section in a
divisible degree. By \eqref{wild:eq-sections} this gives rational
principal orders $\divisor g_\pm$ satisfying
\begin{equation}\label{wild:eq-two-rays}
           (P,y)(z^{\pm k}h^{m_1})+P(g_\pm)\ge0
                              \qquad (y\in\Delta_P).
\end{equation}
Use rational powers $g_\pm$ only to evaluate orders. Put
\[
            \ell=-\divisor g_+,\qquad
            G=2m_1D+\divisor(g_+g_-).
\]
Adding \eqref{wild:eq-two-rays} at a minimizer of $y(u)$ gives
$G\ge0$. At a nonfloor prime of $V_u$ the lift in
\eqref{wild:eq-actual} has $(P,y)(h)=D(P)$ and $ey$ integral for
$e\le n$, giving
\[
           -m_1D(P)\le y(k)-\ell(P)\le G(P)-m_1D(P).
\]
Apply Proposition~\ref{ca:phase} to $n!\ell$, $n!(G+m_1D)$
with $p_P=n!\,y(k)$ at these primes. The effective divisor is
rationally equivalent to $3n!m_1D$ with $m_1=O(L)$. Absorb $n!$
into the multiplier to obtain a fixed integer $q_0>0$ and integers
$j_P$ with
\[
           |j_P-q_0\ell(P)|\le A LD(P)
                 \quad\text{along \eqref{wild:eq-small-angular}} .
\]
There \eqref{wild:eq-approx} eventually gives
$G(P)\le2(1+\eta_i)m_1D(P)\le4m_1D(P)$.

Set $\xi=z^{q_0k}$ and take integral $m_0=O(L)$ with
$m_0-q_0m_1\ge(A+1)L$, $m=2m_0$. Both weights are interior.
The positive sign of \eqref{wild:eq-two-rays} gives the lower
bound and the negative at a height minimizer the upper bound,
\[
 \begin{aligned}
 J_{m_0}&\ge q_0\ell+(m_0-q_0m_1)D,\\
 J_m&\le q_0\ell+(m-q_0m_1)D+q_0G .
 \end{aligned}
\]
This gives the interval of Proposition~\ref{wild:interval}. By
\eqref{wild:eq-sections}, $0\ne g\xi^{q_1}h^{q_1m}\in R$ for
bounded positive $q_1$. Divide by $h^{q_1m}$ for the positive ratio.
For $F=K$ use \eqref{wild:eq-sections} directly at an interior weight.
Repeat with opposite sign and take powers to align multipliers and
increase costs to a common bound. Regular symbols have scalar degrees
exactly $n$ times their costs since $k\in M$.

Failure of uniformity for larger scales or varying directions would
give exceptions with required multipliers or scaled costs tending
to infinity. The same argument applies to that sequence since
$L'D(P)\to0$ implies $LD(P)\to0$.
\end{proof}

\begin{corollary}[A simultaneous upper bound on weight spaces]\label{wild:character-count}
For $V_u$ in Proposition~\ref{wild:counts}, keep $v_i$ and write
$p'$ for the transcendence degree of the cutoff field.
Assume \eqref{wild:eq-approx} on $\mathcal L$ for test costs $O(L)$.
For every fixed integer $N>0$, eventually
\[
      \dim_K R_{tu+k}\le C'v_i N^{p'}
       \qquad(0\le t\le C_0NL,\quad k\in M,\quad\|k\|\le C_0NL),
\]
simultaneously for integral $t,k$, with $C'$ independent of $N$.
\end{corollary}

\begin{proof}
Corollary~\ref{wild:regularization} at scale $NL$ gives $Y\ne0$
of weight $-qk$ and cost $b=O(NL)$ with $q$ and implicit constant
independent of $N$. If $R_{tu+k}\ne0$ fix $0\ne w_0$ in it.
The $K$-linear injection
\[
                 w\ \longmapsto\ w w_0^{q-1}Y/h^{qt}
\]
lands in $S((qt+b)D)$ by \eqref{wild:eq-sections}, since the
ratio is neutral and becomes regular after multiplying by $h^{qt+b}$.
Apply Proposition~\ref{wild:counts} with a fixed integer enlargement
of $N$. This works over arbitrary $K$ without separability of the
power map.
\end{proof}

\subsubsection{Characters for a tilted height}

Here Proposition~\ref{wild:interval} suffices without
\eqref{wild:eq-approx} on the tilted cone.

\begin{corollary}[A character of controlled cost after tilting]\label{wild:tilt}
Take boundedly many pairs of homogeneous ratios $Y_j^\pm$ of weights
$\pm k_j\in M$ and costs $m_j\le A L_j$, $1\le L_j\le L$.
Fix $\delta>0$ and bounded real $u_j$. At every pure test and
all Gauss lifts along \eqref{wild:eq-small-angular} suppose
\[
        y_j=w(Y_j^+)=-w(Y_j^-),\qquad
        \sum_j u_j y_j/L_j\le\delta w(h).
\]
For sufficiently large fixed $M_0$ with $M_0\delta$ above a fixed
constant, take integers $r_j=M_0u_jL/L_j+O(1)$ with fixed rounding
error bound. There is a nonzero homogeneous ratio of weight
$-q\sum_j r_j k_j$ and cost at most $Cq M_0\delta L$ for a bounded
integer $q>0$. Its bound may depend on $\delta,M_0$, whereas $C$
is independent of both.
\end{corollary}

\begin{proof}
Opposite evaluations and regularity give $|y_j|\le m_jw(h)$.
Thus for $C_1$ fixed by the costs and rounding errors,
\[
             \sum_j r_j y_j\le (M_0\delta+C_1)Lw(h).
\]
Take $M_0\delta\ge2C_1+2$, $m_0=\lceil2M_0\delta L\rceil$,
$m=2m_0$ and $\xi=\prod_j(Y_j^+)^{-r_j}$. Pure tests give strict
positivity on $\sigma\setminus\{0\}$ for both corrected weights,
hence interiority. The other tests give $J_{m_0}(P)\ge0$ at
\eqref{wild:eq-small-angular}. At a Gauss lift minimizing $w(h)$
we have $|\sum_j r_jy_j|\le\sum_j|r_j|m_j D(P)=O((M_0+1)LD(P))$.
Therefore at those orders
\[
          0\le J_{m_0}(P)\le J_m(P)\le O_{\delta,M_0}(LD(P)).
\]
Proposition~\ref{wild:interval} with $j_P=0$ and
\eqref{wild:eq-sections} give $0\ne g\xi^qh^{qm}\in R$. Divide by
$h^{qm}$ and use $m\le6M_0\delta L$. This gives the tilted-height
construction of \cite[Corollary D.7]{UC} on the actual scalar kernel.
\end{proof}

\subsection{Pinning the scalar-invariant values}\label{loc:pin-sec}

\begin{theorem}[Bare birational threshold]\label{loc:bare-threshold}
Fix \(d\) and \(\epsilon>0\). Let \(X\to Z\) be a birational Fano
type contraction of dimension at most \(d\) with \(K_X\)
\(\Q\)-Cartier, \(A_X\ge\epsilon\) and \(-K_X\) nef over \(Z\).
In characteristic above a bound depending only on \(d\), some
\(c(d,\epsilon)>0\) satisfies
\[
                  A_X(P)\ge c(d,\epsilon)P(\mathcal I_D)
\]
for every proper integral closed \(D\subset Z\) and every divisorial
order \(P\) with centre mapping onto \(D\).\prooflater[conclusion]{loc:bare-threshold}
\end{theorem}

\noindent\emph{Proof of Theorem~\ref{loc:bare-threshold}.} Suppose otherwise and take the divergent sequence of
Proposition~\ref{loc:cone}. Fix dimensions on a subsequence, with
local dimension \(s\) and total dimension at most \(d+1\) before
auxiliary constructions. The prime cutoffs of \S\ref{main:conclusion}
are independent of \(\epsilon\). We adapt \cite[Appendix G]{UC}
using the lattice of the scalar action and the asymptotic inequality
\eqref{loc:approx} for angular sections.

\subsubsection{The scalar grading and the two terminal cases}\label{loc:scaling}

Minimize on an exact common slice containing a centred point, with
heights as in Theorem~\ref{loc:minimum} given by scalar-homogeneous
principal equations. The marking is \(\tfrac1n\divisor h\),
with \(q(h)=n A_S(q)=1\), and likewise on each initial algebra.
At the exact minimizer \(v\) put \(R=\operatorname{gr}_v\cO_{S,x}\).
Write \(v_R\) for its grading, \(v(k)\) for evaluation of a character
and bars for initials.

By \S\ref{loc:torus-sec} the original scalar action preserves \(v\),
induces a nonnegative grading \(D_{\rm sc}\) on \(R\) and gives
\(\Omega_v\) degree one. Indeed a unit denominator contributes only a
nonzero residue scalar. We make the scalar action factor through the
value torus at arbitrarily small multiplicative error.

\proofstep{loc:bare-threshold}{a}
\begin{sublemma}[The scalar kernel and the two terminal cases]\label{res:s5-scalar}
At the exact minimum above, an arbitrarily small multiplicative perturbation on regular nonunits preserves the test equalities and makes the scalar action factor through the value torus. For the resulting order \(v\) and its later compressions the scalar kernel \(M\) satisfies \(M_{\rm all}=M\oplus\Z\chi\) for the canonical weight \(\chi\), and \(v(k(X)^\times)=v(M)\). In the divergent sequence \(M=0\) is impossible, as is rank one with \(|v(\kappa_0)|\to\infty\) for characters \(\kappa_0\) of bounded index in \(M\).
\end{sublemma}
\begin{proof}
Write \(\operatorname{Frac}R=F_D(z)\), where \(F_D\) is the scalar-invariant
field and \(\deg z\) generates the degree group positively. For an
absolute top form \(\theta\) on \(F_D\), the frame
\(\theta\wedge d\log z\) is invariant, so the coefficient of \(\Omega_v\)
has degree one. Thus \(\deg z=1\), and absorbing an invariant factor
gives \(\Omega_v=z\theta\wedge d\log z\).
The pure scalar order \(w=D_{\rm sc}/n\) is Gaussian, nonnegative
on \(R\) and invariant under the old value torus. Its graded algebra
is \(R\) by scalar decomposition with leading form \(\Omega_v\).
Thus \(A_R(w)=1/n,\ w(\bar h)=1\), and all prescribed ratios have
scalar degree zero.

Apply Proposition~\ref{loc:compression} with \(w\) and parameter
\(n\delta\). Before normalization the result on scalar-homogeneous
terms is \(v_\delta=v+\delta D_{\rm sc}\), with the minimum rule on
sums by splitting. To check local coefficients, include presentation
variables lifting positive-degree generators of the unlocalized
\(A\) over \(\cO\). A scalar-homogeneous \(g\) of degree \(j\)
regular at the vertex lies in \(A_j\) by Proposition~\ref{loc:cone}.
In any polynomial representative \(\sum b_eX^e\) clear the local
coefficients by \(b\in A\), \(b_0\in\cO^\times\).
Take degree \(j\) in \(bg\) and divide by \(b_0\). Expand surviving
homogeneous coefficients in the added variables over \(\cO\).
Neither weight minimum decreases since the added variables have
positive weights. The two maxima may thus be taken over the same
homogeneous representatives, whose minima differ by exactly \(\delta j\).

The initial algebra is \(R\) with the joint grading and the same
leading generator. For small \(\delta>0\) outside countably many
ties the new real evaluation is injective on the joint lattice.
As \(A_S(v_\delta)=1/n+\delta\), \(v_\delta(h)=1+n\delta\), divide
by \(1+n\delta\). The result approaches \(v\) in ratio uniformly
on regular nonunits, multiplying all scalar-invariant ratio values by
\(1/(1+n\delta)\). Thus the tests remain exact at the order with
unchanged initial ideal. In later compressions the scalar action
factors through the previous and hence the new value torus.

Let \(M_{\rm all}\) be the full effective character lattice,
\(\chi\) the weight of the leading canonical generator and \(\sigma\)
the dual of the cone of occurring weights. At every stage
\[
 u=\operatorname{wt}(\bar h)=n\chi,\qquad D_{\rm sc}(\chi)=1,\qquad
 M_{\rm all}=M\oplus\Z\chi,\qquad M=\ker D_{\rm sc}.
\]
Indeed the real evaluations of \(u,\chi\) are \(1,1/n\), and evaluation
is injective. Use the full torus ring \(R\) with weight-zero field
\(F\) in the projective arguments. Perform the lattice counts of
\cite[Appendix~G]{UC} on \(M\) with
\[
               \|k\|=\max_{y\in\sigma,\ y(u)=1}|y(k)|.
\]
This is a norm on \(M_{\R}\) since \(u\) is interior. Scalar degree
\(mn\) lies in \(mu+M\). A regularized character of weight \(q(k+mu)\)
for \(k\in M\) has degree \(qmn\), giving an invariant ratio upon
division by \(\bar h^{qm}\). Conversely divide a regular symbol of
degree \(mn\) by \(\bar h^m\) to obtain weight in \(M\).
The lifts use the original scalar-homogeneous component as above.
The value group on \(k(X)\) equals the evaluation of \(M\).
Indeed a homogeneous fraction of scalar degree zero lifts to an
invariant ratio, and any invariant fraction is a ratio of homogeneous
terms of equal degree by comparing matching components.

If \(M=0\), \(v\) vanishes on \(k(X)\), impossible over the proper
centre \(D\). Suppose \(\operatorname{rank}M=1\) and a character
\(\kappa_0=\ell k_0\) with \(k_0\) primitive, \(\ell>0\) bounded,
satisfies \(|v(\kappa_0)|\to\infty\). Then
\(v(k(X)^\times)=\gamma\Z\), \(\gamma=|v(\kappa_0)|/\ell\to\infty\).
The restriction \(u_X\) is Abhyankar by the relative inequality for
\(k(X)(t)/k(X)\) and Abhyankar equality upstairs. Hence \(u_X\)
is \(\gamma\) times a primitive divisorial order, contradicting
\[
                   1/n=A_S(v)\ge A_X(u_X)\ge\gamma\epsilon.
\]
For the first inequality when \(v\) has rational rank two, take a
uniformizer \(x_0\) at the primitive restriction and unit lifts
\(\mathbf y\) of a separating residue basis over \(k\). Write
\[
   \eta_X=H\,d\log x_0\wedge d\mathbf y,\qquad
   u_X(H)=A_X(u_X)+u_X(K_X).
\]
On a marked resolution make these functions and \(t\) monomial up
to units at the centre. The lc equality makes \(v\) monomial there.
In \(\Omega=tH\,d\log x_0\wedge d\mathbf y\wedge d\log t\)
the wedge has regular logarithmic coefficients at the stratum since
\(\mathbf y\) has value zero. Thus
\(A_S(v)\ge A_X(u_X)+v(t)+u_X(K_X)\ge A_X(u_X)\)
by generation of a Cartier multiple of \(-K_X\) as in
Proposition~\ref{loc:cone}. This gives the terminal contradiction
of \cite[Appendix~G.2]{UC}.
\end{proof}

\subsubsection{Products and arithmetic lengths}\label{loc:coeffs}

\proofstep{loc:bare-threshold}{b}
\begin{sublemma}[Growth of product spaces over the residue field]\label{res:s5-products}
By Proposition~\ref{wild:angular}, \(F/K\) is regular, hence so
are its Laurent extension \(\operatorname{Frac}R\) and all intermediate
fields over \(K\). In the arithmetic version of \cite[Lemma~G.3]{UC}
let \(1\in V\subset\operatorname{Frac}R\) be a finite-dimensional
\(K\)-space. In this section write \(V^{(N)}\) for the span of
\(N\)-fold products and
\(a=\operatorname{trdeg}_K K(V)\). For a constant \(c_s>0\) depending only on \(s\),
\[
        \dim_K V^{(N)}\ge c_s N^a\dim_K V\qquad(N\in\Z_{>0}).
\]
\end{sublemma}
\begin{proof}
Extend to \(\bar K\), preserving product dimensions and \(a\).
For \(a>0\) take a smooth point of the projective image where all
functions are regular and \(a\) elements minus their values give
parameters. Their differentials span generically by field generation.
A full Taylor order gives \(g=\dim V\) distinct initial exponents
including zero and all unit vectors. Triangulate the convex hull
using every point as a vertex. There are at least \(g/(a+1)\)
full simplices. Positive integral combinations of the vertices of
each simplex with coefficient sum \(N\) give distinct exponents in
the interior of its dilation, at least \(\binom{N-1}{a}\) per simplex.
For small \(N\) use \(\dim V^{(N)}\ge g\). The constant case is immediate.
\end{proof}

Lift each nonzero coefficient of a polynomial in invariant ratios
separately to a unit of \(\cO\), of scalar degree, cost and value
zero. Its residue at each centred order is the original scalar.
Thus the non-cancellation argument of \cite[Appendix~G.3]{UC} uses
these lifts at centred orders and the minimum inequality elsewhere
on the actual slice. On a graded cone all tests are trivial on \(K\).

Transfer dimensions as in \cite[(G.11)--(G.12)]{UC} one original
scalar degree at a time. The degree piece is finite over \(\cO\).
Each bounded truncation at a centred order has finite length equal
to the sum of the corresponding initial \(K\)-dimensions. Dominance
gives a surjection of truncated degree modules. Full homogeneous
initials in the local ring come from the same degree module by the
unit denominator calculation and Gaussian splitting by original
degree. This needs no exactness for a wild finite quotient.

\subsubsection{Heights, interpolation and balance}\label{loc:heights}

Reserve \(D\) for the angular divisor. Use \(q\) on the actual
common slice \(q(h)=nA_S(q)=1\) and \(q'\) on the corresponding cone
slice \(Q'\), \(q'(\bar h)=nA_R(q')=1\). For ratios use subtraction.
Proposition~\ref{main:convex} at discrepancy \(1/n\) gives a single
actual order dominating a convex average on all regular elements.
Include \(h\) and the test numerators to force the common conditions.
The result is centred if a centred input has positive weight.
For pairs \(Y^\pm\) of opposite values throughout the slice, domination
of both values forces exact interpolation.

\proofstep{loc:bare-threshold}{c}
\begin{sublemma}[Volume comparison at a common equation value]\label{res:s5-volume}
For centred orders \(u,v\) on the same germ of local dimension \(s\) admitting the volume limits above, with \(u(h)=v(h)=1\) and \(u\ge tv\) on regular
elements, \(0<t\le1\), we have the improved estimate
\begin{equation}\label{loc:improved}
                       V(u)\le t^{1-s}V(v).
\end{equation}
\end{sublemma}
\begin{proof}
Indeed let \(H_u(a)=\ell(\cO_{S,x}/\{u>a\})\), zero for negative \(a\).
By multiplication by \(h\),
\[
 H_u(a)-H_u(a-1)=\ell(\cO_{S,x}/(h,\{u>a\}))
                       \le H_v(a/t)-H_v(a/t-1).
\]
Integrate from zero to \(T\) and use the length asymptotics on
\([T-1,T]\) and \([T/t-1,T/t]\). Without the \(h\)-condition ordinary
length comparison gives \(V(u)\le t^{-s}V(v)\).
\end{proof}

\proofstep{loc:bare-threshold}{d}
\begin{sublemma}[Balance on the cone of an exact minimizer]\label{res:s5-balance}
Let \(B(q)=b_0q(h)-\sum c_jq(F_j)\), \(c_j\ge0\), be strictly positive
on the normalized actual slice, with \(F_j\) regular. Let \(v\)
be the exact centred minimizer of \(B^sV\), with exact common tests.
For each nonzero common cone order \(q'\), even one centred along
a subvariety through the vertex, we have
\begin{equation}\label{loc:balance-formula}
 B'(q')=b_0q'(\bar h)-\sum c_jq'(\bar F_j)>0,\qquad
 q'(G)\le s\,\frac{B'(q')}{B(v)}v_R(G)\quad(0\ne G\in R).
\end{equation} If \(B(v)\) is bounded away from zero and \(B'\) is bounded above on the normalized common cone tests, the uniform estimate \eqref{loc:balance} holds for homogeneous elements.
\end{sublemma}
\begin{proof}
Indeed apply \eqref{loc:comparison} to \(J^{1/(bn)}\) of
\S\ref{loc:cone-sec} and \(a(q)=nb_0 A_S(q)-\sum c_jq(F_j)\).
On the lc cone \(a=B\), bounded below by a positive multiple of
\(A_S\) by compactness. All listed generators of \(J\) have value \(b\)
at \(v\), so their initials generate \(J'\), including \(\bar h^b\).
To see separately that \(\bar h^{1/n}\) is lc, for rational \(0<t<1\)
apply Theorem~\ref{wild:exposed} to \(J^{t/(bn)}(h)^{(1-t)/n}\).
Since \(q(J)/b\le q(h)\le nA_S(q)\), the normalized zero skeleton
is unchanged. The same supporting condition at \(v\) therefore gives
lc of \((J')^{t/(bn)}(\bar h)^{(1-t)/n}\) on the same ring.
Letting \(t\) decrease to zero at each prime order gives
\(q'(J')\le bq'(\bar h)\le bnA_R(q')\).
Thus on the lc cone of the initial ideal \(q'(\bar h)=nA_R(q')\)
and the specialized height is \(B'\). Rescale as in
Theorem~\ref{loc:minimum}. The calculation is at the exact minimizer
even if its value torus does not yet contain the scalar action.
The small scalar perturbation preserves the initial elements of the
specified homogeneous equations and denominators, hence sign transfer
and positivity on that ring.

When \(B(v)\ge\rho>0\) and \(B'(q')\le C\) on normalized common
cone tests, we obtain uniform balance for homogeneous \(G\),
\begin{equation}\label{loc:balance}
                          q'(G)\le C_0 v_R(G).
\end{equation}
For \(B=q(h)\) take \(C_0=s\) before perturbation. Nonnegative scalar
degrees give shifted values at least the old ones divided by \(1+n\delta\).
Thus \(C_0=s(1+n\delta)\le2s\) suffices for \(0<\delta\le1/n\),
and the loss tends to one in general. A bounded coefficient times a
paired invariant ratio divided by its cost scale gives a bounded
contribution to the cone height by the two costs and \eqref{loc:sign}.
For the intermediate tilt below only positivity in
\eqref{loc:balance-formula} is used, with a margin allowed to vary.
\end{proof}

\subsubsection{Orders and sections on the angular field}\label{loc:ang}

Work over \(K=\kappa(\eta)\) or the analogous residue field on a new
cone. In Proposition~\ref{wild:angular} use the full connected torus
of the klt cone \(R\), lattice \(\Lambda=M_{\rm all}\), section \(\bar h\)
and no finite group. Evaluation is injective. A homogeneous ratio
has cost at most \(m\) if multiplication by \(\bar h^m\) makes it regular.
Costs may be increased to common positive integers. Use the norm of
\S\ref{loc:scaling} on \(M=\ker D_{\rm sc}\). Common-test ratios of
value zero have weight zero, hence belong to \(F\).

All nonzero rational pure cocharacters in \(\sigma\) are lc orders
of \(\tfrac1n\divisor\bar h\), common for tests of weight zero.
Other prime lc orders are Gaussian lifts over multiples of primitive
angular orders \(P\) with \(a(P)=0\). Conversely all such lifts
nonnegative on the cone are lc. Above \(P\) the minimum \(\bar h\)-height
is \(D(P)>0\). Neutral functions of cost at most \(m\), together with
zero, form \(S(mD)\) over \(K\). For such \(f\ne0\),
\(P(f)\ge-mD(P)\) at every prime order by a minimizing lift.

For exact test ratios \(f_j\) put
\(\mathcal L=\{P:a(P)=0,\ P(\bar f_j)\ge0\ \forall j\}\).
In \S\ref{loc:refine} we enforce the following for every primitive
\(P\in\mathcal L\) and every effective \(H\sim_{\Q}D\),
\begin{equation}\label{loc:approx}
             P(H)\le(1+\eta_i)D(P),\qquad \eta_i\to0.
\end{equation}

\smallskip\noindent\emph{Saturation and counting.}
Assume \eqref{loc:approx}, with arbitrarily many tests of cost \(O(L)\),
\(L\ge1\). By Propositions~\ref{main:saturation} and~\ref{wild:counts},
after a subsequence there are fields \(F_*\subset F\) of fixed
transcendence degree \(p'\) over \(K\), a fixed \(B_*\) and numbers
\(v_i>0\) such that for each fixed \(C\), eventually
\(S(CLD)\subset F_*\). Also \(S(B_*LD)\) generates \(F_*\),
and each \(P\in\mathcal L\) nonnegative on this space is trivial on
\(F_*^\times\). For each fixed integer \(N>0\), eventually
\begin{equation}\label{loc:counts}
  \dim_K S(NLD)\le C'v_iN^{p'},\qquad
  \dim_K S(B_*LD)^{(N)}\ge v_iN^{p'},
\end{equation}
with \(C'\) independent of \(N\). For \(F=K\) use \(p'=0,v_i=1\).

\smallskip\noindent\emph{Regularization.}
If \eqref{loc:approx} holds on every sequence with
\(a(P)=0,\ LD(P)\to0\), Corollary~\ref{wild:regularization} gives,
for all \(L'\ge L\) and \(k\in M\) with \(\|k\|\le CL'\),
homogeneous ratios of weights \(\pm qk\), cost \(O(L')\), with a
bounded integer \(q>0\), uniformly for that \(C\).

For boundedly many pairs of weights \(\pm k_j\in M\) and costs
\(O(L_j)\), \(1\le L_j\le L\), suppose at every pure test and all
Gaussian lifts along \(a(P)=0,\ LD(P)\to0\) their values are
\(\pm y_j\) and \(\sum u_jy_j/L_j\le\tau q'(\bar h)\), with
bounded real \(u_j\) and fixed \(\tau>0\).
For sufficiently large fixed \(M_0\gg1/\tau\), round
\(r_j=M_0u_jL/L_j+O(1)\) to integers. Corollary~\ref{wild:tilt}
gives a ratio of weight \(-q\sum r_jk_j\) and cost
\(\le CqM_0\tau L\). The bound on \(q\in\Z_{>0}\) may depend on
\(\tau,M_0\), but \(C\) is independent of both. This tilted
version does not require \eqref{loc:approx}.

Along \(a(P)=0,\ LD(P)\to0\), test ratios of weight zero and costs
\(O(L)\) have integral orders at least \(-O(LD(P))\), hence eventually
nonnegative simultaneously. Thus \eqref{loc:approx} suffices for
regularization, and \eqref{loc:sign} gives exactness at all these tests.

\subsubsection{Rank refinement and application of heights}\label{loc:refine}

\proofstep{loc:bare-threshold}{e}
\begin{sublemma}[Rank refinement for the angular order estimate]\label{res:s5-refinement}
Let a centred \(v\) on an exact slice have finitely generated normal
klt initial algebra with leading canonical generator, scalar grading
through its torus and \eqref{loc:balance}. We can enforce
\eqref{loc:approx} after subsequences, keeping all exact tests and
changing values on regular elements by simultaneous factors \(1+o(1)\),
at a fixed cost in the balance constant. At most \(s\) increases of rational rank suffice.
\end{sublemma}
\begin{proof}

Otherwise take a fixed rational \(c>0\), \(P\in\mathcal L\) and
\(H=D+\divisor\phi/m\ge0\) with \(P(H)\ge(1+2c)D(P)\).
Then \(G=\bar h^m\phi\in R\). A minimizing Gaussian lift normalized
by \(\bar h\)-height one is common, and
\(g(q)=q(G)/m-q(\bar h)\) is at least \(2c\) there. Its centre closure
contains the vertex since its prime is homogeneous for a positive
grading. On the compact normalized common slice put \(M'_0=\max g\).
For \(0\le\mu<(M'_0-c)^{-1}\) minimize with height
\[
            B_\mu(q)=q(\bar h)+\mu(cq(\bar h)-g(q)).
\]
For some rational \(\mu\) the centred minimizer \(w\) has
\(g(w)>0,\ B_\mu(w)\ge1\). Indeed the minimum of \(B_\mu V^{1/s}\)
tends to zero at the endpoint. Interpolate a maximizing order with
a fixed centred order of weight \(t\downarrow0\), keeping the distance
to the endpoint at most \(t\). Domination gives height \(O(t)\)
and \eqref{loc:improved} of \hyperref[res:s5-volume]{Lemma~\ref*{res:s5-volume}} gives volume at most \(t^{1-s}\) times
the fixed volume. Ordinary volume has a positive minimum on this
fixed slice, hence eventually \(g(w)>c\). If at \(\mu=0\) one has
\(g(w)>0\), use zero. Otherwise continuous dependence gives a nonempty
open interval with \(0<g(w)<c\). The specialized height is bounded
above by \(2+1/c\) since \(G\) is regular and \(\mu<1/c\).
Thus \eqref{loc:balance-formula} of \hyperref[res:s5-balance]{Lemma~\ref*{res:s5-balance}} gives uniform balance on the second cone.

All test equalities pass to the first cone by \eqref{loc:sign}.
Uniqueness makes \(w\) invariant under the old value torus, and
\(w(\phi)>0\) on its weight-zero field. Proposition~\ref{loc:compression}
compresses back to the actual germ and strictly raises rational rank.
Lift a joint symbol of degree \((a,b)\) to the old homogeneous component
of value \(a\) with \(w\)-value \(b\). By \eqref{loc:balance},
\(b\le C_0a\), so the new value \((a+\delta b)/(1+\delta)\) is at
least a fixed positive multiple of \(b\). Together with second-cone
balance this gives uniform \eqref{loc:balance}. Take errors tending
to zero along the sequence.

The supremum of positive normalized defects in \eqref{loc:approx}
is finite by \eqref{loc:balance} on \(G\) of first value \(m\).
If these suprema fail to tend to zero, raise rank again on a subsequence.
Rank is at most \(s\), so at most \(s\) repetitions suffice.
\end{proof}
Apply \hyperref[res:s5-refinement]{Lemma~\ref*{res:s5-refinement}} after an exact minimization with the bounds of
\S\ref{loc:heights} and the small scalar perturbation. The resulting
order approximates the minimizer within factors \(1+o(1)\) uniformly
on regular elements. More precisely, if \(v(h)=w(h)=1\) and
\(|v(F)-w(F)|\le\theta w(F)\) on regular elements, then for a ratio
\(Y=F/h^m\) with opposite partner of cost \(m'\) on the slice,
\[
 |v(Y)-w(Y)|\le\theta(m+w(Y))\le\theta(m+m').
\]
Thus for heights bounded above and away from zero with boundedly
many cost-normalized terms, ordinary volume comparison gives
agreement of the objectives within \(1+o(1)\).

\subsubsection{Induction, block selection and bounded scales}\label{loc:block}

Begin with the lc slice of \(\tfrac1n\divisor h\), containing the centred
\(T\) of \eqref{loc:all-small-degrees}. Pass to subsequences throughout.
At the start of each stage the slice contains a centred point and is
defined by nonnegativity of finitely many invariant tests of cost
\(O(L_-)\), all identically zero there. Initially \(L_-=1\) with
empty lists. Accumulated ratios \(Y_j^\pm\) have costs \(O(L_-)\)
and products among the tests, hence opposite values \(\pm y_j\).
The positive symbols at the working order \(w\) are algebraically
independent over \(K\). Either all \(y_j\) vanish on the slice,
or a distinguished pair, the anchor, has scale \(L_1\to\infty\),
\(L_1\le L_-\), cost \(O(L_1)\) and
\begin{equation}\label{loc:anchor}
 |y_0(w)|\ge cL_1,\qquad y_j=(t_j/d_j)y_0,\quad
 d_j\in\Z_{>0}\text{ bounded},\quad t_j\in\Z,\quad |t_j|=O(L_-/L_1).
\end{equation}
Monomial tests of both signs impose the relations, including zero
coordinates. The baseline height is \(B(q)=q(h)\) until an anchor is
chosen. Afterwards it may be \(q(h)-\mu q(Y_0^{\rm sign})/L_1\)
with bounded rational \(\mu\ge0\), uniformly positive and bounded
on the normalized slice. Obtain \(w\) from its exact minimum by
\S\S\ref{loc:scaling}--\ref{loc:refine}. The anchor weight
\(\kappa_0\in M\) satisfies \(\|\kappa_0\|\asymp L_1\) by both costs
at pure tests and evaluation at \(w\). Equal evaluations at \(w\)
give equal fine weights by injectivity.

After each unbounded stage we also require, for the next stage,
\begin{itemize}
\item every \(k\in M\) of width \(O(L_-)\) lies on the rational
anchor line, or is zero without an anchor, and in the line case
\([M\cap\Q\kappa_0:\Z\kappa_0]\) is bounded,
\item each \(P\in\mathcal L\) is trivial on the field generated
by \(S(CL_-D)\) for each fixed \(C\ge1\).
\end{itemize}
These hold for every fixed cost or width constant. We prove them in
\S\ref{loc:termination} without assuming them for the new cone.

If \(M=0\) or only the anchor line remains, use \hyperref[res:s5-scalar]{Lemma~\ref*{res:s5-scalar}} in \S\ref{loc:scaling}
and the bounded anchor index. Otherwise quotient the normed space
by the real anchor line if present. Its rationality gives a discrete
projected lattice. After an unbounded stage the shortest nonzero
projected length divided by \(L_-\) tends to infinity. Otherwise
lift a short vector and round along the line by the primitive generator
at extra cost \(O(L_1)\), contradicting the preceding lattice assertion.

Use successive minima of the projected lattice or of \(M\) without
an anchor. Before the first unbounded stage, if some minima are bounded,
select the full bounded block of independent directions and put \(L=1\).
Otherwise choose an integer \(L\to\infty\) comparable to the first
minimum and all independent directions in a block of that scale.
Pass to a subsequence so that any next minimum divided by \(L\) tends
to infinity. Lift the selected directions to \(M\) with norm \(O(L)\),
rounding along the line as needed. The block is nonempty and
\(L_-=O(L)\). In an unbounded stage set
\[
 a=\#\{\text{new directions}\}+\mathbf1_{\rm old\ anchor},\qquad
 R_*=\begin{cases}L/L_1&\text{with an old anchor},\\1&\text{otherwise}.\end{cases}
\]
For fixed \(C\) and each fixed integer \(N>0\), eventually
\begin{equation}\label{loc:width-count}
               \#\{k\in M:\|k\|\le CNL\}\le C'R_*N^a.
\end{equation}
The projection lies in the selected span by the next minimum gap.
Distinct projected points are separated by \(cL\), so disjoint norm
balls give the required power of \(N\). With an anchor each point has
\(O(NL/L_1)\) lifts by the index bound and \(\|\kappa_0\|\asymp L_1\).

\proofstep{loc:bare-threshold}{f}
\begin{sublemma}[Exact preliminary tests and independence under ties]\label{res:s5-ties}
For the block of scale \(L\) selected above at \(w\), one can add lifts of a basis of \(S(B_*LD)\) and the new pair products as tests of cost \(O(L)\). The resulting preliminary slice contains \(w\), and all added tests have value zero throughout it. At every centred order of this slice the old and new positive symbols are algebraically independent over \(K\). Collections of products of the positive variables and the basis lifts with linearly independent \(w\)-initials retain that independence.
\end{sublemma}
\begin{proof}
Apply \S\ref{loc:ang} at \(L\), since test costs are \(O(L_-)=O(L)\).
Take a \(K\)-basis of \(S(B_*LD)\) containing 1 and \(p'\) algebraically
independent elements by field generation. Lift to actual invariant
ratios \(G_b\) of cost \(O(L)\) by rounding costs up. Regularize
each selected direction to opposite multiples with a bounded common
multiplier per pair, and lift to \(Y_j^\pm\) of cost \(O(L)\).
Add all \(G_b\) and new pair products as tests. Their value at \(w\)
is zero. On its cone their symbols have weight zero and belong to
\(F_*\) by the cost bound. At a cone test satisfying the new inequalities,
the \(G_b\) force nonnegativity on their span, hence triviality on
\(F_*\) by saturation, automatic for a pure cocharacter.
Thus every added test is zero there. By \eqref{loc:sign} they are
at most zero on the actual preliminary slice and hence identically zero.

We next check independence through later ties.
Write \(A_j=\operatorname{in}_wY_j^+\), \(B_j=\operatorname{in}_wY_j^-\)
for old and new pairs. All \(A_jB_j\) belong to \(F_*\).
With an old anchor each old \(A_j^{d_j}A_0^{-t_j}\) also lies there.
For \(t_j\ge0\) write it as
\((A_j^{d_j}B_0^{t_j})/(A_0B_0)^{t_j}\), otherwise use the ordinary
product. Each neutral numerator and denominator costs \(O(L)\) by
\eqref{loc:anchor}. Without an anchor old positive symbols are neutral
and in \(F_*\). New weights are independent modulo the old line.
Thus in any neutral monomial in these symbols and the basis, the net
exponent of each new variable is zero. Clearing old denominators
in \eqref{loc:anchor} by a common power shows the monomial algebraic
over \(F_*\). This holds in all polynomial degrees simultaneously,
since the eventual section inclusion was needed only for the finitely
many neutral generators just listed.

Take a sum of monomials in the positive variables and \(G_b\) with
nonzero least-\(w\) initial sum. Lift coefficients as in
\S\ref{loc:coeffs}. Choose a least term and multiply the sum by the
opposite factors for its positive variables, with multiplicities.
The new initial is nonzero, neutral and algebraic over \(F_*\).
All preliminary common cone tests are trivial on it.
By \eqref{loc:sign} this ratio has value at most zero throughout
the actual preliminary slice, with no cost restriction.
Where the original terms tie, the altered terms each have value zero
by opposition. Their sum thus has value zero, excluding cancellation.
At a later centred working order where the terms tie, the resulting
initial sum stays nonzero. On its cone, for common tests where the
terms tie and the pair values are opposite, apply \eqref{loc:sign}
forward to the altered sum using its actual upper bound on the
smaller slice. The termwise lower bound is again zero.

Old independence and independence of new weights modulo their span
give independence of the positive symbols at \(w\). Group any later
polynomial relation at a centred order of the preliminary slice by
the new value. In each nonempty group the old least part is nonzero
by original independence, contradicting non-cancellation.
The same argument transfers linear independence of any collection
of products with independent old initials.
\end{proof}

In a bounded stage add both members of each new pair as tests, forcing
both values to zero. No unbounded stage or anchor has yet occurred.
All costs are bounded by a fixed integer, so
\eqref{loc:all-small-degrees} puts the centred \(T\) on this slice
simultaneously for all numerators. Minimize and refine as before.
This completes a bounded stage.

\subsubsection{The upper count and the finite row argument}\label{loc:rows}

\proofstep{loc:bare-threshold}{g}
\begin{sublemma}[A uniform count in one scalar degree]\label{res:s5-count}
In an unbounded stage the working cone of \(w\) has at most
\begin{equation}\label{loc:degree-count}
                        C'R_*v_i N^{p'+a}
\end{equation}
independent symbols in original scalar degree \(nt\) through real
value \(CNL\), uniformly for integers \(0\le t\le CNL\), each
fixed integer \(N\ge1\) and late terms, with constants independent of \(N,t\). With fixed enlargement the same bound holds on the cone of any centred scalar-invariant valuation \(v\) with \(v\ge cw\) on regular elements, \(v(h)=1\), for fixed \(c>0\). There it also bounds the span of homogeneous scalar-invariant ratios of costs and absolute grading values \(O(NL)\).
\end{sublemma}
\begin{proof}
Divide by \(\bar h^t\). By \eqref{loc:balance} at pure tests the
weights in \(M\) have norm \(O(NL)\), so use \eqref{loc:width-count}.
As in Corollary~\ref{wild:character-count}, regularize at this
enlarged scale to get \(Y\) of weight \(-qk\) and cost \(O(NL)\)
for one such weight \(k\). For a nonzero component of regular symbols
of weight \(tu+k\), fix \(F_0\ne0\) in it. The linear injection
\[
                 F\longmapsto FF_0^{q-1}Y/\bar h^{qt}
\]
lands in \(S(C''NLD)\). Use \eqref{loc:counts} with a fixed integer
enlargement of \(N\), valid also over imperfect or incomplete fields.
By \S\ref{loc:coeffs} the bound transfers to any centred scalar-invariant
valuation \(v\ge cw\) on regular elements with \(v(h)=1\) and fixed \(c>0\).
On its cone it bounds the span of \emph{homogeneous} scalar-invariant
ratios of costs and absolute grading values \(O(NL)\). A common
\(\bar h^t\) puts all numerators in one scalar degree \(nt\) through
grading value \(O(NL)\). Summing over denominator degrees would lose
a factor. The value of a sum alone need not bound its higher terms.
\end{proof}

Use the \(a\) positive variables from the new directions and the
old anchor when present. Take \(L_j=L\) on the new directions
and \(L_0=L_1\) on the old anchor. The vectors
\(x(q)=(y_j(q)/L_j)_j\) on the preliminary slice form a compact
convex set by interpolation, bounded by the costs.
Add integral rows of the form
\begin{equation}\label{loc:row}
         \sum k_j y_j=0,\qquad
         \widehat k=(k_jL_j/L)_j,\qquad |\widehat k|=O(1).
\end{equation}
Use the positive variables for positive entries and their opposite
partners for negative ones. Testing the opposite monomial too imposes
equality at cost \(O(L)\). Rows may vary along the sequence.

At each step retain a centred comparator \(v_0\), initially \(w\),
satisfying all rows and within objective factor \(1+o(1)\) of the
minimum before preliminary tests. By Corollary~\ref{loc:gap}
its values on regular functions agree with those of \(w\) within
factors \(1+o(1)\). The old anchor, if present, remains of magnitude
at least \(c'L_1\) by comparison on numerator and \(h\)-power.
Pass to subsequences fixing the transverse integer entries, meaning
all columns except the old anchor if present, and making normalized
rows converge. Any dependence of transverse rows gives a pure-anchor
tie at the comparator, hence zero full row. Independent transverse
rows force independent normalized limits. Increase rank one at a time.

\proofstep{loc:bare-threshold}{h}
\begin{sublemma}[Full limiting span after finitely many rows]\label{res:s5-rows}
At an unbounded stage with the preceding row and comparator conditions, after passing to a subsequence one can enforce \eqref{loc:full-span} by adding both signs of at most \(a\) rows of type \eqref{loc:row}, at most \(a-1\) with an old anchor. At each step one can retain a centred comparator satisfying the rows with objective within a factor \(1+o(1)\) of the baseline minimum before the preliminary tests.
\end{sublemma}
\begin{proof}
Let \(R_i\) be the normalized row space and \(K_i\) the compact convex
projection of the current slice. Take limits of the row spaces and
\(C_i=[0,1]K_i=\operatorname{conv}(0,K_i)\).
If \(\operatorname{span} C_\infty\ne R_\infty^\perp\), take a unit
\(u\) in the latter perpendicular to the former, and rational
\(u_i\to u\). Uniformly on the slice \(u_i\cdot x(q)=o(1)\).
For a small fixed rational \(\delta>0\) minimize with height
\[
              b(q)=\delta B(q)-\sum_j u_{ij} y_j(q)/L_j .
\]
Use opposite ratios for negative coefficients and absorb \(h\)-powers
in the coefficient of \(q(h)\). Here \(b=(1+o(1))\delta B\),
so comparison with \(v_0\) puts the exact centred optimizer \(v\)
within factor \(1+o(1)\) of the original baseline minimum.
Thus \(v=(1+o(1))w\) on regular functions.
When needed make the small scalar perturbation in \S\ref{loc:scaling},
preserving ties of invariant ratios, still writing \(v\).
All current tests are exact and transfer to the cone.

Pure tests and Gaussian lifts over \(a(P)=0,\ LD(P)\to0\) are common
on this cone by integrality and the costs. By positivity of the
induced \(b\) in \eqref{loc:balance-formula} and the uniform upper
bound for the induced baseline height,
\begin{equation}\label{loc:small-tilt}
             \sum_j u_{ij} y'_j/L_j\le C\delta q'(\bar h),
             \qquad y'_j=q'(\operatorname{in}_vY_j^+)
\end{equation}
there, independently of \(\delta\) in \(C\). Tilted regularization for
fixed \(M_0\gg1/\delta\), \(r_j=M_0u_{ij}L/L_j+O(1)\), gives an
invariant ratio \(Z\) with
\[
 \operatorname{wt}(Z)=-q_*\sum r_j\operatorname{wt}(\operatorname{in}_vY_j^+),
 \qquad \operatorname{cost} Z\le C_1 q_*M_0\delta L .
\]
Here \(q_*\) is a bounded positive integer possibly depending on these
choices. Its ratio \(Z\) has absolute grading value bounded likewise
by \(u_i\cdot x(v)=o(1)\) and bounded rounding errors. The constant
\(C_1\) is independent of \(\delta,M_0,q_*\). We have used neither
rank refinement nor the order condition on this tilted cone.

We claim there is an additional row \eqref{loc:row} exact at \(v\)
and transversely independent on a subsequence. Otherwise for each
fixed bound on normalized size, eventually all exact integral ties
at \(v\) lie in the old row span. Indeed subtracting a rational
combination of the old transverse rows leaves a pure-anchor tie,
necessarily zero. Fix \(q_*\) on a subsequence. Choose unit vectors
\(\tilde u_i\in R_i^\perp\) tending to \(u\) and a sufficiently
large fixed integer \(N\gg q_*M_0\). The box
\[
                  0\le e_j\le\lfloor NL/L_j\rfloor
\]
has at least \(cR_*N^a\) integral vectors. The range of
\(\tilde u_i\cdot\widehat e\) has length \(O(N)\). A slab of width
\(q_*M_0/4\) thus contains at least \(c'R_*N^{a-1}q_*M_0\) vectors.
On the \(v\)-cone multiply their monomials by
\[
            Z^l,\qquad 0\le l\le\lfloor N/(q_*M_0\delta)\rfloor ,
\]
and by at least \(v_iN^{p'}\) products of \(N\) neutral basis elements
with independent \(w\)-initials as in \eqref{loc:counts}.

Distinct \(l\) give disjoint grading values. A collision would give
a tie \(e-e'-q_*(l-l')r\) of bounded normalized size, hence after
normalization in \(R_i\). Its dot product with \(\tilde u_i\)
vanishes, yet the slab bounds the first contribution by \(q_*M_0/4\)
and \(|\tilde u_i\cdot\widehat r|\ge M_0/2\) eventually by rounding.
For fixed \(l\) the products are independent. The original independent
\(w\)-weights, including the old anchor when present, distinguish
exponents. The chosen neutral products are independent at \(w\),
and \hyperref[res:s5-ties]{Lemma~\ref*{res:s5-ties}} in \S\ref{loc:block} transfers independence to \(v\).
Multiplication by \(Z^l\) preserves it.

This gives at least \(c''\delta^{-1}R_*v_i N^{p'+a}\) independent
ratios. By the bound on \(l\), costs and absolute values are at most
\(C_2NL\) with \(C_2\) independent of \(\delta,M_0,q_*\).
Eventually \(v\ge w/2\), so \eqref{loc:degree-count} of \hyperref[res:s5-count]{Lemma~\ref*{res:s5-count}} applies
independently of the tilt. Choose \(\delta\) sufficiently small
for a contradiction, then \(M_0\), then \(N\) after bounding \(q_*\),
then a sufficiently late term.

Impose both signs of the new row and keep \(v\) as comparator.
Near-minimality and independence of limiting rows persist.
There are at most \(a\) enlargements, or \(a-1\) with an old nonzero
anchor. Hence on the resulting subsequence
\begin{equation}\label{loc:full-span}
                    \operatorname{span}C_\infty=R_\infty^\perp .
\end{equation}
\end{proof}

\subsubsection{Directions and anchor control}\label{loc:directions}

\proofstep{loc:bare-threshold}{i}
\begin{sublemma}[Rational directions near the stage minimum]\label{res:s5-direction}
After \hyperref[res:s5-rows]{Lemma~\ref*{res:s5-rows}}, fix a small relative tolerance. Tests of both signs of cost \(O(L)\) can impose either zero values throughout or the proportionalities of \eqref{loc:anchor} with scale \(L_-=L\), while retaining a centred mixed representative \(z\) whose objective lies within this tolerance of the original baseline minimum. An old anchor retains a positive fraction of its scale at the new baseline minimum. For a first anchor one has \(L_1=L\) and \(|y_0(z)|\ge c_1 L_1\), where \(c_1>0\) may depend on the tolerance.
\end{sublemma}
\begin{proof}
At \eqref{loc:full-span} of \hyperref[res:s5-rows]{Lemma~\ref*{res:s5-rows}} pass also to limits of \(K_i\) and \(x(v_0)\).
For small fixed \(\lambda>0\) put
\(K_i^\lambda=(1-\lambda)x(v_0)+\lambda K_i\).
Interpolation realizes each point by a centred order dominating
\((1-\lambda)v_0\) on regular functions, with coordinates fixed by
opposition. The baseline heights interpolate and differ from that of
\(v_0\) by \(O(\lambda)\) with a uniform positive lower bound.
Ordinary volume comparison puts the objective within any prescribed
small fixed error of the initial minimum for small enough \(\lambda\).

The compact convex sets \([0,1]K_i^\lambda\) have full-dimensional
limit in \(R_\infty^\perp\). Indeed the limit contains the limiting
comparator projection and the differences with other points span
the differences of the limiting \(K_i\), scaled by \(\lambda\).
Use \eqref{loc:full-span}. Identify nearby orthogonal subspaces by
convergent orthogonal changes. If the space is nonzero, Hausdorff
convergence gives relative balls of fixed positive radius.
With an old anchor mix an interior point with the comparator to
place the ball away from anchor coordinate zero.
Every nonzero radial point determines a mixed representative in
\(K_i^\lambda\) with at least the same coordinate magnitudes.

With an old anchor write the unnormalized row matrix as \((b_i,A)\),
where \(A\) is fixed integral of full row rank and \(b_i=O(R_*)\).
For \(z_j=y_j/y_0\) the relations are \(Az=-b_i\). Slice the ball
at the anchor coordinate of its centre to get a relative ball of
fixed radius in the affine space of \(z/R_*\). Choose a direction
with bounded common denominator for \(z\) and \(|z_j|=O(R_*)\).
Indeed an invertible minor gives such a particular solution.
A fixed sufficiently fine denominator refinement of a rational
lattice basis of \(\ker A\) has uniformly small mesh after division
by \(R_*\ge1\). In dimension zero use the particular solution itself.
Without an anchor the row matrix is fixed integral. In a nonzero
orthogonal complement take a rational direction of bounded denominator
in a relative ball, away from zero in some coordinate. This gives
a new anchor of scale \(L_1=L\) with centred mixed representative
of anchor magnitude at least \(c_1 L_1\). In the zero space all
values already vanish.

Impose the chosen ratios or all zero values by monomials of both
signs as in \eqref{loc:row}. Costs are \(O(L)\) since transverse
entries are bounded and old anchor multipliers are \(O(R_*)\).
Keep old relations. Write \(z\) for the mixed representative.
Its baseline objective is near the original stage minimum. Hence
the exact minimizer on the new slice is as close to \(w\) on
regular functions as desired for small \(\lambda\).
Indeed for each relative tolerance Corollary~\ref{loc:gap} gives
a fixed sufficient objective tolerance, since failures with errors
tending to zero would contradict it. The old anchor's lower bound
at \(w\) precedes the choice of \(\lambda\). Thus it persists, with
subsequent orders dominating a fixed positive multiple of \(w\).
\end{proof}

\proofstep{loc:bare-threshold}{j}
\begin{sublemma}[A positive height retaining a first anchor]\label{res:s5-anchor}
When \hyperref[res:s5-direction]{Lemma~\ref*{res:s5-direction}} produces the first anchor, choose the sign so that \(\xi_0(q)=q(Y_0^{\rm sign})/L_1\) satisfies \(\xi_0(z)\ge c_1\). One can choose a rational \(0\le\mu\le1/c_1\) on each term so that the height \(b_\mu(q)=q(h)-\mu\xi_0(q)\) is uniformly positive and bounded on the normalized slice. Its minimizer \(v_\mu\) satisfies \(\xi_0(v_\mu)\ge c_1/4\) and \(V(v_\mu)\le V(z)\).
\end{sublemma}
\begin{proof}
For a new anchor \(c_1\) can depend on \(\lambda\), so proximity alone
does not suffice. The prior height is \(q(h)\). Choose a sign giving
\(\xi_0(q)=q(Y_0^{\rm sign})/L_1\) with \(\xi_0(z)\ge c_1>0\).
Put \(M'_0=\max \xi_0\) on the new normalized slice, so
\(c_1\le M'_0=O(1)\). For small fixed \(\rho>0\) take heights
\[
         b_\mu(q)=q(h)-\mu \xi_0(q),\qquad
         0\le\mu\le(1-\rho)/M'_0.
\]
The minimizers vary continuously by Corollary~\ref{loc:gap}.
Let \(V_*\) be the original stage minimum and \(v_*\) the minimizer
at the upper endpoint. Interpolate a maximizing witness with \(z\)
of weight \(\rho\). At the endpoint the height is at most \(2\rho\)
and the volume at most \(\rho^{1-s}V(z)\) by \eqref{loc:improved} of \hyperref[res:s5-volume]{Lemma~\ref*{res:s5-volume}}.
Since \(V(v_*)\ge V_*\),
\[
        b_\mu(v_*)\le 2\rho^{1/s}(V(z)/V_*)^{1/s}<1/2
\]
for small \(\rho\), whence \(\xi_0(v_*)>M'_0/2\). Use \(\mu=0\)
if already \(\xi_0(v_\mu)\ge c_1/4\) there. Otherwise take rational
\(\mu\) where \(c_1/4<\xi_0(v_\mu)<c_1/3\).
Then \(b_\mu(z)<b_\mu(v_\mu)\), so tilted minimality gives
\(V(v_\mu)\le V(z)\), also true at zero. Ordinary volume thus stays
within the previous tolerance while the new anchor has magnitude at
least \(c_1L_1/4\). Retain this height, uniformly positive and bounded
since \(\mu\le1/c_1\) and the paired ratios have bounded scaled costs.
\end{proof}

Use \hyperref[res:s5-anchor]{Lemma~\ref*{res:s5-anchor}} for a first anchor. In all cases choose \(w'\) from this minimizer by \hyperref[res:s5-refinement]{Lemma~\ref*{res:s5-refinement}} in \S\ref{loc:refine}.
Comparison on regular numerators and \(h\)-powers preserves a positive
anchor fraction and \(w'\ge cw\) on regular elements. Thus
\eqref{loc:degree-count} transfers with fixed enlargement.
Tests are exact and the positive symbols remain independent by
\hyperref[res:s5-ties]{Lemma~\ref*{res:s5-ties}} in \S\ref{loc:block}. This uses no assertion about the next scale.

\subsubsection{The following scale and termination}\label{loc:termination}

\proofstep{loc:bare-threshold}{k}
\begin{sublemma}[The lattice and field conditions at the next scale]\label{res:s5-next}
On the refined cone of \(w'\) after an unbounded stage, for each fixed \(C\ge1\) and all sufficiently late terms, every vector in the new scalar kernel \(M=\ker D_{\rm sc}\) of norm at most \(CL\) lies on the rational anchor line, or is zero without an anchor. When present, the anchor weight has bounded index in the lattice on its line. Every \(P\in\mathcal L_{\rm new}\) is trivial on the field generated by \(S(CLD_{\rm new})\).
\end{sublemma}
\begin{proof}
On the new cone of \(w'\) let \(E/K\) be generated by the \(p'\)
independent neutral basis symbols selected at \(w\) and the \(a\)
selected positive variables, now taken at \(w'\).
Their independence at \(w\) follows from neutrality of the former
and independent weights of the latter. Thus \S\ref{loc:block} gives
\(\operatorname{trdeg}_K E=p'+a\).

Every common cone test is trivial on the subfield \(E^0\) of fine
degree zero. Indeed \eqref{loc:sign} transfers the relations of
both signs and the product tests. If the selected variables have
zero values, their weights vanish and all tests on the slice give
them value zero. Otherwise their weights are proportional to the
nonzero anchor weight at \(w'\), with the same rational relations
at every common test. Monomials of equal weight thus have equal
values there. The non-cancellation argument of \S\ref{loc:block}
gives this value to every nonzero homogeneous polynomial in them.
For a fraction of weight zero compare matching homogeneous
components of its numerator and denominator.

Let \(V_0\) be spanned by the entire neutral basis and, if there was
an old anchor, its products with powers of that anchor through
\(\lfloor R_*\rfloor\). These ratios were independent at \(w\)
by distinct anchor weights and the basis property, so
\(\dim_K V_0\ge R_*v_i\) by \S\ref{loc:block}. Their costs and
absolute grading values are \(O(L)\) by the scaled costs of the
anchor, the exact tests and the paired bounds.

Fix \(C\ge1\). Enlarge \(V_0\) to a finite-dimensional \(V\) containing
\(1\), the indicated generators of \(E\), and \(S(CLD_{\rm new})\).
The last space has cost at most \(\lceil CL\rceil\). For any one new lattice vector
\(k\) of norm \(O(L)\), include a nonzero homogeneous ratio of weight
a bounded positive multiple of \(k\). This regularization uses only
\eqref{loc:approx} on the new cone and tests of cost \(O(L)\), exact
by integrality when \(a(P)=0,\ LD_{\rm new}(P)\to0\). It does not
use the next field assertion. The spanning ratios are homogeneous
of costs and absolute grading values \(O_C(L)\). Thus after clearing
a common \(h\)-power, \eqref{loc:degree-count} bounds the span of
their \(N\)-fold products. If the generated field had transcendence
degree \(b>p'+a\), \hyperref[res:s5-products]{Lemma~\ref*{res:s5-products}} in \S\ref{loc:coeffs} would give the lower bound
\(c_sR_*v_iN^b\), impossible for one sufficiently large fixed \(N\)
and all late terms. Hence \(V\) is algebraic over \(E\). This applies
to any sequence of violating \(k\) for a fixed norm bound.

For a homogeneous element algebraic over \(E\), clear denominators
in a relation and take a nontrivial homogeneous part. At least two
powers occur, so its weight lies in the rational span of the weights
of \(E\). Thus each \(k\) of norm \(O(L)\) lies on the rational anchor
line, or is zero without an anchor. For a neutral element, division
by one coefficient gives an equation over \(E^0\). All common cone
tests are trivial on that algebraic extension, hence on the field
generated by \(S(CLD_{\rm new})\). Lift each primitive test of
\(\mathcal L_{\rm new}\) by the dictionary to obtain the field assertion.

Suppose finally that the anchor weight is \(\kappa'_0=\ell k'_0\)
with \(k'_0\) primitive and \(\ell\) unbounded. For \(1\le j\le\ell\),
\(jk'_0\) has norm \(O(L_1)=O(L)\). Regularization gives symbols
of weights \(q_j j k'_0\), \(1\le q_j\le Q\) for fixed \(Q\), with
costs and absolute grading values uniformly \(O(L)\).
In units of \(k'_0\) the selected weights generate a subgroup of
step \(h_0\mid\ell\), with \(h_0\ge\ell/D_0\) since \(D_0\) clears
the bounded denominators in \eqref{loc:anchor}. Each integer \(q_jj\)
has at most \(Q\) preimages and each class modulo \(h_0\) has at most
\(QD_0+1\) representatives in \([1,Q\ell]\). The number of classes
therefore grows without bound. The weights of \(V_0\) belong to the
subgroup since only the old anchor can contribute nonzero weight.
Multiply \(V_0\) by one symbol from each class. Their sum is direct
by disjoint weights, of dimension an unbounded multiple of \(R_*v_i\)
at cost and absolute grading value \(O(L)\). This contradicts
\eqref{loc:degree-count} of \hyperref[res:s5-count]{Lemma~\ref*{res:s5-count}} at fixed \(N\), proving bounded index
also for a newly chosen anchor.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{loc:bare-threshold}]\phantomsection\label{prf:loc:bare-threshold}
By \hyperref[res:s5-next]{Lemma~\ref*{res:s5-next}}, both assertions now hold at \(L_-=L\). Each stage retains all earlier
positive variables and adds at least one. Their independent symbols
belong to the scalar-invariant field of the graded fraction field.
The latter has transcendence degree \(s\) over \(K\) and the scalar
action is nontrivial since \(D_{\rm sc}(u)=n\), so the invariant field
has transcendence degree \(s-1\). There are at most \(s-1\) nonterminal
stages. Within each, row rank and refinement rank are at most \(s\).
The only terminal cases are those of \hyperref[res:s5-scalar]{Lemma~\ref*{res:s5-scalar}} in \S\ref{loc:scaling}, both
impossible. This proves Theorem~\ref{loc:bare-threshold}.
\end{proof}

\clearpage
\section{From ideal thresholds to bounded klt complements}\label{BG-chap-klt-conclusion}\label{rev:II6}\markright{II.6\enspace Bounded klt complements}

\subsection{From a birational contraction to arbitrary fibres}\label{main:global-sec}

\begin{theorem}[A uniform threshold for pullbacks of base ideals]\label{main:threshold}
In the dimension-only characteristic range let \(f:X\to Z\) be as in
Theorem~\ref{main:theorem}, now allowing arbitrary rational coefficients
of the effective \(\epsilon\)-lc boundary \(B\). There exists a rational
\(c=c(d,\epsilon)>0\) such that for every proper integral closed \(D\subset Z\),
\[
          \operatorname{lct}_{\eta_D}(X,B;\mathcal I_D\cO_X)\ge c .
\]
\end{theorem}
\begin{proof}
Shrink to an affine neighbourhood of \(\eta_D\) and take a small
\(\Q\)-factorialization, crepant for the pair and ideal tests and
of Fano type over \(Z\). Put \(N=-(K_X+B)\), semiample over \(Z\)
by Fano type. On a simultaneous marked resolution \(u:R\to X\) write
\[
 K_R+\Lambda=u^*(K_X+B),\qquad \mathcal I_D\cO_R=\cO_R(-F).
\]
Shrink so every component of \(F\) dominates \(D\).
Reserve a rational \(0<\delta<\min(1/2,\epsilon/2)\) depending only
on \(\epsilon\). Take \(S\) minimizing
\(t=\min_{F_E>0}(1-\Lambda(E)-\delta)/F_E\) and set \(a=S(\mathcal I_D)\).
The SNC test gives
\[
 A_{R,\Lambda+tF}(v)\ge\delta A_R(v),\qquad
 \operatorname{lct}_{\eta_D}(X,B;\mathcal I_D\cO_X)
 \ge t=\frac{A_{X,B}(S)-\delta}{a}\ge\frac{\epsilon-\delta}{a}.
\]
Since \(-F\) is generated by the ideal, \(u^*N-tF\) is relatively
semiample. By Lemma~\ref{main:dilution} with empty reduced marking take
a divided member \(G\) avoiding \(S\), with \(v(G)\le(\delta/2)A_R(v)\)
at all orders. The relative principal identity makes \(tF+G\) the
pullback of its pushforward. Thus \(\Gamma=B+u_*(tF+G)\) is an effective
Calabi--Yau marking over \(Z\) with
\begin{equation}\label{main:reserved}
                A_\Gamma\ge\delta/2,\qquad A_\Gamma(S)=\delta .
\end{equation}
Put \(b(P')=b_{A_\Gamma}^{X/Z}(P')\). Since \(\dim Z\ge1\), writing
\(r=\dim X-\dim Z\), \eqref{main:power-trait} gives for all prime orders
over \(Z\)
\[
 b(P')\ge\kappa_d(\delta/2)^{2^r}
        \ge\rho:=\kappa_d(\delta/2)^{2^{d-1}}>0 .
\]
Write \(S|_{k(Z)}=eP\), nonzero since \(a>0\).
By \eqref{main:reserved}, \(e\le\delta/\rho\) and \(a=eP(\mathcal I_D)\).
If \(P\) is a prime on \(Z\), its centre is \(D\), so \(P(\mathcal I_D)=1\).

Otherwise use \(S\) as the selected lift of \(P\). When exceptional
upstairs it can be extracted by Lemma~\ref{ca:retain}, since
\(A_\Gamma(S)=\delta<1\). Lemma~\ref{main:display} gives a
\(\Q\)-factorial Fano type model \(Z'\to Z\) displaying \(P\), with a
total model \(X'\to Z'\). All other covering primes are original,
so the crepant trace is effective. Run the \(-K_{Z'}\)-program over
\(Z\), where the objective is big by birationality. Lift its nef end
\(Z''\) to \(X''\to Z''\) by \S\ref{main:change}. No vertical prime
lies over higher codimension. The marking remains effective by the
prime correspondence, with the same thresholds by crepancy.
Proposition~\ref{main:upper}(1) gives
\(A_{Z''}(P')\ge b(P')\ge\rho\) for all \(P'\).
Also \(A_{Z''}(P)\le A_{Z'}(P)=1\) since
\((-K_{Z'})^*\ge(-K_{Z''})^*\).
Apply Theorem~\ref{loc:bare-threshold} to \(Z''\to Z\), using a common
\(c_{\rm bir}=c_{\rm bir}(d,\rho)\le1\) through dimension \(d\). Then
\[
 P(\mathcal I_D)\le A_{Z''}(P)/c_{\rm bir}\le1/c_{\rm bir},\qquad
 a\le\delta/(\rho c_{\rm bir}).
\]
The last bound includes primes on \(Z\). Take any positive rational
\(c\le\min\{1,(\epsilon-\delta)\rho c_{\rm bir}/\delta\}\).
\end{proof}

\subsection{One equation over a base stratum}\label{main:linear-sec}

A free system on a resolution may define an inseparable map.
We select an equation by connectedness and vanishing for Weil divisors.

\begin{lemma}[Sums of base ideals]\label{main:relative-sum}
Let \(f:X\to Z\) be a Fano type contraction with \(B\ge0\) rational,
\((X,B)\) klt and \(-(K_X+B)\) nef over \(Z\). The equivalence of Lemma~\ref{main:sum}
holds for ideals in \(\cO_{Z,o}\) evaluated on \(X\), testing klt
over a neighbourhood of any point \(o\in Z\).
\end{lemma}
\begin{proof}
Over a point all nonzero base ideals are units. First suppose
\(\dim Z>0\) and the negative adjoint relatively ample. Shrink to
an affine base with finite lists generating all ideals. For a weighted
product \(J=\mathfrak b^{1/q}\) of base ideals with \((X,B;J)\) lc
near the fibre, take a projective marked principalization \(u:R\to X\).
Write
\[
 K_R+\Psi=u^*(K_X+B)+F,\qquad v(F)=v(J)
\]
on this and all higher models. Let \(T_R\) be the reduced coefficient-one
part of \(\Psi\). We show that its geometric fibre over \(o\) is
connected or empty.

Take \(H\) on \(X\) given by the pullback of the divisor of a general
combination of length \(l\) products of generators of \(\mathfrak b\),
divided by \(lq\). By Lemma~\ref{main:dilution}, \(u^*H=F+G\), where
\[
             v(G)\le\eta\big(A_R(v)-v(T_R)\big)
\]
for \(\eta\) smaller than one and all positive marked discrepancies
of \((R,\Psi)\). The SNC formula makes \((X,B+H)\) lc with exactly the
old zero orders. For the unit ideal take \(H=0\).

Take a \(\Q\)-factorial dlt modification
\(\pi:(Y,\Delta)\to(X,B+H)\) extracting only zero places, by
\hyperref[res:i5-dlt]{Lemma~\ref*{res:i5-dlt}}.
Put \(g=f\pi\), \(E=\lfloor\Delta\rfloor\).
For small \(\xi>0\) the crepant trace of \(B+(1-\xi)H\) on \(Y\)
is klt by convexity and effective since the finitely many extracted
coefficients start at one. Its negative adjoint pulls back a relatively
ample class and is nef and big. A Kodaira perturbation gives Fano type
over \(Z\). For the klt boundary \(\Delta-E\),
\[
              -E-(K_Y+\Delta-E)=-(K_Y+\Delta)
\]
is nef and big over \(Z\). Relative D in \hyperref[BG-chap-vanishing-relative-d-and-both-signs]{§I.3.5}
gives \(R^1g_*\cO_Y(-E)=0\) for the integral \(\Q\)-Cartier Weil
divisor \(-E\). This sheaf on \(Y\) is the ideal of the reduced union,
so \(\cO_Z\to g_*\cO_E\) is surjective. Stein factorization gives
connected or empty geometric fibres of \(E\).

On a common higher log resolution the coefficient-one locus maps
onto \(E\) by dlt, with connected geometric fibres by
\cite[Proposition~6.1]{LB} for the unit ideal on \(Y\) of klt type.
Properness gives connectedness over \(o\). The same locus maps
onto \(T_R\), since the zero orders agree and their centres on \(R\)
are strata in \(T_R\). This proves the claim.

In the binary minimum of Lemma~\ref{main:sum} keep primes whose images
contain \(o\), discarding the rest by properness. The product at the
minimum is lc. The claim gives connectedness of the maximizing primes
on the geometric fibre. Principalizing the sum rules out intersection
of opposite strict signs as before, proving the binary and then finite
assertions.

For a nef negative adjoint suppose the sum test is klt. Increase
all weights including those of \(C\) by a rational factor \(1+\eta>1\)
close to one, retaining klt. Mix \(B\) with a sufficiently small
positive rational proportion of a log Fano witness. The negative
adjoint becomes ample, the stronger test stays klt, and the new
boundary \(B'\) satisfies \(A_{X,B'}\le(1+\eta)A_{X,B}\).
Check on the finitely many components of a common resolution using
strict positivity. The SNC excess is nonnegative, so the inequality
persists at every order. Apply the ample case and divide by
\(1+\eta\). The converse follows from the minimum inequality.
\end{proof}

\begin{proposition}[A general equation]\label{main:linear}
In Lemma~\ref{main:relative-sum} take \(o=\eta_D\) for a proper
integral closed \(D\subset Z\) of codimension \(r\) and assume
\(\operatorname{lct}_{o}(X,B;\mathcal I_D\cO_X)\ge c>0\).
For a finite-dimensional \(k\)-space \(W\) generating \(\mathcal I_D\)
near \(o\), all \(g\) in a nonempty open of \(W\) satisfy
\begin{equation}\label{main:one-equation}
                   v(f^*g)\le (r/c)A_{X,B}(v)
\end{equation}
for every prime order with centre image containing \(o\).
\end{proposition}
\begin{proof}
On the blowup of \(\mathcal I_D\), \(W\) generates its invertible
transform. The fibre at \(o\) lies in the ideal divisor on an integral
variety of dimension \(\dim Z\), so has dimension at most \(r-1\).
By incidence a general \(r\)-tuple generates there, hence on a
neighbourhood by properness. For a principal open inside this
condition over \(\kappa(o)\), expand its defining polynomial in a
\(k\)-basis of the span of its coefficients. Any nonzero coordinate
polynomial gives a nonempty \(k\)-open of admissible tuples.
Such \(g_1,\ldots,g_r\) compute the ideal order by their minimum on
a principalization factoring through the blowup.

For rational \(0<s<c\) the sum of the \((g_i)\) at weight \(s\)
is klt. By Lemma~\ref{main:relative-sum} a product with weights
summing to \(s\) is klt. A member of weight at least \(s/r\)
satisfies \(v(f^*g_i)<(r/s)A_{X,B}(v)\) simultaneously at all
orders in question. Let \(s\uparrow c\), retaining one index on
a subsequence. Every tuple in the open therefore has a member
satisfying \eqref{main:one-equation}. If the bad functions were dense,
their \(r\)-fold product would be dense, a contradiction.
\end{proof}

At a closed point of a quasi-projective embedding use linear forms
vanishing there divided by one nonvanishing there. The factor \(r\)
is sharp for the identity of affine \(r\)-space with zero boundary.
At the origin the maximal ideal has threshold \(r\) by the ordinary
blowup and each nonzero linear form has threshold one.

\subsection{Passage from thresholds to klt complements}\label{loc:ideal-sec}

\begin{proposition}[Local complements from the ideal threshold bound]\label{loc:ideal}
Under the hypotheses of Theorem~\ref{loc:generic}, in the characteristic
range of the preceding results including marked resolution in dimension
\(d+1\), suppose that for one rational \(0<c\le1\)
\[
 \operatorname{lct}_{\eta_D}(X,B;\mathcal I_D\cO_X)\ge c
 \qquad\text{for every proper integral closed }D\subset Z .
\]
Then the local assertion of Theorem~\ref{main:theorem} holds with
\(n=n(d,\epsilon,I,c)\).\prooflater[proof]{loc:ideal}
\end{proposition}

\subsubsection{One section with a strict order bound}

Write \(N=-(K_X+B)\) and \(a_0=c/d\). Fix \(D\subsetneq Z\) as above.
By Proposition~\ref{main:linear} take a nonzero regular base function
\(g\) vanishing on \(D\) near \(\eta_D\) such that
\((X,B+a_0\divisor f^*g)\) is lc there. Indeed the loss in
\eqref{main:one-equation} is at most \(d/c\), and a fixed resolution
and properness give a neighbourhood. The negative adjoint remains nef.
The coefficients belong to the finite list
\[
 I_0=\{b+ja_0: b\in I\cup\{0\},\ j\in\Z_{\ge0},\ b+ja_0\le1\}.
\]
Take complementary fractions as hyperstandard seed. Apply
\hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4} near \(\eta_D\) with a common index \(m\)
clearing \(I_0\) and \(a_0\). Subtract \(a_0\divisor f^*g\)
from the complement. Its remaining increment over \(B\) is effective
and equals \(A_s/m\) for a section of \(mN\) by the principal identity.
Thus for every prime order with centre mapping onto \(D\),
\begin{equation}\label{loc:strict-system}
          v(s)/m\le A_{X,B}(v)-a_0v(f^*g)<A_{X,B}(v).
\end{equation}
Here and below use the section orders of \S\ref{main:systems}.

\subsubsection{One average for all centre images}

\begin{proof}[Proof of Proposition~\ref{loc:ideal}]\phantomsection\label{prf:loc:ideal}
Take a bounded lc complement near the specified point by
\hyperref[BG-chap-complements-local-complements-above-an-arbitrary-base]{§I.5.4}, or \hyperref[BG-assertion-B]{Theorem~B} over a point.
Shrink to an affine open where the multiple of its adjoint is principal.
Take \(M\) divisible by its index, the generated degree of
Theorem~\ref{loc:generic}, the common index \(m\) above and the
denominators of \(I,a_0\). Write the complement as
\(B_a=B+A_a/M\) with \(A_a=MN+\divisor a\).

Let \(V\) be the \(k\)-span of \(a\) and finitely many module generators
of the coherent direct image \(f_*\cO_X(MN)\) on this affine base.
For each prime order \(v\) centred on the current open of \(X\), let \(D\) be the image of its centre,
closed by properness. Every germ of the direct image at \(\eta_D\)
is a linear combination of the generators with coefficients of
nonnegative \(v\)-order. Thus the minimum on \(V\) is at most the
order of any such germ. For \(D\ne Z\) use \(s^{M/m}\) from
\eqref{loc:strict-system}. For \(D=Z\) generation over a dense open
gives a germ of order zero, strictly below \(M A_{X,B}(v)\).
In particular every zero place of \(B_a\) satisfies
\begin{equation}\label{loc:strict-all}
          \min_{0\ne s\in V}v(s)< M A_{X,B}(v)=v(a).
\end{equation}
By Lemma~\ref{main:average} a general \(b\in V\) gives
\[
 B^+=B+\frac{A_a+A_b}{2M},\qquad 2M(K_X+B^+)=\divisor(ab).
\]
This average is lc without zero places, hence klt after shrinking.
Its degree is independent of the number and codimensions of centre images.
\end{proof}

On \(\PP^1\) with \(B=0\) the generated anticanonical system contains
reduced lc members. A klt complement of index one would require an
integral effective divisor of degree two with all coefficients below
one. Two reduced members with disjoint supports average to a klt
complement of index two.

\subsection{A single complement on the whole contraction}\label{main:global-section}

\begin{proposition}[A single klt complement over the whole base]\label{main:global}
Suppose one \(n\) clearing \(I\) gives the local assertion of
Theorem~\ref{main:theorem} at every closed point. Put \(h=\dim Z>0\)
and \(\lambda=\lambda(d,n)\) from Lemma~\ref{main:principal-gap}.
For every multiple \(m\) of \(n\) satisfying
\begin{equation}\label{main:global-multiple}
                                m>h\lambda ,
\end{equation}
every very ample line bundle \(\mathcal L\) on \(Z\) and all sufficiently
large \(l\), there is an integral \(\Q\)-Cartier section divisor
\(A\in|{-m(K_X+B)}+f^*\mathcal L^{\,l}|\) with \((X,B+A/m)\) klt.
The system denotes the indicated twist of the divisorial sheaf.
A general member of a suitable finite-dimensional subspace suffices.
\end{proposition}
\begin{proof}
Write \(N=-(K_X+B)\) and embed \(Z\) as a locally closed subvariety
by \(\mathcal L\). At each closed \(z\) take a local section \(s\)
of \(nN\) with \(B_s=B+A_s/n\) klt near the fibre.
Since \(n(K_X+B_s)\) is principal, Lemma~\ref{main:principal-gap}
gives \(g\ne0\) regular near \(z\), with \(g(z)=0\) and
\((X,B_s+\lambda^{-1}\divisor f^*g)\) lc there. The space
\[
            W_z=\langle s^{m/n}(f^*g)^i:0\le i\le h\rangle_k
\]
has dimension \(h+1\) since \(g\) is nonconstant. Each nonzero
polynomial of degree at most \(h\) in \(g\) is locally a unit times
\(g^i\), and \(i/m<1/\lambda\) gives klt by convexity. The closed
bad locus of Lemma~\ref{loc:pencil} projects properly to the base
open since \(\PP(W_z)\) is projective. Its image misses \(z\),
giving a common open for the whole system.

Take a finite subordinate cover by \(U_i=\{F_i\ne0\}\) for homogeneous
\(F_i\) of positive degree. For a common sufficiently divisible
\(l_0>0\) multiply each corresponding local basis by
\(f^*F_i^{\,l_0/\deg F_i}\) to extend it to global sections of
\(\cO_X(mN)\otimes f^*\mathcal L^{\,l_0}\).
Indeed clear denominators on finitely many trivializing affine charts
and glue by torsion freeness. The multiplier is a unit on \(U_i\).

For \(l\ge l_0\) span \(V\) by the products of these extensions with
pullbacks of all forms of degree \(l-l_0\). At \(z\in U_i\) choose one
such form nonvanishing there for the entire extended basis from \(U_i\).
This exhibits a projective \(h\)-plane of members good at \(z\).
The closed bad incidence in \(Z\times\PP(V)\) of Lemma~\ref{loc:pencil}
therefore has fibres empty or of codimension at least \(h+1\)
by projective dimension. Its dimension is below \(\dim\PP(V)\).
A section outside the closure of its projection works everywhere.
\end{proof}

Thus \(m(K_X+B+A/m)\) is Cartier and linearly equivalent to a pullback.
The twist need not be bounded. For affine \(Z\), compose an affine
embedding with the standard projective chart to take \(\mathcal L\)
trivial and obtain a principal multiple. Over a point this follows
already from the local assertion. For the identity of a smooth
projective curve of genus at least two with \(B=0\), every effective
enlargement has adjoint of positive degree, so global principality
cannot be required in general.

\subsection{Proof of Theorem E and dependence of the constants}\label{main:conclusion}

\begin{proof}[Proof of Theorem~\ref{main:theorem}]
Fix \(d=D=\dim X\). We first specify the range of primes, then
choose the complement degrees.

\smallskip\noindent\emph{Inputs from Part I.}
For E alone start at \(P_1\) of \S\ref{BG-chap-guide-order-of-the-constants}.
We use Steps I--V of Part~I through dimension \(d\).
In dimension \(d\) it uses the models, depth, positive-base vanishing,
arithmetic boundedness and lc complements including \hyperref[formula:B4]{(B4)}. Its direct
vanishing calls have positive-dimensional base. Full absolute D is
used through \(d-1\) by the lower-dimensional induction. Hence by
\hyperref[BG-chap-assembly-i.-what-is-being-inducted-upon]{Step I} and \hyperref[BG-chap-assembly-vi.-the-all-degree-step]{Steps VI--VII} the proof of E alone needs (GM0)
through \(d-2\) for \(d\ge4\) and makes no such call for \(d\le3\).
The joint theorem in Part I retains its own range through \(d-1\),
as well as the separate moduli hypotheses with arbitrary parameter
bases. The independent Cartier case of Theorem~\ref{rel:preserve}
uses absolute D in its own dimension.

\smallskip\noindent\emph{The local dimension bounds.}
Choose a common bare lc complement index \(n_0\) for seed \(\{1\}\)
through dimension \(d\). The ordinary anticanonical algebra gives
a germ of total dimension at most \(d+1\), with equation degree
\(n_0\) and canonical weight one, regardless of the residue class
of \(p\) modulo \(n_0\). Resolution, connectedness and local inversion
in the degeneration are used through \(d+1\). For the larger signed
algebra, Proposition~\ref{wild:depth} uses the toric calculation and
duality on the scalar quotient of dimension at most \(d\).
The ungraded alternative is unnecessary. The Cartier restrictions in
Theorem~\ref{wild:exposed} require only local surface resolution on
the larger space. Proposition~\ref{loc:sign-transfer} works on a stratum
of the original model. Composition takes an initial algebra of the
same dimension. Lemma~\ref{main:principal-gap} is used through \(d\)
even for growing grades \(2N\). Lemma~\ref{loc:pencil} adds just one
dimension irrespective of the parameter space.

\smallskip\noindent\emph{The projective quotient.}
The joint lattice in \S\ref{loc:scaling} has rank at least two.
By \S\ref{wild:iteration} a nonzero base function vanishing at the
original centre has nonconstant initial of scalar degree zero at
every step. Its character and that of \(h\), of scalar degree \(n_0\),
are independent. The angular field therefore has total dimension
at most \(d-1\), counting the residue transcendence degree. A Seifert
bundle adds one dimension. Thus in Theorem~\ref{ca:nonvanishing}
we need only \(P_{\rm nv}(j)\) for \(j\le d-1\), each cutoff already
allowing dimension \(j+1\) for the bundle. Use \(P_{\rm pol}(j)\) of Theorem~\ref{ca:polarized}
through \(j=d\). Corollary~\ref{loc:embedding} applies on the
original actual fibre. Only the ordinary auxiliary complement
indices for zero, reduced or standard coefficients enter the prime
bounds for projection and Theorem~\ref{main:trait}.
Propositions~\ref{main:zero-descent} and~\ref{ca:variation} start
with angular gap \(1/n_0\). For the polarization divided by \(n_0\),
\eqref{main:two-gaps} holds with \(\gamma=1/n_0^2\).
The gaps iterate at most \(d+1\) times, and Lemma~\ref{main:expansion}
permits arbitrary indices for the resulting generalized markings.
The toroidal charts and lattice determinants use the gap one on a
canonical Mori fibre. All these data depend only on \(d\).
For the joint statement take \(p_0(d)\) to be the maximum of \(P(d)\) and the finitely many
additional input bounds at these dimensions and gaps. For E separately one may use \(P_1\) in place of \(P(d)\).

\smallskip\noindent\emph{The degrees.}
Now fix \(\epsilon,I\). Theorems~\ref{loc:generic} and~\ref{ca:polarized}
allow the prime to remain fixed. Take \(0<c=c(d,\epsilon)\le1\)
rational from Theorem~\ref{main:threshold}. Let \(M\) be the least
common multiple of the denominators of \(I,c/d\), the generated degree
of Theorem~\ref{loc:generic} and the common lc complement indices for
\(I\) and \(I_0\) in Proposition~\ref{loc:ideal}, both over a point
and over a positive-dimensional base. Then
\[
                  n=2M,\qquad m=d\,\lambda(d,n)+n
\]
work. Indeed Proposition~\ref{loc:ideal} gives a monotone klt boundary
with principal adjoint multiple in degree \(n\) near the chosen fibre.
The strict minimum in \eqref{loc:strict-all} allows one average
over all centre images. Take \(\lambda(d,n)\)
from Lemma~\ref{main:principal-gap} before forming the powers in
Proposition~\ref{main:global}. Since \(n\mid\lambda(d,n)\) and
\eqref{main:global-multiple} holds, that proposition gives the global
assertion, immediate over a point. Truncation at the
\hyperref[main:setup]{statement of E} proves both assertions for
\(\Phi(R)\). None of these last choices excludes a further prime.
\end{proof}

\begin{corollary}[Local real completions as the initial hypothesis]\label{main:R}
For the local assertion of E one may replace the \(\Q\)-Cartier,
nef and discrepancy hypotheses on \(K_X+B\) by existence near the
specified fibre of \(\Delta\ge B\) with \((X,\Delta)\) \(\epsilon\)-lc
and \(K_X+\Delta\sim_{\R,Z}0\). Retain the Fano type and coefficient
hypotheses. The global assertion holds if such completions exist
locally at every closed base point, possibly varying with the point.
\end{corollary}
\begin{proof}
Work over the chosen open or the entire base respectively. On a small
\(\Q\)-factorialization put \(N=-(K_{\widetilde X}+\widetilde B)\),
with \(\widetilde B\) the strict transform. This \(\Q\)-Cartier divisor
is relatively pseudo-effective. Over the generic point it is real
linearly equivalent to the effective difference from a completion.
Extend the effective divisor and its principal identity by closure.
The error is vertical. For each negative component add a sufficient
multiple of the pullback of an effective Cartier divisor on the
quasi-projective base containing its image.

Run the \(N\)-program over the base. Each completed adjoint pulls
back crepantly to the small model and remains crepant on its open
by the relative identity. Its trace dominates the transformed boundary.
Thus the nef end \((X',B')\) satisfies Theorem~\ref{main:theorem}.
Write the output as \(j(K_{X'}+B'^+)=\divisor\psi+f'^*H\),
where \(j=n,H=0\) locally and \(j=m\) globally.
On a graph with projections \(u,v\) to \(\widetilde X,X'\),
the increment over \(\widetilde B\) prescribed by this identity
is the pushforward under \(u\) of
\[
                       u^*N-v^*N'+v^*(B'^+-B').
\]
The graph difference and last summand are effective. Push through the
small modification. The same identity gives a \(\Q\)-Cartier completed
adjoint on \(X\), klt by crepancy, without pulling back \(K_X+B\).
\end{proof}

\subsubsection{Checks on the quantifiers}

For curves there is a direct proof in every characteristic. Truncate
as in \hyperref[main:setup]{Theorem E}, let \(l\) clear the list and
take \(n=l\) if \(l\ge2\), otherwise \(n=2\).
A contraction of normal curves is finite, hence an isomorphism by
the direct image condition. Here \(n(K_X+B)\) is Cartier and locally
principal, so \(B^+=B\) works locally and for the global pullback.
On an affine curve take finite generators of \(\cO_X(-n(K_X+B))\)
and their products with affine embedding coordinates. They span
first jets everywhere. A double zero imposes two conditions and
the point varies in dimension one, so a general combination has
simple zeros and avoids \(\Supp B\). Add \(1/n\) of the section
divisor for a principal multiple. Over a point a log Fano witness
gives \(\deg K_X<0\), hence \(X=\PP^1\). Add \(n(2-\deg B)\)
distinct points outside \(\Supp B\) with coefficient \(1/n\).
This number is integral and nonnegative by nefness. The result
is klt with principal integral adjoint multiple by degree zero.

To see why \(p\mid n\) must be allowed, take any prime above the
threshold and \(2p\) distinct points of coefficient \(1/p\) on
\(\PP^1\). The pair is \(1/2\)-lc with trivial adjoint degree.
A monotone complement equals the input by degree and has index
divisible by \(p\).

The gap is also necessary. In fixed sufficiently large characteristic
take \(X_r=\PP(1,1,r)\), \(B=0\), with \(r\to\infty\) prime to \(p\).
These are klt Fano surfaces. The singular chart is the first quadrant
in \(\Z^2+\Z(1/r,1/r)\). The support function of the anticanonical
divisor is \(x+y\), equal to one on each standard ray. Thus the primitive
ray \((1/r,1/r)\) has log discrepancy \(2/r\), also obtained by
pulling back the torus log volume with a simple pole on each axis.
For a klt enlargement with \(n\)-principal adjoint this discrepancy
belongs to \(\frac1n\Z_{>0}\) and is at most \(2/r\).
Consequently \(n\ge r/2\) even over a point.
\clearpage
\section{Thresholds, fundamental groups and dlt centres}\label{rev:II7}\markright{II.7\enspace Theorems F, G and H}
We prove Theorems~\ref{BG-assertion-F}--\ref{BG-assertion-H} in the common
range of \S\ref{rev:statement2}. They use different parts of the induction.
The threshold argument also uses the local ideal calculation in
\S\ref{main:convex-section}, Lemma~\ref{main:sum}. The projective group bound uses absolute vanishing.
The dlt argument uses relative vanishing and exact restriction.

\setcounter{equation}{1}
\renewcommand{\theequation}{F.\arabic{equation}}
\renewcommand{\theHequation}{F.\arabic{equation}}
\subsection{Proof of Theorem F. \mainnameF}\label{BG-chap-acc}
\noindent
See \cite[Theorems~1.1 and 1.5]{HMXacc} for (i) and numerical global ACC
in characteristic zero, and \cite[Theorem~1.10]{Bir3} for (i) through
dimension three in \(p>5\). Compare the proposals
\cite[Theorems~1.1--1.2]{Acc3} over a fixed field in dimension three and
\cite[Theorems~6.1 and 7.1]{Wald} for rational horizontal coefficients
and marked systems. Neither is an input. To extend the rational,
relatively \(\Q\)-linearly trivial case of
\hyperref[BG-chap-complements-horizontal-coefficients-by-induction-on-total-dimension]{§I.5.1}, \hyperref[formula:B3]{(B3)},
we prove (i) in dimension \(d\) from (ii) below \(d\), then (ii) in dimension
\(d\), and finally (iii) from (i). Dimension zero is immediate.

\subsubsection{Crepant models and increasing coefficients}\label{acc:models}
Effective real Cartier divisors pull back effectively. In a fixed Cartier
expression the support and sign constraints are rational linear, so each
is a convex combination of effective rational Cartier divisors.

\begin{lemma}[A crepant model with klt floor perturbations]\label{res:f-prepare}
A quasi-projective lc pair admits a projective crepant model \(h:Y\to X\), \(\Q\)-factorial,
extracting only zero places, on which lowering all floors by any sufficiently
small positive amount gives a klt pair.
\end{lemma}
\begin{proof}
We need just the following part of
\hyperref[res:i5-dlt]{Lemma~\ref*{res:i5-dlt}} in \hyperref[BG-chap-complements-horizontal-coefficients-by-induction-on-total-dimension]{§I.5.1}.
On a projective marked blowup resolution \(u:W\to X\) write
\(\Lambda=B^{\rm str}+\sum_{E\ {\rm exceptional}}E\). Then
\[
 K_W+\Lambda=u^*(K_X+B)+R,\qquad R=\sum_E A_{X,B}(E)E\ge0.
\]
Choose \(L\) effective exceptional, positive on every exceptional prime,
with \(-L\) relatively ample, as in that construction. Allow \(L=0\)
for the identity. For small rational \(\delta>0\) take a diluted transverse
effective \(H\sim_{\Q,X}-L+\delta\lfloor\Lambda\rfloor\), using a base
twist for generation. The pair with boundary
\(\Lambda+t(H-\delta\lfloor\Lambda\rfloor)\) is klt for small \(t>0\).
Use the big-adjoint case of A over the birational base. On the strict
\(\Q\)-factorial model the transform of \(R-tL\) is relatively nef and
exceptional, hence nonpositive. Choose \(t\) so small that all positive terms
of \(R\) remain positive in \(R-tL\). Only zero places can then survive
among the exceptional primes. Pushing forward the unperturbed equality
gives \(K_Y+B_Y=h^*(K_X+B)\), with \(B_Y=\Lambda_Y\).
Deleting \(tH_Y\) from the klt output lowers exactly the floors by \(t\delta\).
Interpolation proves the assertion. In particular \(Y\) itself is klt.
\end{proof}

\begin{lemma}[Transport of a numerically trivial adjoint]\label{res:f-transport}
For a numerical lc Calabi--Yau pair over \(Z\), a birational contraction over \(Z\) is crepant and preserves relative numerical triviality whenever the transformed adjoint is real Cartier.
\end{lemma}
\begin{proof}
Let \(L_X=K_X+B\equiv_Z0\) and take a birational contraction
\(X\dashrightarrow X'\) over \(Z\) with \(L_{X'}=K_{X'}+B'\)
\(\R\)-Cartier. On a graph \(X\xleftarrow{a}W\xrightarrow{b}X'\), the
difference \(a^*L_X-b^*L_{X'}\) is \(b\)-exceptional and numerically
trivial over \(X'\). Negativity in both signs gives
\begin{equation}\label{acc:crepant}
                    a^*L_X=b^*L_{X'},\qquad L_{X'}\equiv_Z0 .
\end{equation}
For the second assertion lift a contracted curve by a multisection.
\end{proof}
\begin{lemma}[Extracting prescribed places over a numerical pair]\label{res:f-extract}
Let \(X\) be \(\Q\)-factorial of Fano type over \(Z\) and \((X,B)\) lc with \(K_X+B\equiv_Z0\). A finite set of prime orders of discrepancy in \([0,1)\) can be displayed on a crepant \(\Q\)-factorial model of Fano type over \(Z\), extracting only the absent members of the set.
\end{lemma}
\begin{proof}
For later extractions from a \(\Q\)-factorial model of Fano type over \(Z\),
mix the lc numerical pair with a small positive fraction of a relative klt log
Fano witness. Its negative adjoint becomes relatively ample. At any prescribed
finite set of places of discrepancy in \([0,1)\) the mixed discrepancies are
in \((0,1)\). Extract just the absent places by A. The crepant mixture upstairs
is effective klt with nef and big negative adjoint over \(Z\). Kodaira perturbation
and rational approximation give a log Fano witness there. Restore the original
crepant pair. This argument uses numerical triviality only.
\end{proof}

\begin{lemma}[The different with real coefficients]\label{res:f-different}
Let \((Y,S+C)\) be \(\Q\)-factorial lc, \(S\) a prime floor, and \(C=\sum b_jC_j\) with \(b_j>0\). Adjunction on \(T=S^\nu\) is lc. Where the pure different is below one, the full coefficient is given by \eqref{acc:adj}. Every \(C_j\) containing the image of the prime contributes with \(u_j>0\).
\end{lemma}
\begin{proof}
For a prime floor \(S\) on a \(\Q\)-factorial lc pair \((Y,S+C)\), the
normalized adjunction on \(T=S^\nu\) is lc. Indeed smooth restriction
of the crepant expression on a marked resolution gives sub-lc adjunction,
and the different is effective by
\hyperref[res:i3-different]{Lemma~\ref*{res:i3-different}} in \hyperref[BG-chap-complements-marked-adjunction-and-transport]{§I.3.11}.
Write \(C=\sum b_j C_j\), \(b_j>0\). At a prime of \(T\), if the pure
different has coefficient one there is no positive contribution from \(C\).
Otherwise the coefficient of the full different is
\begin{equation}\label{acc:adj}
            1-\frac{1-\sum_j u_j b_j}{m},\qquad
      m\in\Z_{>0},\quad u_j\in\Z_{\ge0},\qquad \sum_j u_j b_j\le1 .
\end{equation}
Indeed the finite subgroup of \(\Q/\Z\) generated by the marked
restrictions of the integral components and of \(K_Y+S\) has order \(m\).
By the fractional bound of
\hyperref[res:i1-markings]{marked adjunction} in \hyperref[BG-chap-trace-markings-trace-and-adjunction]{§I.1.3}
its largest fraction is the pure coefficient \(1-1/m\).
Thus \(u_j\) is \(m\) times the restriction coefficient of \(C_j\), positive
if \(C_j\) contains the image prime. Only these integral markings enter the
denominator calculation. Real coefficients then enter by linearity.
\end{proof}

\begin{lemma}[Strict increase under adjunction]\label{res:f-increase}
For a DCC set of input coefficients, \eqref{acc:adj} gives a DCC set. A sequence with a strictly increasing participating coefficient has a strictly increasing subsequence of differents. Horizontality and relative numerical triviality on the normalization pass to the Stein base.
\end{lemma}
\begin{proof}
Nonzero entries of a nonnegative DCC set have a positive minimum if
present. Every sequence has a nondecreasing subsequence. Thus
\eqref{acc:adj} of \hyperref[res:f-different]{Lemma~\ref*{res:f-different}} gives a DCC set. Counting repetitions, fix the bounded
number of summands and make them and \(m\) nondecreasing. A strictly
increasing participating coefficient gives strict increase by keeping
one copy first. For \(V\) the image of \(S\) on a base, a prime of \(T\)
dominating \(V\) dominates the finite Stein factor too. Numerical
triviality over the base restricts over this factor by projection,
regardless of separability.
\end{proof}

\subsubsection{Divisor thresholds in dimension \texorpdfstring{\(d\)}{d}}\label{acc:divisors}
\begin{proposition}[Divisor thresholds from lower-dimensional global ACC]\label{res:f-divisors}
If Theorem~\ref{BG-assertion-F}(ii) holds for every DCC coefficient set in dimensions below \(d\), then the finite divisor thresholds of Theorem~\ref{BG-assertion-F}(i) satisfy ACC in dimension \(d\), including for germs.
\end{proposition}
\begin{proof}
Assume (ii) in smaller dimensions. Suppose \(t_i>0\) is a strictly increasing
sequence in (i), fixing the dimension \(d\). Use the model of \hyperref[res:f-prepare]{Lemma~\ref*{res:f-prepare}} for
\((X_i,B_i)\). Its exceptional primes have discrepancy zero, hence order
zero on \(M_i\) since \(t_i>0\). The pullback is just the strict transform.
Thresholds are unchanged by crepancy and properness, and the only extra
boundary coefficient allowed is one. Denote these models again by \(X_i\).

A computing prime on \(X_i\) gives \(t_i=(1-b_i)/m_i\) with
\(b_i\in I\cup\{0,1\}\), \(m_i\in J\), impossible infinitely often
by taking both entries nondecreasing. Take an exceptional computing
prime \(S_i\) and put \(T_i=B_i+t_i M_i\). Since \(X_i\) is \(\Q\)-factorial klt,
\((X_i,(1-u)T_i)\) is klt with discrepancy \(u A_{X_i,0}(S_i)\in(0,1)\)
at \(S_i\) for small \(u>0\). Apply A to extract just \(S_i\)
by \(h_i:Y_i\to X_i\). On restoring \(T_i\) we get
\[
 K_{Y_i}+S_i+B_i^{\rm str}+t_i M_i^{\rm str}=h_i^*(K_{X_i}+T_i),
 \qquad M_i^{\rm str}=h_i^*M_i-c_i S_i,\quad c_i>0.
\]
Indeed \(-S_i\) is relatively ample. From a relatively ample Cartier
divisor subtract the pullback of its pushforward. Negativity and
nontriviality on contracted curves give a negative multiple of \(S_i\).
Thus \(M_i^{\rm str}\) restricts amply to the positive-dimensional generic
fibre of \(S_i\) over its image. Some intersection prime on \(S_i^\nu\)
dominates that image.

Coefficients off the floor \(S_i\) are sums \(b+t_i m\), with zeros
allowed in either term. These form a DCC set and the summand meeting
\(S_i\) from the test has \(m>0\), giving strict increase on a subsequence.
Apply \hyperref[res:f-increase]{Lemma~\ref*{res:f-increase}} to \eqref{acc:adj} at the intersection prime. The adjoint there is
numerically trivial over the Stein base, contradicting (ii) in dimension
\(d-1\). This proves (i).
\end{proof}

\begin{corollary}[Uniform rounding to an lc boundary]\label{acc:one}
For every DCC set \(I'\subset[0,1]\) there is \(0<\eta=\eta(D,I')<1\)
in the dimensions just treated such that lc of \((Y,(1-\eta)R)\)
implies lc of \((Y,R)\) for a \(\Q\)-factorial klt \(Y\) and an effective
boundary \(R\) with coefficients in \(I'\).
\end{corollary}
\begin{proof}
Otherwise thresholds for the zero boundary approach one from below,
contrary to \hyperref[res:f-divisors]{Proposition~\ref*{res:f-divisors}}.
\end{proof}

\subsubsection{Numerical global ACC in dimension \texorpdfstring{\(d\)}{d}}\label{acc:global}
Assume (ii) below \(d\), for every DCC set, and use \hyperref[res:f-divisors]{Proposition~\ref*{res:f-divisors}} in dimension \(d\). If the horizontal coefficient set were infinite, DCC would give a sequence
of primes \(P\) with coefficients strictly increasing below one.
We pass to subsequences throughout.

\begin{lemma}[The numerical calculation on a generic curve]\label{res:f-curve}
In relative dimension at most one, Theorem~\ref{BG-assertion-F}(ii) holds over the actual generic field, including when it is imperfect.
\end{lemma}
\begin{proof}
Relative dimension zero has no horizontal prime. In relative dimension one we may assume that a positive horizontal term has been selected, since otherwise the assertion is vacuous. Then
the actual generic curve \(C\) is normal projective with constants \(K=k(Z)\).
Over a smooth base open the total canonical class restricts to \(K_C\)
up to a base frame by localization of the dualizing complex. Indeed embed over that open in a projective space of relative dimension \(N\), trivialize a base canonical frame and localize \(\mathcal E xt^{N-1}\) against the ambient canonical sheaf. It gives the dualizing line of the regular curve, by \cite[Tags 0A9X and 0B6X]{Stacks}. Numerical
triviality gives degree zero there, by flat spreading of the finitely many
Cartier terms. By duality and Riemann--Roch \cite[Tag 0C19]{Stacks},
\[
        0=2h^1(C,\cO_C)-2+\sum_j b_j[\kappa(x_j):K].
\]
The sum is positive and hence equals two. The positive minimum bounds the
number of terms and their full integral degrees. Fix these, put the selected
term first and make all coefficients nondecreasing, a contradiction.
This argument works over imperfect \(K\) and starts the induction.
\end{proof}

\begin{proposition}[Reduction over a positive-dimensional base]\label{res:f-base}
Under the lower-dimensional hypothesis, (ii) holds for a klt pair on a \(\Q\)-factorial variety of Fano type over a positive-dimensional base.
\end{proposition}
\begin{proof}
Suppose there were such a sequence with \((X,B)\) klt, \(X\) \(\Q\)-factorial
of Fano type over \(Z\), and \(\dim Z>0\). For \(f:X\to Z\), shrink to
a smooth base open off the vertical boundary images and choose a prime \(L\)
there, a closed point if \(Z\) is a curve. Compute the threshold \(\tau>0\)
of \(f^*L\) over \(\eta_L\) by minimizing on a marked resolution over the
primes dominating \(L\) with positive pullback order. Shrink about \(\eta_L\)
so the threshold pair is lc and all pullback components dominate \(L\). Retain or extract
a computing prime \(S\) over \(L\) for the relatively numerically trivial pair \((X,B+\tau f^*L)\) by \hyperref[res:f-extract]{Lemma~\ref*{res:f-extract}}.
It has coefficient one in the crepant threshold boundary.

Run the program over \(Z\) for the reduced sum \(J_L\) of all the other
components over \(L\). It is available by
\hyperref[res:i2-program]{Proposition~\ref*{res:i2-program}} in \hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{§I.2.26}.
A negative ray has its contracted curves inside the support, so \(S\)
and all horizontal primes survive. Effectivity excludes a fibre type end.
The full threshold adjoint stays crepant by \hyperref[res:f-transport]{Lemma~\ref*{res:f-transport}}. At the
nef end a positive Cartier multiple of the transformed sum is generated
over the base by \cite[Theorem~1.1]{LB} with the retained klt log Fano witness. Its local sections are base functions \(a\), by restriction to the
projective generic fibre. Indeed the contraction property persists on a
common graph. For each vertical prime \(E\) above \(\eta_L\) we have
\(\operatorname{ord}_E(a)=\operatorname{ord}_E(f^*L)\operatorname{ord}_L(a)\),
where \(f\) is the current map. The sections are regular at \(\eta_L\) by their order on
\(S\), which has coefficient zero in the sum. If any component of the sum
remained over \(\eta_L\), all sections would vanish there as sections
of this multiple, a contradiction.

Consequently \(S\) supports the whole pullback near \(\eta_L\).
The transform of \(P\) meets it over \(\eta_L\) by properness.
Restricting an effective Cartier multiple of \(P\) to \(S^\nu\)
thus gives a prime dominating \(L\).
Adjunction on \(S^\nu\) gives a numerically trivial pair over its Stein
base with an increasing horizontal coefficient by \hyperref[res:f-increase]{Lemma~\ref*{res:f-increase}}.
Only the original horizontal coefficients enter the summands. The real
threshold and the fibre multiplicities have disappeared. This contradicts
the induction hypothesis.
\end{proof}

\begin{proposition}[Reduction of numerical global ACC to rank one]\label{res:f-rank}
Under the same induction hypothesis, failure of (ii) would give a sequence of projective \(\Q\)-factorial klt numerical Calabi--Yau pairs of Fano type of Picard number one, with coefficients in \(I\cup\{1\}\) and a strictly increasing marked coefficient.
\end{proposition}
\begin{proof}
Return to an arbitrary lc contraction. Prepare it by \hyperref[res:f-prepare]{Lemma~\ref*{res:f-prepare}},
then shrink to remove all vertical boundary components, including newly
extracted ones. Write \(F=\lfloor B\rfloor\) if nonzero and \(F=P\) otherwise.
In the second case \((X,B)\) is klt by preparation. For small \(u>0\)
the pair \((X,B-uF)\) is klt, and \(K_X+B-uF\equiv_Z-uF\) is not
pseudo-effective, by ample intersection on the generic fibre. Use
\hyperref[res:i2-scaling]{Proposition~\ref*{res:i2-scaling}} in \hyperref[BG-chap-geography-a-terminating-choice-of-steps]{§I.2.25}
with scaling to reach a Mori contraction \(W\to T\) over \(Z\).
The full adjoint stays crepant throughout by \eqref{acc:crepant}.
Each negative ray is positive on the transform of \(F\).

If \(F=P\), this preserves \(P\), since a contracted prime is negative
on its divisorial ray. In the floor case a meeting of \(P\) with a floor
over the generic point of \(Z\) gives the same contradiction by lower
adjunction (\hyperref[res:f-increase]{Lemma~\ref*{res:f-increase}}). Indeed \(\Q\)-factoriality gives a prime of intersection on
the normalized floor, and the coefficients on the models still belong to
\(I\cup\{1\}\). If there were infinitely many such terms, choose just one
offending model per term. Discard them once excluded. Loss of \(P\)
would force such a meeting, by a contracted curve through a general point
of \(P\) on which \(F\) is positive. At the endpoint the transform of
\(F\) is relatively ample. If it is the floor, disjointness implies that
\(P\to T\) has zero-dimensional fibres over the generic point of \(Z\).
Hence \(\dim T=d-1\) and \(P\) dominates \(T\). \hyperref[res:f-curve]{Lemma~\ref*{res:f-curve}}
over \(T\) excludes this case.

In the klt case the transform of \(P\) is relatively ample and dominates
\(T\). The lowered klt pair has relatively ample negative adjoint, so
\(W\) is of Fano type over \(T\) by rational approximation. Applying
\hyperref[res:f-base]{Proposition~\ref*{res:f-base}} over \(T\) forces \(T\) to be a point.
We are left with a projective \(\Q\)-factorial klt numerical
Calabi--Yau pair of Fano type and Picard number one.
\end{proof}

We are now in dimension \(d\ge2\). We prove the gap for every DCC set, keeping
the order of the two assertions explicit. Allow first any Picard number.
\begin{lemma}[Preserving one or two small discrepancies]\label{res:f-preserve}
In dimension \(d\ge2\) under the induction hypothesis, a sequence of projective \(\Q\)-factorial klt numerical Calabi--Yau pairs of Fano type with coefficients in a fixed DCC set and \(h=1\) or \(2\) distinct prime orders of discrepancy tending to zero yields, after passage to a subsequence, such a sequence of Picard number one. The chosen orders occur as divisors, with the same discrepancies, and their new coefficients may be included in an enlarged DCC set. Replacing these coefficients by one gives an lc pair at the endpoint.
\end{lemma}
\begin{proof}
Suppose along a sequence of projective \(\Q\)-factorial klt pairs of
Fano type with numerically trivial adjoint and coefficients in a fixed
DCC set there are \(h\in\{1,2\}\) distinct orders with positive
discrepancies \(a_j\) tending to zero simultaneously. Retain or extract
these orders \(S_j\) by \hyperref[res:f-extract]{Lemma~\ref*{res:f-extract}}. Write
\[
 B=C+\sum_{j=1}^h(1-a_j)S_j,\qquad R=C+\sum_{j=1}^h S_j .
\]
Run the program of \hyperref[BG-chap-geography-arbitrary-strict-programs-on-fano-type-models]{§I.2.26} for
\(-(K+R)\equiv-\sum_j a_j S_j\). By \eqref{acc:crepant} the unrounded
pair stays crepant. On every model its boundary
dominates \((1-\max_j a_j)R\) in the transformed notation.
All models are \(\Q\)-factorial of Fano type. Corollary~\ref{acc:one}
for the original set enlarged by one makes every rounded pair lc
for all sufficiently late terms, independently of the length of the run.
Consequently every \(S_j\) survives. Indeed a divisorial step \(g\)
removing \(S_j\) would have
\(g^*(K'+R')=K+R+cS_j\) with \(c>0\), since \(K+R\) is positive
on the ray. This would give a coefficient greater than one in the
crepant boundary from the lc output.

Intersection with an ample power now excludes nefness of the objective.
At the Mori end some \(S_j\) is horizontal by the ray degree.
Fix that label and make all \(1-a_j\) strictly increasing on a
subsequence. Together with the original coefficients they form a DCC
set. Applying \hyperref[res:f-base]{Proposition~\ref*{res:f-base}} to the unrounded pair again
forces a point as base. No passage from numerical to linear equivalence
is needed.
\end{proof}

\begin{lemma}[Exclusion of two small discrepancies]\label{res:f-two}
In the projective setting of \hyperref[res:f-preserve]{Lemma~\ref*{res:f-preserve}}, for each fixed DCC set there is a uniform \(\eta>0\) such that at most one prime order has discrepancy less than \(\eta\).
\end{lemma}
\begin{proof}
Otherwise apply \hyperref[res:f-preserve]{Lemma~\ref*{res:f-preserve}} with \(h=2\). Both primes are ample. Relabel so that \(S_1\equiv cS_2\)
with \(0<c\le1\). The boundary \(C+S_1+(1-a_2-ca_1)S_2\) is effective
for late terms, lc by rounding and numerically trivial as an adjoint.
The primes meet since \(d\ge2\). The last coefficient tends to one from
below, so take it strictly increasing. Adjunction on \(S_1^\nu\) and
\hyperref[res:f-increase]{Lemma~\ref*{res:f-increase}} contradict lower (ii). Thus for \emph{every} fixed DCC set
at most one order has discrepancy below a positive uniform constant.
\end{proof}

\begin{proposition}[A gap for numerical Calabi--Yau pairs of Fano type]\label{res:f-gap}
Under the induction hypothesis, projective \(\Q\)-factorial klt numerical Calabi--Yau pairs of Fano type in dimension \(d\ge2\) with coefficients in a fixed DCC set have a uniform positive discrepancy gap.
\end{proposition}
\begin{proof}
If the gap failed, use \hyperref[res:f-preserve]{Lemma~\ref*{res:f-preserve}} with \(h=1\) and apply \hyperref[res:f-two]{Lemma~\ref*{res:f-two}} at the rank-one endpoints,
with the set enlarged by the increasing sequence \(1-a_1\).
All other orders have a uniform gap. Removing the boundary increases
discrepancies weakly, and \(S_1\) has bare discrepancy one. Thus the
underlying varieties are uniformly \(\epsilon_0\)-lc for some
\(\epsilon_0>0\), and \(-K_W\) is ample by rank one and Fano type.
By Theorem~\ref{BG-assertion-C} they have very ample divisors \(H\)
with finitely many Hilbert polynomials. Indeed one can take finitely
many relative embeddings on a cover of the finite type parameter space
and stratify for flatness. A general complete intersection curve \(C_H\) of \(d-1\)
members lies in the smooth locus and is smooth. Its Koszul resolution
and adjunction show that the integer on the left of
\begin{equation}\label{acc:degrees}
 -K_W\cdot H^{d-1}=\sum_\ell b_\ell(B_\ell\cdot H^{d-1}),
 \qquad B=\sum_\ell b_\ell B_\ell ,
\end{equation}
takes only finitely many values. Explicitly it is
\((d-1)H^d+2\chi(\cO_{C_H})\).
All weights on the right are positive integers. The positive minimum
bounds both their sizes and their number. Fix the weights and the left
side on a subsequence and make all coefficients nondecreasing,
keeping the selected prime first. Its strict increase is impossible.
\end{proof}

\begin{theorem}[Horizontal coefficients under numerical triviality]\label{res:f-numerical}
For the lc pairs and contractions in Theorem~\ref{BG-assertion-F}(ii), with \(\operatorname{coeff}(B)\subset I\) and \(K_X+B\equiv_Z0\), all horizontal coefficients belong to a finite set \(I_0(D,I)\subset I\), uniformly in the indicated fields and primes.
\end{theorem}
\begin{proof}
Induct on \(d\), starting with \hyperref[res:f-curve]{Lemma~\ref*{res:f-curve}}. At each step \hyperref[res:f-divisors]{Proposition~\ref*{res:f-divisors}} gives (i), then \hyperref[res:f-rank]{Proposition~\ref*{res:f-rank}} reduces a failure of (ii) to rank one. By \hyperref[res:f-gap]{Proposition~\ref*{res:f-gap}} we have a uniform gap for these
rank-one klt numerical pairs. Apply Theorem~\ref{BG-assertion-C} and \eqref{acc:degrees} to them
once more. The contradiction now holds for the original increasing
coefficient of \(P\), whatever its limit. This proves (ii) and completes
the induction for (i)--(ii).
\end{proof}

\subsubsection{Weighted products of ideals}\label{acc:ideals}
Work on the crepant model of \hyperref[res:f-prepare]{Lemma~\ref*{res:f-prepare}}, pulling back the ideals. All tests
are unchanged. Choose a closed point \(y\) on the centre of a computing
order and discard ideals that are units there. 
\begin{lemma}[A simultaneous minimum for orders of one ideal]\label{res:f-minimum}
For each remaining \(\mathfrak a_j\) one can choose \(d\) nonzero elements \(g_{j\ell}\) in its
stalk such that
\begin{equation}\label{acc:minimum}
            v(\mathfrak a_j)=\min_{1\le\ell\le d}v(g_{j\ell})
\end{equation}
for all orders on the germ.
\end{lemma}
\begin{proof}
Take a finite-dimensional generating
space near \(y\). On the blowup of the ideal the invertible transform is
generated by this space. The fibre at \(y\) lies in its divisor, of
dimension at most \(d-1\). By incidence \(d\) general sections have no
common zero there, hence generate near the fibre by properness. Use the
centre on the blowup to get \eqref{acc:minimum}.
\end{proof}

\begin{proposition}[Splitting real weights into principal tests]\label{res:f-split}
For \(g_{j\ell}\) satisfying \eqref{acc:minimum} and nonnegative real \(s_j\) the lc test for \(\prod_j\mathfrak a_j^{s_j}\)
at \(y\) is equivalent to existence of real weights such that
\begin{equation}\label{acc:split}
 w_{j\ell}\ge0,\qquad \sum_\ell w_{j\ell}=s_j,\qquad
 \left(Y,B_Y+\sum_{j,\ell}w_{j\ell}\divisor(g_{j\ell})\right)
       \text{ is lc at }y .
\end{equation}
\end{proposition}
\begin{proof}
One implication follows by minima. Conversely scale the boundary and
all \(s_j\) by \(1-\delta\) for \(0<\delta<1\). The discrepancy after
the ideal tests is at least \(\delta A_{Y,0}>0\).
Approximate all scaled coefficients from below by nonnegative rationals,
with errors tending to zero as \(\delta\to0\). This preserves klt by
\(\Q\)-factoriality. By \hyperref[res:f-minimum]{Lemma~\ref*{res:f-minimum}} each ideal can be replaced
in the tests by the sum of the principal ideals \((g_{j\ell})\).
Apply Lemma~\ref{main:sum} successively to these sums, keeping all other
factors in the background product. Removing a block leaves that background
klt. A zero block needs no choice. For each fixed germ compactness of the
bounded arrays gives limiting weights as in \eqref{acc:split}, since each
valuation inequality is closed.
\end{proof}

\begin{corollary}[Total weight at a positive threshold]\label{res:f-total}
At a positive finite threshold \(t\) on the prepared germ, after discarding ideals that are units at \(y\), the remaining weights satisfy \(t\sum_jr_j\le d\).
\end{corollary}
\begin{proof}
Apply \hyperref[res:f-split]{Proposition~\ref*{res:f-split}} to the maximal ideal \(\mathfrak m_y\) itself. Each of the \(d\) nonunit
equations in \eqref{acc:split} has a prime through \(y\) of multiplicity
at least one. Each weight is at most one. At a positive finite threshold \(t\)
some ideal remains by the computing order. All lie in \(\mathfrak m_y\), so
\begin{equation}\label{acc:total}
                t\sum_j r_j\le\lct_y(Y,B_Y;\mathfrak m_y)\le d .
\end{equation}
\end{proof}

\begin{theorem}[ACC for finite weighted products of ideals]\label{res:f-ideals}
For the lc pairs and germs of Theorem~\ref{BG-assertion-F}(iii), with \(\operatorname{coeff}(B)\subset I\) and both \(I,J\) DCC, the finite thresholds for products \(\prod_{j=1}^q\mathfrak a_j^{r_j}\) of nonzero coherent ideals with \(r_j\in J\) satisfy ACC, with no prescribed bound on \(q\).
\end{theorem}
\begin{proof}
Suppose now \(t_i>0\) increase strictly. By \hyperref[res:f-total]{Corollary~\ref*{res:f-total}} and the
positive minimum of \(J\), both \(t_i\) and the number of remaining
factors are bounded. Fix \(d,q\), make each \(r_{ij}\) nondecreasing in
\(i\), and take a subsequence of the arrays in \eqref{acc:split} from \hyperref[res:f-split]{Proposition~\ref*{res:f-split}} for
\(s_{ij}=t_i r_{ij}\) with \(w_i\to w\). Set \(M_i=\sum_{j,\ell}w_{j\ell}\divisor(g_{ij\ell})\) on each germ.
The positive coefficients form a DCC set, since a bounded sum uses
boundedly many terms from the finite set of positive entries of \(w\).
For every \(0<\lambda<1\)
we have \(\lambda w\le w_i\) eventually. Thus
\(\liminf_i\lct_{y_i}(Y_i,B_{Y_i};M_i)\ge1\). By \hyperref[res:f-divisors]{Proposition~\ref*{res:f-divisors}} and \hyperref[res:f-numerical]{Theorem~\ref*{res:f-numerical}}, with
\(I\cup\{1\}\) for the backgrounds, these thresholds are eventually
at least one. Otherwise a subsequence would increase strictly to one
from below. By minima this gives lc for ideal exponents
\(\sum_\ell w_{j\ell}=\lim_i t_i r_{ij}\), strictly greater in every
block than \(t_i r_{ij}\) at each retained term. The original computing
order has positive order on at least one block, a contradiction.
\end{proof}
\begin{proof}[Conclusion of Theorem~\ref{BG-assertion-F}]
The joint induction in \hyperref[res:f-numerical]{Theorem~\ref*{res:f-numerical}} proves (i) and (ii), using (ii) only in lower dimension for the divisor step. The ideal calculation of \hyperref[res:f-ideals]{Theorem~\ref*{res:f-ideals}} gives (iii).
\end{proof}

\setcounter{equation}{1}
\renewcommand{\theequation}{G.\arabic{equation}}
\renewcommand{\theHequation}{G.\arabic{equation}}
\subsection{Proof of Theorem G. \mainnameG}\label{BG-chap-covers}
\noindent
For precedents see
\cite[Theorems~1--2]{Xu} in characteristic zero and
\cite[Theorems~A--B]{CRS} for threefolds in \(p>5\). The optional reduction to dimension three is \hyperref[res:g-low]{Lemma~\ref*{res:g-low}}. For the dependence on the germ, see \hyperref[res:g-unbounded]{Example~\ref*{res:g-unbounded}}.

\subsubsection{Divisorial comparison and the projective bound}\label{cov:comparison}
It suffices to bound the orders of finite quotients. An open normal
subgroup of maximal index is unchanged by intersection with any other,
so is trivial. Take a connected finite Galois cover with group \(G\). Normalization in
the covering field is finite by excellence and \'etale in codimension one
for covers of the regular locus. Call such maps quasi-\'etale.

\begin{lemma}[Discrepancies under a finite quasi-étale map]\label{res:g-jacobian}
Let \(g:V^\prime\to V\) be finite quasi-\'etale between normal varieties and let \(C\) be an effective boundary with \(K_V+C\) real Cartier. For the codimension-one pullback \(C^\prime\), a prime order \(w\) restricting to \(ev\) satisfies \(A_{V^\prime,C^\prime}(w)\ge eA_{V,C}(v)\). Equality holds for tame ramification with separable residue extension.
\end{lemma}
\begin{proof}
Let \(g:V'\to V\) be such a finite map of normal varieties.
Pull an effective boundary \(C\) back in codimension one to \(C'\).
In compatible top forms \(K_{V'}+C'=g^*(K_V+C)\) whenever the latter adjoint
is \(\R\)-Cartier. A prime order \(w\) upstairs restricts to \(e v\) with
\(v\) a prime order. Indeed the value group has finite index and the residue
extension is finite, so the restriction has the required residue
transcendence degree. Normalize a model displaying \(v\) in the extension.
At the resulting DVR for \(w\), let \(d_w\) be the order of the Jacobian
of this finite map. Then
\begin{equation}\label{cov:jac}
   A_{V',C'}(w)=e A_{V,C}(v)+d_w-(e-1)\ \ge\ e A_{V,C}(v).
\end{equation}
To see this, use a parameter \(t\) and lift a separating transcendence
basis of the residue field over \(k\). The wedge of their differentials
with \(dt\) is a canonical frame. Upstairs \(t=u s^e\) for a unit \(u\)
and a parameter \(s\). Thus \(dt\) is divisible by \(s^{e-1}\), even if
the residue extension is inseparable. Comparing the pulled-back adjoint
with the canonical divisor gives the displayed equality and inequality.
When \(p\nmid e\) and the residue extension is separable the leading
wedge survives, giving \(d_w=e-1\).
For a Galois extension of order prime to \(p\) both conditions hold at all
such DVRs by the degree formula \cite[Tag 09EB]{Stacks}.
\end{proof}

\begin{lemma}[Volume of a weak log Fano pair]\label{res:g-volume}
For \(\eta>0\), a projective \(\eta\)-lc weak log Fano pair
\((T,\Delta)\) of dimension \(1\le m\le D\) satisfies
\begin{equation}\label{cov:vol}
          (-(K_T+\Delta))^m\le \mathcal V(D,\eta).
\end{equation}
\end{lemma}
\begin{proof}
On a small \(\Q\)-factorialization \(T_0\) with boundary \(\Delta_0\),
take the bare ample anticanonical model \(V\) of
\hyperref[res:i4-bare]{Lemma~\ref*{res:i4-bare}} in \hyperref[BG-chap-grade-target-and-reduction-to-the-bare-ample-model]{§I.4.1}, \hyperref[formula:C1]{(C1)}.
It extracts no prime and is \(\eta\)-lc. For graph projections \(a,b\)
to \(T_0,V\), write \(a^*(-K_{T_0})=b^*(-K_V)+F\) as in \hyperref[formula:C1]{(C1)}. Thus
\[
    b^*(-K_V)-a^*(-(K_{T_0}+\Delta_0))=a^*\Delta_0-F\ge0 .
\]
Intersect with mixed powers of the two nef classes. The required upper bound
for \(V\) is proved by \hyperref[res:i4-volume]{Proposition~\ref*{res:i4-volume}} in \hyperref[BG-chap-grade-volume-by-comparison-and-projection]{§I.4.7}. On curves use degree on \(\PP^1\).
\end{proof}

\begin{proposition}[The projective degree bound before tameness]\label{res:g-projective}
For \(X\) as in Theorem~\ref{BG-assertion-G}(ii), every connected finite \'etale Galois cover of \(X_{\reg}\) has degree bounded in terms of \(D,\epsilon\).
\end{proposition}
\begin{proof}
Now take \((T,\Delta)=(X,B)\) in (ii). A point is trivial, and the
curve case follows by Riemann--Hurwitz. For \(m\ge2\) normalize the bare ample model \(V\) from the proof of \hyperref[res:g-volume]{Lemma~\ref*{res:g-volume}}
in the covering field of \(X_{\reg}\). Each prime on \(V\) is an
\(X\)-prime, so the normalization \(V'\to V\) is quasi-\'etale.
By \hyperref[res:g-jacobian]{Lemma~\ref*{res:g-jacobian}} with zero boundary it is a cover by another
\(\epsilon\)-lc Fano variety. By \hyperref[res:i4-grade]{Proposition~\ref*{res:i4-grade}} in \hyperref[BG-chap-grade-graph-orders-and-the-first-bounded-grade]{§I.4.5} there is a
birational grade \(b\le b_0(D,\epsilon)\) on \(V\).
On the normalized graph \(q:U\to V\) let \(H_f\) be the pullback from the
image of the hyperplane corresponding to a nonzero section \(f\).
The divisor
\(q^*(\operatorname{div}_V(f)-bK_V)-H_f\) is independent of \(f\)
by taking ratios. It is effective, since at each prime we may choose
\(f\) nonvanishing at the generic image in the free system and pull back
a Cartier multiple of the effective grade divisor. The two classes are
nef. Birationality and mixed intersections now give
\(1\le H_f^m\le b^m(-K_V)^m\).
Thus \hyperref[res:g-volume]{Lemma~\ref*{res:g-volume}} gives, for the original degree \(n\),
\begin{equation}\label{cov:global}
             n b_0^{-m}\le n(-K_V)^m=(-K_{V'})^m\le \mathcal V(D,\epsilon).
\end{equation}
This proves the uniform bound even before excluding wild order.
\end{proof}

\subsubsection{Descent of local covers}\label{cov:descent}
In (i) work on an affine neighbourhood with rational effective klt
\(\Theta\), by rational approximation in fixed support and Cartier
expressions for \(K_X+\Theta\) preserving the strict tests on a resolution.
\begin{lemma}[Descent to a pointed étale neighbourhood]\label{res:g-descent}
For \(x\) as in Theorem~\ref{BG-assertion-G}(i), a connected finite \'etale Galois cover of \(U_x\) descends on the inverse image of \(X_{\reg}\) to a connected cover of \(V_{\reg}\) on a pointed \'etale neighbourhood \(V\). The normalizations in the covering and intermediate fields have one point over \(x\) and remain integral over the strict henselization.
\end{lemma}
\begin{proof}
Put \(R=\cO_{X,x}^{\rm sh}\), an excellent normal local domain with residue
\(k\). A connected finite Galois cover of \(U_x\) with group \(G\) stays
connected over the inverse image of \(X_{\reg}\) by density and normality.
This inverse image is the limit of the regular opens of integral pointed
affine \'etale neighbourhoods \(V\to X\) with one \(k\)-point above \(x\).
Descend the finite \'etale algebra, action and torsor identity to one
\(V_{\reg}\) by \cite[Tag 0BTV]{Stacks}. Each component surjects, so
connectedness upstairs gives connectedness here. For the resulting
Galois field \(L/k(V)\), \(L\otimes_{k(V)}\operatorname{Frac}R\) is a
field of degree \(|G|\) by the same connectedness.

Normalize \(V\) in \(L\) and all needed intermediate fields.
These normalizations remain integral after base change to \(R\).
Indeed \(R\) is flat by
ind-\'etaleness and \(k(V)\otimes_{\cO(V)}R=\operatorname{Frac}R\)
by algebraicity, so the base changes embed in their generic fields.
These finite domains are strictly henselian local
\cite[Tag 04GH]{Stacks} with residue \(k\). The unchanged closed
fibres thus have one point already on the varieties.
\end{proof}

\subsubsection{Excluding subgroups of order \texorpdfstring{\(p\)}{p}}\label{cov:wild}
Let \(L\) be the top covering field, over the bare model of
\S\ref{cov:comparison} or the neighbourhood of \S\ref{cov:descent}.
If \(p\mid |G|\), take a subgroup \(H\subset G\) of order \(p\).
Normalize in \(L\) and \(L^H\) to obtain \(g:W'\to W\) of degree \(p\).
No quotient of \(G\) of order \(p\) is needed. The intermediate maps
are quasi-\'etale. By \hyperref[res:g-jacobian]{Lemma~\ref*{res:g-jacobian}}, \(W\) is klt with the induced
rational boundary, bare klt Fano in the projective case.

\begin{lemma}[A cyclic cover of degree \(p\) in codimension two]\label{res:g-codimtwo}
For the intermediate quasi-\'etale cover with group \(H\) of order \(p\) above, \(W^\prime\to W\) is \'etale at all points of codimension two on \(W\).
\end{lemma}
\begin{proof}
A small \(\Q\)-factorialization by Theorem~\ref{BG-assertion-A} is an isomorphism at codimension
two on \(W\). A positive-dimensional fibre would give an exceptional
divisor, and proper quasi-finiteness suffices by normality. Thus locally
\(K_W\) is \(\Q\)-Cartier and removing the boundary gives a klt surface.

Let \(A\) be this excellent two-dimensional local ring and \(B\) its
finite integral closure in the top field. Apply
\cite[Definition~6.1, Setting~7.1 and Theorem~7.14]{BMP}
to the identity of \(\Spec A\). There is a dualizing complex, the residual
characteristic is \(p>5\), the boundary is zero with standard coefficients
and the relative nef condition is automatic. Global \(+\)-regularity
gives an \(A\)-linear retraction \(B\to A\). No perfection of the residue
field at this point is required.

The retraction has the form \(\operatorname{Tr}(b\,\cdot)\) generically by
separability. At every height-one prime the trace pairing is perfect
by \'etaleness, so \(b\in B\) by normality. In particular
\(\sum_{\sigma\in H}\sigma b=1\). At a geometric point above the closed
point a nontrivial stabilizer would equal \(H\), making this sum zero.
Thus its \(p\) translates are distinct. Choose \(c\in B\) separating
them, avoiding finitely many proper linear subspaces over the infinite
field \(k\). Then \(\prod_{\sigma\in H}(z-\sigma c)\in A[z]\) is its
minimal polynomial and has unit discriminant. Hence \(A[c]\) is finite
\'etale, normal and has the full fraction field, so equals \(B\).
\end{proof}

\begin{theorem}[Exclusion of wild order by Artin--Schreier]\label{res:g-tame}
In both cases of Theorem~\ref{BG-assertion-G}, the Galois group of any connected finite \'etale Galois cover of the indicated regular open has order prime to \(p\).
\end{theorem}
\begin{proof}
If \(p\mid |G|\), take the subgroup and intermediate fields above. By \hyperref[res:g-codimtwo]{Lemma~\ref*{res:g-codimtwo}} we have an \(H\)-torsor on \(U\subset W\) with complement of codimension
at least three. Indeed the finite \'etale locus is a torsor there by the
Galois action at the generic point. By
\hyperref[res:i1-depth]{the depth induction} in \hyperref[BG-chap-depth-scope-and-induction-order]{§I.1.11}, \hyperref[formula:D1]{(D1)}
with zero Weil divisor, \(W\) is Cohen--Macaulay in dimension at least
three. In lower dimensions \(U=W\) and normality suffices. Local cohomology
with support in \(W\setminus U\) vanishes below degree three, so
\(H^i(W,\cO_W)\to H^i(U,\cO_U)\) is an isomorphism by \hyperref[res:i1-removal]{removal in depth three} for \(i=0,1\).
In the projective case \(H^0(W,\cO_W)=k\) and \(H^1(W,\cO_W)=0\)
by \hyperref[BG-assertion-D]{D} with zero divisor and boundary.
In the local case \(W\) is affine. Make the flat base change to \(R\)
of \hyperref[res:g-descent]{Lemma~\ref*{res:g-descent}}. The same cohomology assertions hold after
tensoring by flat base change \cite[Tag 02KH]{Stacks}. Now the ring of
functions is strictly henselian local and \(H^1(\cO)=0\).
The torsor remains connected, since its total space is a dense open
of the integral base change of \(W'\).

On the resulting open \(U_0\), \(F-1:a\mapsto a^p-a\) is onto on
functions by algebraic closedness or Hensel's lemma. By Artin--Schreier
and quasi-coherent comparison \(H^1_{\et}(U_0,\Z/p)\) then injects
into \(H^1(U_0,\cO)=0\), contradicting the connected torsor
\cite[Tags 0A3J, 03P2 and 03AJ]{Stacks}. This proves prime-to-\(p\)
order and, with \hyperref[res:g-projective]{Proposition~\ref*{res:g-projective}}, finishes (ii).
\end{proof}

\subsubsection{Ramification above one fixed divisor}\label{cov:local}
\begin{lemma}[Reduction to a threefold in low dimension]\label{res:g-low}
If \(\dim X\le2\), the strict local group in Theorem~\ref{BG-assertion-G}(i) is a quotient of that of a klt threefold germ.
\end{lemma}
\begin{proof}
For \(d\le2\) one can take a product with affine space to dimension three and use
\cite[Setup~1.1 and Theorem~A]{CRS} at \((x,0)\), valid for \(p>5\).
A product resolution gives klt. Projection and the zero section retract
the strict localizations and their regular opens, since regularity pulls
back and descends along the projection and \'etale localization. Use a
geometric point below and its image by the section, changing base points
on the connected opens. Thus our group is a quotient of the threefold group.
\end{proof}

We give a uniform argument as well, so no threefold input is needed.
In dimensions zero and one the regular open is the strictly henselian local
scheme itself. Let \(d=\dim X\ge2\). Fix the rational klt boundary before taking any cover.
\begin{lemma}[A fixed plt divisor for the germ]\label{res:g-fixed}
For the given germ of dimension \(d\ge2\) with rational klt boundary, there is a projective birational \(\Q\)-factorial model \(u:Y\to X\) over a neighbourhood of \(x\) with just one exceptional prime \(S\), the reduced fibre over \(x\). The pair \((Y,S+\Theta_Y)\) is plt and \(K_Y+S+\Theta_Y=u^*(K_X+\Theta)+aS\), \(a>0\). The induced pair \((S,\Delta_S)\) is klt with nef and big negative adjoint \(-aS|_S\) up to rational linear equivalence.
\end{lemma}
\begin{proof}
For \(d\ge3\) use \hyperref[res:i1-extraction]{the single-divisor extraction} of \hyperref[BG-chap-depth-a-single-plt-divisor-on-a-small-modification]{§I.1.14}, \hyperref[formula:D3]{(D3)}.
For \(d=2\) the small factorialization in A is an isomorphism since
a positive-dimensional fibre would contain a divisor. On a marked
resolution of the surface principalize the maximal ideal and perturb
its exceptional divisor exactly as in the unique-place construction of
\hyperref[BG-chap-depth-a-single-plt-divisor-on-a-small-modification]{§I.1.14}, taking \(V_0=V\). The negative of the perturbed
divisor is relatively ample, and the unique minimizing prime \(S\) lies
over \(x\), since the other ratios diverge off the ideal support. Lower
the threshold slightly, extract just \(S\) by A, restore the threshold
crepantly and remove the added strict boundary. This leaves a plt pair.
The reduced fibre is \(S\) by connectedness and \(-S\) is relatively
ample by the exceptional-divisor calculation there. Thus in either case
we obtain \(u:Y\to X\) near \(x\), \(\Q\)-factorial with one exceptional
prime \(S=(u^{-1}x)_{\rm red}\), and
\[
 (Y,S+\Theta_Y)\ \text{plt},\qquad K_Y+S+\Theta_Y
      =u^*(K_X+\Theta)+aS,\qquad a>0.
\]
Here \(-S|_S\) is nef and big. By
\hyperref[res:i1-fi]{exact restriction} \hyperref[formula:D2]{(D2)}
and adjunction, \(S\) is normal, \((S,\Delta_S)\) is klt and
\(L_S=-(K_S+\Delta_S)\sim_\Q-aS|_S\).
\end{proof}
Fix an ample Cartier divisor \(H_S\) on \(S\) and a positive integer
\(N\) with \(N(K_Y+S+\Theta_Y)\) Cartier near \(S\). Put
\[
       \alpha=L_S^{d-1}>0,\qquad \beta=(-S|_S)\cdot H_S^{d-2}>0 .
\]
On each pointed \'etale neighbourhood the closed fibre, its markings
and these constants are unchanged. We pull back the indicated Cartier
multiples without assuming \(\Q\)-factoriality ascends.

\begin{lemma}[The crepant ramification formula above the fibre]\label{res:g-pullback}
Base change the model of \hyperref[res:g-fixed]{Lemma~\ref*{res:g-fixed}} to the pointed neighbourhood \(V\) of \hyperref[res:g-descent]{Lemma~\ref*{res:g-descent}}, then normalize in the descended covering field \(L/k(V)\). The reduced inverse image \(\Sigma\) of \(S\) is rational Cartier and satisfies \eqref{cov:plt}. For the pair in \eqref{cov:plt} all orders exceptional over \(\widetilde Y\) have positive discrepancy.
\end{lemma}
\begin{proof}
Denote the base-changed extraction again by \(Y\to X\).
Normalize \(Y\) in \(L\), obtaining \(h:\widetilde Y\to Y\) and a proper
birational morphism to the normalization \(\widetilde X\) of \(X\) in \(L\).
Indeed the morphism factors through the normalization by normality, and
is projective by the graph. Only \(S\) can have divisorial ramification
on \(Y\). All primes above it have the same ramification index \(e\),
and \(h^*S=e\Sigma\) for their reduced sum. In particular \(\Sigma\)
is \(\Q\)-Cartier. Tameness from \hyperref[res:g-tame]{Theorem~\ref*{res:g-tame}} and the parameter
calculation of \eqref{cov:jac} in \hyperref[res:g-jacobian]{Lemma~\ref*{res:g-jacobian}} give
\begin{equation}\label{cov:plt}
 K_{\widetilde Y}+\Sigma+\widetilde\Theta=h^*(K_Y+S+\Theta_Y),
\end{equation}
where \(\widetilde\Theta\) is the pullback of \(\Theta_Y\) in codimension
one. Every exceptional order over \(\widetilde Y\) restricts to an
exceptional order over \(Y\), since the map is finite. Its discrepancy
is the lower one multiplied by the ramification index, hence positive.
\end{proof}

\begin{proposition}[Uniqueness of the prime above the fixed divisor]\label{res:g-unique}
In \hyperref[res:g-pullback]{Lemma~\ref*{res:g-pullback}} there is just one prime above \(S\). Its transform \(T\) on the small factorialization below is normal with klt different.
\end{proposition}
\begin{proof}
Lower \(\Sigma\) slightly to obtain a klt pair. Take a projective small
\(\Q\)-factorialization \(W\to\widetilde Y\) by A and restore the reduced
floor. The restored pair stays crepant with positive exceptional
discrepancies. Its floor supports the entire fibre over the unique point
of \(\widetilde X\) above \(x\). Indeed the pullback of a Cartier multiple
of \(S\) cuts out this support and no new prime was extracted. The fibre
is connected by proper birationality and normality.

Distinct floor components \(T_1,T_2\) are disjoint. Indeed \hyperref[res:i1-fi]{exact restriction} \hyperref[formula:D2]{(D2)}
gives normality of \(T_1\) for the pair \((W,T_1)\). Here we set the other floor
coefficients to zero on all of \(W\), using \(\Q\)-factoriality. With both
present, adjunction to \(T_1\) is klt. On a marked resolution the strict
transforms of distinct floors cannot meet, since blowing up an intersection
would give an exceptional zero place. The remaining incident coefficients
are below one, so smooth restriction gives the klt test. If \(T_2\)
met \(T_1\), take a positive restriction coefficient \(c\) of \(T_2|_{T_1}\).
By \hyperref[formula:D2]{(D2)} with the integral degree \(-T_2\), the pure different there is
at least \(\{-c\}\). The full coefficient is at least \(c+\{-c\}\ge1\),
a contradiction. Thus connectedness gives a single normal prime \(T\).
\end{proof}

\begin{lemma}[The residue degree from the volume on the floor]\label{res:g-residue}
For the unique prime of \hyperref[res:g-unique]{Proposition~\ref*{res:g-unique}}, with \(N,\alpha\) fixed on the original germ, the residue degree \(r\) satisfies \(r\alpha\le\mathcal V(D,1/N)\), also when \(p\mid N\).
\end{lemma}
\begin{proof}
Write \(\pi:T\to S\) for the proper generically finite map,
\(r=[k(T):k(S)]\), and \(\Delta_T\) for the different. Pull back
\eqref{cov:plt} to \(W\) and restrict its Cartier multiple and a
Cartier multiple of \(h^*S=e\Sigma\). This gives
\begin{equation}\label{cov:restrictions}
 N(K_T+\Delta_T)\sim\pi^*N(K_S+\Delta_S),\qquad
                 e\,T|_T\sim_\Q\pi^*(S|_S).
\end{equation}
In the first formula the left side is Cartier by marked adjunction
using local equations of the ambient multiple. This does not require
\(p\nmid N\). The klt discrepancies therefore lie in \(\frac1N\Z_{>0}\).
By projection the negative adjoint on \(T\) is nef and big with volume
\(r\alpha\), so \hyperref[res:g-volume]{Lemma~\ref*{res:g-volume}} gives \(r\alpha\le \mathcal V(D,1/N)\). When \(d=2\) the klt log Fano curve has negative adjoint of degree at most two, and \(H_S^{d-2}=1\).
\end{proof}

\begin{proposition}[The ramification index and the local degree]\label{res:g-ramification}
For the fixed data of \hyperref[res:g-fixed]{Lemma~\ref*{res:g-fixed}}, the ramification index satisfies \(e\le N!\,\beta r\). In particular all local Galois degrees are bounded in terms of the germ.
\end{proposition}
\begin{proof}
Frame \(T\) at order zero along itself. For every coefficient \(c\) of
\(T|_T\), \hyperref[res:i1-fi]{exact restriction} \hyperref[formula:D2]{(D2)} applied to \(jT\) in the induced frame gives
\(\{jc\}\le\Diff_T(0)\le\Delta_T\le1-1/N\) at that prime for all
integers \(j\). The largest fraction for a reduced denominator \(q\)
is \(1-1/q\), so \(q\le N\).
Thus \(N!\,T|_T\) is integral Weil. Intersecting with \(d-2\)
Cartier divisors has integral degree, so \eqref{cov:restrictions} and \hyperref[res:g-residue]{Lemma~\ref*{res:g-residue}} give
\[
 0<\frac1{N!}\le(-T|_T)\cdot(\pi^*H_S)^{d-2}
      =\frac{r}{e}\,\beta,\qquad
 |G|=er\le N!\,\beta\left(\frac{\mathcal V(D,1/N)}{\alpha}\right)^2 .
\]
Here the degree formula uses the unique prime above the DVR of \(S\),
unchanged at its generic point by the small modification. This uniform
bound depends only on the fixed germ.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{BG-assertion-G}]
The local bound is \hyperref[res:g-ramification]{Proposition~\ref*{res:g-ramification}} for \(d\ge2\) and is immediate in smaller dimensions. The projective bound is \hyperref[res:g-projective]{Proposition~\ref*{res:g-projective}}. The finite-quotient argument at the start of \S\ref{cov:comparison} now gives finiteness, and \hyperref[res:g-tame]{Theorem~\ref*{res:g-tame}} gives prime-to-\(p\) order.
\end{proof}
\begin{example}[Dependence of the local bound on the germ]\label{res:g-unbounded}
Dependence on the germ is necessary. For \(n>1\), \(p\nmid n\),
\(xy=z^n\) is the quotient of \(\A^2\) by \(\mu_n\) of weights \(1,-1\),
via \(x=u^n,y=v^n,z=uv\). The cover is \'etale off the origin.
Every divisorial order extends, so tame equality in \eqref{cov:jac} gives
klt downstairs, even canonical since this hypersurface is Gorenstein.
The degree \(n\) cover stays connected on the regular strict local locus.
Indeed the base-changed plane has one closed point and is regular by
ind-\'etale localization, hence a local domain. These degrees are
unbounded at fixed \(p\).
\end{example}

\setcounter{equation}{2}
\renewcommand{\theequation}{H.\arabic{equation}}
\renewcommand{\theHequation}{H.\arabic{equation}}
\subsection{Proof of Theorem H. \mainnameH}\label{BG-chap-gr}
\noindent
For terminology and the threefold results see
\cite[Definition~1(a), Theorems~3 and 19]{BKgr}. The role of the generic lc centres in \eqref{gr:both} is illustrated by \hyperref[res:h-blowup]{Example~\ref*{res:h-blowup}}.

\subsubsection{Perturbation and adjunction}\label{gr:adjunction}
\begin{lemma}[A resolution preserving the generic lc centres]\label{res:h-strata}
A quasi-projective dlt pair has a projective log resolution with divisorial exceptional locus preserving the SNC open. On any such resolution preserving the generic lc centres, the exceptional crepant coefficients are below one and the strict floor strata map onto precisely the lc centres.
\end{lemma}
\begin{proof}
A dlt pair is lc with all lc centres generically in the simple normal
crossings (SNC) open. Obtain a projective log resolution preserving that
open by applying \cite[Theorem~2.5]{LB} to the singular locus and then to
its reduced inverse image together with the strict boundary. The first
inverse image is divisorial if nonempty. The second map between smooth
varieties has divisorial exceptional locus by the Jacobian criterion
and proper birationality.

On any such log resolution preserving generic lc centres the crepant
exceptional coefficients are below one. Strict floor strata lie generically
off the exceptional divisor by SNC and map onto precisely the lc centres by
the signed SNC discrepancy test.
\end{proof}
Work on affine opens. Absorbing principal terms from the common function field, write (i) as
\begin{equation}\label{gr:eq}
                J=K_Y+\Gamma+g^*A,\qquad A\ \text{real Cartier}.
\end{equation}
\begin{lemma}[Rational approximation with fixed integral sheaves]\label{res:h-rational}
The divisor tests in Theorem~\ref{BG-assertion-H}(i)--(ii) can be reduced to rational data, retaining the given integral divisors and the strata on a resolution as in \hyperref[res:h-strata]{Lemma~\ref*{res:h-strata}}.
\end{lemma}
\begin{proof}
Fix supports and finite Cartier expressions for
\(K_X+\Delta\) and, as needed, \(A,L+\delta\). All equalities including
\eqref{gr:eq}, coefficient comparisons, floors and strict exceptional tests
on a fixed preserving resolution are rational linear conditions. A rational
point in the same face keeps \(J,L\), lc centres and sheaves unchanged.
\end{proof}

\begin{lemma}[Perturbing the marking to a klt pair]\label{res:h-majorant}
For rational data and \(0\le\delta\le\Delta\), locally there are arbitrarily small rationally principal perturbations \(\delta_t,\Delta_t\) with \(0\le\delta_t\le\Delta_t\) and \((X,\Delta_t)\) klt. If \(\lfloor\delta\rfloor=0\) one can keep \(\delta_t=\delta\).
\end{lemma}
\begin{proof}
For \(0\le\delta\le\Delta\) put \(F_1=\lfloor\delta\rfloor\) and \(F_2=F-F_1\).
Choose rational functions \(f_i\) with \(\divisor f_i=G_i-F_i\),
\(G_i\ge0\) missing the generic points of all lc centres. Indeed
\(\cO_X(F_i)\) is generated on the affine and invertible at those finitely
many points, so a general linear combination of generators works. Use \(1\)
for an empty \(F_i\). For small rational \(t>0\),
\[
  0\le\delta_t=\delta+t\divisor f_1
    \le\Delta_t=\Delta+t\divisor(f_1f_2),\qquad (X,\Delta_t)\ \text{klt}.
\]
Indeed \(\Delta_t-\delta_t=\Delta-\delta+t(G_2-F_2)\), with
\(\Delta-\delta\) strictly positive along \(F_2\). Resolve also the \(G_i\).
At each old zero place on this resolution the \(G_i\) have order zero
and \(F\) has positive order, since its centre is generically SNC.
All remaining strict tests persist.
\end{proof}
\begin{proposition}[Maximal Cohen--Macaulayness on a dlt pair]\label{res:h-depth}
If \(L\) is integral Weil and \(L+\delta\) is real Cartier for \(0\le\delta\le\Delta\), then \(\cO_X(L)\) is maximal Cohen--Macaulay. Moreover \(X\) is \(\Q\)-factorial in codimension two.
\end{proposition}
\begin{proof}
Apply \hyperref[res:h-rational]{Lemma~\ref*{res:h-rational}} and \hyperref[res:h-majorant]{Lemma~\ref*{res:h-majorant}}. Since \(L+\delta_t\) remains \(\Q\)-Cartier whenever \(L+\delta\) is, \hyperref[res:i1-depth]{the depth induction} of \hyperref[BG-chap-depth-scope-and-induction-order]{§I.1.11}, \hyperref[formula:D1]{(D1)}
proves the depth assertion in (ii) for \(\dim X\ge3\). In smaller dimensions reflexivity and normality suffice. When \(\lfloor\delta\rfloor=0\) this
gives a klt majorant of \(\delta\) itself. Also \(X\) is \(\Q\)-factorial
at codimension-two points by Theorem~\ref{BG-assertion-A} applied to \((X,\Delta_t)\), as in
\S\ref{cov:wild}.
\end{proof}

\begin{proposition}[Dlt adjunction before normality of the floor]\label{res:h-adjunction}
For rational data and a component \(S\) of \(F\), adjunction on \(T=S^\nu\) defines a dlt pair \((T,\Diff)\). At the primes of \(T\) the fractional parts of local integral Weil markings of order zero along \(S\) satisfy \eqref{gr:frac}.
\end{proposition}
\begin{proof}
For \(S\) a component of \(F\) put \(T=S^\nu\). Use a top form of order
\(-1\) along \(S\) and its residue. Restriction of a Cartier multiple
defines \((K_X+\Delta)|_T=K_T+\Diff\). At any prime \(P\) of \(T\) we are
over codimension two, where \hyperref[res:h-depth]{Proposition~\ref*{res:h-depth}} gives \(\Q\)-factoriality. For every local integral Weil \(E\) of order zero
along \(S\), \hyperref[res:i1-markings]{marked adjunction} in \hyperref[BG-chap-trace-markings-trace-and-adjunction]{§I.1.3}
and \hyperref[res:i3-different]{Lemma~\ref*{res:i3-different}} in \hyperref[BG-chap-complements-marked-adjunction-and-transport]{§I.3.11}, \hyperref[formula:B1]{(B1)}
give
\begin{equation}\label{gr:frac}
 \{(E|_T)_P\}\le\Diff_T(0)_P,\qquad
 \Diff_P=\Diff_T(0)_P+((\Delta-S)|_T)_P\ge0 .
\end{equation}
Here \(\Diff_T(0)\) is the pure different for \(K_X+S\) locally.
This uses the trace inclusion before any assertion of equality of sections.
Restrict the signed crepant expression on the preserving resolution to the
strict transform of \(S\). By residue and local equations it is crepant over
\(T\). Its incident coefficients are at most one and each floor stratum is
a strict floor stratum upstairs, hence lies generically over the SNC open.
This proves that \((T,\Diff)\) is dlt without assuming \(S\) normal.
\end{proof}

\subsubsection{Proof of log vanishing}\label{gr:proof}
\begin{theorem}[Log vanishing with a marked exceptional locus]\label{res:h-vanishing}
Keep \(J\) integral and retain the boundary and equivalence hypotheses of Theorem~\ref{BG-assertion-H}(i), but
allow any projective birational \(g\) from a smooth
\(Y\), with a reduced divisor \(R\) containing its non-isomorphism locus,
such that \(R+\Gamma\) has SNC support and \(R\) shares no component with
\(\lfloor\Gamma\rfloor\). Then \(R^i g_*\cO_Y(J)=0\) for every \(i>0\). In (i) take the reduced exceptional divisor for \(R\).\prooflater{h-vanishing}
\end{theorem}
By \hyperref[res:h-rational]{Lemma~\ref*{res:h-rational}} we may work with rational data. The same finite linear conditions preserve \(J\), the supports and the floors in this marked variant. Induct first on dimension, then on the number of components of
\(\lfloor\Gamma\rfloor\). In dimensions at most one \(g\) is an isomorphism.

\begin{lemma}[Log vanishing with empty floor]\label{res:h-empty}
Under the hypotheses of \hyperref[res:h-vanishing]{Theorem~\ref*{res:h-vanishing}} with \(\lfloor\Gamma\rfloor=0\), one has \(Rg_*\cO_Y(J)=\cO_X(K_X+\lceil A\rceil)\) in the frame of \eqref{gr:eq}.
\end{lemma}
\begin{proof}
In this case \(\lceil A\rceil=g_*J-K_X\) is also fixed by rational approximation. By \eqref{gr:eq} and integrality,
\[
   \lceil g^*A\rceil-g^*A=\Gamma,\qquad \lceil A\rceil-A=g_*\Gamma.
\]
The first correction is klt by SNC. The second has a klt majorant by
\hyperref[res:h-majorant]{Lemma~\ref*{res:h-majorant}}. On \(Y\) mark the supports of \(R,\Gamma,g^*A\)
and the inverse images of the supports of \(A\) and the chosen klt majorant.
Take a common projective resolution \(v:M\to Y\) principalizing also the ideal
of the non-isomorphism locus \(N\subset Y\) of \(g\), by
\cite[Corollary~4.12]{LB}. On the isomorphism open of \(gv\)
the induced section of \(g\) has closed dense image. Hence
\(\operatorname{Exc}(gv)=\operatorname{Exc}(v)\cup v^{-1}N\)
and the markings suffice for both morphisms.
Apply \hyperref[res:i3-rounded]{Proposition~\ref*{res:i3-rounded}} in \hyperref[BG-chap-vanishing-rounded-comparison-before-relative-vanishing]{§I.3.2}, \hyperref[formula:V1]{(V1)}
over \(Y\) and \hyperref[res:i3-ceiling]{Corollary~\ref*{res:i3-ceiling}}, the \hyperref[BG-chap-vanishing-changing-a-big-test-on-a-klt-calabiyau-boundary]{§I.3.8}
version over \(X\), to the same sheaf
\(\cO_M(K_M+\lceil(gv)^*A\rceil)\). Its derived images are
\(\cO_Y(J)\) and \(\cO_X(K_X+\lceil A\rceil)\), respectively.
Composition proves \eqref{gr:ordinary}.
\end{proof}

\begin{lemma}[Restricting the marked morphism and the degree]\label{res:h-restrict}
In the setup of \hyperref[res:h-vanishing]{Theorem~\ref*{res:h-vanishing}}, let \(S^\prime\) be a prime of \(\lfloor\Gamma\rfloor\), \(T\) the normalization of its image and \(\Psi=(\Gamma-S^\prime)|_{S^\prime}\). The morphism \(\rho:S^\prime\to T\) has the required marking with \(R|_{S^\prime}\), and \(J|_{S^\prime}\sim_{\R,\rho}K_{S^\prime}+\Psi\).
\end{lemma}
\begin{proof}
Choose \(S'\le\lfloor\Gamma\rfloor\) prime. It maps birationally to a
component \(S\) of \(F\). Put \(T=S^\nu\), \(\rho:S'\to T\) and
\(\Psi=(\Gamma-S')|_{S'}\). The morphism \(\rho\) is projective by the
graph. It is an isomorphism off \(R|_{S'}\), since there \(g\) is an
isomorphism and \(S'\) is smooth. By SNC the new marking has SNC support
and no component of \(R|_{S'}\) lies in \(\lfloor\Psi\rfloor\).
Take the top form of order \(-1\) along \(S\). The coefficient of \(A\)
there is integral by \eqref{gr:eq}. Make it zero by an integral principal
change, adjusting \(J\) by the principal changes in both frames. Now
\(J\) has order zero along \(S'\) and residue gives
\[
             J|_{S'}=K_{S'}+\Psi+\rho^*(A|_T).
\]
\end{proof}

\begin{lemma}[Domination by the different on the normalization]\label{res:h-domination}
With \(\rho,\Psi\) as in \hyperref[res:h-restrict]{Lemma~\ref*{res:h-restrict}} and the different of \hyperref[res:h-adjunction]{Proposition~\ref*{res:h-adjunction}}, one has \(\rho_*\Psi\le\Diff\).
\end{lemma}
\begin{proof}
Use the frame with \(\operatorname{ord}_S A=0\) from the proof of \hyperref[res:h-restrict]{Lemma~\ref*{res:h-restrict}}. Let \(Q\) lie above a prime \(P\) of
\(T\) with the same DVR, and write \(\alpha=\Psi_Q\). If \(\alpha=1\),
two strict floors meet generically outside \(R\). The map \(g\) is an
isomorphism there, so the two floors downstairs give \(\Diff_P=1\).
Suppose \(\alpha<1\). At the image of \(P\),
\[
       H=A+g_*\Gamma-S=g_*(J-K_Y)-S
\]
is integral Weil and \(\Q\)-Cartier. The divisor \(\Gamma-S'+g^*A\)
is integral with no \(S'\)-component. Restricting to \(S'\) gives
\(\alpha+(A|_T)_P\in\Z\). Consequently
\[
 \alpha=\big\{(-H|_T+(g_*\Gamma-S)|_T)_P\big\}
 \le\Diff_T(0)_P+((\Delta-S)|_T)_P=\Diff_P
\]
by \eqref{gr:frac} for \(-H\) and effectivity of the restricted difference.
\end{proof}
\begin{proof}[Proof of {\hyperref[res:h-vanishing]{Theorem~\ref*{res:h-vanishing}}}]\phantomsection\label{prf:h-vanishing}
By \hyperref[res:h-empty]{Lemma~\ref*{res:h-empty}} we may assume the floor is nonempty. Choose a component as in \hyperref[res:h-restrict]{Lemma~\ref*{res:h-restrict}}. Using \hyperref[res:h-adjunction]{Proposition~\ref*{res:h-adjunction}} and \hyperref[res:h-domination]{Lemma~\ref*{res:h-domination}}, apply lower-dimensional induction on \(S'\) over \(T\), then finite
pushforward to \(X\). For \(J-S'\) use induction with \(\Gamma-S'\).
The sequence
\(0\to\cO_Y(J-S')\to\cO_Y(J)\to\cO_{S'}(J|_{S'})\to0\)
proves the vanishing, hence also (i).
\end{proof}

\subsubsection{Simultaneous comparison and the centres}\label{gr:centres}
\begin{proposition}[Simultaneous comparison for reduced subboundaries]\label{res:h-comparison}
If the log resolution in Theorem~\ref{BG-assertion-H}(i) preserves the generic points of all lc centres, the two derived comparisons \eqref{gr:both} hold simultaneously for every reduced \(B\le F\), including \(B=0\).
\end{proposition}
\begin{proof}
Let \(g\) preserve generic lc centres. For reduced \(B\le F\) apply \hyperref[res:h-vanishing]{Theorem~\ref*{res:h-vanishing}}
to \(K_Y+B'\), \(\Gamma=B'\). Then \(g_*\omega_Y(B')=\cO_X(K_X+B)\).
One inclusion follows by strict transforms. Conversely for a section
\(s\) on the right pull back the effective \(\divisor s+K_X+\Delta\).
Subtracting the crepant boundary leaves integral exceptional orders
greater than \(-1\). On strict transforms use \(\divisor s+K_X+B\ge0\).

Put \(d=\dim X\) and \(M=\cO_X(-B)\), maximal Cohen--Macaulay by
\hyperref[res:h-depth]{Proposition~\ref*{res:h-depth}} with \(\delta=B\). Pullback of functions gives \(M\to Rg_*\cO_Y(-B')\).
By proper and local duality its dual with respect to \(\omega_X[d]\) is
\[
 Rg_*\omega_Y(B')[d]\ \longrightarrow\
 R\mathcal Hom_X(M,\omega_X[d])=\cO_X(K_X+B)[d].
\]
Here depth gives concentration, and the ordinary Hom is computed in
codimension one by reflexivity. This trace is the identity on the common
isomorphism open and both sheaves are the same reflexive sheaf by the
preceding calculation. Biduality proves \eqref{gr:both}
\cite[Tags 0B6X, 0B5A and 0A89]{Stacks}.
\end{proof}

\begin{lemma}[Restriction and residue on all floor intersections]\label{res:h-intersections}
On a resolution as in \hyperref[res:h-comparison]{Proposition~\ref*{res:h-comparison}}, index the strict floors by \(S_i'\). For disjoint sets \(I,J\) of indices
put \(Y_I=\bigcap_{i\in I}S_i'\), with \(Y_\varnothing=Y\), and let
\(D_J\) denote the restriction of \(\sum_{j\in J}S_j'\) to \(Y_I\).
These intersections are smooth, possibly disconnected or empty.
All higher direct images to \(X\) for both
\(\cO_{Y_I}(-D_J)\) and \(\omega_{Y_I}(D_J)\) vanish. For \(J=\varnothing\), the map from \(\cO_X\) to the direct image of \(\cO_{Y_I}\) is surjective.
\end{lemma}
\begin{proof}
For \(I=\varnothing\)
this is \hyperref[res:h-comparison]{Proposition~\ref*{res:h-comparison}}. For \(\ell\notin I\cup J\) put
\(I^+=I\cup\{\ell\}\), \(J^+=J\cup\{\ell\}\). Restriction and residue give
\[
\begin{aligned}
 0&\longrightarrow\cO_{Y_I}(-D_{J^+})
   \longrightarrow\cO_{Y_I}(-D_J)
   \longrightarrow\cO_{Y_{I^+}}(-D_J)\longrightarrow0,\\
 0&\longrightarrow\omega_{Y_I}(D_J)
   \longrightarrow\omega_{Y_I}(D_{J^+})
   \longrightarrow\omega_{Y_{I^+}}(D_J)\longrightarrow0 .
\end{aligned}
\]
The long exact sequences give the claim by induction on \(|I|\).
With \(J=\varnothing\) the first also gives successive surjections from
\(\cO_X\) onto the structure sheaf images.
\end{proof}

\begin{theorem}[Normality, depth and rationality of lc centres]\label{res:h-centres}
Every lc centre \(C\) of the dlt pair in Theorem~\ref{BG-assertion-H} is normal and Cohen--Macaulay. For every projective resolution \(h:Z\to C\), the natural map \(\cO_C\to Rh_*\cO_Z\) is an isomorphism.
\end{theorem}
\begin{proof}
By \hyperref[res:h-strata]{Lemma~\ref*{res:h-strata}}, for each component \(Z\) of \(Y_I\) the map
\(h:Z\to C\) to its reduced image is projective birational, and every
lc centre occurs.
Projection of the surjection in \hyperref[res:h-intersections]{Lemma~\ref*{res:h-intersections}} to this component has kernel the ideal of
\(C\), giving \(h_*\cO_Z=\cO_C\). Thus \(C\) is normal by integral
closedness upstairs in the common field. The two vanishings descend
by exact faithful pushforward along \(C\hookrightarrow X\).
Now \(Rh_*\cO_Z=\cO_C\) and proper duality yields
\(\omega_C^\bullet=(h_*\omega_Z)[\dim C]\), proving Cohen--Macaulayness
\cite[Tags 0AU3, 0AWS and 0AWU]{Stacks}. Resolve the graph with any other
projective resolution and apply the smooth comparison of
\hyperref[BG-chap-guide-external-results-and-their-scope]{§2.2}
to both projections.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{BG-assertion-H}]
Apply \hyperref[res:h-vanishing]{Theorem~\ref*{res:h-vanishing}} for (i). The two assertions of (ii) are \hyperref[res:h-depth]{Proposition~\ref*{res:h-depth}} and \hyperref[res:h-comparison]{Proposition~\ref*{res:h-comparison}}, respectively. Finally \hyperref[res:h-centres]{Theorem~\ref*{res:h-centres}} proves (iii).
\end{proof}
\begin{example}[Blowing up the generic point of an lc centre]\label{res:h-blowup}
Blow up the origin of \(\A^2\) with \(B=\Delta\) the two coordinate axes.
For the exceptional line \(E\),
\(\cO_Y(-B')=g^*\cO_X(-B)\otimes\cO_Y(2E)\).
Starting with \(Rg_*\cO_Y=\cO_X\), the successive quotients for \(E,2E\)
are \(\cO_E(-1),\cO_E(-2)\). Hence
\(R^1g_*\cO_Y(2E)=k_0\), the skyscraper at the origin.
This resolution satisfies (i) but misses the hypothesis of \eqref{gr:both}.
\end{example}

\headingroom{13}
\renewcommand{\refname}{References}
\phantomsection\markright{References}\label{main:bibliography}
\clearpage
\phantomsection\label{allresults}\markright{Index of results}
\addcontentsline{toc}{section}{Index of results}
\noindent{\sffamily\bfseries\LARGE\color{Ink}Index of results\par}
\smallskip
\noindent For Theorems \result{A}--\result{H}, see the \hyperref[results:index]{index of the main theorems}.
Each entry links to a statement. A letter after a number identifies a lemma attached to that result. A page link after a statement leads to its deferred proof.\par
\begingroup
\setlength{\columnsep}{6.5mm}
\setlength{\columnseprule}{.2pt}
\def\columnseprulecolor{\color{Ink!24}}
\setlength{\multicolsep}{4pt}
\fontsize{8.3}{9.58}\selectfont
\setlength{\parskip}{0pt}
\setlength{\parindent}{0pt}
\newcommand{\resultgroup}[3]{\par\addpenalty{-70}\addvspace{6pt}%
 \pdfbookmark[1]{#2. #3}{idx.#1}%
 {\raggedright\sffamily\fontsize{9.1}{10.45}\selectfont\bfseries\color{Ink}%
 \hyperref[#1]{#2\enspace #3}\par}\nobreak\vspace{2.3pt}}
\newcommand{\resultsubgroup}[1]{\par\addvspace{3pt}%
 {\sffamily\bfseries\hyperref[BG-assertion-#1]{Theorem #1}\par}\nobreak\vspace{1pt}}
\newcommand{\resultentry}[3]{\par\noindent
 \makebox[6.98em][l]{\hyperref[#2]{\textup{#1}\hfill\textbf{\ref*{#2}}}\hspace{.66em}}%
 \parbox[t]{\dimexpr\linewidth-9.13em\relax}{\raggedright
  \hyperref[#2]{\textcolor{Ink}{#3}}\strut}%
 \makebox[2.15em][r]{\pageref{#2}}\par\addvspace{0.68pt}}
\begin{multicols}{2}
\raggedcolumns
\resultgroup{rev:I1}{I.1}{Restriction, depth and the first flips}
\resultentry{Prop.}{res:i1-restriction}{Actual restriction in signed degrees}
\resultentry{Lem.}{res:i1-descent}{Numerically trivial degrees over the ray}
\resultentry{Lem.}{res:i1-cartier}{Cartier on logarithmic forms and residues}
\resultentry{Lem.}{res:i1-trace}{Trace on the two actual gradings}
\resultentry{Lem.}{res:i1-dvr}{A rounding test over a DVR}
\resultentry{Lem.}{res:i1-markings}{Marked adjunction on the normalization}
\resultentry{Lem.}{res:i1-selection}{Finiteness of the exceptional weight tests}
\resultentry{Prop.}{res:i1-candidate}{The smallest marked candidate}
\resultentry{Lem.}{res:i1-basis}{A common denominator for Frobenius bases}
\resultentry{Cor.}{res:i1-bounds}{Uniform error in the orders of the actual ideals}
\resultentry{Lem.}{res:i1-closure}{From normalized blowups to actual ideals}
\resultentry{Prop.}{res:i1-test}{A conductor criterion on the normalized blowups}
\resultentry{Lem.}{res:i1-interior}{Interior lattice points on a complete flag}
\resultentry{Lem.}{res:i1-simplex}{The simplex estimate for leading coefficients}
\resultentry{Cor.}{res:i1-scaled}{Discrepancies of the approximating orders}
\resultentry{Lem.}{res:i1-compact}{Compactness and attainment of positive defect}
\resultentry{Lem.}{res:i1-strict}{The local strict test}
\resultentry{Lem.}{res:i1-arithmetic}{One valuation and the arithmetic of all frames}
\resultentry{Lem.}{res:i1-divisorial}{Divisoriality of the selected valuation}
\resultentry{Prop.}{res:i1-nodefect}{Vanishing of divisorial defects}
\resultentry{Lem.}{res:i1-mixed}{A uniform conductor in the mixed grading}
\resultentry{Prop.}{res:i1-standard}{The standard boundary in all signed degrees}
\resultentry{Lem.}{res:i1-localtrace}{Surjectivity of trace in codimension at most two}
\resultentry{Prop.}{res:i1-conductors}{Simultaneous homogeneous conductors}
\resultentry{Prop.}{res:i1-depth}{Depth by induction on the dimension}
\resultentry{Lem.}{res:i1-puncture}{Finite length on the punctured spectrum}
\resultentry{Lem.}{res:i1-removal}{Removal of a closed set in depth three}
\resultentry{Prop.}{res:i1-fi}{Exact plt restriction and depth along the floor (FI)}
\resultentry{Prop.}{res:i1-extraction}{A single plt divisor over a closed point}
\resultentry{Lem.}{res:i1-semiample}{Semiample addition preserving precisely the lc places}
\resultentry{Lem.}{res:i1-floorvan}{Vanishing on the exceptional divisor}
\resultentry{Lem.}{res:i1-dualimages}{Two adjoint comparisons and their direct images}
\resultentry{Prop.}{res:i1-filling}{Filling the omitted locus in codimension at least three}
\resultentry{Lem.}{res:i1-spread}{Spreading equality of the high degrees}
\resultentry{Lem.}{res:i1-partial}{Exactness on the partial Proj}
\resultentry{Lem.}{res:i1-extension}{Extension before finite generation}
\resultentry{Lem.}{res:i1-length}{Finite length on the partial Proj}
\resultentry{Cor.}{res:i1-flip}{The flip of a ray negative on a floor component}
\resultgroup{rev:I2}{I.2}{From effective adjoints to Theorem A}
\resultentry{Lem.}{res:i2-negativity}{Negativity and the contracted-prime test}
\resultentry{Prop.}{res:i2-effective}{Relative models in the effective case}
\resultentry{Lem.}{res:i2-length}{Relative length of a negative extremal ray}
\resultentry{Lem.}{res:i2-ray}{Descent and discrepancy increase at an elementary step}
\resultentry{Lem.}{res:i2-reserve}{Perturbing a dlt boundary with an ample contribution}
\resultentry{Prop.}{res:i2-special}{Special termination with an ample contribution}
\resultentry{Prop.}{res:i2-extraction}{Exact extraction for a klt pair}
\resultentry{Lem.}{res:i2-stopping}{A strict nef model from a smooth SNC source}
\resultentry{Cor.}{res:i2-flip}{Flips of given klt small contractions}
\resultentry{Prop.}{res:i2-nonvanishing}{Relative nonvanishing for big boundaries (N)}
\resultentry{Lem.}{res:i2-stein}{Reduction to the arithmetic generic fibre}
\resultentry{Lem.}{res:i2-linear}{From numerical to linear effectivity}
\resultentry{Lem.}{res:i2-volume}{Volume of a difference of nef classes}
\resultentry{Lem.}{res:i2-functional}{A supporting functional for the volume}
\resultentry{Lem.}{res:i2-zero-map}{A system of degree zero and effectivity (N.1)}
\resultentry{Prop.}{res:i2-face}{Numerical effectivity inside an exposed face (N.2)}
\resultentry{Lem.}{res:i2-transverse}{Maximizing volume on transverse slices}
\resultentry{Lem.}{res:i2-movable}{Uniform comparison on the movable cone}
\resultentry{Def.}{res:i2-trace}{Trace and degree of a system of tuples}
\resultentry{Lem.}{res:i2-limit}{Limits of the fixed and moving parts}
\resultentry{Lem.}{res:i2-restriction}{Restriction of limiting slope polygons (N.3)}
\resultentry{Prop.}{res:i2-curves}{Moving curves approximating degrees and slopes}
\resultentry{Lem.}{res:i2-few}{Intermediate fields with few deformations}
\resultentry{Lem.}{res:i2-equidimensional}{Equidimensional graphs and deformation dimensions}
\resultentry{Lem.}{res:i2-pullback}{Canonical degrees and slope pullback (N.4)}
\resultentry{Lem.}{res:i2-family}{Rational curves of vanishing limiting degree}
\resultentry{Lem.}{res:i2-paths}{Generic endpoints of a path over the smaller field}
\resultentry{Lem.}{res:i2-ends}{A uniform bound for differences of endpoint traces}
\resultentry{Prop.}{res:i2-descent}{Descent of the limiting trace to a smaller field}
\resultentry{Prop.}{res:i2-decomposition}{A numerical decomposition over the last field}
\resultentry{Prop.}{res:i2-projection}{Adjoint projection with poles}
\resultentry{Def.}{res:i2-weak}{Weak mark for an adjoint}
\resultentry{Lem.}{res:i2-unique}{Nef pullbacks and uniqueness of the ample mark}
\resultentry{Prop.}{res:i2-cover}{A finite cover of the pseudo-effective locus}
\resultentry{Prop.}{res:i2-cells}{Common marks on cells and their closures}
\resultentry{Prop.}{res:i2-strict}{Finiteness of all strict marks}
\resultentry{Cor.}{res:i2-lc}{Geography with a common ample contribution}
\resultentry{Prop.}{res:i2-ring}{Finite generation of the full rounded algebras}
\resultentry{Cor.}{res:i2-projective}{Projective finite generation in the effective case}
\resultentry{Prop.}{res:i2-scaling}{Existence and termination with scaling}
\resultentry{Lem.}{res:i2-fano}{Adjoint presentations and descent of Fano type}
\resultentry{Prop.}{res:i2-cones}{Relative cones and descent on Fano type models}
\resultentry{Cor.}{res:i2-targets}{Finiteness of marked birational contractions}
\resultentry{Prop.}{res:i2-program}{Arbitrary negative programs on Fano type models}
\resultentry{Lem.}{res:i2-norepeat}{Nonrepetition in a strictly negative program}
\resultentry{Cor.}{res:i2-fano-ring}{End models and rounded rings on Fano type varieties}
\resultgroup{rev:I3}{I.3}{Relative vanishing and weak lifting}
\resultentry{Prop.}{res:i3-rounded}{Rounded comparison on a marked resolution}
\resultentry{Lem.}{res:i3-refinement}{Rounded comparison under smooth refinement}
\resultentry{Lem.}{res:i3-dual-splitting}{Splitting off the ordinary direct images}
\resultentry{Lem.}{res:i3-exceptional}{Direct images on the contracting side of each step}
\resultentry{Lem.}{res:i3-point}{A single plt floor over a closed point}
\resultentry{Lem.}{res:i3-floor}{Adjunction along the program of the point floor}
\resultentry{Lem.}{res:i3-ordered}{Transport through ties and restriction to the floor}
\resultentry{Prop.}{res:i3-nef}{Relative nef vanishing over a positive-dimensional base}
\resultentry{Prop.}{res:i3-negative}{Strictly negative relative vanishing}
\resultentry{Prop.}{res:i3-relative}{Relative vanishing for a nef and big difference}
\resultentry{Cor.}{res:i3-nonfactorial}{Relative vanishing on nonfactorial strata}
\resultentry{Cor.}{res:i3-signs}{The two absolute signs assuming absolute vanishing}
\resultentry{Prop.}{res:i3-strict}{Absolute vanishing with a non-lc completion}
\resultentry{Lem.}{res:i3-threshold}{A single threshold place with prescribed lower bounds}
\resultentry{Lem.}{res:i3-rank-one}{Negative degrees on a rank-one model with a plt floor}
\resultentry{Lem.}{res:i3-nef-absolute}{The nef endpoint with a non-lc completion}
\resultentry{Lem.}{res:i3-negative-absolute}{The negative endpoint with a non-lc completion}
\resultentry{Lem.}{res:i3-integral}{Geometric integrality of the actual generic fibre}
\resultentry{Lem.}{res:i3-multisection}{A multisection killing the derived inclusion}
\resultentry{Cor.}{res:i3-ceiling}{Ceiling comparison on a nonfactorial model}
\resultentry{Lem.}{res:i3-rounding}{Complement rounding from a principal relation}
\resultentry{Lem.}{res:i3-seeds}{Complements on curves and surfaces}
\resultentry{Lem.}{res:i3-different}{Coefficients of marked adjunction on the normalization}
\resultentry{Cor.}{res:i3-dcc}{DCC and finite seeds for the different}
\resultentry{Lem.}{res:i3-transport}{Principal transport and survival of floor components}
\resultentry{Lem.}{res:i3-extract}{Fano type and the extraction of zero places}
\resultentry{Prop.}{res:i3-offset}{Vanishing after subtracting a plt floor}
\resultentry{Lem.}{res:i3-persistence}{Persistence of a plt log Fano witness}
\resultentry{Lem.}{res:i3-wall}{Injection across a wall through offset one}
\resultentry{Prop.}{res:i3-lift}{Lifting a marked complement from the plt floor}
\resultentry{Prop.}{res:i3-centre}{Choosing a floor from an lc centre and a big divisor}
\resultentry{Prop.}{res:i3-weak}{A weak complement retaining a threshold place before C}
\resultgroup{rev:I4}{I.4}{Arithmetic boundedness and the proof of Theorem C}
\resultentry{Lem.}{res:i4-bare}{Reduction to a bare Fano model}
\resultentry{Lem.}{res:i4-pivots}{Deletion of exponents and rational realization}
\resultentry{Lem.}{res:i4-diagonal}{Trace and the actual birational grade}
\resultentry{Lem.}{res:i4-thresholds}{Thresholds and the moving component}
\resultentry{Prop.}{res:i4-scalar}{Reconstruction of the intermediate field}
\resultentry{Lem.}{res:i4-component-length}{Generic length of the contracted component}
\resultentry{Lem.}{res:i4-row-descent}{Descent of the equations of the reduced image}
\resultentry{Prop.}{res:i4-field-length}{The intermediate field and geometric multiplicity}
\resultentry{Lem.}{res:i4-taylor-poles}{A common multiplier for Taylor coefficients}
\resultentry{Lem.}{res:i4-restriction-matrix}{A common multiplier for the restriction matrix}
\resultentry{Cor.}{res:i4-row-coefficients}{A common multiplier for the powered rows}
\resultentry{Lem.}{res:i4-box}{Rank and coefficient recovery by Taylor expansion}
\resultentry{Prop.}{res:i4-intersection}{Recovering generators of the intersection}
\resultentry{Lem.}{res:i4-fixed-rank}{Intrinsic rank in fixed characteristic}
\resultentry{Lem.}{res:i4-products}{Products of a generating subspace}
\resultentry{Lem.}{res:i4-growing-rank}{Intrinsic jets in growing characteristic}
\resultentry{Cor.}{res:i4-jet-list}{One list for all intrinsic jet tests}
\resultentry{Lem.}{res:i4-regular}{Regular models and orders over the actual field}
\resultentry{Lem.}{res:i4-fractional}{Degree of the fractional discrepancy locus}
\resultentry{Lem.}{res:i4-graph}{Fixed orders on the normalized graph}
\resultentry{Prop.}{res:i4-grade}{Bounded birational grade before complements}
\resultentry{Prop.}{res:i4-weak}{A bounded principal relation before Theorem C}
\resultentry{Lem.}{res:i4-signed-trace}{Bounds for the signed crepant marking}
\resultentry{Lem.}{res:i4-log-order}{Comparison with monomial orders}
\resultentry{Lem.}{res:i4-comparison}{Uniform comparison of horizontal discrepancies}
\resultentry{Prop.}{res:i4-volume}{Bounded anticanonical volume}
\resultentry{Lem.}{res:i4-multisection}{Zero-cycles under a proper surjection}
\resultentry{Lem.}{res:i4-chains}{Closed relations for rational chains}
\resultentry{Lem.}{res:i4-incidence}{A complete family of chain-connected supports}
\resultentry{Lem.}{res:i4-saturation}{Very general fibres saturated by rational curves}
\resultentry{Lem.}{res:i4-first-step}{The first step meeting a very general fibre}
\resultentry{Lem.}{res:i4-contracted}{Curves on the contracted locus}
\resultentry{Prop.}{res:i4-absolute}{Rational chains on the absolute singular model}
\resultentry{Prop.}{res:i4-cycles}{Zero-cycles on fibres and their inverse images}
\resultentry{Lem.}{res:i4-determinant}{Divisor classes after specialization}
\resultentry{Lem.}{res:i4-fixed-transfer}{Uniform discrepancy cost of the fixed divisor}
\resultentry{Prop.}{res:i4-klt}{A klt completion of bounded principal index}
\resultentry{Prop.}{res:i4-display}{Display of the original prime orders}
\resultentry{Lem.}{res:i4-facets}{Facet tests for big classes after specialization}
\resultentry{Lem.}{res:i4-graph-sections}{Recovering the original complete system}
\resultentry{Lem.}{res:i4-product-descent}{Descent of the product polarization}
\resultentry{Prop.}{res:i4-recovery}{Stein recovery over the original field}
\resultentry{Prop.}{res:i4-point}{Bounded-degree points on actual lc primes}
\resultentry{Lem.}{res:i4-separable-trace}{Trace after separably generated extension}
\resultentry{Cor.}{res:i4-arithmetic-grade}{The arithmetic birational grade}
\resultentry{Lem.}{res:i4-arithmetic-order}{Separable descent and order before uniqueness}
\resultentry{Lem.}{res:i4-arithmetic-field}{Regularity of both scalar field extensions}
\resultentry{Prop.}{res:i4-arithmetic-system}{The scalar system over the arithmetic field}
\resultentry{Lem.}{res:i4-scale-comparison}{Horizontal comparison with the grade retained}
\resultentry{Lem.}{res:i4-absolute-jets}{From relative to absolute jets on the scalar image}
\resultentry{Lem.}{res:i4-graph-open}{Horizontal primes on the arithmetic scalar graph}
\resultentry{Prop.}{res:i4-relative-scale}{Bounded full scale in relative rank one}
\resultentry{Lem.}{res:i4-lc-display}{Displaying a coefficient-one prime over the base}
\resultentry{Prop.}{res:i4-horizontal}{Horizontal families for bare Fano models}
\resultentry{Prop.}{res:i4-rank-one}{Polarization of the rank-one generic fibre}
\resultentry{Lem.}{res:i4-witnesses}{Log Fano witnesses for the original families}
\resultentry{Prop.}{res:i4-generic}{Polarized generic fibres in arbitrary relative rank}
\resultentry{Lem.}{res:i4-arbitrary-system}{A scalar system without a rank restriction}
\resultentry{Lem.}{res:i4-arbitrary-grade}{Bounding the grade from one horizontal prime}
\resultentry{Lem.}{res:i4-fibre-degree}{Degree along the original fibres}
\resultentry{Lem.}{res:i4-scalar-generation}{Generation along the generic scalar fibre}
\resultentry{Lem.}{res:i4-scalar-tower}{Negative canonical degree in the Frobenius tower}
\resultentry{Lem.}{res:i4-scalar-cuts}{Curve degrees from base and fibre cuts}
\resultentry{Prop.}{res:i4-full-scale}{The jet bound in arbitrary relative rank}
\resultentry{Cor.}{res:i4-marked-polarization}{Recovery from bounded full scale}
\resultgroup{rev:I5}{I.5}{Bounded lc complements and the proof of Theorem B}
\resultentry{Thm.}{res:i5-horizontal}{Finiteness of horizontal coefficients}
\resultentry{Lem.}{res:i5-dlt}{A crepant dlt modification}
\resultentry{Lem.}{res:i5-reduction}{Preserving a coefficient in the Mori program}
\resultentry{Lem.}{res:i5-specialize}{Specialization over a positive-dimensional base}
\resultentry{Lem.}{res:i5-threshold}{A uniform threshold below one}
\resultentry{Lem.}{res:i5-two}{At most one small discrepancy per completion}
\resultentry{Prop.}{res:i5-gap}{A uniform gap for exceptional completions}
\resultentry{Cor.}{res:i5-positive}{Positive horizontal discrepancies}
\resultentry{Lem.}{res:i5-families}{Complements on the arithmetic families}
\resultentry{Cor.}{res:i5-exceptional}{Klt complements in the exceptional case}
\resultentry{Lem.}{res:i5-round}{Rounding to a finite coefficient set}
\resultentry{Lem.}{res:i5-floor}{Reduction to a nonempty floor}
\resultentry{Thm.}{res:i5-local}{Local complements retaining a threshold place}
\resultentry{Lem.}{res:i5-select}{A threshold place with a relative plt witness}
\resultentry{Cor.}{res:i5-prime}{Discriminant coefficients and principal indices}
\resultentry{Lem.}{res:i5-remainder}{Reduction to a single horizontal mark}
\resultentry{Lem.}{res:i5-conic}{A logarithmic generator on a marked conic}
\resultentry{Prop.}{res:i5-mori}{The reduced marking on a Mori fibre space}
\resultentry{Lem.}{res:i5-moduli}{The moduli divisor for bounded generic pairs}
\resultentry{Lem.}{res:i5-compact}{Crepant comparison on a compact parameter space}
\resultentry{Lem.}{res:i5-trait}{Threshold one at every divisorial specialization}
\resultentry{Lem.}{res:i5-scalar}{The moduli order and the rational section}
\resultentry{Lem.}{res:i5-norm}{Descent by norms at all orders}
\resultentry{Prop.}{res:i5-projection}{A relative projection inequality}
\resultentry{Lem.}{res:i5-lattice}{Relative Cartier on the direct image lattices}
\resultentry{Lem.}{res:i5-vertical}{Vertical primes in relative rank one}
\resultentry{Lem.}{res:i5-descent}{A log Fano witness with prescribed lower bound}
\resultentry{Lem.}{res:i5-perturb}{A klt perturbation on the geometric generic fibre}
\resultentry{Lem.}{res:i5-cost}{The contribution of multiple fibres}
\resultentry{Lem.}{res:i5-ample}{The ample model and its vertical primes}
\resultentry{Lem.}{res:i5-split}{Derived splitting at the canonical marking}
\resultentry{Lem.}{res:i5-binary}{A sub-lc marking on the product with a line}
\resultentry{Prop.}{res:i5-transfer}{Transfer of the principal complement}
\resultentry{Cor.}{res:i5-base}{Fano type of the Mori base}
\resultentry{Lem.}{res:i5-line}{Principal moduli for the conic case}
\resultgroup{rev:I6}{I.6}{Vanishing on a log Calabi--Yau stratum}
\resultentry{Lem.}{res:i6-transfer}{Transfer of the fixed complement to a Fano type model}
\resultentry{Lem.}{res:i6-splitting}{Uniform global F-regularity under H}
\resultentry{Lem.}{res:i6-splitting-signs}{Splitting and vanishing on a birational model}
\resultentry{Lem.}{res:i6-birational-image}{The ample image of a birational contraction}
\resultentry{Lem.}{res:i6-fixed-gap}{Extraction of a fixed bare gap}
\resultentry{Lem.}{res:i6-monomial-orders}{Stratum blowups for small discrepancies}
\resultentry{Lem.}{res:i6-natural-inclusion}{The natural inclusion across flips}
\resultentry{Prop.}{res:i6-negative}{All-degree vanishing at the negative rank-one end}
\resultentry{Prop.}{res:i6-nonbig}{Vanishing for a non-big nef Weil degree}
\resultentry{Lem.}{res:i6-prescribed-place}{Extraction and rounding at a prescribed lc place}
\resultentry{Lem.}{res:i6-offsets}{Ordered transport and the terminal offset}
\resultentry{Lem.}{res:i6-initial-test}{Relative bigness at the exceptional initial test}
\resultentry{Lem.}{res:i6-dlt}{A dlt modification retaining the displayed zeros}
\resultentry{Lem.}{res:i6-support}{The support image and the single order test}
\resultentry{Lem.}{res:i6-perturbation}{Separating the active orders by an ample perturbation}
\resultentry{Lem.}{res:i6-nef-interval}{One-sided nefness on the dlt modifications}
\resultentry{Lem.}{res:i6-filtration}{The decreasing filtration of ordinary images}
\resultentry{Prop.}{res:i6-residue}{The integral quotient on the selected stratum}
\resultentry{Prop.}{res:i6-height}{A bounded presentation retaining the generic tensor}
\resultentry{Lem.}{res:i6-finite-covers}{Finite normalizations with bounded branch degree}
\resultentry{Prop.}{res:i6-trace-tests}{Global trace and traces with a moving divisor}
\resultentry{Lem.}{res:i6-local-trace}{Uniform local trace for bounded geometric klt pairs}
\resultentry{Lem.}{res:i6-slicing}{The effective boundary on a normalized curve slice}
\resultentry{Lem.}{res:i6-lattices}{Bounds for the section lattices on the curve}
\resultentry{Lem.}{res:i6-curve-coordinates}{Heights of multiplication and tensor coordinates}
\resultentry{Lem.}{res:i6-stabilizer}{Finite stabilizers of the polarized tensor}
\resultentry{Lem.}{res:i6-orbit}{Orbit equations and a bounded splitting field}
\resultentry{Lem.}{res:i6-branch-height}{Branch degree and heights of changes of frame}
\resultentry{Cor.}{res:i6-klt-display}{Bounded display at positive log weights}
\resultentry{Prop.}{res:i6-bounded-vanishing}{Vanishing on a bounded marked klt target}
\resultentry{Lem.}{res:i6-prepare}{Ceiling cohomology on a crepant dlt modification}
\resultentry{Lem.}{res:i6-ordered-walls}{Ordered walls with a single jumping prime}
\resultentry{Lem.}{res:i6-big-jump}{The two ordinary images at an interior jump}
\resultentry{Lem.}{res:i6-ascending}{One-sided nefness for the ascending filtration}
\resultentry{Lem.}{res:i6-endpoint}{The preceding degree at the first non-big wall}
\resultentry{Lem.}{res:i6-pullback}{Descent of the rounded endpoint degree}
\resultentry{Lem.}{res:i6-fraction}{Transport and descent of the prescribed fraction}
\resultentry{Lem.}{res:i6-product-orders}{Zero orders and rounding on the product with a line}
\resultentry{Claim}{res:i6-horizontal-threshold}{Equality of attained thresholds after residue}
\resultentry{Prop.}{res:i6-selected-height}{A bounded presentation from selected vertical tests}
\resultentry{Lem.}{res:i6-zero-orders}{Successive extraction of prescribed zero orders}
\resultentry{Lem.}{res:i6-graph}{Dominating a prescribed model after changing the base}
\resultentry{Lem.}{res:i6-fixed-divisor}{A coefficient estimate for fixed divisors on a graph}
\resultentry{Lem.}{res:i6-residue-constants}{Constants of a prime on a bounded presentation}
\resultentry{Prop.}{res:i6-prescribed-branch}{The attained threshold on a prescribed branch}
\resultentry{Lem.}{res:i6-transverse}{Transverse orders and horizontality of residue zeros}
\resultgroup{rev:I7}{I.7}{Marked models over the generic field}
\resultentry{Lem.}{res:i7-displayed}{Recovery of an ample model by prime tests}
\resultentry{Lem.}{res:i7-vertex}{Specialization of the vertex comparisons}
\resultentry{Prop.}{res:i7-polarization}{A uniform very ample multiple on the base}
\resultentry{Lem.}{res:i7-absolute-model}{A small factorialization of the good model}
\resultentry{Prop.}{res:i7-relative-klt}{Relative good models for complex klt pairs}
\resultentry{Cor.}{res:i7-klt-cells}{Finite weak cells without boundary bigness}
\resultentry{Prop.}{res:i7-signed}{Bounded ample images from signed supports}
\resultentry{Lem.}{res:i7-ns}{Generators of the Néron--Severi group}
\resultentry{Lem.}{res:i7-vertical}{Extending a horizontal majorant to all primes}
\resultentry{Prop.}{res:i7-lists}{Recovery of models and generated classes over a field}
\resultentry{Lem.}{res:i7-order-display}{Displaying all orders of log discrepancy at most one}
\resultentry{Lem.}{res:i7-order-recovery}{Recovery of the model over the splitting field}
\resultentry{Lem.}{res:i7-descent}{Descent of the polarization and marked graphs}
\resultentry{Lem.}{res:i7-rigid}{Horizontal supports by rigidity on a marked prime}
\resultentry{Prop.}{res:i7-pole-model}{An ample model retaining a minimizing lc place}
\resultentry{Lem.}{res:i7-poles}{Pole comparison and the horizontal discrepancy gap}
\resultentry{Cor.}{res:i7-bare-fibre}{Bounded generic model and base thresholds}
\resultentry{Lem.}{res:i7-original-primes}{The discrepancy alternatives for original primes}
\resultentry{Prop.}{res:i7-lc-cells}{Finite weak cells for lc adjoints over a base}
\resultentry{Lem.}{res:i7-numerical-push}{Numerical pushforward over the base}
\resultentry{Lem.}{res:i7-relative-good}{A relative good model from the Stein fibre}
\resultentry{Lem.}{res:i7-lc-scaling}{A strict semiample model without extractions}
\resultentry{Lem.}{res:i7-lc-step}{Strict increase over the inverse exceptional locus}
\resultentry{Lem.}{res:i7-lc-nearby}{Persistence of log canonicity on the central model}
\resultentry{Lem.}{res:i7-lc-facet}{Joining the descent polytope to the facet cells}
\resultentry{Prop.}{res:i7-lc-spread}{Specialization of lc cells and their ample images}
\resultentry{Prop.}{res:i7-retention}{Equality at prescribed coefficient-one primes}
\resultentry{Lem.}{res:i7-floor-separation}{Perturbation separating the prescribed floors}
\resultentry{Lem.}{res:i7-floor-limit}{The limiting degree on one Stein target}
\resultentry{Lem.}{res:i7-restriction}{Restriction of a comparison to a retained floor}
\resultentry{Prop.}{res:i7-klt-equality}{Exact recovery of a semiample degree in the klt case}
\resultentry{Cor.}{res:i7-rounded-vanishing}{Vanishing for the rounded degree on the Stein image}
\resultentry{Lem.}{res:i7-klt-base}{A bounded klt boundary dominating the discriminant}
\resultentry{Prop.}{res:i7-picard}{Néron--Severi kernel and cohomology restriction}
\resultentry{Lem.}{res:i7-bad-primes}{Exceptionality of the full pullback over the model}
\resultentry{Lem.}{res:i7-klt-image}{An effective klt trace dominating the base trace}
\resultentry{Lem.}{res:i7-base-field}{A semiample trace and inclusion of base fields}
\resultentry{Lem.}{res:i7-cohomology-zero}{Cohomology restriction in characteristic zero}
\resultentry{Lem.}{res:i7-cohomology-tests}{Joint restriction to finitely many smooth fibres}
\resultentry{Lem.}{res:i7-kernel-test}{A single test fibre for the rational kernel}
\resultentry{Lem.}{res:i7-picard-lifting}{Picard lifting on the test fibres}
\resultentry{Lem.}{res:i7-kernel-lifting}{Lifting kernel classes by joint obstruction tests}
\resultentry{Prop.}{res:i7-picard-floors}{Picard restriction with finitely many zero places}
\resultentry{Prop.}{res:i7-translation}{Bounded horizontal supports after translation}
\resultentry{Lem.}{res:i7-isogeny}{The marking-preserving action and Picard isogeny}
\resultentry{Lem.}{res:i7-images}{Translation images of generated line bundles}
\resultentry{Lem.}{res:i7-norms}{Reference lines and bounded norm sections}
\resultentry{Lem.}{res:i7-rational-translation}{Descent of the translation in rational classes}
\resultentry{Lem.}{res:i7-translation-span}{Bounded generators modulo a divisible subgroup}
\resultentry{Lem.}{res:i7-translation-cube}{Reduction to finitely many translated sums}
\resultentry{Cor.}{res:i7-twisted}{Translation of an effective class with a twist}
\resultentry{Lem.}{res:i7-open}{The regular open and unmarked primes on a floor}
\resultentry{Prop.}{res:i7-generic}{A comparison over the actual generic field}
\resultentry{Prop.}{res:i7-constants}{Generic restriction and the field of constants}
\resultentry{Prop.}{res:i7-absolute}{Absolute recovery over a bounded base}
\resultentry{Lem.}{res:i7-normalization}{The normalized base of constants}
\resultentry{Prop.}{res:i7-intermediate}{Height bounds over a finitely generated field}
\resultgroup{rev:I8}{I.8}{Comparisons over successive bases}
\resultentry{Lem.}{res:i8-generic-open}{An open immersion at all active centres}
\resultentry{Lem.}{res:i8-small-prime}{A bounded small model of the chosen prime}
\resultentry{Lem.}{res:i8-extend-resolution}{Extension of the prescribed generic resolution}
\resultentry{Prop.}{res:i8-active-orders}{Bounded display of the nonzero quotients}
\resultentry{Prop.}{res:i8-perturbed-comparison}{Generic comparison for the perturbed degree}
\resultentry{Lem.}{res:i8-extra-orders}{Enlarging the bare list by specified zero orders}
\resultentry{Lem.}{res:i8-retain-prime}{An upper comparison retaining the chosen prime}
\resultentry{Prop.}{res:i8-entry-dimension}{The dimension needed for good models}
\resultentry{Prop.}{res:i8-minimal-order}{Ordinary completion and reduction of the base}
\resultentry{Lem.}{res:i8-horizontal-gap}{A bare gap and a free multiple on the generic fibre}
\resultentry{Prop.}{res:i8-descend-base}{Attainment and the hypotheses on the smaller base}
\resultentry{Prop.}{res:i8-adjunction}{Adjunction with an algebraically trivial twist}
\resultentry{Lem.}{res:i8-branch}{Attainment on each branch after base reduction}
\resultentry{Lem.}{res:i8-cover}{The finite normalization and its cohomology}
\resultentry{Lem.}{res:i8-display}{Bounded display away from the selected divisor}
\resultentry{Lem.}{res:i8-effective-model}{An effective model with all generic primes displayed}
\resultentry{Lem.}{res:i8-picard-kernel}{The restriction kernel for intersecting floors}
\resultentry{Lem.}{res:i8-translation}{Translation and descent of the residual twist}
\resultentry{Prop.}{res:i8-change-base}{Comparison over the smaller base}
\resultentry{Prop.}{res:i8-tight-primes}{Preservation of equality at fractional primes}
\resultentry{Prop.}{res:i8-stopping}{A horizontal zero or an exact absolute comparison}
\resultentry{Prop.}{res:i8-weighted-entry}{Branch and rounding tests at entry}
\resultentry{Prop.}{res:i8-small-open}{Uniform small ample models on varying opens}
\resultentry{Lem.}{res:i8-cartier-locus}{Detecting rational Cartierness in bounded families}
\resultentry{Lem.}{res:i8-spread-open}{A bounded open containing every admissible open}
\resultentry{Lem.}{res:i8-witness}{A klt witness on the generic base}
\resultentry{Lem.}{res:i8-spread-model}{Spreading the small ample model}
\resultentry{Lem.}{res:i8-generation}{Uniform generation in all residue classes}
\resultentry{Prop.}{res:i8-signed-open}{Small ample models over the actual generic field}
\resultentry{Prop.}{res:i8-endpoint}{Absolute comparison on the base of a contraction}
\resultentry{Lem.}{res:i8-stein}{The Stein field and the degree in its given frame}
\resultentry{Lem.}{res:i8-marking}{An ordinary marking preserving the zero places}
\resultentry{Prop.}{res:i8-rounded-base}{The rounded base without a bounded comparison}
\resultgroup{rev:I9}{I.9}{Filtrations and the proof of Theorem D}
\resultentry{Prop.}{res:i9-absolute}{Vanishing with one bounded comparison}
\resultentry{Lem.}{res:i9-weights}{Weights allowing only one prime to jump}
\resultentry{Lem.}{res:i9-jump}{Two semiample degrees at a positive jump}
\resultentry{Lem.}{res:i9-images}{Two Stein images over the support open}
\resultentry{Lem.}{res:i9-generic-open}{Horizontal zero orders on the common open}
\resultentry{Lem.}{res:i9-generic-images}{Identification of the generic Stein images}
\resultentry{Lem.}{res:i9-extension}{A bounded extension of the small ample model}
\resultentry{Prop.}{res:i9-saturation}{Saturation with an algebraically trivial twist}
\resultentry{Cor.}{res:i9-direction}{Extension of a small ample direction}
\resultentry{Lem.}{res:i9-filtration}{Ascending filtration at a birational jump}
\resultentry{Prop.}{res:i9-restriction}{Restriction of the successive quotients}
\resultentry{Lem.}{res:i9-endpoint}{The surviving floor at the first non-big support}
\resultentry{Lem.}{res:i9-absolute-descent}{A lower-dimensional test at the absolute endpoint}
\resultentry{Lem.}{res:i9-interior-display}{Horizontal display before localization}
\resultentry{Prop.}{res:i9-interior}{Restriction over the same auxiliary base}
\resultentry{Lem.}{res:i9-twist}{Descent of the algebraically trivial twist}
\resultentry{Lem.}{res:i9-multiplicity}{Denominators of the unshifted fraction}
\resultentry{Lem.}{res:i9-discriminant}{The traces of the discriminant at the endpoint}
\resultentry{Lem.}{res:i9-norm}{The residue norm in relative dimension one}
\resultentry{Prop.}{res:i9-marking}{A principal marking in smaller dimension}
\resultentry{Lem.}{res:i9-branches}{Attainment on every prescribed branch}
\resultentry{Lem.}{res:i9-aux-model}{An effective model over the auxiliary base}
\resultentry{Lem.}{res:i9-rounding}{Rounded adjoints on the smaller model}
\resultentry{Prop.}{res:i9-generic-endpoint}{Descent of the generic endpoint test}
\resultentry{Prop.}{res:i9-vanishing}{The implication for absolute vanishing}
\resultentry{Prop.}{res:i9-auxiliary}{Vanishing with an auxiliary base}
\resultentry{Lem.}{res:i9-start}{Choice of a horizontal floor or absolute comparison}
\resultentry{Lem.}{res:i9-propagation}{Vanishing across generic birational jumps}
\resultentry{Cor.}{res:i9-signs}{The two absolute vanishing ranges}
\resultentry{Lem.}{res:i9-uniform}{A cutoff depending only on total dimension}
\resultgroup{rev:II1}{II.1}{Arithmetic linear systems and generation on the generic fibre}
\resultentry{Lem.}{main:jets}{Jet order and excess over a monomial order}
\resultentry{Lem.}{main:excess}{Degree bounds for marked and monomial orders}
\resultentry{Lem.}{main:bounded-presentation}{Bounded regular models over the actual field}
\resultentry{Lem.}{main:graph}{Orders of the fixed divisor on the graph}
\resultentry{Thm.}{main:scale}{Birational grades from a principal lc marking}
\resultentry{Lem.}{res:s1-trace}{Cartier trace after scalar extension}
\resultentry{Lem.}{res:s1-pivots}{Diagonal pivots and a birational grade}
\resultentry{Lem.}{res:s1-moving}{The moving component of bounded degree}
\resultentry{Lem.}{res:s1-field}{The scalar field and geometric generic length}
\resultentry{Lem.}{res:s1-multiplier}{Simultaneous restriction and generators of the field}
\resultentry{Lem.}{res:s1-jets}{Jets on the absolute scalar image}
\resultentry{Lem.}{res:s1-signed}{A signed model and bounds for horizontal orders}
\resultentry{Lem.}{res:s1-comparison}{Comparison of bare discrepancies}
\resultentry{Lem.}{res:s1-tower}{Mixed degree on the scalar tower}
\resultentry{Thm.}{loc:generic}{Uniform generation on the generic fibre}
\resultentry{Prop.}{loc:volume}{Volume, birationality and anticanonical generation}
\resultentry{Lem.}{res:s1-bare}{The bare ample model and the two markings}
\resultentry{Lem.}{res:s1-exceptional}{Exceptional support on the signed model}
\resultentry{Lem.}{res:s1-display}{A klt completion displaying the original primes}
\resultentry{Lem.}{res:s1-marking}{A big klt boundary and the allowed poles}
\resultentry{Lem.}{res:s1-limit}{Regularity and dimension at the limit}
\resultentry{Lem.}{res:s1-graph}{Transfer of the generated divisor and pole bounds}
\resultentry{Cor.}{loc:embedding}{A bounded anticanonical embedding}
\resultentry{Thm.}{ca:polarized}{Birationality of nef and big polarizations}
\resultgroup{rev:II2}{II.2}{Discrepancies over a base}
\resultentry{Lem.}{main:dilution}{Dilution}
\resultentry{Lem.}{main:mixing}{Uniform mixture}
\resultentry{Prop.}{main:upper}{Upper discrepancy bounds on the base}
\resultentry{Lem.}{ca:retain}{Extraction and retention of a prescribed zero place}
\resultentry{Lem.}{ca:trait-model}{A model for minimizing primes over a trait}
\resultentry{Lem.}{ca:arithmetic}{Arithmetic bounds on a canonical generic fibre}
\resultentry{Prop.}{ca:one-step}{Cones of orders with uniform Lipschitz bounds}
\resultentry{Lem.}{ca:integer}{Integral approximation in a rational cone}
\resultentry{Cor.}{ca:one-step-gap}{A uniform gap over one base order}
\resultentry{Prop.}{main:projection}{Projection through a rank-one Mori step}
\resultentry{Lem.}{res:s2-mori}{The generic fibre and the vertical primes}
\resultentry{Lem.}{res:s2-psef}{Projection with the multiplicity correction}
\resultentry{Ex.}{ex:wild-correction}{A sharp wild correction}
\resultentry{Lem.}{res:s2-birational}{Lifting a change of base by sections}
\resultentry{Cor.}{main:family}{Projection of a monotone family}
\resultentry{Thm.}{main:trait}{Lifting prime orders with controlled excess}
\resultentry{Lem.}{res:s2-excess}{One-step excess and comparable lifts}
\resultentry{Lem.}{res:s2-phase}{A uniform multiplier for the signed residue}
\resultentry{Lem.}{res:s2-sharp}{Sharpness on a toric contraction}
\resultentry{Lem.}{main:display}{Displaying chosen covering primes}
\resultentry{Cor.}{main:vertical-change}{Changing one vertical prime}
\resultentry{Lem.}{main:zero-step}{Descent of selected zero orders in one step}
\resultentry{Prop.}{main:zero-descent}{Descent of zero orders under a contraction}
\resultentry{Prop.}{ca:variation}{First variation at a zero of the discriminant}
\resultentry{Lem.}{ca:chamber}{A lower bound in a small chamber}
\resultentry{Lem.}{main:one-direction}{One marking for all selected orders}
\resultgroup{rev:II3}{II.3}{Fields of sections and orders of rational functions}
\resultentry{Thm.}{ca:two-sided}{Persistence of klt on bounded parameter intervals}
\resultentry{Lem.}{res:s3-vertical}{Positivity of small vertical thresholds}
\resultentry{Lem.}{res:s3-seifert}{Prime orders on the compactified Seifert bundle}
\resultentry{Lem.}{res:s3-witness}{A log Fano witness after scaling the divisor}
\resultentry{Prop.}{ca:high-index}{The divisor at infinity at unbounded index}
\resultentry{Prop.}{ca:torsion}{A torsion bound from signed residues}
\resultentry{Ex.}{ca:strict-sign}{Why the lower sign is strict}
\resultentry{Thm.}{ca:nonvanishing}{Sections in bounded degree from signed residues}
\resultentry{Lem.}{ca:shrinking}{Shrinking on an actual generic fibre}
\resultentry{Lem.}{res:s3-nv-scale}{Decay of the pseudo-effective threshold}
\resultentry{Lem.}{res:s3-nv-horizontal}{The discrepancy gap and the horizontal zero section}
\resultentry{Lem.}{res:s3-nv-mori}{Exclusion of a Mori output by the index obstruction}
\resultentry{Lem.}{res:s3-nv-descent}{Principalization and descent of the signed tests}
\resultentry{Prop.}{main:cutoff}{A cutoff for the field generated by sections}
\resultentry{Lem.}{res:s3-cutoff-display}{Displaying the small thresholds on the base}
\resultentry{Lem.}{res:s3-cutoff-round}{Preserving a bare gap after rounding}
\resultentry{Lem.}{res:s3-prescribed}{A lift and a section for a prescribed zero order}
\resultentry{Lem.}{main:expansion}{Expansion at a zero order on the base}
\resultentry{Prop.}{main:saturation}{Stabilization of the fields of sections}
\resultentry{Prop.}{ca:phase}{A uniform bound for phases at floor orders}
\resultentry{Lem.}{res:s3-endpoint}{The threshold at a failing endpoint}
\resultentry{Lem.}{res:s3-residual}{Rounding a signed residue to obtain a large index}
\resultentry{Lem.}{res:s3-principal}{Principalization on the actual cutoff fibre}
\resultentry{Lem.}{wild:interior}{Interior exponents in a graded linear series}
\resultentry{Prop.}{wild:counts}{Simultaneous counts}
\resultgroup{rev:II4}{II.4}{Local systems, valuation ideals and degenerations}
\resultentry{Lem.}{main:principal-gap}{A principal perturbation or a zero place}
\resultentry{Lem.}{loc:pencil}{Openness of the lc and klt tests in a linear system}
\resultentry{Lem.}{main:average}{Averaging and the common zero places}
\resultentry{Thm.}{rel:preserve}{Bounded lc complements preserving all zero places}
\resultentry{Lem.}{loc:gaussian}{Log discrepancies of Gaussian extensions}
\resultentry{Prop.}{loc:cone}{A graded Gorenstein germ from failure of the bound}
\resultentry{Lem.}{main:sum}{Splitting a power of a sum of ideals}
\resultentry{Prop.}{main:convex}{Simultaneous domination}
\resultentry{Prop.}{wild:depth}{Finite generation and depth of the valuation algebra}
\resultentry{Lem.}{res:s4-rounding}{A log Fano boundary for both rounding errors}
\resultentry{Lem.}{wild:finite-support}{Positive weights exposing a prescribed order}
\resultentry{Thm.}{wild:exposed}{Degeneration at an exposed face}
\resultentry{Lem.}{res:s4-simplex}{An lc product isolating one simplex}
\resultentry{Lem.}{res:s4-chart}{The chart primes and the deepest residue field}
\resultentry{Lem.}{res:s4-defect}{Discrepancies and zero centres in the algebra}
\resultentry{Lem.}{res:s4-adjunction}{Lifting prime orders from a Cartier divisor}
\resultentry{Lem.}{res:s4-cuts}{Normality of the successive intersections}
\resultentry{Lem.}{res:s4-iteration}{The scalar grading and the next germ}
\resultentry{Prop.}{loc:sign-transfer}{Transfer of sign tests to the initial algebra}
\resultentry{Lem.}{res:s4-transfer}{Log canonicity for ideals with tied generators}
\resultentry{Prop.}{loc:compression}{Composition of two graded degenerations}
\resultentry{Lem.}{res:s4-compression}{Real weights preserving a joint initial ideal}
\resultentry{Thm.}{loc:minimum}{The unique minimizer and the comparison on its cone}
\resultentry{Lem.}{res:s4-volume}{Volume and its one-sided derivative}
\resultentry{Lem.}{res:s4-minimum}{Boundary divergence and uniqueness of the minimum}
\resultentry{Cor.}{loc:gap}{Continuity and stability of the minimizer}
\resultentry{Lem.}{res:s4-support}{Finite tests at the exact minimizer}
\resultentry{Lem.}{res:s4-direction}{Lifting a prime lc order to a direction}
\resultentry{Lem.}{res:s4-character}{The canonical character under a prior torus}
\resultentry{Ex.}{ex:nonnormal-initial}{A nonnormal initial ring at an lc place}
\resultentry{Ex.}{ex:sharp-comparison}{The sharp comparison under a change of weights}
\resultgroup{rev:II5}{II.5}{The projective quotient and the character lattice}
\resultentry{Prop.}{wild:angular}{Angular field and polarization}
\resultentry{Lem.}{res:s5-prime-lift}{A minimizing Gauss lift of a prime on a ray model}
\resultentry{Prop.}{wild:interval}{A nonzero section from an interval of weights}
\resultentry{Lem.}{res:s5-interval-comparison}{A semiample degree between two character divisors}
\resultentry{Cor.}{wild:regularization}{Regularizing both signs of a character}
\resultentry{Cor.}{wild:character-count}{A simultaneous upper bound on weight spaces}
\resultentry{Cor.}{wild:tilt}{A character of controlled cost after tilting}
\resultentry{Thm.}{loc:bare-threshold}{Bare birational threshold}
\resultentry{Lem.}{res:s5-scalar}{The scalar kernel and the two terminal cases}
\resultentry{Lem.}{res:s5-products}{Growth of product spaces over the residue field}
\resultentry{Lem.}{res:s5-volume}{Volume comparison at a common equation value}
\resultentry{Lem.}{res:s5-balance}{Balance on the cone of an exact minimizer}
\resultentry{Lem.}{res:s5-refinement}{Rank refinement for the angular order estimate}
\resultentry{Lem.}{res:s5-ties}{Exact preliminary tests and independence under ties}
\resultentry{Lem.}{res:s5-count}{A uniform count in one scalar degree}
\resultentry{Lem.}{res:s5-rows}{Full limiting span after finitely many rows}
\resultentry{Lem.}{res:s5-direction}{Rational directions near the stage minimum}
\resultentry{Lem.}{res:s5-anchor}{A positive height retaining a first anchor}
\resultentry{Lem.}{res:s5-next}{The lattice and field conditions at the next scale}
\resultgroup{rev:II6}{II.6}{From ideal thresholds to bounded klt complements}
\resultentry{Thm.}{main:threshold}{A uniform threshold for pullbacks of base ideals}
\resultentry{Lem.}{main:relative-sum}{Sums of base ideals}
\resultentry{Prop.}{main:linear}{A general equation}
\resultentry{Prop.}{loc:ideal}{Local complements from the ideal threshold bound}
\resultentry{Prop.}{main:global}{A single klt complement over the whole base}
\resultentry{Cor.}{main:R}{Local real completions as the initial hypothesis}
\end{multicols}
\clearpage
\begin{multicols}{2}
\raggedcolumns
\resultgroup{rev:II7}{II.7}{Thresholds, fundamental groups and dlt centres}
\resultsubgroup{F}
\resultentry{Lem.}{res:f-prepare}{A crepant model with klt floor perturbations}
\resultentry{Lem.}{res:f-transport}{Transport of a numerically trivial adjoint}
\resultentry{Lem.}{res:f-extract}{Extracting prescribed places over a numerical pair}
\resultentry{Lem.}{res:f-different}{The different with real coefficients}
\resultentry{Lem.}{res:f-increase}{Strict increase under adjunction}
\resultentry{Prop.}{res:f-divisors}{Divisor thresholds from lower-dimensional global ACC}
\resultentry{Cor.}{acc:one}{Uniform rounding to an lc boundary}
\resultentry{Lem.}{res:f-curve}{The numerical calculation on a generic curve}
\resultentry{Prop.}{res:f-base}{Reduction over a positive-dimensional base}
\resultentry{Prop.}{res:f-rank}{Reduction of numerical global ACC to rank one}
\resultentry{Lem.}{res:f-preserve}{Preserving one or two small discrepancies}
\resultentry{Lem.}{res:f-two}{Exclusion of two small discrepancies}
\resultentry{Prop.}{res:f-gap}{A gap for numerical Calabi--Yau pairs of Fano type}
\resultentry{Thm.}{res:f-numerical}{Horizontal coefficients under numerical triviality}
\resultentry{Lem.}{res:f-minimum}{A simultaneous minimum for orders of one ideal}
\resultentry{Prop.}{res:f-split}{Splitting real weights into principal tests}
\resultentry{Cor.}{res:f-total}{Total weight at a positive threshold}
\resultentry{Thm.}{res:f-ideals}{ACC for finite weighted products of ideals}
\resultsubgroup{G}
\resultentry{Lem.}{res:g-jacobian}{Discrepancies under a finite quasi-étale map}
\resultentry{Lem.}{res:g-volume}{Volume of a weak log Fano pair}
\resultentry{Prop.}{res:g-projective}{The projective degree bound before tameness}
\resultentry{Lem.}{res:g-descent}{Descent to a pointed étale neighbourhood}
\resultentry{Lem.}{res:g-codimtwo}{A cyclic cover of degree \(p\) in codimension two}
\resultentry{Thm.}{res:g-tame}{Exclusion of wild order by Artin--Schreier}
\resultentry{Lem.}{res:g-low}{Reduction to a threefold in low dimension}
\resultentry{Lem.}{res:g-fixed}{A fixed plt divisor for the germ}
\resultentry{Lem.}{res:g-pullback}{The crepant ramification formula above the fibre}
\resultentry{Prop.}{res:g-unique}{Uniqueness of the prime above the fixed divisor}
\resultentry{Lem.}{res:g-residue}{The residue degree from the volume on the floor}
\resultentry{Prop.}{res:g-ramification}{The ramification index and the local degree}
\resultentry{Ex.}{res:g-unbounded}{Dependence of the local bound on the germ}
\resultsubgroup{H}
\resultentry{Lem.}{res:h-strata}{A resolution preserving the generic lc centres}
\resultentry{Lem.}{res:h-rational}{Rational approximation with fixed integral sheaves}
\resultentry{Lem.}{res:h-majorant}{Perturbing the marking to a klt pair}
\resultentry{Prop.}{res:h-depth}{Maximal Cohen--Macaulayness on a dlt pair}
\resultentry{Prop.}{res:h-adjunction}{Dlt adjunction before normality of the floor}
\resultentry{Thm.}{res:h-vanishing}{Log vanishing with a marked exceptional locus}
\resultentry{Lem.}{res:h-empty}{Log vanishing with empty floor}
\resultentry{Lem.}{res:h-restrict}{Restricting the marked morphism and the degree}
\resultentry{Lem.}{res:h-domination}{Domination by the different on the normalization}
\resultentry{Prop.}{res:h-comparison}{Simultaneous comparison for reduced subboundaries}
\resultentry{Lem.}{res:h-intersections}{Restriction and residue on all floor intersections}
\resultentry{Thm.}{res:h-centres}{Normality, depth and rationality of lc centres}
\resultentry{Ex.}{res:h-blowup}{Blowing up the generic point of an lc centre}
\end{multicols}
\endgroup

\phantomsection\label{last-page}
\end{document}